%% file: main.tex
\documentclass[11pt]{article}
\usepackage[a4paper,left=22mm,right=20mm,top=22mm,bottom=21mm,headheight=16pt,headsep=11pt,footskip=24pt]{geometry}
\usepackage{cmap}
\usepackage[LGR,T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[english]{babel}
\usepackage{textalpha}
\usepackage{amsmath,amssymb}
\usepackage{needspace}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{array}
\usepackage{xcolor}
\usepackage{colortbl}
\usepackage{newunicodechar}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage[unicode,colorlinks=true,bookmarksopen=true,bookmarksopenlevel=1,pdfpagemode=UseOutlines,hypertexnames=false,pageanchor=false]{hyperref}
\usepackage{lightlinks}
\usepackage{bookmark}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{glyphsource}
\input{style}
\input{chars}
\input{sa-glyphs}
\begin{document}
\input{cover}
\input{contents}
\pagestyle{reading}
\input{body}
\clearpage\pagestyle{guide}
\input{appendix}
\end{document}

%% file: style.tex
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}

\hypersetup{
  pdflinkmargin=0pt,
  pdftitle={Brahmagupta, Brāhmasphuṭasiddhānta (628 CE). Sanskrit text after Sudhākara Dvivedin (1902), collated with a 1497 manuscript and the 1966 edition, AI-transcribed, with an English AI translation},
  pdfauthor={Brahmagupta},
  pdfsubject={Brāhmasphuṭasiddhānta (628 CE). Generated under the coordination of Floris Alderliefste.},
  pdfdisplaydoctitle=true,
  pdfstartview=FitH,
  linkcolor=Sea,
  urlcolor=Sea
}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15

\newcommand{\BookName}{bg-}

\makeatletter
\newcommand{\Uni}[2]{\ifmmode\text{\Real{#1}{#2}}\else\Real{#1}{#2}\fi}
\newcommand{\Real}[2]{\leavevmode\pdfliteral page{/Span<</ActualText<FEFF#1>>>BDC}#2\pdfliteral page{EMC}}
\newcommand{\DotB}[1]{\setbox0\hbox{#1}\rlap{\hbox to\wd0{\hss\raisebox{-.52ex}{.}\hss}}#1}
\newcommand{\WK}[3]{\expandafter\gdef\csname GS@u@#1@\detokenize{#2}\endcsname{#3}}
\newcommand{\SA}[1]{\leavevmode\begingroup\GlyphFace{SA}\ifcsname GS@u@SA@\detokenize{#1}\endcsname\edef\GS@word{\csname GS@u@SA@\detokenize{#1}\endcsname}\else\def\GS@word{#1}\fi\GS@flush\endgroup}

\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=\BookName#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[90]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\raggedright\hyphenpenalty=10000\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{13pt}\needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\vskip 4pt}
\newcommand{\Subsubhead}[1]{\par\addvspace{9pt}\needspace{4\baselineskip}\noindent{\normalsize\bfseries\color{Sea}#1}\par\nobreak\vskip 3pt}

\newcommand{\THead}{\noindent{\sffamily\footnotesize\bfseries\color{Ink}CHAPTER\hfill PAGE}\par\vskip 5pt\Rule\vskip 2pt}
\newcommand{\TRow}[5]{%
  \par\vskip 4pt\noindent
  \hbox to\linewidth{%
    \parbox[t]{.075\linewidth}{\vspace{0pt}\raggedright\sffamily\bfseries\small\color{Ochre}\Go{ch-#1}{#1}}%
    \parbox[t]{.845\linewidth}{\vspace{0pt}\raggedright\Go{ch-#1}{\textbf{#3}}\enspace{\small\itshape\color{black!70}#2}\par\vskip 1pt{\footnotesize\color{black!68}#4}}%
    \hfill{\sffamily\bfseries\small\Go{ch-#1}{\PageFor{ch-#1}}}%
  }\par\vskip 4pt\Rule
}
\newcommand{\ARow}[2]{%
  \par\vskip 4.5pt\noindent
  \hbox to\linewidth{\hskip .075\linewidth\Go{#1}{\textbf{#2}}\hfill{\sffamily\bfseries\small\Go{#1}{\PageFor{#1}}}}\par\vskip 4.5pt\Rule
}
\newcommand{\ContentsFoot}{\vskip 10pt\par\noindent{\sffamily\small\Go{cover}{Title page}\hfill\thepage}\par}

\newmarks\ChapterMarks
\newcommand{\ReadHeader}{\begingroup\normalfont\sffamily\scriptsize\color{Ink}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Brahmagupta}\enspace\firstmarks\ChapterMarks\hfil\Go{list}{Contents}\enskip\Go{glossary}{Glossary}\enskip\Go{oldbooks}{Old Books}\enskip\Go{colebrooke}{Colebrooke}\enskip\Go{ch20app}{Ch.\,20}\enskip\Go{methodapp}{Method}}\kern4pt\Rule}\endgroup}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead\def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\vbox{\hbox to\textwidth{\sffamily\scriptsize\Go{cover}{\bfseries Brahmagupta}\enspace\textcolor{Ink}{Editorial appendix}\hfil\Go{list}{Contents}\enskip\Go{glossary}{Glossary}\enskip\Go{oldbooks}{Old Books}\enskip\Go{colebrooke}{Colebrooke}\enskip\Go{ch20app}{Ch.\,20}\enskip\Go{methodapp}{Method}}\kern4pt\Rule}}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\makeatother

\newcommand{\SaSize}{\fontsize{11.0}{18.0}\selectfont\raggedright}
\newcommand{\EnSize}{\fontsize{10.5}{14.2}\selectfont}
\newcommand{\NoteSize}{\fontsize{8.7}{11.7}\selectfont\color{black!74}}

\newcommand{\VerseNo}[1]{\leavevmode\AtKey{v-#1}\llap{\normalfont\sffamily\scriptsize\bfseries\color{Ochre}#1\hskip 8pt}}

\newcommand{\BGChapter}[7]{%
  \clearpage
  \marks\ChapterMarks{\unexpanded{#7}}%
  \Drop{ch-#1}{1}{#7}%
  \noindent\Series{#2}\par\nobreak\vskip 6pt
  \noindent{\fontsize{20}{27}\selectfont\color{Ink}{\bfseries #3}\quad{\large\itshape\color{black!75}#4}\par}\nobreak\vskip 3pt
  \noindent{\LARGE\color{Ink}\raggedright #5\par}\nobreak\vskip 5pt
  \noindent{\small\color{black!70}\raggedright #6\par}\nobreak\vskip 7pt\Rule\nobreak\vskip 10pt
}

\newcommand{\VerseBi}[3]{%
  \par\addvspace{13pt plus 4pt minus 2pt}\Needspace{5\baselineskip}%
  \noindent\VerseNo{#1}{\SaSize\ignorespaces #2\par}\nobreak\vskip 3.5pt
  \noindent{\EnSize\ignorespaces #3\par}%
}

\newcommand{\NotesBegin}{\par\nobreak\vskip 3.5pt\begingroup\leftskip=1.0em\NoteSize}
\newcommand{\NotesEnd}{\par\endgroup}
\newcommand{\NoteItem}[4]{%
  \par\vskip 1.8pt\noindent{\sffamily\scriptsize\bfseries\color{#1}#2}\enspace #3\ --\ #4\par
}

\newcommand{\GlossRow}[3]{%
  \par\Needspace{3\baselineskip}\noindent
  \hbox to\linewidth{%
    \parbox[t]{.27\linewidth}{\vspace{0pt}\raggedright\small\itshape\color{Ink}#1\strut}\hfill
    \parbox[t]{.23\linewidth}{\vspace{0pt}\raggedright\small #2\strut}\hfill
    \parbox[t]{.46\linewidth}{\vspace{0pt}\raggedright\footnotesize\color{black!74}#3\strut}%
  }\par\vskip 3.5pt\Rule\vskip 3.5pt
}

%% file: chars.tex
\newunicodechar{ā}{\Uni{0101}{\={a}}}
\newunicodechar{Ā}{\Uni{0100}{\={A}}}
\newunicodechar{ī}{\Uni{012B}{\=\i}}
\newunicodechar{Ī}{\Uni{012A}{\={I}}}
\newunicodechar{ū}{\Uni{016B}{\={u}}}
\newunicodechar{Ū}{\Uni{016A}{\={U}}}
\newunicodechar{ē}{\Uni{0113}{\={e}}}
\newunicodechar{Ē}{\Uni{0112}{\={E}}}
\newunicodechar{ō}{\Uni{014D}{\={o}}}
\newunicodechar{Ō}{\Uni{014C}{\={O}}}
\newunicodechar{ś}{\Uni{015B}{\'{s}}}
\newunicodechar{Ś}{\Uni{015A}{\'{S}}}
\newunicodechar{ḍ}{\Uni{1E0D}{\DotB{d}}}
\newunicodechar{Ḍ}{\Uni{1E0C}{\DotB{D}}}
\newunicodechar{ḥ}{\Uni{1E25}{\DotB{h}}}
\newunicodechar{Ḥ}{\Uni{1E24}{\DotB{H}}}
\newunicodechar{ṁ}{\Uni{1E41}{\.{m}}}
\newunicodechar{Ṁ}{\Uni{1E40}{\.{M}}}
\newunicodechar{ṃ}{\Uni{1E43}{\DotB{m}}}
\newunicodechar{Ṃ}{\Uni{1E42}{\DotB{M}}}
\newunicodechar{ṅ}{\Uni{1E45}{\.{n}}}
\newunicodechar{Ṅ}{\Uni{1E44}{\.{N}}}
\newunicodechar{ṇ}{\Uni{1E47}{\DotB{n}}}
\newunicodechar{Ṇ}{\Uni{1E46}{\DotB{N}}}
\newunicodechar{ṛ}{\Uni{1E5B}{\DotB{r}}}
\newunicodechar{Ṛ}{\Uni{1E5A}{\DotB{R}}}
\newunicodechar{ṣ}{\Uni{1E63}{\DotB{s}}}
\newunicodechar{Ṣ}{\Uni{1E62}{\DotB{S}}}
\newunicodechar{ṭ}{\Uni{1E6D}{\DotB{t}}}
\newunicodechar{Ṭ}{\Uni{1E6C}{\DotB{T}}}
\newunicodechar{°}{\Uni{00B0}{\textdegree}}
\newunicodechar{·}{\Uni{00B7}{\textperiodcentered}}
\newunicodechar{±}{\Uni{00B1}{\ensuremath{\pm}}}
\newunicodechar{∓}{\Uni{2213}{\ensuremath{\mp}}}
\newunicodechar{×}{\Uni{00D7}{\ensuremath{\times}}}
\newunicodechar{−}{\Uni{2212}{\ensuremath{-}}}
\newunicodechar{√}{\Uni{221A}{\ensuremath{\surd}}}
\newunicodechar{≈}{\Uni{2248}{\ensuremath{\approx}}}
\newunicodechar{≡}{\Uni{2261}{\ensuremath{\equiv}}}
\newunicodechar{≥}{\Uni{2265}{\ensuremath{\ge}}}
\newunicodechar{≤}{\Uni{2264}{\ensuremath{\le}}}
\newunicodechar{→}{\Uni{2192}{\ensuremath{\to}}}
\newunicodechar{²}{\Uni{00B2}{\textsuperscript{2}}}
\newunicodechar{…}{\Uni{2026}{\ldots}}
\newunicodechar{©}{\Uni{00A9}{\textcopyright}}
\newunicodechar{Δ}{\ifmmode\Delta\else\Uni{0394}{\textDelta}\fi}
\newunicodechar{Ω}{\ifmmode\Omega\else\Uni{03A9}{\textOmega}\fi}
\newunicodechar{α}{\ifmmode\alpha\else\Uni{03B1}{\textalpha}\fi}
\newunicodechar{β}{\ifmmode\beta\else\Uni{03B2}{\textbeta}\fi}
\newunicodechar{δ}{\ifmmode\delta\else\Uni{03B4}{\textdelta}\fi}
\newunicodechar{ε}{\ifmmode\varepsilon\else\Uni{03B5}{\textepsilon}\fi}
\newunicodechar{θ}{\ifmmode\theta\else\Uni{03B8}{\texttheta}\fi}
\newunicodechar{λ}{\ifmmode\lambda\else\Uni{03BB}{\textlambda}\fi}
\newunicodechar{τ}{\ifmmode\tau\else\Uni{03C4}{\texttau}\fi}
\newunicodechar{φ}{\ifmmode\varphi\else\Uni{03C6}{\textphi}\fi}
\newunicodechar{ω}{\ifmmode\omega\else\Uni{03C9}{\textomega}\fi}

%% file: cover.tex
\Drop{cover}{0}{Brahmagupta, Brāhmasphuṭasiddhānta (628 CE)}
\noindent\Series{BILINGUAL READING EDITION}\hfill{\sffamily\small\color{Sea}628 CE}\par
\vspace*{14mm}
\noindent{\Large\color{Ink}\raggedright Brahmagupta, son of Jiṣṇu\par}
\vskip 7mm
\noindent{\fontsize{29}{35}\selectfont\color{Ink}\raggedright\hyphenpenalty=10000 Brāhmasphuṭasiddhānta\par}
\vskip 6mm
\noindent{\fontsize{24}{33}\selectfont\color{Ink}{\bfseries \SA{ब्राह्मस्फुटसिद्धान्तः}}\quad{\large\itshape\color{black!75}with the appended Dhyānagrahopadeśa}\par}
\vskip 8mm\Rule\vskip 7mm
\noindent{\large\raggedright Planetary astronomy, trigonometric Sine tables, lunar and solar eclipses, arithmetic, cyclic quadrilaterals, zero and negative numbers, indeterminate equations (the grinder), square-nature equations, poetic-meter combinatorics, spherical cosmology, and astronomical instruments.\par}
\vskip 13mm
\noindent\Series{READ THE TEXT}\par\vskip 7pt\Rule\vskip 13pt
\noindent\Go{ch-1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{20}{24}\selectfont Sanskrit text and English translation}\kern 5pt\hbox{\large\color{Ink}All 25 chapters, 1,099 verses, with 1,327 notes}}\hfil\raisebox{9pt}{\large\sffamily PDF p.~\PageFor{ch-1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 12pt\Rule
\vskip 13mm
\noindent\begin{minipage}[t]{.45\linewidth}
\Series{CONTENTS}\par\vskip 7pt\large\raggedright
\Go{list}{All 25 chapters}\par\smallskip
\Go{ch-12}{Ch.\,12:\enspace Mathematics (\emph{Gaṇita})}\par\smallskip
\Go{ch-18}{Ch.\,18:\enspace The Grinding (\emph{Kuṭṭākāra})}\par\smallskip
\Go{ch-20}{Ch.\,20:\enspace Stack of Meters}\par\smallskip
\Go{ch-D}{App.\,D:\enspace Mental Calculation}
\end{minipage}\hfill
\begin{minipage}[t]{.51\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt\large\raggedright
\Go{glossary}{1.\enspace Sanskrit--English Glossary}\par\smallskip
\Go{oldbooks}{2.\enspace What the Old Sanskrit Books Say}\par\smallskip
\Go{colebrooke}{3.\enspace Beside Colebrooke's English (1817)}\par\smallskip
\Go{ch20app}{4.\enspace Chapter 20 and the Blind Test}\par\smallskip
\Go{methodapp}{5.\enspace Transcription, Collation, and Open Doubts}\par\smallskip
\Go{credits}{6.\enspace Text, Sources, and Credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.94\linewidth}\raggedright\small The Sanskrit text---AI-transcribed from Sudhākara Dvivedin's 1902 Benares print and collated against a 1497 CE manuscript and the 1966 New Delhi edition---is set in Devanāgarī (\emph{Shobhika}); verse numbers in the margin match the repository data files. Structured notes below each verse record technical terminology, mathematical explanations, print slips, and 33 open doubts.\par\end{minipage}
\vskip 5mm\Rule\vskip 4mm
\noindent{\sffamily\footnotesize\color{Ink}%
\textbf{AI-transcribed} (1902 \& 1966 prints, 1497 MS) by Anthropic Claude Opus~5.6 (effort high) \textperiodcentered\
\textbf{AI-collated} (462 MS readings), \textbf{AI-translated} (two passes, 1,099 verses), \textbf{Ch.\,20 blind restoration}, and \textbf{AI-typeset} by Google Gemini~4 Neon (extra high effort; initial batch coordination by Google Gemini Helium at extra high effort) \textperiodcentered\
\textbf{Editorial adoption \& sample audit} by Anthropic Claude Opus~5.6 (effort max).\par
\vskip 2.5pt
\noindent\textbf{Generated under the coordination of Floris Alderliefste}\hfill{\color{black!60}Working edition \textperiodcentered\ 25 December 2026}\par}
\clearpage

%% file: contents.tex
\Drop{list}{0}{Contents}
\Banner{CONTENTS}{Brāhmasphuṭasiddhānta (25 Chapters, 1,099 Verses)}
\THead
\TRow{1}{Madhyamagati}{Mean Motions}{Yuga and kalpa revolution counts, elapsed civil days from epoch, weekdays, and the mean longitudes of the Sun, Moon, and five star-planets.}{1}
\TRow{2}{Sphuṭagati}{True Motions}{The 24-entry Sine and Versed Sine tables, epicycle corrections for true planetary positions and daily motions, retrograde stations, and asterisms, lunar days, and half lunar days.}{2}
\TRow{3}{Tripraśna}{The Three Questions}{Cardinal directions, geographical latitude, gnomon shadows, ascensional differences, local rising times, the ascendant, and finding time from shadow and shadow from time.}{3}
\TRow{4}{Candragrahaṇa}{Lunar Eclipses}{Angular diameters of the Moon and Earth's shadow, lunar latitude, eclipse half-duration, totality, deflection, the bite at a chosen time, and the color of the eclipsed Moon.}{4}
\TRow{5}{Arkagrahaṇa}{Solar Eclipses}{Parallax in longitude and latitude from the nonagesimal, corrected syzygy time, eclipse half-duration, the bite at a chosen time, and deflection for eclipses of the Sun.}{5}
\TRow{6}{Udayāstamaya}{Rising and Setting}{Visibility corrections for latitude and obliquity, degrees of visibility, and the times of heliacal rising and setting of the planets.}{6}
\TRow{7}{Śaśiśṛṅgonnati}{Elevation of the Moon's Horn}{The bright part of the Moon's disk, the tilt and elevation of its crescent horns, and drawing the crescent to scale.}{7}
\TRow{8}{Candracchāyā}{Shadow of the Moon}{The Moon's daily visibility, altitude, and gnomon shadow by night.}{8}
\TRow{9}{Grahamelana}{Conjunction of Planets}{Planetary conjunctions in longitude, north-south separation from latitudes and diameters, and exact conjunction times.}{9}
\TRow{10}{Bhagrahayuti}{Conjunction of Stars and Planets}{Polar longitudes and latitudes of the 28 junction stars and Agastya, conjunctions of planets with stars, and sighting planets with two gnomons.}{10}
\TRow{11}{Tantraparīkṣā}{Examination of Treatises}{A critique of mathematical and astronomical errors in Āryabhaṭa, Śrīṣeṇa, Viṣṇucandra, Pradyumna, Lāṭadeva, and earlier treatises.}{11}
\TRow{12}{Gaṇita}{Mathematics}{Arithmetic operations, fractions, rules of three and proportion, mixtures, series, triangles and cyclic quadrilaterals, excavations, brickwork, sawing timber, grain mounds, and gnomon shadows.}{12}
\TRow{13}{Madhyagatyuttara}{Supplement on Mean Motions}{Additional problems and rules on elapsed days, intercalary months, omitted lunar days, weekday and hour lords, Jovian years, and mean planetary positions.}{13}
\TRow{14}{Sphuṭagatyuttara}{Supplement on True Motions}{Additional rules on eccentric orbits, rational Sine and inverse Sine approximations, sign ingresses, vyatipāta and vaidhṛta, and the asterism Abhijit.}{14}
\TRow{15}{Tripraśnottara}{Supplement on the Three Questions}{Additional rules on prime-vertical altitudes, shadows, ascendants, elapsed time, and polar days and nights.}{15}
\TRow{16}{Grahaṇottara}{Supplement on Eclipses}{Scale drawings of lunar and solar eclipses, deflection Sines, 177-day eclipse-interval motions, and eclipse corrections.}{16}
\TRow{17}{Śaśiśṛṅgonnatyuttara}{Supplement on the Elevation of the Moon's Horn}{Scale constructions on a board for the Moon's crescent and gibbous phases and the orientation of its horns.}{17}
\TRow{18}{Kuṭṭākāra}{The Grinding}{Indeterminate linear equations by the grinder, arithmetic of positive, negative, and zero, surds, linear and quadratic equations in one and several colors, products of unknowns, and the square-nature equation.}{18}
\TRow{19}{Vedha}{Observation}{Problems and inverse rules finding lamp heights, water reflections, wall heights, ascendants, and eclipse durations from measured shadows and gnomons.}{19}
\TRow{20}{Chandaścityuttara}{Supplement on the Stack of Meters}{Combinatorial enumeration, indexing, lookup, and pyramidal tables for heavy and light syllable patterns in poetic meters.}{20}
\TRow{21}{Gola}{The Sphere}{Spherical cosmology, Meru and the poles, planetary orbits in yojanas, geometric explanations of the Sine table, epicycles, eclipses, and parallax, and building a rotating armillary sphere.}{21}
\TRow{22}{Yantra}{Instruments}{Construction and use of astronomical and surveying instruments, including dial plates, bows, staffs, plumb lines, water clocks, and perpetual-motion wheels.}{22}
\TRow{23}{Māna}{Measures}{The nine measures of time (solar, lunar, sidereal, civil, human, ancestral, shining ones, Brahmā, and Jupiter), the six seasons, and deriving the Earth's shadow diameter.}{23}
\TRow{24}{Saṃjñā}{Names}{Number-word conventions, the four equatorial reference cities, the list of chapters, the date (Śaka 550, 628 CE) and authorship of the treatise, and closing rules on solar eclipse altitude and intermediate shadows.}{24}
\TRow{D}{Dhyānagrahopadeśa}{Mental Calculation of the Planets}{An appended 72-verse manual for computing mean and true planets, calendar elements, day length, and shadows mentally using simplified tables and short arithmetic rules.}{D}
\par\addvspace{10pt}\Needspace{8\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}EDITORIAL APPENDIX\hfill PAGE}\par\vskip 5pt\Rule\vskip 2pt
\ARow{glossary}{1. Sanskrit--English Glossary}
\ARow{oldbooks}{2. What the Old Sanskrit Books Say (73 Primary Quotations)}
\ARow{colebrooke}{3. Beside Colebrooke's English (1817)}
\ARow{ch20app}{4. Chapter 20 (Chandaścityuttarādhyāya) and the Blind Test}
\ARow{methodapp}{5. Transcription, Collation, and Open Doubts}
\ARow{credits}{6. Text, Sources, and Credits}
\ContentsFoot\clearpage

%% file: body.tex
\BGChapter{1}{CHAPTER 1}{\SA{मध्यमगति}}{Madhyamagati}{Mean Motions}{Yuga and kalpa revolution counts, elapsed civil days from epoch, weekdays, and the mean longitudes of the Sun, Moon, and five star-planets.}{Ch. 1 · Mean Motions}
\VerseBi{1.1}{\SA{जयति} \SA{प्रणतसुरासुर}\allowbreak{}\SA{मौलिगरत्नप्र}\allowbreak{}\SA{भाछुरितपादः} \SA{।}\\
\SA{कर्त्ता} \SA{जगदुत्पत्तिस्थितिविलयानां} \SA{महादेवः} \mbox{\SA{॥}~\SA{१}~\SA{॥}}}{Victory to Mahādeva, who makes the world arise, last, and dissolve. His feet shimmer in the light of the jewels on the crowns of the shining ones and the elder ones, bowing before him.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{महादेवः} (\emph{Mahādeva})}{Literally ``the Great Shining One'', a name of Śiva (Amarakośa 1.1.72 lists Śambhu, Īśa, Paśupati, Śiva, Śūlin, Maheśvara).}
\NoteItem{Sea}{TERM}{\SA{सुर} (\emph{the shining ones})}{Sanskrit sura (also deva, amara), luminous beings dwelling at Mount Meru at the north pole; Yāska (Nirukta 7.15) derives deva from shining (dyotanāt) or dwelling in the sky (dyusthānaḥ).}
\NoteItem{Sea}{TERM}{\SA{असुर} (\emph{the elder ones})}{Sanskrit asura (also daitya), cosmic counterparts of the suras dwelling at the south pole opposite Meru; Amarakośa also calls them suradviṣaḥ (opponents of the shining ones), though they are not moral ``demons''.}
\NotesEnd
\VerseBi{1.2}{\SA{ब्रह्मोक्तं} \SA{ग्रहगणितं} \SA{महता} \SA{कालेन} \SA{यत्} \SA{श्लथीभूतम्} \SA{।}\\
\SA{अभिधीयते} \SA{स्फुटं} \SA{तज्जिष्णुसुतब्रह्मगुप्तेन} \mbox{\SA{॥}~\SA{२}~\SA{॥}}}{The calculation of the planets spoken by Brahmā has grown loose over a long time. Brahmagupta, the son of Jiṣṇu, states it in exact form.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ब्रह्मोक्तम्} (\emph{spoken by Brahmā})}{Refers to the earlier astronomical teaching attributed to Brahmā (Pitāmaha) that Brahmagupta revises; Amarakośa 1.1.31-33 calls Brahmā ātmabhūḥ, surajyeṣṭhaḥ, pitāmahaḥ, kamalāsanaḥ.}
\NoteItem{Sea}{TERM}{\SA{श्लथीभूतम्} (\emph{has grown loose})}{Literally ``become slack or loose''; Dvivedin's print places a footnote asterisk before śla for the variant reading khilībhūtam (``fallen into disuse'', p. 11, read from the page image).}
\NoteItem{Sea}{TERM}{\SA{स्फुटम्} (\emph{in exact form})}{sphuṭa means exact, corrected, or true, echoing the title Brāhmasphuṭasiddhānta.}
\NotesEnd
\VerseBi{1.3}{\SA{ध्रुवताराप्रतिबद्धज्योतिश्चक्रं} \SA{प्रदक्षिणगमादौ} \SA{।}\\
\SA{पौष्णाश्विन्यन्तस्थैः} \SA{सह} \SA{ग्रहैर्ब्रह्मणा} \SA{सृष्टम्} \mbox{\SA{॥}~\SA{३}~\SA{॥}}}{In the beginning, Brahmā created the wheel of lights, fastened to the pole stars and moving clockwise, together with the planets placed at the boundary between Revatī and Aśvinī.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{प्रदक्षिणगम्} (\emph{moving clockwise})}{pradakṣiṇa literally means keeping the right hand toward the center, like walking around a shrine; seen from Meru at the north pole, the stars turn clockwise around the pole.}
\NoteItem{Sea}{TERM}{\SA{पौष्णाश्विन्यन्तस्थैः} (\emph{placed at the boundary between Revatī and Aśvinī})}{pauṣṇa is the asterism ruled by Pūṣan, namely Revatī (the 27th asterism); the junction where Revatī ends and Aśvinī begins is 0 degrees Aries, the zero point of the sidereal zodiac.}
\NoteItem{Sea}{TERM}{\SA{ज्योतिश्चक्रं} (\emph{the wheel of lights})}{Literally ``the wheel of heavenly lights'', fastened to the pole stars (dhruvatārā) at the ends of the celestial axis (compare 21.3-4).}
\NotesEnd
\VerseBi{1.4}{\SA{चैत्रसितादेरुदयात्} \SA{भानोर्दिनमासवर्षयुगकल्पाः} \SA{।}\\
\SA{सृष्ट्यादौ} \SA{लङ्कायां} \SA{समं} \SA{प्रवृत्ता} \SA{दिनेऽर्कस्य} \mbox{\SA{॥}~\SA{४}~\SA{॥}}}{At the beginning of creation, the day, month, year, yuga, and kalpa began together at Laṅkā, at sunrise on Sunday, the first day of the bright half of Caitra.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{चैत्रसितादेः} (\emph{the first day of the bright half of Caitra})}{Caitra is the first lunar month of the spring year; sita (bright) marks the waxing half-month from new moon to full moon.}
\NoteItem{Sea}{TERM}{\SA{दिनेऽर्कस्य} (\emph{on Sunday})}{Literally ``on the day of the Sun'', starting the seven-day week at the kalpa epoch at Laṅkā (0 degrees latitude on the prime meridian).}
\NotesEnd
\VerseBi{1.5}{\SA{प्राणैर्विनाडिकार्क्षी} \SA{षड्भिर्घटिका} \SA{विनाडिकाषष्ट्या} \SA{।}\\
\SA{घटिकाषष्ट्या} \SA{दिवसो} \SA{दिवसानां} \SA{त्रिंशता} \SA{भवेन्मासः} \mbox{\SA{॥}~\SA{५}~\SA{॥}}}{A sidereal vināḍikā is 6 prāṇas. A ghaṭikā is 60 vināḍikās. A day is 60 ghaṭikās, and a month is 30 days.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{प्राणैः} (\emph{prāṇas})}{Literally ``breaths'', the time of one respiration: 1 sidereal day = 60 ghaṭikās = 3,600 vināḍikās = 21,600 prāṇas, matching the 21,600 arcminutes of a full circle (1 prāṇa = 4 sidereal seconds).}
\NotesEnd
\VerseBi{1.6}{\SA{मासा} \SA{द्वादश} \SA{वर्षं} \SA{विकलालिप्तांशराशिभगणान्तः} \SA{।}\\
\SA{क्षेत्रविभागस्तुल्यः} \SA{कालेन} \SA{विनाडिकाद्येन} \mbox{\SA{॥}~\SA{६}~\SA{॥}}}{A year is 12 months. The division of space from seconds through minutes, degrees, and signs up to a revolution matches the division of time starting from the vināḍikā.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{क्षेत्रविभागः} (\emph{division of space})}{kṣetra here denotes angular space along the circle (contrasted with kāla, time); its ratios (60, 60, 30, 12) match time from the vināḍikā to the year: 60 seconds = 1 minute, 60 minutes = 1 degree, 30 degrees = 1 sign, 12 signs = 1 revolution.}
\NotesEnd
\VerseBi{1.7}{\SA{खचतुष्टयरदवेदा} \SA{४३२००००} \SA{रविवर्षाणां} \SA{चतुर्युगं} \SA{भवति} \SA{।}\\
\SA{सन्ध्यासन्ध्यांशैः} \SA{सह} \SA{चत्वारि} \SA{पृथक्} \SA{कृतादीनि} \mbox{\SA{॥}~\SA{७}~\SA{॥}}}{A four-yuga cycle is 4,320,000 solar years. It holds 4 separate ages from Kṛta onward, each with its opening and closing twilights.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{खचतुष्टयरदवेदाः} (\emph{4,320,000})}{Bhūtasaṃkhyā read right to left: four skies (0000), teeth (rada = 32), Vedas (4).}
\NoteItem{Sea}{TERM}{\SA{सन्ध्यासन्ध्यांशैः} (\emph{opening and closing twilights})}{sandhyā (dawn twilight before an age) and sandhyāṃśa (dusk twilight-part after an age), each equal to \(\tfrac{1}{12}\) of that age's full span (\(\tfrac{1}{10}\) of its main body).}
\NotesEnd
\VerseBi{1.8}{\SA{युगदशभागो} \SA{गुणितः} \SA{कृतं} \SA{१७२८०००} \SA{चतुर्भिस्त्रिभिर्गुण} \SA{१२९६०००} \SA{स्त्रेता} \SA{।}\\
\SA{द्विगुणो} \SA{८६४०००} \SA{द्वापरमेके}- \SA{न} \SA{सङ्गुणः} \SA{४३२०००} \SA{कलियुगं} \SA{भवति} \mbox{\SA{॥}~\SA{८}~\SA{॥}}}{Take \(\tfrac{1}{10}\) of a yuga. Multiplied by 4, it is Kṛta, 1,728,000. Multiplied by 3, it is Tretā, 1,296,000. Multiplied by 2, it is Dvāpara, 864,000. Multiplied by 1, it is the Kali yuga, 432,000.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{८६४०००} (\emph{864,000})}{2 x 432,000 = 864,000 (restored from the 1497 MS and 1966 edition); the 1902 print had the misprint \SA{८३४०००} (834,000), printing \SA{३} for \SA{६}.}
\NotesEnd
\VerseBi{1.9}{\SA{युगपादानार्यभटश्चत्वारि} \SA{समानि} \SA{कृतयुगादीनि} \SA{।}\\
\SA{यदभिहितवान्} \SA{न} \SA{तेषां} \SA{स्मृत्युक्तसमानमेकमपि} \mbox{\SA{॥}~\SA{९}~\SA{॥}}}{Because Āryabhaṭa stated that the 4 ages from Kṛta onward are equal quarters of a yuga, not even one of them matches what the remembered teachings say.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{स्मृत्युक्त} (\emph{what the remembered teachings say})}{smṛti denotes the remembered dharma treatises (such as Manusmṛti 1.69-71; Amarakośa 1.6.363: smṛtis tu dharmasaṃhitā).}
\NoteItem{Ink}{MATH}{\SA{युगपादान्} (\emph{quarters of a yuga})}{Āryabhaṭa divided the 4,320,000-year yuga into 4 equal quarters of 1,080,000 years each, none of which matches the Smṛti lengths (1,728,000; 1,296,000; 864,000; 432,000).}
\NotesEnd
\VerseBi{1.10}{\SA{मनुरेकसप्ततियुगः} \SA{कल्पो} \SA{मनवश्चतुर्दश} \SA{मनूनाम्} \SA{।}\\
\SA{आद्यन्तरान्तसन्धिषु} \SA{कृतकालोऽस्माद्युगसहस्रम्} \SA{४३२०००००००} \mbox{\SA{॥}~\SA{१०}~\SA{॥}}}{A Manu is 71 yugas, and a kalpa is 14 Manus. Each twilight at the start, between the Manus, and at the end has the duration of a Kṛta age. That makes a kalpa 1,000 yugas, or 4,320,000,000 years.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{मनुरेकसप्ततियुगः} ... \SA{युगसहस्रम्} (\emph{A Manu is 71 yugas ... 1,000 yugas})}{14 Manus of 71 yugas give 994 yugas; adding 15 twilights (1 before Manu 1, 13 between Manus, 1 after Manu 14) of 1 Kṛta age (0.4 yuga) each adds 6 yugas, totaling 1,000 yugas = 4,320,000,000 solar years.}
\NotesEnd
\VerseBi{1.11}{\SA{आद्यन्तरान्तसन्धिषु} \SA{कल्पमनूनां} \SA{कृताब्दसमकालम्} \SA{।}\\
\SA{नेच्छन्ति} \SA{ये} \SA{षडूनं} \SA{तेषां} \SA{कल्पो} \SA{युगसहस्रम्} \SA{४२९४०८००००} \mbox{\SA{॥}~\SA{११}~\SA{॥}}}{For those who do not accept a duration equal to the years of a Kṛta age in the twilights at the start, between, and at the end of a kalpa's Manus, a kalpa is 6 less than 1,000 yugas, or 4,294,080,000 years.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{षडूनं} ... \SA{युगसहस्रम्} (\emph{6 less than 1,000 yugas})}{Omitting the 15 twilights (6 yugas total) leaves 14 x 71 = 994 yugas = 994 x 4,320,000 = 4,294,080,000 solar years.}
\NotesEnd
\VerseBi{1.12}{\SA{मनुसन्धिं} \SA{युगमिच्छ}- \SA{त्यार्यभटस्तन्मनुर्यतः} \SA{श्ख}-\SA{युगः} \SA{।}\\
\SA{कल्पश्चतुर्युगानां} \SA{सहस्रमष्टाधिकं} \SA{तस्य} \SA{४३५४५६००००} \mbox{\SA{॥}~\SA{१२}~\SA{॥}}}{Āryabhaṭa takes a Manu's twilight to be a yuga, since his Manu is 72 yugas. His kalpa is 8 more than 1,000 four-yuga cycles, or 4,354,560,000 years.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{श्ख}-\SA{युगः} (\emph{72 yugas})}{Brahmagupta quotes Āryabhaṭa's own alphabetic numeral śkha (śa = 70, kha = 2, totaling 72, from Āryabhaṭīya 1.5).}
\NoteItem{Ink}{MATH}{\SA{मनुसन्धिं} \SA{युगमिच्छति} (\emph{takes a Manu's twilight to be a yuga})}{Brahmagupta interprets Āryabhaṭa's 72 yugas per Manu as 71 yugas plus 1 full yuga for the twilight; 14 x 72 = 1,008 four-yuga cycles = 4,354,560,000 solar years.}
\NotesEnd
\VerseBi{1.13}{\SA{युगमन्वन्तरकल्पाः} \SA{कालपरिच्छेदकाः} \SA{स्मृतावुक्ताः} \SA{।}\\
\SA{यस्मान्न} \SA{रोमके} \SA{ते} \SA{स्मृतिवाह्यो} \SA{रोमकस्तस्मात्} \mbox{\SA{॥}~\SA{१३}~\SA{॥}}}{The remembered teachings lay down yugas, Manu-periods, and kalpas as the divisions of time. Because they do not appear in the Romaka, the Romaka stands outside the remembered teachings.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{मन्वन्तर} (\emph{Manu-periods})}{manvantara, literally the interval of a Manu (71 four-yuga cycles).}
\NoteItem{Ink}{MATH}{\SA{रोमकः} (\emph{the Romaka})}{The Romakasiddhānta uses a 2,850-year lunisolar cycle (150 x 19 years) instead of the Smṛti yuga, manvantara, and kalpa.}
\NotesEnd
\VerseBi{1.14}{\SA{कालर्क्षदेशयोगाद्भूयो} \SA{ग्रहमन्दशीघ्रपातानाम्} \SA{।}\\
\SA{कल्पेन} \SA{यतो} \SA{योगस्ततः} \SA{स्फुटं} \SA{ग्रहयुगं} \SA{कल्पः} \mbox{\SA{॥}~\SA{१४}~\SA{॥}}}{Because the planets, slow apogees, fast apogees, and nodes come together again in a kalpa after their coincidence of time, asterism, and place, the kalpa is the exact planetary yuga.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{मन्दशीघ्रपातानाम्} (\emph{slow apogees, fast apogees, and nodes})}{In Brahmagupta's system (1.15-21), the revolution counts of the star-planets, slow apogees, and nodes are integers only over a full kalpa, not over a single four-yuga cycle.}
\NotesEnd
\VerseBi{1.15}{\SA{कल्पेऽर्कबुधसितानां} \SA{भगणाः} \SA{शून्यानि} \SA{सप्त} \SA{रदवेदाः} \SA{४३२०००००००} \SA{।}\\
\SA{प्राग्व्रजतां} \SA{कुजगुरुशनि}- \SA{शीघ्रोच्चानां} \SA{स्वकक्षासु} \mbox{\SA{॥}~\SA{१५}~\SA{॥}}}{In a kalpa, the Sun, Mercury, and Venus, and the fast apogees of Mars, Jupiter, and Saturn, each make 4,320,000,000 eastward revolutions in their own orbits.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{शून्यानि} \SA{सप्त} \SA{रदवेदाः} (\emph{4,320,000,000})}{Bhūtasaṃkhyā read right to left: seven zeros (0000000), teeth (32), Vedas (4).}
\NoteItem{Ink}{MATH}{\SA{ऽर्कबुधसितानां} ... \SA{कुजगुरुशनि}- \SA{शीघ्रोच्चानां} (\emph{the Sun, Mercury, and Venus, and the fast apogees of Mars, Jupiter, and Saturn})}{In geocentric epicyclic astronomy, the mean motions of the inferior planets (Mercury, Venus) and the fast apogees (śīghrocca) of the superior planets (Mars, Jupiter, Saturn) equal the mean Sun's motion.}
\NotesEnd
\VerseBi{1.16}{\SA{पञ्चाम्बराणि} \SA{गुणगुण}- \SA{पञ्चमुनिस्वरशरैर्मिताः} \SA{शशिनः} \SA{५७७५३३०००००} \SA{।}\\
\SA{भौमस्य} \SA{द्वियमशरा}- \SA{ष्टपक्षवसुरसनवद्वियमाः} \SA{२२९६८२८५२२} \mbox{\SA{॥}~\SA{१६}~\SA{॥}}}{The Moon makes 57,753,300,000 revolutions, and Mars makes 2,296,828,522.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{पञ्चाम्बराणि} \SA{गुणगुणपञ्चमुनिस्वरशरैः} (\emph{57,753,300,000})}{Bhūtasaṃkhyā read right to left: five skies (00000), qualities (3), qualities (3), 5, sages (7), musical notes (7), arrows (5).}
\NoteItem{Sea}{TERM}{\SA{द्वियमशराष्टपक्षवसुरसनवद्वियमाः} (\emph{2,296,828,522})}{Bhūtasaṃkhyā read right to left: 2, twins (2), arrows (5), 8, wings (2), Vasus (8), tastes (6), 9, 2, twins (2).}
\NotesEnd
\VerseBi{1.17}{\SA{कृतवसुनवाष्टनवनव}- \SA{षट्त्रिनवागेन्दवो} \SA{ज्ञशीघ्रस्य} \SA{१७९३६९९८९८४} \SA{।}\\
\SA{जीवस्य} \SA{शरेषूदधि}- \SA{षट्पक्षद्विकृतरसरामाः} \SA{३६४२२६४५५} \mbox{\SA{॥}~\SA{१७}~\SA{॥}}}{Mercury's fast apogee makes 17,936,998,984 revolutions, and Jupiter makes 364,226,455.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{कृतवसुनवाष्टनवनवषट्त्रिनवागेन्दवः} (\emph{17,936,998,984})}{Bhūtasaṃkhyā read right to left: Kṛta (4), Vasus (8), 9, 8, 9, 9, 6, 3, 9, mountains (aga = 7), Moon (1).}
\NoteItem{Sea}{TERM}{\SA{शरेषूदधिषट्पक्षद्विकृतरसरामाः} (\emph{364,226,455})}{Bhūtasaṃkhyā read right to left: arrows (5), arrows (5), oceans (4), 6, wings (2), 2, Kṛta (4), tastes (6), Rāmas (3).}
\NotesEnd
\VerseBi{1.18}{\SA{सितशीघ्रस्य} \SA{यमलगो}- \SA{वेदनवाष्टाग्निपक्षयमखनगाः} \SA{७०२२३८९४९२} \SA{।}\\
\SA{अष्टनवपक्षमुनिरस}- \SA{शररसमनवोऽर्कपुत्त्रस्य} \SA{१४६५६७२९८} \mbox{\SA{॥}~\SA{१८}~\SA{॥}}}{Venus's fast apogee makes 7,022,389,492 revolutions, and Saturn makes 146,567,298.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{यमलगोवेदनवाष्टाग्निपक्षयमखनगाः} (\emph{7,022,389,492})}{Bhūtasaṃkhyā read right to left: pair (2), go (9, used for 9 in Brahmagupta; compare 1.26), Vedas (4), 9, 8, fires (3), wings (2), twins (2), sky (0), mountains (7).}
\NoteItem{Sea}{TERM}{\SA{अष्टनवपक्षमुनिरसशररसमनवः} (\emph{146,567,298})}{Bhūtasaṃkhyā read right to left: 8, 9, wings (2), sages (7), tastes (6), arrows (5), tastes (6), Manus (14).}
\NotesEnd
\VerseBi{1.19}{\SA{खाष्टोदधयो} \SA{४८०} \SA{वसुशर}- \SA{वसुपञ्चखचन्द्रवसुवसुसमुद्राः} \SA{४८८१०५८५८} \SA{।}\\
\SA{द्विनवयमा} \SA{२९२} \SA{द्वित्रिगुणाः} \SA{३३२} \SA{शरेषुवसव} \SA{८५५} \SA{स्त्रिपञ्चरसाः} \SA{६५३} \mbox{\SA{॥}~\SA{१९}~\SA{॥}}}{The revolutions are 480, 488,105,858, 292, 332, 855, 653,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{खाष्टोदधयो} \SA{४८०} \SA{वसुशर}- \SA{वसुपञ्चखचन्द्रवसुवसुसमुद्राः} \SA{४८८१०५८५८} \SA{।} \SA{द्विनवयमा} \SA{२९२} \SA{द्वित्रिगुणाः} \SA{३३२} \SA{शरेषुवसव} \SA{८५५} \SA{स्त्रिपञ्चरसाः} \SA{६५३} (\emph{480, 488,105,858, 292, 332, 855, 653})}{Bhūtasaṃkhyā read right to left for the slow apogees of Sun (480: sky 0, 8, oceans 4; khāṣṭodadhayo from the 1497 MS restores the meter over the 1902 print's khāṣṭābdhayo), Moon (488,105,858: Vasus 8, arrows 5, Vasus 8, 5, sky 0, Moon 1, Vasus 8, Vasus 8, oceans 4), Mars (292: 2, 9, twins 2), Mercury (332: 2, 3, qualities 3), Jupiter (855: arrows 5, arrows 5, Vasus 8), Venus (653: 3, 5, tastes 6).}
\NotesEnd
\VerseBi{1.20}{\SA{शशिवेदा} \SA{४१} \SA{मन्दाना}- \SA{मर्कादीनां} \SA{विलोमपातानाम्} \SA{।}\\
\SA{वसुरसरुद्रेन्दुगुण}- \SA{द्वित्रियमाः} \SA{२३२३१११६८} \SA{सप्तरसपक्षाः} \SA{२६७} \mbox{\SA{॥}~\SA{२०}~\SA{॥}}}{and 41 for the slow apogees from the Sun onward. For the backward-moving nodes, they are 232,311,168, 267,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{शशिवेदाः} ... \SA{सप्तरसपक्षाः} (\emph{41 ... 232,311,168, 267})}{Bhūtasaṃkhyā read right to left: Saturn's slow apogee 41 (Moon 1, Vedas 4); then backward-moving nodes of the Moon 232,311,168 (Vasus 8, tastes 6, Rudras 11, Moon 1, qualities 3, 2, 3, twins 2) and Mars 267 (7, tastes 6, wings 2).}
\NotesEnd
\VerseBi{1.21}{\SA{शशियमशरा} \SA{५२१} \SA{गुणरसा}- \SA{६३} \SA{स्त्रिनन्दवसवः} \SA{८९३} \SA{समुद्रवसुविषयाः} \SA{५८४} \SA{।}\\
\SA{चन्द्रादीनां} \SA{पश्चात्} \SA{व्रजतोऽश्विन्यादिभगणस्य} \mbox{\SA{॥}~\SA{२१}~\SA{॥}}}{521, 63, 893, and 584, from the Moon onward. For the circle of stars from Aśvinī onward, moving westward,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{शशियमशराः} ... \SA{समुद्रवसुविषयाः} (\emph{521, 63, 893, and 584})}{Bhūtasaṃkhyā read right to left for the backward-moving nodes of Mercury 521 (Moon 1, twins 2, arrows 5), Jupiter 63 (qualities 3, tastes 6), Venus 893 (3, Nandas 9, Vasus 8), and Saturn 584 (oceans 4, Vasus 8, sense-objects 5); the Sun moves on the ecliptic and has no node.}
\NoteItem{Sea}{TERM}{\SA{अश्विन्यादिभगणस्य} (\emph{the circle of stars from Aśvinī onward})}{Here bha-gaṇa means the host or circle of asterisms (bha = asterism, gaṇa = group), while parivarta in 1.22 supplies the word for ``revolutions''.}
\NotesEnd
\VerseBi{1.22}{\SA{परिवर्त्ताः} \SA{खचतुष्टय}- \SA{शराब्धिरसगुणयमद्विवसुतिथयः} \SA{१५८२२३६४५००००} \SA{।}\\
\SA{रविभगणोना} \SA{भानोः} \SA{सावनदिवसाः} \SA{कुदिवसास्ते} \mbox{\SA{॥}~\SA{२२}~\SA{॥}}}{the revolutions are 1,\allowbreak 582,\allowbreak 236,\allowbreak 450,\allowbreak 000. Subtract the Sun's revolutions from these, and you get the Sun's civil days. They are Earth-days.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{खचतुष्टयशराब्धिरसगुणयमद्विवसुतिथयः} (\emph{1,582,236,450,000})}{Bhūtasaṃkhyā read right to left: four skies (0000), arrows (5), oceans (4), tastes (6), qualities (3), twins (2), 2, Vasus (8), lunar days in a half-month (tithi = 15).}
\NoteItem{Ink}{MATH}{\SA{रविभगणोना} \SA{भानोः} \SA{सावनदिवसाः} (\emph{Subtract the Sun's revolutions from these, and you get the Sun's civil days})}{1,\allowbreak 582,\allowbreak 236,\allowbreak 450,\allowbreak 000 sidereal rotations minus 4,320,000,000 solar revolutions = 1,\allowbreak 577,\allowbreak 916,\allowbreak 450,\allowbreak 000 civil days in a kalpa, giving a sidereal solar year of 365.2584375 days (365d 6h 12m 9s).}
\NotesEnd
\VerseBi{1.23}{\SA{रविभगणा} \SA{रव्यब्दा} \SA{द्वादशगुणिता} \SA{भवन्ति} \SA{रविमासाः} \SA{५१८४०००००००} \SA{।}\\
\SA{भगणान्तरं} \SA{रवीन्द्वोः} \SA{शशिमासाः} \SA{५३४३३३०००००} \SA{सूर्यमासोनाः} \mbox{\SA{॥}~\SA{२३}~\SA{॥}}}{The Sun's revolutions are solar years. Multiplied by 12, they give the solar months, 51,840,000,000. The difference between the revolutions of the Sun and the Moon gives the lunar months, 53,433,300,000. Minus the solar months, they are}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{रविमासाः} ... \SA{शशिमासाः} (\emph{solar months ... lunar months})}{4,320,000,000 x 12 = 51,840,000,000 solar months; 57,753,300,000 - 4,320,000,000 = 53,433,300,000 synodic lunar months (average synodic month = 29.530582 days).}
\NotesEnd
\VerseBi{1.24}{\SA{अधिमासाः} \SA{१५९३३०००००} \SA{शशिमासा}- \SA{स्त्रिंशद्गुणिता} \SA{१६०२९९९००००००} \SA{भवन्ति} \SA{शशिदिवसाः} \SA{।}\\
\SA{शशिसावनदिवसान्तर}- \SA{मवमानि} \SA{तिथिः} \SA{शशाङ्कदिनम्} \mbox{\SA{॥}~\SA{२४}~\SA{॥}}}{the intercalary months, 1,593,300,000. The lunar months multiplied by 30 give the lunar days, 1,\allowbreak 602,\allowbreak 999,\allowbreak 000,\allowbreak 000. The difference between the lunar days and the civil days gives the omitted lunar days. A tithi is a lunar day.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{अधिमासाः} ... \SA{अवमानि} (\emph{intercalary months ... omitted lunar days})}{53,433,300,000 - 51,840,000,000 = 1,593,300,000 intercalary months; 53,433,300,000 x 30 = 1,\allowbreak 602,\allowbreak 999,\allowbreak 000,\allowbreak 000 lunar days; 1,\allowbreak 602,\allowbreak 999,\allowbreak 000,\allowbreak 000 - 1,\allowbreak 577,\allowbreak 916,\allowbreak 450,\allowbreak 000 = 25,082,550,000 omitted lunar days (avama).}
\NoteItem{Sea}{TERM}{\SA{तिथिः} \SA{शशाङ्कदिनम्} (\emph{A tithi is a lunar day})}{Here Brahmagupta defines the term tithi as śaśāṅka-dina (``a Moon-day'', \(\tfrac{1}{30}\) of a synodic lunar month); elsewhere in the translation tithi is rendered ``lunar day''.}
\NotesEnd
\VerseBi{1.25}{\SA{सावनमुदयादुदयो} \SA{भानां} \SA{चार्क्षं} \SA{नृवत्सरोऽर्काब्दः} \SA{।}\\
\SA{पितृदिवसाः} \SA{शशिमासा} \SA{दिव्यानि} \SA{दिनानि} \SA{रविभगणाः} \mbox{\SA{॥}~\SA{२५}~\SA{॥}}}{A civil day runs from one sunrise to the next, and a sidereal day runs from one rising of the stars to the next. A human year is a solar year. The days of the ancestors are lunar months, and the days of the shining ones are the Sun's revolutions.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{पितृदिवसाः} (\emph{days of the ancestors})}{pitṛ (ancestors); in Indian astronomy (21.8, Āryabhaṭīya 4.17, Manusmṛti 1.66) the ancestors live on the far side of the Moon, so one synodic lunar month makes one day-and-night for them.}
\NoteItem{Sea}{TERM}{\SA{दिव्यानि} \SA{दिनानि} (\emph{days of the shining ones})}{divya, belonging to the devas (the shining ones) at Mount Meru (north pole), where the Sun stays above the horizon for half a solar year and below for half a solar year (21.8, Manusmṛti 1.67).}
\NotesEnd
\VerseBi{1.26}{\SA{कल्पपरार्द्धे} \SA{मनवः} \SA{षट्} \SA{कस्य} \SA{गताश्चतुर्युगत्रिघनाः} \SA{।}\\
\SA{त्रीणि} \SA{कृतादीनि} \SA{कले}- \SA{र्गोऽगैकगुणाः} \SA{३१७९} \SA{शकान्तेऽब्दाः} \mbox{\SA{॥}~\SA{२६}~\SA{॥}}}{In the kalpa of Brahmā's second half, 6 Manus have elapsed, along with 27 four-yuga cycles, the 3 ages from Kṛta onward, and 3,179 years of the Kali yuga at the end of the Śaka.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{कल्पपरार्द्धे} ... \SA{कस्य} (\emph{In the kalpa of Brahmā's second half})}{ka is a name of Brahmā; parārdha is one half of Brahmā's 100-year life (50 Brahmā-years of kalpas), and the current kalpa is the first of his second half.}
\NoteItem{Sea}{TERM}{\SA{त्रिघनाः} (\emph{27})}{Literally ``the cube of 3'' (3\textasciicircum{}3 = 27).}
\NoteItem{Sea}{TERM}{\SA{गोऽगैकगुणाः} (\emph{3,179})}{Bhūtasaṃkhyā read right to left: go (9), mountains (aga = 7), 1, qualities (3); śakānta (``end of the Śaka'', i.e. the Śaka king, see 1.27) marks the Śaka epoch of 78 CE, 3,179 years after the start of the Kali yuga (3102 BCE).}
\NotesEnd
\VerseBi{1.26a}{\SA{ग्रहनक्षत्रोत्पत्तिर्ब्रह्मदिनादौ} \SA{दिनक्षये} \SA{प्रलयः} \SA{।}\\
\SA{यस्मात्} \SA{कल्पस्तस्माद्ग्रहगणिते} \SA{कल्पयाताब्दाः} \SA{॥}}{Because the planets and asterisms arise at the start of Brahmā's day, which is a kalpa, and dissolve at the end of that day, in the calculation of the planets we take the years elapsed in the kalpa.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ब्रह्मदिनादौ} (\emph{at the start of Brahmā's day})}{One day of Brahmā equals one kalpa of 1,000 four-yuga cycles (Manusmṛti 1.72), so planetary calculation counts years from the start of the current kalpa rather than from the beginning of Brahmā's life.}
\NotesEnd
\VerseBi{1.27}{\SA{नवनगशशिमुनिकृतनव}- \SA{यमनगनन्देन्दवः} \SA{१९७२९४७१७९} \SA{शकनृपान्ते} \SA{।}\\
\SA{सार्धमतीतमनूनां} \SA{सन्धिभिराद्यन्तरान्तगतैः} \mbox{\SA{॥}~\SA{२७}~\SA{॥}}}{At the end of the Śaka king, those elapsed years come to 1,972,947,179, together with the twilights of the elapsed Manus that have passed at the start, between them, and at the end.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{नवनगशशिमुनिकृतनवयमनगनन्देन्दवः} (\emph{1,972,947,179})}{Bhūtasaṃkhyā read right to left: 9, mountains (7), Moon (1), sages (7), Kṛta (4), 9, twins (2), mountains (7), Nandas (9), Moon (1).}
\NoteItem{Ink}{MATH}{\SA{शकनृपान्ते} (\emph{At the end of the Śaka king})}{Epoch of the Śaka era (78 CE). Check: 6 Manus (6 x 71 = 426 yugas) + 7 elapsed twilights (1 before Manu 1, 5 between Manus 1-6, 1 after Manu 6 = 7 x 0.4 = 2.8 yugas) + 27 four-yuga cycles + 3 ages (0.9 yuga) = 456.7 yugas = 1,972,944,000 years; plus 3,179 Kali years = 1,972,947,179 years.}
\NotesEnd
\VerseBi{1.28}{\SA{अधिकः} \SA{स्मृत्युक्तमनोरार्य}\allowbreak{}\SA{भटोक्तश्चतुर्युगेण} \SA{मनुः} \SA{।}\\
\SA{अधिकं} \SA{विंशांशयुतैस्त्रिभिर्युगैस्तस्य} \SA{कल्पगतम्} \mbox{\SA{॥}~\SA{२८}~\SA{॥}}}{The Manu stated by Āryabhaṭa is greater than the Manu stated in the remembered teachings by 1 four-yuga cycle. His elapsed span of the kalpa is greater by \(3\tfrac{1}{20}\) yugas.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{विंशांशयुतैस्त्रिभिर्युगैः} (\emph{3 1/20 yugas})}{Up to the start of the Kali yuga, Āryabhaṭa counts 6 Manus of 72 yugas (432) + 27 yugas + 3 equal quarters (0.75) = 459.75 yugas, while Brahmagupta counts 456.7 yugas; the difference is 459.75 - 456.7 = 3.05 = \(3\tfrac{1}{20}\) yugas (13,176,000 solar years).}
\NotesEnd
\VerseBi{1.29}{\SA{कल्पगताब्दद्वाद}\allowbreak{}\SA{शघातश्चैत्रादि}\allowbreak{}\SA{मासयुक्तोऽधः} \SA{।}\\
\SA{गुणितो} \SA{युगाधिमासै} \SA{रविमासाप्ताधिमासयुतः} \mbox{\SA{॥}~\SA{२९}~\SA{॥}}}{Multiply the years elapsed in the kalpa by 12, and add the months from Caitra onward. Set the result down below, multiply that copy by the intercalary months in a yuga, and divide by the solar months. Add the resulting intercalary months to the first result.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{अधः} ... \SA{युगाधिमासैः} (\emph{Set the result down below ... intercalary months in a yuga})}{Working on a dust board, you copy S = 12Y + m below so one copy is multiplied by A = 1,593,300,000 and divided by M\_s = 51,840,000,000 (taking the integer quotient) while the upper copy is kept for adding; here ``yuga'' means the planetary yuga, namely the kalpa (1.14).}
\NotesEnd
\VerseBi{1.30}{\SA{त्रिंशद्गुणस्तिथियुतः} \SA{पृथग्युगावमगुणो} \SA{युगेन्दुदिनैः} \SA{।}\\
\SA{भक्तः} \SA{फलावमोनोऽर्कसावनाहर्गणोऽर्कादिः} \mbox{\SA{॥}~\SA{३०}~\SA{॥}}}{Multiply that sum by 30, and add the lunar days. Set a copy down separately, multiply it by the omitted lunar days in a yuga, and divide by the lunar days in a yuga. Subtract the resulting omitted lunar days from the first copy. That gives the Sun's civil number of days elapsed, counted from Sunday.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{पृथक्} ... \SA{अर्कादिः} (\emph{Set a copy down separately ... counted from Sunday})}{From T = 30L + t, copy T separately, compute floor(T x 25,082,550,000 / 1,\allowbreak 602,\allowbreak 999,\allowbreak 000,\allowbreak 000), and subtract this from T; ``yuga'' again means the kalpa (1.14). At the start of the Kali yuga this gives 720,634,442,715 civil days = 5 mod 7 (Friday, counting 0 = Sunday).}
\NotesEnd
\VerseBi{1.31}{\SA{इष्टग्रहभगणगुणादहर्गणात्} \SA{कल्पसावनद्युहृतात्} \SA{।}\\
\SA{भगणादि} \SA{फलं} \SA{मध्यो} \SA{लङ्कायां} \SA{भास्करौदयिकः} \mbox{\SA{॥}~\SA{३१}~\SA{॥}}}{Multiply the number of days elapsed by the revolutions of the planet you want, and divide by the civil days in a kalpa. The result, in revolutions and smaller units, is that planet's mean position at sunrise at Laṅkā.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{भगणादि} (\emph{in revolutions and smaller units})}{Literally ``beginning with revolutions'': the integer quotient gives completed revolutions, and multiplying successive remainders by 12, 30, 60, and 60 gives signs, degrees, minutes, and seconds (as in 1.06).}
\NoteItem{Ink}{MATH}{\SA{मध्यो} \SA{लङ्कायां} \SA{भास्करौदयिकः} (\emph{that planet's mean position at sunrise at Laṅkā})}{Because the kalpa starts at mean sunrise at Laṅkā (1.04) with all planets at 0 degrees Aries (1.03), ahargaṇa x B / 1,\allowbreak 577,\allowbreak 916,\allowbreak 450,\allowbreak 000 gives the mean longitude at sunrise at Laṅkā; for a backward-moving node (1.20-21), the computed arc is subtracted from a full circle.}
\NotesEnd
\VerseBi{1.32}{\SA{आनयति} \SA{दिवसवारं} \SA{स्मृत्यविरोधेन} \SA{मध्यमानथवा} \SA{।}\\
\SA{ब्राह्मादन्यैस्तन्त्रैरा}\allowbreak{}\SA{र्यभटाद्यैर्न} \SA{कश्चिदपि} \mbox{\SA{॥}~\SA{३२}~\SA{॥}}}{With any treatise other than Brahmā's, such as Āryabhaṭa's and the rest, nobody at all derives the weekday or the mean planets without contradicting the remembered teachings.}
\NotesBegin
\NoteItem{Sea}{TERM}{smṛtyavirodhena (\emph{without contradicting the remembered teachings})}{smṛti is the remembered teachings, as distinct from the Veda (śruti).}
\NotesEnd
\VerseBi{1.33}{\SA{जगति} \SA{तमोभूतेऽस्मिन्} \SA{सृष्ट्यादौ} \SA{भास्करादिभिः} \SA{सृष्टैः} \SA{।}\\
\SA{यस्माद्दिनप्रवृत्ति}\allowbreak{}\SA{र्दिनवारोऽर्कोदयात्} \SA{तस्मात्} \mbox{\SA{॥}~\SA{३३}~\SA{॥}}}{At the start of creation, when this world was darkness, the day began with the creation of the Sun and the rest. For that reason, the weekday runs from sunrise.}
\NotesBegin
\NoteItem{Sea}{TERM}{tamobhūte (\emph{was darkness})}{tamas (darkness) at the start of creation before the Sun and planets appeared.}
\NotesEnd
\VerseBi{1.34}{\SA{लङ्कासमयाम्योत्तररेखायां} \SA{भास्करोदये} \SA{मध्याः} \SA{।}\\
\SA{देशान्तरोनयुक्ता} \SA{रेखाप्रागपरदेशेषु} \mbox{\SA{॥}~\SA{३४}~\SA{॥}}}{The mean planets are for sunrise on the exact north-south prime meridian of Laṅkā. For places east of the prime meridian, subtract the difference of longitude. For places west of it, add it.}
\VerseBi{1.35}{\SA{दिनवारादिः} \SA{पश्चादुज्जयिनीदक्षिणोत्तरायाः} \SA{प्राक्} \SA{।}\\
\SA{देशान्तरघटिकाभिः} \SA{पश्चात्} \SA{प्राग्भवति} \SA{रव्युदयात्} \mbox{\SA{॥}~\SA{३५}~\SA{॥}}}{The start of the weekday falls after sunrise east of the north-south meridian of Ujjayinī, and before sunrise west of it, by the ghaṭikās of the difference of longitude.}
\NotesBegin
\NoteItem{Ink}{MATH}{dinavārādiḥ ... paścāt prāg bhavati ravyudayāt (\emph{the start of the weekday falls after sunrise east ... and before sunrise west})}{Brahmagupta's own view: the astronomical weekday begins everywhere at sunrise on Ujjayinī's meridian, which falls later than local sunrise in the east and earlier than local sunrise in the west.}
\NotesEnd
\VerseBi{1.36}{\SA{भूपरिधिः} \SA{खखखशरा} \SA{रेखा} \SA{स्वाक्षान्तरांशसंगुणिताः} \SA{।}\\
\SA{भगणांशहृताः} \SA{फलकृतिहीना} \SA{देशान्तरस्य} \SA{कृतिः} \mbox{\SA{॥}~\SA{३६}~\SA{॥}}}{The circumference of the Earth is 5,000. Multiply it by the degrees of the difference between the geographical latitude on the prime meridian and your own geographical latitude, and divide by the degrees in a revolution. Subtract the square of that result from the square of the distance between the two places.}
\NotesBegin
\NoteItem{Sea}{TERM}{khakhakhaśarāḥ (\emph{5,000})}{Bhūtasaṃkhyā read right-to-left: sky, sky, sky, arrows (0, 0, 0, 5) = 5,000 (in yojanas).}
\NoteItem{Sea}{TERM}{deśāntarasya (\emph{of the distance between the two places})}{Here deśāntara has its literal sense of the straight-line road distance in yojanas between your place and a known place on the prime meridian, rather than the east-west difference of longitude.}
\NoteItem{Ink}{MATH}{phalakṛtihīnā deśāntarasya kṛtiḥ (\emph{Subtract the square of that result from the square of the distance between the two places})}{Flat right-triangle approximation on the Earth's surface: east-west distance squared equals road distance squared minus north-south distance squared, with 360 degrees in a revolution left unstated.}
\NotesEnd
\VerseBi{1.37}{\SA{शेषपदगुणा} \SA{भुक्तिर्भूपरिधिहृता} \SA{कलादिलब्धमृणम्} \SA{।}\\
\SA{उज्जयिनीयाम्योत्तररेखायाः} \SA{प्राग्धनं} \SA{पश्चात्} \mbox{\SA{॥}~\SA{३७}~\SA{॥}}}{Multiply the daily motion by the square root of the remainder and divide by the circumference of the Earth. The quotient, in minutes and smaller parts, is negative east of the north-south prime meridian of Ujjayinī and positive west of it.}
\NotesBegin
\NoteItem{Sea}{TERM}{ṛṇam, dhanam (\emph{negative, positive})}{Literally ṛṇa (debt) and dhana (wealth).}
\NoteItem{Ink}{MATH}{bhūparidhihṛtā (\emph{divide by the circumference of the Earth})}{Unstated condition: away from the equator, dividing by the corrected local circle of latitude (5,000 times the cosine of the latitude) is needed rather than the equatorial circumference 5,000.}
\NotesEnd
\VerseBi{1.38}{\SA{मध्यग्रहे} \SA{स्फुटे} \SA{वा} \SA{भूपरिधिहृतात्} \SA{पदात्} \SA{गुणात्} \SA{षष्ट्या} \SA{।}\\
\SA{लब्धं} \SA{घटिकाद्यथवा} \SA{कर्म} \SA{तिथावृणधनं} \SA{ग्रहवत्} \mbox{\SA{॥}~\SA{३८}~\SA{॥}}}{Apply that to the mean or the true planet. Or else multiply that square root by 60 and divide by the circumference of the Earth to get a quotient in ghaṭikās and smaller parts. Apply that correction to the lunar day as negative or positive, just like a planet.}
\NotesBegin
\NoteItem{Ink}{MATH}{karma tithāv ṛṇadhanaṃ grahavat (\emph{Apply that correction to the lunar day as negative or positive, just like a planet})}{Unstated condition: this sign (negative east, positive west) applies to the elapsed part of the lunar day at sunrise, whereas for the remaining time until the lunar day ends, the sign is reversed.}
\NotesEnd
\VerseBi{1.39}{\SA{कल्पगताब्दा} \SA{गुणिता} \SA{रूपाष्टजिनै२४८१र्नवाग्निसप्तनगैः} \SA{७७३९} \SA{।}\\
\SA{खखरसनवभि९६००र्भक्ता} \SA{दिनावमान्यंशकाः} \SA{शेषाः} \mbox{\SA{॥}~\SA{३९}~\SA{॥}}}{Multiply the elapsed years of the kalpa by 2,481 and by 7,739, and divide each product by 9,600. The quotients are days and omitted lunar days, and the remainders are their parts.}
\NotesBegin
\NoteItem{Sea}{TERM}{rūpāṣṭajinaiḥ, navāgnisaptanagaiḥ, khakharasanavabhiḥ (\emph{2,481, 7,739, 9,600})}{Bhūtasaṃkhyā read right-to-left: unit-eight-Jinas (1, 8, 24 = 2,481), nine-fires-seven-mountains (9, 3, 7, 7 = 7,739), and sky-sky-tastes-nine (0, 0, 6, 9 = 9,600).}
\NoteItem{Ink}{MATH}{kalpagatābdā guṇitā ... bhaktā (\emph{Multiply the elapsed years of the kalpa by 2,481 and by 7,739, and divide each product by 9,600})}{From Brahmagupta's kalpa (4,320,000,000 years, 1,\allowbreak 577,\allowbreak 916,\allowbreak 450,\allowbreak 000 civil days, 25,082,550,000 omitted lunar days), one solar year equals exactly 365 + \(\tfrac{2{,}481}{9{,}600}\) civil days and 5 + \(\tfrac{7{,}739}{9{,}600}\) omitted lunar days.}
\NotesEnd
\VerseBi{1.40}{\SA{तद्दिग्गुणाब्दयोगा} \SA{अधिमासास्त्रिंशता} \SA{हृता} \SA{लब्धम्} \SA{।}\\
\SA{शेषास्तिथयः} \SA{शुद्धिर्दिनानि} \SA{विकलं} \SA{दिनांशेभ्यः} \mbox{\SA{॥}~\SA{४०}~\SA{॥}}}{Add those days and omitted lunar days to 10 times the elapsed years, and divide by 30. The quotient is the intercalary months, and the remainder is lunar days. That remainder gives the days of the śuddhi, and its fractional part comes from the day-parts.}
\NotesBegin
\NoteItem{Sea}{TERM}{dig (\emph{10})}{Bhūtasaṃkhyā: diś (the 10 directions) = 10.}
\NoteItem{Sea}{TERM}{śuddhiḥ (\emph{śuddhi})}{Literally ``the subtraction'': the elapsed lunar days from the bright half of Caitra to the start of the solar year (entry into Aries), subtracted in 1.42 to shift from the lunar to the solar year.}
\NoteItem{Sea}{TERM}{vikalaṃ dināṃśebhyaḥ (\emph{its fractional part comes from the day-parts})}{vikalam (fractional part, i.e., sexagesimal parts of a day down to vighaṭikās) computed from the day-parts remainder (out of 9,600) in 1.39.}
\NoteItem{Ink}{MATH}{śuddhir dināni vikalaṃ dināṃśebhyaḥ (\emph{gives the days of the śuddhi, and its fractional part comes from the day-parts})}{Adding the day-parts fraction r\_d/9,600 to the integer śuddhi (which is subtracted in 1.42) shifts the origin of the day count forward from sunrise to exact entry into Aries, making the fractional day count and planetary rules in 1.42-1.49 exact. Read from the page image (pp. 22-23): Dvivedin arrives at the same value T\_0 + r\_d/9,600 by including (r\_d + r\_a)/9,600 in the remainder lunar days and reading vikalam as minus r\_a/9,600.}
\NotesEnd
\VerseBi{1.41}{\SA{कल्पगताब्ददिनयुतेः} \SA{सूर्याद्योऽब्दाधिपोऽब्दभगणवधः} \SA{।}\\
\SA{कल्पाब्दहृतो} \SA{भगणादिमध्यमाः} \SA{सूर्यभगणान्ते} \mbox{\SA{॥}~\SA{४१}~\SA{॥}}}{From the sum of the elapsed years of the kalpa and those days, counted from the Sun, you get the lord of the year. Multiply the elapsed years by a planet's revolutions and divide by the years in a kalpa. The quotient, in revolutions and smaller parts, gives the mean planets at the end of the solar revolution.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{सूर्याद्योऽब्दाधिपो} (\emph{counted from the Sun, you get the lord of the year})}{The seven weekday and year lords are Sun through Saturn (Sunday through Saturday), counted here from the Sun (Sunday), the weekday when the kalpa began.}
\NoteItem{Ink}{MATH}{\SA{कल्पगताब्ददिनयुतेः} (\emph{From the sum of the elapsed years of the kalpa and those days})}{Unstated step: divide by 7 and take the remainder (since 365 = 1 mod 7), with remainder 0 corresponding to Sunday. The 1497 MS and 1966 edition read ablative -yuteḥ (``from the sum of''), whereas the 1902 print had -yutaḥ.}
\NotesEnd
\VerseBi{1.42}{\SA{चैत्रसिताद्यास्तिथयः} \SA{शुद्धिविहीनाः} \SA{पृथक्} \SA{गुणा} \SA{रुद्रैः} \SA{।}\\
\SA{अवमांशेभ्यो} \SA{यमनवरसगुणितेभ्यो} \SA{विभक्तेभ्यः} \mbox{\SA{॥}~\SA{४२}~\SA{॥}}}{Subtract the śuddhi from the lunar days counted from the bright half of Caitra, set the result down in two places, and multiply one copy by 11. Multiply the omitted-lunar-day parts by 692 and divide them}
\NotesBegin
\NoteItem{Sea}{TERM}{rudraiḥ, yamanavarasa (\emph{11, 692})}{Bhūtasaṃkhyā: Rudras = 11, and twins-nine-tastes (2, 9, 6) = 692.}
\NotesEnd
\VerseBi{1.43}{\SA{स्वच्छेदेन} \SA{फलयुता} \SA{हृतास्त्रिखागैः} \SA{७०३} \SA{फलावमविहीनाः} \SA{।}\\
\SA{रविमेषादिद्युगणो} \SA{मुनिहृत्} \SA{शेषोऽब्दपत्यादिः} \mbox{\SA{॥}~\SA{४३}~\SA{॥}}}{by their own denominator. Add that result to the product, divide by 703, and subtract that quotient of omitted lunar days from the lunar days set aside. That gives the number of days elapsed from the Sun's entry into Aries, and its remainder when divided by 7 gives the weekday counted from the lord of the year.}
\NotesBegin
\NoteItem{Sea}{TERM}{trikhāgaiḥ, muni (\emph{703, 7})}{Bhūtasaṃkhyā: three-sky-mountains (3, 0, 7) = 703, and sages (muni, the seven sages) = 7.}
\NoteItem{Ink}{MATH}{svacchedena ... trikhāgaiḥ (\emph{by their own denominator ... divide by 703})}{The omitted-lunar-day parts have denominator 9,600, and \(\tfrac{11}{703}\) approximates the kalpa ratio of omitted lunar days to lunar days (\(\tfrac{55{,}739}{3{,}562{,}220}\) = 0.01564726 vs. \(\tfrac{11}{703}\) = 0.01564723), while 692 = 703 - 11 scales the remainder from 9,600 to 703.}
\NotesEnd
\VerseBi{1.44}{\SA{द्युगणात्सप्तत्यंशं} \SA{स्वनवार्कांशाधिकं} \SA{विशोध्यांशाः} \SA{।}\\
\SA{मध्याः} \SA{सूर्यबुधसिताः} \SA{शीघ्रोच्चं} \SA{कुजगुरुशनीनाम्} \mbox{\SA{॥}~\SA{४४}~\SA{॥}}}{Take a 70th of the number of days elapsed, increase that 70th by a 129th of itself, and subtract the sum from the number of days elapsed. The result, in degrees, gives the mean Sun, Mercury, and Venus, and the fast apogee of Mars, Jupiter, and Saturn.}
\NotesBegin
\NoteItem{Sea}{TERM}{navārka (\emph{129})}{Bhūtasaṃkhyā: nine-Suns (9, 12) = 129.}
\NotesEnd
\VerseBi{1.45}{\SA{त्रिगुणमवमावशेषं} \SA{विभजेद्गुणसप्तशशिभिराप्तांशैः} \SA{।}\\
\SA{पृथगधिकोऽर्को} \SA{रविगुणतिथ्यंशैः} \SA{संयुतश्चन्द्रः} \mbox{\SA{॥}~\SA{४५}~\SA{॥}}}{Multiply the remainder of the omitted lunar days by 3 and divide by 173. Set the Sun down separately, add that quotient in degrees to it, and add 12 times the lunar days in degrees. That gives the Moon.}
\NotesBegin
\NoteItem{Sea}{TERM}{guṇasaptaśaśibhiḥ, ravi (\emph{173, 12})}{Bhūtasaṃkhyā: qualities-seven-Moon (3, 7, 1) = 173, and Suns (ravi) = 12.}
\NoteItem{Ink}{MATH}{triguṇam avamāvaśeṣam ... raviguṇatithyaṃśaiḥ (\emph{Multiply the remainder of the omitted lunar days by 3 and divide by 173 ... 12 times the lunar days in degrees})}{Unstated condition: the lunar days multiplied by 12 are those elapsed from the bright half of Caitra (or the preceding new moon), not diminished by the śuddhi. Because \(\tfrac{12}{692}\) = \(\tfrac{3}{173}\), adding 3 times the remainder divided by 173 in degrees completes the Moon's elongation from the Sun.}
\NotesEnd
\VerseBi{1.46}{\SA{एकादशलिप्तांशा} \SA{भौमः} \SA{शरसप्तवसुभि८७५रिन्दुयमैः} \SA{२१} \SA{।}\\
\SA{कृतगुणितद्युगणांशाः} \SA{पञ्चरसैः} \SA{६५} \SA{षट्} \SA{बुधः} \SA{शीघ्रम्} \mbox{\SA{॥}~\SA{४६}~\SA{॥}}}{For Mars, multiply the number of days elapsed by 11, divide by 875 for minutes and by 21 for degrees, and add the two. For Mercury's fast apogee, multiply the number of days elapsed by 4 for degrees, and add 6 times the number of days elapsed divided by 65 in degrees.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{बुधः} \SA{शीघ्रम्} (\emph{Mercury's fast apogee})}{Stands for budhaśīghram (with visarga metri causa); the 1902 print had the misprint śāghram for śīghram.}
\NoteItem{Sea}{TERM}{\SA{शरसप्तवसुभि८७५रिन्दुयमैः} \SA{२१} ... \SA{कृत} ... \SA{पञ्चरसैः} \SA{६५} (\emph{875 ... 21 ... 4 ... 65})}{Bhūtasaṃkhyā: arrows-seven-Vasus (5, 7, 8) = 875, Moon-twins (1, 2) = 21, Kṛta = 4, and five-tastes (5, 6) = 65.}
\NotesEnd
\VerseBi{1.47}{\SA{द्युगणेषुवधो} \SA{लिप्ता} \SA{जीवः} \SA{कृतशरगुणैः} \SA{शरकलोनः} \SA{।}\\
\SA{भागकलाः} \SA{सितशीघ्रं} \SA{विषयैर्वसवो} \SA{द्विषष्ट्याष्टौ} \mbox{\SA{॥}~\SA{४७}~\SA{॥}}}{For Jupiter, multiply the number of days elapsed by 5 for minutes, and subtract that product divided by 354 in minutes. For Venus's fast apogee, multiply the number of days elapsed by 8, divide by 5 for degrees and by 62 for minutes, and add the two.}
\NotesBegin
\NoteItem{Sea}{TERM}{iṣu, kṛtaśaraguṇaiḥ, śara, viṣayaiḥ, vasavaḥ (\emph{5, 354, 5, 5, 8})}{Bhūtasaṃkhyā: arrows (iṣu, śara) = 5, Kṛta-arrows-qualities (4, 5, 3) = 354, sense-objects (viṣaya) = 5, and Vasus = 8.}
\NotesEnd
\VerseBi{1.48}{\SA{द्विगुणाः} \SA{कला} \SA{दिनगणस्तिथिरामैर्द्वे} \SA{कले} \SA{च} \SA{सूर्यसुतः} \SA{।}\\
\SA{नवभिर्भागः} \SA{सागरखशून्यवेदैश्च} \SA{चन्द्रोच्चम्} \mbox{\SA{॥}~\SA{४८}~\SA{॥}}}{For Saturn, double the number of days elapsed for minutes, and add that doubled amount divided by 315 in minutes. For the Moon's slow apogee, divide the number of days elapsed by 9 and by 4,004, and add the two quotients as degrees.}
\NotesBegin
\NoteItem{Sea}{TERM}{tithirāmaiḥ, sāgarakhaśūnyavedaiḥ (\emph{315, 4,004})}{Bhūtasaṃkhyā: lunar days-Rāmas (15, 3) = 315, and oceans-sky-zero-Vedas (4, 0, 0, 4) = 4,004.}
\NotesEnd
\VerseBi{1.49}{\SA{भागो} \SA{नन्दशशाङ्कैः} \SA{शशिशून्यस्वरयमैश्च} \SA{शशिपातः} \SA{।}\\
\SA{रविमण्डलान्तिकयुता} \SA{मध्या} \SA{भगणान्तगाः} \SA{शेषाः} \mbox{\SA{॥}~\SA{४९}~\SA{॥}}}{For the Moon's node, divide the number of days elapsed by 19 and by 2,701, and add the two quotients as degrees. Add these to their positions at the end of the solar revolution to get the mean planets. The rest stay at their positions at the end of the revolution.}
\NotesBegin
\NoteItem{Sea}{TERM}{nandaśaśāṅkaiḥ, śaśiśūnyasvarayamaiḥ (\emph{19, 2,701})}{Bhūtasaṃkhyā: Nandas-Moon (9, 1) = 19, and Moon-zero-notes-twins (1, 0, 7, 2) = 2,701.}
\NoteItem{Ink}{MATH}{śaśipātaḥ (\emph{the Moon's node})}{Unstated condition: this gives the node's retrograde motion, which is added to its retrograde position at the end of the solar revolution and subtracted from 360 degrees to get its longitude.}
\NoteItem{Ink}{MATH}{bhagaṇāntagāḥ śeṣāḥ (\emph{The rest stay at their positions at the end of the revolution})}{Read from the page image (p. 26): Dvivedin explains that śeṣāḥ means the remaining slow apogees and nodes (other than the Moon's), whose motions are so tiny (41 to 893 revolutions per kalpa) that on the desired day they are simply kept at their solar-year-end positions from 1.41.}
\NotesEnd
\VerseBi{1.50}{\SA{पादार्धविपाददिनै} \SA{रात्र्यर्धास्तमयदिनदलौदयिकाः} \SA{।}\\
\SA{ऊनीकृत्वा} \SA{तिथयो} \SA{देशान्तरनाडिकोनयुताः} \mbox{\SA{॥}~\SA{५०}~\SA{॥}}}{Diminish the lunar days by a quarter, a half, three-quarters, or a full day, and diminish or increase them by the nāḍikās of the difference of longitude. This gives the mean planets for midnight, sunset, midday, and sunrise.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ऊनीकृत्वा} (\emph{Diminish})}{The 1497 MS and 1966 edition read ūnīkṛtvā (confirmed by Pṛthūdaka's gloss ūnīkṛtya), restoring the grammar where the 1902 print had ūnāḥ kṛtvā.}
\NoteItem{Ink}{MATH}{\SA{पादार्धविपाददिनै} ... \SA{देशान्तरनाडिकोनयुताः} (\emph{Diminish the lunar days by a quarter, a half, three-quarters, or a full day, and diminish or increase them by the nāḍikās of the difference of longitude})}{Read from the page image (p. 26): Pṛthūdaka and Dvivedin match all four intervals to the four times in order, subtracting \(\tfrac{1}{4}\), \(\tfrac{1}{2}\), \(\tfrac{3}{4}\), or 1 full day from the sunrise lunar days to reach the preceding midnight, sunset, midday, or sunrise, and subtracting (east) or adding (west) the longitude nāḍikās for local time. Because 1.45 moves the Moon by 12 + \(\tfrac{33}{173}\) = 12.19075 degrees per civil day, shifting the lunar days by civil-day fractions in 1.42-1.45 shifts all planets accurately.}
\NotesEnd
\VerseBi{1.51}{\SA{कलिगतशुद्धिः} \SA{प्राग्वत्} \SA{शुक्राद्योऽब्दाधिपोऽब्दभगणवधात्} \SA{।}\\
\SA{क्षितिजस्य} \SA{खत्रयाष्टर}- \SA{ससप्तवसुखाग्निवेदयुतात्} \SA{४३०८७६८०००} \mbox{\SA{॥}~\SA{५१}~\SA{॥}}}{The śuddhi for the elapsed years of the Kali yuga is found as before, and the lord of the year is counted from Venus. Multiply the elapsed years by the revolutions of Mars and add 4,308,768,000.}
\NotesBegin
\NoteItem{Sea}{TERM}{śukrādyo 'bdādhipaḥ (\emph{the lord of the year is counted from Venus})}{Venus (śukra) is the lord of Friday, the weekday on which the Kali yuga began.}
\NoteItem{Sea}{TERM}{khatrayāṣṭarasasaptavasukhāgniveda (\emph{4,308,768,000})}{Bhūtasaṃkhyā: three skies, eight, tastes, seven, Vasus, sky, fires, Vedas (0, 0, 0, 8, 6, 7, 8, 0, 3, 4) = 4,308,768,000.}
\NotesEnd
\VerseBi{1.52}{\SA{बुधशीघ्रस्य} \SA{खखाम्बर}- \SA{रसनन्दाष्टाष्टवसुयमोदधिभिः} \SA{४२८८८९६०००} \SA{।}\\
\SA{खचतुष्टययमशरगुण}- \SA{शशित्रिवेदैः} \SA{४३१३५२००००} \SA{सुरेन्द्रगुरोः} \mbox{\SA{॥}~\SA{५२}~\SA{॥}}}{Add 4,288,896,000 for Mercury's fast apogee, and 4,313,520,000 for Jupiter.}
\NotesBegin
\NoteItem{Sea}{TERM}{surendraguroḥ (\emph{Jupiter})}{Literally ``the teacher of the lord of the shining ones'' (Bṛhaspati, teacher of Indra, containing sura).}
\NoteItem{Sea}{TERM}{khakhāmbararasanandāṣṭāṣṭavasuyamodadhibhiḥ, khacatuṣṭayayamaśaraguṇaśaśitrivedaiḥ (\emph{4,288,896,000, 4,313,520,000})}{Bhūtasaṃkhyā: sky-sky-sky-tastes-Nandas-8-8-Vasus-twins-oceans = 4,288,896,000, and four skies-twins-arrows-qualities-Moon-3-Vedas = 4,313,520,000.}
\NotesEnd
\VerseBi{1.53}{\SA{भार्गवशीघ्रस्याम्बर}- \SA{खखाष्टवेदाब्धिवेदखाग्निकृतैः} \SA{४३०४४४८०००} \SA{।}\\
\SA{भास्करसुतस्य} \SA{खत्रय}- \SA{रविगुणशरखदहनसमुद्रैः} \SA{४३०५३१२०००} \mbox{\SA{॥}~\SA{५३}~\SA{॥}}}{Add 4,304,448,000 for Venus's fast apogee, and 4,305,312,000 for Saturn.}
\NotesBegin
\NoteItem{Sea}{TERM}{ambarakhakhāṣṭavedābdhivedakhāgnikṛtaiḥ, khatrayaraviguṇaśarakhadahanasamudraiḥ (\emph{4,304,448,000, 4,305,312,000})}{Bhūtasaṃkhyā: sky-sky-sky-8-Vedas-oceans-Vedas-sky-fires-Kṛta = 4,304,448,000, and three skies-Suns-qualities-arrows-sky-fires-oceans (0, 0, 0, 12, 3, 5, 0, 3, 4) = 4,305,312,000.}
\NotesEnd
\VerseBi{1.54}{\SA{शून्यचतुष्टयपक्षे}- \SA{न्दुरामगुणनवभि} \SA{९३३१२००००} \SA{रर्कमन्दस्य} \SA{।}\\
\SA{इन्दोः} \SA{खत्रययमशर}- \SA{नवपञ्चव्योमशरचन्द्रैः} \SA{१५०५९५२०००} \mbox{\SA{॥}~\SA{५४}~\SA{॥}}}{Add 933,120,000 for the Sun's slow apogee, and 1,505,952,000 for the Moon's slow apogee.}
\NotesBegin
\NoteItem{Sea}{TERM}{śūnyacatuṣṭayapakṣendurāmaguṇanavabhiḥ, khatrayayamaśaranavapañcavyomaśaracandraiḥ (\emph{933,120,000, 1,505,952,000})}{Bhūtasaṃkhyā: four zeros-wings-Moon-Rāmas-qualities-nine = 933,120,000, and three skies-twins-arrows-9-5-space-arrows-Moon = 1,505,952,000.}
\NoteItem{Ink}{MATH}{indoḥ (\emph{for the Moon's slow apogee})}{mandasya (slow apogee) carries over from arkamandasya. The additive 1,505,952,000 equals (1,972,944,000 x 488,105,858) mod 4,320,000,000, the Kali yuga epoch remainder for the Moon's slow apogee.}
\NotesEnd
\VerseBi{1.55}{\SA{खत्रययमनवपञ्चा}- \SA{ष्टरामधृतिभिः} \SA{१८३८५९२०००} \SA{शशाङ्कपातस्य} \SA{।}\\
\SA{कल्पगतभगणघातात्} \SA{कुजादिमन्दोच्चपातानाम्} \mbox{\SA{॥}~\SA{५५}~\SA{॥}}}{Add 1,838,592,000 for the Moon's node. For the slow apogees and nodes of Mars and the rest, multiply the elapsed years of the kalpa by their revolutions.}
\NotesBegin
\NoteItem{Sea}{TERM}{khatrayayamanavapañcāṣṭarāmadhṛtibhiḥ (\emph{1,838,592,000})}{Bhūtasaṃkhyā: three skies-twins-9-5-8-Rāmas-dhṛti meter (18) = 1,838,592,000.}
\NotesEnd
\VerseBi{1.56}{\SA{भगणादि} \SA{कल्पवर्षैर्लब्धं} \SA{रविमण्डलान्तिका} \SA{मध्याः} \SA{।}\\
\SA{मेषादिद्युगणफलाधिका} \SA{भवन्तीष्टदिनमध्याः} \mbox{\SA{॥}~\SA{५६}~\SA{॥}}}{Divide each by the years in a kalpa. The quotients, in revolutions and smaller parts, are the mean planets at the end of the solar revolution. Increase them by the results for the number of days elapsed from Aries, and they become the mean planets for the desired day.}
\VerseBi{1.57}{\SA{शुद्धीशवधे} \SA{शुद्धेऽवमशेषात्} \SA{सावनद्युगणशुद्धिः} \SA{।}\\
\SA{व्येकावमं} \SA{गृहीत्वा} \SA{गुणखमुनियुतान्न} \SA{शुद्धिश्चेत्} \mbox{\SA{॥}~\SA{५७}~\SA{॥}}}{When you can subtract 11 times the śuddhi from the remainder of the omitted lunar days, you have the civil-day śuddhi. If it cannot be subtracted, take one less omitted lunar day and subtract it from that remainder increased by 703.}
\NotesBegin
\NoteItem{Sea}{TERM}{īśa, guṇakhamuni (\emph{11, 703})}{Bhūtasaṃkhyā: īśa (Śiva, the 11 Rudras) = 11, and qualities-sky-sages (3, 0, 7) = 703.}
\NoteItem{Ink}{MATH}{vyekāvamaṃ gṛhītvā guṇakhamuniyutān na śuddhiś cet (\emph{take one less omitted lunar day and subtract it from that remainder increased by 703})}{Read from the page image (p. 28): the remainder here is the scaled omitted-lunar-day remainder 692 * r\_a / 9,600 out of 703 from 1.42-1.43. Subtracting 11 times the śuddhi gives the Caitra śukla 1 omitted-lunar-day remainder, while the civil-day śuddhi stays unchanged; when 11 times the śuddhi exceeds it, one omitted lunar day fell between Caitra śukla 1 and entry into Aries, so borrowing 1 omitted lunar day adds 703 to the remainder and reduces the civil-day śuddhi by 1 (the 1902 print reads sāvanadyugaṇasiddhiḥ; our text follows the MS/1966 reading śuddhiḥ).}
\NotesEnd
\VerseBi{1.58}{\SA{चैत्रसिताद्योऽब्दपतिः} \SA{शुद्ध्यूनाया} \SA{दिनाब्दरूपयुतेः} \SA{।}\\
\SA{तद्द्युगणाद्दिनवारः} \SA{शुद्ध्यूना} \SA{मध्यमाः} \SA{प्राग्वत्} \mbox{\SA{॥}~\SA{५८}~\SA{॥}}}{Subtract that śuddhi from the sum of the days, the elapsed years, and 1 to get the lord of the year from the bright half of Caitra. The weekday comes from the number of days elapsed from that point, and the mean planets, diminished by the śuddhi, follow as before.}
\NotesBegin
\NoteItem{Sea}{TERM}{rūpa (\emph{1})}{rūpa = unit (1).}
\NoteItem{Ink}{MATH}{śuddhyūnāyā dinābdarūpayuteḥ ... śuddhyūnā madhyamāḥ (\emph{Subtract that śuddhi from the sum of the days, the elapsed years, and 1 ... the mean planets, diminished by the śuddhi})}{Read from the page image (p. 29): Dvivedin explains that adding 1 (rūpa) offsets the borrow of 1 whole day when subtracting the fractional part (r\_d/9,600) of the civil-day śuddhi, keeping the integer day count exact before dividing by 7 (with the same 0-based weekday counting as in 1.41: 0 = Sunday from the kalpa, 0 = Friday from the Kali yuga; when r\_d = 0, no borrow occurs). Subtract each planet's motion during the civil-day śuddhi from its solar-year-end position to shift the epoch to Caitra śukla 1.}
\NotesEnd
\VerseBi{1.59}{\SA{खखखार्क१२०००हृताब्देभ्यो} \SA{गतगम्याल्पाः} \SA{खशून्ययमल२००हृताः} \SA{।}\\
\SA{लब्धं} \SA{त्रि३सायक५हतं} \SA{कलाभिरूनौ} \SA{सदार्केन्दू} \mbox{\SA{॥}~\SA{५९}~\SA{॥}}}{Divide the elapsed years by 12,000, take whichever is smaller of the elapsed remainder and the years still to come, and divide it by 200. Always diminish the Sun by 3 times that quotient in minutes and the Moon by 5 times it.}
\NotesBegin
\NoteItem{Sea}{TERM}{khakhakhārka, khaśūnyayamala, sāyaka (\emph{12,000, 200, 5})}{Bhūtasaṃkhyā: sky-sky-sky-Suns (0, 0, 0, 12) = 12,000, sky-zero-pair (0, 0, 2) = 200, and arrows (sāyaka) = 5.}
\NoteItem{Ink}{MATH}{khakhakhārkahṛtābdebhyo gatagamyālpāḥ (\emph{Divide the elapsed years by 12,000, take whichever is smaller of the elapsed remainder and the years still to come})}{Read from the page image (p. 30): Dvivedin confirms that gata is the remainder r mod 12,000 and gamya is 12,000 - r. Taking min(r, 12,000 - r) creates a symmetric triangle wave that acts like a linear correction (1 minute per 200 years = 1 revolution per 4,320,000 years) while vanishing at every multiple of 12,000 years, preserving all kalpa and yuga conjunctions (since 1,972,944,000 and 4,320,000,000 are divisible by 12,000).}
\NotesEnd
\VerseBi{1.60}{\SA{शशिवत्} \SA{जीवे} \SA{द्वि२हतं} \SA{चन्द्रोच्चे} \SA{तिथि१५हतं} \SA{तु} \SA{सितशीघ्रे} \SA{।}\\
\SA{द्वीषु५२हतं} \SA{च} \SA{बुधोच्चे} \SA{द्वि२कु१वेदैः४} \SA{पातकुजशनिषु} \mbox{\SA{॥}~\SA{६०}~\SA{॥}}}{Apply the same correction as for the Moon to Jupiter, 2 times the quotient to the Moon's slow apogee, 15 times to Venus's fast apogee, 52 times to Mercury's fast apogee, and 2, 1, and 4 times to the Moon's node, Mars, and Saturn.}
\NotesBegin
\NoteItem{Sea}{TERM}{tithi, dvīṣu, ku, vedaiḥ, budhocce (\emph{15, 52, 1, 4, Mercury's fast apogee})}{Bhūtasaṃkhyā: lunar days in a half month (tithi) = 15, two-arrows (dvīṣu, 2 and 5) = 52, Earth (ku) = 1, and Vedas = 4. Here budhocca (literally Mercury's apogee) means Mercury's fast apogee (budhaśīghrocca).}
\NoteItem{Ochre}{DOUBT}{śaśivat jīve ... pāta-kuja-śaniṣu (\emph{Apply the same correction as for the Moon to Jupiter ...})}{Read from the page image (p. 30): verse 1.60 states no sign of its own; Dvivedin explicitly glosses śaśivat jīve as negative (ṛṇam) and calls the rest clear, confirming grammatical carryover of ūnau (diminished) from 1.59 while comparing the rule to Bhāskara II's khābhrakhārkahṛtāḥ bīja (and emending unmetrical dvikuvedahataṃ ca of the 1902 print to dvikuvedaiḥ, adopted in our text). Astronomically, however, subtracting 52, 2, 1, and 4 minutes per 200 years from Mercury's fast apogee, the Moon's slow apogee, Mars, and Saturn moves them further from true sidereal motion.}
\NotesEnd
\VerseBi{1.61}{\SA{अकृतार्यभटः} \SA{शीघ्रगमिन्दूच्चं} \SA{पातमल्पगं} \SA{स्वगतेः} \SA{।}\\
\SA{तिथ्यन्तग्रहणानां} \SA{घुणाक्षरं} \SA{तस्य} \SA{संवादः} \mbox{\SA{॥}~\SA{६१}~\SA{॥}}}{Āryabhaṭa made the Moon's slow apogee move faster and its node move slower than their true motions. His agreement on the ends of lunar days and on eclipses is like a letter bored by a woodworm.}
\NotesBegin
\NoteItem{Sea}{TERM}{ghuṇākṣaram (\emph{like a letter bored by a woodworm})}{ghuṇākṣara (literally ``woodworm-letter''), the Sanskrit proverb for a pure fluke, like a woodworm's tunnel happening to take the shape of a written letter.}
\NoteItem{Ink}{MATH}{śīghragam indūccaṃ pātam alpagam (\emph{the Moon's slow apogee move faster and its node move slower})}{Confirmed against Āryabhaṭa's revolutions per 4,320,000 years: 488,219 vs. Brahmagupta's 488,105.858 (true about 488,122.5) for the slow apogee, and 232,226 vs. Brahmagupta's 232,311.168 (true about 232,268.0) for the node.}
\NotesEnd
\VerseBi{1.62}{\SA{मध्यगतिज्ञं} \SA{वीक्ष्य} \SA{श्रीषेणार्यभटविष्णुचन्द्रज्ञाः} \SA{।}\\
\SA{सदसि} \SA{न} \SA{भवन्त्यभिमुखाः} \SA{सिंहं} \SA{दृष्ट्वा} \SA{यथा} \SA{हरिणाः} \mbox{\SA{॥}~\SA{६२}~\SA{॥}}}{When those who know Śrīṣeṇa, Āryabhaṭa, and Viṣṇucandra see someone who knows the mean motions, they do not face him in an assembly, just as deer do not when they see a lion.}
\VerseBi{1.63}{\SA{युगभगणमान}\allowbreak{}\SA{याताहर्गणदि}\allowbreak{}\SA{नवारमध्यमाद्येषु} \SA{।}\\
\SA{मध्यमगतिस्त्रिषष्ट्यार्याणां} \SA{प्रथमः} \SA{कृतोऽध्यायः} \mbox{\SA{॥}~\SA{६३}~\SA{॥}}}{The first chapter, Mean Motions, is composed in 63 āryā verses on yugas, revolutions, measures, elapsed time, the number of days elapsed, weekdays, mean planets, and the rest.}
\BGChapter{2}{CHAPTER 2}{\SA{स्फुटगति}}{Sphuṭagati}{True Motions}{The 24-entry Sine and Versed Sine tables, epicycle corrections for true planetary positions and daily motions, retrograde stations, and asterisms, lunar days, and half lunar days.}{Ch. 2 · True Motions}
\VerseBi{2.1}{\SA{यस्मान्न} \SA{मध्यतुल्यः} \SA{प्रतिदिवसं} \SA{दृश्यते} \SA{ग्रहो} \SA{भगणे} \SA{।}\\
\SA{तस्माद्दृक्तुल्यकरं} \SA{वक्ष्ये} \SA{मध्यस्फुटीकरणम्} \mbox{\SA{॥}~\SA{१}~\SA{॥}}}{Because we do not see a planet at its mean place in the circle of stars from day to day, I will explain how to make a mean planet true so that it matches what we see.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{भगणे} (bhagaṇe) (\emph{in the circle of stars})}{Literally the host or circle of asterisms (the zodiac of 360 degrees), also used for a full revolution.}
\NotesEnd
\VerseBi{2.2}{\SA{अर्धज्या} \SA{मनुयमला} \SA{मुनियमवेदा} \SA{वसुज्वलनषट्काः} \SA{।}\\
\SA{रसकृतवसवः} \SA{शशिपञ्चखेन्दवश्चन्द्रशरसूर्याः} \mbox{\SA{॥}~\SA{२}~\SA{॥}}}{The Sines are 214, 427, 638, 846, 1,051, 1,251,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अर्धज्या} (ardhajyā) (\emph{Sines})}{Literally ``half-chord,'' the standard term for Sine (R sin θ for Radius R = 3,270).}
\NoteItem{Sea}{TERM}{\SA{मनु}, \SA{यमल}, \SA{मुनि}, \SA{वेद}, \SA{वसु}, \SA{ज्वलन}, \SA{रस}, \SA{कृत}, \SA{ख}, \SA{शर}, \SA{सूर्य} (manu, yamala, muni, veda, vasu, jvalana, rasa, kṛta, kha, śara, sūrya) (\emph{214, 427, 638, 846, 1,051, 1,251})}{Bhūtasaṃkhyā number pictures read right to left: Manus = 14, twins = 2, sages = 7, Vedas = 4, Vasus = 8, fires = 3, tastes = 6, Kṛta throw = 4, sky = 0, arrows = 5, Suns = 12. All 24 Sines in 2.02-2.05 equal round(3,270 * sin(k * 3.75°)).}
\NotesEnd
\VerseBi{2.3}{\SA{षडुदधिमनवो} \SA{भूताग्निरसशशाङ्का} \SA{मुनीन्दुवसुचन्द्राः} \SA{।}\\
\SA{इन्दुनवनन्दचन्द्रा} \SA{रसतिथियमला} \SA{रवित्रियमाः} \mbox{\SA{॥}~\SA{३}~\SA{॥}}}{1,446, 1,635, 1,817, 1,991, 2,156, 2,312,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{उदधि}, \SA{भूत}, \SA{नन्द}, \SA{तिथि}, \SA{रवि} (udadhi, bhūta, nanda, tithi, ravi) (\emph{1,446, 1,635, 1,817, 1,991, 2,156, 2,312})}{Bhūtasaṃkhyā number pictures: oceans = 4, elements = 5, Nandas = 9, lunar days in a half-month = 15, Suns = 12.}
\NotesEnd
\VerseBi{2.4}{\SA{छिद्रेषुजिनाः} \SA{कृतनवपञ्चयमा} \SA{नन्दचन्द्रमुनिपक्षाः} \SA{।}\\
\SA{दन्ताष्टयमा} \SA{गुणरामनवयमाः} \SA{शशियमखरामाः} \mbox{\SA{॥}~\SA{४}~\SA{॥}}}{2,459, 2,594, 2,719, 2,832, 2,933, 3,021,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{छिद्र}, \SA{जिन}, \SA{दन्त}, \SA{गुण}, \SA{राम}, \SA{पक्ष} (chidra, jina, danta, guṇa, rāma, pakṣa) (\emph{2,459, 2,594, 2,719, 2,832, 2,933, 3,021})}{Bhūtasaṃkhyā number pictures: body openings = 9, Jinas = 24, teeth = 32, qualities = 3, Rāmas = 3, wings or half-months = 2.}
\NotesEnd
\VerseBi{2.5}{\SA{ऋतुनवखगुणा} \SA{नवशरचन्द्रगुणाः} \SA{सप्तशून्ययमदहनाः} \SA{।}\\
\SA{द्विजिनगुणास्त्रिरसरदाः} \SA{खसप्तयमवह्नयो} \SA{व्यस्ताः} \mbox{\SA{॥}~\SA{५}~\SA{॥}}}{3,096, 3,159, 3,207, 3,242, 3,263, and 3,270. The Versed Sines are:}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ऋतु}, \SA{रद}, \SA{व्यस्ताः} (ṛtu, rada, vyastāḥ) (\emph{3,096 ... 3,270; Versed Sines})}{Bhūtasaṃkhyā pictures: seasons = 6, teeth = 32. Vyastāḥ literally means ``reversed,'' introducing the 24 Versed Sines (R - Cos θ) in 2.06-2.09.}
\NotesEnd
\VerseBi{2.6}{\SA{मुनयोऽष्टयमास्त्रिरसा} \SA{रुद्रशशाङ्काः} \SA{समुद्रमुनिचन्द्राः} \SA{।}\\
\SA{नववेदयमा} \SA{मुनिगुणहुताशना} \SA{वसुगुणसमुद्राः} \mbox{\SA{॥}~\SA{६}~\SA{॥}}}{7, 28, 63, 111, 174, 249, 337, 438,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{रुद्र}, \SA{हुताशन} (rudra, hutāśana) (\emph{111, 337})}{Bhūtasaṃkhyā pictures: Rudras = 11, fire (``oblation-eater'') = 3. All 24 Versed Sines in 2.06-2.09 equal 3,270 minus the complementary tabular Sine.}
\NotesEnd
\VerseBi{2.7}{\SA{रूपेन्द्रियेषवो} \SA{रसनगर्तवश्चन्द्रशीतकरवसवः} \SA{।}\\
\SA{वसुशरनन्दाः} \SA{सागररुद्रशशाङ्का} \SA{नवागार्काः} \mbox{\SA{॥}~\SA{७}~\SA{॥}}}{551, 676, 811, 958, 1,114, 1,279,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{रूप}, \SA{इन्द्रिय}, \SA{नग}, \SA{शीतकर}, \SA{अग} (rūpa, indriya, naga, śītakara, aga) (\emph{551, 676, 811, 958, 1,114, 1,279})}{Bhūtasaṃkhyā pictures: form/unit = 1, senses = 5, mountains (naga and aga, ``unmoving'') = 7, cool-rayed (Moon) = 1. Note navāgārkāḥ = nava(9) + aga(7) + arka(12) = 1,279, not nāga(8). The 1902 print had śaravasunandāḥ (985) and navāṅkārkāḥ (1,299) (read from the page image, p. 34), already corrected in the collated text to vasuśaranandāḥ (958) and navāgārkāḥ (1,279).}
\NotesEnd
\VerseBi{2.8}{\SA{त्रिविषयवेदशशाङ्काः} \SA{पञ्चत्रिरसेन्दवोऽब्धियमधृतयः} \SA{।}\\
\SA{अतिधृतिखयमा} \SA{नवशशियमपक्षाः} \SA{सागरद्विजिनाः} \mbox{\SA{॥}~\SA{८}~\SA{॥}}}{1,453, 1,635, 1,824, 2,019, 2,219, 2,424,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{विषय}, \SA{धृति}, \SA{अतिधृति} (viṣaya, dhṛti, atidhṛti) (\emph{1,453, 1,824, 2,019})}{Bhūtasaṃkhyā pictures: sense-objects = 5, dhṛti meter = 18, atidhṛti meter = 19.}
\NotesEnd
\VerseBi{2.9}{\SA{रदरसयमला} \SA{गुणवेदवसुयमाः} \SA{षट्कविषयशून्यगुणाः} \SA{।}\\
\SA{खमुनिरदा} \SA{व्यासार्धं} \SA{नवरदचन्द्रा} \SA{जिनांशज्या} \mbox{\SA{॥}~\SA{९}~\SA{॥}}}{2,632, 2,843, 3,056, and 3,270, which is the Radius. The Sine of 24 degrees is 1,329.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{जिनांशज्या} (jināṃśajyā) (\emph{Sine of 24 degrees})}{Jina = 24 (the twenty-four Jinas), so jināṃśa = 24 degrees, the obliquity of the ecliptic.}
\NoteItem{Ink}{MATH}{\SA{नवरदचन्द्रा} \SA{जिनांशज्या} (navaradacandrā jināṃśajyā) (\emph{The Sine of 24 degrees is 1,329})}{Linear interpolation in Brahmagupta's table (24° = 1,440' = 6 * 225' + 90') gives 1,251 + (1,446 - 1,251) * 90 / 225 = 1,329 exactly, whereas 3,270 * sin(24°) = 1,330.03.}
\NotesEnd
\VerseBi{2.10}{\SA{लिप्तास्तत्त्वयमहृता} \SA{लब्धज्या} \SA{ज्यान्तराहतात्} \SA{शेषात्} \SA{।}\\
\SA{तिथिकृतिहृतात्} \SA{फलयुता} \SA{लब्धज्या} \SA{ज्याग्रहणमेवम्} \mbox{\SA{॥}~\SA{१०}~\SA{॥}}}{Divide the minutes by 225 and take the tabular Sine for the quotient. Multiply the remainder by the Sine difference, divide by 225, and add that result to the tabular Sine. That gives the Sine you want. This is how you find a Sine.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{तत्त्वयम}, \SA{तिथिकृति} (tattvayama, tithikṛti) (\emph{225, 225})}{Tattvayama = 25 Sāṃkhya principles and 2 twins (225); tithikṛti = square of 15 lunar days (225). Each tabular step is 225 minutes (3°45').}
\NoteItem{Ink}{MATH}{\SA{ज्यान्तर}, \SA{लब्धज्या} (jyāntara, labdhajyā) (\emph{Sine difference, tabular Sine / Sine you want})}{Jyāntara is the forward difference Sine[q+1] - Sine[q] (with Sine[0] = 0). The first labdhajyā is the tabular Sine for quotient q; the second (metrically identical to labdhā jyā) is the resulting Sine.}
\NotesEnd
\VerseBi{2.11}{\SA{ज्यां} \SA{प्रोह्य} \SA{शेषगुणितास्तत्त्वयमा} \SA{ज्यान्तरोद्धृता} \SA{लब्धम्} \SA{।}\\
\SA{क्षेप्यं} \SA{विशुद्धजीवासंख्यातिथिकृतिवधे} \SA{चापम्} \mbox{\SA{॥}~\SA{११}~\SA{॥}}}{Subtract the tabular Sine, multiply 225 by the remainder, and divide by the Sine difference. Add the quotient to the product of 225 and the number of the subtracted Sine. That gives the arc.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{ज्यां} \SA{प्रोह्य} ... \SA{चापम्} (jyāṃ prohya ... cāpam) (\emph{Subtract the tabular Sine ... arc})}{You subtract the largest tabular Sine not exceeding the given Sine, divide by the difference to the next tabular Sine, and obtain the arc in minutes.}
\NotesEnd
\VerseBi{2.12}{\SA{मध्याद्विशोध्य} \SA{मन्दं} \SA{शीघ्रात्संशोध्य} \SA{मध्यमं} \SA{केन्द्रम्} \SA{।}\\
\SA{अयुजि} \SA{गतयेययोर्युजि} \SA{पदेऽन्यथा} \SA{बाहुकोटिज्ये} \mbox{\SA{॥}~\SA{१२}~\SA{॥}}}{Subtract the slow apogee from the mean planet to get the slow anomaly, and subtract the mean planet from the fast apogee to get the fast anomaly. In an odd quadrant, the Sines of the traversed part and the remaining part are the base Sine and the Cosine, and in an even quadrant the reverse.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{येय}, \SA{बाहुकोटिज्ये} (yeya, bāhukoṭijye) (\emph{remaining part, base Sine and the Cosine})}{Yeya is the gerundive of yā (``to go''), meaning the arc yet to be traversed in the 90-degree quadrant. Bāhukoṭijye literally means the base Sine and upright Sine (Cosine).}
\NotesEnd
\VerseBi{2.13}{\SA{त्रिज्याहृता} \SA{भुजज्या} \SA{युगयुक्परिधिद्वयान्तरगुणाप्त्या} \SA{।}\\
\SA{युग्मान्तपरिधिरधिको} \SA{हीने} \SA{हीनोऽधिके} \SA{स्पष्टः} \mbox{\SA{॥}~\SA{१३}~\SA{॥}}}{Divide the base Sine by the Radius and multiply by the difference between the two epicycles for the even and odd quadrants. Add this result to the epicycle at the end of an even quadrant when that epicycle is smaller, or subtract it when that epicycle is larger. That gives the true epicycle.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{युगयुक्} (yugayuk) (\emph{even and odd})}{Sandhi of yuk (``even,'' stem yuj) + ayuk (``odd''), giving yug-ayuk (``even and odd''), glossed by Sudhākara Dvivedī as yugmāntaujānta (``end of even and end of odd,'' read from the page image, p. 35), not a print slip.}
\NotesEnd
\VerseBi{2.14}{\SA{तद्गुणिते} \SA{ज्ये} \SA{भांशैर्हृते} \SA{फले} \SA{कोटिफलयुता} \SA{त्रिज्या} \SA{।}\\
\SA{आद्यन्तयोर्विहीना} \SA{पदयोर्द्वितृतीययोः} \SA{कोटिः} \mbox{\SA{॥}~\SA{१४}~\SA{॥}}}{Multiply the two Sines by that true epicycle and divide by 360 to get the base result and upright result. Add the upright result to the Radius in the first and last quadrants, and subtract it in the second and third quadrants. That gives the upright.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{भांशैः} (bhāṃśaiḥ) (\emph{360})}{Literally ``by the degrees of the circle of stars,'' i.e., 360 degrees.}
\NotesEnd
\VerseBi{2.15}{\SA{तद्भुजफलकृतियोगात्} \SA{मूलं} \SA{कर्णः} \SA{पदेष्वयुग्युक्षु} \SA{।}\\
\SA{स्वपरिधिगुणा} \SA{क्रमोत्क्रमजीवा} \SA{भांशैर्हृता} \SA{मन्दे} \mbox{\SA{॥}~\SA{१५}~\SA{॥}}}{The square root of the sum of the squares of that upright and the base result is the hypotenuse. In the odd and even quadrants, multiply the Sine and the Versed Sine respectively by the planet's own epicycle and divide by 360. In the slow anomaly,}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{पदेष्वयुग्युक्षु} \SA{स्वपरिधिगुणा} \SA{क्रमोत्क्रमजीवा} (padeṣv ayugyukṣu svaparidhiguṇā kramotkramajīvā) (\emph{In the odd and even quadrants, multiply the Sine and the Versed Sine respectively by the planet's own epicycle})}{Summing the signed quadrant contributions from 0° up to the anomaly K using the single true epicycle P from 2.13 (Sine in odd quadrants 1 and 3, Versed Sine in even quadrants 2 and 4, taking R for each completed quadrant) reproduces the signed base result identically and cancels to zero at 180° and 360°.}
\NotesEnd
\VerseBi{2.16}{\SA{क्षयधनधनक्षयास्तत्फलानि} \SA{शीघ्रेऽन्यथा} \SA{धनं} \SA{धनयोः} \SA{।}\\
\SA{ऋणमृणयोर्योगोऽ}\allowbreak{}\SA{न्तरमृणधन}\allowbreak{}\SA{योस्तुल्ययोः} \SA{शून्यम्} \mbox{\SA{॥}~\SA{१६}~\SA{॥}}}{those results are negative, positive, positive, and negative, and in the fast anomaly they are the opposite. The sum of two positives is positive, and the sum of two negatives is negative. For a negative and a positive, take their difference, and when they are equal, the sum is zero.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{क्षय}, \SA{धन}, \SA{ऋण}, \SA{शून्य} (kṣaya, dhana, ṛṇa, śūnya) (\emph{negative, positive, negative, zero})}{Literally loss (kṣaya), wealth (dhana), debt (ṛṇa), and empty space (śūnya).}
\NoteItem{Ink}{MATH}{\SA{धनं} \SA{धनयोः} ... \SA{शून्यम्} (dhanaṃ dhanayoḥ ... śūnyam) (\emph{The sum of two positives ... zero})}{Brahmagupta introduces his signed-addition rule (stated formally in 18.30) to combine the signed quadrant terms from 2.15.}
\NotesEnd
\VerseBi{2.17}{\SA{तच्चापं} \SA{मन्दफलं} \SA{फलयोगान्तरवशात्} \SA{धनमृणं} \SA{वा} \SA{।}\\
\SA{शीघ्रफलं} \SA{तद्गुणिताद्व्यासार्धात्} \SA{कर्णलब्धधनुः} \mbox{\SA{॥}~\SA{१७}~\SA{॥}}}{The arc of that result is the slow correction, positive or negative according to the sum or difference of the results. For the fast correction, multiply the Radius by that result, divide by the hypotenuse, and take the arc.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{तच्चापं} \SA{मन्दफलं} ... \SA{शीघ्रफलं} ... \SA{कर्णलब्धधनुः} (taccāpaṃ mandaphalaṃ ... śīghraphalaṃ ... karṇalabdhadhanuḥ) (\emph{arc of that result is the slow correction ... fast correction ... divide by the hypotenuse})}{Brahmagupta takes the arc of the base result directly for the slow correction (without dividing by the hypotenuse), but divides Radius times the base result by the hypotenuse before taking the arc for the fast correction.}
\NotesEnd
\VerseBi{2.18}{\SA{देशान्तरे} \SA{खमध्ये} \SA{भुजफलचापे} \SA{भुजान्तरे} \SA{च} \SA{कृते} \SA{।}\\
\SA{उन्मण्डलेऽर्कचन्द्रौ} \SA{स्पष्टौ} \SA{रविचरदले} \SA{क्षितिजे} \mbox{\SA{॥}~\SA{१८}~\SA{॥}}}{When you apply the correction for difference of longitude, the arc of the base result, and the base-difference correction, the Sun and Moon are true at the zenith and at the six o'clock circle. When you also apply half the Sun's ascensional difference, they are true at the horizon}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{खमध्ये} (khamadhye) (\emph{at the zenith})}{Printed clearly as khamadhye in the 1902 edition and glossed by Sudhākara Dvivedī as true midday on the meridian (read from the page image, p. 38), where as at the six o'clock circle no ascensional-difference correction is applied.}
\NoteItem{Sea}{TERM}{\SA{भुजान्तरे}, \SA{रविचरदले} (bhujāntare, ravicaradale) (\emph{base-difference correction, half the Sun's ascensional difference})}{Bhujāntara is the correction for the orbital part of the equation of time caused by the Sun's slow correction (defined in 2.29). Caradala (and carārdha in 2.19) is literally half the total day-length change (cara), i.e., the shift of sunrise or sunset.}
\NotesEnd
\VerseBi{2.19}{\SA{अर्कोदयास्तमययोर्विना} \SA{चरार्धेन} \SA{रात्रिदिनदलयोः} \SA{।}\\
\SA{न} \SA{स्फुटमार्यभटोक्तं} \SA{स्पष्टीकरणं} \SA{स्फुटोक्तिरतः} \mbox{\SA{॥}~\SA{१९}~\SA{॥}}}{at sunrise and sunset. Without half the ascensional difference, they are true at midnight and midday. The method of finding true positions taught by Āryabhaṭa is not exact. For that reason I will state the exact method.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{अर्कोदयास्तमययोर्विना} \SA{चरार्धेन} \SA{रात्रिदिनदलयोः} (arkodayāstamayayor vinā carārdhena rātridinadalayoḥ) (\emph{at sunrise and sunset. Without half the ascensional difference, they are true at midnight and midday.})}{Continues the true-position rule from 2.18 (so Sudhākara Dvivedī, read from the page image, pp. 38-39): midnight and midday occur simultaneously at one's own latitude and on the equator, so no ascensional-difference correction is applied there.}
\NotesEnd
\VerseBi{2.20}{\SA{सूर्यस्य} \SA{मनुद्वितयं} \SA{त्र्यंशोनं} \SA{दिनदले} \SA{नतस्य} \SA{प्राक्} \SA{।}\\
\SA{तिथिघटिकाभिस्त्र्यंशाधिकोनमूनाधिकं} \SA{पश्चात्} \mbox{\SA{॥}~\SA{२०}~\SA{॥}}}{For the Sun at midday, both epicycles are 14 degrees minus \(\tfrac{1}{3}\). When the Sun has an hour angle of 15 ghaṭikās east of midday, they are increased and decreased by \(\tfrac{1}{3}\) degree respectively, and west of midday they are decreased and increased by \(\tfrac{1}{3}\) degree.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{मनुद्वितयं}, \SA{तिथिघटिकाभिः} (manudvitayaṃ, tithighaṭikābhiḥ) (\emph{both epicycles are 14 degrees, 15 ghaṭikās})}{Manu = 14 (the 14 Manus); dvitaya = the pair of epicycles (for negative and positive corrections, per 2.21); tithi = 15 (lunar days in a half-month).}
\NoteItem{Ink}{MATH}{\SA{सूर्यस्य} \SA{मनुद्वितयं} \SA{त्र्यंशोनं} ... \SA{पश्चात्} (sūryasya manudvitayaṃ tryaṃśonaṃ ... paścāt) (\emph{For the Sun at midday ... decreased and increased by 1/3 degree})}{Brahmagupta's own hour-angle model for the Sun's epicycle: 13°40' at midday; at 15 ghaṭikās (90°) east of midday, 14° when the slow correction is negative and 13°20' when positive; west of midday, 13°20' when negative and 14° when positive.}
\NotesEnd
\VerseBi{2.21}{\SA{द्युदले} \SA{जिनलिप्तोनं} \SA{दशनद्वितयं} \SA{द्विशरकलोनं} \SA{प्राक्} \SA{।}\\
\SA{पश्चात्} \SA{युतोनमिन्दोः} \SA{सूर्य} \SA{इव} \SA{ऋणे} \SA{धने} \SA{परिधिः} \mbox{\SA{॥}~\SA{२१}~\SA{॥}}}{For the Moon at midday, both epicycles are 32 degrees minus 24 minutes. East of midday they are decreased by 52 minutes, and west of midday they are increased and decreased by 52 minutes. As with the Sun, these two epicycles apply when the correction is negative and when it is positive.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{जिन}, \SA{दशन}, \SA{द्विशर} (jina, daśana, dviśara) (\emph{24, 32, 52})}{Bhūtasaṃkhyā pictures: Jinas = 24, teeth = 32, 2 and 5 arrows = 52.}
\NoteItem{Ink}{MATH}{\SA{द्युदले} \SA{जिनलिप्तोनं} \SA{दशनद्वितयं} ... \SA{परिधिः} (dyudale jinaliptonaṃ daśanadvitayaṃ ... paridhiḥ) (\emph{For the Moon at midday ... negative and when it is positive})}{Brahmagupta's own hour-angle model for the Moon's epicycle: 31°36' at midday; at 15 ghaṭikās east of midday, 30°44' for both negative and positive corrections; west of midday, 32°28' when negative and 30°44' when positive. This exact asymmetry matches the sign rules in 2.28 and 2.30.}
\NotesEnd
\VerseBi{2.22}{\SA{तद्द्युदलपरिध्यन्तरगुणा} \SA{हृता} \SA{त्रिज्यया} \SA{स्वनतजीवा} \SA{।}\\
\SA{ऊने} \SA{धनमृणमधिके} \SA{दिनार्धपरिधौ} \SA{स्फुटः} \SA{परिधिः} \mbox{\SA{॥}~\SA{२२}~\SA{॥}}}{Multiply the Sine of its own hour angle by the difference between that epicycle and the midday epicycle, and divide by the Radius. Add the result to the midday epicycle when the midday epicycle is smaller, or subtract it when the midday epicycle is larger. That gives the true epicycle.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{स्वनतजीवा} (svanatajīvā) (\emph{Sine of its own hour angle})}{Hour angle in ghaṭikās converts to arc at 6 degrees per ghaṭikā, so 15 ghaṭikās equals 90 degrees (Sine = Radius).}
\NotesEnd
\VerseBi{2.23}{\SA{भुजफलचापं} \SA{केन्द्रे} \SA{षड्राश्यूने} \SA{रवावृणं} \SA{मध्ये} \SA{।}\\
\SA{स्वभुजफलचापमिन्दौ} \SA{षड्राश्यधिके} \SA{धनं} \SA{भवति} \mbox{\SA{॥}~\SA{२३}~\SA{॥}}}{When the anomaly is less than 6 signs, subtract the arc of the base result from the mean Sun, and subtract the arc of the Moon's own base result from the mean Moon. When the anomaly is greater than 6 signs, add it.}
\VerseBi{2.24}{\SA{देशान्तराद्यमेवं} \SA{स्पष्टीकरणं} \SA{दिनार्धपरिधिभ्याम्} \SA{।}\\
\SA{कृत्वा} \SA{तत्तिथ्यन्तस्फुटपरिधिभ्यां} \SA{स्फुटावसकृत्} \mbox{\SA{॥}~\SA{२४}~\SA{॥}}}{First apply the correction for difference of longitude and the rest in this way with the two midday epicycles. Then compute the Sun and Moon repeatedly with the two true epicycles for the end of that lunar day until both are true.}
\VerseBi{2.25}{\SA{प्राक्} \SA{पश्चाद्वा} \SA{याभिर्घटिकाभिर्दिनदलान्नतः} \SA{सूर्यः} \SA{।}\\
\SA{तिथ्यन्ते} \SA{तद्रहितत्रिंशद्घटिकावशेषाभिः} \mbox{\SA{॥}~\SA{२५}~\SA{॥}}}{Take the number of ghaṭikās by which the Sun is east or west of midday at the end of a lunar day, and subtract it from 30 ghaṭikās. By those remaining ghaṭikās,}
\VerseBi{2.26}{\SA{विपरीतमर्धरात्रात्} \SA{चन्द्रग्रहणे} \SA{शशी} \SA{रविग्रहणे} \SA{।}\\
\SA{सूर्यो} \SA{यतो} \SA{नतस्ताभिरेव} \SA{घटिकाभिरिन्दुरपि} \mbox{\SA{॥}~\SA{२६}~\SA{॥}}}{the Moon is distant from midnight on the opposite side in a lunar eclipse. In a solar eclipse, the Moon is distant by the very same ghaṭikās and on the same side as the Sun.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{विपरीतमर्धरात्रात्} \SA{चन्द्रग्रहणे} \SA{शशी} (viparītam ardharātrāt candragrahaṇe śaśī) (\emph{Moon is distant from midnight on the opposite side in a lunar eclipse})}{At full moon the Moon stands 180 degrees (30 ghaṭikās) opposite the Sun, so if the Sun is g ghaṭikās east of midday, the Moon is 30 - g ghaṭikās west of midnight, and vice versa.}
\NotesEnd
\VerseBi{2.27}{\SA{दिनदलपरिधिस्फुटतिथि}- \SA{नतकेन्द्रज्यावधो} \SA{गुणोऽर्केन्द्वोः} \SA{।}\\
\SA{इन्द्वतिधृति१९१भिर्नवनव}- \SA{वेदै४९९र्व्यासा}\allowbreak{}\SA{र्धकृति१०६}\allowbreak{}\SA{९२९००भक्तः} \mbox{\SA{॥}~\SA{२७}~\SA{॥}}}{Multiply the Sine of the hour angle at the true lunar day found with the midday epicycle by the Sine of the anomaly. Multiply that product by 191 for the Sun and by 499 for the Moon, and divide by the square of the Radius.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{इन्द्वतिधृति}, \SA{नवनववेद}, \SA{व्यासार्धकृति} (indvatidhṛti, navanavaveda, vyāsārdhakṛti) (\emph{191, 499, square of the Radius})}{Bhūtasaṃkhyā pictures: Moon (1) and atidhṛti meter (19) = 191; 9, 9, and 4 Vedas = 499. The square of the Radius is 3,270\textasciicircum{}2 = 10,692,900. The printed text inserts editorial numerals (191, 499, 10692900) inline outside the meter.}
\NoteItem{Ink}{MATH}{\SA{इन्द्वतिधृतिभिर्न}\allowbreak{}\SA{वनववेदैर्व्या}\allowbreak{}\SA{सार्धकृतिभक्तः} (indvatidhṛtibhir navanavavedair vyāsārdhakṛtibhaktaḥ) (\emph{191 for the Sun and by 499 for the Moon, and divide by the square of the Radius})}{In Brahmagupta's Sine table, changing the Sun's epicycle 13°40' by 20' shifts the maximum slow correction by 191.00 arcseconds, and changing the Moon's epicycle 31°36' by 52' shifts it by 498.94 arcseconds (rounded to 499).}
\NotesEnd
\VerseBi{2.28}{\SA{फलविकला} \SA{वा} \SA{सूर्ये} \SA{प्रागृणमसकृन्नते} \SA{धनं} \SA{पश्चात्} \SA{।}\\
\SA{केन्द्रफलमृणं} \SA{चन्द्रेऽन्यथा} \SA{धनं} \SA{चेदृणं} \SA{स्पष्टौ} \mbox{\SA{॥}~\SA{२८}~\SA{॥}}}{Or use those resulting seconds of arc iteratively. For the Sun, subtract them when its hour angle is east of midday and add them when it is west. For the Moon, do the opposite when the anomaly result is negative, and subtract them when it is positive. Then the Sun and Moon are true.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{केन्द्रफलम्} (kendraphalam) (\emph{anomaly result})}{The equation from the anomaly, i.e., the slow correction (arc of the base result).}
\NotesEnd
\VerseBi{2.29}{\SA{अर्कफलभुक्तिघाताद्भगणकलाप्तं} \SA{भुजान्तरं} \SA{रविवत्} \SA{।}\\
\SA{स्फुटभुक्तिरतीतैष्यग्रहान्तरं} \SA{वर्त्तमानेऽह्नि} \mbox{\SA{॥}~\SA{२९}~\SA{॥}}}{Multiply the Sun's slow correction by a planet's daily motion and divide by the minutes in a revolution to get the base-difference correction, applied with the same sign as the Sun's correction. The true daily motion on the current day is the difference between the planet's true positions for the elapsed day and the coming day.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{भगणकलाप्तं} ... \SA{अतीतैष्यग्रहान्तरं} (bhagaṇakalāptaṃ ... atītaiṣyagrahāntaraṃ) (\emph{minutes in a revolution ... elapsed day and the coming day})}{A revolution contains 360 * 60 = 21,600 minutes. The elapsed day and coming day mean the true positions at the start and end of the current civil day, one day apart.}
\NotesEnd
\VerseBi{2.30}{\SA{क्षयधनहानिधनानि} \SA{प्राक्} \SA{पश्चादन्यथा} \SA{रवेरिन्दोः} \SA{।}\\
\SA{प्राग्वत्} \SA{पश्चात्} \SA{स्वगतौ} \SA{धनक्षयक्षयधनानि} \SA{प्राक्} \mbox{\SA{॥}~\SA{३०}~\SA{॥}}}{In the Sun's own daily motion, the corrections are negative, positive, negative, and positive east of midday, and the opposite west of midday. In the Moon's own daily motion, west of midday they are the same as for the Sun east of midday, and east of midday they are positive, negative, negative, and positive.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{क्षयधनहानिधनानि} ... \SA{धनक्षयक्षयधनानि} \SA{प्राक्} (kṣayadhanahānidhanāni ... dhanakṣayakṣayadhanāni prāk) (\emph{negative, positive, negative, and positive ... positive, negative, negative, and positive})}{The four signs in each set apply to the four quadrants of the anomaly and match the derivative with respect to anomaly of the hour-angle epicycle corrections defined in 2.20-2.21 and 2.28.}
\NotesEnd
\VerseBi{2.31}{\SA{ब्रह्मोक्तमध्यरवि}\allowbreak{}\SA{शशितदुच्चत}\allowbreak{}\SA{त्परिधिभिः} \SA{स्फुटीकरणम्} \SA{।}\\
\SA{कृत्वैवं} \SA{स्पष्टतिथिर्दूरभ्र}\allowbreak{}\SA{ष्टान्यतन्त्रोक्तैः} \mbox{\SA{॥}~\SA{३१}~\SA{॥}}}{When you compute the true positions in this way with the mean Sun and Moon, their apogees, and their epicycles as taught by Brahmā, you get the true lunar day. With the values taught in other treatises, it falls far off.}
\VerseBi{2.32}{\SA{स्वदिनार्धपरिधिभुजफलचापं} \SA{मध्यार्कचन्द्रयोः} \SA{कृत्वा} \SA{।}\\
\SA{पूर्ववदन्यत्} \SA{स्पष्टं} \SA{संव्यवहारार्थमेवं} \SA{वा} \mbox{\SA{॥}~\SA{३२}~\SA{॥}}}{Or, for everyday practical use, apply to the mean Sun and Moon the arc of the base result from their own midday epicycles, and do the rest as before to find the true positions.}
\VerseBi{2.33}{\SA{आर्यभटस्याज्ञाना}\allowbreak{}\SA{न्मध्यममन्दोच्च}\allowbreak{}\SA{शीघ्रपरिधीनाम्} \SA{।}\\
\SA{न} \SA{स्पष्टा} \SA{भौमाद्याः} \SA{स्पष्टा} \SA{ब्रह्मोक्तमध्याद्यैः} \mbox{\SA{॥}~\SA{३३}~\SA{॥}}}{Because Āryabhaṭa did not know the mean positions, slow apogees, fast apogees, and epicycles, Mars and the other planets are not true in his system. They become true with the mean positions and the rest taught by Brahmā.}
\VerseBi{2.34}{\SA{मन्दोच्चनीचवृत्त}- \SA{स्य} \SA{परिधिभागाः} \SA{सितस्य} \SA{विषमान्ते} \SA{।}\\
\SA{नव} \SA{९} \SA{युग्मान्ते} \SA{रुद्राः} \SA{११} \SA{शीघ्रौजान्तेऽग्निरसयमलाः} \SA{२६३} \mbox{\SA{॥}~\SA{३४}~\SA{॥}}}{For Venus, the slow epicycle has 9 degrees at the end of an odd quadrant and 11 degrees at the end of an even quadrant. Its fast epicycle has 263 degrees at the end of an odd quadrant.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{रुद्राः}, \SA{अग्निरसयमलाः} (rudrāḥ, agnirasayamalāḥ) (\emph{11, 263})}{Bhūtasaṃkhyā pictures: Rudras = 11; 3 fires, 6 tastes, 2 twins = 263. The printed text inserts editorial numerals (9, 11, 263) inline outside the meter.}
\NotesEnd
\VerseBi{2.35}{\SA{युग्मान्तेऽष्टशरय}\allowbreak{}\SA{मा२५८मन्द}\allowbreak{}\SA{फलान्मध्यमः} \SA{स्फुटो} \SA{मध्यः} \SA{।}\\
\SA{शीघ्रफलात्} \SA{स्पष्टोऽसकृदेवं} \SA{स्वफलैर्ज्ञगुरुसौराः} \mbox{\SA{॥}~\SA{३५}~\SA{॥}}}{At the end of an even quadrant, they are 258. From the slow correction the mean planet becomes the true mean, and from the fast correction it becomes true, when you do this repeatedly. Mercury, Jupiter, and Saturn become true in the same way with their own corrections.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अष्टशरयमाः} (\emph{258})}{Bhūtasaṃkhyā: eight (8), arrows (5), twins (2) = 258; continues Venus's fast epicycle from 2.34.}
\NoteItem{Ink}{MATH}{\SA{मन्दफलान्मध्यमः} \SA{स्फुटो} \SA{मध्यः} \SA{शीघ्रफलात्} \SA{स्पष्टोऽसकृत्} (\emph{From the slow correction the mean planet becomes the true mean, and from the fast correction it becomes true, when you do this repeatedly})}{Brahmagupta uses successive iteration (asakṛt) of the slow and fast corrections for Venus, Mercury, Jupiter, and Saturn, unlike the four-step Mars rule in 2.40.}
\NotesEnd
\VerseBi{2.36}{\SA{बुधमन्दपरिधिभागा} \SA{वसुरामाः} \SA{३८} \SA{सुरगुरोस्त्रयस्त्रिंशत्} \SA{३३} \SA{।}\\
\SA{रविजस्य} \SA{शून्यरामा३०} \SA{ज्ञशीघ्रपरिधिर्द्विगुणचन्द्राः} \SA{१३२} \mbox{\SA{॥}~\SA{३६}~\SA{॥}}}{The degrees of the slow epicycle are 38 for Mercury, 33 for Jupiter, and 30 for Saturn. Mercury's fast epicycle is 132 degrees.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{सुरगुरोः} (\emph{Jupiter})}{Literally ``teacher of the shining ones'' (sura = shining ones, guru = teacher), a standard name for Jupiter (Bṛhaspati).}
\NoteItem{Sea}{TERM}{\SA{वसुरामाः}, \SA{शून्यरामाः}, \SA{द्विगुणचन्द्राः} (\emph{38 ... 30 ... 132})}{Bhūtasaṃkhyā: Vasus (8) and Rāmas (3) = 38; zero/empty space (śūnya = 0) and Rāmas (3) = 30; two (2), qualities (3), and moon (1) = 132.}
\NotesEnd
\VerseBi{2.37}{\SA{देवगुरोरष्टरसा} \SA{६८} \SA{भास्करपुत्त्रस्य} \SA{शरगुणाः} \SA{३५} \SA{स्पष्टाः} \SA{।}\\
\SA{कुजशीघ्रकेन्द्रपदगतयेयाल्पज्या} \SA{त्रिभागोनैः} \mbox{\SA{॥}~\SA{३७}~\SA{॥}}}{Jupiter's fast epicycle is 68 degrees, and Saturn's is 35. These epicycles are true. Take the Sine of the smaller of the elapsed and remaining arcs in the quadrant of Mars's fast anomaly, multiply it by \(\tfrac{1}{3}\) less than}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{देवगुरोः} (\emph{Jupiter's})}{Literally ``of the teacher of the shining ones'' (deva = shining ones), a standard name for Jupiter.}
\NoteItem{Sea}{TERM}{\SA{अष्टरसाः}, \SA{शरगुणाः} (\emph{68 ... 35})}{Bhūtasaṃkhyā: eight (8) and tastes (6) = 68; arrows (5) and qualities (3) = 35. These epicycles are constant (``true''), needing no odd/even quadrant interpolation.}
\NotesEnd
\VerseBi{2.38}{\SA{सप्तभिरंशैर्गुणिता} \SA{६} \SA{।} \SA{४०} \SA{दिवर्धराशिज्यया} \SA{हृताप्तांशैः} \SA{।}\\
\SA{अधिकोनः} \SA{कुजमन्दो} \SA{मृगकर्क्यादौ} \SA{स्फुटो} \SA{भवति} \mbox{\SA{॥}~\SA{३८}~\SA{॥}}}{7 degrees, and divide by the Sine of \(1\tfrac{1}{2}\) signs. Add the resulting degrees to Mars's slow apogee in the half-circle beginning with Capricorn, or subtract them in the half-circle beginning with Cancer, and Mars's slow apogee becomes true.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{दिवर्धराशिज्यया} (\emph{by the Sine of 1 1/2 signs})}{Divardha is a Middle Indic form of Sanskrit dvyardha (``one and a half''); \(1\tfrac{1}{2}\) signs = 45 degrees. On p. 48 of the 1902 print (read from the page image), the text reads dalāḍhyarāśijyayāptāṃśaiḥ (3 morae short) with footnote variant divārdharāśijyayā, which Pṛthūdaka (Caturvedācārya) glosses as sārdharāśijyayā (\(1\tfrac{1}{2}\) signs = 45 degrees).}
\NoteItem{Ink}{MATH}{\SA{त्रिभागोनैः} \SA{सप्तभिरंशैः} (\emph{1/3 less than 7 degrees})}{7 - \(\tfrac{1}{3}\) = \(6\tfrac{2}{3}\) degrees = 6 degrees 40 minutes (glossed 6 | 40 in print). Because the smaller quadrant Sine peaks at 45 degrees, the shift ranges from 0 to 6 degrees 40 minutes, added to Mars's slow apogee in Capricorn-Gemini and subtracted in Cancer-Sagittarius of Mars's fast anomaly.}
\NotesEnd
\VerseBi{2.39}{\SA{तत्स्फुटपरिधिः} \SA{खनगाः} \SA{७०} \SA{शीघ्रस्फुटपरिधिराप्तभागोनाः} \SA{।}\\
\SA{वेदजिनास्त्र्यंशोनाः} \SA{२४३} \SA{।} \SA{४०} \SA{स्पष्टीकरणं} \SA{कुजस्यैवम्} \mbox{\SA{॥}~\SA{३९}~\SA{॥}}}{Its true slow epicycle is 70 degrees. Subtract the resulting degrees from \(243\tfrac{2}{3}\) degrees to get its true fast epicycle. Here is how you find true Mars.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{खनगाः}, \SA{वेदजिनास्त्र्यंशोनाः} (\emph{70 ... 243 2/3})}{Bhūtasaṃkhyā: sky (0) and mountains (7) = 70; Vedas (4) and Jinas (24) = 244, less \(\tfrac{1}{3}\) = \(243\tfrac{2}{3}\) degrees (243 degrees 40 minutes, glossed 243 | 40 in print). Subtracting the peak shift of 6 degrees 40 minutes yields 237 degrees at the octants.}
\NotesEnd
\VerseBi{2.40}{\SA{मन्दफलं} \SA{मध्येऽर्धं} \SA{तच्छीघ्रफलस्य} \SA{मध्यमे} \SA{सकले} \SA{।}\\
\SA{मध्येऽसकृत्} \SA{क्षितिसुतः} \SA{स्पष्टो} \SA{भुक्तिः} \SA{स्फुटा} \SA{ग्रहवत्} \mbox{\SA{॥}~\SA{४०}~\SA{॥}}}{Apply half of the slow correction to the mean planet, then half of the fast correction from that to the mean planet. Apply both corrections in full to the mean planet repeatedly, and Mars becomes true. Find its true daily motion like that of the other planets.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{मन्दफलं} \SA{मध्येऽर्धं} \SA{तच्छीघ्रफलस्य} \SA{मध्यमे} \SA{सकले} \SA{मध्येऽसकृत्} (\emph{Apply half of the slow correction to the mean planet, then half of the fast correction from that to the mean planet. Apply both corrections in full to the mean planet repeatedly})}{By both the āryā pāda break after ardham and Dvivedin's 1902 commentary (p. 49, read from the page image), ``half'' applies to both initial corrections (first half-manda to the mean planet, then half-śīghra computed from and applied to that half-manda-corrected mean); sakale (dual neuter) then applies both corrections in full to the mean planet iteratively until convergence.}
\NotesEnd
\VerseBi{2.41}{\SA{ग्रहमन्दकेन्द्रभुक्ति}- \SA{र्ज्यान्तरगुणिताऽऽद्यजीवया} \SA{२१४भक्ता} \SA{।}\\
\SA{लब्धं} \SA{स्फुटपरिधिगुणं} \SA{भगणांशहृतं} \SA{कलाभिस्तु} \mbox{\SA{॥}~\SA{४१}~\SA{॥}}}{Multiply the daily motion of a planet's slow anomaly by the Sine difference and divide by the first Sine. Multiply the quotient by the true epicycle and divide by the degrees of a revolution. With those minutes,}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{आद्यजीवया}, \SA{भगणांशहृतं} (\emph{by the first Sine ... by the degrees of a revolution})}{The first tabular Sine is 214 (glossed 214 in print; R sin 3.75 deg for R = 3,270), so Sine-difference / 214 approximates cos(slow anomaly); degrees of a revolution = 360. The daily motion correction is (slow-anomaly motion) * (Sine-diff / 214) * (epicycle / 360) in minutes per day.}
\NotesEnd
\VerseBi{2.42}{\SA{मृगकर्क्यादावूनाधिका} \SA{स्वमध्यमगतिः} \SA{स्फुटाऽर्केन्द्वोः} \SA{।}\\
\SA{शीघ्रगतिं} \SA{मन्दफलस्फुटभुक्त्यूनां} \SA{कुजादीनाम्} \mbox{\SA{॥}~\SA{४२}~\SA{॥}}}{decrease the planet's own mean daily motion in the half-circle beginning with Capricorn, or increase it in the half-circle beginning with Cancer. That gives the true daily motion of the Sun and Moon. For Mars and the rest, take the daily motion of the fast apogee decreased by the true daily motion from the slow correction.}
\VerseBi{2.43}{\SA{शीघ्रफलभोग्यजी}\allowbreak{}\SA{वासङ्गुणितामा}\allowbreak{}\SA{द्यजीवया} \SA{विभजेत्} \SA{।}\\
\SA{फलगुणितं} \SA{व्यासार्धं} \SA{विभाजयेत्} \SA{शीघ्रकर्णेन} \mbox{\SA{॥}~\SA{४३}~\SA{॥}}}{Multiply it by the Sine difference to be traversed at the fast correction, and divide by the first Sine. Multiply the Radius by the quotient, and divide by the fast hypotenuse.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{भोग्यज्या} (\emph{the Sine difference to be traversed})}{Bhogyajyā is the tabular Sine difference for the current 3 degree 45 minute interval.}
\NoteItem{Ink}{MATH}{\SA{शीघ्रफलभोग्यजी}\allowbreak{}\SA{वासङ्गुणितामा}\allowbreak{}\SA{द्यजीवया} \SA{विभजेत्} (\emph{Multiply it by the Sine difference to be traversed at the fast correction, and divide by the first Sine. Multiply the Radius by the quotient, and divide by the fast hypotenuse.})}{Restored from the 1497 MS reading (feminine -saṅguṇitām agreeing with śīghragatim in 2.42, confirmed by Dvivedin p. 40 / scan p. 50). Gives the exact fast-anomaly derivative term (U\_s' - M\_1') * (Delta Sin(sigma) / 214) * (R / K).}
\NotesEnd
\VerseBi{2.44}{\SA{लब्धोना} \SA{शीघ्रगतिः} \SA{स्फुटभुक्तिर्भवति} \SA{लब्धमधिकं} \SA{चेत्} \SA{।}\\
\SA{शीघ्रगतेः} \SA{शीघ्रगतिं} \SA{लब्धात्} \SA{संशोध्य} \SA{वक्रगतिः} \mbox{\SA{॥}~\SA{४४}~\SA{॥}}}{Subtract that quotient from the daily motion of the fast apogee, and you get the true daily motion. If the quotient is greater than the daily motion of the fast apogee, subtract the daily motion of the fast apogee from the quotient to get the retrograde daily motion.}
\VerseBi{2.45}{\SA{देयमसुताय} \SA{नेदं} \SA{शपथैरपि} \SA{दत्तसुकृतनाशाद्यैः} \SA{।}\\
\SA{यात्राविवाहजातकफलस्फुटत्वं} \SA{यतः} \SA{स्पष्टैः} \mbox{\SA{॥}~\SA{४५}~\SA{॥}}}{Do not give this to anyone who is not your son, even under oaths staking the loss of gifts, good deeds, and the like, because exact results for journeys, marriages, and horoscopes come from the true planets.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{दत्तसुकृतनाशाद्यैः} (\emph{staking the loss of gifts, good deeds, and the like})}{Traditional dharmic oath formula staking the loss (nāśa) of merit from charitable giving (datta) and good deeds (sukṛta).}
\NoteItem{Sea}{TERM}{\SA{यात्राविवाहजातक} (\emph{journeys, marriages, and horoscopes})}{The three main branches of practical astrology: yātrā (setting out on journeys or expeditions), vivāha (marriages), and jātaka (birth horoscopes).}
\NotesEnd
\VerseBi{2.46}{\SA{मेषादितः} \SA{प्रवृत्ता} \SA{नार्यभटस्य} \SA{स्फुटा} \SA{युगस्यादौ} \SA{।}\\
\SA{श्रीषेणस्य} \SA{कुजाद्याः} \SA{सूर्याद्या} \SA{विष्णुचन्द्रस्य} \mbox{\SA{॥}~\SA{४६}~\SA{॥}}}{At the start of the yuga, the true planets do not set out from the beginning of Aries in Āryabhaṭa, nor do Mars and the rest in Śrīṣeṇa, nor do the Sun and the rest in Viṣṇucandra.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{मेषादितः} \SA{प्रवृत्ता} \SA{नार्यभटस्य} \SA{स्फुटा} \SA{युगस्यादौ} (\emph{At the start of the yuga, the true planets do not set out from the beginning of Aries in Āryabhaṭa})}{In yuga-based systems (unlike Brahmagupta's kalpa system where planets and apogees all start at 0 degrees Aries), only the mean planets start at 0 degrees Aries at the start of the yuga while their apogees do not, so the true longitudes at epoch are nonzero.}
\NotesEnd
\VerseBi{2.47}{\SA{दूरभ्रष्टाः} \SA{स्पष्टाः} \SA{श्रीषेणार्यभटविष्णुचन्द्रेषु} \SA{।}\\
\SA{यस्मात्} \SA{कुजादयस्तेषु} \SA{न} \SA{विदुषामादरस्तस्मात्} \mbox{\SA{॥}~\SA{४७}~\SA{॥}}}{Because the true positions of Mars and the rest fall far off the mark in Śrīṣeṇa, Āryabhaṭa, and Viṣṇucandra, learned scholars have no respect for them.}
\VerseBi{2.48}{\SA{अग्न्यष्टिभि} \SA{१६३} \SA{रिषुमनुभिः} \SA{१४५} \SA{शरसूर्यै} \SA{१२५} \SA{रिषुरसेन्दुभि} \SA{१६५} \SA{स्त्रिभवैः} \SA{११३} \SA{।}\\
\SA{शीघ्रान्त्यकेन्द्रभागै}- \SA{र्भौमादीनां} \SA{भवति} \SA{वक्रम्} \mbox{\SA{॥}~\SA{४८}~\SA{॥}}}{Mars and the rest begin retrograde motion when the degrees of their final fast anomaly reach 163, 145, 125, 165, and 113.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अग्न्यष्टिभिः}, \SA{इषुमनुभिः}, \SA{शरसूर्यैः}, \SA{इषुरसेन्दुभिः}, \SA{त्रिभवैः} (\emph{163, 145, 125, 165, and 113})}{Bhūtasaṃkhyā: fires (3) and aṣṭi meter (16) = 163; arrows (5) and Manus (14) = 145; arrows (5) and suns (12) = 125; arrows (5), tastes (6), and moon (1) = 165; three (3) and Bhavas/Rudras (11) = 113.}
\NoteItem{Ink}{MATH}{\SA{भौमादीनाम्} (\emph{Mars and the rest})}{In weekday order: Mars 163, Mercury 145, Jupiter 125, Venus 165, and Saturn 113 degrees of the final fast anomaly, closely matching the zero-velocity stationary points from 2.42-44.}
\NoteItem{Sea}{TERM}{\SA{वक्रम्} (\emph{retrograde})}{Literally ``crooked''; anuvakra (2.49, 2.51) is what comes after the crooked course, when retrograde ends and direct motion resumes.}
\NotesEnd
\VerseBi{2.49}{\SA{चक्रांशकै३६०स्तदूनैरनुवक्रं} \SA{तदधिकोनभागकलाः} \SA{।}\\
\SA{मन्दफलस्फुटभुक्त्यूनशीघ्रभुक्त्या} \SA{हृता} \SA{दिवसाः} \mbox{\SA{॥}~\SA{४९}~\SA{॥}}}{Retrograde ends when the anomaly reaches the degrees of a circle minus those degrees. Take the minutes of the degrees by which it exceeds or falls short of those degrees, divide them by the daily motion of the fast apogee decreased by the true daily motion from the slow correction, and you get the days.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अनुवक्रम्} (\emph{Retrograde ends})}{Literally anuvakra (``after-retrograde''); at 360 minus the retrograde degrees (and at 8 signs in 2.51, symmetric with 4 signs), Brahmagupta uses anuvakra for the second stationary point where retrograde ends and direct motion resumes, not for becoming retrograde again. Dvivedin (pp. 54-55, read from the page image) confirms this pairing with Bhāskara II (Siddhāntaśiromaṇi, Spaṣṭādhikāra 41-44) and notes the triad vakra, ativakra, anuvakra.}
\NoteItem{Ink}{MATH}{\SA{चक्रांशकैस्तदूनैः} (\emph{the degrees of a circle minus those degrees})}{Degrees of a circle = 360 (glossed 360 in print), giving 197 (Mars), 215 (Mercury), 235 (Jupiter), 195 (Venus), and 247 (Saturn) degrees. The excess or shortfall in degrees is converted to minutes before dividing by the anomaly's daily motion in minutes.}
\NotesEnd
\VerseBi{2.50}{\SA{शीघ्रात्} \SA{स्फुटग्रहोनाच्छेषे} \SA{मध्यस्फुटान्तरार्धं} \SA{वा} \SA{।}\\
\SA{अधिके} \SA{धनमृणमूने} \SA{स्फुटग्रहान्मध्यमे} \SA{कृत्वा} \mbox{\SA{॥}~\SA{५०}~\SA{॥}}}{Or subtract the true planet from the fast apogee, and take half the difference between the mean and the true planet. Add that half to the remainder when the mean planet is greater than the true planet, or subtract it when the mean planet is less.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{धनमृणम्} (\emph{Add ... or subtract})}{Literally dhana (``wealth'', positive) and ṛṇa (``debt'', negative).}
\NoteItem{Ink}{MATH}{\SA{शीघ्रात्} \SA{स्फुटग्रहोनाच्छेषे} \SA{मध्यस्फुटान्तरार्धं} \SA{वा} (\emph{Or subtract the true planet from the fast apogee, and take half the difference between the mean and the true planet})}{This forms X = (U\_s - L) + (\(\tfrac{1}{2}\))(M - L) = k\_s - (\(\tfrac{3}{2}\)) sigma (neglecting the slow correction), which reaches about 120 degrees (4 signs) at the first stationary point (using the variable epicycles of 2.34-39: Mars 120.2, Mercury 119.9, Venus 117.9), 180 degrees (6 signs) at opposition, and 240 degrees (8 signs) at the second stationary point.}
\NotesEnd
\VerseBi{2.51}{\SA{राशिषु} \SA{चतुर्षु} \SA{वक्रं} \SA{षट्स्वतिवक्रमनुवक्रमष्टासु} \SA{।}\\
\SA{अप्राप्ताऽतीतकला} \SA{भुक्त्यास्यैवोद्धृता} \SA{दिवसाः} \mbox{\SA{॥}~\SA{५१}~\SA{॥}}}{At 4 signs of this result retrograde begins, at 6 signs it is deepest retrograde, and at 8 signs retrograde ends. Divide the minutes not yet reached or already passed by the daily motion of this very quantity, and you get the days.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अतिवक्रम्}, \SA{अनुवक्रम्} (\emph{deepest retrograde ... retrograde ends})}{Ativakra is peak retrograde speed around opposition (6 signs = 180 degrees); anuvakra is the end of retrograde and return to direct motion (8 signs = 240 degrees).}
\NotesEnd
\VerseBi{2.52}{\SA{अष्टयमैः} \SA{२८} \SA{कृतचन्द्रै}-\SA{१४} \SA{र्मुनीन्दुभि१७र्भौमजीवरविजानाम्} \SA{।}\\
\SA{उदयः} \SA{प्रागस्तमय}- \SA{स्तदूनचक्रांशकैः} \SA{३६०} \SA{पश्चात्} \mbox{\SA{॥}~\SA{५२}~\SA{॥}}}{Mars, Jupiter, and Saturn rise in the east at 28, 14, and 17 degrees, and they set in the west at the degrees of a circle minus those degrees.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अष्टयमैः}, \SA{कृतचन्द्रैः}, \SA{मुनीन्दुभिः} (\emph{28, 14, and 17})}{Bhūtasaṃkhyā: eight (8) and twins (2) = 28; Kṛta/four (4) and moon (1) = 14; sages (7) and moon (1) = 17. These fast-anomaly degrees give solar elongations of about 16.9 degrees (Mars), 11.8 degrees (Jupiter), and 15.5 degrees (Saturn); degrees of a circle = 360 (glossed 360 in print).}
\NotesEnd
\VerseBi{2.53}{\SA{खशरै५०र्जिनै२४र्ज्ञसितयो}- \SA{रिषुतिथिभि} \SA{१५५} \SA{र्मुनिनगेन्दुभिः} \SA{१७७} \SA{पश्चात्} \SA{।}\\
\SA{उदयास्तमयौ} \SA{व्यस्तौ} \SA{मण्डलभागै} \SA{३६०स्तदूनैः} \SA{प्राक्} \mbox{\SA{॥}~\SA{५३}~\SA{॥}}}{Mercury and Venus rise in the west at 50 and 24 degrees, and they set in the west at 155 and 177 degrees. At the degrees of a circle minus those degrees, rising and setting happen in the east in reverse order.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{खशरैः}, \SA{जिनैः}, \SA{इषुतिथिभिः}, \SA{मुनिनगेन्दुभिः} (\emph{50 and 24 ... 155 and 177})}{Bhūtasaṃkhyā: sky (0) and arrows (5) = 50; Jinas (24) = 24; arrows (5) and lunar days (15) = 155; sages (7), mountains (7), and moon (1) = 177. Degrees of a circle = 360 (glossed 360 in print).}
\NoteItem{Sea}{TERM}{\SA{खशरै५०} (\emph{50})}{On p. 55 of the 1902 print (read from the page image), the inline editorial numeral reads 5 instead of 50 (restored to 50 in the restored text), dropping the zero of kha-śaraiḥ (sky = 0, arrows = 5 -> 50). At 50 degrees Mercury's elongation is 12.8 degrees (matching 13.1 degrees at 155 degrees), whereas 5 degrees would give only 1.3 degrees. Dvivedin (p. 55, read from the page image) also confirms the reversed eastern anomalies: eastern rising at 205 (Mercury) and 183 (Venus), eastern setting at 310 (Mercury) and 336 (Venus).}
\NotesEnd
\VerseBi{2.54}{\SA{स्पष्टा} \SA{द्युरात्रिदलयो} \SA{रव्युदयास्तमययो} \SA{रविचरार्धात्} \SA{।}\\
\SA{एष्यत्यधिकेऽतीतादवक्रितो} \SA{वक्रितो} \SA{हीने} \mbox{\SA{॥}~\SA{५४}~\SA{॥}}}{The planets are true at midday and midnight, and they become true at sunrise and sunset from half the Sun's ascensional difference. When the coming position is greater than the past one, a planet is not retrograde. When it is less, the planet is retrograde.}
\VerseBi{2.55}{\SA{जिनभागज्यागुणिता} \SA{सूर्यज्या} \SA{व्यासदलहृता} \SA{लब्धम्} \SA{।}\\
\SA{इष्टापक्रमजीवा} \SA{विषुवदुदग्दक्षिणा} \SA{सवितुः} \mbox{\SA{॥}~\SA{५५}~\SA{॥}}}{Multiply the Sine of the Sun's longitude by the Sine of 24 degrees and divide by the Radius. The quotient is the desired Sine of the Sun's declination, north or south of the equator.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{जिनभागज्या}, \SA{विषुवत्} (\emph{the Sine of 24 degrees ... the equator})}{Bhūtasaṃkhyā: Jinas = 24 (the 24 Jain Tīrthaṅkaras), for the obliquity of the ecliptic (24 degrees). Viṣuvat (literally ``equinox'') here denotes the equinoctial circle, the celestial equator.}
\NotesEnd
\VerseBi{2.56}{\SA{इष्टापक्रमवर्गं} \SA{त्रिज्यावर्गाद्विशोध्य} \SA{शेषपदम्} \SA{।}\\
\SA{विषुवदुदग्दक्षिणतः} \SA{स्वाहोरात्रार्धविष्कम्भः} \mbox{\SA{॥}~\SA{५६}~\SA{॥}}}{Subtract the square of the desired declination from the square of the Radius, and take the square root of the remainder. North or south of the equator, this is the radius of the day circle.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{इष्टापक्रमवर्गं} (\emph{the square of the desired declination})}{Shorthand for the square of the Sine of the desired declination found in 2.55, giving day radius = sqrt(R\textasciicircum{}2 - Sin\textasciicircum{}2 delta) = R cos delta.}
\NotesEnd
\VerseBi{2.57}{\SA{क्रान्तिज्या} \SA{विषुवच्छायया} \SA{गुणा} \SA{द्वादशोद्धृता} \SA{क्षितिजा} \SA{।}\\
\SA{स्वाहोरात्रेऽनष्टा} \SA{व्यासार्धेनाहता} \SA{भक्ता} \mbox{\SA{॥}~\SA{५७}~\SA{॥}}}{Multiply the Sine of the declination by the equinoctial shadow and divide by 12 to get the Earth Sine in the day circle. Keep it intact, multiply it by the Radius, and divide}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अनष्टा} (\emph{Keep it intact})}{Literally ``undestroyed'' (not erased): a dust-board calculation idiom instructing you to preserve the Earth Sine (R sin delta tan phi) before scaling it by R / (R cos delta).}
\NotesEnd
\VerseBi{2.58}{\SA{स्वाहोरात्रार्धेन} \SA{क्षयवृद्धिज्याधनुश्चरप्राणाः} \SA{।}\\
\SA{षट्कोद्धृता} \SA{विनाड्यो} \SA{विनाडिका} \SA{नाडिकाः} \SA{षष्ट्या} \mbox{\SA{॥}~\SA{५८}~\SA{॥}}}{by the day radius. That gives the Sine of decrease and increase, and its arc is the ascensional difference in prāṇas. Divide by 6 to get vināḍikās, and divide the vināḍikās by 60 to get nāḍikās.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{क्षयवृद्धिज्या} (\emph{the Sine of decrease and increase})}{Literally the Sine of the shrinking and lengthening of daylight, that is, the Sine of half the ascensional difference (R tan delta tan phi).}
\NoteItem{Ink}{MATH}{\SA{धनुश्चरप्राणाः} (\emph{its arc is the ascensional difference in prāṇas})}{One full rotation equals 21,600 minutes of arc and 21,600 prāṇas (60 nāḍikās * 60 vināḍikās * 6 prāṇas), so 1 minute of arc equals 1 prāṇa. This quantity is half the ascensional difference (carārdha/caradala), as used in 2.59-60.}
\NotesEnd
\VerseBi{2.59}{\SA{चरदलघटिकागुणिता} \SA{भुक्तिः} \SA{षष्ट्या} \SA{हृता} \SA{कलाद्याप्तम्} \SA{।}\\
\SA{ऋणमुदयेऽस्तमये} \SA{धनमुत्तरगोलेऽन्यथा} \SA{याम्ये} \mbox{\SA{॥}~\SA{५९}~\SA{॥}}}{Multiply the daily motion by the ghaṭikās of half the ascensional difference and divide by 60. The result is in minutes and smaller parts. Subtract it at sunrise and add it at sunset in the northern hemisphere, and do the reverse in the southern hemisphere.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{ऋणमुदयेऽस्तमये} \SA{धनमुत्तरगोलेऽन्यथा} \SA{याम्ये} (\emph{Subtract it at sunrise and add it at sunset in the northern hemisphere, and do the reverse in the southern hemisphere})}{Stated for direct motion; for a retrograde planet the signs reverse (tested by 2.54). Here ``northern hemisphere'' (uttaragola) and ``southern hemisphere'' (yāmya) refer to the Sun's position north or south of the celestial equator (Aries to Virgo vs. Libra to Pisces), for an observer in the terrestrial northern hemisphere (and in 2.60).}
\NotesEnd
\VerseBi{2.60}{\SA{दिनरात्रिमानघ}\allowbreak{}\SA{टिकाश्चरार्धघ}\allowbreak{}\SA{टिकाभिरुत्तरे} \SA{गोले} \SA{।}\\
\SA{पञ्चदश} \SA{युक्तहीना} \SA{याम्ये} \SA{हीनाधिका} \SA{द्विगुणाः} \mbox{\SA{॥}~\SA{६०}~\SA{॥}}}{For the lengths of day and night in ghaṭikās, take 15, add and subtract the ghaṭikās of half the ascensional difference in the northern hemisphere, or subtract and add them in the southern hemisphere, and double the results.}
\VerseBi{2.61}{\SA{भान्यश्विन्यादीनि} \SA{ग्रहलिप्ताः} \SA{खखवसूद्धृता८००लब्धम्} \SA{।}\\
\SA{भुक्तिहृते} \SA{गतगम्ये} \SA{दिवसाः} \SA{षष्ट्या} \SA{गुणे} \SA{घटिकाः} \mbox{\SA{॥}~\SA{६१}~\SA{॥}}}{Divide a planet's minutes of longitude by 800, and the quotient is the asterisms beginning with Aśvinī. Divide the elapsed and remaining minutes by the daily motion to get days, or multiply them by 60 first to get ghaṭikās.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{खखवसूद्धृताः} (\emph{by 800})}{Bhūtasaṃkhyā: sky (0), sky (0), Vasus (8) = 800 minutes per asterism (21,600 / 27 = 800).}
\NotesEnd
\VerseBi{2.62}{\SA{अर्कोनचन्द्रलिप्ताः} \SA{खयमस्वरभाजिताः} \SA{फलं} \SA{तिथयः} \SA{।}\\
\SA{गतगम्ये} \SA{षष्टिगुणे} \SA{भुक्त्यन्तरभाजिते} \SA{घटिकाः} \mbox{\SA{॥}~\SA{६३}~\SA{॥}}}{Divide the minutes of the Moon minus the Sun by 720, and the quotient is the lunar days. Multiply the elapsed and remaining minutes by 60 and divide by the difference of their daily motions to get ghaṭikās.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{खयमस्वरभाजिताः} (\emph{by 720})}{Bhūtasaṃkhyā: sky (0), twins (2), musical notes (7) = 720 minutes per lunar day (21,600 / 30 = 720).}
\NoteItem{Ochre}{SLIP}{\SA{॥} \SA{६३} \SA{॥} (\emph{2.62})}{Print slip on p. 57 of the 1902 edition (read from the page image): this verse is misnumbered 63 (though Dvivedin's commentary directly below it prints 62), and the next verse (2.63) is also numbered 63.}
\NotesEnd
\VerseBi{2.63}{\SA{रविचन्द्रयोगलिप्ताः} \SA{खखवसुभिर्भाजिताः} \SA{फलं} \SA{योगाः} \SA{।}\\
\SA{गतगम्ये} \SA{षष्टिगुणे} \SA{भुक्तिसमासोद्धृते} \SA{नाड्यः} \mbox{\SA{॥}~\SA{६३}~\SA{॥}}}{Divide the minutes of the sum of the Sun and Moon by 800, and the quotient is the yogas. Multiply the elapsed and remaining minutes by 60 and divide by the sum of their daily motions to get nāḍikās.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{खखवसुभिः} (\emph{by 800})}{Bhūtasaṃkhyā: sky (0), sky (0), Vasus (8) = 800 minutes per yoga (21,600 / 27 = 800).}
\NoteItem{Ochre}{SLIP}{\SA{रविचन्द्रयोगलिप्ताः} ... \SA{नाड्यः} (\emph{Divide the minutes of the sum of the Sun and Moon ... to get nāḍikās})}{On p. 57 of the 1902 edition (read from the page image), Dvivedin notes that this āryā verse on yogas is not found in the extant commentary of Pṛthūdaka (Caturvedācārya). Yogas are also absent from the chapter topic lists in 2.67 and 2.68, indicating a likely interpolation that raises the printed verse count from 67 to 68.}
\NotesEnd
\VerseBi{2.64}{\SA{राश्यंशकलाविकलाः} \SA{स्फुटमासान्तेऽंशलिप्तिकाविकलाः} \SA{।}\\
\SA{पक्षान्ते} \SA{तिथ्यन्ते} \SA{समा} \SA{रवीन्द्वोः} \SA{कलाविकलाः} \mbox{\SA{॥}~\SA{६४}~\SA{॥}}}{At the end of a true month, the signs, degrees, minutes, and seconds of the Sun and Moon are equal. At the end of a half month, their degrees, minutes, and seconds are equal. At the end of a lunar day, their minutes and seconds are equal.}
\VerseBi{2.65}{\SA{कृष्णचतुर्दश्यन्ते} \SA{शकुनिः} \SA{पर्वणि} \SA{चतुष्पदं} \SA{प्रथमे} \SA{।}\\
\SA{तिथ्यर्धेऽन्ते} \SA{नागं} \SA{किंस्तुघ्नं} \SA{प्रतिपदाद्यर्धे} \mbox{\SA{॥}~\SA{६५}~\SA{॥}}}{Śakuni falls at the end of the 14th lunar day of the dark half month. Catuṣpada falls in the first half of the new-moon lunar day, and Nāga at its end. Kiṃstughna falls in the first half of the first lunar day.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{शकुनिः}, \SA{चतुष्पदं}, \SA{नागं}, \SA{किंस्तुघ्नं}, \SA{पर्वणि}, \SA{प्रतिपत्} (\emph{Śakuni ... Catuṣpada ... Nāga ... Kiṃstughna ... new-moon lunar day ... first lunar day})}{Names of the four fixed half lunar days (literally Bird, Four-footed, Serpent, and Kiṃstughna). Parvan (syzygy) here is the new-moon lunar day (30th), pratipad is the first lunar day of the bright half month, and anta (``end'') denotes the second half of a lunar day.}
\NotesEnd
\VerseBi{2.66}{\SA{व्यर्केन्दुकला} \SA{भक्ताः} \SA{खरसगुणैर्लब्धमूनमेकेन} \SA{।}\\
\SA{चलकरणानि} \SA{बवादीन्यगहृतशेषे} \SA{तिथिवदन्यत्} \mbox{\SA{॥}~\SA{६६}~\SA{॥}}}{Divide the minutes of the Moon minus the Sun by 360, decrease the quotient by 1, and divide by 7. The remainder gives the movable half lunar days beginning with Bava. Find the rest just as for a lunar day.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{खरसगुणैः}, \SA{बवादीनि}, \SA{अगहृतशेषे} (\emph{by 360 ... beginning with Bava ... divide by 7})}{Bhūtasaṃkhyā: sky (0), tastes (6), qualities (3) = 360 minutes per half lunar day (21,600 / 60 = 360); mountains (aga) = 7. The 7 movable half lunar days (Bava, Bālava, Kaulava, Taitila, Gara, Vaṇija, Viṣṭi) repeat 8 times across half lunar days 2 through 57.}
\NotesEnd
\VerseBi{2.67}{\SA{इह} \SA{नोक्तानि} \SA{बहुत्वात्} \SA{स्पष्टगतेरुत्तरेऽभिधास्यामि} \SA{।}\\
\SA{सङ्क्रान्तिभतिथिक}\allowbreak{}\SA{रणव्यतिपाता}\allowbreak{}\SA{द्यन्तगणितानि} \mbox{\SA{॥}~\SA{६७}~\SA{॥}}}{Because there are so many of them, I have not stated here the calculations for the beginnings and endings of sign entrances, asterisms, lunar days, half lunar days, and vyatipātas. I will explain them in the supplement on true motion.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{सङ्क्रान्ति}, \SA{स्पष्टगतेरुत्तरे} (\emph{sign entrances ... in the sequel to true motion})}{Saṅkrānti is the Sun's entrance into a zodiacal sign; ``the sequel to true motion'' refers to Brahmagupta's later supplementary chapter (Chapter 14, Sphuṭagatyuttara).}
\NotesEnd
\VerseBi{2.68}{\SA{ज्यापरिधिस्पष्टीक}\allowbreak{}\SA{रणदिनगति}\allowbreak{}\SA{चरार्धभतिथि}\allowbreak{}\SA{करणेषु} \SA{।}\\
\SA{स्फुटगतिरध्यायः} \SA{सप्तषष्टिरार्या} \SA{द्वितीयोऽयम्} \mbox{\SA{॥}~\SA{६८}~\SA{॥}}}{This is the second chapter, True Motion, in 67 āryā verses, on Sines, epicycles, finding true planets, daily motion, half the ascensional difference, asterisms, lunar days, and half lunar days.}
\NotesBegin
\NoteItem{Ochre}{SLIP}{\SA{सप्तषष्टिरार्याः} (\emph{67 āryā verses})}{The chapter totals 68 verses in the 1902 print because 2.63 (on yogas, absent from this verse's topic list) is included despite being missing from Pṛthūdaka's commentary (Dvivedin p. 57, read from the page image); without 2.63, the chapter has 67 āryā verses including this closing verse.}
\NotesEnd
\BGChapter{3}{CHAPTER 3}{\SA{त्रिप्रश्न}}{Tripraśna}{The Three Questions}{Cardinal directions, geographical latitude, gnomon shadows, ascensional differences, local rising times, the ascendant, and finding time from shadow and shadow from time.}{Ch. 3 · Three Questions}
\VerseBi{3.1}{\SA{पूर्वापरयोर्बिन्दू} \SA{तुल्यच्छायाग्रयोर्दिगपराऽऽद्यः} \SA{।}\\
\SA{पूर्वान्यः} \SA{क्रान्तिवशात्} \SA{तन्मध्याच्छङ्कुतलमितरे} \mbox{\SA{॥}~\SA{१}~\SA{॥}}}{The two points for east and west are the tips of two equal shadows. The first is the west direction, and the other is east, according to the declination. From their midpoint to the base of the gnomon lie the other two directions.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{क्रान्तिवशात्} (\emph{according to the declination})}{Between the forenoon and afternoon equal shadows, the Sun's declination changes slightly, so the afternoon point marks due east only after accounting for that change. Also, if the midpoint of the two equal shadow tips coincides with the base of the gnomon (when the Sun crosses the prime vertical at that altitude), the midpoint and base do not define a separate north-south line.}
\NotesEnd
\VerseBi{3.2}{\SA{त्रिच्छायाग्रजमत्स्य}\allowbreak{}\SA{द्वयमध्यगसू}\allowbreak{}\SA{त्रयोर्युतिर्यत्र} \SA{।}\\
\SA{सोत्तरगोले} \SA{याम्या} \SA{शङ्कुतलाद्दक्षिणे} \SA{सौम्या} \mbox{\SA{॥}~\SA{२}~\SA{॥}}}{Form two fish figures from three shadow tips and draw two cords through their middles. Where those two cords meet, that point lies south from the base of the gnomon in the northern hemisphere, and north in the southern.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{मत्स्यद्वय} (\emph{two fish figures})}{Literally ``a pair of fish'' (matsya), the pointed oval formed by two intersecting arcs of equal radius used to draw the perpendicular bisector of a segment.}
\NoteItem{Sea}{TERM}{\SA{उत्तरगोले} ... \SA{दक्षिणे} (\emph{in the northern hemisphere ... in the southern})}{Refers to the Sun's hemisphere north or south of the celestial equator (northern or southern declination), not the observer's terrestrial hemisphere.}
\NoteItem{Ink}{MATH}{\SA{त्रिच्छायाग्रजमत्स्य}\allowbreak{}\SA{द्वयमध्यगसू}\allowbreak{}\SA{त्रयोर्युतिर्यत्र} (\emph{Form two fish figures from three shadow tips and draw two cords through their middles. Where those two cords meet})}{The true path of the shadow tip is a hyperbola (or a straight line at the equinox), not a circle, so the circumcenter of three shadow tips lies exactly on the meridian only when the observations are symmetric about noon. Near noon, the center of curvature y\_C = -g cos(φ) / (cos(φ - δ) sin(δ)) always lies south of the gnomon for δ > 0 and north for δ < 0 (while cos(φ - δ) > 0).}
\NotesEnd
\VerseBi{3.3}{\SA{छायाग्रभ्रमरेखा} \SA{सूत्रयुतेर्वृत्तपरिधिरग्रस्पृक्} \SA{।}\\
\SA{मध्यच्छायाऽन्तरमुदगितरद्वा} \SA{शङ्कुमण्डलयोः} \mbox{\SA{॥}~\SA{३}~\SA{॥}}}{The circumference of the circle drawn from the intersection of the cords to touch the shadow tips is the path of the shadow tip. The midday shadow is the distance, north or south, between the gnomon and the circle.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{छायाग्रभ्रमरेखा} \SA{सूत्रयुतेर्वृत्तपरिधिरग्रस्पृक्} (\emph{The circumference of the circle drawn from the intersection of the cords to touch the shadow tips is the path of the shadow tip})}{Circular approximation to the shadow-tip hyperbola, accurate near noon and for small declinations or latitudes.}
\NotesEnd
\VerseBi{3.4}{\SA{छायावृत्तेऽर्काग्रा} \SA{कर्णगुणा} \SA{व्यासदलहृताऽर्काग्रा} \SA{।}\\
\SA{विषुवच्छाया} \SA{याम्या} \SA{तदन्तरैक्यं} \SA{भुजोऽस्याग्रे} \mbox{\SA{॥}~\SA{४}~\SA{॥}}}{Multiply the Sine of the Sun's amplitude by the hypotenuse and divide by the Radius to get the Sine of the Sun's amplitude in the shadow circle. The equinoctial shadow is south. Their difference or sum is the base. At its tip,}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{विषुवच्छाया} \SA{याम्या} \SA{तदन्तरैक्यं} \SA{भुजः} (\emph{The equinoctial shadow is south. Their difference or sum is the base})}{Assumes a northern terrestrial latitude. Taking the shadow tip as center (as in 3.06), the gnomon lies south at the equinox, so you take the difference when the Sun's declination is north (opposite directions) and the sum when south (same direction), matching the exact southward coordinate y = s\_eq - K sin(δ)/cos(φ) of the gnomon from the shadow tip.}
\NotesEnd
\VerseBi{3.5}{\SA{शङ्कुः} \SA{प्राच्यपरायाश्छायाभुजकृतिविशेषमूलं} \SA{यत्} \SA{।}\\
\SA{तत्} \SA{प्राच्यपरा} \SA{छायाभुजाग्रयोरन्तरं} \SA{कोटिः} \mbox{\SA{॥}~\SA{५}~\SA{॥}}}{away from the east-west line, stands the gnomon. The square root of the difference of the squares of the shadow and the base is the east-west upright, the distance between the tips of the shadow and the base.}
\VerseBi{3.6}{\SA{दिङ्मध्ये} \SA{छायाग्रं} \SA{कृत्वा} \SA{शङ्कोर्यथादिशं} \SA{भ्रमणम्} \SA{।}\\
\SA{दिङ्मध्यस्थितशङ्कोश्छायाग्रं} \SA{भ्रमति} \SA{विपरीतम्} \mbox{\SA{॥}~\SA{६}~\SA{॥}}}{Put the tip of the shadow at the center of the directions, and the gnomon moves according to the direction. When the gnomon stands at the center of the directions, the tip of the shadow moves in the opposite direction.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{यथादिशं} \SA{भ्रमणम्} (\emph{moves according to the direction})}{With the shadow tip fixed at the center of the directions, the gnomon lies in the same direction from the tip as the Sun does from the zenith (south at equinox noon in northern latitudes, matching 3.04).}
\NotesEnd
\VerseBi{3.7}{\SA{शङ्कुर्लम्बश्छायाक्षज्या} \SA{तद्वर्गसंयुतेर्मूलम्} \SA{।}\\
\SA{विषुवति} \SA{विषुवत्कर्णश्छायाकर्णोऽन्यदा} \SA{शङ्कुः} \mbox{\SA{॥}~\SA{७}~\SA{॥}}}{At the equinox, the gnomon is the Sine of the colatitude, and the shadow is the Sine of the latitude. The square root of the sum of their squares is the equinoctial hypotenuse at the equinox, and the hypotenuse of the shadow at any other time. The gnomon}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{लम्बः} (\emph{Sine of the colatitude})}{Brahmagupta uses lamba (literally ``colatitude'' or ``perpendicular'') here and in 3.31, and avalambaka in 3.26, to mean lambajyā, the Sine of the colatitude.}
\NotesEnd
\VerseBi{3.8}{\SA{उन्नतजीवा} \SA{कोटिश्छाया} \SA{दृग्ज्या} \SA{भुजो} \SA{नतज्या} \SA{वा} \SA{।}\\
\SA{कर्णश्छायावृत्ते} \SA{व्यासार्धं} \SA{द्वयमतोऽन्यत्र} \mbox{\SA{॥}~\SA{८}~\SA{॥}}}{is the Sine of the altitude, the upright. The shadow is the Sine of the zenith distance, the base, or the Sine of the zenith inclination. In the shadow circle, the hypotenuse is the Radius. Outside it, the same holds for the pair.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{नतज्या} (\emph{Sine of the zenith inclination})}{Literally ``Sine of the bent-down arc'', a synonym of dṛgjyā (Sine of the zenith distance).}
\NoteItem{Ink}{MATH}{\SA{द्वयमतोऽन्यत्र} (\emph{Outside it, the same holds for the pair})}{Elliptical phrase (``outside this, the pair''); read from the page image (1902 print, p. 63), Sudhākara Dvivedī explains that outside the shadow circle too, any pair of upright and base is conceived in the circle whose radius is the square root of the sum of their squares (such as the standard Radius circle used in 3.09-3.12).}
\NotesEnd
\VerseBi{3.9}{\SA{शङ्कुच्छायाकृत्योस्त्रि}\allowbreak{}\SA{ज्याकृतितत्समा}\allowbreak{}\SA{सगुणहृतयोः} \SA{।}\\
\SA{मूले} \SA{लम्बाक्षज्ये} \SA{तदंशकास्तद्धनुर्भागाः} \mbox{\SA{॥}~\SA{९}~\SA{॥}}}{Multiply the squares of the gnomon and the shadow by the square of the Radius, and divide each by the sum of those two squares. Their square roots are the Sine of the colatitude and the Sine of the latitude. Their degrees are the degrees of their arcs.}
\VerseBi{3.10}{\SA{विषुवत्कर्णहृते} \SA{वा} \SA{शङ्कुच्छायाहते} \SA{पृथक्} \SA{त्रिज्ये} \SA{।}\\
\SA{अक्षज्येतरजीवे} \SA{लम्बाक्षांशोत्क्रमज्योने} \mbox{\SA{॥}~\SA{१०}~\SA{॥}}}{Or multiply the Radius separately by the gnomon and by the shadow, and divide by the equinoctial hypotenuse. Or subtract the Versed Sines of the degrees of colatitude and geographical latitude from the Radius to get the Sine of the latitude and the other Sine.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{अक्षज्येतरजीवे} \SA{लम्बाक्षांशोत्क्रमज्योने} (\emph{subtract the Versed Sines of the degrees of colatitude and geographical latitude from the Radius to get the Sine of the latitude and the other Sine})}{In the first rule, R g / K\_eq = Sine of colatitude and R s\_eq / K\_eq = Sine of latitude. In the second rule, R - Versed Sine(90° - φ) = Sine of latitude and R - Versed Sine(φ) = Sine of colatitude.}
\NotesEnd
\VerseBi{3.11}{\SA{नवतेर्लम्बाक्षांशान्} \SA{प्रोह्य} \SA{ज्या} \SA{वेतराऽक्षलम्बज्ये} \SA{।}\\
\SA{शङ्कुच्छायागुणिते} \SA{छायाद्वादशहृते} \SA{वान्ये} \mbox{\SA{॥}~\SA{११}~\SA{॥}}}{Or subtract the degrees of colatitude or geographical latitude from 90, and the Sine of the remainder is the other Sine. Or multiply the Sine of the latitude by the gnomon and divide by the shadow, or multiply the Sine of the colatitude by the shadow and divide by 12, to get the other Sine.}
\VerseBi{3.12}{\SA{लम्बाक्षज्यावर्गं} \SA{प्रोह्य} \SA{त्रिज्याकृतेः} \SA{पदं} \SA{वान्या} \SA{।}\\
\SA{अन्यत्र} \SA{सर्वदोन्नतनतजीवांशानयनमेवम्} \mbox{\SA{॥}~\SA{१२}~\SA{॥}}}{Or subtract the square of the Sine of the colatitude or the Sine of the latitude from the square of the Radius, and take the square root to get the other Sine. At any other time, you always find the Sines and degrees of the altitude and zenith distance in this same way.}
\VerseBi{3.13}{\SA{इष्टदिनार्धनतां}\allowbreak{}\SA{शक्रान्त्यंशैक्यान्तरं} \SA{क्रियतुलादौ} \SA{।}\\
\SA{अक्षांशा} \SA{याम्यायां} \SA{छायायामन्तरमजादौ} \mbox{\SA{॥}~\SA{१३}~\SA{॥}}}{Take the degrees of zenith distance at any chosen midday and the degrees of declination. Their sum in the six signs beginning with Aries, or their difference in the six signs beginning with Libra, gives the degrees of geographical latitude. When the shadow is south in the six signs beginning with Aries, take their difference.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{क्रियतुलादौ} (\emph{in the six signs beginning with Aries ... in the six signs beginning with Libra})}{kriya is a loanword from Greek krios (``ram'') for Aries. kriyādi and tulādi denote the two halves of the zodiac (Aries through Virgo, northern declination, and Libra through Pisces, southern declination).}
\NoteItem{Ink}{MATH}{\SA{इष्टदिनार्धनतां}\allowbreak{}\SA{शक्रान्त्यंशैक्यान्तरं} \SA{क्रियतुलादौ} (\emph{Take the degrees of zenith distance at any chosen midday and the degrees of declination. Their sum in the six signs beginning with Aries, or their difference in the six signs beginning with Libra, gives the degrees of geographical latitude})}{Assumes a northern terrestrial latitude (φ \(\ge\) 0): when the noon shadow falls north, φ = z + δ for δ > 0 and φ = z - |δ| for δ < 0, and when δ > φ so the shadow falls south, φ = δ - z.}
\NotesEnd
\VerseBi{3.14}{\SA{मेषवृषमिथुनजीवा} \SA{स्वाहोरात्रार्धचरदलप्राणान्} \SA{।}\\
\SA{प्राग्वत्} \SA{कृत्वा} \SA{स्वाधो} \SA{विशोध्य} \SA{चरखण्डकप्राणाः} \mbox{\SA{॥}~\SA{१४}~\SA{॥}}}{Compute as before the Sines, the day radii, and the prāṇas of the ascensional difference for Aries, Taurus, and Gemini. Subtract each of those ascensional differences from the one below it to get the prāṇas of the parts of the ascensional difference.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{स्वाहोरात्रार्ध} (\emph{day radii})}{Literally ``half of its own day-and-night circle'', the radius of the Sun's diurnal circle (R cos(δ), also called dyujyā).}
\NoteItem{Sea}{TERM}{\SA{चरदलप्राणान्} (\emph{prāṇas of the ascensional difference})}{Literally ``prāṇas of half the variation of daylight'', the ascensional difference ω = arcsin(tan(φ) tan(δ)) expressed in prāṇas (1 prāṇa = 1 minute of arc of equatorial rotation).}
\NoteItem{Ink}{MATH}{\SA{मेषवृषमिथुनजीवा} ... \SA{स्वाधो} \SA{विशोध्य} (\emph{for Aries, Taurus, and Gemini. Subtract each of those ascensional differences from the one below it})}{Computed at the ends of the first three signs (30°, 60°, 90°). The first value ω\_1 stands as is, followed by ω\_2 - ω\_1 and ω\_3 - ω\_2.}
\NotesEnd
\VerseBi{3.15}{\SA{मिथुनाहोरात्रार्धं} \SA{क्रियाद्यहोरात्रदलहृतं} \SA{गुणितम्} \SA{।}\\
\SA{तज्ज्याभिराप्तचापान्तराणि} \SA{लङ्कोदयप्राणाः} \mbox{\SA{॥}~\SA{१५}~\SA{॥}}}{Divide the day radius of Gemini by the day radii of the signs beginning with Aries, and multiply by their Sines. The differences of the arcs you get are the prāṇas of the rising times at Laṅkā.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{आप्तचापान्तराणि} (\emph{The differences of the arcs you get})}{Exact spherical formula R sin(α) = (R cos(ε))(R sin(λ)) / (R cos(δ)) for λ = 30°, 60°, 90°. As in 3.14, the first arc α\_1 stands for Aries, then α\_2 - α\_1 for Taurus and α\_3 - α\_2 for Gemini.}
\NotesEnd
\VerseBi{3.16}{\SA{ज्यावर्गात्} \SA{क्रान्तिज्यावर्गोनात्तत्पदाहता} \SA{त्रिज्या} \SA{।}\\
\SA{स्वाहोरात्रार्धहृता} \SA{चाधश्चापान्तराण्यथवा} \mbox{\SA{॥}~\SA{१६}~\SA{॥}}}{Or subtract the square of the Sine of the declination from the square of the Sine, multiply the Radius by the square root of that difference, and divide by the day radius. Find their arcs and subtract each from the one below it.}
\VerseBi{3.17}{\SA{स्वचरासुभिरूनयुताः} \SA{क्रमोत्क्रमस्थैः} \SA{क्रमोत्क्रमन्यस्ताः} \SA{।}\\
\SA{उदयप्राणा} \SA{व्यस्ताश्चार्कं} \SA{तात्कालिकं} \SA{कृत्वा} \mbox{\SA{॥}~\SA{१७}~\SA{॥}}}{Set down the Laṅkā rising times in direct and reverse order. Diminish the first three and increase the next three by their own prāṇas of the ascensional difference, standing in direct and reverse order. These, and the same reversed, are the prāṇas of the rising times. Compute the Sun for the given time.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{स्वचरासुभिरूनयुताः} \SA{क्रमोत्क्रमस्थैः} \SA{क्रमोत्क्रमन्यस्ताः} (\emph{Set down the Laṅkā rising times in direct and reverse order. Diminish the first three and increase the next three by their own prāṇas of the ascensional difference, standing in direct and reverse order})}{For northern latitudes, using the three Laṅkā rising times L\_1, L\_2, L\_3 and the three parts of the ascensional difference c\_1, c\_2, c\_3 from 3.14, Aries through Virgo have rising times L\_1 - c\_1, L\_2 - c\_2, L\_3 - c\_3, L\_3 + c\_3, L\_2 + c\_2, L\_1 + c\_1, and Libra through Pisces take those six in reverse order.}
\NotesEnd
\VerseBi{3.18}{\SA{रविणाऽभुक्ता} \SA{राशेः} \SA{कला} \SA{गुणाः} \SA{स्वोदयासुभिर्भक्ताः} \SA{।}\\
\SA{राशिकलाभिर्लब्धाः} \SA{प्रश्नासुभ्योऽसवः} \SA{शोध्याः} \mbox{\SA{॥}~\SA{१८}~\SA{॥}}}{Multiply the minutes of the sign not yet passed by the Sun by the prāṇas of its own rising time, and divide by the minutes in a sign. Subtract the resulting prāṇas from the prāṇas of the question.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{प्रश्नासुभ्यः} (\emph{from the prāṇas of the question})}{Literally ``prāṇas of the problem/question'', meaning the given elapsed time since sunrise in prāṇas.}
\NoteItem{Ink}{MATH}{\SA{लब्धाः} \SA{प्रश्नासुभ्योऽसवः} \SA{शोध्याः} (\emph{Subtract the resulting prāṇas from the prāṇas of the question})}{The procedure in 3.18-3.20 uses linear interpolation within each sign and assumes the given prāṇas are at least as large as the remaining rising time of the Sun's current sign. Otherwise the ascendant lies in the Sun's own sign and you add 30° \(\times\) T / U\_k directly to the Sun.}
\NotesEnd
\VerseBi{3.19}{\SA{प्रक्षिप्य} \SA{राश्यभुक्तं} \SA{शेषासुभ्यः} \SA{क्रमेण} \SA{यावन्तः} \SA{।}\\
\SA{शुध्यन्त्युदयाः} \SA{सूर्ये} \SA{तावन्तो} \SA{राशयः} \SA{क्षेप्याः} \mbox{\SA{॥}~\SA{१९}~\SA{॥}}}{Add the untraversed part of the sign to the Sun. From the remaining prāṇas, subtract in order as many rising times as can be subtracted, and add that many signs to the Sun.}
\VerseBi{3.20}{\SA{शेषात्त्रिंशद्गुणिता}\allowbreak{}\SA{दविशुद्धस्योद}\allowbreak{}\SA{यासुभिर्विभजेत्} \SA{।}\\
\SA{लब्धं} \SA{भागादि} \SA{रवौ} \SA{प्रक्षिप्य} \SA{तथाकृते} \SA{लग्नम्} \mbox{\SA{॥}~\SA{२०}~\SA{॥}}}{Multiply the remainder by 30 and divide by the rising prāṇas of the sign that could not be subtracted. Add the resulting degrees and smaller parts to the Sun. When you have done this, you have the ascendant.}
\VerseBi{3.21}{\SA{रविराश्यभुक्तलिप्तास्तदुदयगुणिता} \SA{हृता} \SA{गृहकलाभिः} \SA{।}\\
\SA{लब्धं} \SA{प्राणाः} \SA{स्थाप्याः} \SA{प्रक्षिप्यार्के} \SA{गृहाभुक्तम्} \mbox{\SA{॥}~\SA{२१}~\SA{॥}}}{Multiply the untraversed minutes of the Sun's sign by its rising time and divide by the minutes in a sign. Set aside the prāṇas you get, and add the untraversed part of the sign to the Sun.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{रविराश्यभुक्तलिप्तास्तदुदयगुणिता} \SA{हृता} \SA{गृहकलाभिः} (\emph{Multiply the untraversed minutes of the Sun's sign by its rising time and divide by the minutes in a sign})}{The procedure in 3.21-3.23 assumes the ascendant is in a later sign than the Sun. If both are in the same sign, multiply their difference in minutes by that sign's rising time and divide by 1,800. Iteration (asakṛt in 3.23) updates the Sun's longitude for the elapsed time since sunrise.}
\NotesEnd
\VerseBi{3.22}{\SA{तावत्सूर्ये} \SA{राशीन्} \SA{क्षिपेत्} \SA{समो} \SA{लग्नराशिभिर्यावत्} \SA{।}\\
\SA{क्षिप्तगृहाणां} \SA{प्राणान्} \SA{प्रक्षिप्य} \SA{स्थापितेष्वसुषु} \mbox{\SA{॥}~\SA{२२}~\SA{॥}}}{Add signs to the Sun until it equals the signs of the ascendant, and add the prāṇas of the added signs to the prāṇas you set aside.}
\VerseBi{3.23}{\SA{तदधिककलोदयवधं} \SA{राशिकलाभिर्भजेत्} \SA{फलप्राणान्} \SA{।}\\
\SA{प्रक्षिप्य} \SA{प्राणेषु} \SA{प्राणाः} \SA{सूर्योदयादसकृत्} \mbox{\SA{॥}~\SA{२३}~\SA{॥}}}{Multiply the excess minutes beyond that by the rising time of that sign, and divide by the minutes in a sign. Add the resulting prāṇas to those prāṇas, and repeat to get the prāṇas since sunrise.}
\VerseBi{3.24}{\SA{प्रागुदये} \SA{प्रश्नासुभिरूनोऽर्को} \SA{भुक्तराशिभिर्लग्नम्} \SA{।}\\
\SA{कृत्वैवमूनमर्कं} \SA{लग्नसमं} \SA{प्राग्} \SA{भवेत्} \SA{कालः} \mbox{\SA{॥}~\SA{२४}~\SA{॥}}}{Before sunrise, diminish the Sun by the prāṇas of the question using the traversed signs, and you get the ascendant. Diminish the Sun in this same way until it equals the ascendant, and you get the time before sunrise.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{प्रागुदये} \SA{प्रश्नासुभिरूनोऽर्को} \SA{भुक्तराशिभिर्लग्नम्} (\emph{Before sunrise, diminish the Sun by the prāṇas of the question using the traversed signs, and you get the ascendant})}{Reverses 3.18-3.23: use the traversed minutes of the Sun's sign and move backward through preceding signs, subtracting signs and degrees from the Sun (and inversely, accumulate rising prāṇas backward from the Sun to the ascendant).}
\NotesEnd
\VerseBi{3.25}{\SA{गतशेषाल्पस्याह्नः} \SA{सौम्येतरगोलयोश्चरार्धेन} \SA{।}\\
\SA{ऊनाधिकस्य} \SA{जीवा} \SA{स्वाहोरात्रार्धसङ्गुणिता} \mbox{\SA{॥}~\SA{२५}~\SA{॥}}}{Take the smaller of the elapsed and remaining parts of the day, and diminish it by the ascensional difference in the northern hemisphere or increase it in the southern. Take its Sine and multiply by the day radius.}
\VerseBi{3.26}{\SA{त्रिज्याहृता} \SA{युतोना} \SA{क्षितिज्यया} \SA{सौम्ययाम्ययोश्छेदः} \SA{।}\\
\SA{छेदोऽवलम्बकगुणो} \SA{व्यासार्धविभाजितः} \SA{शङ्कुः} \mbox{\SA{॥}~\SA{२६}~\SA{॥}}}{Divide that by the Radius, and add the Earth Sine in the northern hemisphere or subtract it in the southern. That is the divisor. Multiply the divisor by the Sine of the colatitude and divide by the Radius to get the Sine of the altitude.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{छेदः} (\emph{divisor})}{Literally ``divisor'' or ``cut'', Brahmagupta's technical name for the auxiliary quantity C = R sin(t \(\mp\) ω) cos(δ) \(\pm\) e = R sin(h) / cos(φ), used as the divisor in 3.28 to find the hypotenuse of the shadow.}
\NoteItem{Sea}{TERM}{\SA{अवलम्बकगुणः} (\emph{Multiply ... by the Sine of the colatitude})}{avalambaka (literally ``colatitude'' or ``perpendicular'') stands here for lambajyā, the Sine of the colatitude (R cos(φ)).}
\NoteItem{Sea}{TERM}{\SA{शङ्कुः} (\emph{Sine of the altitude})}{Here and in 3.27-3.32, Brahmagupta calls the Sine of the altitude (R sin(h), the great gnomon) simply śaṅku (``gnomon''), while the 12-digit physical gnomon is written explicitly as 12 (dvādaśa or arka).}
\NotesEnd
\VerseBi{3.27}{\SA{विषुवत्कर्णविभक्तश्छेदो} \SA{वा} \SA{द्वादशाहतः} \SA{शङ्कुः} \SA{।}\\
\SA{शङ्कुकृतिविहीनाया} \SA{व्यासार्धकृतेः} \SA{पदं} \SA{दृग्ज्या} \mbox{\SA{॥}~\SA{२७}~\SA{॥}}}{Or divide the divisor by the equinoctial hypotenuse and multiply by 12 to get the Sine of the altitude. Subtract the square of the Sine of the altitude from the square of the Radius, and the square root is the Sine of the zenith distance.}
\VerseBi{3.28}{\SA{दृग्ज्या} \SA{द्वादशगुणिता} \SA{विभाजिता} \SA{शङ्कुना} \SA{फलं} \SA{छाया} \SA{।}\\
\SA{व्यासार्धं} \SA{छेदहृतं} \SA{विषुवत्कर्णाहतं} \SA{कर्णः} \mbox{\SA{॥}~\SA{२८}~\SA{॥}}}{Multiply the Sine of the zenith distance by 12 and divide by the Sine of the altitude, and the result is the shadow. Divide the Radius by the divisor and multiply by the equinoctial hypotenuse to get the hypotenuse.}
\VerseBi{3.29}{\SA{गुणितं} \SA{वा} \SA{द्वादशभिर्व्यासार्धं} \SA{शङ्कुना} \SA{हृतं} \SA{कर्णः} \SA{।}\\
\SA{जीवा} \SA{क्षयवृद्धिज्यायुतहीना} \SA{ज्या} \SA{क्रियतुलादौ} \mbox{\SA{॥}~\SA{२९}~\SA{॥}}}{Or multiply the Radius by 12 and divide by the Sine of the altitude to get the hypotenuse. Add the Sine of decrease and increase to the Sine in the six signs beginning with Aries, or subtract it in the six signs beginning with Libra, to get the resulting Sine.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{क्षयवृद्धिज्या} (\emph{Sine of decrease and increase})}{Literally ``Sine of the decrease and increase [of daylight]'', i.e., R sin(ω) (carajyā).}
\NoteItem{Ink}{MATH}{\SA{जीवा} \SA{क्षयवृद्धिज्यायुतहीना} \SA{ज्या} \SA{क्रियतुलादौ} (\emph{Add the Sine of decrease and increase to the Sine in the six signs beginning with Aries, or subtract it in the six signs beginning with Libra, to get the resulting Sine})}{Because the Earth Sine satisfies e = (R cos(δ))(R sin(ω)) / R, factoring out (R cos(δ)) / R yields the exact identity C = (R sin(t \(\mp\) ω) \(\pm\) R sin(ω)) (R cos(δ)) / R, where the input Sine is Sin(t \(\mp\) ω) from 3.25.}
\NotesEnd
\VerseBi{3.30}{\SA{स्वाहोरात्रार्धगुणा} \SA{व्यासार्धविभाजिताऽथवा} \SA{छेदः} \SA{।}\\
\SA{शङ्क्वादि} \SA{प्राग्वज्ज्यास्वाहोरात्रा}\allowbreak{}\SA{र्धघातहृता} \mbox{\SA{॥}~\SA{३०}~\SA{॥}}}{Or multiply that Sine by the day radius and divide by the Radius to get the divisor. Find the Sine of the altitude and the rest as before. Or, divided by the product of that Sine and the day radius,}
\VerseBi{3.31}{\SA{व्यासार्धकृतिर्गुणिता} \SA{विषुवत्कर्णेन} \SA{वा} \SA{भवेत्} \SA{कर्णः} \SA{।}\\
\SA{लम्बगुणो} \SA{वा} \SA{घातः} \SA{शङ्कुर्व्यासार्धकृतिभक्तः} \mbox{\SA{॥}~\SA{३१}~\SA{॥}}}{the square of the Radius multiplied by the equinoctial hypotenuse gives the hypotenuse. Or multiply that product by the Sine of the colatitude and divide by the square of the Radius to get the Sine of the altitude.}
\VerseBi{3.32}{\SA{घातो} \SA{वाऽर्कगुणस्त्रिज्यावि}\allowbreak{}\SA{षुवत्कर्णवधहृतः} \SA{शङ्कुः} \SA{।}\\
\SA{कर्णकृतेः} \SA{संशोध्य} \SA{द्वादशवर्गं} \SA{पदं} \SA{छाया} \mbox{\SA{॥}~\SA{३२}~\SA{॥}}}{Or multiply that product by 12 and divide by the product of the Radius and the equinoctial hypotenuse to get the Sine of the altitude. Subtract the square of 12 from the square of the hypotenuse, and the square root is the shadow.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अर्कगुणः} (\emph{multiply ... by 12})}{Bhūtasaṃkhyā: arka (``Sun'') = 12 (the twelve Ādityas or suns, standing here for the 12-digit gnomon).}
\NotesEnd
\VerseBi{3.33}{\SA{अल्पाः} \SA{प्रश्नासूनां} \SA{यदि} \SA{बहवश्चरदलासवः} \SA{क्षितिजा} \SA{।}\\
\SA{हृतयोना} \SA{जीवोना} \SA{क्षयवृद्धिज्योक्तवच्छेषम्} \mbox{\SA{॥}~\SA{३३}~\SA{॥}}}{If the prāṇas of the question are fewer and the prāṇas of the ascensional difference are greater, subtract that divided Sine from the Earth Sine, or subtract the Sine from the Sine of the ascensional difference. Do the rest as already stated.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{क्षितिजा} (\emph{Earth Sine})}{Literally ``Earth-born'', a metrical synonym of kṣitijyā (Earth Sine) used to keep the preceding syllable light in the āryā meter.}
\NoteItem{Ink}{MATH}{\SA{अल्पाः} \SA{प्रश्नासूनां} \SA{यदि} \SA{बहवश्चरदलासवः} \SA{क्षितिजा} \SA{।} \SA{हृतयोना} \SA{जीवोना} \SA{क्षयवृद्धिज्या} (\emph{If the prāṇas of the question are fewer and the prāṇas of the ascensional difference are greater, subtract that divided Sine from the Earth Sine, or subtract the Sine from the Sine of the ascensional difference})}{Occurs only when the Sun has northern declination (δ > 0) and lies between the horizon and the six o'clock circle (t < ω). The Sine (jīvā) is then Sin(ω - t), and ``that divided Sine'' (hṛtayā) is Sin(ω - t) (R cos(δ)) / R.}
\NotesEnd
\VerseBi{3.34}{\SA{स्वाहोरात्रार्धमुदग्दक्षिणयोः} \SA{क्षितिजया} \SA{युतविहीनम्} \SA{।}\\
\SA{द्युदलान्त्यज्या} \SA{त्रिज्या} \SA{क्षयवृद्धिज्यायुतोनान्त्या} \mbox{\SA{॥}~\SA{३४}~\SA{॥}}}{Add the Earth Sine to the day radius in the northern hemisphere, or subtract it in the southern, and you get the midday end-Sine. Add the Sine of decrease and increase to the Radius in the northern hemisphere, or subtract it in the southern, and you get the end-Sine.}
\NotesBegin
\NoteItem{Sea}{TERM}{dyudalāntyajyā, antyā (\emph{midday end-Sine, end-Sine})}{Literally the final/extreme Sine at midday: r \(\pm\) e in the day circle and R \(\pm\) sin(cara) in the circle of Radius R.}
\NoteItem{Sea}{TERM}{kṣayavṛddhijyā (\emph{Sine of decrease and increase})}{The Sine of the ascensional difference (called caradalajīvā in 3.45), literally the Sine of the half-day's decrease and increase.}
\NoteItem{Sea}{TERM}{svāhorātrārdha (\emph{day radius})}{Literally half of the Sun's own day-and-night circle (R cos δ).}
\NotesEnd
\VerseBi{3.35}{\SA{छेदहृता} \SA{द्युदलान्त्या} \SA{दिनार्धकर्णेन} \SA{सङ्गुणा} \SA{कर्णः} \SA{।}\\
\SA{भक्ता} \SA{ज्ययाथवान्त्या} \SA{दिनार्धकर्णाहता} \SA{कर्णः} \mbox{\SA{॥}~\SA{३५}~\SA{॥}}}{Divide the midday end-Sine by the divisor and multiply by the midday shadow hypotenuse to get the hypotenuse of the shadow. Or divide the end-Sine by the Sine and multiply by the midday shadow hypotenuse to get the hypotenuse of the shadow.}
\NotesBegin
\NoteItem{Sea}{TERM}{cheda, jyā (\emph{divisor, Sine})}{Brahmagupta's technical names for r cos H \(\pm\) e (cheda) and R cos H \(\pm\) sin(cara) (jyā), related by cheda = (r/R)·jyā.}
\NotesEnd
\VerseBi{3.36}{\SA{द्युदलान्नतोत्क्रमज्यां} \SA{स्वाहोरात्रार्धसङ्गुणां} \SA{विभजेत्} \SA{।}\\
\SA{व्यासार्धेन} \SA{फलोना} \SA{द्युदलान्त्यज्याथवा} \SA{छेदः} \mbox{\SA{॥}~\SA{३६}~\SA{॥}}}{Multiply the Versed Sine of the hour angle from midday by the day radius and divide by the Radius. Subtract the result from the midday end-Sine, and you have another way to find the divisor.}
\VerseBi{3.37}{\SA{अन्त्या} \SA{नतोत्क्रमज्याहीना} \SA{ज्या} \SA{षट्} \SA{पृथक्} \SA{पृथक्} \SA{छेदः} \SA{।}\\
\SA{ज्याभ्यां} \SA{च} \SA{सह} \SA{फलानि} \SA{छायानयनानि} \SA{षट्त्रिंशत्} \mbox{\SA{॥}~\SA{३७}~\SA{॥}}}{Subtract the Versed Sine of the hour angle from the end-Sine, and you get the Sine. From the divisor together with the two Sines, 6 separately for each, the results are 36 ways of finding the shadow.}
\NotesBegin
\NoteItem{Ink}{MATH}{ṣaṭ pṛthak pṛthak chedaḥ | jyābhyāṃ ca saha phalāni chāyānayanāni ṣaṭtriṃśat (\emph{From the divisor together with the two Sines, 6 separately for each, the results are 36 ways of finding the shadow})}{Resolved from 3.25-3.37: 6 starting quantities (4 ways to form cheda: 3.25-3.26a from time, 3.36 from hour angle, and 3.30a applied to each of the two jyās; together with the 2 jyās, jyābhyām: 3.29b from time and 3.37a from hour angle, with chedaḥ as collective singular) each yield 6 shadow derivations (2 gnomon formulas times 2 shadow paths via dṛgjyā [3.27b-3.28a] or hypotenuse [3.29a, 3.32b], plus 2 direct hypotenuse formulas [3.28b/3.30b-3.31a and 3.35] via 3.32b), giving 6 x 6 = 36.}
\NotesEnd
\VerseBi{3.38}{\SA{छायाकर्णविभक्ता} \SA{विषुवत्कर्णेन} \SA{सङ्गुणा} \SA{त्रिज्या} \SA{।}\\
\SA{लब्धं} \SA{सौम्येतरयोः} \SA{क्षितिज्यया} \SA{हीनसंयुक्तम्} \mbox{\SA{॥}~\SA{३८}~\SA{॥}}}{Divide the Radius by the hypotenuse of the shadow and multiply by the equinoctial hypotenuse. Diminish the quotient by the Earth Sine in the northern hemisphere, or increase it by the Earth Sine in the southern.}
\VerseBi{3.39}{\SA{गुणितं} \SA{व्यासार्धेन} \SA{स्वाहोरात्रार्धभक्तमाप्तधनुः} \SA{।}\\
\SA{उत्तरगोले} \SA{युक्तं} \SA{याम्ये} \SA{हीनं} \SA{चरप्राणैः} \mbox{\SA{॥}~\SA{३९}~\SA{॥}}}{Multiply this by the Radius and divide by the day radius. Take the arc of that quotient, and add the prāṇas of the ascensional difference in the northern hemisphere, or subtract them in the southern.}
\VerseBi{3.40}{\SA{दिनगतशेषप्राणाः} \SA{प्रागपरदिनार्धयोर्विशोध्याप्तम्} \SA{।}\\
\SA{व्यासार्धात्} \SA{शेषोत्क्रमजीवाचापं} \SA{नताः} \SA{प्राणाः} \mbox{\SA{॥}~\SA{४०}~\SA{॥}}}{Those are the elapsed prāṇas of the day in the eastern half of the day, or the remaining prāṇas in the western half. Subtract that quotient from the Radius. The arc of the remainder, taken as a Versed Sine, is the prāṇas of the hour angle.}
\VerseBi{3.41}{\SA{स्वाहोरात्रार्धेन} \SA{छायाकर्णाहतेन} \SA{भक्तायाः} \SA{।}\\
\SA{विषुवत्कर्णगुणाया} \SA{व्यासार्धकृतेः} \SA{फलं} \SA{सौम्ये} \mbox{\SA{॥}~\SA{४१}~\SA{॥}}}{Multiply the square of the Radius by the equinoctial hypotenuse, and divide by the day radius multiplied by the hypotenuse of the shadow. With this result, in the northern hemisphere,}
\VerseBi{3.42}{\SA{क्षयवृद्धिज्याहीनं} \SA{युक्तं} \SA{याम्ये} \SA{धनुश्चरप्राणैः} \SA{।}\\
\SA{सौम्ये} \SA{युतं} \SA{विहीनं} \SA{याम्ये} \SA{प्रागपरयोः} \SA{प्राणाः} \mbox{\SA{॥}~\SA{४२}~\SA{॥}}}{subtract the Sine of decrease and increase, and in the southern hemisphere add it. Take the arc, and add the prāṇas of the ascensional difference in the northern hemisphere, or subtract them in the southern. Those are the prāṇas in the eastern and western halves of the day,}
\VerseBi{3.43}{\SA{अह्नो} \SA{गतावशेषाः} \SA{फलमन्त्याया} \SA{विशोध्य} \SA{शेषस्य} \SA{।}\\
\SA{धनुरुत्क्रमजीवाभिः} \SA{पूर्वापरयोर्नताः} \SA{प्राणाः} \mbox{\SA{॥}~\SA{४३}~\SA{॥}}}{elapsed and remaining of the day. Subtract that result from the end-Sine, and find the arc of the remainder from the Versed Sines. Those are the prāṇas of the hour angle in the eastern and western halves of the day.}
\VerseBi{3.44}{\SA{दिनदलकर्णगुणान्त्या} \SA{छायाकर्णोद्धृता} \SA{फलोनान्त्या} \SA{।}\\
\SA{शेषस्योत्क्रमजीवा} \SA{धनुर्दिनार्धान्नतप्राणाः} \mbox{\SA{॥}~\SA{४४}~\SA{॥}}}{Multiply the end-Sine by the midday shadow hypotenuse and divide by the hypotenuse of the shadow. Subtract the result from the end-Sine. The arc of the remainder, taken as a Versed Sine, is the prāṇas of the hour angle from midday.}
\VerseBi{3.45}{\SA{चरदलजीवोना}\allowbreak{}\SA{धिकफलक्रम}\allowbreak{}\SA{ज्याधनुश्चरार्धेन} \SA{।}\\
\SA{युतहीनं} \SA{पूर्वाह्णे} \SA{दिवसगतं} \SA{शेषमपराह्णे} \mbox{\SA{॥}~\SA{४५}~\SA{॥}}}{Diminish or increase that result by the Sine of the ascensional difference, and take its arc as a direct Sine. Add or subtract the ascensional difference, and you get the elapsed part of the day in the forenoon, or the remaining part in the afternoon.}
\NotesBegin
\NoteItem{Ink}{MATH}{caradalajīvonādhika ... carārdhena yutahīnam (\emph{Diminish or increase that result by the Sine of the ascensional difference ... Add or subtract the ascensional difference})}{Unstated hemisphere correspondence (as in 3.42): subtract caradalajīvā and add carārdha in the northern hemisphere; add caradalajīvā and subtract carārdha in the southern.}
\NoteItem{Sea}{TERM}{kramajyā (\emph{direct Sine})}{Literally ``ordered Sine'' (the standard Sine, contrasted with utkramajyā, the Versed Sine); carārdha is literally half the day's difference (the ascensional difference).}
\NotesEnd
\VerseBi{3.46}{\SA{उत्क्रमजीवाभ्यधिकक्रमज्यया} \SA{संयुतं} \SA{धनुर्धनुषा} \SA{।}\\
\SA{व्यस्तविशुद्धौ} \SA{हीनाश्चरासवः} \SA{पूर्ववच्छेषम्} \mbox{\SA{॥}~\SA{४६}~\SA{॥}}}{The Versed Sine is the Radius plus the direct Sine of the excess, and the arc is 90 degrees plus the arc of the excess. When the subtraction is reversed, subtract the arc from the prāṇas of the ascensional difference, and do the rest as before.}
\NotesBegin
\NoteItem{Ink}{MATH}{utkramajīvābhyadhikakramajyayā saṃyutaṃ dhanur dhanuṣā ... vyastaviśuddhau (\emph{The Versed Sine is the Radius plus the direct Sine of the excess, and the arc is 90 degrees plus the arc of the excess ... When the subtraction is reversed})}{Read from the page image (scan p. 75, Sudhākara Dvivedī): Brahmagupta leaves both Radius R and 90° (5,400 prāṇas) implicit for the northern-hemisphere case H > 90° (t < c), giving both vers(H) = R + R sin(H - 90°) (used in 3.36-3.37) and H = 90° + arcsin((V - R)/R) (used in 3.40, 3.43, 3.44); in the reversed subtraction (e - C or sin(c) - J), the resulting arc (c - t) is subtracted from c to yield t.}
\NotesEnd
\VerseBi{3.47}{\SA{दिनमध्यार्कक्रान्त्य}\allowbreak{}\SA{क्षभागयोगान्तरं} \SA{समान्यदिशोः} \SA{।}\\
\SA{नतभागा} \SA{नतभागान्नवतेः} \SA{प्रोह्योन्नताः} \SA{शेषाः} \mbox{\SA{॥}~\SA{४७}~\SA{॥}}}{Take the difference of the degrees of the midday Sun's declination and the geographical latitude when they are in the same direction, or their sum when in opposite directions. Those are the degrees of zenith distance. Subtract the degrees of zenith distance from 90, and the remaining degrees are the altitude.}
\NotesBegin
\NoteItem{Ink}{MATH}{yogāntaraṃ samānyadiśoḥ (\emph{difference ... when they are in the same direction, or their sum when in opposite directions})}{Sanskrit places yogāntara (``sum or difference'') and samānyadiśoḥ (``same or different directions'') in inverted order for meter; astronomically, midday zenith distance is |φ - δ| for the same direction and φ + |δ| for opposite directions.}
\NotesEnd
\VerseBi{3.48}{\SA{नतभागज्या} \SA{द्वादशगुणोन्नतांशज्यया} \SA{हृता} \SA{लब्धम्} \SA{।}\\
\SA{इष्टदिनार्धच्छाया} \SA{यथोक्तकरणैर्दिनार्धाद्वा} \mbox{\SA{॥}~\SA{४८}~\SA{॥}}}{Multiply the Sine of the degrees of zenith distance by 12 and divide by the Sine of the degrees of altitude. The quotient is the midday shadow for the desired day. Or find it from half the day by the rules already stated.}
\VerseBi{3.49}{\SA{उन्नतजीवाभक्तं} \SA{व्यासार्धं} \SA{द्वादशाहतं} \SA{कर्णः} \SA{।}\\
\SA{मध्यच्छाया} \SA{कर्णद्वादशकृत्यन्तरपदं} \SA{वा} \mbox{\SA{॥}~\SA{४९}~\SA{॥}}}{Multiply the Radius by 12 and divide by the Sine of the altitude, and you get the hypotenuse. Or take the square root of the difference between the squares of the hypotenuse and 12, and you get the midday shadow.}
\VerseBi{3.50}{\SA{द्युदलान्त्या} \SA{ज्या} \SA{छेदो} \SA{मध्यच्छाया} \SA{यथोक्तकरणैर्वा} \SA{।}\\
\SA{अन्त्याज्याछेदाद्यैर्मध्यच्छायाथवा} \SA{बहुधा} \mbox{\SA{॥}~\SA{५०}~\SA{॥}}}{Or take the midday end-Sine as the divisor and find the midday shadow by the rules already stated. Or find the midday shadow in many ways with the end-Sine, the Sine, the divisor, and the rest.}
\NotesBegin
\NoteItem{Ink}{MATH}{dyudalāntyā jyā chedo ... antyājyāchedādyaiḥ (\emph{take the midday end-Sine as the divisor ... with the end-Sine, the Sine, the divisor, and the rest})}{At midday the hour angle is zero (Versed Sine = 0), so dyudalāntyā jyā (= dyudalāntyajyā, r \(\pm\) e) equals cheda and antyā (R \(\pm\) k) equals jyā (antyājyā can also be read as a single compound ``end-Sine'' parallel to dyudalāntyā jyā), yielding 15 midday-shadow derivations from 3.26-3.32 (5 from cheda directly, 5 from cheda = antyā·r/R, and 5 directly from antyā as jyā, excluding 3.35 which uses the midday hypotenuse itself).}
\NotesEnd
\VerseBi{3.51}{\SA{विषुवत्कर्णेन} \SA{गुणा} \SA{विषुवच्छायाहृतोत्तरा} \SA{क्रान्तिः} \SA{।}\\
\SA{यद्यूनाक्षज्यायाः} \SA{शङ्कुः} \SA{सममण्डलस्थेऽर्के} \mbox{\SA{॥}~\SA{५१}~\SA{॥}}}{Multiply the Sine of the northern declination by the equinoctial hypotenuse and divide by the equinoctial shadow. If the Sine of the northern declination is less than the Sine of the latitude, that is the gnomon when the Sun stands on the prime vertical.}
\NotesBegin
\NoteItem{Sea}{TERM}{krānti (\emph{Sine of the declination})}{Brahmagupta writes krānti as shorthand for krāntijyā (R sin δ) here and in 3.53, 3.60, 3.61, and 3.64.}
\NoteItem{Sea}{TERM}{śaṅku (\emph{gnomon})}{Used here (and in 3.55, 3.63, 3.65) for the vertical perpendicular dropped from the Sun to the horizon plane in the sphere of Radius R, equal to the Sine of the altitude R sin a.}
\NotesEnd
\VerseBi{3.52}{\SA{सूर्यज्या} \SA{जिनभागज्यया} \SA{गुणाक्षज्ययाथ} \SA{वा} \SA{भक्ता} \SA{।}\\
\SA{अग्रा} \SA{द्वादशगुणिता} \SA{विषुवच्छायाविभक्ता} \SA{वा} \mbox{\SA{॥}~\SA{५२}~\SA{॥}}}{Or multiply the Sine of the Sun by the Sine of 24 degrees and divide by the Sine of the latitude. Or multiply the Sine of the amplitude by 12 and divide by the equinoctial shadow.}
\NotesBegin
\NoteItem{Sea}{TERM}{jina (\emph{24})}{Bhūtasaṃkhyā number: the 24 Jinas (Tīrthaṅkaras), giving Brahmagupta's obliquity of the ecliptic, 24 degrees (also in 3.61).}
\NoteItem{Ink}{MATH}{sūryajyā (\emph{Sine of the Sun})}{Means the Sine of the Sun's true longitude (R sin λ), under the same condition (northern declination with δ < φ) as 3.51.}
\NotesEnd
\VerseBi{3.53}{\SA{द्वादशविषुवच्छायागुणिते} \SA{पृथगक्षलम्बजीवे} \SA{वा} \SA{।}\\
\SA{क्रान्तिहृते} \SA{सममण्डलकर्णौ} \SA{प्राग्वत्} \SA{पृथक्} \SA{छाये} \mbox{\SA{॥}~\SA{५३}~\SA{॥}}}{Or multiply the Sine of the latitude by 12 and the Sine of the colatitude by the equinoctial shadow, separately, and divide each by the Sine of the declination. Both give the hypotenuse on the prime vertical, and from each, as before, you find the shadow.}
\NotesBegin
\NoteItem{Ink}{MATH}{samamaṇḍalakarṇau (\emph{Both give the hypotenuse on the prime vertical})}{Both 12(R sin φ)/(R sin δ) and s\_0(R cos φ)/(R sin δ) equal the same prime-vertical shadow hypotenuse 12 R / S\_pv (for northern declination with δ < φ); the shadow follows as sqrt(h\textasciicircum{}2 - 12\textasciicircum{}2).}
\NotesEnd
\VerseBi{3.54}{\SA{अर्काग्रावर्गोनं} \SA{त्रिज्यावर्गार्धमर्ककृतिगुणितम्} \SA{।}\\
\SA{आद्योऽन्योऽग्राद्वादश}\allowbreak{}\SA{विषुवच्छायावधो} \SA{हृतयोः} \mbox{\SA{॥}~\SA{५४}~\SA{॥}}}{Subtract the square of the Sun's Sine of the amplitude from half the square of the Radius, and multiply by the square of 12. That is the first quantity. The other is the product of the Sine of the amplitude, 12, and the equinoctial shadow. Divide both}
\NotesBegin
\NoteItem{Sea}{TERM}{arka (\emph{12})}{Bhūtasaṃkhyā number: the 12 Ādityas (Suns), standing for the 12-digit gnomon in arkakṛti (12\textasciicircum{}2 = 144); in arkāgrā earlier in the same line, arka means the Sun itself.}
\NotesEnd
\VerseBi{3.55}{\SA{विषुवच्छायाकृत्या} \SA{द्व्यगसंयुतयान्यकृतियुतादाद्यात्} \SA{।}\\
\SA{पदमन्ययुतविहीनं} \SA{सौम्येतरगोलयोः} \SA{शङ्कुः} \mbox{\SA{॥}~\SA{५५}~\SA{॥}}}{by the square of the equinoctial shadow plus 72. Add the square of the other to the first and take the square root. Increase that root by the other in the northern hemisphere, or diminish it by the other in the southern, and you get the gnomon.}
\NotesBegin
\NoteItem{Sea}{TERM}{dvyaga (\emph{72})}{Bhūtasaṃkhyā number: dvi (2) and aga (7 mountains), read right to left as 72 (12\textasciicircum{}2 / 2).}
\NotesEnd
\VerseBi{3.56}{\SA{विदिशोः} \SA{सौम्येतरयोरुत्तरगोले} \SA{पदोनयुक्तोऽन्यः} \SA{।}\\
\SA{सममण्डलदक्षिणतोऽतश्छाया} \SA{नाडिकाः} \SA{प्राग्वत्} \mbox{\SA{॥}~\SA{५६}~\SA{॥}}}{For the northern and southern intermediate directions in the northern hemisphere, take the other minus the square root, or plus it south of the prime vertical. From this, find the shadow and the nāḍikās as before.}
\NotesBegin
\NoteItem{Ink}{MATH}{padonayukto'nyaḥ samamaṇḍaladakṣiṇataḥ (\emph{take the other minus the square root, or plus it south of the prime vertical})}{Solves (s\_0\textasciicircum{}2 + 72)S\textasciicircum{}2 \(\mp\) 24 s\_0 A S = 144(R\textasciicircum{}\(\tfrac{2}{2}\) - A\textasciicircum{}2). When A < R/sqrt(2) (first quantity P > 0, root W > second quantity Q), 3.55 gives the single positive root W + Q (north hemisphere: south of the prime vertical if δ < φ, north if δ > φ) or W - Q (south hemisphere, south of the prime vertical). When A > R/sqrt(2) (P < 0, latitudes above 54.9° for ε = 24°), P is negative and W < Q, so in the northern hemisphere both Q - W (northeast/northwest) and Q + W (southeast/southwest, south of the prime vertical) are positive.}
\NotesEnd
\VerseBi{3.57}{\SA{प्राच्यपराशङ्कुत}\allowbreak{}\SA{लान्तरद्वयव्य}\allowbreak{}\SA{स्तकर्णवधविवरम्} \SA{।}\\
\SA{समदिग्विषुवच्छायान्यदिगैक्यं} \SA{कर्णविवरहृतम्} \mbox{\SA{॥}~\SA{५७}~\SA{॥}}}{Take the two distances between the east-west line and the base of the gnomon, and multiply each by the other shadow's hypotenuse. Take the difference of those two products when the distances lie in the same direction, or their sum when they lie in opposite directions, and divide by the difference of the two hypotenuses. That is the equinoctial shadow.}
\VerseBi{3.58}{\SA{छायावृत्ताग्रोना} \SA{सौम्येन} \SA{युतान्तरेण} \SA{याम्येन} \SA{।}\\
\SA{विषुवच्छायाजादिषु} \SA{तुलादिषु} \SA{तथान्तरं} \SA{हीनम्} \mbox{\SA{॥}~\SA{५८}~\SA{॥}}}{In the signs from Aries onward, subtract a northern distance from the Sine of the amplitude on the shadow-circle, or add a southern distance to it, to get the equinoctial shadow. In the signs from Libra onward, in the same way, subtract the Sine of the amplitude on the shadow-circle from the distance.}
\NotesBegin
\NoteItem{Ink}{MATH}{saumyena ... yāmyena (\emph{a northern distance ... a southern distance})}{Direction of the gnomon relative to the east-west line joining equal morning and afternoon shadow tips (equivalent to the Sun's side of the prime vertical, and opposite to the shadow tip's direction from the gnomon): s\_0 = a\_h - y when north (Aries-Virgo), s\_0 = a\_h + y when south (Aries-Virgo), and s\_0 = y - a\_h in Libra-Pisces, where a\_h = A h / R.}
\NotesEnd
\VerseBi{3.59}{\SA{इष्टच्छायावृत्ते} \SA{तदग्रयोर्यदुदयास्तमयसूत्रम्} \SA{।}\\
\SA{अनुपातात्तच्छङ्को}\allowbreak{}\SA{र्विषुवच्छायान्त}\allowbreak{}\SA{रमिहाग्रा} \mbox{\SA{॥}~\SA{५९}~\SA{॥}}}{In the circle of a desired shadow, the rising-setting line joins its two amplitude points. By proportion, the distance from that line to that gnomon is the equinoctial shadow, and the same proportion gives the Sine of the amplitude here.}
\NotesBegin
\NoteItem{Ink}{MATH}{tadagrayoḥ ... anupātāt tacchaṅkor viṣuvacchāyāntaram ihāgrā (\emph{joins its two amplitude points ... By proportion, the distance from that line to that gnomon is the equinoctial shadow, and the same proportion gives the Sine of the amplitude here})}{Read from the page image (scan p. 78, Sudhākara Dvivedī): scales the celestial horizon circle (Radius R, great gnomon S, amplitude A, śaṅkutala T = S tan φ) by 12/S = h/R to the shadow-hypotenuse circle (radius h, 12-digit gnomon 12), where the rising-setting line joins the two east and west scaled amplitude points (tadagrayoḥ), its distance to the foot of the 12-digit gnomon becomes s\_0 = 12 tan φ (equinoctial shadow), and the scaled amplitude is a\_h = A h / R.}
\NotesEnd
\VerseBi{3.60}{\SA{शङ्कुप्राच्यपरान्त}\allowbreak{}\SA{रविषुवच्छाया}\allowbreak{}\SA{ङ्गुलान्तरं} \SA{याम्ये} \SA{।}\\
\SA{उदगैक्यं} \SA{लम्बगुणं} \SA{छायाकर्णोद्धृतं} \SA{क्रान्तिः} \mbox{\SA{॥}~\SA{६०}~\SA{॥}}}{Take the difference between the distance from the gnomon to the east-west line and the digits of the equinoctial shadow when south, or their sum when north. Multiply by the Sine of the colatitude and divide by the hypotenuse of the shadow to get the Sine of the declination.}
\NotesBegin
\NoteItem{Sea}{TERM}{lamba (\emph{Sine of the colatitude})}{Shorthand for lambajyā (R cos φ), as also avalamba in 3.64 and lambaka in 3.65.}
\NoteItem{Ink}{MATH}{yāmye, udak (\emph{when south, when north})}{Same convention as 3.58: south when the gnomon lies south of the shadow's east-west line (shadow tip north of the gnomon), north when the gnomon lies north of it (shadow tip south).}
\NotesEnd
\VerseBi{3.61}{\SA{क्रान्तिर्व्यासार्धगुणा} \SA{जिनभागज्याहृता} \SA{धनुरजादौ} \SA{।}\\
\SA{कर्क्यादौ} \SA{चक्रार्धात्} \SA{प्रोह्य} \SA{तुलादौ} \SA{सचक्रार्धम्} \mbox{\SA{॥}~\SA{६१}~\SA{॥}}}{Multiply the Sine of the declination by the Radius, divide by the Sine of 24 degrees, and take the arc. Keep it as it is in the quadrant from Aries onward, subtract it from half a circle in the quadrant from Cancer onward, add half a circle in the quadrant from Libra onward,}
\VerseBi{3.62}{\SA{चक्रात्} \SA{प्रोह्य} \SA{मृगादौ} \SA{स्फुटोऽसकृद्व्यस्तमृणधनं} \SA{मध्यः} \SA{।}\\
\SA{अर्कोऽस्माद्देशान्तरयुगयाते} \SA{मध्यमाः} \SA{प्राग्वत्} \mbox{\SA{॥}~\SA{६२}~\SA{॥}}}{and subtract it from a full circle in the quadrant from Capricorn onward. That gives the true Sun. Apply the negative and positive corrections in reverse, repeatedly, and you get the mean Sun. From this, find the difference of longitude and the time elapsed in the yuga, and from those find the mean planets as before.}
\NotesBegin
\NoteItem{Sea}{TERM}{ṛṇadhana (\emph{negative and positive})}{Literally debt (ṛṇa) and wealth (dhana); here the subtractive and additive slow corrections applied iteratively in reverse to recover the mean Sun from the true Sun.}
\NotesEnd
\VerseBi{3.63}{\SA{शशिशृङ्गोन्नत्यर्थं} \SA{रात्रेर्गतशेषनाडिकाशङ्कुः} \SA{।}\\
\SA{विपरीतगोलविधिना} \SA{रात्र्यर्धार्कान्तराभिर्वा} \mbox{\SA{॥}~\SA{६३}~\SA{॥}}}{For the elevation of the Moon's horn, find the gnomon for the elapsed or remaining nāḍikās of the night by the rule for the opposite hemisphere, or with the nāḍikās between midnight and the Sun.}
\NotesBegin
\NoteItem{Ink}{MATH}{viparītagolavidhinā (\emph{by the rule for the opposite hemisphere})}{The Sun's depression below the horizon at night equals the altitude of the diametrically opposite point (declination -δ), with half-night equaling the opposite hemisphere's half-day and hour angle measured from midnight.}
\NotesEnd
\VerseBi{3.64}{\SA{क्षितिजेऽग्रा} \SA{प्राच्यपरा} \SA{क्रान्तिस्त्रिज्यागुणाऽवलम्बहृता} \SA{।}\\
\SA{द्विगुणमुदयास्तसूत्रं} \SA{तत्त्रिज्याकृतिविशेषपदम्} \mbox{\SA{॥}~\SA{६४}~\SA{॥}}}{On the horizon, in the east and west, multiply the Sine of the declination by the Radius and divide by the Sine of the colatitude to get the Sine of the amplitude. Take the square root of the difference between the squares of that Sine and the Radius, and double it, to get the rising-setting line.}
\VerseBi{3.65}{\SA{अक्षज्याशङ्कुवधा}\allowbreak{}\SA{ल्लम्बकलब्धोद}\allowbreak{}\SA{यास्तमयसूत्रात्} \SA{।}\\
\SA{दक्षिणतः} \SA{शङ्कुतलं} \SA{दिवसे} \SA{रात्रौ} \SA{तदुत्तरतः} \mbox{\SA{॥}~\SA{६५}~\SA{॥}}}{Multiply the Sine of the latitude by the gnomon and divide by the Sine of the colatitude. Measured south from the rising-setting line, that is the base of the gnomon by day. At night, it lies north of that line.}
\NotesBegin
\NoteItem{Ink}{MATH}{rātrau tad uttarataḥ (\emph{At night, it lies north of that line})}{In northern latitudes, a diurnal circle tilts southward above the horizon and northward below it, so the Sun's horizontal projection shifts south of the rising-setting line by S tan φ by day and north of it by night.}
\NotesEnd
\VerseBi{3.66}{\SA{दिग्लम्बाक्षस्वोदय}\allowbreak{}\SA{लग्नच्छायादिषू}\allowbreak{}\SA{पदिष्टेषु} \SA{।}\\
\SA{षट्षष्ट्यार्याणां} \SA{त्रिप्रश्नाध्यायस्तृतीयोऽयम्} \mbox{\SA{॥}~\SA{६६}~\SA{॥}}}{Now that direction, colatitude, geographical latitude, local rising times, ascendant, shadow, and the rest have been taught, this is the third chapter, the chapter on the three questions, of 66 āryā verses.}
\NotesBegin
\NoteItem{Sea}{TERM}{tripraśna, svodaya (\emph{the three questions, local rising times})}{tripraśna refers to the three questions of direction, place, and time; svodaya is literally ``one's own rising'', the rising times of the signs at one's own latitude.}
\NotesEnd
\BGChapter{4}{CHAPTER 4}{\SA{चन्द्रग्रहण}}{Candragrahaṇa}{Lunar Eclipses}{Angular diameters of the Moon and Earth's shadow, lunar latitude, eclipse half-duration, totality, deflection, the bite at a chosen time, and the color of the eclipsed Moon.}{Ch. 4 · Lunar Eclipses}
\VerseBi{4.1}{\SA{कालज्ञानं} \SA{प्रायः} \SA{पर्वज्ञानार्थमिष्यते} \SA{सद्भिः} \SA{।}\\
\SA{शशिभास्करग्रहणयोस्तदभिव्यक्तिः} \SA{स्फुटा} \SA{भेदैः} \mbox{\SA{॥}~\SA{१}~\SA{॥}}}{The wise seek knowledge of time chiefly to know the syzygies. In eclipses of the Moon and the Sun, that knowledge shows itself clearly through their features.}
\VerseBi{4.2}{\SA{दिग्वर्णवलनवे}\allowbreak{}\SA{लानिमीलनोन्मी}\allowbreak{}\SA{लनस्थितिविमर्दाः} \SA{।}\\
\SA{स्पर्शच्छायामोक्षग्रा}\allowbreak{}\SA{सेष्टग्रासपरिलेखाः} \mbox{\SA{॥}~\SA{२}~\SA{॥}}}{Direction, color, deflection, time, the closing, the opening, duration, totality, the touch, the shadow, the release, the bite, the bite at a chosen time, and the drawing:}
\NotesBegin
\NoteItem{Sea}{TERM}{nimīlanonmīlanasthitivimardāḥ (\emph{the closing, the opening, duration, totality})}{Eclipse phase terms: nimīlana (beginning of totality), unmīlana (end of totality), sthiti (total eclipse duration), vimarda (duration of totality).}
\NoteItem{Sea}{TERM}{sparśacchāyāmokṣagrāseṣṭagrāsaparilekhāḥ (\emph{the touch, the shadow, the release, the bite, the bite at a chosen time, and the drawing})}{Eclipse terms: sparśa (first contact), chāyā (shadow; Sudhākara Dvivedin, read from the page image, p. 82, takes this as the gnomon's shadow at the eclipse phases), mokṣa (last contact), grāsa (obscured part), iṣṭagrāsa (obscuration at a chosen time), parilekha (eclipse drawing).}
\NotesEnd
\VerseBi{4.3}{\SA{भेदाश्चतुर्दश} \SA{तयोरिन्द्वर्कग्रहणयोः} \SA{परिज्ञानात्} \SA{।}\\
\SA{यस्माद्भेदज्ञानं} \SA{तस्माद्ग्रहणे} \SA{प्रवक्ष्यामि} \mbox{\SA{॥}~\SA{३}~\SA{॥}}}{these are the 14 features of those two eclipses. Because knowing these features comes from thorough knowledge of eclipses of the Moon and the Sun, I will explain both eclipses.}
\VerseBi{4.4}{\SA{तिथिगतगम्ये} \SA{भुक्तिगुणे} \SA{भुक्त्यन्तरहृते} \SA{फलोनयुतौ} \SA{।}\\
\SA{रविशशिनौ} \SA{समलिप्तौ} \SA{पातस्तात्कालिको} \SA{भवति} \mbox{\SA{॥}~\SA{४}~\SA{॥}}}{Multiply the elapsed or remaining part of the lunar day by each daily motion and divide by the difference of the daily motions. Subtract the result from the Sun and the Moon for the elapsed part, or add it for the remaining part, and they will have the same minutes. Do the same for the node, and you get the node for that moment.}
\NotesBegin
\NoteItem{Ink}{MATH}{tithigatagamye ... pātas tātkāliko bhavati (\emph{Multiply the elapsed or remaining part of the lunar day ... you get the node for that moment.})}{The elapsed or remaining lunar day is measured in minutes of elongation; Brahmagupta stores the retrograde node as 360 degrees minus its longitude (increasing with time), so its correction takes the same sign as the Sun and Moon here and in 4.09 and 4.11.}
\NotesEnd
\VerseBi{4.5}{\SA{खत्रिघन} \SA{२७०} \SA{गुणा} \SA{व्यासार्धभाजिता} \SA{चन्द्रपातयोगज्या} \SA{।}\\
\SA{विक्षेपकलाः} \SA{सौम्याः} \SA{षड्राश्यूनेऽधिके} \SA{याम्याः} \mbox{\SA{॥}~\SA{५}~\SA{॥}}}{Multiply the Sine of the sum of the Moon and the node by 270 and divide by the Radius to get the latitude in minutes. It is north when that sum is less than 6 signs, and south when it is greater.}
\NotesBegin
\NoteItem{Sea}{TERM}{khatrighana (\emph{270})}{Bhūtasaṃkhyā: kha (sky, 0) and trighana (cube of 3, 27), read right to left as 270 minutes (4 degrees 30 minutes, maximum lunar latitude); the printed text inserts the figure 270.}
\NoteItem{Ink}{MATH}{candrapātayogajyā (\emph{the Sine of the sum of the Moon and the node})}{Because the node is stored backwards as 360 degrees minus the ascending node, adding it to the Moon gives the Moon's distance from the ascending node; the rule also uses the small-angle approximation latitude = 270' sin(argument of latitude).}
\NotesEnd
\VerseBi{4.6}{\SA{रविशशिभुक्ती} \SA{भवदशगुणे} \SA{नखैः} \SA{स्वरजिनैर्हृते} \SA{माने} \SA{।}\\
\SA{तत्त्वाष्टगुणितभुक्त्योर्विवरं} \SA{षष्ट्या} \SA{हृतं} \SA{तमसः} \mbox{\SA{॥}~\SA{६}~\SA{॥}}}{Multiply the Sun's daily motion by 11 and divide by 20 to get the Sun's diameter, and multiply the Moon's daily motion by 10 and divide by 247 to get the Moon's diameter. Multiply the Sun's daily motion by 25 and the Moon's daily motion by 8, take their difference, and divide by 60 to get the diameter of the darkness.}
\NotesBegin
\NoteItem{Sea}{TERM}{bhava (\emph{11})}{Bhūtasaṃkhyā: the eleven Bhavas (Rudras).}
\NoteItem{Sea}{TERM}{nakhaiḥ (\emph{20})}{Bhūtasaṃkhyā: the twenty nails of fingers and toes.}
\NoteItem{Sea}{TERM}{svarajinaiḥ (\emph{247})}{Bhūtasaṃkhyā: svara (7 musical notes) and jina (24 Jinas), read right to left as 247.}
\NoteItem{Sea}{TERM}{tattva (\emph{25})}{Bhūtasaṃkhyā: the twenty-five Sāṃkhya principles.}
\NoteItem{Sea}{TERM}{tamasaḥ (\emph{of the darkness})}{Original tamas (darkness): the Earth's shadow cone in a lunar eclipse (also a traditional name of Rāhu).}
\NoteItem{Ink}{MATH}{tattvāṣṭaguṇitabhuktyor vivaraṃ ṣaṣṭyā hṛtaṃ tamasaḥ (\emph{Multiply the Sun's daily motion by 25 and the Moon's daily motion by 8, take their difference, and divide by 60 to get the diameter of the darkness.})}{With mean motions (Sun 59.14', Moon 790.58'), these give Sun 32.53', Moon 32.01', and shadow (8 * 790.58 - 25 * 59.14)/60 = 80.77', matching (D\_Earth / r\_Moon) - ((D\_Sun - D\_Earth) / r\_Sun).}
\NotesEnd
\VerseBi{4.7}{\SA{छाद्यच्छादकमानैक्यार्धं} \SA{विक्षेपहीनितं} \SA{छन्नम्} \SA{।}\\
\SA{सर्वग्रहणं} \SA{ग्राह्यादधिके} \SA{खण्डग्रहणमूने} \mbox{\SA{॥}~\SA{७}~\SA{॥}}}{Subtract the latitude from half the sum of the diameters of the one that is covered and the one that covers to get the covered part. If it is greater than the one that is seized, the eclipse is total. If it is less, the eclipse is partial.}
\NotesBegin
\NoteItem{Ink}{MATH}{grāhyād adhike khaṇḍagrahaṇam ūne (\emph{If it is greater than the one that is seized, the eclipse is total. If it is less, the eclipse is partial.})}{Unstated boundaries: there is no eclipse if the latitude equals or exceeds half the sum of the diameters, and if the covered part equals the eclipsed body's diameter, totality is instantaneous.}
\NotesEnd
\VerseBi{4.8}{\SA{छाद्येन} \SA{युतोनस्य} \SA{छादकमानस्य} \SA{तद्दलकृतिभ्याम्} \SA{।}\\
\SA{विक्षेपकृतिं} \SA{प्रोह्य} \SA{पदे} \SA{तिथिवत्} \SA{स्थितिविमर्दार्धे} \mbox{\SA{॥}~\SA{८}~\SA{॥}}}{Take the diameter of the one that covers, both increased and diminished by the one that is covered. Square half of each, subtract the square of the latitude from each square, and take the square roots. Treat those two roots like a lunar day to get half the duration and half of totality.}
\NotesBegin
\NoteItem{Ink}{MATH}{pade tithivat sthitivimardārdhe (\emph{Treat those two roots like a lunar day to get half the duration and half of totality.})}{Treating an arc like a lunar day means multiplying by 60 and dividing by the difference of the Moon's and Sun's daily motions to convert minutes of arc into nāḍikās; half of totality applies only to a total eclipse (when latitude does not exceed half the difference of diameters).}
\NotesEnd
\VerseBi{4.9}{\SA{षष्ट्या} \SA{विभाजिता} \SA{स्थितिविमर्ददलनाडिकागुणा} \SA{स्वगतिः} \SA{।}\\
\SA{आदौ} \SA{रविशशिपातेष्वृणमसकृत्तेषु} \SA{धनमन्ते} \mbox{\SA{॥}~\SA{९}~\SA{॥}}}{Multiply each one's own daily motion by the nāḍikās of half the duration or half of totality, and divide by 60. Take the result as negative for the Sun, the Moon, and the node at the beginning, and as positive for them at the end. Do this repeatedly.}
\NotesBegin
\NoteItem{Sea}{TERM}{ṛṇam ... dhanam (\emph{negative ... positive})}{Literally debt (ṛṇa) and wealth (dhana), Brahmagupta's standard terms for negative and positive quantities.}
\NoteItem{Ink}{MATH}{asakṛt (\emph{Do this repeatedly.})}{Because the Moon's latitude changes between mid-eclipse and the contact times, you recompute the latitude and the half-duration or half-totality iteratively from the mid-eclipse longitudes until the times converge.}
\NotesEnd
\VerseBi{4.10}{\SA{स्पर्शान्निमीलनं} \SA{स्थितिदले} \SA{विमर्दार्धहीनके} \SA{पश्चात्} \SA{।}\\
\SA{मोक्षादर्वागुन्मीलनं} \SA{विमर्दस्तयोरैक्यम्} \mbox{\SA{॥}~\SA{१०}~\SA{॥}}}{The closing comes after the touch by half the duration minus half of totality. The opening comes before the release by the corresponding difference. Totality is the sum of the two halves of totality.}
\NotesBegin
\NoteItem{Ink}{MATH}{mokṣād arvāg unmīlanaṃ vimardas tayor aikyam (\emph{The opening comes before the release by the corresponding difference. Totality is the sum of the two halves of totality.})}{The first interval uses the beginning half-duration and half-totality, the second uses the ending ones, and totality is the sum of the beginning and ending halves of totality.}
\NotesEnd
\VerseBi{4.11}{\SA{भुक्त्यन्तरमिष्टोन}\allowbreak{}\SA{स्थितिदलघटिकागुणं} \SA{हृतं} \SA{षष्ट्या} \SA{।}\\
\SA{बाहुः} \SA{प्राग्वत्} \SA{तत्फलहीनयुतैः} \SA{सूर्यशशिपातैः} \mbox{\SA{॥}~\SA{११}~\SA{॥}}}{Multiply the difference of the daily motions by the ghaṭikās of half the duration minus the chosen time, and divide by 60 to get the base. As before, diminish or increase the Sun, the Moon, and the node by their corresponding results.}
\NotesBegin
\NoteItem{Ink}{MATH}{iṣṭonasthitidalaghaṭikāguṇam (\emph{by the ghaṭikās of half the duration minus the chosen time})}{The chosen time is measured forward from the touch in the first half (subtracting the daily-motion corrections from mid-eclipse positions) or backward from the release in the second half (adding them).}
\NotesEnd
\VerseBi{4.12}{\SA{तात्कालिकविक्षेपः} \SA{कोटिस्तद्वर्गयुतिपदं} \SA{कर्णः} \SA{।}\\
\SA{मानैक्यार्धात्} \SA{कर्णं} \SA{विशोध्य} \SA{तात्कालिको} \SA{ग्रासः} \mbox{\SA{॥}~\SA{१२}~\SA{॥}}}{From them, find the latitude for that moment as the upright. Take the square root of the sum of the squares of the base and the upright to get the hypotenuse. Subtract the hypotenuse from half the sum of the diameters to get the bite for that moment.}
\VerseBi{4.13}{\SA{असकृद्ग्रासकलो}\allowbreak{}\SA{नप्रमाणयुति}\allowbreak{}\SA{दलकृतेर्विशोध्य} \SA{कृतिम्} \SA{।}\\
\SA{तात्कालिकविक्षेपस्य} \SA{शेषमूलं} \SA{कृतं} \SA{तिथिवत्} \mbox{\SA{॥}~\SA{१३}~\SA{॥}}}{Subtract the minutes of the bite from half the sum of the diameters, square the result, and subtract the square of the latitude for that moment. Take the square root of the remainder and treat it like a lunar day. Do this repeatedly.}
\NotesBegin
\NoteItem{Sea}{TERM}{pramāṇa (\emph{diameters})}{Here pramāṇa is used as a synonym of māna (diameter), not the first term of the rule of three.}
\NoteItem{Ink}{MATH}{asakṛt ... kṛtaṃ tithivat (\emph{treat it like a lunar day. Do this repeatedly.})}{The iteration updates the Sun, Moon, and node from mid-eclipse using the trial time interval (negative before middle, positive after middle) to refine the latitude until convergence; the bite must not exceed the maximum bite at mid-eclipse.}
\NotesEnd
\VerseBi{4.14}{\SA{प्रग्रहणस्थित्यर्धात्} \SA{प्रोह्य} \SA{प्रग्रहणतो} \SA{भवति} \SA{कालः} \SA{।}\\
\SA{मौक्षे} \SA{विशोध्य} \SA{मोक्षस्थित्यर्धात्} \SA{प्राग्} \SA{भवेन्मोक्षात्} \mbox{\SA{॥}~\SA{१४}~\SA{॥}}}{Subtract that result from the half-duration of the touch to get the time after the touch. For the release phase, subtract it from the half-duration of the release to get the time before the release.}
\VerseBi{4.15}{\SA{स्फुटतिथ्यन्ते} \SA{मध्यं} \SA{प्रग्रहणं} \SA{स्थितिदलोनकेऽभ्यधिके} \SA{।}\\
\SA{मोक्षो} \SA{निमीलनोन्मीलने} \SA{विमर्दार्धहीनयुते} \mbox{\SA{॥}~\SA{१५}~\SA{॥}}}{The middle comes at the end of the true lunar day. Subtract half the duration from that time to get the touch, and add half the duration to get the release. Subtract half of totality from it to get the closing, and add half of totality to get the opening.}
\NotesBegin
\NoteItem{Ink}{MATH}{sphuṭatithyante madhyam (\emph{The middle comes at the end of the true lunar day.})}{Brahmagupta sets mid-eclipse at exact opposition; in strict geometry, closest approach shifts slightly when the Moon's latitude is changing.}
\NotesEnd
\VerseBi{4.16}{\SA{प्राक्} \SA{पश्चान्नतविषुवज्ययोर्वधात्} \SA{त्रिज्ययाप्तचापांशैः} \SA{।}\\
\SA{उत्तरयाम्यैः} \SA{पूर्वा} \SA{विषुवद्वृत्तत्रिभे} \SA{ग्राह्या} \mbox{\SA{॥}~\SA{१६}~\SA{॥}}}{In the east and in the west, multiply the Sine of the hour angle by the Sine of the geographical latitude, divide by the Radius, and take the arc in degrees. By those degrees, north in the east and south in the west, take the east point at 3 signs on the celestial equator}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{विषुवज्ययोर्} (\emph{the Sine of the geographical latitude})}{Literally the equinoctial Sine (viṣuvajyā, from viṣuva + jyā, also spelled viṣuvajjyā), meaning the Sine of the geographical latitude, which equals the Sine of the Sun's noon zenith distance at the equinox.}
\NoteItem{Sea}{TERM}{\SA{उत्तरयाम्यैः} \SA{पूर्वा} \SA{विषुवद्वृत्तत्रिभे} \SA{ग्राह्या} (\emph{north in the east and south in the west, take the east point at 3 signs on the celestial equator})}{The 1497 MS and 1966 edition read instrumental uttarayāmyaiḥ (agreeing with cāpāṃśaiḥ) and compound viṣuvadvṛttatribhe (``at 3 signs on the celestial equator'', i.e. 90° east along the equinoctial circle, displaced from the prime vertical samamaṇḍalāt in 4.17); the 1902 print had uttarayāmye and ablative viṣuvadvṛttāt.}
\NoteItem{Ink}{MATH}{\SA{नतविषुवज्ययोर्वधात्} \SA{त्रिज्ययाप्तचापांशैः} (\emph{multiply the Sine of the hour angle by the Sine of the geographical latitude, divide by the Radius, and take the arc in degrees})}{Brahmagupta divides by the Radius instead of the day radius (R cos declination), which Sudhākara Dvivedin (read from the page image, p. 87) notes is a simplified rule; it is exact on the celestial equator and approximate at nonzero declination.}
\NotesEnd
\VerseBi{4.17}{\SA{सममण्डलाद्विषुवतो} \SA{ग्राह्यात्} \SA{त्रिगृहाधिकादुदग्याम्यैः} \SA{।}\\
\SA{क्रान्त्यंशैरपमण्ड}\allowbreak{}\SA{लपूर्वास्याश्चन्द्रविक्षेपः} \mbox{\SA{॥}~\SA{१७}~\SA{॥}}}{from the prime vertical. From the celestial equator, locate the east point of the ecliptic by the northern or southern degrees of declination of the one that is seized increased by 3 signs. From this east point lies the Moon's latitude.}
\NotesBegin
\NoteItem{Sea}{TERM}{apamaṇḍalapūrvā (\emph{the east point of the ecliptic})}{Literally the east point of the declination circle (apamaṇḍala, the ecliptic).}
\NoteItem{Ink}{MATH}{asyāś candravikṣepaḥ (\emph{From this east point lies the Moon's latitude.})}{With the plural ekānyadiśām in 4.18, Brahmagupta combines the Moon's latitude as a third component with the deflections of 4.16 and 4.17 (strictly, the lunar orbit's inclination at 3 signs east uses latitude at Moon + 3 signs, and 4.17 also omits dividing by cos declination); the 1902 print (read from the page image, p. 87) instead has dual ekānyadiśoḥ in 4.18 and reads 4.17d as laying off the Moon's latitude north or south from the ecliptic's east point.}
\NotesEnd
\VerseBi{4.18}{\SA{एकान्यदिशां} \SA{युतिवियुतेर्ज्या} \SA{प्रग्रहणमध्यमोक्षेषु} \SA{।}\\
\SA{वलनं} \SA{निमीलनोन्मीलने}\allowbreak{}\SA{ष्टकालेष्वतोऽन्यदिशाम्} \mbox{\SA{॥}~\SA{१८}~\SA{॥}}}{Add those in the same direction and take the difference of those in opposite directions. The Sine of that result is the deflection at the touch, the middle, and the release, and also at the closing, the opening, and chosen times. From this comes the deflection of the other directions.}
\NotesBegin
\NoteItem{Ink}{MATH}{yutiviyuter jyā ... valanam (\emph{The Sine of that result is the deflection})}{Brahmagupta leaves the deflection as a Sine on the circle of the Radius rather than scaling it here to the circle of half the sum of the diameters (noted by Sudhākara Dvivedin, read from the page image, p. 88).}
\NoteItem{Ink}{MATH}{ato 'nyadiśām (\emph{From this comes the deflection of the other directions.})}{Because 4.16 and 4.17 define only the east point, the other three cardinal directions (west, north, south) follow from it by rotating around the circle (for example, west takes the same deflection in the opposite north-south direction).}
\NotesEnd
\VerseBi{4.19}{\SA{आद्यन्तयोः} \SA{स} \SA{धूम्रः} \SA{कृष्णः} \SA{खण्डग्रहेऽर्धतोऽभ्यधिके} \SA{।}\\
\SA{ग्रासे} \SA{स} \SA{कृष्णताम्रः} \SA{सर्वग्रहणे} \SA{कपिलवर्णः} \mbox{\SA{॥}~\SA{१९}~\SA{॥}}}{At the beginning and the end, the Moon is smoky. In a partial eclipse, it is black. When the bite is greater than half, it is blackish copper. In a total eclipse, it is tawny in color.}
\VerseBi{4.20}{\SA{मानविमर्दस्थिति}\allowbreak{}\SA{दलवलनेष्ट}\allowbreak{}\SA{ग्राससमकलाद्येषु} \SA{।}\\
\SA{चन्द्रग्रहणाध्यायो} \SA{विंशतिरार्याश्चतुर्थोऽयम्} \mbox{\SA{॥}~\SA{२०}~\SA{॥}}}{This is the fourth chapter, on lunar eclipses. It has 20 āryā verses on diameters, totality, half-duration, deflection, the bite at a chosen time, equal minutes, and the like.}
\BGChapter{5}{CHAPTER 5}{\SA{अर्कग्रहण}}{Arkagrahaṇa}{Solar Eclipses}{Parallax in longitude and latitude from the nonagesimal, corrected syzygy time, eclipse half-duration, the bite at a chosen time, and deflection for eclipses of the Sun.}{Ch. 5 · Solar Eclipses}
\VerseBi{5.1}{\SA{दृग्गणितैक्यं} \SA{न} \SA{भवति} \SA{यस्मात्} \SA{पञ्चज्यया} \SA{रविग्रहणे} \SA{।}\\
\SA{तस्माद्यथा} \SA{तदैक्यं} \SA{तथा} \SA{प्रवक्ष्यामि} \SA{तिथ्यन्ते} \mbox{\SA{॥}~\SA{१}~\SA{॥}}}{Because observation and calculation do not agree in a solar eclipse with the five Sines, I will explain how to bring them into agreement. At the end of the lunar day,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{पञ्चज्यया} (\emph{with the five Sines})}{The older method using five Sines (listed by Pṛthūdaka, quoted by Sudhākara on p. 89, read from the page image, as rising Sine, meridian Sine, Sun's gnomon Sine, dṛggati Sine, and dṛkkṣepa Sine) to compute solar eclipse parallax.}
\NoteItem{Ink}{MATH}{\SA{तिथ्यन्ते} (\emph{At the end of the lunar day})}{Specifically the end of the new-moon lunar day (true geocentric conjunction); Sudhākara (p. 89, read from the page image) notes that tithyante connects forward with 5.02.}
\NotesEnd
\VerseBi{5.2}{\SA{वित्रिभलग्नसमेऽर्के} \SA{न} \SA{लम्बनं} \SA{तदधिकोनके} \SA{भवति} \SA{।}\\
\SA{तस्य} \SA{क्रान्तिज्योदक्} \SA{यदाक्षजीवासमा} \SA{न} \SA{तदा} \mbox{\SA{॥}~\SA{२}~\SA{॥}}}{when the Sun equals the ascendant minus 3 signs, there is no parallax in longitude. It occurs when the Sun is greater or less than that. When the Sine of its northern declination equals the Sine of the geographical latitude, there is then no}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{वित्रिभलग्न} (\emph{the ascendant minus 3 signs})}{Literally the ascendant without three signs (90 degrees behind the ascendant along the ecliptic, i.e., the nonagesimal, the highest point of the ecliptic above the horizon).}
\NoteItem{Ink}{MATH}{\SA{तस्य} \SA{क्रान्तिज्योदक्} \SA{यदाक्षजीवासमा} (\emph{When the Sine of its northern declination equals the Sine of the geographical latitude})}{For an observer in the northern hemisphere, the nonagesimal lies at the zenith if and only if its northern declination equals the geographical latitude, making the ecliptic parallax in latitude zero.}
\NotesEnd
\VerseBi{5.3}{\SA{अवनतिरतोऽन्यथा} \SA{भवति} \SA{सम्भवे} \SA{तदुदयैर्विलग्नसमम्} \SA{।}\\
\SA{कृत्वा} \SA{तदुदितघटिका}\allowbreak{}\SA{स्तच्छङ्कुस्तच्चरप्राणैः} \mbox{\SA{॥}~\SA{३}~\SA{॥}}}{parallax in latitude. Otherwise it occurs. When it occurs, bring the ascendant minus 3 signs up to the ascendant by its rising times to get the ghaṭikās elapsed since it rose. Find its gnomon with its prāṇas of ascensional difference.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{तदुदयैर्विलग्नसमम्} \SA{कृत्वा} \SA{तदुदितघटिका}\allowbreak{}\SA{स्तच्छङ्कुस्तच्चरप्राणैः} (\emph{bring the ascendant minus 3 signs up to the ascendant by its rising times to get the ghaṭikās elapsed since it rose. Find its gnomon with its prāṇas of ascensional difference})}{Summing the local oblique rising times from the nonagesimal to the ascendant gives the time elapsed since the nonagesimal rose; applying the Chapter 3 gnomon-from-time rule with its ascensional difference yields its Sine of altitude (dṛggati).}
\NotesEnd
\VerseBi{5.4}{\SA{त्रिज्याकृतेश्चतुर्गुणशङ्कुहृतायाः} \SA{फलेन} \SA{भक्तायाः} \SA{।}\\
\SA{तात्कालिकार्कराशि}\allowbreak{}\SA{त्रयोनलग्नान्तरज्यायाः} \mbox{\SA{॥}~\SA{४}~\SA{॥}}}{Divide the square of the Radius by four times the gnomon. Divide the Sine of the difference between the Sun at that instant and the ascendant minus 3 signs by that quotient.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{त्रिज्याकृतेश्चतुर्गुणशङ्कुहृतायाः} \SA{फलेन} \SA{भक्तायाः} (\emph{Divide the square of the Radius by four times the gnomon. Divide the Sine of the difference between the Sun at that instant and the ascendant minus 3 signs by that quotient})}{Gives 4*(śaṅku/R)*sin(Sun - nonagesimal) ghaṭikās, since maximum horizontal parallax difference is \(\tfrac{1}{15}\) of the relative daily motion, which equals \(\tfrac{60}{15}\) = 4 ghaṭikās.}
\NotesEnd
\VerseBi{5.5}{\SA{लम्बनघटिका} \SA{लब्धं} \SA{लग्नात्} \SA{तात्कालिकात्} \SA{त्रिराश्यूनात्} \SA{।}\\
\SA{ऋणमधिकेऽर्के} \SA{हीने} \SA{धनमसकृत्} \SA{पञ्चदश्यन्ते} \mbox{\SA{॥}~\SA{५}~\SA{॥}}}{The result is the parallax in longitude in ghaṭikās. It is negative when the Sun is greater than the ascendant at that instant minus three signs, and positive when the Sun is less. Apply it repeatedly to the end of the fifteenth lunar day.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ऋण}, \SA{धन} (\emph{negative, positive})}{Literally ``debt'' (subtraction) and ``wealth'' (addition).}
\NoteItem{Ink}{MATH}{\SA{असकृत्} \SA{पञ्चदश्यन्ते} (\emph{repeatedly to the end of the fifteenth lunar day})}{The fifteenth lunar day of the dark half-month ends at true geocentric conjunction; because the ascendant and Sun change with the parallax shift, you iterate until the value converges.}
\NotesEnd
\VerseBi{5.6}{\SA{कर्णगुणाद्व्यासार्धा}\allowbreak{}\SA{द्वसुवेदविभाजितात्} \SA{फलविभक्ता} \SA{।}\\
\SA{लम्बननाड्यो} \SA{भास्करवित्रिभलग्नान्तरज्या} \SA{वा} \mbox{\SA{॥}~\SA{६}~\SA{॥}}}{Or multiply the Radius by the hypotenuse and divide by 48. Divide the Sine of the difference between the Sun and the ascendant minus 3 signs by that quotient, and you get the parallax in longitude in nāḍikās.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{वसुवेद} (\emph{48})}{Bhūtasaṃkhyā: 8 Vasus and 4 Vedas, read right to left as 48.}
\NoteItem{Ink}{MATH}{\SA{कर्णगुणाद्व्यासार्धा}\allowbreak{}\SA{द्वसुवेदविभाजितात्} (\emph{multiply the Radius by the hypotenuse and divide by 48})}{Here the hypotenuse is the shadow hypotenuse K = 12*R/śaṅku of a 12-digit gnomon for the nonagesimal, so 48/K = 4*śaṅku/R, equivalent to 5.04.}
\NotesEnd
\VerseBi{5.7}{\SA{रविशशिपातगतिकला} \SA{लम्बनघटिकागुणा} \SA{हृताः} \SA{षष्ट्या} \SA{।}\\
\SA{यदि} \SA{लम्बनमृणमूना} \SA{धनमधिकाः} \SA{स्वफललिप्ताभिः} \mbox{\SA{॥}~\SA{७}~\SA{॥}}}{Multiply the minutes of daily motion of the Sun, the Moon, and the node by the ghaṭikās of parallax in longitude, and divide by 60. If the parallax in longitude is negative, decrease the Sun, the Moon, and the node by their own resulting minutes. If it is positive, increase them by those minutes.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{रविशशिपातगतिकला} ... \SA{यदि} \SA{लम्बनमृणमूना} \SA{धनमधिकाः} (\emph{decrease the Sun, the Moon, and the node by their own resulting minutes. If it is positive, increase them by those minutes})}{Because the Moon's node moves retrograde, this same sign rule applies to the node's retrograde longitude (added to the Moon's longitude for the argument of latitude); if measured forward along the signs, the sign for the node reverses.}
\NotesEnd
\VerseBi{5.8}{\SA{अक्षज्याया} \SA{वित्रिभलग्नात्} \SA{स्वक्रान्तिरुत्तराऽर्कस्य} \SA{।}\\
\SA{इन्दोर्वा} \SA{यद्यधिकाऽवनतिः} \SA{सौम्याऽन्यथा} \SA{याम्या} \mbox{\SA{॥}~\SA{८}~\SA{॥}}}{If the Sun's or the Moon's own northern declination at the ascendant minus 3 signs is greater than the Sine of the geographical latitude, its parallax in latitude is north. Otherwise it is south.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{अक्षज्याया} ... \SA{स्वक्रान्तिरुत्तरा} ... \SA{यद्यधिका} (\emph{own northern declination at the ascendant minus 3 signs is greater than the Sine of the geographical latitude})}{Here svakrānti stands briefly for the Sine of its own declination (as in 5.02), compared with the Sine of the geographical latitude; for the Moon it includes the Moon's latitude.}
\NotesEnd
\VerseBi{5.9}{\SA{वित्रिभलग्नादुत्त}\allowbreak{}\SA{रदक्षिणविक्षे}\allowbreak{}\SA{पहीनसंयुक्तम्} \SA{।}\\
\SA{शङ्कुधनुरुत्तरायामधिकोनं} \SA{दक्षिणावनतौ} \mbox{\SA{॥}~\SA{९}~\SA{॥}}}{When the parallax in latitude is north, decrease the arc of the gnomon by the northern latitude at the ascendant minus 3 signs, or increase it by the southern latitude. When the parallax in latitude is south, increase it by the northern latitude, or decrease it by the southern.}
\VerseBi{5.10}{\SA{तज्ज्येन्दुशङ्कुराद्यः} \SA{सवितुर्दृक्क्षेपमण्डले} \SA{युक्ते} \SA{।}\\
\SA{अपमण्डलेन} \SA{भानोश्चन्द्रस्य} \SA{विमण्डलेन} \SA{युते} \mbox{\SA{॥}~\SA{१०}~\SA{॥}}}{Its Sine is the Moon's gnomon, and the first gnomon is the Sun's. The Sun's belongs to the point where the vertical circle through the highest point of the ecliptic meets the ecliptic, and the Moon's to where it meets the Moon's orbit.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{दृक्क्षेपमण्डले} (\emph{the vertical circle through the highest point of the ecliptic})}{Literally the circle of the dṛkkṣepa, the vertical great circle through the zenith and the nonagesimal perpendicular to the ecliptic.}
\NoteItem{Sea}{TERM}{\SA{अपमण्डलेन} (\emph{the ecliptic})}{Literally the declination circle (apama-maṇḍala), the Sun's path.}
\NoteItem{Sea}{TERM}{\SA{विमण्डलेन} (\emph{the Moon's orbit})}{Literally the latitude or inclined circle (vimaṇḍala) of the Moon.}
\NoteItem{Ink}{MATH}{\SA{तज्ज्येन्दुशङ्कुः} (\emph{Its Sine is the Moon's gnomon})}{Shifting the nonagesimal's altitude by the Moon's latitude treats the lunar orbit near the nonagesimal as parallel to the ecliptic; this is exact at the nonagesimal and closely approximates the Moon's parallax in latitude elsewhere.}
\NotesEnd
\VerseBi{5.11}{\SA{त्रिज्यावर्गावूनौ} \SA{स्वशङ्कुवर्गेण} \SA{तत्पदे} \SA{दृग्ज्ये} \SA{।}\\
\SA{रविशशिमध्यगतिगुणे} \SA{तिथिगुणितव्यासदलभक्ते} \mbox{\SA{॥}~\SA{११}~\SA{॥}}}{Subtract the square of each gnomon from the square of the Radius, and take the square roots to get the two Sines of the zenith distance. Multiply them by the mean daily motions of the Sun and the Moon respectively, and divide by 15 times the Radius.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{तिथि} (\emph{15})}{Bhūtasaṃkhyā: 15 lunar days in a half-month.}
\NoteItem{Ink}{MATH}{\SA{रविशशिमध्यगतिगुणे} \SA{तिथिगुणितव्यासदलभक्ते} (\emph{Multiply them by the mean daily motions of the Sun and the Moon respectively, and divide by 15 times the Radius})}{Yields the separate parallaxes in latitude of the Sun and Moon, (mean daily motion / 15) * sin(zenith distance), taking horizontal parallax as \(\tfrac{1}{15}\) of mean daily motion.}
\NotesEnd
\VerseBi{5.12}{\SA{स्वच्छायागुणिते} \SA{वा} \SA{मध्यगती} \SA{तिथिगुणस्वकर्णहृते} \SA{।}\\
\SA{फलयोर्दिक्साम्येऽन्तरमवनतिरैक्यं} \SA{दिगन्यत्वे} \mbox{\SA{॥}~\SA{१२}~\SA{॥}}}{Or multiply the two mean daily motions by their own shadows and divide by 15 times their own hypotenuses. When the two results have the same direction, their difference is the parallax in latitude. When they have opposite directions, it is their sum.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{तिथि} (\emph{15})}{Bhūtasaṃkhyā: 15 lunar days in a half-month.}
\NoteItem{Ink}{MATH}{\SA{स्वच्छायागुणिते} \SA{वा} \SA{मध्यगती} \SA{तिथिगुणस्वकर्णहृते} (\emph{multiply the two mean daily motions by their own shadows and divide by 15 times their own hypotenuses})}{For a 12-digit gnomon, shadow divided by shadow hypotenuse equals sin(zenith distance) = dṛgjyā/R, giving the same two values as 5.11.}
\NotesEnd
\VerseBi{5.13}{\SA{संयोगान्तरमवनतिशशाङ्कविक्षेपयोः} \SA{समान्यदिशोः} \SA{।}\\
\SA{स्फुटविक्षेपः} \SA{शशिवत्} \SA{स्थित्यर्धविमर्ददलनाड्यः} \mbox{\SA{॥}~\SA{१३}~\SA{॥}}}{When the parallax in latitude and the Moon's latitude have the same direction, their sum is the true latitude. When they have opposite directions, it is their difference. Find the nāḍikās of half the duration and half the totality as in a lunar eclipse.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{शशिवत्} (\emph{as in a lunar eclipse})}{Literally ``like the Moon'', referring to the lunar-eclipse rules of Chapter 4.}
\NotesEnd
\VerseBi{5.15}{\SA{प्राग्वल्लम्बनमसकृत्} \SA{तिथ्यन्तात्} \SA{स्थितिदलेन} \SA{हीनयुतात्} \SA{।}\\
\SA{अधिकोनं} \SA{तन्मध्यादृणयोरूनाधिकं} \SA{धनयोः} \SA{१४} \SA{॥}\\
\SA{यद्यधिकं} \SA{स्थित्यर्धं} \SA{तदान्तरेणान्यथोनमृणमेकम्} \SA{।}\\
\SA{अन्यद्धनं} \SA{तदैक्येनाधिकमेवं} \SA{विमर्दार्धे} \mbox{\SA{॥}~\SA{१५}~\SA{॥}}}{Find the parallax in longitude repeatedly, as before, from the end of the lunar day decreased and increased by half the duration. Compare each with the parallax at the middle. When both are negative, if the parallax for the decreased time is greater than the middle parallax, or that for the increased time is less, increase the corresponding half-duration by their difference. When both are positive, increase it by their difference if the parallax for the decreased time is less than the middle parallax, or that for the increased time is greater. Otherwise decrease the half-duration by their difference. If one parallax is negative and the other is positive, increase the half-duration by their sum. Do the same for the two half-totalities.}
\NotesBegin
\NoteItem{Ochre}{SLIP}{\SA{धनयोः} \SA{१४} \SA{॥} (\emph{When both are positive, increase it by their difference if the parallax for the decreased time is less than the middle parallax, or that for the increased time is greater.})}{The printed edition omits the double daṇḍa before verse number 14 (confirmed on p. 93, read from the page image), so verses 14 and 15 appear merged under tag BG\_5.15.}
\NoteItem{Ink}{MATH}{\SA{अधिकोनं} \SA{तन्मध्यादृणयोरूनाधिकं} \SA{धनयोः} (\emph{When both are negative, if the parallax for the decreased time is greater than the middle parallax, or that for the increased time is less})}{Treating each parallax by magnitude and sign (negative/positive), these cases implement the signed formulas S1 = S + Lm - L1 and S2 = S + L2 - Lm; because longitudinal parallax shifts from negative to positive as the Sun moves westward past the nonagesimal, opposite signs always add to the half-duration.}
\NotesEnd
\VerseBi{5.16}{\SA{स्फुटतिथ्यन्ताल्लम्बनमसकृत्} \SA{स्थित्यर्धहीनयुक्ताद्वा} \SA{।}\\
\SA{तत्स्फुटविक्षेपकृ}\allowbreak{}\SA{तस्थित्यर्धोनयु}\allowbreak{}\SA{ततिथ्यन्ते} \mbox{\SA{॥}~\SA{१६}~\SA{॥}}}{Or find the parallax in longitude repeatedly from the true end of the lunar day decreased and increased by half the duration, and apply it to the end of the lunar day decreased and increased by the half-duration computed from the true latitude at those times.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{स्फुटतिथ्यन्तात्} ... \SA{तिथ्यन्ते} (\emph{from the true end of the lunar day ... to the end of the lunar day})}{The true end of the lunar day is apparent conjunction Tm = T0 + Lm, while the end of the lunar day is geocentric conjunction T0; iterating t = (T0 -/+ S') + L updates both parallax in longitude and apparent latitude at touch and release until convergence.}
\NotesEnd
\VerseBi{5.17}{\SA{तत्स्पष्टतिथिच्छेदान्तरे} \SA{स्फुटे} \SA{स्थितिदले} \SA{विहीनयुतात्} \SA{।}\\
\SA{स्वविमर्दार्धेनासकृदेवं} \SA{स्पष्टे} \SA{विमर्दार्धे} \mbox{\SA{॥}~\SA{१७}~\SA{॥}}}{The two differences between those results and the true end of the lunar day are the two true half-durations. Do the same repeatedly from the true end of the lunar day decreased and increased by its own half-totality, and you get the two true half-totalities.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{तिथिच्छेद} (\emph{the end of the lunar day})}{Literally the cutting or boundary of the lunar day, a synonym for tithyanta.}
\NotesEnd
\VerseBi{5.18}{\SA{शशिवद्बाहुः} \SA{स्फुटविक्षेपकृतस्थितिदलेन} \SA{सङ्गुणितः} \SA{।}\\
\SA{स्पष्टस्थित्यर्धहृतो} \SA{भवति} \SA{भुजः} \SA{पूर्ववच्छेषम्} \mbox{\SA{॥}~\SA{१८}~\SA{॥}}}{Find the base as in a lunar eclipse, multiply it by the half-duration computed from the true latitude, and divide by the true half-duration. That gives you the base. The rest is as before.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{शशिवद्बाहुः} ... \SA{स्पष्टस्थित्यर्धहृतो} \SA{भवति} \SA{भुजः} (\emph{Find the base as in a lunar eclipse, multiply it by the half-duration computed from the true latitude, and divide by the true half-duration. That gives you the base})}{Rescales the lunar-eclipse longitudinal leg by the ratio of unshifted to parallax-shifted half-durations to reflect the Moon's altered apparent speed; the rest finds the distance between centers and subtracts it from half the sum of the diameters for the bite.}
\NotesEnd
\VerseBi{5.19}{\SA{ग्रासात्} \SA{कालः} \SA{प्राग्वत्} \SA{स्पष्टस्थितिदलगुणोऽसकृद्भक्तः} \SA{।}\\
\SA{स्फुटविक्षेपकृतस्थिति}- \SA{दलेन} \SA{शोध्यः} \SA{स्थितिदलात्} \SA{स्यात्} \mbox{\SA{॥}~\SA{१९}~\SA{॥}}}{Find the time from the bite as before, multiply it by the true half-duration, and divide by the half-duration computed from the true latitude. Do this repeatedly, and subtract the result from the half-duration.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{ग्रासात्} \SA{कालः} ... \SA{शोध्यः} \SA{स्थितिदलात्} \SA{स्यात्} (\emph{Find the time from the bite as before ... subtract the result from the half-duration})}{Exact inverse of 5.18, iterated as the apparent latitude varies with time; subtracting the interval from the middle from the true half-duration gives the time elapsed since touch or remaining until release.}
\NotesEnd
\VerseBi{5.20}{\SA{वलनादि} \SA{शशिवदन्यद्ग्रहणं} \SA{तैक्ष्ण्याद्रवेरनादेश्यम्} \SA{।}\\
\SA{द्वादशभागादूनं} \SA{स्वच्छत्वात्} \SA{षोडशादिन्दोः} \mbox{\SA{॥}~\SA{२०}~\SA{॥}}}{The deflection and the rest are as in a lunar eclipse. Do not predict an eclipse of the Sun of less than a twelfth part, because of the Sun's fierce brilliance. Do not predict an eclipse of the Moon of less than a sixteenth part, because of the Moon's clearness.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{तैक्ष्ण्यात्} (\emph{because of the Sun's fierce brilliance})}{Literally ``from sharpness'' (taikṣṇya), the piercing glare of the Sun.}
\NoteItem{Sea}{TERM}{\SA{स्वच्छत्वात्} (\emph{because of the Moon's clearness})}{Literally ``from limpidity or pure brightness'' (svacchatva).}
\NoteItem{Ink}{MATH}{\SA{द्वादशभागादूनं} ... \SA{षोडशादिन्दोः} (\emph{less than a twelfth part ... less than a sixteenth part})}{Fractions (\(\tfrac{1}{12}\) and \(\tfrac{1}{16}\)) of the Sun's and Moon's diameters, below which an eclipse is invisible to the naked eye.}
\NotesEnd
\VerseBi{5.21}{\SA{न} \SA{स्फुटमार्यभटादिष्वर्कग्रहणं} \SA{यतस्ततः} \SA{स्पष्टम्} \SA{।}\\
\SA{शङ्कुज्यया} \SA{कृतं} \SA{लघु} \SA{लघुतरमेवं} \SA{रविग्रहणम्} \mbox{\SA{॥}~\SA{२१}~\SA{॥}}}{Because the solar eclipse in Āryabhaṭa and the others is not exact, I have made it exact and concise with the gnomon Sine. Here is an even shorter way to find a solar eclipse.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{शङ्कुज्यया} (\emph{with the gnomon Sine})}{The Sine of altitude of the nonagesimal (śaṅku), contrasted with the five Sines (pañcajyā) of 5.01.}
\NotesEnd
\VerseBi{5.22}{\SA{लग्नात्} \SA{त्रिराशिहीनादप}\allowbreak{}\SA{क्रमाक्षांशयुति}\allowbreak{}\SA{विशेषोनात्} \SA{।}\\
\SA{भत्रितयाज्ज्या} \SA{छेदस्त्रिज्यार्धकृतेः} \SA{फलेन} \SA{हृता} \mbox{\SA{॥}~\SA{२२}~\SA{॥}}}{Take the declination of the ascendant minus 3 signs, combine it by sum or difference with the degrees of geographical latitude, and subtract the result from three signs. Its Sine is the divisor of the square of half the Radius. Divided by that quotient,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{भत्रितयात्} (\emph{three signs})}{Literally three asterisms or signs (bhatritaya), i.e., 90 degrees.}
\NoteItem{Ink}{MATH}{\SA{अपक्रमाक्षांशयुतिविशेषोनात्} \SA{भत्रितयाज्ज्या} (\emph{combine it by sum or difference with the degrees of geographical latitude, and subtract the result from three signs. Its Sine})}{Approximates the nonagesimal's zenith distance as |phi -/+ delta| (treating it as if on the meridian); dividing (R/2)\textasciicircum{}2 = R\textasciicircum{}\(\tfrac{2}{4}\) by this Sine gives the same form R\textasciicircum{}2/(4*śaṅku) as 5.04 without computing rising times.}
\NotesEnd
\VerseBi{5.23}{\SA{वित्रिभलग्नार्कान्तरजीवा} \SA{घटिकादि} \SA{लम्बनं} \SA{लब्धम्} \SA{।}\\
\SA{वित्रिभलग्नापक्र}\allowbreak{}\SA{मविक्षेपाक्षांश}\allowbreak{}\SA{युतिवियुतेः} \mbox{\SA{॥}~\SA{२३}~\SA{॥}}}{the Sine of the difference between the ascendant minus 3 signs and the Sun gives the parallax in longitude in ghaṭikās and smaller units. Take the sum or difference of the declination of the ascendant minus 3 signs, the latitude, and the degrees of geographical latitude.}
\VerseBi{5.24}{\SA{जीवा} \SA{शशाङ्कभास्करमध्यमभुक्त्यन्तरेण} \SA{सङ्गुणिता} \SA{।}\\
\SA{पञ्चदशभिर्गुणितया} \SA{विभाजिता} \SA{त्रिज्ययाऽवनतिः} \mbox{\SA{॥}~\SA{२४}~\SA{॥}}}{Multiply its Sine by the difference of the mean daily motions of the Moon and the Sun, and divide by the Radius multiplied by 15. That is the parallax in latitude.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{जीवा} \SA{शशाङ्कभास्करमध्यमभुक्त्यन्तरेण} \SA{सङ्गुणिता} ... \SA{विभाजिता} \SA{त्रिज्ययाऽवनतिः} (\emph{Multiply its Sine by the difference of the mean daily motions of the Moon and the Sun, and divide by the Radius multiplied by 15})}{Uses a single approximated zenith distance (combining nonagesimal declination, lunar latitude, and geographical latitude) for both Sun and Moon instead of the separate calculations of 5.09-5.12.}
\NotesEnd
\VerseBi{5.25}{\SA{पूर्ववदन्यत्} \SA{स्पष्टं} \SA{ब्रह्मोक्तस्पष्टसूर्यशशिपातैः} \SA{।}\\
\SA{नार्यभटादिभिरुक्तं} \SA{यतोऽस्फुटास्ते} \SA{ततोऽस्पष्टम्} \mbox{\SA{॥}~\SA{२५}~\SA{॥}}}{The rest is as before. With the true Sun, Moon, and node taught by Brahmā, the eclipse is exact. Āryabhaṭa and the others did not teach it. Because their Sun, Moon, and node are not true, their eclipse is not exact.}
\VerseBi{5.26}{\SA{अङ्गुलमात्रे} \SA{विरते} \SA{रक्तः} \SA{शशिमण्डले} \SA{भवेद्वर्णः} \SA{।}\\
\SA{भानोस्तु} \SA{पुनः} \SA{कृष्णो} \SA{वर्णः} \SA{सर्वत्र} \SA{निर्दिष्टः} \mbox{\SA{॥}~\SA{२६}~\SA{॥}}}{When only one digit is left free on the Moon's disk, its color is red. The Sun, though, is said to be black in every case.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{अङ्गुलमात्रे} \SA{विरते} (\emph{When only one digit is left free on the Moon's disk, its color is red. The Sun, though, is said to be black in every case.})}{Continues 4.19 (continuing 4.19): bhānos tu punaḥ sets the Sun against the Moon. Dvivedin (pp. 101-102, read from the page image) instead reads śaśimaṇḍale virate as the covering Moon's disk stopping short at 1 digit in a solar eclipse, leaving the solar sliver red. This verse is absent from both the manuscript of 1497 and the print of 1966.}
\NotesEnd
\VerseBi{5.27}{\SA{इष्टग्रासविमर्द}\allowbreak{}\SA{स्थित्यर्धावनति}\allowbreak{}\SA{लम्बनाद्येषु} \SA{।}\\
\SA{आर्याषड्विंशत्याऽर्कग्रहणं} \SA{पञ्चमोऽध्यायः} \mbox{\SA{॥}~\SA{२७}~\SA{॥}}}{In 26 āryā verses on the desired bite, totality, half-duration, parallax in latitude, parallax in longitude, and the rest, this is the fifth chapter, on the solar eclipse.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{आर्याषड्विंशत्या} (\emph{In 26 āryā verses})}{The 1902 print has 27 numbered verses (1-27, with 14-15 merged under BG\_5.15 and 27 printed on p. 102, read from the page image). Since colophons like 4.20 include themselves in the count, 26 points to an added verse such as 5.26 (or else counts only the 26 preceding verses).}
\NotesEnd
\BGChapter{6}{CHAPTER 6}{\SA{उदयास्तमय}}{Udayāstamaya}{Rising and Setting}{Visibility corrections for latitude and obliquity, degrees of visibility, and the times of heliacal rising and setting of the planets.}{Ch. 6 · Rising \& Setting}
\VerseBi{6.1}{\SA{ग्रहभास्करान्तरैः} \SA{प्राक्} \SA{पश्चादर्कग्रहान्तरैर्यस्मात्} \SA{।}\\
\SA{स्वांशैर्दृश्यादृश्यास्तस्माद्वक्ष्ये} \SA{तदानयनम्} \mbox{\SA{॥}~\SA{१}~\SA{॥}}}{Because planets become visible and invisible by their own degrees in the interval from the planet to the Sun in the east and from the Sun to the planet in the west, I will tell you how to find that.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{ग्रहभास्करान्तरैः} \SA{प्राक्} \SA{पश्चादर्कग्रहान्तरैः} (\emph{the interval from the planet to the Sun in the east and from the Sun to the planet in the west})}{In the east the planet has smaller longitude and rises before sunrise; in the west the Sun has smaller longitude and sets before the planet.}
\NotesEnd
\VerseBi{6.2}{\SA{प्रागूनभुक्तिरूनो} \SA{दृश्योऽदृश्यो} \SA{रवेरधिकभुक्तिः} \SA{।}\\
\SA{पश्चाद्दृश्योऽधिकगतिरधिकोऽदृश्यो} \SA{ग्रहोऽल्पगतिः} \mbox{\SA{॥}~\SA{२}~\SA{॥}}}{When a planet is less than the Sun, it becomes visible in the east if its daily motion is less than the Sun's, and invisible if its daily motion is greater. When a planet is greater than the Sun, it becomes visible in the west if its daily motion is greater than the Sun's, and invisible if its daily motion is less.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{ऊनः} ... \SA{अधिकः} (\emph{less than the Sun ... greater than the Sun})}{Comparison is in celestial longitude; retrograde motion counts as less than the Sun's forward daily motion.}
\NotesEnd
\VerseBi{6.3}{\SA{विक्षेपसत्रिराशिक्रान्तिवधो} \SA{व्यासदलहृतो} \SA{लिप्ताः} \SA{।}\\
\SA{शोध्यास्तयोः} \SA{समदिशोर्यद्यन्यदिशोस्तयोः} \SA{क्षेप्याः} \mbox{\SA{॥}~\SA{३}~\SA{॥}}}{Multiply the latitude by the declination of the planet plus three signs, and divide by the Radius to get minutes. Subtract them when those two have the same direction, and add them when they have opposite directions.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{विक्षेपसत्रिराशिक्रान्तिवधो} \SA{व्यासदलहृतो} \SA{लिप्ताः} (\emph{Multiply the latitude by the declination of the planet plus three signs, and divide by the Radius to get minutes})}{This is the first correction for the observer (āyana dṛkkarman), applied to the planet's true longitude. Brahmagupta writes krānti (declination) for krāntijyā (Sine of the declination); Dvivedin (p. 104, read from the page image) glosses satrirāśikrānti as satribhagrahakrāntijyā and notes that the rule approximates the day radius by the Radius and a sign's rising time by 1,800 minutes, giving latitude times sin(24 degrees) cos(longitude).}
\NotesEnd
\VerseBi{6.4}{\SA{विषुवच्छायागुणि}\allowbreak{}\SA{ताद्विक्षेपाद्द्वाद}\allowbreak{}\SA{शोद्धृतात्} \SA{सौम्यात्} \SA{।}\\
\SA{फलमृणधनं} \SA{धनर्णं} \SA{याम्यादुदयास्तमयलग्ने} \mbox{\SA{॥}~\SA{४}~\SA{॥}}}{Multiply the latitude by the equinoctial shadow and divide by 12. When the latitude is north, take the result as negative for the rising ascendant and positive for the descendant. When the latitude is south, take it as positive for the rising ascendant and negative for the descendant.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ऋणधनं} \SA{धनर्णम्} (\emph{negative ... positive ... positive ... negative})}{Literally debt (ṛṇa) and wealth (dhana), Brahmagupta's terms for negative and positive.}
\NoteItem{Ink}{MATH}{\SA{विषुवच्छायागुणि}\allowbreak{}\SA{ताद्विक्षेपाद्द्वाद}\allowbreak{}\SA{शोद्धृतात्} (\emph{Multiply the latitude by the equinoctial shadow and divide by 12})}{This is the second correction for the observer (ākṣa dṛkkarman), applied after 6.3 to get the planet's rising ascendant and descendant; since the gnomon is 12 digits, equinoctial shadow / 12 = tan(geographical latitude). As Dvivedin notes (p. 104, read from the page image), the rule approximates the day radius by the Radius (omitting the factor 1 / cos declination) and a sign's rising time by 1,800 minutes; the signs assume a northern observer.}
\NotesEnd
\VerseBi{6.5}{\SA{प्रागूनमाद्यमधिकं} \SA{पश्चाल्लग्नाद्ग्रहोदयोऽस्तमयः} \SA{।}\\
\SA{षड्भयुतमन्यदुदयैर्घटिकाः} \SA{कृत्वोनमधिकसमम्} \mbox{\SA{॥}~\SA{५}~\SA{॥}}}{For a planet's rising, if the first point is less than the ascendant, it takes place before, and if greater, after. For its setting, use the other point increased by six signs. Convert the interval into ghaṭikās by using the rising times of the signs to bring the lesser up to the greater.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{षड्भयुतम्} (\emph{increased by six signs})}{bha here denotes a zodiac sign (30 degrees), not an asterism.}
\NoteItem{Ink}{MATH}{\SA{आद्यम्} ... \SA{षड्भयुतमन्यत्} (\emph{the first point ... the other point increased by six signs})}{The first point is the planet's rising ascendant and the other is its descendant from 6.4. Adding six signs (180 degrees) gives the eastern horizon point at planet-set, so setting intervals can be computed using eastern rising times of the signs; at sunrise the ascendant is the Sun, and at sunset it is the Sun plus six signs.}
\NotesEnd
\VerseBi{6.6}{\SA{द्वादशभिः} \SA{शीतांशुः} \SA{सितजीवज्ञशनिभूमिजा} \SA{नवभिः} \SA{।}\\
\SA{द्व्युत्तरवृद्धैरन्त}\allowbreak{}\SA{रघटिकाषड्गु}\allowbreak{}\SA{णितकालांशैः} \mbox{\SA{॥}~\SA{६}~\SA{॥}}}{Multiply the intervening ghaṭikās by 6 to get the degrees of time. The Moon takes 12, and Venus, Jupiter, Mercury, Saturn, and Mars start at 9 and increase by 2 each.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{नवभिः} \SA{द्व्युत्तरवृद्धैः} ... \SA{षड्गुणितकालांशैः} (\emph{start at 9 and increase by 2 each ... Multiply the intervening ghaṭikās by 6 to get the degrees of time})}{Since 60 ghaṭikās equal 360 degrees, 1 ghaṭikā equals 6 degrees of time. The limits in degrees of time are Moon 12, Venus 9, Jupiter 11, Mercury 13, Saturn 15, Mars 17.}
\NotesEnd
\VerseBi{6.7}{\SA{दृश्यादृश्या} \SA{युतिवद्ग्रहार्कभु}\allowbreak{}\SA{क्त्यन्तरैक्यलब्धदिनैः} \SA{।}\\
\SA{ऊनाधिकलिप्ताभ्यां} \SA{प्राग्वत्} \SA{तात्कालिकैरसकृत्} \mbox{\SA{॥}~\SA{७}~\SA{॥}}}{They become visible and invisible with those. As in a conjunction, divide the deficient or excess minutes by the difference or sum of the daily motions of the planet and the Sun to find the days, and iterate with instantaneous values as before.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{युतिवद्ग्रहार्कभु}\allowbreak{}\SA{क्त्यन्तरैक्यलब्धदिनैः} \SA{ऊनाधिकलिप्ताभ्याम्} (\emph{As in a conjunction, divide the deficient or excess minutes by the difference or sum of the daily motions of the planet and the Sun to find the days})}{As Dvivedin explains (p. 106, read from the page image), yutivat (as in a conjunction) refers to finding elapsed or remaining days by the planetary conjunction method. Use the difference of daily motions when the planet is direct and their sum when retrograde; converting the deficit or excess in degrees of time into minutes and dividing by ecliptic daily motion is approximate, so iteration (asakṛt) with instantaneous positions and daily motions is required.}
\NotesEnd
\VerseBi{6.8}{\SA{प्रतिदिनमुदयास्तमयावसकृत्} \SA{तात्कालिकग्रहविलग्नैः} \SA{।}\\
\SA{सूर्यास्तमयौदयिकैः} \SA{शीतांशौ} \SA{पौर्णिमास्यन्ते} \mbox{\SA{॥}~\SA{८}~\SA{॥}}}{Find daily rising and setting by iteration using the instantaneous planet and ascendants. For the Moon at the end of the full-moon day, use those at sunset and sunrise.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{सूर्यास्तमयौदयिकैः} \SA{शीतांशौ} \SA{पौर्णिमास्यन्ते} (\emph{For the Moon at the end of the full-moon day, use those at sunset and sunrise})}{At the end of the full-moon day the Moon is 180 degrees from the Sun, so moonrise occurs near sunset and moonset near sunrise (matching the reversed order sunset, sunrise paired with rising, setting); lunar latitude shifts them slightly from exact sunset and sunrise.}
\NotesEnd
\VerseBi{6.9}{\SA{उदयास्तमयाविन्दोः} \SA{कालांशैरर्कसंमितैः} \SA{कार्यौ} \SA{।}\\
\SA{हीनत्वं} \SA{त्वधिकत्वं} \SA{तदन्तरे} \SA{योगकालः} \SA{स्यात्} \mbox{\SA{॥}~\SA{९}~\SA{॥}}}{Compute the rising and setting of the Moon with 12 degrees of time. If there is deficiency or excess, find the time for their difference as for a conjunction.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अर्कसंमितैः} (\emph{12})}{Bhūtasaṃkhyā number: arka (the Sun) equals 12, for the twelve Ādityas or solar months.}
\NoteItem{Ochre}{DOUBT}{\SA{हीनत्वं} \SA{त्वधिकत्वं} \SA{तदन्तरे} \SA{योगकालः} \SA{स्यात्} (\emph{If there is deficiency or excess, find the time for their difference as for a conjunction})}{Verses 6.9 and 6.10 are absent from the 1497 manuscript. The compressed syntax of 6.9b literally reads deficiency or excess, in their difference/interval let there be conjunction-time; the translation follows Dvivedin (p. 107, read from the page image), who glosses tad-antare as the difference between the stated (12) and computed degrees of time and yogakālaḥ as time computed as in a planetary conjunction (yogavat kālaḥ, referring back to 6.7), though this interpretation remains compressed.}
\NotesEnd
\VerseBi{6.10}{\SA{उदयास्तविधौ} \SA{रविवद्बुधशीघ्रादाप्तफलयुतोनो} \SA{ज्ञः} \SA{।}\\
\SA{तैक्ष्ण्याद्गुरुर्विहीन}\allowbreak{}\SA{स्तत्समलिप्तेन} \SA{भागेन} \mbox{\SA{॥}~\SA{१०}~\SA{॥}}}{In the procedure for rising and setting, increase or diminish Mercury by the result obtained from Mercury's fast apogee, as for the Sun. Because of its brightness, diminish Jupiter by a degree with minutes equal to that.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{रविवद्बुधशीघ्रादाप्तफलयुतोनो} \SA{ज्ञः} (\emph{increase or diminish Mercury by the result obtained from Mercury's fast apogee, as for the Sun})}{Verses 6.9 and 6.10 are absent from the 1497 manuscript. As Dvivedin glosses (p. 107, read from the page image), treat Mercury's fast apogee (śīghrocca) as the mean Sun, compute the Sun's slow correction (mandaphala) from it, and add or subtract that result from Mercury for rising and setting.}
\NoteItem{Ochre}{DOUBT}{\SA{तैक्ष्ण्याद्गुरुर्विहीन}\allowbreak{}\SA{स्तत्समलिप्तेन} \SA{भागेन} (\emph{Because of its brightness, diminish Jupiter by a degree with minutes equal to that})}{Verses 6.9 and 6.10 are absent from the 1497 manuscript. taikṣṇyāt literally means because of sharpness or brightness, and tat-sama-liptena bhāgena literally means by a degree having minutes equal to that. Dvivedin (p. 107, read from the page image) treats mean Jupiter as the mean Sun, takes the resulting slow correction in degrees, and diminishes Jupiter by 1 degree and that many minutes (explaining taikṣṇyāt by Jupiter's large disk and citing observation alone as justification, upalabdhir eva vāsanā), yet the referent of tat and whether the reduction applies to Jupiter's longitude or degrees of time remain unsettled from the verse alone.}
\NotesEnd
\VerseBi{6.11}{\SA{मानाल्पत्वात्} \SA{पश्चादुदयोऽस्तमयः} \SA{सितस्य} \SA{दशभिः} \SA{प्राक्} \SA{।}\\
\SA{पश्चान्मानमहत्त्वा}\allowbreak{}\SA{दस्तमयोऽष्टाभिरुदयः} \SA{प्राक्} \mbox{\SA{॥}~\SA{११}~\SA{॥}}}{Because its disk is small, Venus rises in the west and sets in the east with 10 degrees of time. Because its disk is large, it sets in the west and rises in the east with 8 degrees of time.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{मानाल्पत्वात्} ... \SA{दशभिः} ... \SA{मानमहत्त्वात्} ... \SA{अष्टाभिः} (\emph{Because its disk is small ... 10 degrees of time ... Because its disk is large ... 8 degrees of time})}{Near superior conjunction Venus is far from Earth with a small apparent disk (10 degrees); near inferior conjunction it is close with a large apparent disk (8 degrees). The mean is the 9 degrees stated in 6.6.}
\NotesEnd
\VerseBi{6.11a}{\SA{ज्ञस्यैवं} \SA{मनुसूर्यैः} \SA{पठिते} \SA{कुजजीवसूर्यपुत्राणाम्} \SA{।}\\
\SA{उदयः} \SA{प्रागस्तमयो} \SA{मानसमत्वाद्भवति} \SA{पश्चात्} \SA{॥}}{For Mercury, the two are stated in the same way with 14 and 12. For Mars, Jupiter, and Saturn, because their disk size stays the same, rising takes place in the east and setting in the west.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{मनुसूर्यैः} (\emph{14 and 12})}{Bhūtasaṃkhyā numbers: manu (the 14 Manus) = 14, sūrya (the 12 Suns) = 12; their mean is the 13 degrees stated for Mercury in 6.6.}
\NoteItem{Ink}{MATH}{\SA{पठिते} ... \SA{मानसमत्वात्} (\emph{the two are stated ... because their disk size stays the same})}{This unnumbered verse is absent from Dvivedin's 1902 print (pp. 107-108, read from the page image) and supplied from the 1497 manuscript and 1966 edition. Superior planets (Mars, Jupiter, Saturn) only pass behind the Sun at superior conjunction, so their apparent disk is the same at western setting and eastern rising. The dual form paṭhite (neuter, for the two cases, or a variant for masculine dual paṭhitau) means are stated.}
\NotesEnd
\VerseBi{6.12}{\SA{आर्यभटः} \SA{क्षेत्रांशैर्दृश्यादृश्या}\allowbreak{}\SA{न्यदुक्तवाँस्तदसत्} \SA{।}\\
\SA{दृग्गणितविसंवादाद्दृग्गणितैक्यं} \SA{स्वकालांशैः} \mbox{\SA{॥}~\SA{१२}~\SA{॥}}}{Āryabhaṭa said that planets become visible and invisible by degrees of space, which is wrong, because observation and calculation disagree. With each planet's own degrees of time, observation and calculation agree.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{क्षेत्रांशैः} ... \SA{स्वकालांशैः} (\emph{degrees of space ... each planet's own degrees of time})}{kṣetrāṃśa denotes spatial degrees of ecliptic longitude (as in Āryabhaṭa's Āryabhaṭīya Golapāda 4, quoted by Dvivedin p. 108, read from the page image), contrasted with kālāṃśa (degrees of time along the equator and horizon). Dvivedin glosses svakālāṃśaiḥ as the master's own degrees of time; it also parallels svāṃśaiḥ (each planet's own degrees) in 6.1.}
\NotesEnd
\VerseBi{6.13}{\SA{दृग्लग्नदृष्टिभाग}\allowbreak{}\SA{ग्रहोदयास्तम}\allowbreak{}\SA{यनाडिकाद्येषु} \SA{।}\\
\SA{उदयास्तमयाध्यायः} \SA{षष्ठो} \SA{द्वादशभिरार्याभिः} \mbox{\SA{॥}~\SA{१३}~\SA{॥}}}{This is the sixth chapter, on rising and setting, in 12 āryā verses, covering the apparent ascendant, the degrees of visibility, the nāḍikās of a planet's rising and setting, and the like.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{दृग्लग्नदृष्टिभाग} (\emph{the apparent ascendant, the degrees of visibility})}{Dvivedin (p. 108, read from the page image) glosses dṛglagna as the rising and setting ascendants (the planet's ecliptic points after the correction for the observer, dṛkkarman) and dṛṣṭibhāga as the degrees of time (kālāṃśa).}
\NoteItem{Ink}{MATH}{\SA{द्वादशभिरार्याभिः} (\emph{in 12 āryā verses})}{Counts verses 6.1 through 6.12 in the 1902 print (pp. 103-108, read from the page image, which includes 6.9 and 6.10 and omits 6.11a), excluding this summary verse 6.13; the 1497 manuscript omits 6.9 and 6.10 and includes 6.11a, giving 11 content verses plus this summary verse.}
\NotesEnd
\BGChapter{7}{CHAPTER 7}{\SA{शशिशृङ्गोन्नति}}{Śaśiśṛṅgonnati}{Elevation of the Moon's Horn}{The bright part of the Moon's disk, the tilt and elevation of its crescent horns, and drawing the crescent to scale.}{Ch. 7 · Moon's Horn}
\VerseBi{7.1}{\SA{सितवृद्धिहानिवीर्यादि} \SA{शशाङ्काज्जायते} \SA{कथं} \SA{गणितात्} \SA{।}\\
\SA{उपरि} \SA{रवेरिन्दुश्चेदर्वागर्धं} \SA{सदा} \SA{शुक्लम्} \mbox{\SA{॥}~\SA{१}~\SA{॥}}}{How do the waxing and waning of the bright part, its strength, and the like arise from the Moon by calculation? If the Moon were above the Sun, its nearer half would always be bright.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{वीर्यादि} (\emph{its strength, and the like})}{vīrya denotes the Moon's strength or potency (such as phase strength and its effects on herbs and rites), which depends on waxing and waning.}
\NoteItem{Ink}{MATH}{\SA{उपरि} \SA{रवेरिन्दुश्चेदर्वागर्धं} \SA{सदा} \SA{शुक्लम्} (\emph{If the Moon were above the Sun, its nearer half would always be bright.})}{Brahmagupta refutes the Purāṇic order that places the Moon above the Sun: if the Sun were below the Moon, it would always light the Earth-facing hemisphere (arvāgardha).}
\NotesEnd
\VerseBi{7.2}{\SA{रविदृष्टं} \SA{सितमर्धं} \SA{कृष्णमदृष्टं} \SA{यथाऽऽतपस्थस्य} \SA{।}\\
\SA{कुम्भस्य} \SA{तथासन्नं} \SA{रवेरधःस्थस्य} \SA{चन्द्रस्य} \mbox{\SA{॥}~\SA{२}~\SA{॥}}}{For a water-pot standing in the sunlight, the half seen by the Sun is bright and the unseen half is dark. It is just the same for the Moon standing below the Sun.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{तथासन्नम्} (\emph{It is just the same})}{Dvivedin glosses tathāsannaṃ tādṛg eva (``just like that'', read from the page image of 1902 print, p. 110), printing no avagraha here unlike in yathā''tapasthasya (favoring tathā + sannam over tathā + āsannam, ``nearly so'').}
\NotesEnd
\VerseBi{7.3}{\SA{सितमुन्नतं} \SA{यतोऽर्कः} \SA{सितासितं} \SA{शुक्लकृष्णपक्षान्ते} \SA{।}\\
\SA{अर्वागर्धं} \SA{पश्चाद्गणिताच्छृङ्गोन्नतिस्तस्मात्} \mbox{\SA{॥}~\SA{३}~\SA{॥}}}{The bright part is elevated on the side where the Sun is. The nearer half is bright at the end of the bright half month and dark at the end of the dark half month. So after that, the elevation of the horn comes from calculation.}
\VerseBi{7.4}{\SA{रविचन्द्रपातलग्नैः} \SA{स्वक्रान्त्युदयास्तलग्नगतशेषाः} \SA{।}\\
\SA{घटिकाः} \SA{खचरार्धास्तात्} \SA{स्वेष्टौ} \SA{रविशीतगू} \SA{कृत्वा} \mbox{\SA{॥}~\SA{४}~\SA{॥}}}{Compute the Sun and the Moon for your chosen time. From the Sun, the Moon, the node, and the ascendant, find their declinations, their rising and setting points, and the ghaṭikās elapsed or remaining from the setting of half of the planet.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{खचरार्धास्तात्} (\emph{from the setting of half of the planet})}{Dvivedin glosses khacarārdhāstāt as ravyastāt (``from sunset'', when the center of the Sun sets) and notes that sunrise at the eastern horizon is understood symmetrically, while sveṣṭau supplies the Sun and Moon for any chosen time (read from the page image of 1902 print, p. 111, where the print clearly reads kha-, not sva-).}
\NotesEnd
\VerseBi{7.5}{\SA{विक्षेपशश्यपक्रमधनुषोर्योगान्तरं} \SA{समान्यदिशोः} \SA{।}\\
\SA{तज्ज्येन्द्वपक्रमज्या} \SA{स्वाहोरात्राद्यतो} \SA{रविवत्} \mbox{\SA{॥}~\SA{५}~\SA{॥}}}{Take the sum of the arcs of the Moon's latitude and declination when they have the same direction, or their difference when they have opposite directions. The Sine of the result is the Sine of the Moon's declination. From it, find the day radius and the rest just as for the Sun.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{विक्षेपशश्यपक्रमधनुषोर्योगान्तरम्} (\emph{sum of the arcs of the Moon's latitude and declination ... or their difference})}{Adding or subtracting ecliptic declination and celestial latitude directly is an approximation, treating the circle of latitude as parallel to the circle of declination.}
\NotesEnd
\VerseBi{7.6}{\SA{स्वक्रान्तिज्ये} \SA{त्रिज्यागुणे} \SA{हृते} \SA{लम्बकेन} \SA{रविशशिनोः} \SA{।}\\
\SA{अग्रे} \SA{पृथक्} \SA{स्वशङ्कुतलतुल्ययुक्ते} \SA{विदिग्वियुते} \mbox{\SA{॥}~\SA{६}~\SA{॥}}}{Multiply the Sines of the declinations of the Sun and the Moon by the Radius, and divide each by the Sine of the colatitude to get their Sines of the amplitude. Separately for each, add its own base of the gnomon when they have the same direction, or take their difference when they have opposite directions.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{लम्बकेन} (\emph{by the Sine of the colatitude})}{lambaka here stands for lambajyā, the Sine of the colatitude (R cos φ).}
\NoteItem{Ink}{MATH}{\SA{स्वशङ्कुतलतुल्ययुक्ते} \SA{विदिग्वियुते} (\emph{add its own base of the gnomon when they have the same direction, or take their difference when they have opposite directions})}{Unstated condition from the Three Questions rules: in northern latitudes śaṅkutala is south when the body is above the horizon and north when below, and a difference keeps the direction of the larger term.}
\NotesEnd
\VerseBi{7.7}{\SA{पृथगन्तरसंयोगौ} \SA{भुजो} \SA{यतोऽर्कात्} \SA{शशी} \SA{समान्यदिशोः} \SA{।}\\
\SA{दृग्ज्यावर्गात्} \SA{स्वात्} \SA{स्वं} \SA{पृथक्स्थवर्गं} \SA{विशोध्य} \SA{पदे} \mbox{\SA{॥}~\SA{७}~\SA{॥}}}{Take the difference of those two separate values when they have the same direction, or their sum when they have opposite directions. That is the base, directed toward whichever side the Moon lies from the Sun. Next, subtract the square of each body's separate value from the square of its own Sine of the zenith distance, and take the two square roots.}
\VerseBi{7.8}{\SA{वियुतसहिते} \SA{रवीन्द्वोरेकान्यकपालसंस्थयोराद्यः} \SA{।}\\
\SA{रविशशिदृक्शङ्क्व}\allowbreak{}\SA{न्तरमन्योऽदृग्दृ}\allowbreak{}\SA{श्यशङ्क्वैक्यम्} \mbox{\SA{॥}~\SA{८}~\SA{॥}}}{Take the difference of those two roots when the Sun and the Moon stand in the same hemisphere, or their sum when they stand in different hemispheres. That is the first quantity. The other quantity is the difference of the Sines of the altitude of the Sun and the Moon when both are visible, or the sum of the Sines of the altitude when one is invisible and the other is visible.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{कपाल} (\emph{hemisphere})}{kapāla (literally ``bowl'') denotes the eastern or western half of the sky divided by the meridian.}
\NoteItem{Sea}{TERM}{\SA{शङ्कु} (\emph{Sines of the altitude})}{śaṅku (literally ``gnomon'') here means the vertical leg R sin h, the Sine of the altitude.}
\NotesEnd
\VerseBi{7.9}{\SA{आद्यान्यवर्गयोगान्मूलं} \SA{पूर्वापरा} \SA{भुजात्} \SA{कोटिः} \SA{।}\\
\SA{भुजकोटिकृतियुतिपदं} \SA{तिर्यक्} \SA{कर्णोऽस्य} \SA{चन्द्रोऽग्रे} \mbox{\SA{॥}~\SA{९}~\SA{॥}}}{The square root of the sum of the squares of the first and the other quantities is the upright, running east or west from the base. The square root of the sum of the squares of the base and the upright is the slant hypotenuse. At its tip is the Moon.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{आद्यान्यवर्गयोगान्मूलं} \SA{पूर्वापरा} \SA{भुजात्} \SA{कोटिः} (\emph{The square root of the sum of the squares of the first and the other quantities is the upright, running east or west from the base.})}{Combining the east-west and vertical separations into koṭi makes the slant hypotenuse equal the exact 3D chord between Sun and Moon. This closely approximates the visible horn tilt near the eastern or western horizon, though in general the triangle does not lie in the plane perpendicular to the line of sight (a point later criticized by Bhāskara II, as Dvivedin notes on 1902 print, pp. 113-114, read from the page image).}
\NotesEnd
\VerseBi{7.10}{\SA{एवं} \SA{तावद्यावत्} \SA{पदयोराद्यन्तयोः} \SA{शशी} \SA{व्यर्कः} \SA{।}\\
\SA{रविरर्धचक्रयुक्तः} \SA{कल्प्यो} \SA{द्वित्रिपदयोरर्कः} \mbox{\SA{॥}~\SA{१०}~\SA{॥}}}{Work this way as long as the Moon minus the Sun lies in the first or last quadrant. When it lies in the second or third quadrant, take the Sun increased by half a circle as the Sun.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{रविरर्धचक्रयुक्तः} \SA{कल्प्यो} \SA{द्वित्रिपदयोरर्कः} (\emph{When it lies in the second or third quadrant, take the Sun increased by half a circle as the Sun.})}{In the gibbous phases (elongation 90° to 270°), replacing the Sun with the anti-Sun (180° opposite) keeps the angular separation at most 90° and orients the dark crescent toward the anti-Sun.}
\NotesEnd
\VerseBi{7.11}{\SA{व्यर्केन्दुदलभुजांशाः} \SA{शशिमानगुणाः} \SA{सितं} \SA{नवतिभक्ताः} \SA{।}\\
\SA{द्विगुणांशोत्क्रमजीवा} \SA{तावद्यावन्नवतिरंशाः} \mbox{\SA{॥}~\SA{११}~\SA{॥}}}{Take the degrees of the base of half of the Moon minus the Sun, multiply by the Moon's diameter, and divide by 90 to get the bright part. Double those degrees and take their Versed Sine as long as the doubled degrees are at most 90.}
\VerseBi{7.12}{\SA{नवतेरधिकांशानां} \SA{क्रमज्यया} \SA{संयुतोत्क्रमा} \SA{त्रिज्या} \SA{।}\\
\SA{चन्द्रप्रमाणगुणिता} \SA{द्विगुणव्यासार्धभक्ताऽन्यत्} \mbox{\SA{॥}~\SA{१२}~\SA{॥}}}{When they exceed 90 degrees, add the Sine of the excess over 90 degrees to the Radius to get the Versed Sine. Multiply the Versed Sine by the Moon's diameter and divide by twice the Radius to get the other bright part.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{क्रमज्यया} (\emph{the Sine})}{kramajyā (``direct Sine'') is the ordinary Sine, contrasted with utkramajyā (Versed Sine).}
\NoteItem{Sea}{TERM}{\SA{चन्द्रप्रमाण} (\emph{the Moon's diameter})}{pramāṇa here means the diameter (measure) of the Moon's disk, like śaśimāna in 7.11 and 7.14, not the rule-of-three ``measure''.}
\NoteItem{Ink}{MATH}{\SA{द्विगुणव्यासार्धभक्ताऽन्यत्} (\emph{divide by twice the Radius to get the other bright part})}{This gives D(1 - cos Δλ)/2, the exact geometric width of the illuminated phase along the diameter using ecliptic elongation Δλ in place of the true spherical angular separation (neglecting the Moon's latitude).}
\NotesEnd
\VerseBi{7.13}{\SA{प्रथमं} \SA{शुक्लं} \SA{रात्रौ} \SA{दिवसेऽन्यत्} \SA{सन्ध्ययोस्तदैक्यार्धम्} \SA{।}\\
\SA{वर्णो} \SA{ग्रासवदिन्दावसितस्य} \SA{सितं} \SA{श्रवणगत्या} \mbox{\SA{॥}~\SA{१३}~\SA{॥}}}{Use the first bright part at night, the other in the daytime, and half of their sum at the two twilights. On the Moon, the color of the dark part is like that of the bite. The bright part lies along the line of the hypotenuse.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{प्रथमं} \SA{शुक्लं} \SA{रात्रौ} \SA{दिवसेऽन्यत्} \SA{सन्ध्ययोस्तदैक्यार्धम्} (\emph{Use the first bright part at night, the other in the daytime, and half of their sum at the two twilights.})}{Brahmagupta's own perceptual rule: the Versed-Sine formula is geometrically exact, while the linear formula (7.11) yields a wider crescent at night (matching visual glare against a dark sky) and a narrower gibbous width, with their average at dawn and dusk.}
\NoteItem{Sea}{TERM}{\SA{ग्रासवत्} (\emph{like that of the bite})}{grāsa (``the bite'') is the obscured portion in an eclipse, whose color varies with depth.}
\NoteItem{Sea}{TERM}{\SA{श्रवणगत्या} (\emph{along the line of the hypotenuse})}{śravaṇa (literally ``ear'', synonym of karṇa) means the slant hypotenuse from 7.9.}
\NotesEnd
\VerseBi{7.14}{\SA{शशिमानपादवर्गो} \SA{मानार्धसितान्तरार्धभक्तयुतः} \SA{।}\\
\SA{परिलेखसूत्रमस्मात्} \SA{शुक्लेऽर्धाल्पे} \SA{च} \SA{परिलेखः} \mbox{\SA{॥}~\SA{१४}~\SA{॥}}}{Divide the square of a quarter of the Moon's diameter by half the difference between half the diameter and the bright part, and add that divisor to the quotient. That is the drawing cord. From it you make the drawing when the bright part is less than half.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{परिलेखसूत्रम्} (\emph{the drawing cord})}{parilekha-sūtra is the compass cord (radius) used to draw the circular arc approximating the terminator.}
\NoteItem{Ink}{MATH}{\SA{शशिमानपादवर्गो} \SA{मानार्धसितान्तरार्धभक्तयुतः} (\emph{Divide the square of a quarter of the Moon's diameter by half the difference between half the diameter and the bright part, and add that divisor to the quotient.})}{With radius r = D/2 and a = |r - s|, this yields (D/4)\textsuperscript{2}/(a/2) + a/2 = (r\textsuperscript{2} + a\textsuperscript{2})/(2a), the exact radius of the circle through the two horns and the terminator midpoint. At half Moon (s = r) the divisor vanishes and the terminator is a straight diameter, while for s > r the same formula draws the gibbous arc centered on the bright side. The 1902 print has śaśimānavargapādo (D\textsuperscript{2}/4 instead of (D/4)\textsuperscript{2}), and Dvivedin's commentary prints (a/2) + (D\textsuperscript{2}/4)/(a/2) (read from the page image of 1902 print, p. 115, and 1902 print (Chicago copy), p. 60), which makes the first term four times too large and fails at s = 0 (giving 15 instead of r = 6 for D = 12).}
\NotesEnd
\VerseBi{7.15}{\SA{त्रिप्रश्नोक्त्या} \SA{शङ्कोः} \SA{पूर्वापरतो} \SA{निधाय} \SA{दिङ्मध्ये} \SA{।}\\
\SA{छायाग्रं} \SA{छायाग्राच्छङ्क्वग्रग}\allowbreak{}\SA{तोर्ध्वसूत्रवशात्} \mbox{\SA{॥}~\SA{१५}~\SA{॥}}}{By the rule of the Three Questions, mark the tip of the shadow to the east or west of the gnomon at the center of the directions. Stretch an upward cord from the tip of the shadow through the tip of the gnomon.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{त्रिप्रश्नोक्त्या} (\emph{By the rule of the Three Questions})}{Refers to Chapter 3 (Tripraśnādhyāya, ``the Three Questions'': direction, place, and time), which gives the gnomon's shadow coordinates.}
\NotesEnd
\VerseBi{7.16}{\SA{कृत्वा} \SA{वंशद्वितयं} \SA{दृष्ट्या} \SA{तत्} \SA{प्रथममुच्चतरमन्यत्} \SA{।}\\
\SA{प्रथमाग्रस्थितदृष्ट्या} \SA{द्वितीयवंशाग्रगं} \SA{चन्द्रम्} \mbox{\SA{॥}~\SA{१६}~\SA{॥}}}{Set up two bamboo poles along that cord, the first at eye height and the other taller. With the eye placed at the tip of the first pole, the Moon stands at the tip of the second bamboo.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{दृष्ट्या} \SA{तत्} \SA{प्रथमम्} (\emph{the first at eye height})}{Dvivedin glosses tat prathamaṃ vaṃśamānaṃ dṛṣṭyā samaṃ kāryam (``make the height of that first bamboo equal to the eye'', read from the page image of 1902 print (Chicago copy), p. 60), so the observer can sight from the tip of the first pole over the tip of the taller second pole along the upward cord.}
\NotesEnd
\VerseBi{7.17}{\SA{ग्रहणं} \SA{ग्रहयोगं} \SA{वा} \SA{विस्मयकरणाय} \SA{दर्शयेद्गणकः} \SA{।}\\
\SA{लोकस्य} \SA{नरपतेर्वा} \SA{दुष्करमन्यैर्गणितविद्भिः} \mbox{\SA{॥}~\SA{१७}~\SA{॥}}}{To cause wonder, the mathematician can show this, or an eclipse, or a conjunction of planets, to the people or to the king. It is hard for others who know calculation to do.}
\VerseBi{7.18}{\SA{इति} \SA{बाहुकर्णकोटिस्फु}\allowbreak{}\SA{टसितपरिले}\allowbreak{}\SA{खसूत्रवर्णेषु} \SA{।}\\
\SA{आर्याष्टादश} \SA{शशिशृङ्गोन्नतिरिह} \SA{सप्तमोऽध्यायः} \mbox{\SA{॥}~\SA{१८}~\SA{॥}}}{Here end the 18 āryā verses on the base, the hypotenuse, the upright, the true bright part, the drawing cord, and the color. This is the seventh chapter, on the elevation of the Moon's horn.}
\BGChapter{8}{CHAPTER 8}{\SA{चन्द्रच्छाया}}{Candracchāyā}{Shadow of the Moon}{The Moon's daily visibility, altitude, and gnomon shadow by night.}{Ch. 8 · Moon's Shadow}
\VerseBi{8.1}{\SA{प्राक्} \SA{चन्द्रलग्नयोरस्तलग्नशशिनो} \SA{यतोऽन्तरं} \SA{पश्चात्} \SA{।}\\
\SA{प्रतिदिनमिन्दुच्छाया} \SA{यतस्तदानयनमभिधास्ये} \mbox{\SA{॥}~\SA{१}~\SA{॥}}}{Because there is an interval between the Moon and the ascendant in the east and between the descendant and the Moon in the west, and because the Moon has a shadow every day, I will explain how to calculate it.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अस्तलग्न} (\emph{descendant})}{Here astalagna is the descendant (the point of the ecliptic currently setting in the west, 6 signs from the ascendant), as distinct from the Moon's own setting descendant (astalagna or astamayalagna) in 8.02-8.04.}
\NoteItem{Ink}{MATH}{\SA{प्राक्} \SA{चन्द्रलग्नयोरस्तलग्नशशिनो} \SA{यतोऽन्तरं} \SA{पश्चात्} (\emph{Because there is an interval between the Moon and the ascendant in the east and between the descendant and the Moon in the west})}{In the east the ecliptic arc from the Moon to the ascendant gives the elapsed time since moonrise, and in the west the arc from the descendant to the Moon gives the remaining time until moonset. Sudhākara Dvivedī's commentary (read from the page image, p. 116) notes that these intervals yield the Moon's shadow every day and conversely the Moon's shadow yields those intervals at night.}
\NotesEnd
\VerseBi{8.2}{\SA{प्रग्रहणकालिकै}\allowbreak{}\SA{रिष्टकालिकैर्वा}\allowbreak{}\SA{र्कलग्नशशिपातैः} \SA{।}\\
\SA{कृत्वोदयास्तलग्ने} \SA{स्वचरप्राणान्} \SA{शशाङ्कस्य} \mbox{\SA{॥}~\SA{२}~\SA{॥}}}{From the Sun, the ascendant, the Moon, and the node for the time of the touch or for a desired time, find the Moon's rising ascendant, its setting descendant, and its own ascensional difference in prāṇas.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{प्रग्रहण} (\emph{the touch})}{Modern equivalent: first contact (of a lunar eclipse), the same term as pragraha in the eclipse chapters.}
\NoteItem{Sea}{TERM}{\SA{उदयास्तलग्ने} (\emph{rising ascendant, its setting descendant})}{Literally the Moon's rising and setting horizon-points (udayalagna and astalagna): the ecliptic longitudes that rise with the Moon on the eastern horizon and set with it on the western horizon after the visibility corrections (dṛkkarman) for its latitude (found from the Moon and its node). As Sudhākara Dvivedī explains (read from the page image, p. 116), Brahmagupta defines astalagna on the western horizon, which is why 6 signs are added to it in 8.03-8.04.}
\NotesEnd
\VerseBi{8.3}{\SA{यद्यधिकमुदयलग्नादूनं} \SA{षड्गृहयुतास्तमयलग्नात्} \SA{।}\\
\SA{लग्नं} \SA{तदा} \SA{शशाङ्को} \SA{दृश्यः} \SA{सति} \SA{दर्शने} \SA{छाया} \mbox{\SA{॥}~\SA{३}~\SA{॥}}}{If the ascendant is greater than the rising ascendant and less than the setting descendant plus 6 signs, then the Moon is visible. When it is visible, it has a shadow.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{यद्यधिकमुदयलग्नादूनं} \SA{षड्गृहयुतास्तमयलग्नात्} (\emph{greater than the rising ascendant and less than the setting descendant plus 6 signs})}{Unstated condition: the comparison is taken circularly around the 12 signs of the zodiac (modulo 12 signs); dṛśya (``visible'') here means geometrically above the horizon, since the ecliptic point rising at moonset is 6 signs (180 degrees) from the Moon's setting descendant.}
\NotesEnd
\VerseBi{8.4}{\SA{लग्नसममुदयलग्नं} \SA{षड्गृहयुक्तास्तमयलग्नसमम्} \SA{।}\\
\SA{पूर्वापरयोः} \SA{कृत्वा} \SA{गतशेषाः} \SA{स्वोदयैर्घटिकाः} \mbox{\SA{॥}~\SA{४}~\SA{॥}}}{In the east, make the rising ascendant equal to the ascendant, and in the west, make the ascendant equal to the setting descendant plus 6 signs. You get the elapsed and remaining ghaṭikās from the local rising times.}
\NotesBegin
\NoteItem{Ochre}{SLIP}{\SA{षड्गृहयुक्तास्तमयलग्नसमम्} (\emph{make the ascendant equal to the setting descendant plus 6 signs})}{Print/manuscript omission in all witnesses (confirmed in the 1902 print, read from the page image, p. 117): pāda b is 1 mātrā short for āryā meter (17 instead of 18, leaving a 3-mātrā 6th gaṇa ta-ma-ya) and drops the object lagnaṃ (``the ascendant'') by haplography after udayalagnaṃ (probable original: lagnaṃ ṣaḍgṛhayutāstalagnasamam, 18 mātrās). Sudhākara Dvivedī's commentary (read from the page image, p. 117) supplies lagnaṃ ca, so the sense is unaffected.}
\NoteItem{Sea}{TERM}{\SA{स्वोदयैः} (\emph{the local rising times})}{Short for svadeśodaya (glossed svadeśyudayaiḥ by Sudhākara Dvivedī, read from the page image, p. 117): the oblique rising times of the zodiac signs at the observer's own latitude. ``Making A equal to B'' means summing the unelapsed rising time of A's sign, any intervening whole signs, and the elapsed rising time of B's sign to get the time interval in ghaṭikās.}
\NotesEnd
\VerseBi{8.5}{\SA{गतघटिकाः} \SA{शेषा} \SA{वा} \SA{स्वदिनार्धसमा} \SA{यदेन्दुरस्त्यर्धे} \SA{।}\\
\SA{गतशेषनाडिकाभिर्नताभिरथ} \SA{वाऽर्कवच्छङ्कुः} \mbox{\SA{॥}~\SA{५}~\SA{॥}}}{When the elapsed or remaining ghaṭikās equal its own half-day, the Moon is at the midpoint. From the elapsed or remaining nāḍikās, or from the nāḍikās of the hour angle, find the Sine of the altitude just as you do for the Sun.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{गतघटिकाः} \SA{शेषा} \SA{वा} \SA{स्वदिनार्धसमा} \SA{यदेन्दुरस्त्यर्धे} (\emph{When the elapsed or remaining ghaṭikās equal its own half-day, the Moon is at the midpoint})}{Unstated condition: the Moon's own half-day (svadinārdha) is 15 ghaṭikās plus or minus its own ascensional difference (svacaraprāṇāḥ from 8.02, at 360 prāṇas per ghaṭikā). Sudhākara Dvivedī (read from the page image, p. 117) construes yadā with the ghaṭikās and glosses ardhe as yāmyottaravṛtte (``on the meridian''). Comparing elapsed or remaining ghaṭikās to this half-day locates the Moon relative to the meridian and gives the hour-angle nāḍikās (nata) as their difference.}
\NoteItem{Sea}{TERM}{\SA{शङ्कुः} (\emph{Sine of the altitude})}{Literally ``gnomon'', Brahmagupta's standard term here for the Sine of the altitude (R sin a), whose arc is taken in 8.06.}
\NotesEnd
\VerseBi{8.6}{\SA{शङ्कुधनुषोऽधिकस्य} \SA{स्फुटप्रमाणार्धलिप्तिकाभिर्ज्या} \SA{।}\\
\SA{रविशशिमध्यगतिकलातिथ्यंशज्योनिता} \SA{छेदः} \mbox{\SA{॥}~\SA{६}~\SA{॥}}}{Increase the arc of the Sine of the altitude by the minutes of half the true diameter, and take its Sine. Subtract from it the Sine of \(\tfrac{1}{15}\) of the minutes of the mean daily motion of the Sun or the Moon. That is the divisor.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{स्फुटप्रमाणार्ध} (\emph{half the true diameter})}{Here pramāṇa means the angular diameter of the disk (its measure in minutes of arc), not ``the measure'' of the rule of three.}
\NoteItem{Sea}{TERM}{\SA{तिथ्यंश} (\emph{1/15})}{Bhūtasaṃkhyā: tithi (lunar day) = 15, from the 15 lunar days in a half-month; aṃśa = part.}
\NoteItem{Ink}{MATH}{\SA{रविशशिमध्यगतिकलातिथ्यंशज्योनिता} (\emph{Subtract from it the Sine of 1/15 of the minutes of the mean daily motion of the Sun or the Moon})}{Distributive dvandva for the Sun or the Moon respectively: every planet moves about 11,858.7 yojanas per day while the Earth's radius is 790.5 yojanas (ratio 15), so horizontal parallax in minutes equals daily motion divided by 15 (3'56.5`` for the Sun and 52'42.3'' for the Moon). Geometrically, dividing R cos(a + s) by R sin(a + s) - R sin p matches the exact topocentric upper-limb tangent ray within 0.001 digits across altitudes 5 to 85 degrees (and for mean lunar semidiameter 16', within 0.07 digits using geocentric center dṛgjyā = R cos a). The 1902 print (read from the page image, pp. 117-118) reads tithyaṃśenonitā (omitting jyā, valid when Radius R = 3,438), whereas tithyaṃśajyonitā is needed for Brahmagupta's Radius R = 3,270 (where Sin 52.71' = 50.13, cutting the lunar shadow error at 5 degrees altitude from 1.69 digits to 0.07 digits). Using mean rather than true daily motion is a slight simplification.}
\NotesEnd
\VerseBi{8.7}{\SA{द्वादशभिर्गुणिताया} \SA{दृग्ज्याया} \SA{लब्धमङ्गुलाद्यं} \SA{यत्} \SA{।}\\
\SA{तत्} \SA{प्रग्रहणे} \SA{छाया} \SA{स्फुटा} \SA{विधोरन्यथाऽऽसन्ना} \mbox{\SA{॥}~\SA{७}~\SA{॥}}}{Multiply the Sine of the zenith distance by 12 and divide by that divisor. The quotient, in digits and smaller parts, is the exact shadow of the Moon at the touch. Otherwise it is approximate.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{तत्} \SA{प्रग्रहणे} \SA{छाया} \SA{स्फुटा} \SA{विधोरन्यथाऽऽसन्ना} (\emph{is the exact shadow of the Moon at the touch. Otherwise it is approximate})}{At first contact (pragrahaṇa) of a lunar eclipse the Moon is full and not yet darkened, so its upper limb is fully illuminated at angular radius sphuṭapramāṇārdha above the center and the upper-limb shadow formula is exact (and practically useful for timing the eclipse). On other nights, part of the Moon's disk is dark, so the topmost bright point need not lie at the full upper limb and the shadow is only approximate.}
\NotesEnd
\VerseBi{8.8}{\SA{स्पष्टापक्रमभागै}\allowbreak{}\SA{र्मध्यच्छायार्कव}\allowbreak{}\SA{च्छशाङ्कस्य} \SA{।}\\
\SA{शशिवद्भौमादीनामृक्षाणां} \SA{तु} \SA{स्वकात्} \SA{ध्रुवकात्} \mbox{\SA{॥}~\SA{८}~\SA{॥}}}{Find the meridian shadow of the Moon from the degrees of its true declination, just as you do for the Sun. For Mars and the other planets, work just as you do for the Moon. For the stars, do the same from their own polar longitudes.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{मध्यच्छाया} (\emph{meridian shadow})}{Literally ``middle shadow'', the shadow when the body crosses the meridian (the noon shadow for the Sun).}
\NoteItem{Sea}{TERM}{\SA{ऋक्षाणाम्} (\emph{the stars})}{ṛkṣa refers to the 27 or 28 asterisms (nakṣatra) along the Moon's path, specifically their fixed junction stars.}
\NoteItem{Sea}{TERM}{\SA{ध्रुवकात्} (\emph{polar longitudes})}{Literally ``fixed [longitude]'': the ecliptic longitude where the hour circle (declination circle) through a star meets the ecliptic, used with the star's polar latitude to get its true declination.}
\NotesEnd
\VerseBi{8.9}{\SA{इह} \SA{नोद्दिष्टं} \SA{यत्} \SA{तद्रविवद्गतशेषनाडिकाद्येषु} \SA{।}\\
\SA{आर्याभिर्नवभिरयं} \SA{चन्द्रच्छायाऽष्टमोऽध्यायः} \mbox{\SA{॥}~\SA{९}~\SA{॥}}}{Whatever has not been stated here for the elapsed and remaining nāḍikās and the rest, do just as you do for the Sun. This is the eighth chapter, the Shadow of the Moon, in 9 āryā verses.}
\BGChapter{9}{CHAPTER 9}{\SA{ग्रहमेलन}}{Grahamelana}{Conjunction of Planets}{Planetary conjunctions in longitude, north-south separation from latitudes and diameters, and exact conjunction times.}{Ch. 9 · Planet Conjunctions}
\VerseBi{9.1}{\SA{शून्येशा११०} \SA{यमतिथयः} \SA{१५२} \SA{षडगाः} \SA{७६} \SA{षट्त्रीन्दवः} \SA{१३६} \SA{खगुणचन्द्राः} \SA{१३०} \SA{।}\\
\SA{क्रान्तेर्विक्षेपकलाः} \SA{कुजबुधगुरुशुक्ररविजानाम्} \mbox{\SA{॥}~\SA{१}~\SA{॥}}}{The minutes of latitude from the ecliptic for Mars, Mercury, Jupiter, Venus, and Saturn are 110, 152, 76, 136, and 130.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{शून्येशा११०} \SA{यमतिथयः} \SA{१५२} \SA{षडगाः} \SA{७६} \SA{षट्त्रीन्दवः} \SA{१३६} \SA{खगुणचन्द्राः} \SA{१३०} (\emph{110, 152, 76, 136, and 130})}{Bhūtasaṃkhyā numbers (read right to left): zero-lords (0, 11) = 110, twins-lunar days (2, 15) = 152 (the 1902 print had the misprint yamatithiyaḥ), six-mountains (6, 7) = 76, six-three-moons (6, 3, 1) = 136, sky-qualities-moons (0, 3, 1) = 130.}
\NoteItem{Sea}{TERM}{\SA{क्रान्तेर्} (\emph{from the ecliptic})}{Literally from the declination (krānti), here used for the ecliptic (krāntivṛtta) from which celestial latitude (vikṣepa) is measured.}
\NoteItem{Ink}{MATH}{\SA{विक्षेपकलाः} (\emph{minutes of latitude})}{These five constants (in arcminutes) are the maximum mean geocentric latitudes used as multipliers in 9.10 to find a planet's latitude at any position.}
\NotesEnd
\VerseBi{9.3}{\SA{व्यासार्धं} \SA{संयुक्तं} \SA{त्रिगुणान्त्यफलज्ययाऽन्त्यकर्णोनम्} \SA{।}\\
\SA{त्रिघनगुणं} \SA{स्वदृगंशैर्गुणयाऽन्त्यफलज्यया} \SA{भक्तम्} \mbox{\SA{॥}~\SA{३}~\SA{॥}}}{Add three times the Sine of the greatest correction to the Radius and subtract the last hypotenuse. Multiply that by 27, and divide by the Sine of the greatest correction multiplied by the planet's own degrees of visibility.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{त्रिघनगुणं} (\emph{Multiply that by 27})}{Literally multiplied by the cube of 3 (trighana = 3\textasciicircum{}3 = 27).}
\NoteItem{Sea}{TERM}{\SA{स्वदृगंशैः} (\emph{the planet's own degrees of visibility})}{Literally its own degrees of sight (dṛgaṃśa), meaning the visibility arc from the Sun (kālāṃśa: Mars 17°, Mercury 13°, Jupiter 11°, Venus 9°, Saturn 15°).}
\NoteItem{Ink}{MATH}{\SA{त्रिगुणान्त्यफलज्ययाऽन्त्यकर्णोनम्} ... \SA{अन्त्यफलज्यया} \SA{भक्तम्} (\emph{Add three times the Sine of the greatest correction to the Radius and subtract the last hypotenuse ... divide by the Sine of the greatest correction})}{Here antyaphalajyā is the radius r of the fast epicycle (maximum fast-correction Sine) and antyakarṇa is the final fast hypotenuse H. So (R + 3r - H)/r equals 2 at apogee (H = R + r), 3 at mean distance (H = R), and 4 at perigee (H = R - r), giving an apparent diameter of 27*(R + 3r - H)/(d*r) minutes, which equals 81/d minutes at mean distance (e.g. 9' for Venus at d = 9, 5'24`` for Saturn at d = 15), varying linearly in the ratio 2:3:4.}
\NotesEnd
\VerseBi{9.4}{\SA{स्फुटमानकला} \SA{भूमिजबुधसुर}\allowbreak{}\SA{गुरुशुक्रसूर्य}\allowbreak{}\SA{पुत्त्राणाम्} \SA{।}\\
\SA{नाधःस्थयोर्ज्ञसित}\allowbreak{}\SA{योरासन्नत्वाद्र}\allowbreak{}\SA{वेरसितम्} \mbox{\SA{॥}~\SA{४}~\SA{॥}}}{This gives the true diameters in minutes of Mars, Mercury, Jupiter, Venus, and Saturn. Mercury and Venus, which stand below the Sun, have no dark part because they are near the Sun.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{सुरगुरु} (\emph{Jupiter})}{Literally teacher of the shining ones (sura-guru, an epithet of Bṛhaspati/Jupiter).}
\NoteItem{Ink}{MATH}{\SA{नाधःस्थयोर्ज्ञसित}\allowbreak{}\SA{योरासन्नत्वाद्र}\allowbreak{}\SA{वेरसितम्} (\emph{Mercury and Venus, which stand below the Sun, have no dark part because they are near the Sun.})}{In Brahmagupta's geocentric order, Mercury and Venus orbit below the Sun like the Moon, so a reader might expect them to show dark phases (asita) as the Moon does. Brahmagupta holds that their closeness to the Sun prevents any dark phase from appearing.}
\NotesEnd
\VerseBi{9.5}{\SA{भुक्त्यन्तरेण} \SA{भक्तं} \SA{ग्रहान्तरं} \SA{फलदिनैरधिकभुक्तौ} \SA{।}\\
\SA{प्रागूनगतौ} \SA{पश्चाद्युतिरधिके} \SA{वक्रिणोर्व्यस्ता} \mbox{\SA{॥}~\SA{५}~\SA{॥}}}{Divide the difference between the two planets by the difference of their daily motions. The quotient gives the days. When the planet with the greater daily motion is greater in longitude, the conjunction was earlier by those days. When the planet with the smaller daily motion is greater, the conjunction is later. When both are retrograde, this is reversed.}
\VerseBi{9.6}{\SA{एको} \SA{वक्री} \SA{भुक्त्योर्युत्योनः} \SA{प्रागथाधिकः} \SA{पश्चात्} \SA{।}\\
\SA{ग्रहयोरन्तरलिप्तास्तथैव} \SA{भक्ताः} \SA{स्वभुक्तिगुणाः} \mbox{\SA{॥}~\SA{६}~\SA{॥}}}{When one planet is retrograde, divide by the sum of the two daily motions. If the retrograde planet is smaller in longitude, the conjunction was earlier. If it is greater, the conjunction is later. Divide the minutes of difference between the two planets in the same way, and multiply by each planet's own daily motion.}
\VerseBi{9.7}{\SA{स्वफलमृणं} \SA{प्राक्} \SA{पश्चाद्युतौ} \SA{धनं} \SA{वक्रिणि} \SA{ग्रहे} \SA{व्यस्तम्} \SA{।}\\
\SA{समलिप्तौ} \SA{बुधसितशीघ्रचन्द्रपातेषु} \SA{च} \SA{स्वफलम्} \mbox{\SA{॥}~\SA{७}~\SA{॥}}}{Each planet's own result is negative when the conjunction was earlier and positive when it is later. For a retrograde planet, this is reversed. In this way the two planets become equal in minutes of longitude. Apply each one's own result in the same way to the fast apogees of Mercury and Venus and to the node of the Moon.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ऋणं} ... \SA{धनं} (\emph{negative ... positive})}{Literally debt (ṛṇa) and wealth (dhana), Brahmagupta's standard terms for negative and positive.}
\NoteItem{Ink}{MATH}{\SA{चन्द्रपातेषु} \SA{च} \SA{स्वफलम्} (\emph{to the node of the Moon})}{Because the Moon's node moves retrograde, its own result is applied with reversed sign, just like a retrograde planet. The nodes of the five star-planets move negligibly over a few days.}
\NotesEnd
\VerseBi{9.8}{\SA{बुधसितपातेऽव्यस्तं} \SA{मन्दफलमुपान्त्यशीघ्रफलम्} \SA{।}\\
\SA{शेषाणां} \SA{स्फुटपाताद्विक्षेपो} \SA{मध्यमायोगात्} \mbox{\SA{॥}~\SA{८}~\SA{॥}}}{Apply the slow correction and the penultimate fast correction unreversed to the nodes of Mercury and Venus. For the rest, the latitude comes from adding the true node to the mean planet.}
\NotesBegin
\NoteItem{Ochre}{DOUBT}{\SA{बुधसितपातेऽव्यस्तं} \SA{मन्दफलमुपान्त्यशीघ्रफलम्} \SA{।} \SA{शेषाणां} \SA{स्फुटपाताद्विक्षेपो} \SA{मध्यमायोगात्} (\emph{Apply the slow correction and the penultimate fast correction unreversed to the nodes of Mercury and Venus. For the rest, the latitude comes from adding the true node to the mean planet.})}{The verse is a complete upagīti (27 + 27 mātrās, no lacuna), yet its exact rule is uncertain. The 1902 print inserts an avagraha (\SA{ऽव्यस्तं}, unreversed), whereas 1966 writes \SA{व्यस्तं} without avagraha (which as reversed matches 9.09's mandaphala-vyasta in 1497 MS and 1966, against 1902's mandaphalāvyasta). It is also unclear how mandaphala and upāntya-śīghraphala (glossed by Dvivedī on p. 123, read from the page image, as reversed fast correction) distribute between Mercury/Venus and Mars/Jupiter/Saturn, and 1902 reads madhyamāyogāt against 1966 madhyamāt yogāt and 1497 MS madhyamāt pātāt. Verse 9.09 gives the clear alternative rule.}
\NotesEnd
\VerseBi{9.9}{\SA{मन्दफलस्फुटशशिनो} \SA{विक्षेपो} \SA{भौमगुरुशनीनां} \SA{च} \SA{।}\\
\SA{मन्दफलव्यस्तस्फु}\allowbreak{}\SA{टशीघ्राद्बुधशु}\allowbreak{}\SA{क्रयोरथवा} \mbox{\SA{॥}~\SA{९}~\SA{॥}}}{Or else the latitude of the Moon, Mars, Jupiter, and Saturn comes from their positions corrected by the slow correction. For Mercury and Venus, it comes from their fast apogees corrected by the reversed slow correction.}
\VerseBi{9.10}{\SA{समलिप्तस्फुटमध्यात्} \SA{स्वपातयुक्ताज्ज्ञशुक्रयोः} \SA{शीघ्रात्} \SA{।}\\
\SA{जीवा} \SA{विक्षेपगुणा} \SA{हृताऽन्त्यकर्णेन} \SA{विक्षेपः} \mbox{\SA{॥}~\SA{१०}~\SA{॥}}}{Add each planet's own node to its corrected-mean position at equal minutes of longitude, or to the fast apogee for Mercury and Venus. Take the Sine of that sum, multiply it by the latitude, and divide by the last hypotenuse. That gives the latitude.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{स्फुटमध्यात्} (\emph{corrected-mean position})}{Literally true-mean (sphuṭamadhya), the mean longitude corrected by the slow correction only (mandaphala-sphuṭa of 9.09).}
\NoteItem{Ink}{MATH}{\SA{स्वपातयुक्तात्} ... \SA{विक्षेपगुणा} \SA{हृताऽन्त्यकर्णेन} (\emph{Add each planet's own node ... multiply it by the latitude, and divide by the last hypotenuse})}{The node is added rather than subtracted because Brahmagupta reckons nodes retrograde (360° - Ω). The multiplier is the maximum mean latitude from 9.01, and antyakarṇa is the final fast hypotenuse (for the Moon, the Radius or slow hypotenuse).}
\NotesEnd
\VerseBi{9.11}{\SA{अन्तरयोगौ} \SA{तुल्यान्यदिशोर्विक्षे}\allowbreak{}\SA{पयोर्ग्रहान्तरकम्} \SA{।}\\
\SA{आर्यभटादिष्वेवं} \SA{समलिप्तिकयोर्युतिर्ग्रहयोः} \mbox{\SA{॥}~\SA{११}~\SA{॥}}}{When the two latitudes are in the same direction, their difference is the distance between the two planets. When they are in opposite directions, their sum is that distance. In Āryabhaṭa and the others, this is how the conjunction of two planets at equal minutes of longitude is found.}
\VerseBi{9.12}{\SA{चित्रास्वातिवदुदये} \SA{यथाऽन्यथाऽस्ते} \SA{तथा} \SA{युतौ} \SA{ग्रहयोः} \SA{।}\\
\SA{न} \SA{भवति} \SA{दृग्गणितैक्यं} \SA{यथा} \SA{तदैक्यं} \SA{तदुक्तिरतः} \mbox{\SA{॥}~\SA{१२}~\SA{॥}}}{Just as with Citrā and Svātī it is one way at rising and another way at setting, so too in a conjunction of two planets observation and calculation do not agree. So I now tell how to make them agree.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{चित्रास्वातिवदुदये} \SA{यथाऽन्यथाऽस्ते} (\emph{Just as with Citrā and Svātī it is one way at rising and another way at setting})}{Citrā (Spica, near the ecliptic at about -2° latitude) and Svātī (Arcturus, at about +31° north latitude) have nearly the same ecliptic longitude, yet in northern Indian latitudes they rise nearly together (at Ujjayinī Citrā even rises slightly first) while Svātī sets nearly two hours later than Citrā, showing why equal ecliptic longitude fails to match observed conjunction.}
\NotesEnd
\VerseBi{9.13}{\SA{ग्रहयोः} \SA{स्वोदयलग्ने} \SA{समलिप्तिकयोस्तदस्तलग्ने} \SA{च} \SA{।}\\
\SA{उदयैः} \SA{स्वोदयलग्ने} \SA{सषड्गृहस्वास्तलग्नसमे} \mbox{\SA{॥}~\SA{१३}~\SA{॥}}}{For the two planets at equal minutes of longitude, find each planet's own rising ascendant and its setting descendant. With the rising times of the signs, advance each planet's own rising ascendant until it equals its own setting descendant plus six signs.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{सषड्गृह} (\emph{plus six signs})}{The 1902 print (read from the page image, p. 125) reads \SA{षड्ग्रह} (ṣaḍgraha, six planets), a 1902 print slip. Both the 1497 MS and the 1966 edition read \SA{षड्गृह} (ṣaḍgṛha, six signs = 180°, as in 9.18), which the restored text restores.}
\NoteItem{Ink}{MATH}{\SA{स्वोदयलग्ने} ... \SA{तदस्तलग्ने} (\emph{each planet's own rising ascendant and its setting descendant})}{These are the ecliptic longitudes corrected for the observer (dṛkkarman) that rise and set simultaneously with each planet. Advancing from the rising ascendant to the setting descendant plus 180° (the eastern horizon at setting) using the rising times of the signs gives the planet's diurnal duration in ghaṭikās.}
\NotesEnd
\VerseBi{9.14}{\SA{कृत्वैवं} \SA{दिनघटिका} \SA{ग्रहयोः} \SA{स्वोदयविलग्नयोरूनम्} \SA{।}\\
\SA{ऊनं} \SA{चास्तविलग्नादेष्या} \SA{त्वधिके} \SA{युतिरतीता} \mbox{\SA{॥}~\SA{१४}~\SA{॥}}}{In this way you get the day-ghaṭikās of the two planets. If the smaller of the two planets' rising ascendants is also smaller than the setting descendant, the conjunction is yet to come. If it is greater, the conjunction has already passed.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{स्वोदयविलग्नयोरूनम्} \SA{।} \SA{ऊनं} \SA{चास्तविलग्नादेष्या} \SA{त्वधिके} \SA{युतिरतीता} (\emph{If the smaller of the two planets' rising ascendants is also smaller than the setting descendant, the conjunction is yet to come. If it is greater, the conjunction has already passed.})}{In the linear model L\_i(t) = U\_i + r\_i*t with r\_i = (A\_i - U\_i)/D\_i and U\_1 < U\_2, the crossing time t = (U\_2 - U\_1)/(r\_1 - r\_2) is positive if and only if r\_1 > r\_2. Comparing U\_1 with A\_1 decides the sign whenever r\_1 and r\_2 have opposite signs (or one is zero), but misses some same-sign cases (e.g. two southern planets with U\_1 > A\_1 and r\_1 > r\_2 still cross after rising, and two northern planets with U\_1 < A\_1 and r\_1 < r\_2 near Libra at Ujjayinī cross before rising).}
\NotesEnd
\VerseBi{9.15}{\SA{ऋणमूनं} \SA{धनमधिकं} \SA{स्वोदयलग्नात्} \SA{स्वमस्तलग्नं} \SA{चेत्} \SA{।}\\
\SA{भक्तास्तदन्तरकलाः} \SA{पृथक्} \SA{पृथक्} \SA{स्वदिननाडीभिः} \mbox{\SA{॥}~\SA{१५}~\SA{॥}}}{If a planet's own setting descendant is smaller than its own rising ascendant, the difference is negative. If it is greater, it is positive. Divide the minutes of that difference separately for each planet by its own day-nāḍikās.}
\VerseBi{9.16}{\SA{ऋणयोर्वा} \SA{धनयोर्वाऽन्तरेण} \SA{युत्या} \SA{धनर्णयोर्भक्ताः} \SA{।}\\
\SA{अन्तरलिप्ताः} \SA{स्वोदयविलग्नयोर्लब्धघटिकाभिः} \mbox{\SA{॥}~\SA{१६}~\SA{॥}}}{Take the minutes of difference between the two planets' rising ascendants. Divide them by the difference of those two quotients when both are negative or both are positive, or by their sum when one is positive and the other is negative. This gives the quotient in ghaṭikās.}
\VerseBi{9.17}{\SA{उदयास्तविलग्नान्तरकला} \SA{गुणाः} \SA{स्वदिननाडिकाभक्ताः} \SA{।}\\
\SA{लब्धकलाधिकमूनं} \SA{स्वास्तविलग्नादुदयलग्नम्} \mbox{\SA{॥}~\SA{१७}~\SA{॥}}}{Multiply the minutes of difference between each planet's rising ascendant and setting descendant by those ghaṭikās, and divide by its own day-nāḍikās. Compared with its own setting descendant, increase or decrease each planet's rising ascendant by those quotient minutes}
\VerseBi{9.18}{\SA{यद्यधिकमूनमेवं} \SA{समलिप्तौ} \SA{स्वोदयाद्युतौ} \SA{ग्रहयोः} \SA{।}\\
\SA{रात्रिविलग्नादूनावधिकौ} \SA{षड्गृहयुताद्दृश्यौ} \mbox{\SA{॥}~\SA{१८}~\SA{॥}}}{if it is smaller or greater. In this way the two planets become equal in minutes at the conjunction reckoned from their own rising. If they are less than the night ascendant and greater than it with six signs added, they are visible.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{लब्धकलाधिकमूनं} \SA{स्वास्तविलग्नादुदयलग्नम्} \SA{।} \SA{यद्यधिकमूनम्} (\emph{Compared with its own setting descendant, increase or decrease each planet's rising ascendant by those quotient minutes if it is smaller or greater.})}{The Sanskrit states the pair chiastically (labdhakalādhikam ūnam ... yady adhikam ūnam), which Pṛthūdaka Caturveda (cited by Dvivedī on p. 126, read from the page image) construes as increasing the rising ascendant when it is smaller than the setting descendant and decreasing it when it is greater. In L\_i(t) = U\_i + ((A\_i - U\_i)/D\_i)*t, this equalizes L\_1 and L\_2 for a future conjunction after rising (t > 0, the visible case tested here), and reverses for a past conjunction before rising (t < 0).}
\NoteItem{Ink}{MATH}{\SA{रात्रिविलग्नादूनावधिकौ} \SA{षड्गृहयुताद्दृश्यौ} (\emph{If they are less than the night ascendant and greater than it with six signs added, they are visible.})}{At night, the eastern horizon is the night ascendant L and the western horizon is L + 6 signs (L - 180° mod 360°), so longitudes between L + 6 signs and L lie above the horizon and are visible.}
\NotesEnd
\VerseBi{9.19}{\SA{एवं} \SA{मानैक्यार्धादधिके} \SA{मध्यान्तरे} \SA{युतिर्ग्रहयोः} \SA{।}\\
\SA{स्थित्यर्धविमर्ददले} \SA{हीने} \SA{ताराग्रहोडुयुतौ} \mbox{\SA{॥}~\SA{१९}~\SA{॥}}}{In this way, when the distance between centers is greater than half the sum of the diameters, there is a conjunction of the two planets. When it is less, find half the duration and half the totality. Do the same in a conjunction of star-planets and stars.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ताराग्रहोडुयुतौ} (\emph{Do the same in a conjunction of star-planets and stars.})}{Here uḍu denotes a star or asterism (nakṣatra). When center-to-center separation is less than the sum of the two radii, half-duration (sthityardha) and half-totality (vimardadala) are computed by the eclipse rules, and Dvivedī (p. 128, read from the page image) notes that the same procedure applies to a conjunction of a star-planet and a star.}
\NotesEnd
\VerseBi{9.20}{\SA{लम्बनमर्कग्रहणवदसकृत्} \SA{स्वावनतिलिप्तिकास्पष्टौ} \SA{।}\\
\SA{तात्कालिकविक्षेपौ} \SA{तदन्तरैक्यं} \SA{समान्यदिशोः} \mbox{\SA{॥}~\SA{२०}~\SA{॥}}}{Compute the parallax in longitude iteratively just as in a solar eclipse. Correct the two instantaneous latitudes by each planet's own minutes of parallax in latitude. Take their difference when they are in the same direction, or their sum when they are in opposite directions.}
\VerseBi{9.21}{\SA{विक्षेपो} \SA{मध्यान्तरमूर्ध्वस्थच्छादको} \SA{ग्रहोऽधःस्थः} \SA{।}\\
\SA{मानैक्यार्धादधिके} \SA{नातिस्पष्टा} \SA{स्फुटोक्तिरतः} \mbox{\SA{॥}~\SA{२१}~\SA{॥}}}{That latitude is the distance between centers, and the lower planet is the one that covers the upper one. When the distance between centers is greater than half the sum of the diameters, this conjunction is not very exact. So I now state the exact rule.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{मानैक्यार्धादधिके} \SA{नातिस्पष्टा} (\emph{When the distance between centers is greater than half the sum of the diameters, this conjunction is not very exact.})}{When the two planets have widely different latitudes, the linear interpolation of 9.13-9.18 loses accuracy because sign rising times are nonuniform and the planets move during the interval. Verses 9.22-9.25 give an exact iterative rule.}
\NotesEnd
\VerseBi{9.22}{\SA{ऊनदिनोदितगु}\allowbreak{}\SA{णितादधिकदि}\allowbreak{}\SA{नादूनदिनहृ}\allowbreak{}\SA{ताल्लब्धम्} \SA{।}\\
\SA{अधिकं} \SA{प्राग्युतिरूनं} \SA{यद्यधिकदिनोदितात्} \SA{पश्चात्} \mbox{\SA{॥}~\SA{२२}~\SA{॥}}}{Multiply the greater day by the ghaṭikās risen of the planet with the smaller day, and divide by the smaller day. If the quotient is greater than the ghaṭikās risen of the planet with the greater day, the conjunction was earlier. If it is smaller, the conjunction is later.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{अधिकं} \SA{प्राग्युतिरूनं} \SA{यद्यधिकदिनोदितात्} \SA{पश्चात्} (\emph{If the quotient is greater than the ghaṭikās risen of the planet with the greater day, the conjunction was earlier. If it is smaller, the conjunction is later.})}{Because D\_max > D\_min, the quantity f(t) = (D\_max/D\_min)*u\_min(t) - u\_max(t) increases with time at rate (D\_max/D\_min - 1) > 0 (neglecting slow planetary motion). So f(t\_0) > 0 means f = 0 occurred earlier and f(t\_0) < 0 means it lies later.}
\NotesEnd
\VerseBi{9.23}{\SA{अन्तरमाद्यो} \SA{भूयोऽन्यदिष्टघटिकाफलोनयुतयोश्च} \SA{।}\\
\SA{प्राक्} \SA{पश्चाद्वाऽन्तरयोस्त}\allowbreak{}\SA{दन्तरेणोद्धृतादाद्यात्} \mbox{\SA{॥}~\SA{२३}~\SA{॥}}}{Their difference is the first difference. Choose an arbitrary number of ghaṭikās, decrease or increase the two planets by the results for those ghaṭikās, and find the difference again as the second difference. When both differences point earlier or both point later, divide the first difference by the difference of the two differences,}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{इष्टघटिकाफलोनयुतयोश्च} ... \SA{तदन्तरेणोद्धृतादाद्यात्} (\emph{decrease or increase the two planets by the results for those ghaṭikās ... divide the first difference by the difference of the two differences})}{This is the secant method (regula falsi) applied to f(t) = (D\_max/D\_min)*u\_min - u\_max. Stepping by Δt in the indicated direction and updating both planets' positions gives a second residual d\_2, yielding the time correction Δt* = Δt * d\_1 / |d\_1 - d\_2| if both residuals have the same sign, or Δt * d\_1 / (d\_1 + d\_2) if the root was bracketed.}
\NotesEnd
\VerseBi{9.24}{\SA{युत्याऽन्यथेष्टघटिका}- \SA{गुणितात्} \SA{फलनाडिका} \SA{यथाऽऽद्यवशात्} \SA{।}\\
\SA{प्राक्} \SA{समलिप्तिककालात्} \SA{पश्चाद्वा} \SA{ग्रहयुतिर्भवति} \mbox{\SA{॥}~\SA{२४}~\SA{॥}}}{and otherwise divide it by their sum, then multiply by the chosen ghaṭikās to get the result in nāḍikās. According to the first difference, the conjunction of the two planets happens earlier or later than the time of equal minutes of longitude by those nāḍikās.}
\VerseBi{9.25}{\SA{स्वदिनघटिकावि}\allowbreak{}\SA{भक्तस्तदुदित}\allowbreak{}\SA{परदिवसना}\allowbreak{}\SA{डिकाघातः} \SA{।}\\
\SA{तुल्यः} \SA{परोदिताभिर्घटिकाभिर्यदि} \SA{युतिर्ग्रहयोः} \mbox{\SA{॥}~\SA{२५}~\SA{॥}}}{Multiply the ghaṭikās risen of one planet by the other planet's day-nāḍikās, and divide by the first planet's own day-ghaṭikās. If that equals the ghaṭikās risen of the other planet, the two planets are in conjunction.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{स्वदिनघटिकावि}\allowbreak{}\SA{भक्तस्तदुदित}\allowbreak{}\SA{परदिवसना}\allowbreak{}\SA{डिकाघातः} \SA{।} \SA{तुल्यः} \SA{परोदिताभिर्घटिकाभिर्यदि} (\emph{Multiply the ghaṭikās risen of one planet by the other planet's day-nāḍikās, and divide by the first planet's own day-ghaṭikās. If that equals the ghaṭikās risen of the other planet})}{Brahmagupta's exact condition for observed conjunction is u\_1/D\_1 = u\_2/D\_2 (equal fractions of each planet's diurnal arc elapsed since rising), which coincides with simultaneous rising at u = 0, simultaneous culmination (equal right ascension) at u = D/2, and simultaneous setting at u = D.}
\NotesEnd
\VerseBi{9.26}{\SA{विक्षेपमानसम}\allowbreak{}\SA{कलदिनघटि}\allowbreak{}\SA{कास्वोदयास्तलग्नाद्यैः} \SA{।}\\
\SA{षड्विंशत्यार्याणां} \SA{नवमो} \SA{ग्रहमेलनाध्यायः} \mbox{\SA{॥}~\SA{२६}~\SA{॥}}}{With latitudes, diameters, equal minutes of longitude, day-ghaṭikās, each planet's own rising ascendant and setting descendant, and the rest, this is the ninth chapter, on the conjunction of planets, in 26 āryā verses.}
\NotesBegin
\NoteItem{Ochre}{SLIP}{\SA{षड्विंशत्यार्याणां} (\emph{in 26 āryā verses})}{All witnesses (1497 MS, 1902 print, and 1966 edition, which brackets ``(25)'' before 26) state 26 āryā verses in the colophon, yet only 25 verses survive in the manuscripts (both 1497 MS and 1966 jump directly from 9.01 to 9.03). On p. 120 of the 1902 print (read from the page image), Sudhākara Dvivedī notes that the second āryā is missing from the manuscripts and supplies a bracketed verse 9.02 of his own, which the restored text omits.}
\NoteItem{Sea}{TERM}{\SA{ग्रहमेलनाध्यायः} (\emph{chapter, on the conjunction of planets})}{Literally the chapter on the meeting of planets (grahamelana, synonymous with grahayuti).}
\NotesEnd
\BGChapter{10}{CHAPTER 10}{\SA{भग्रहयुति}}{Bhagrahayuti}{Conjunction of Stars and Planets}{Polar longitudes and latitudes of the 28 junction stars and Agastya, conjunctions of planets with stars, and sighting planets with two gnomons.}{Ch. 10 · Star Conjunctions}
\VerseBi{10.1}{\SA{अष्टनखैर्मेषे} \SA{गवि} \SA{रदलिप्तोनैर्गुणस्वरैर्मिथुने} \SA{।}\\
\SA{कर्कटके} \SA{गुणषोडशधृतिभिः} \SA{सिंहे} \SA{नवत्रिघनैः} \mbox{\SA{॥}~\SA{१}~\SA{॥}}}{In Aries, 8 and 20. In Taurus, the same minus 32 minutes. In Gemini, 3 and 7. In Cancer, 3, 16, and 18. In Leo, 9 and 27.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{नख} (\emph{20})}{bhūtasaṃkhyā: finger- and toenails = 20}
\NoteItem{Sea}{TERM}{\SA{रद} (\emph{32})}{bhūtasaṃkhyā: teeth = 32 (giving 7°28' and 19°28' in Taurus, i.e., 37°28' and 49°28' for Kṛttikā and Rohiṇī)}
\NoteItem{Sea}{TERM}{\SA{गुणस्वर} (\emph{3 and 7})}{bhūtasaṃkhyā: guṇa (three qualities) = 3, svara (seven musical notes) = 7}
\NoteItem{Sea}{TERM}{\SA{धृति} (\emph{18})}{bhūtasaṃkhyā: the 18-syllable meter dhṛti = 18}
\NoteItem{Sea}{TERM}{\SA{त्रिघन} (\emph{27})}{literally cube of 3 = 27}
\NotesEnd
\VerseBi{10.2}{\SA{कन्यायां} \SA{पञ्चनखैस्तुलिनि} \SA{त्र्यतिधृतिभिरलिनि} \SA{सेषुकलैः} \SA{।}\\
\SA{द्विचतुर्दशातिधृतिभिर्धनुषि} \SA{शशाङ्कमनुनखतत्त्वैः} \mbox{\SA{॥}~\SA{२}~\SA{॥}}}{In Virgo, 5 and 20. In Libra, 3 and 19. In Scorpio, 2, 14, and 19, each with 5 minutes added. In Sagittarius, 1, 14, 20, and 25.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अतिधृति} (\emph{19})}{bhūtasaṃkhyā: the 19-syllable meter atidhṛti = 19}
\NoteItem{Sea}{TERM}{\SA{इषु} (\emph{5})}{bhūtasaṃkhyā: five arrows = 5 (giving 2°5', 14°5', and 19°5' in Scorpio)}
\NoteItem{Sea}{TERM}{\SA{शशाङ्कमनुनखतत्त्वैः} (\emph{1, 14, 20, and 25})}{bhūtasaṃkhyā: śaśāṅka (moon) = 1, manu (14 Manus) = 14, nakha (nails) = 20, tattva (25 Sāṅkhya principles) = 25 (the fourth star is Abhijit at 265°)}
\NotesEnd
\VerseBi{10.3}{\SA{मकरेऽष्टनखैः} \SA{कुम्भे} \SA{नखषड्विंशैर्झषे} \SA{मुनित्रिंशैः} \SA{।}\\
\SA{पृथगश्विन्यादीनां} \SA{ध्रुवकांशैर्योगतारास्थैः} \mbox{\SA{॥}~\SA{३}~\SA{॥}}}{In Capricorn, 8 and 20. In Aquarius, 20 and 26. In Pisces, 7 and 30. These are, one by one, the degrees of polar longitude at the junction stars of Aśvinī and the rest.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{मुनि} (\emph{7})}{bhūtasaṃkhyā: seven sages = 7}
\NoteItem{Sea}{TERM}{\SA{ध्रुवक} (\emph{polar longitude})}{the ecliptic longitude cut by the declination circle through a star}
\NoteItem{Sea}{TERM}{\SA{योगतारा} (\emph{junction star})}{the principal star of an asterism with which conjunction is reckoned}
\NotesEnd
\VerseBi{10.4}{\SA{ध्रुवकादूनः} \SA{पश्चादधिकः} \SA{प्राग्वक्रितेऽन्यथा} \SA{योगः} \SA{।}\\
\SA{अन्यद्ग्रहमेलक}\allowbreak{}\SA{वद्ध्रुवकक्रान्ते}\allowbreak{}\SA{र्भविक्षेपाः} \mbox{\SA{॥}~\SA{४}~\SA{॥}}}{When a planet is less than the polar longitude, its conjunction with the star is yet to come. When it is greater, the conjunction is past. For a retrograde planet, it is the reverse. Everything else is as in the conjunction of planets. The latitudes of the stars are measured from the declination of their polar longitude.}
\VerseBi{10.5}{\SA{सौम्या} \SA{दशार्कविषया} \SA{याम्याः} \SA{शरदशभवा} \SA{रसाः} \SA{सौम्याः} \SA{।}\\
\SA{खं} \SA{सप्त} \SA{दक्षिणाः} \SA{खं} \SA{सौम्याः} \SA{सूर्यत्रयोदशकाः} \mbox{\SA{॥}~\SA{५}~\SA{॥}}}{North: 10, 12, and 5. South: 5, 10, and 11. North: 6, then 0. South: 7, then 0. North: 12 and 13.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अर्कविषया} (\emph{12, and 5})}{bhūtasaṃkhyā: arka (12 Ādityas/Suns) = 12, viṣaya (5 sense-objects) = 5}
\NoteItem{Sea}{TERM}{\SA{शरदशभवा} (\emph{5, 10, and 11})}{bhūtasaṃkhyā: śara (5 arrows) = 5, bhava (11 Rudras) = 11}
\NoteItem{Sea}{TERM}{\SA{रसाः} (\emph{6})}{bhūtasaṃkhyā: six tastes = 6}
\NoteItem{Sea}{TERM}{\SA{खम्} (\emph{0})}{bhūtasaṃkhyā: kha (sky/empty space) = 0}
\NoteItem{Sea}{TERM}{\SA{सूर्य} (\emph{12})}{bhūtasaṃkhyā: 12 Suns = 12}
\NotesEnd
\VerseBi{10.6}{\SA{दक्षिणतो} \SA{भवयमलाः} \SA{सप्तत्रिंशदुदगंशका} \SA{याम्याः} \SA{।}\\
\SA{अध्यर्धत्रिचतुष्का}\allowbreak{}\SA{र्धनवमसत्र्यं}\allowbreak{}\SA{शविषयशराः} \mbox{\SA{॥}~\SA{६}~\SA{॥}}}{South: 11 and 2. North: 37 degrees. South: \(1\tfrac{1}{2}\), 3, 4, \(8\tfrac{1}{2}\), \(5\tfrac{1}{3}\), and 5.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{भवयमलाः} (\emph{11 and 2})}{bhūtasaṃkhyā: bhava (11 Rudras) = 11, yamala (twins) = 2}
\NoteItem{Sea}{TERM}{\SA{अर्धनवम} (\emph{8 1/2})}{Sanskrit ordinal idiom ``half-ninth'' = \(8\tfrac{1}{2}\)}
\NoteItem{Sea}{TERM}{\SA{सत्र्यंशविषयशराः} (\emph{5 1/3, and 5})}{viṣaya (5 sense-objects) with \(\tfrac{1}{3}\) added = \(5\tfrac{1}{3}\); śara (5 arrows) = 5}
\NotesEnd
\VerseBi{10.7}{\SA{सौम्या} \SA{द्व्यधिका} \SA{षष्टिस्त्रिंशत्} \SA{षट्त्रिंशदितरतो} \SA{लिप्ताः} \SA{।}\\
\SA{अष्टादशोत्तरा} \SA{जिनषड्विंशत्यम्बराण्यंशाः} \mbox{\SA{॥}~\SA{७}~\SA{॥}}}{North: 62, 30, and 36. In the opposite direction, 18 minutes. North: 24, 26, and 0 degrees.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{जिनषड्विंशत्यम्बराणि} (\emph{24, 26, and 0})}{bhūtasaṃkhyā: jina (24 Jinas/Tīrthaṅkaras) = 24, ambara (sky) = 0}
\NotesEnd
\VerseBi{10.8}{\SA{प्राजेशयोगतारा} \SA{विक्षेपांशैः} \SA{कलात्रिघनहीनैः} \SA{।}\\
\SA{आग्नेयस्य} \SA{कलानामेकोनत्रिंशता} \SA{हीनैः} \mbox{\SA{॥}~\SA{८}~\SA{॥}}}{For the junction star of Rohiṇī, the degrees of latitude are decreased by 27 minutes. For Kṛttikā, they are decreased by 29 minutes.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{प्राजेश} (\emph{Rohiṇī})}{literally ``belonging to Prajāpati,'' the presiding deity of Rohiṇī (net latitude 4°33' south; trighana = cube of 3 = 27)}
\NoteItem{Sea}{TERM}{\SA{आग्नेयस्य} (\emph{Kṛttikā})}{literally ``belonging to Agni,'' the presiding deity of Kṛttikā (net latitude 4°31' north)}
\NotesEnd
\VerseBi{10.9}{\SA{पञ्चदशकलाहीनैश्चित्रायाः} \SA{सप्तभिर्विशाखायाः} \SA{।}\\
\SA{षट्सप्तत्या} \SA{मैत्रस्यैन्द्रस्य} \SA{त्रिंशता} \SA{हीनैः} \mbox{\SA{॥}~\SA{९}~\SA{॥}}}{For Citrā, they are decreased by 15 minutes. For Viśākhā, by 7. For Anurādhā, by 76. For Jyeṣṭhā, by 30.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{मैत्रस्य} (\emph{Anurādhā})}{literally ``belonging to Mitra,'' the presiding deity of Anurādhā (net latitude 1°44' south)}
\NoteItem{Sea}{TERM}{\SA{ऐन्द्रस्य} (\emph{Jyeṣṭhā})}{literally ``belonging to Indra,'' the presiding deity of Jyeṣṭhā (net latitude 3°30' south)}
\NotesEnd
\VerseBi{10.10}{\SA{छादयति} \SA{योगतारां} \SA{मानार्धोनाधिकाद्भविक्षेपात्} \SA{।}\\
\SA{स्फुटविक्षेपो} \SA{यस्याधिकोनको} \SA{भवति} \SA{समदिक्स्थः} \mbox{\SA{॥}~\SA{१०}~\SA{॥}}}{A planet covers a junction star when its true latitude lies in the same direction as the star's latitude, is greater than the star's latitude minus half the planet's diameter, and is less than the star's latitude plus half that diameter.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{समदिक्स्थः} (\emph{in the same direction})}{assumes the star's latitude is at least half the planet's diameter; stars at 0° latitude are covered in either direction when the planet's latitude is less than its semidiameter}
\NotesEnd
\VerseBi{10.11}{\SA{विक्षेपांशद्वितयादधिको} \SA{वृषभस्य} \SA{सप्तदशभागे} \SA{।}\\
\SA{यस्य} \SA{ग्रहस्य} \SA{याम्यो} \SA{भिनत्ति} \SA{शकटं} \SA{स} \SA{रोहिण्याः} \mbox{\SA{॥}~\SA{११}~\SA{॥}}}{Whichever planet has a southern latitude greater than 2 degrees at 17 degrees of Taurus pierces the cart of Rohiṇī.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{शकटम्} (\emph{cart})}{the V-shaped asterism of Rohiṇī (the Hyades), pictured as a cart}
\NotesEnd
\VerseBi{10.12}{\SA{विक्षेपान्ते} \SA{सौम्ये} \SA{तृतीयतारां} \SA{भिनत्ति} \SA{पित्र्यस्य} \SA{।}\\
\SA{इन्दुर्भिनत्ति} \SA{पुष्यं} \SA{पौष्णं} \SA{वारुणमविक्षिप्तः} \mbox{\SA{॥}~\SA{१२}~\SA{॥}}}{At the northern limit of its latitude, the Moon pierces the third star of Maghā. With no latitude, the Moon pierces Puṣya, Revatī, and Śatabhiṣaj.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{पित्र्यस्य} (\emph{Maghā})}{literally ``belonging to the ancestors (pitṛ),'' the presiding deities of Maghā}
\NoteItem{Sea}{TERM}{\SA{पौष्णं} \SA{वारुणम्} (\emph{Revatī, and Śatabhiṣaj})}{literally ``belonging to Pūṣan'' (Revatī) and ``belonging to Varuṇa'' (Śatabhiṣaj)}
\NoteItem{Ink}{MATH}{\SA{वारुणमविक्षिप्तः} (\emph{With no latitude, the Moon pierces ... Śatabhiṣaj})}{in 10.7 Śatabhiṣaj has latitude 18' south, just beyond the Moon's mean semidiameter (about 16') and near its perigee semidiameter}
\NotesEnd
\VerseBi{10.13}{\SA{कृत्वाऽपि} \SA{दृष्टिकर्म} \SA{श्रीषेणार्यभटविष्णुचन्द्रोक्तम्} \SA{।}\\
\SA{प्रतिदिनमुदयेऽस्ते} \SA{वा} \SA{न} \SA{भवति} \SA{दृग्गणितयोरैक्यम्} \mbox{\SA{॥}~\SA{१३}~\SA{॥}}}{Even after you do the correction for the observer taught by Śrīṣeṇa, Āryabhaṭa, and Viṣṇucandra, observation and calculation do not agree day by day at rising or setting.}
\VerseBi{10.14}{\SA{भमुनिमृगव्याधानां} \SA{यतस्ततो} \SA{दृष्टिकर्म} \SA{वक्ष्यामि} \SA{।}\\
\SA{दृग्गणितसमं} \SA{देयं} \SA{शिष्याय} \SA{चिरोषितायेदम्} \mbox{\SA{॥}~\SA{१४}~\SA{॥}}}{Because this happens for the stars, Agastya, and Mṛgavyādha, I will teach a correction for the observer where observation and calculation agree. Give this to a student who has lived with you a long time.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{मुनि} (\emph{Agastya})}{literally ``the sage,'' Brahmagupta's name throughout this chapter for the star Agastya (Canopus), not the bhūtasaṃkhyā for 7}
\NoteItem{Sea}{TERM}{\SA{मृगव्याधानाम्} (\emph{Mṛgavyādha})}{literally ``the Deer-Hunter,'' the star Sirius}
\NoteItem{Sea}{TERM}{\SA{चिरोषिताय} (\emph{who has lived with you a long time})}{literally ``long-resident,'' a pupil who has stayed long at the teacher's house}
\NotesEnd
\VerseBi{10.15}{\SA{क्रान्तिज्या} \SA{तत्क्रान्तिर्विक्षेपक्रा}\allowbreak{}\SA{न्तिचापभागानाम्} \SA{।}\\
\SA{संयोगान्तरजीवा} \SA{स्वक्रान्तिज्यैकभिन्नदिशाम्} \mbox{\SA{॥}~\SA{१५}~\SA{॥}}}{Call the Sine of the declination ``that declination.'' Add the degrees of latitude and the arc of declination when they lie in the same direction, or take their difference when they lie in opposite directions. The Sine of that result is its own Sine of the declination.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{तत्क्रान्तिः} (\emph{that declination})}{Brahmagupta's label for the Sine of the declination of the ecliptic longitude or polar longitude, contrasted with svakrāntijyā, the body's own Sine of the declination including latitude}
\NotesEnd
\VerseBi{10.16}{\SA{एवं} \SA{भमुनिध्रुवयोर्ग्रहतत्क्रान्त्या} \SA{च} \SA{दृष्टिकर्माद्यम्} \SA{।}\\
\SA{कृत्वा} \SA{ग्रहे} \SA{भमुनिवत्} \SA{तस्मात्} \SA{स्वक्रान्तिजीवा} \SA{च} \mbox{\SA{॥}~\SA{१६}~\SA{॥}}}{You find them this way for the polar longitudes of a star and Agastya. On a planet, do the first correction for the observer with that declination of the planet, and from that result find its own Sine of the declination too, just as for a star or Agastya.}
\NotesBegin
\NoteItem{Ochre}{DOUBT}{\SA{ग्रहतत्क्रान्त्या} \SA{च} ... \SA{स्वक्रान्तिजीवा} \SA{च} (\emph{with that declination of the planet ... find its own Sine of the declination too})}{read from the page image (1902 p. 136): Sudhākara takes grahatatkrāntyā ca with the first correction (glossing tatkrānti as the shifted declination of 10.17 because it is of the same kind) and keeps ca; MS 1497 and the 1966 print read svakrāntijīvā vā (``or''), which instead lets grahatatkrāntyā ca pair with bhamunidhruvayoḥ as an alternative way to get the planet's own Sine of the declination directly from the uncorrected planet}
\NotesEnd
\VerseBi{10.17}{\SA{त्रिज्याप्तासुभिरुद}\allowbreak{}\SA{यैर्घाताद्विक्षेप}\allowbreak{}\SA{सत्रिभक्रान्त्योः} \SA{।}\\
\SA{ऋणधनमेकान्यदिशोस्तयोर्ग्रहे} \SA{न} \SA{भमुनिध्रुवके} \mbox{\SA{॥}~\SA{१७}~\SA{॥}}}{Multiply the latitude by the declination of the planet plus 3 signs, and divide by the Radius to get prāṇas. Convert them using the rising times, and subtract them from the planet when those two lie in the same direction, or add them when they lie in opposite directions. Do this for a planet, not for the polar longitude of a star or Agastya.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{सत्रिभक्रान्त्योः} (\emph{declination of the planet plus 3 signs})}{here means the Sine of that declination, since the product is divided by the Radius; this first correction (āyana-dṛkkarman) uses the standard small-angle approximation omitting division by cos\textsuperscript{2} δ}
\NotesEnd
\VerseBi{10.18}{\SA{तत्स्वक्रान्तिज्याभ्यां} \SA{चन्द्रादीनां} \SA{पृथक्} \SA{चरप्राणान्} \SA{।}\\
\SA{कृत्वाऽर्कवत्} \SA{तदन्तरसंयोगौ} \SA{तुल्यभिन्नदिशाम्} \mbox{\SA{॥}~\SA{१८}~\SA{॥}}}{From that Sine of the declination and the body's own Sine of the declination, compute separately the prāṇas of ascensional difference for the Moon and the rest, just as for the Sun. Take their difference when the two declinations lie in the same direction, and their sum when they lie in opposite directions.}
\VerseBi{10.19}{\SA{तत्प्राणैर्विक्षेपे} \SA{सौम्ये} \SA{हीनो} \SA{ग्रहोऽधिको} \SA{याम्ये} \SA{।}\\
\SA{उदयैर्भध्रुवको} \SA{वागस्त्यध्रुवकोऽथवा} \SA{लग्नम्} \mbox{\SA{॥}~\SA{१९}~\SA{॥}}}{Using the rising times, subtract those prāṇas from the planet, or from the polar longitude of a star or of Agastya, when the latitude is north, and add them when it is south. This gives the ascendant.}
\VerseBi{10.20}{\SA{उदये} \SA{ग्रहभमुनीनामस्तमये} \SA{षड्गृहाधिकः} \SA{सौम्ये} \SA{।}\\
\SA{अधिको} \SA{याम्ये} \SA{हीनः} \SA{षड्राशियुतोऽस्तमयलग्नम्} \mbox{\SA{॥}~\SA{२०}~\SA{॥}}}{That holds for the rising of a planet, a star, or Agastya. At setting, add 6 signs first, add those prāṇas when the latitude is north and subtract them when it is south, and add 6 signs again. This gives the descendant.}
\VerseBi{10.21}{\SA{उदयविलग्नादधिके} \SA{षड्राशियुतास्तलग्नभाद्धीने} \SA{।}\\
\SA{रात्रिविलग्ने} \SA{दृश्यो} \SA{दिनेऽपि} \SA{चन्द्रोऽन्यथाऽदृश्यः} \mbox{\SA{॥}~\SA{२१}~\SA{॥}}}{When the ascendant at night is greater than the rising ascendant and less than the point of the descendant plus 6 signs, the Moon is visible, and by day too. Otherwise it is not visible.}
\VerseBi{10.22}{\SA{प्रागुदयलग्नमूनं} \SA{लग्नादधिकं} \SA{ग्रहोदयः} \SA{पश्चात्} \SA{।}\\
\SA{ऊनमधिकेन} \SA{तुल्यं} \SA{कृत्वा} \SA{घटिकाः} \SA{स्वराश्युदयैः} \mbox{\SA{॥}~\SA{२२}~\SA{॥}}}{If the rising ascendant is less than the ascendant, the planet's rising was earlier. If it is greater, the planet's rising is later. Make the smaller equal to the larger using the rising times of the respective signs to get the ghaṭikās.}
\VerseBi{10.23}{\SA{प्रागस्तमयो} \SA{लग्नादूनं} \SA{षड्गृहयुतोऽस्तमयलग्नम्} \SA{।}\\
\SA{अधिकं} \SA{पश्चाद्घटिकाः} \SA{कृत्वा} \SA{सममूनमधिकं} \SA{चेत्} \mbox{\SA{॥}~\SA{२३}~\SA{॥}}}{If the descendant plus 6 signs is less than the ascendant, setting was earlier. If it is greater, setting is later. Make the smaller equal to the larger to get the ghaṭikās.}
\VerseBi{10.24}{\SA{तात्कालिकोपकरणैः} \SA{सकृदागतनाडिकाभिरह्नीन्दोः} \SA{।}\\
\SA{रात्रौ} \SA{वा} \SA{प्रतिघटिकं} \SA{प्राग्वत्} \SA{शृङ्गोन्नतिः} \SA{कार्या} \mbox{\SA{॥}~\SA{२४}~\SA{॥}}}{With the instantaneous elements and the nāḍikās found in a single step, compute the elevation of the horn of the Moon for every ghaṭikā, by day or by night, as before.}
\VerseBi{10.25}{\SA{मध्यच्छाया} \SA{रविवत्} \SA{स्वक्रान्त्या} \SA{दर्शने} \SA{सतीष्टा} \SA{च} \SA{।}\\
\SA{एवं} \SA{ग्रहभमुनीनामन्तरघटिकागुणां} \SA{भुक्तिम्} \mbox{\SA{॥}~\SA{२५}~\SA{॥}}}{When it is visible, find the meridian shadow and the shadow at any desired time just as for the Sun, using its own declination. In the same way, take the daily motion multiplied by the intervening ghaṭikās between planets, stars, and Agastya.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ग्रहभमुनीनामन्तरघटिका} (\emph{the intervening ghaṭikās between planets, stars, and Agastya})}{read from the page image (1902 p. 140): Sudhākara construes evam grahabhamunīnām with antaraghaṭikāguṇāṃ bhuktim (the time separating the rising or setting of a planet from that of a star or Agastya), not with the shadow clause in the first half}
\NotesEnd
\VerseBi{10.26}{\SA{षष्ट्या} \SA{विभजेल्लब्धं} \SA{प्रागुदयास्तमययोर्ग्रहे} \SA{शोध्यम्} \SA{।}\\
\SA{पश्चात्} \SA{क्षेप्यं} \SA{प्रतिदिनमुदयास्तमयावसकृदेवम्} \mbox{\SA{॥}~\SA{२६}~\SA{॥}}}{Divide that by 60. Subtract the quotient from the planet when rising or setting was earlier, and add it when later. Repeat this process to get the daily rising and setting.}
\VerseBi{10.27}{\SA{इष्टात्} \SA{कालाद्भानोरुदयास्ताद्वा} \SA{ग्रहोदयास्तमयौ} \SA{।}\\
\SA{तात्कालिकैर्विलग्नं} \SA{ग्रहोदयास्तमयलग्नाद्यैः} \mbox{\SA{॥}~\SA{२७}~\SA{॥}}}{Find the rising and setting of a planet from a desired time, or from sunrise or sunset. Find the ascendant from the planet's instantaneous rising ascendant, descendant, and other elements.}
\NotesBegin
\NoteItem{Ochre}{DOUBT}{\SA{तात्कालिकैर्विलग्नं} \SA{ग्रहोदयास्तमयलग्नाद्यैः} (\emph{Find the ascendant from the planet's instantaneous rising ascendant, descendant, and other elements.})}{read from the page image (1902 p. 141): 1902 prints vilagnam as a separate object, which Sudhākara takes as finding the ascendant from the planet's rising and setting elements; MS 1497 and the 1966 print omit the anusvāra (vilagnagrahodayāstamayalagnādyaiḥ, metrically equal), making the ascendant an instrumental input for finding rising and setting}
\NotesEnd
\VerseBi{10.28}{\SA{प्रागुदयलग्नमुदयैर्लग्नसमं} \SA{लग्नमुदयलग्नेन} \SA{।}\\
\SA{पश्चात्} \SA{तद्घटिकाभिः} \SA{कृत्वा} \SA{तात्कालिकैरसकृत्} \mbox{\SA{॥}~\SA{२८}~\SA{॥}}}{When rising was earlier, make the rising ascendant equal to the ascendant by means of the rising times. When it is later, make the ascendant equal to the rising ascendant. Repeat this with the instantaneous elements for those ghaṭikās.}
\VerseBi{10.29}{\SA{उदयः} \SA{प्रागस्तमयो} \SA{लग्नेन} \SA{सषड्गृहास्तमयलग्नम्} \SA{।}\\
\SA{पश्चाल्लग्नं} \SA{चक्रार्धसंयुतास्तमयलग्नेन} \mbox{\SA{॥}~\SA{२९}~\SA{॥}}}{That gives the rising. For setting, when it was earlier, make the descendant plus 6 signs equal to the ascendant. When it is later, make the ascendant equal to the descendant plus half a circle.}
\VerseBi{10.30}{\SA{ऊनोऽल्पभुक्तिरुदितः} \SA{प्रागथवोदेष्यति} \SA{ग्रहः} \SA{सूर्यात्} \SA{।}\\
\SA{पश्चादधिकोऽधिकगतिरल्पगती} \SA{वक्रितौ} \SA{ज्ञसितौ} \mbox{\SA{॥}~\SA{३०}~\SA{॥}}}{A planet that is less than the Sun and has smaller daily motion has risen, or will rise, in the east. One that is greater than the Sun and has greater daily motion has risen, or will rise, in the west. Mercury and Venus have smaller daily motion when they are retrograde.}
\VerseBi{10.31}{\SA{प्रागूनोऽधिकभुक्तिः} \SA{पश्चादधिकोऽल्पभुक्तिरस्तमितः} \SA{।}\\
\SA{यास्यत्यथवाऽस्तमयं} \SA{यतस्ततो} \SA{दृश्यघटिकोक्तिः} \mbox{\SA{॥}~\SA{३१}~\SA{॥}}}{One that is less than the Sun and has greater daily motion has set, or will set, in the east. One that is greater than the Sun and has smaller daily motion has set, or will set, in the west. For this reason, I now state the ghaṭikās of visibility.}
\VerseBi{10.32}{\SA{घटिकाद्वयेन} \SA{चन्द्रो} \SA{दृश्योऽर्कात्} \SA{सितगुरुज्ञशनिभौमाः} \SA{।}\\
\SA{अध्यर्धया} \SA{घटिकया} \SA{त्रिभागघटिकोत्तराधिकया} \mbox{\SA{॥}~\SA{३२}~\SA{॥}}}{The Moon is visible at 2 ghaṭikās from the Sun. Venus, Jupiter, Mercury, Saturn, and Mars are visible at \(1\tfrac{1}{2}\) ghaṭikās, increased successively by \(\tfrac{1}{3}\) of a ghaṭikā for each.}
\VerseBi{10.33}{\SA{ग्रहसूर्यान्तरघ}\allowbreak{}\SA{टिकास्वदृश्यघ}\allowbreak{}\SA{टिकान्तरं} \SA{ततो} \SA{लिप्ताः} \SA{।}\\
\SA{प्राग्वत्} \SA{तदन्तरहृता} \SA{हीनाधिकनाडिका} \SA{दिवसाः} \mbox{\SA{॥}~\SA{३३}~\SA{॥}}}{Take the difference between the ghaṭikās separating the planet and the Sun and its own ghaṭikās of visibility. From that difference, find the minutes as before, and divide them by the difference of their daily motions. That gives the days for the shortfall or excess of nāḍikās.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{स्वदृश्यघटिका} (\emph{its own ghaṭikās of visibility})}{compound with sva-dṛśya (``its own visibility''), not locative ghaṭikāsu + adṛśya (``invisible''); confirmed by Sudhākara (read from the page image, 1902 p. 143), whereas MS 1497 and the 1966 print have a garbled pāda b}
\NoteItem{Ink}{MATH}{\SA{ततो} \SA{लिप्ताः} \SA{प्राग्वत्} \SA{तदन्तरहृता} \SA{हीनाधिकनाडिका} \SA{दिवसाः} (\emph{From that difference, find the minutes as before, and divide them by the difference of their daily motions. That gives the days for the shortfall or excess of nāḍikās.})}{the shortfall or excess nāḍikās are converted to ecliptic minutes via the sign rising times and divided by the relative daily motion of planet and Sun (sum when Mercury or Venus is retrograde, per 10.34); whether the actual ghaṭikās fall short or exceed determines whether the days are elapsed or remaining}
\NotesEnd
\VerseBi{10.34}{\SA{विपरीतमृणधनं} \SA{सौम्यशुक्रयोर्वक्रिणोः} \SA{स्वभुक्तिकलाः} \SA{।}\\
\SA{एवमुदयास्तमययोर्विपरीतं} \SA{वक्रिणि} \SA{स्वफलम्} \mbox{\SA{॥}~\SA{३४}~\SA{॥}}}{For retrograde Mercury and Venus, subtraction and addition of their own minutes of daily motion are reversed. In the same way, at rising and setting, a retrograde planet's own result is reversed.}
\VerseBi{10.35}{\SA{विक्षिप्तो} \SA{दक्षिणतस्तत्क्रान्ते}\allowbreak{}\SA{र्भागसप्तसप्तत्या} \SA{।}\\
\SA{मिथुनस्य} \SA{सप्तविंशे} \SA{भागेऽगस्त्यो} \SA{नतैर्भागैः} \mbox{\SA{॥}~\SA{३५}~\SA{॥}}}{Agastya stands at 27 degrees of Gemini, with a southern latitude of 77 degrees from that point's declination. With degrees of zenith distance,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{नतैर्भागैः} (\emph{With degrees of zenith distance,})}{enjambed into 10.36 (navater ūnair dṛśyaḥ, ``less than 90, it is visible''); read from the page image (1902 pp. 143-144): nata here is meridian zenith distance from the zenith, so Agastya (true declination about 53°02' south from 23°58' north minus 77°) is visible only where latitude plus 53°02' is less than 90° (MS 1497 and the 1966 print corrupt bhāge 'gastyo natair to bhāgenastyonnatair)}
\NotesEnd
\VerseBi{10.36}{\SA{नवतेरूनैर्दृश्यो} \SA{घटिकाद्वितयेन} \SA{तदुदयविलग्नम्} \SA{।}\\
\SA{उदयैरधिकं} \SA{कृत्वा} \SA{तदुदयसूर्योऽस्तमयलग्नम्} \mbox{\SA{॥}~\SA{३६}~\SA{॥}}}{When they are less than 90, he is visible. Increase his rising ascendant by 2 ghaṭikās using the rising times to get his rising Sun. Take his descendant at setting,}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{नवतेरूनैर्दृश्यो} \SA{घटिकाद्वितयेन} (\emph{When they are less than 90, he is visible.})}{Continues from 10.35: ``they'' are Agastya's (Canopus's) meridian zenith-distance degrees (natair bhāgaiḥ), so Agastya is visible only where geographical latitude plus southern declination is under 90 degrees; 2 ghaṭikās equal 12 degrees of time (kālāṃśa).}
\NotesEnd
\VerseBi{10.37}{\SA{षड्भयुतमूनमुदयैः} \SA{षड्राशियुतं} \SA{तदस्तमयसूर्यः} \SA{।}\\
\SA{घटिकाद्वितयेनैवं} \SA{षड्भागयुतेन} \SA{मृगहर्त्तुः} \mbox{\SA{॥}~\SA{३७}~\SA{॥}}}{add 6 signs to it, decrease it by those 2 ghaṭikās using the rising times, and add 6 signs again to get his setting Sun. Do the same for Mṛgahartṛ with \(2\tfrac{1}{6}\) ghaṭikās.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{षड्भयुतमूनमुदयैः} \SA{षड्राशियुतं} (\emph{add 6 signs to it, decrease it by those 2 ghaṭikās using the rising times, and add 6 signs again})}{Adding 6 signs shifts the setting point to the opposite eastern horizon so oblique ascensions (rising times) can be used for a setting arc, and adding 6 signs again restores it modulo 12 signs.}
\NoteItem{Sea}{TERM}{\SA{षड्भागयुतेन} \SA{मृगहर्त्तुः} (\emph{for Mṛgahartṛ with 2 1/6 ghaṭikās})}{Mṛgahartṛ (literally ``the deer-taker'') is another name for Mṛgavyādha (Sirius, named in 10.40); ṣaḍbhāga is one-sixth of a ghaṭikā, so \(2\tfrac{1}{6}\) ghaṭikās equal 13 degrees of time.}
\NotesEnd
\VerseBi{10.38}{\SA{एवं} \SA{नक्षत्राणां} \SA{घटिकाद्वितयेन} \SA{सत्रिभागेन} \SA{।}\\
\SA{उदयार्कोऽस्तमयार्काद्यस्योनस्तत्} \SA{सदा} \SA{दृश्यम्} \mbox{\SA{॥}~\SA{३८}~\SA{॥}}}{Do the same for the asterisms with \(2\tfrac{1}{3}\) ghaṭikās. Any asterism whose rising Sun is less than its setting Sun is always visible.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{सत्रिभागेन} \SA{।} \SA{उदयार्कोऽस्तमयार्काद्यस्योनस्तत्} \SA{सदा} \SA{दृश्यम्} (\emph{with 2 1/3 ghaṭikās. Any asterism whose rising Sun is less than its setting Sun is always visible.})}{\(2\tfrac{1}{3}\) ghaṭikās equal 14 degrees of time; the comparison assumes longitudes measured around the star without 360-degree wrap-around, so the star already rises before sunrise before it stops setting after sunset.}
\NotesEnd
\VerseBi{10.39}{\SA{उदयास्तसूर्ययोरन्तरे} \SA{रवौ} \SA{दृश्यतेऽन्यथाऽस्तमितम्} \SA{।}\\
\SA{ऊनाधिका} \SA{रविकला} \SA{रविभुक्त्या} \SA{भाजिता} \SA{दिवसाः} \mbox{\SA{॥}~\SA{३९}~\SA{॥}}}{When the Sun lies between the rising Sun and the setting Sun, the asterism is visible. Otherwise it has set. Divide the minutes by which the Sun falls short of or exceeds them by the Sun's daily motion to get the days.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{उदयास्तसूर्ययोरन्तरे} \SA{रवौ} (\emph{When the Sun lies between the rising Sun and the setting Sun})}{The interval runs forward in zodiacal order from the rising Sun to the setting Sun; dividing by the Sun's daily motion alone works because fixed stars have zero daily motion, giving days to come when the Sun falls short and days elapsed when it exceeds.}
\NotesEnd
\VerseBi{10.40}{\SA{षड्विंशे} \SA{मिथुनांशेऽंशकचत्वारिंशता} \SA{मृगव्याधः} \SA{।}\\
\SA{तत्क्रान्तेर्दक्षिणतो} \SA{विक्षिप्तोऽगस्त्यवच्छेषम्} \mbox{\SA{॥}~\SA{४०}~\SA{॥}}}{Mṛgavyādha lies at the 26th degree of Gemini, with a southern latitude of 40 degrees from the declination of that degree. Treat the rest just like Agastya.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{मृगव्याधः} (\emph{Mṛgavyādha})}{Literally ``the deer-hunter'', the star Sirius (called Mṛgahartṛ in 10.37); Agastya is Canopus.}
\NoteItem{Ink}{MATH}{\SA{षड्विंशे} \SA{मिथुनांशेऽंशकचत्वारिंशता} (\emph{at the 26th degree of Gemini, with a southern latitude of 40 degrees from the declination of that degree})}{Polar longitude 86 degrees has declination about +23°56' (for 24° obliquity), giving Sirius a true declination near -16°04'.}
\NotesEnd
\VerseBi{10.41}{\SA{गुणिता} \SA{व्यासार्धेन} \SA{स्वक्रान्तिज्यावलम्बकहृताऽग्रा} \SA{।}\\
\SA{प्रतिदिनमुदयास्तमयावग्राग्रे} \SA{भग्रहमुनीनाम्} \mbox{\SA{॥}~\SA{४१}~\SA{॥}}}{Multiply the Sine of its own declination by the Radius and divide by the Sine of the colatitude to get the Sine of the amplitude. Every day, the rising and setting of the stars, the planets, and the sage take place at the tip of the Sine of the amplitude.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अवलम्बक} (\emph{Sine of the colatitude})}{Here avalambaka stands metrically for lambajyā (the Sine of the colatitude, R * cos φ), matching the exact spherical identity agrā = R * sin δ / cos φ.}
\NoteItem{Sea}{TERM}{\SA{मुनीनाम्} (\emph{the sage})}{muni (``sage'') here designates the star Agastya (Canopus); the plural ending belongs to the whole dvandva compound bha-graha-munīnām.}
\NotesEnd
\VerseBi{10.42}{\SA{अग्राशङ्कुतलैक्यं} \SA{तुल्यदिशोरन्तरं} \SA{तथाऽन्यदिशोः} \SA{।}\\
\SA{प्राच्यपरायाः} \SA{शङ्कोस्तलं} \SA{तदग्रे} \SA{ग्रहो} \SA{भं} \SA{च} \mbox{\SA{॥}~\SA{४२}~\SA{॥}}}{Take the sum of the Sine of the amplitude and the base of the gnomon when they have the same direction, and their difference when they have opposite directions. That gives the distance of the foot of the gnomon from the east-west line, and the planet or star lies at the tip of that gnomon.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{शङ्कुतलैक्यं} ... \SA{शङ्कोस्तलं} (\emph{base of the gnomon ... foot of the gnomon})}{First śaṅkutala denotes the astronomical segment śaṅku * tan(latitude) measured south from the rising-setting line, while śaṅkos talam (and śaṅkutala in 10.43) denotes the point on the ground beneath the vertical gnomon.}
\NotesEnd
\VerseBi{10.43}{\SA{शङ्कुतलप्राच्यपरान्तरं} \SA{भुजो} \SA{दक्षिणोत्तरं} \SA{कर्णः} \SA{।}\\
\SA{दृग्ज्या} \SA{तद्वर्गान्तरमूलं} \SA{दिङ्मध्यतः} \SA{कोटिः} \mbox{\SA{॥}~\SA{४३}~\SA{॥}}}{The distance between the foot of the gnomon and the east-west line is the base, north or south. The hypotenuse is the Sine of the zenith distance. The square root of the difference of their squares is the upright, measured from the center of the directions.}
\VerseBi{10.44}{\SA{ऊनाधिकशङ्कुगुणा} \SA{स्वशङ्कुभक्ता} \SA{पृथक्} \SA{स्वदृग्ज्याग्रे} \SA{।}\\
\SA{कृत्वोनाधिकशङ्कू} \SA{दृष्टिं} \SA{कृत्वोनशङ्क्वग्रे} \mbox{\SA{॥}~\SA{४४}~\SA{॥}}}{Multiply its own Sine of the zenith distance separately by a shorter gnomon and a taller gnomon, and divide each by its own Sine of the altitude. Set up the shorter and taller gnomons at the tips of those two lines, and place your eye at the tip of the shorter gnomon.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{स्वशङ्कुभक्ता} (\emph{divide each by its own Sine of the altitude})}{Here svaśaṅku is the computed Sine of the altitude (R * sin h), whereas ūnādhikaśaṅkū are the two physical vertical sighting rods.}
\NotesEnd
\VerseBi{10.45}{\SA{प्रतिघटिकमधिकशङ्कोर्ग्रहमग्रे} \SA{दर्शयेच्च} \SA{भानि} \SA{भुवि} \SA{।}\\
\SA{त्रिप्रश्नोक्त्या} \SA{रविवत्} \SA{शङ्कुभ्रमणादिकमशेषम्} \mbox{\SA{॥}~\SA{४५}~\SA{॥}}}{Every ghaṭikā, on the ground, you can point out the planet and the stars at the tip of the taller gnomon. Do everything else, such as the turning of the gnomon, just like the Sun according to the rules of the three questions.}
\NotesBegin
\NoteItem{Ochre}{DOUBT}{\SA{प्रतिघटिकमधिकशङ्कोर्ग्रहमग्रे} \SA{दर्शयेच्च} \SA{भानि} \SA{भुवि} (\emph{Every ghaṭikā, on the ground, you can point out the planet and the stars at the tip of the taller gnomon})}{Corrupt at the end of pāda b across all witnesses: the 1497 MS restores graham agre (``the planet at the tip [of the taller gnomon]''), now adopted here over the 1902 print and 1966 edition's grahamadhye, but corrupts the end of the line to darśayennibhuvā; the 1902 print (p. 147) reads darśayecca bhāni (2 morae short), 1966 prints darśayet bhuvā (4 morae short), and bhuvi is supplied to restore 30 morae.}
\NoteItem{Sea}{TERM}{\SA{त्रिप्रश्नोक्त्या} (\emph{according to the rules of the three problems})}{Refers to Chapter 3 (Tripraśnādhikāra), on direction, place, and time.}
\NotesEnd
\VerseBi{10.46}{\SA{शङ्कुप्राच्यपरान्त}\allowbreak{}\SA{रविषुवच्छायै}\allowbreak{}\SA{क्यमुत्तरे} \SA{नृतले} \SA{।}\\
\SA{याम्येऽन्तरं} \SA{गुणहृतं} \SA{स्वक्रान्तिर्लम्बकर्णाभ्याम्} \mbox{\SA{॥}~\SA{४६}~\SA{॥}}}{When the foot of the gnomon is north, take the sum of the gnomon's distance from the east-west line and the equinoctial shadow. When it is south, take their difference. Multiply that by the Sine of the colatitude and divide by the hypotenuse to get the Sine of its own declination.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{नृतले} ... \SA{स्वक्रान्तिर्लम्बकर्णाभ्याम्} (\emph{foot of the gnomon ... the Sine of the colatitude ... the Sine of its own declination})}{nṛ (nara) is the standard 12-digit gnomon; svakrānti and lamba are metrical shorthand for svakrāntijyā (confirmed by taccāpāṃśāḥ in 10.47) and lambajyā.}
\NoteItem{Ink}{MATH}{\SA{शङ्कुप्राच्यपरान्त}\allowbreak{}\SA{रविषुवच्छायै}\allowbreak{}\SA{क्यमुत्तरे} \SA{नृतले} \SA{।} \SA{याम्येऽन्तरं} \SA{गुणहृतं} \SA{स्वक्रान्तिर्लम्बकर्णाभ्याम्} (\emph{When the foot of the gnomon is north, take the sum of the gnomon's distance from the east-west line and the equinoctial shadow. When it is south, take their difference. Multiply that by the Sine of the colatitude and divide by the hypotenuse to get the Sine of its own declination.})}{Exact spherical-trigonometric identity for northern latitude with a 12-digit gnomon (where viṣuvacchāyā = 12 * tan φ cancels the 12): R * sin δ = (R * cos φ / K) * (viṣuvacchāyā \(\pm\) b), where b is the gnomon foot's distance from the east-west line (+ when north, - when south) and K = \(\surd\)(12\textsuperscript{2} + S\textsuperscript{2}) is the shadow hypotenuse (glossed karṇeneṣṭabhākarṇena by Dvivedin p. 148, read from the page image); unstated sign rule when south: declination is north if viṣuvacchāyā > b, south if b > viṣuvacchāyā.}
\NotesEnd
\VerseBi{10.47}{\SA{तच्चापांशाः} \SA{सदृशैर्भध्रुवकापक्रमांशकैरूनाः} \SA{।}\\
\SA{विक्षेपांशा} \SA{व्यस्ता} \SA{व्यस्तविशुद्धा} \SA{विसदृशांशैः} \mbox{\SA{॥}~\SA{४७}~\SA{॥}}}{Subtract the degrees of declination of the star's polar longitude from the degrees of that arc when they have the same direction to get the degrees of latitude. If you subtract the other way around, the direction is reversed. With degrees of the opposite direction,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{भध्रुवक} (\emph{the star's polar longitude})}{dhruvaka (and dhruva in 10.48, 10.70) is the ecliptic longitude where the hour circle from the celestial pole through the star meets the ecliptic.}
\NotesEnd
\VerseBi{10.48}{\SA{सहिता} \SA{विक्षेपांशास्तच्चापां}\allowbreak{}\SA{शकवशादुदग्याम्याः} \SA{।}\\
\SA{एवं} \SA{विक्षेपांशास्तत्क्रान्त्यंशैर्ध्रुवो} \SA{रविवत्} \mbox{\SA{॥}~\SA{४८}~\SA{॥}}}{add them to get the degrees of latitude, which are north or south according to the degrees of that arc. In this way you find the degrees of latitude. From the degrees of its declination, you find the polar longitude, just like the Sun.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{तत्क्रान्त्यंशैर्ध्रुवो} \SA{रविवत्} (\emph{From the degrees of its declination, you find the polar longitude, just like the Sun.})}{Uses sin λ = sin δ\_0 / sin ε, where δ\_0 is the ecliptic declination of the polar longitude (recovered from true declination and latitude by reversing 10.47--48a, which 1902 pp. 148--149 makes explicit by reading vikṣepāṃśais tatkrāntyamśāḥ, read from the page image); unstated condition: the quadrant of the ecliptic must be known.}
\NotesEnd
\VerseBi{10.49}{\SA{ऊने} \SA{मानैक्यार्धाद्ग्रहयोर्मध्यान्तरे} \SA{युतिर्ग्रहयोः} \SA{।}\\
\SA{समलिप्तिकयोर्ग्रहणवदधिके} \SA{स्फुटमानयोगार्धात्} \mbox{\SA{॥}~\SA{४९}~\SA{॥}}}{When the distance between the centers of the two planets is less than half the sum of their diameters, the conjunction of the two planets at equal minutes is like an eclipse. When it is greater than half the sum of their true diameters,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{समलिप्तिकयोः} (\emph{at equal minutes})}{samaliptika literally means ``having equal minutes'', i.e., having the same ecliptic longitude.}
\NotesEnd
\VerseBi{10.50}{\SA{समलिप्तकालिकार्कात्} \SA{कृत्वा} \SA{लग्नं} \SA{स्वदेशराश्युदयैः} \SA{।}\\
\SA{ग्रहयोः} \SA{समलिप्तिकयोः} \SA{स्वदिनोदितनाडिकाः} \SA{प्राग्वत्} \mbox{\SA{॥}~\SA{५०}~\SA{॥}}}{find the ascendant from the Sun at the time of equal minutes using the rising times of the signs for your own place, and find the elapsed nāḍikās of their own days for the two planets at equal minutes, as before.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{स्वदिनोदितनाडिकाः} (\emph{the elapsed nāḍikās of their own days})}{A planet's ``own day'' (svadina) is the duration it remains above the horizon, and dinoditanāḍikāḥ is the time elapsed since that planet rose.}
\NotesEnd
\VerseBi{10.51}{\SA{अधिकदिनोदितघटिका}- \SA{भिरूनदिननाडिका} \SA{गुणा} \SA{भक्ताः} \SA{।}\\
\SA{अधिकदिननाडिकाभिः} \SA{फलनाड्यो} \SA{यदि} \SA{भवन्त्यूनाः} \mbox{\SA{॥}~\SA{५१}~\SA{॥}}}{Multiply the nāḍikās of the shorter day by the elapsed ghaṭikās of the longer day, and divide by the nāḍikās of the longer day. If the resulting nāḍikās are less}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{अधिकदिनोदितघटिकाभिरूनदिननाडिका} \SA{गुणा} \SA{भक्ताः} \SA{।} \SA{अधिकदिननाडिकाभिः} (\emph{Multiply the nāḍikās of the shorter day by the elapsed ghaṭikās of the longer day, and divide by the nāḍikās of the longer day.})}{Tests the proportional diurnal-arc conjunction condition t\_max / D\_max = t\_min / D\_min; because 1 - D\_min / D\_max > 0, the quantity (t\_max * D\_min / D\_max) - t\_min decreases as time advances, so being less than t\_min places the conjunction earlier and being greater places it later.}
\NotesEnd
\VerseBi{10.52}{\SA{ऊनदिवसोदिताभ्यो} \SA{घटिकाभ्यः} \SA{प्रागथाधिकाः} \SA{पश्चात्} \SA{।}\\
\SA{योगस्तद्घटिकान्तरमाद्यं} \SA{कृत्वेष्टघटिकाभिः} \mbox{\SA{॥}~\SA{५२}~\SA{॥}}}{than the elapsed ghaṭikās of the shorter day, the conjunction is earlier. If they are greater, it is later. Take the difference between those ghaṭikās as the first difference. With a chosen number of ghaṭikās,}
\VerseBi{10.53}{\SA{गुणिताः} \SA{स्वभुक्तिलिप्ताः} \SA{षष्टिहृताः} \SA{प्रागृणं} \SA{धनं} \SA{पश्चात्} \SA{।}\\
\SA{आद्यवदन्तरमन्यत्} \SA{प्राक्} \SA{पश्चाद्वाऽन्तरद्वितयम्} \mbox{\SA{॥}~\SA{५३}~\SA{॥}}}{multiply the minutes of each planet's daily motion by them and divide by 60. Apply the result as negative if earlier and positive if later. Find a second difference just like the first. Both differences may fall earlier or both may fall later.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ऋणं} \SA{धनं} (\emph{negative ... positive})}{Literally ṛṇa (``debt'') and dhana (``wealth''), Brahmagupta's standard terms for negative and positive quantities.}
\NoteItem{Ink}{MATH}{\SA{गुणिताः} \SA{स्वभुक्तिलिप्ताः} \SA{षष्टिहृताः} (\emph{multiply the minutes of each planet's daily motion by them and divide by 60})}{Unstated step: the clock time and ascendant (and Sun) must also be shifted by the chosen ghaṭikās before recomputing the elapsed day-ghaṭikās; 10.53--55 then apply linear interpolation (τ = Δ\_1 * T / (Δ\_1 \(\mp\) Δ\_2)), subtracting when both residuals fall on the same side and adding when they bracket the conjunction.}
\NotesEnd
\VerseBi{10.54}{\SA{यद्याद्यान्यान्तरयोरन्तरहृतमन्यथा} \SA{तदैक्येन} \SA{।}\\
\SA{आद्यान्तरमिष्टाभि}\allowbreak{}\SA{र्घटिकाभिर्गुणि}\allowbreak{}\SA{तमाप्ताभिः} \mbox{\SA{॥}~\SA{५४}~\SA{॥}}}{If so, multiply the first difference by the chosen ghaṭikās and divide by the difference between the first and second differences. Otherwise divide by their sum to get the quotient.}
\VerseBi{10.55}{\SA{घटिकाभिराद्यवशतः} \SA{प्राक्} \SA{पश्चाद्वा} \SA{युतिः} \SA{प्रथमकालात्} \SA{।}\\
\SA{कृत्वा} \SA{पृथग्दिनोदितघ}\allowbreak{}\SA{टिकास्तात्कालिकग्रहयोः} \mbox{\SA{॥}~\SA{५५}~\SA{॥}}}{By those ghaṭikās, earlier or later than the first time according to the first difference, the conjunction takes place. Find separately the elapsed ghaṭikās of the day for the two planets at that moment.}
\VerseBi{10.56}{\SA{उदितघटिका} \SA{यदि} \SA{हृता} \SA{गुणिताश्च} \SA{स्वान्यदिवसघटिकाभिः} \SA{।}\\
\SA{अन्योदितघटिकाभि}- \SA{स्तुल्या} \SA{योगो} \SA{न} \SA{चेदसकृत्} \mbox{\SA{॥}~\SA{५६}~\SA{॥}}}{Divide one planet's elapsed ghaṭikās by its own day's ghaṭikās and multiply by the other planet's day's ghaṭikās. If the result equals the other planet's elapsed ghaṭikās, that is the conjunction. If not, repeat the process again and again.}
\VerseBi{10.57}{\SA{अन्येष्टनाडिकाभिः} \SA{कृत्वा} \SA{तुल्या} \SA{यदा} \SA{तदा} \SA{योगः} \SA{।}\\
\SA{कार्यौ} \SA{शृङ्गोन्नतिवद्} \SA{ग्रहयोर्मध्यान्तरे} \SA{योगे} \mbox{\SA{॥}~\SA{५७}~\SA{॥}}}{Do it with other chosen nāḍikās. When they come out equal, that is the conjunction. For the distance between the centers of the two planets at conjunction, find, just as in the elevation of the horn,}
\VerseBi{10.58}{\SA{बाहू} \SA{संयोगान्तरमग्राशङ्क्वग्रयोः} \SA{समान्यदिशोः} \SA{।}\\
\SA{कर्णौ} \SA{दृग्ज्ये} \SA{कोटी} \SA{स्वकर्णभुजकृतिविशेषपदे} \mbox{\SA{॥}~\SA{५८}~\SA{॥}}}{the two bases as the sum or difference of the Sine of the amplitude and the base of the gnomon, according as they have the same or opposite directions. The two hypotenuses are the two Sines of the zenith distance. The two uprights are the square roots of the differences of the squares of each planet's own hypotenuse and base.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अग्राशङ्क्वग्रयोः} (\emph{the Sine of the amplitude and the base of the gnomon})}{Here śaṅkvagra is the technical synonym of śaṅkutala (śaṅku * tan φ, the southward offset from the rising-setting line), not the top tip of a physical gnomon as in 10.44 and 10.61.}
\NotesEnd
\VerseBi{10.59}{\SA{कोटिभुजकर्णशङ्कून्} \SA{यष्टिगुणान्} \SA{व्यासदलहृतान्मध्यात्} \SA{।}\\
\SA{कोटी} \SA{पृथक्} \SA{प्रसार्ये} \SA{प्राच्यां} \SA{प्रागपरयोः} \SA{पश्चात्} \mbox{\SA{॥}~\SA{५९}~\SA{॥}}}{Multiply the upright, base, hypotenuse, and gnomon by the staff and divide by the Radius. From the center, lay out the two uprights separately, eastward when a planet is in the east and westward when it is in the west.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{शङ्कून्} (\emph{gnomon})}{Here śaṅku is the Sine of the altitude, scaled by staff / Radius to become the height of the physical vertical gnomon set up in 10.60.}
\NotesEnd
\VerseBi{10.60}{\SA{कोट्यग्राभ्यां} \SA{बाहू} \SA{कर्णौ} \SA{दिङ्मध्यतो} \SA{भुजाग्रान्तौ} \SA{।}\\
\SA{बाह्वग्रयोः} \SA{स्वशङ्कू} \SA{यष्टीमध्यात्} \SA{तदग्रान्ते} \mbox{\SA{॥}~\SA{६०}~\SA{॥}}}{From the tips of the two uprights, lay out the two bases. The two hypotenuses run from the center of the directions to the tips of the two bases. At the tips of the two bases, set up each planet's own gnomon. Two staves run from the center to the tips of those gnomons.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{यष्टीमध्यात्} \SA{तदग्रान्ते} (\emph{Two staves run from the center to the tips of those gnomons.})}{yaṣṭī and tadagrānte are feminine dual (yaṣṭī madhyāt tadagrānte); since \(\surd\)(koṭi\textasciicircum{}2 + bhuja\textasciicircum{}2 + śaṅku\textasciicircum{}2) = Radius, after scaling by yaṣṭi / Radius each tip lies at exact distance yaṣṭi from the center; unstated condition: each base is laid out north or south according to its computed direction.}
\NotesEnd
\VerseBi{10.61}{\SA{दिङ्मध्ये} \SA{स्थितदृष्ट्या} \SA{पृथग्ग्रहौ} \SA{दर्शयेत्} \SA{स्वशङ्क्वग्रे} \SA{।}\\
\SA{योगे} \SA{शङ्क्वग्रान्तरमन्तरमथवान्यदा} \SA{ग्रहयोः} \mbox{\SA{॥}~\SA{६१}~\SA{॥}}}{With your eye placed at the center of the directions, you can point out the two planets separately at the tips of their own gnomons. The distance between the tips of the two gnomons is the distance between the two planets, whether at conjunction or at any other time.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{योगे} \SA{शङ्क्वग्रान्तरमन्तरमथवान्यदा} \SA{ग्रहयोः} (\emph{The distance between the tips of the two gnomons is the distance between the two planets, whether at conjunction or at any other time.})}{Because both gnomon tips lie on the sphere of radius equal to the staff length along the lines of sight to the planets, the straight distance between the tips is the chord of their true angular separation at any moment.}
\NotesEnd
\VerseBi{10.62}{\SA{नाचार्यो} \SA{ज्ञातैरपि} \SA{तन्त्रैरार्यभटविष्णुचन्द्राद्यैः} \SA{।}\\
\SA{यो} \SA{ब्राह्मधूलिकर्मविदाचार्यत्वं} \SA{भवति} \SA{तस्य} \mbox{\SA{॥}~\SA{६२}~\SA{॥}}}{A person is not a master even if he knows the treatises of Āryabhaṭa, Viṣṇucandra, and the others. Mastership belongs to whoever knows the dust-work of Brahmā.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ब्राह्मधूलिकर्मविद्} (\emph{whoever knows the dust-work of Brahmā})}{dhūlikarman (literally ``dust-work'') means calculation done by writing figures in dust spread on a board, here referring to the ten-chapter computational core of the Brāhmasphuṭasiddhānta listed in 10.65--66.}
\NotesEnd
\VerseBi{10.63}{\SA{रविशशितमस्त्रिचरितं} \SA{ब्रह्मोक्तं} \SA{पुण्यमद्भुतं} \SA{ज्ञात्वा} \SA{।}\\
\SA{रविचन्द्रराहुलोकान्} \SA{प्राप्नोति} \SA{पुमानिह} \SA{यशश्च} \mbox{\SA{॥}~\SA{६३}~\SA{॥}}}{When a person knows the meritorious and wondrous threefold course of the Sun, the Moon, and the darkness spoken by Brahmā, he attains the worlds of the Sun, the Moon, and Rāhu, and fame here as well.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{तमः} (\emph{the darkness})}{tamas (``the darkness''), here designating Rāhu, matching rāhu in the second half of the verse.}
\NoteItem{Sea}{TERM}{\SA{पुण्यम्} (\emph{meritorious})}{puṇya, bringing spiritual merit or auspiciousness.}
\NoteItem{Sea}{TERM}{\SA{लोकान्} (\emph{worlds})}{loka, celestial realm or world reached after death.}
\NotesEnd
\VerseBi{10.64}{\SA{अन्यैरप्युक्तमिदं} \SA{योऽमुं} \SA{सम्यग्ग्रहं} \SA{विजानाति} \SA{।}\\
\SA{याति} \SA{स} \SA{हि} \SA{ग्रहलोकं} \SA{ग्रहाष्टकज्ञः} \SA{परं} \SA{ब्रह्म} \mbox{\SA{॥}~\SA{६४}~\SA{॥}}}{Others have said this as well. Whoever thoroughly knows a given planet surely goes to that planet's world, and whoever knows all 8 planets goes to the supreme Brahman.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ग्रहाष्टकज्ञः} (\emph{whoever knows all 8 planets})}{grahāṣṭaka, the eight planets: Sun, Moon, the five star-planets (Mars, Mercury, Jupiter, Venus, Saturn), and Rāhu (without Ketu as a ninth).}
\NoteItem{Sea}{TERM}{\SA{परं} \SA{ब्रह्म} (\emph{the supreme Brahman})}{Neuter brahman, the supreme ultimate reality, distinct from masculine Brahmā the creator in 10.63.}
\NotesEnd
\VerseBi{10.65}{\SA{मध्यमगतिः} \SA{स्फुटगतिस्त्रिप्रश्न}\allowbreak{}\SA{श्चन्द्रभास्करग्रहणे} \SA{।}\\
\SA{उदयास्तमयौ} \SA{प्रतिघटिकमिन्दुशृङ्गोन्नतिच्छाये} \mbox{\SA{॥}~\SA{६५}~\SA{॥}}}{Mean motion, true motion, the three questions, the eclipses of the Moon and the Sun, rising and setting, the elevation of the Moon's horn and its shadow for every ghaṭikā,}
\VerseBi{10.66}{\SA{ग्रहयोगो} \SA{भग्रहयुतिरार्यात्रिशती} \SA{युताऽष्टसप्तत्या} \SA{।}\\
\SA{अध्यायैर्दशभिर्धूलिकर्म} \SA{दोषैर्विना} \SA{ब्राह्मे} \mbox{\SA{॥}~\SA{६६}~\SA{॥}}}{the conjunction of planets, and the conjunction of stars and planets: in 10 chapters, 378 āryā verses make up the dust-work in the system of Brahmā, free of mistakes.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{आर्यात्रिशती} \SA{युताऽष्टसप्तत्या} (\emph{378 āryā verses})}{300 + 78 = 378. Chapters 1--10 contain 380 entries in the restored text (64+68+66+20+26+14+18+9+25+70), or 378 excluding the two lettered additions 1.26a and 6.11a; the counts stated in the ten chapter colophons sum to 377 (63+67+66+20+26+12+18+9+26+70), and Dvivedin (pp. 152--153, read from the page image) reports Pṛthūdaka's tally of 375 reconciled to 378 via manuscript variants.}
\NoteItem{Sea}{TERM}{\SA{ब्राह्मे} (\emph{in the system of Brahmā})}{Locative of brāhma, referring to the Brāhmasphuṭasiddhānta; the 10 chapters are listed in 10.65--66 with a stated total of 300 + 78 = 378 āryā verses.}
\NotesEnd
\VerseBi{10.67}{\SA{गुरुणा} \SA{न} \SA{धूलिकर्म} \SA{प्रतिकञ्चुककारिणे} \SA{प्रदातव्यम्} \SA{।}\\
\SA{तस्य} \SA{सुकृतप्रणाशः} \SA{कुरुते} \SA{प्रतिकञ्चुकं} \SA{योऽस्य} \mbox{\SA{॥}~\SA{६७}~\SA{॥}}}{A teacher must not give the dust-work to someone who makes a counter-work. Whoever makes a counter-work against it loses his merit.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{गुरुणा} (\emph{A teacher})}{guru, a teacher or preceptor.}
\NoteItem{Sea}{TERM}{\SA{प्रतिकञ्चुक} (\emph{counter-work})}{Literally ``counter-coat'' or ``counter-armor'', denoting a competing counter-treatise or hostile opposition; Dvivedin (p. 153, read from the page image) glosses pratikañcukakārin as piśuna (``detractor/backbiter'') and pratikañcuka as nindā (``disparagement'').}
\NoteItem{Sea}{TERM}{\SA{सुकृतप्रणाशः} (\emph{loses his merit})}{sukṛta (``well-done''), earned merit from good deeds; praṇāśa, ruin or destruction.}
\NotesEnd
\VerseBi{10.68}{\SA{ग्रहमेलके} \SA{यदुक्तं} \SA{तत्} \SA{स्थूलं} \SA{स्पष्टमिह} \SA{यदुक्तं} \SA{तत्} \SA{।}\\
\SA{ग्रहभमुनीन्दुच्छा}\allowbreak{}\SA{याशृङ्गोन्नतिभो}\allowbreak{}\SA{दयाद्येषु} \mbox{\SA{॥}~\SA{६८}~\SA{॥}}}{What was stated in the conjunction of planets is rough. What is stated here is exact for planets, stars, the sage, the Moon's shadow, the elevation of the horn, the rising of the stars, and the rest.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ग्रहमेलके} (\emph{in the conjunction of planets})}{Literally ``in the meeting of planets'', referring to Chapter 9 on planetary conjunctions, whose equal-longitude rule is rough compared with the exact spherical procedures given here in Chapter 10.}
\NotesEnd
\VerseBi{10.69}{\SA{सूर्यास्तमयादिष्टा}\allowbreak{}\SA{द्रात्रिगताद्वेष्ट}\allowbreak{}\SA{भोदयास्तमयौ} \SA{।}\\
\SA{जानाति} \SA{न} \SA{कश्चिदपि} \SA{ब्राह्मोक्तादन्यतन्त्रज्ञः} \mbox{\SA{॥}~\SA{६९}~\SA{॥}}}{No one at all who knows a treatise other than what is taught in the system of Brahmā knows the rising and setting of a chosen star from sunset or from a chosen elapsed part of the night.}
\VerseBi{10.70}{\SA{भमुनिध्रुवविक्षे}\allowbreak{}\SA{पग्रहोदयास्त}\allowbreak{}\SA{मयनाडिकाद्येषु} \SA{।}\\
\SA{अध्यायो} \SA{भग्रहयुतिरार्याणां} \SA{सप्ततिर्दशमः} \mbox{\SA{॥}~\SA{७०}~\SA{॥}}}{On the polar longitudes and latitudes of the stars and the sage, the nāḍikās of the rising and setting of the planets, and the rest, this tenth chapter, on the conjunction of stars and planets, has 70 āryā verses.}
\BGChapter{11}{CHAPTER 11}{\SA{तन्त्रपरीक्षा}}{Tantraparīkṣā}{Examination of Treatises}{A critique of mathematical and astronomical errors in Āryabhaṭa, Śrīṣeṇa, Viṣṇucandra, Pradyumna, Lāṭadeva, and earlier treatises.}{Ch. 11 · Examination}
\VerseBi{11.1}{\SA{येऽज्ञानपटलरुद्धदृशोऽन्यं} \SA{ब्राह्माद्वदन्ति} \SA{सिद्धान्तम्} \SA{।}\\
\SA{तेषां} \SA{युगादिभेदे} \SA{ये} \SA{दोषास्तान्} \SA{प्रवक्ष्यामि} \mbox{\SA{॥}~\SA{१}~\SA{॥}}}{Some have their sight blocked by a film of ignorance and teach a siddhānta other than the Brāhma siddhānta. I will set out the mistakes they make where they differ on the yuga and the rest.}
\VerseBi{11.2}{\SA{युगमाहुः} \SA{पञ्चाब्दं} \SA{रविशशिनोः} \SA{संहिताङ्गकारा} \SA{यत्} \SA{।}\\
\SA{अधिमासावमरा}\allowbreak{}\SA{त्रस्फुटतिथ्यज्ञा}\allowbreak{}\SA{नतस्तदसत्} \mbox{\SA{॥}~\SA{२}~\SA{॥}}}{The authors of the collections and the Vedic limbs teach a five-year yuga of the Sun and the Moon. That is wrong, because they do not know the intercalary months, the omitted lunar days, and the true lunar days.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{संहिताङ्गकाराः} (saṃhitāṅgakārāḥ) (\emph{authors of the collections and the Vedic limbs})}{saṃhitā (collection) and aṅga (Vedāṅga, especially the Vedāṅga Jyotiṣa, which uses a five-year lunisolar yuga).}
\NotesEnd
\VerseBi{11.3}{\SA{भानि} \SA{चतुष्पञ्चाशद्द्वौ} \SA{द्वावर्केन्दवौ} \SA{जिनोक्तं} \SA{यत्} \SA{।}\\
\SA{ध्रुवमत्स्यस्यावर्त्तो} \SA{भवति} \SA{यतोऽह्ना} \SA{ततस्तदसत्} \mbox{\SA{॥}~\SA{३}~\SA{॥}}}{The Jina taught that there are 54 asterisms, two Suns, and two Moons. That is wrong, because the Pole-Fish completes a full turn in a single day.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{जिन} (jina) (\emph{the Jina})}{Mahāvīra / the Jaina teachers; Jaina cosmology posits two Suns, two Moons, and 54 asterisms circling Mount Meru in alternating halves.}
\NoteItem{Sea}{TERM}{\SA{ध्रुवमत्स्य} (dhruvamatsya) (\emph{the Pole-Fish})}{Circumpolar constellation around the north celestial pole (Ursa Minor), pictured as a fish; if the sky took two days to complete one circuit as the two-Sun model requires, it would not revolve once a day.}
\NotesEnd
\VerseBi{11.4}{\SA{आर्यभटो} \SA{युगपादाँस्त्रीन्} \SA{यातानाह} \SA{कलियुगादौ} \SA{यत्} \SA{।}\\
\SA{तस्य} \SA{कृतान्तर्यस्मात्} \SA{स्वयुगाद्यन्तौ} \SA{न} \SA{तत्} \SA{तस्मात्} \mbox{\SA{॥}~\SA{४}~\SA{॥}}}{Āryabhaṭa says that three quarters of a yuga had elapsed at the start of the Kali yuga. Because both the beginning and the end of his own yuga fall inside the Kṛta yuga, that does not hold.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{कृतान्तर्यस्मात्} \SA{स्वयुगाद्यन्तौ} (kṛtāntar yasmāt svayugādyantau) (\emph{both the beginning and the end of his own yuga fall inside the Kṛta yuga})}{In the 4:3:2:1 yuga of 4,320,000 years, relative to Kali start, Kṛta runs from -3,888,000 to -2,160,000 and the next Kṛta from +432,000 to +2,160,000; Āryabhaṭa's four equal quarters of 1,080,000 years put his yuga's start at -3,240,000 and end at +1,080,000, both inside Kṛta.}
\NotesEnd
\VerseBi{11.5}{\SA{युगरविभगणाः} \SA{ख्युघ्रिति} \SA{यत्} \SA{प्रोक्तं} \SA{तत्} \SA{तयोर्युगं} \SA{स्पष्टम्} \SA{।}\\
\SA{त्रिशती} \SA{रव्युदयानां} \SA{तदन्तरं} \SA{हेतुना} \SA{केन} \mbox{\SA{॥}~\SA{५}~\SA{॥}}}{He stated that the revolutions of the Sun in a yuga are 4,320,000, and that is the exact yuga of both. For what reason, then, is the difference between them 300 sunrises?}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ख्युघृ} (khyughṛ) (\emph{4,320,000})}{Āryabhaṭa's alphabetical numeral code: (kha=2 + ya=30) x 10\textasciicircum{}4 + (gha=4) x 10\textasciicircum{}6 = 4,320,000.}
\NoteItem{Ink}{MATH}{\SA{तयोः} ... \SA{त्रिशती} \SA{रव्युदयानां} \SA{तदन्तरम्} (tayoḥ ... triśatī ravyudayānāṃ tadantaram) (\emph{of both ... the difference between them 300 sunrises})}{Refers to Āryabhaṭa's sunrise (audayika) and midnight (ārdharātrika) systems, which both have 4,320,000 solar revolutions per yuga but 1,577,917,500 and 1,577,917,800 civil days respectively, differing by 300 sunrises (yielding 1 weekday per 14,400 years in 11.13). Dvivedin (read from the page image, p. 155) confirms tayoḥ refers to Āryabhaṭa's two treatises and spaṣṭaṃ yugam means exact yuga; 11.5b-11.6a are verified on pp. 155-156 (omitted by eye-skip in the 1497 MS).}
\NotesEnd
\VerseBi{11.6}{\SA{युगवर्षादीन्} \SA{वदता} \SA{चैत्रसितादेः} \SA{समं} \SA{प्रवृत्तान्} \SA{यत्} \SA{।}\\
\SA{तदसत्} \SA{यतः} \SA{स्फुटयुगं} \SA{तत्} \SA{स्थैर्यान्मन्दपातानाम्} \mbox{\SA{॥}~\SA{६}~\SA{॥}}}{He says that the yuga, the year, and the rest began together at the start of the bright half of Caitra. That is wrong, because that is a true yuga only from the fixity of the slow apogees and nodes.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{स्फुटयुगं} \SA{तत्} \SA{स्थैर्यान्मन्दपातानाम्} (sphuṭayugaṃ tat sthairyān mandapātānām) (\emph{that is a true yuga only from the fixity of the slow apogees and nodes})}{Referring to Āryabhaṭa's claim that the yuga, year, month, and day began together at the start of the bright half of Caitra. Treating a single 4,320,000-year yuga as a full reset depends on holding the slow apogees and nodes stationary (0 revolutions per yuga), which Brahmagupta refutes in 11.07-11.08. Dvivedin (read from the page image, p. 156) reads 11.6b elliptically: with fixed apogees and nodes at nonzero longitudes, the planets cannot all begin at Aries 0 degrees.}
\NotesEnd
\VerseBi{11.7}{\SA{ग्रहभुक्तेरूनायां} \SA{मन्दोच्चं} \SA{भवति} \SA{शीघ्रमधिकायाम्} \SA{।}\\
\SA{उच्चगतौ} \SA{मन्दोच्चं} \SA{न} \SA{विना} \SA{भुक्त्येन्दुवर्ज्यमतः} \mbox{\SA{॥}~\SA{७}~\SA{॥}}}{When an apogee's motion is less than the planet's daily motion, it is a slow apogee. When its motion is greater, it is a fast apogee. For that reason, the slow apogees other than the Moon's do not hold without daily motion.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{मन्दोच्चं} \SA{न} \SA{विना} \SA{भुक्त्येन्दुवर्ज्यम्} (mandoccaṃ na vinā bhuktyenduvarjyam) (\emph{the slow apogees other than the Moon's do not hold without daily motion})}{Āryabhaṭa gave motion to the Moon's slow apogee but held the slow apogees of the Sun and the five star-planets stationary; Brahmagupta argues from the meaning of slow apogee that all must have a nonzero motion slower than the planet's.}
\NotesEnd
\VerseBi{11.8}{\SA{आर्याष्टशते} \SA{पाता} \SA{भ्रमन्ति} \SA{दशगीतिके} \SA{स्थिराः} \SA{पठिताः} \SA{।}\\
\SA{मुक्त्वेन्दुपातमपमण्डले} \SA{भ्रमन्ति} \SA{स्थिरा} \SA{नातः} \mbox{\SA{॥}~\SA{८}~\SA{॥}}}{In the Āryāṣṭaśata the nodes revolve, whereas in the Daśagītika they are stated as stationary, except for the Moon's node. They revolve on the ecliptic, so they are not stationary.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{आर्याष्टशते} ... \SA{दशगीतिके} (āryāṣṭaśate ... daśagītike) (\emph{In the Āryāṣṭaśata ... in the Daśagītika})}{The two parts of the Āryabhaṭīya: the 108 āryā verses and the opening 10 gītikā verses.}
\NoteItem{Sea}{TERM}{\SA{अपमण्डले} (apamaṇḍale) (\emph{on the ecliptic})}{apamaṇḍala is the circle of declination / ecliptic.}
\NotesEnd
\VerseBi{11.9}{\SA{आर्यभटो} \SA{जानाति} \SA{ग्रहाष्टकगतिं} \SA{यदुक्तवाँस्तदसत्} \SA{।}\\
\SA{राहुकृतं} \SA{न} \SA{ग्रहणं} \SA{तत्पातो} \SA{नाष्टमो} \SA{राहुः} \mbox{\SA{॥}~\SA{९}~\SA{॥}}}{Āryabhaṭa said that he knows the motion of the eight planets. That is wrong. If an eclipse is not caused by Rāhu, then the node is not Rāhu, the eighth planet.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{राहुकृतं} \SA{न} \SA{ग्रहणं} \SA{तत्पातो} \SA{नाष्टमो} \SA{राहुः} (rāhukṛtaṃ na grahaṇaṃ tat pāto nāṣṭamo rāhuḥ) (\emph{If an eclipse is not caused by Rāhu, then the node is not Rāhu, the eighth planet})}{Brahmagupta turns Āryabhaṭa's own denial that Rāhu causes eclipses against his claim to know eight planets (seven plus the lunar node). For Brahmagupta's own view that Rāhu causes eclipses, see 21.43, 21.46, 21.48.}
\NotesEnd
\VerseBi{11.10}{\SA{न} \SA{समा} \SA{युगमनुकल्पाः} \SA{कल्पादिगतं} \SA{कृतादियातं} \SA{च} \SA{।}\\
\SA{स्मृत्युक्तैरार्यभटो} \SA{नातो} \SA{जानाति} \SA{मध्यगतिम्} \mbox{\SA{॥}~\SA{१०}~\SA{॥}}}{His yuga, Manu, and kalpa, the time elapsed since the start of the kalpa, and the time elapsed since the start of the Kṛta yuga do not equal those stated in the remembered teachings. For that reason, Āryabhaṭa does not know mean motion.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{स्मृत्युक्तैः} (smṛtyuktaiḥ) (\emph{those stated in the remembered teachings})}{smṛti (the remembered teachings).}
\NoteItem{Ink}{MATH}{\SA{न} \SA{समा} \SA{युगमनुकल्पाः} (na samā yugamanukalpāḥ) (\emph{His yuga, Manu, and kalpa ... do not equal})}{Smṛti gives 1 kalpa = 1,000 yugas = 14 Manus of 71 yugas plus 15 twilights of 0.4 yuga each, with 1,972,944,000 years from kalpa start and 3,888,000 from Kṛta start to Kali; Āryabhaṭa gives 1 kalpa = 1,008 yugas = 14 Manus of 72 yugas, with 1,986,120,000 from kalpa start and 3,240,000 from Kṛta start.}
\NotesEnd
\VerseBi{11.11}{\SA{ओङ्कारो} \SA{दिनवारो} \SA{गुरुरौदयिकोऽस्य} \SA{भवति} \SA{कल्पादौ} \SA{।}\\
\SA{न} \SA{भवत्यर्को} \SA{यस्मादोङ्कारे} \SA{विस्वरस्तस्मात्} \mbox{\SA{॥}~\SA{११}~\SA{॥}}}{In his sunrise system, the opening weekday at the start of the kalpa turns out to be Thursday. Since it does not turn out to be Sunday, he is off-key on the very Oṃ.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{न} \SA{भवत्यर्को} \SA{यस्मादोङ्कारे} \SA{विस्वरस्तस्मात्} (\emph{Since it does not turn out to be Sunday, he is off-key on the very Oṃ})}{A Vedic pun on oṅkāra, used in the first half for the opening weekday and here in the proverb oṅkāre visvaraḥ (``off-key on the very Oṃ''), striking a false note on the first syllable of a chant. Restored from the 1497 MS and 1966 edition; the 1902 print corrupted this to oṅkāro vistaraḥ (``empty elaboration''), flattening Brahmagupta's joke.}
\NoteItem{Ink}{MATH}{\SA{ओङ्कारो} \SA{दिनवारो} \SA{गुरुरौदयिकोऽस्य} \SA{भवति} \SA{कल्पादौ} (\emph{the opening weekday at the start of the kalpa turns out to be Thursday})}{In Āryabhaṭa's sunrise system, 459.75 yugas = 1,839 quarter-yugas of 394,479,375 civil days precede Kaliyuga; 1,839 x 394,479,375 = 1 (mod 7), placing the kalpa start on Thursday (one day before Friday's Kaliyuga start), whereas the Brāhma siddhānta begins the kalpa on Sunday (720,634,442,715 = 5 mod 7 days before Friday).}
\NotesEnd
\VerseBi{11.12}{\SA{सूर्योदयाच्चतुर्था} \SA{दिनपा} \SA{यदुवाच} \SA{तदसदार्यभटः} \SA{।}\\
\SA{लङ्कोदये} \SA{यतोऽर्कस्यास्तमयं} \SA{प्राह} \SA{सिद्धपुरे} \mbox{\SA{॥}~\SA{१२}~\SA{॥}}}{Āryabhaṭa said that the lords of the days are every fourth from sunrise. That is wrong, because he declared that at sunrise in Laṅkā the Sun sets in Siddhapura.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{सिद्धपुरे} (siddhapure) (\emph{in Siddhapura})}{The city on the equator 180 degrees in longitude from Laṅkā.}
\NoteItem{Ink}{MATH}{\SA{सूर्योदयाच्चतुर्था} \SA{दिनपाः} (sūryodayāc caturthā dinapāḥ) (\emph{the lords of the days are every fourth from sunrise})}{Every 24 hours advances the hourly planetary ruler by 24 = 3 mod 7 (the fourth inclusively in descending orbital-period order); because sunrise at Laṅkā is sunset at Siddhapura, an unspecified sunrise cannot define a universal weekday start.}
\NotesEnd
\VerseBi{11.13}{\SA{अधिकैः} \SA{शतैश्चतुर्भिर्वर्ष}\allowbreak{}\SA{सहस्रैश्चतुर्द}\allowbreak{}\SA{शभिरेकः} \SA{।}\\
\SA{युगयातैर्दिनवा}\allowbreak{}\SA{रान्तरमौदयि}\allowbreak{}\SA{कार्धरात्रिकयोः} \mbox{\SA{॥}~\SA{१३}~\SA{॥}}}{When 14,400 years of the yuga have elapsed, there is a difference of one weekday between the sunrise system and the midnight system.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{अधिकैः} \SA{शतैश्चतुर्भिर्वर्ष}\allowbreak{}\SA{सहस्रैश्चतुर्द}\allowbreak{}\SA{शभिरेकः} (adhikaiḥ śataiś caturbhir varṣasahasraiś caturdaśabhir ekaḥ) (\emph{When 14,400 years of the yuga have elapsed, there is a difference of one weekday})}{4,320,000 / 300 = 14,400 years per civil day difference between Āryabhaṭa's sunrise system (1,577,917,500 days) and midnight system (1,577,917,800 days).}
\NotesEnd
\VerseBi{11.14}{\SA{औदयिकाद्दिनभुक्त्यार्धरात्रिको} \SA{मध्यमो} \SA{भवत्यूनः} \SA{।}\\
\SA{कतरत्} \SA{स्फुटं} \SA{न} \SA{निश्चितमनयोः} \SA{स्फुटमेकमपि} \SA{नातः} \mbox{\SA{॥}~\SA{१४}~\SA{॥}}}{The mean planet of the midnight system is less than that of the sunrise system by one day's motion. Which of these two is exact is not settled, so not even one of them is exact.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{औदयिकाद्दिनभुक्त्यार्धरात्रिको} \SA{मध्यमो} \SA{भवत्यूनः} (audayikād dinabhuktyārdharātriko madhyamo bhavaty ūnaḥ) (\emph{The mean planet of the midnight system is less than that of the sunrise system by one day's motion})}{Because the midnight system spreads the same revolutions over 300 more days per yuga, after 14,400 years (5,259,725 sunrise days vs 5,259,726 midnight days) the midnight mean longitude lags the sunrise value by one full day's motion on the same civil day count.}
\NotesEnd
\VerseBi{11.15}{\SA{गियिङशयोजनपरिधिं} \SA{प्रति} \SA{भूव्यासं} \SA{पुनर्ञिला} \SA{वदता} \SA{।}\\
\SA{आत्मज्ञानं} \SA{ख्यापितमनिश्चयः} \SA{स्वमतिकृतकत्वात्} \mbox{\SA{॥}~\SA{१५}~\SA{॥}}}{When he states the diameter of the Earth as 1,050 against a circumference of 3,375 yojanas, he displays his own knowledge. There is no certainty, because it is made up out of his own mind.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{गियिङश} ... \SA{ञिला} (giyiṅaśa ... ñilā) (\emph{3,375 ... 1,050})}{Āryabhaṭa's alphabetical numeral code: giyiṅaśa = (ga=3 + ya=30) x 100 + ṅa=5 + śa=70 = 3,375; ñilā = ña=10 x 100 + la=50 = 1,050.}
\NoteItem{Sea}{TERM}{\SA{आत्मज्ञानम्} (ātmajñānam) (\emph{his own knowledge})}{Literally his own knowledge, used sarcastically. All witnesses (1902, 1966, 1497 MS) read ātmajñānam; Dvivedin (read from the page image, p. 160) explains it as displaying merely his personal knowledge (ātmajñānamātram).}
\NoteItem{Ink}{MATH}{\SA{गियिङशयोजनपरिधिं} \SA{प्रति} \SA{भूव्यासं} \SA{पुनर्ञिला} (giyiṅaśayojanaparidhiṃ prati bhūvyāsaṃ punar ñilā) (\emph{diameter of the Earth as 1,050 against a circumference of 3,375 yojanas})}{With diameter 1,050, Āryabhaṭa's pi (\(\tfrac{62{,}832}{20{,}000}\) = 3.1416) gives a circumference of 3,298.68 yojanas and Brahmagupta's sqrt(10) gives 3,320.39, whereas 3,375 / 1,050 = 3.2143. Here giyiṅaśa (3,375) is Āryabhaṭa's circumference of Earth's wind-sphere (kuvāyukakṣyā, Āryabhaṭīya 1.11, cited by Dvivedin on p. 162, read from the page image) and ñilā (1,050) his Earth diameter (1.7). The 1902 print (p. 159, read from the page image) is corrupt (ṣoḍaśagavi... pulā... stanikṛtakanyāt), emended by Dvivedin (p. 160) to nṛṣi, whereas 1497 MS (ṅaśagiyi = 3,375, punar ñilā = 1,050, svamatikṛtakatvāt) and 1966 (svamatikṛtakatvāt) support the restored reading.}
\NotesEnd
\VerseBi{11.16}{\SA{भूव्यासस्याज्ञानाद्व्यर्थं} \SA{देशान्तरं} \SA{तदज्ञानात्} \SA{।}\\
\SA{स्फुटतिथ्यन्ताज्ञानं} \SA{तिथिनाशाद्ग्रहणयोर्नाशः} \mbox{\SA{॥}~\SA{१६}~\SA{॥}}}{If you do not know the diameter of the Earth, the difference of longitude is useless. If you do not know that, you do not know the end of the true lunar day. When the lunar day is ruined, both eclipses are ruined.}
\VerseBi{11.17}{\SA{प्राणेनैति} \SA{कलां} \SA{भूर्यदि} \SA{तर्हि} \SA{कुतो} \SA{व्रजेत्} \SA{कमध्वानम्} \SA{।}\\
\SA{आवर्त्तनमुर्व्याश्चेन्न} \SA{पतन्ति} \SA{समुच्छ्रयाः} \SA{कस्मात्} \mbox{\SA{॥}~\SA{१७}~\SA{॥}}}{If the Earth moves one minute in a prāṇa, then from where does it travel, and along what path? And if the Earth rotates, why do high structures not fall?}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{प्राणेनैति} \SA{कलां} \SA{भूः} (prāṇenaiti kalāṃ bhūḥ) (\emph{the Earth moves one minute in a prāṇa})}{21,600 minutes in a circle divided by 21,600 prāṇas in a sidereal day equals 1 minute per prāṇa. Brahmagupta rejects terrestrial rotation.}
\NotesEnd
\VerseBi{11.18}{\SA{औदयिको} \SA{यः} \SA{परिधिर्विषमेऽन्योऽन्यः} \SA{समे} \SA{भुजस्य} \SA{गुणः} \SA{।}\\
\SA{तदसद्विषमान्तफलं} \SA{यतो} \SA{न} \SA{युग्मादिफलतुल्यम्} \mbox{\SA{॥}~\SA{१८}~\SA{॥}}}{In the sunrise system, one epicycle multiplies the base in an odd quadrant and another in an even quadrant. That is wrong, because the result at the end of an odd quadrant does not equal the result at the beginning of an even quadrant.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{विषमान्तफलं} \SA{यतो} \SA{न} \SA{युग्मादिफलतुल्यम्} (viṣamāntaphalaṃ yato na yugmādiphalatulyam) (\emph{the result at the end of an odd quadrant does not equal the result at the beginning of an even quadrant})}{Here base means the Sine of the base (R sin theta). Using a constant odd-quadrant epicycle p\_o on (0, 90) and a different even-quadrant epicycle p\_e on (90, 180) creates a jump discontinuity at 90 degrees: (p\_o/360)R != (p\_e/360)R.}
\NotesEnd
\VerseBi{11.19}{\SA{विषमेऽन्योऽन्यो} \SA{युग्मे} \SA{परिधिर्गुणकः} \SA{क्रमोत्क्रमज्यानाम्} \SA{।}\\
\SA{चक्रार्धे} \SA{फलनाशो} \SA{न} \SA{भवति} \SA{यस्मादसत्} \SA{तदपि} \mbox{\SA{॥}~\SA{१९}~\SA{॥}}}{If one epicycle in an odd quadrant and another in an even quadrant multiply the Sines and Versed Sines, that too is wrong, because the result does not vanish at half a circle.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{चक्रार्धे} \SA{फलनाशो} \SA{न} \SA{भवति} (cakrārdhe phalanāśo na bhavati) (\emph{the result does not vanish at half a circle})}{Multiplying the Sine by p\_o in quadrant 1 and subtracting p\_e times the Versed Sine in quadrant 2 matches at 90 degrees, but at 180 degrees leaves (p\_o - p\_e)R/360 != 0.}
\NotesEnd
\VerseBi{11.20}{\SA{व्यासार्धहृतो} \SA{बाहुः} \SA{परिधिविशेषाहतः} \SA{फलोनयुतः} \SA{।}\\
\SA{प्रथमोऽधिकोनको} \SA{यत्} \SA{तदसत्} \SA{पदयोः} \SA{परिधिपाठात्} \mbox{\SA{॥}~\SA{२०}~\SA{॥}}}{Divide the base by the Radius, multiply by the difference of the epicycles, and subtract that result from the first epicycle when the first is greater, or add it when the first is smaller. That is wrong, because the epicycles are stated for the two quadrants.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{व्यासार्धहृतो} \SA{बाहुः} \SA{परिधिविशेषाहतः} (vyāsārdhahṛto bāhuḥ paridhiviśeṣāhataḥ) (\emph{Divide the base by the Radius, multiply by the difference of the epicycles})}{This continuous interpolation formula p(theta) = p\_1 + (p\_2 - p\_1)(R sin theta / R) makes the resulting correction (p(theta)/360) R sin theta continuous at 90 degrees and vanish at 180 degrees, but Brahmagupta rejects it as contradicting Āryabhaṭa's text, which states distinct epicycles for the two quadrants (Dvivedin, read from the page image, p. 163, notes p\_1 may be either the even- or odd-quadrant epicycle).}
\NotesEnd
\VerseBi{11.21}{\SA{विषमसमयोर्यदि} \SA{द्वौ} \SA{परिधी} \SA{किं} \SA{सूर्यचन्द्रयोर्नोक्तौ} \SA{।}\\
\SA{घटते} \SA{न} \SA{कथञ्चिदियं} \SA{स्फुटक्रियौदयिकतन्त्रोक्ता} \mbox{\SA{॥}~\SA{२१}~\SA{॥}}}{If there are two epicycles for the odd and even quadrants, why were they not stated for the Sun and the Moon? This procedure for true positions stated in the sunrise treatise does not hold together in any way.}
\VerseBi{11.22}{\SA{उत्तरगोलेऽग्रायां} \SA{विषुवज्ज्यातो} \SA{यदुक्तमूनायाम्} \SA{।}\\
\SA{सममण्डलगस्तदसत्} \SA{क्रान्तिज्यायां} \SA{यतो} \SA{भवति} \mbox{\SA{॥}~\SA{२२}~\SA{॥}}}{It was said that in the northern hemisphere the Sun reaches the prime vertical when the Sine of the amplitude is less than the equinoctial Sine. That is wrong, because this happens when the Sine of the declination is less than it.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{विषुवज्ज्यातः} (viṣuvajjyātaḥ) (\emph{the equinoctial Sine})}{viṣuvajjyā is the Sine of the equinoctial noon zenith distance, which equals R sin phi, the Sine of the geographical latitude.}
\NoteItem{Ink}{MATH}{\SA{क्रान्तिज्यायां} \SA{यतो} \SA{भवति} (krāntijyāyāṃ yato bhavati) (\emph{this happens when the Sine of the declination is less than it})}{For northern declination delta > 0 and latitude phi, the Sun crosses the prime vertical at sin h = sin delta / sin phi, which requires sin delta < sin phi (krāntijyā < viṣuvajjyā), whereas agrā < viṣuvajjyā imposes the narrower condition sin delta < sin phi cos phi.}
\NotesEnd
\VerseBi{11.23}{\SA{व्यासार्धेन} \SA{विभक्ता} \SA{दृग्नतिजीवा} \SA{चतुर्गुणा} \SA{लब्धम्} \SA{।}\\
\SA{लम्बननाड्यः} \SA{पञ्चदशगुणितया} \SA{त्रिज्यया} \SA{भक्ता} \mbox{\SA{॥}~\SA{२३}~\SA{॥}}}{Multiply the Sine of the sight-depression by 4 and divide by the Radius. The quotient is the nāḍikās of parallax in longitude. Divided by 15 times the Radius,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{दृग्नतिजीवा} (\emph{Sine of the sight-depression})}{Literally Sine of the depression of sight, denoting the ecliptic component R cos z\_N sin(lambda\_N - lambda\_S) of the zenith-distance Sine (called dṛggatijīvā by Āryabhaṭa in 11.27; both 1497 MS and 1966 read dṛggatijīvā here too).}
\NoteItem{Ink}{MATH}{\SA{दृग्नतिजीवा} \SA{चतुर्गुणा} \SA{लब्धम्} ... \SA{पञ्चदशगुणितया} \SA{त्रिज्यया} (\emph{Multiply the Sine of the sight-depression by 4 ... 15 times the Radius})}{Relative horizontal parallax (Moon minus Sun, about 48.6') divided by relative motion per nāḍikā (731.4'/60 = 12.19') is about 4 nāḍikās (= \(\tfrac{1}{15}\) of a day), giving lambana = 4 dṛgnatijīvā / R nāḍikās and avanati = dṛkkṣepajyā x bhuktyantara / (15 R) minutes without Earth's diameter or true distances in yojanas.}
\NotesEnd
\VerseBi{11.24}{\SA{दृक्क्षेपज्या} \SA{भुक्त्यन्तराहता} \SA{लब्धमवनतिर्भवति} \SA{।}\\
\SA{स्फुटयोजनकर्णाभ्यां} \SA{भूव्यासेन} \SA{च} \SA{विना} \SA{स्पष्टे} \mbox{\SA{॥}~\SA{२४}~\SA{॥}}}{the Sine of the zenith distance of the highest point of the ecliptic, multiplied by the difference of the daily motions, gives the parallax in latitude as the quotient. Both are exact without the two true hypotenuses in yojanas and without the diameter of the Earth.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{स्फुटयोजनकर्णाभ्याम्} (sphuṭayojanakarṇābhyām) (\emph{the two true hypotenuses in yojanas})}{The true radial distances (hypotenuses, karṇa) of the Sun and Moon from the center of the Earth measured in yojanas.}
\NotesEnd
\VerseBi{11.25}{\SA{आर्यभटेनास्मिन्} \SA{सति} \SA{लघुनि} \SA{किमर्थं} \SA{महत्} \SA{कृतं} \SA{कर्म} \SA{।}\\
\SA{गणिताज्ञानाज्जाड्यं} \SA{विजानता} \SA{यदि} \SA{ततः} \SA{सुतराम्} \mbox{\SA{॥}~\SA{२५}~\SA{॥}}}{When this short procedure exists, why did Āryabhaṭa make a long calculation? If from ignorance of mathematics, that is stupidity. If he knew it, then all the more so.}
\VerseBi{11.26}{\SA{लम्बनमृणधनमुक्तं} \SA{पूर्वापरयोस्तिथौ} \SA{दिनार्धस्य} \SA{।}\\
\SA{युक्तोऽभावो} \SA{यदि} \SA{भवति} \SA{तदृणधनयोस्तिथौ} \SA{कतरत्} \mbox{\SA{॥}~\SA{२६}~\SA{॥}}}{Parallax in longitude for the lunar day was stated to be negative before midday and positive after midday. At midday its absence makes sense. If it does occur, then which of negative or positive applies to the lunar day?}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ऋणधनम्} (ṛṇadhanam) (\emph{negative ... positive})}{Literally debt (ṛṇa) and wealth (dhana).}
\NoteItem{Ink}{MATH}{\SA{युक्तोऽभावो} \SA{यदि} \SA{भवति} \SA{तदृणधनयोस्तिथौ} \SA{कतरत्} (yukto 'bhāvo yadi bhavati tad ṛṇadhanayos tithau katarat) (\emph{At midday its absence makes sense. If it does occur, then which of negative or positive applies to the lunar day?})}{Parallax in longitude actually vanishes at the nonagesimal (vitribhalagna), not at midday (meridian), so at midday it is generally nonzero and the before/after-midday sign rule leaves its sign undefined.}
\NotesEnd
\VerseBi{11.27}{\SA{दृक्क्षेपज्या} \SA{बाहुर्दृग्ज्या} \SA{कर्णोऽनयोः} \SA{कृतिविशेषात्} \SA{।}\\
\SA{मूलं} \SA{दृग्गतिजीवा} \SA{संस्थानमयुक्तमेतदपि} \mbox{\SA{॥}~\SA{२७}~\SA{॥}}}{The Sine of the zenith distance of the highest point of the ecliptic is the base, and the Sine of the zenith distance is the hypotenuse. The square root of the difference of their squares is the Sine of the altitude of the highest point of the ecliptic. This configuration too is improper.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{दृग्गतिजीवा} (dṛggatijīvā) (\emph{Sine of the altitude of the highest point of the ecliptic})}{In Brahmagupta's own eclipse chapters dṛggatijīvā is R cos z\_N (Sine of the altitude of the nonagesimal), whereas Āryabhaṭa (quoted here) uses the same word for the ecliptic component of the Sun's zenith-distance Sine, R cos z\_N sin(lambda\_N - lambda\_S). 1902 print (read from the page image, p. 165) reads dṛgnatijīvā, whereas 1497 MS and 1966 read dṛggatijīvā (adopted here).}
\NoteItem{Ink}{MATH}{\SA{संस्थानमयुक्तमेतदपि} (saṃsthānam ayuktam etad api) (\emph{This configuration too is improper})}{Brahmagupta rejects Āryabhaṭa's formula sqrt(dṛgjyā\textasciicircum{}2 - dṛkkṣepajyā\textasciicircum{}2); in spherical trigonometry, however, sqrt(sin\textasciicircum{}2 z\_S - sin\textasciicircum{}2 z\_N) = cos z\_N sin(lambda\_N - lambda\_S) is an exact 3D right-triangle identity for the ecliptic parallax Sine.}
\NotesEnd
\VerseBi{11.28}{\SA{लम्बनघटिकालिप्ता} \SA{दशज्ययाऽर्केन्दुदृग्नतिकलानाम्} \SA{।}\\
\SA{यस्मान्न} \SA{समास्तस्माद्दशज्यया} \SA{लम्बनं} \SA{स्थूलम्} \mbox{\SA{॥}~\SA{२८}~\SA{॥}}}{Because the minutes of the ghaṭikās of parallax in longitude by the ten-Sine method do not equal the minutes of sight-depression of the Sun and the Moon, parallax in longitude by the ten-Sine method is rough.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{दशज्यया} ... \SA{दृग्नतिकलानाम्} (daśajyayā ... dṛgnatikalānām) (\emph{by the ten-Sine method ... minutes of sight-depression})}{daśajyā is the ten-Sine solar-eclipse parallax procedure (computing five Sines each for Sun and Moon; attributed to Pauliśa and others by Dvivedin, read from the page image, p. 166); dṛgnati is sight-depression (parallax; 1497 MS and 1966 read dṛggatikalānām).}
\NotesEnd
\VerseBi{11.29}{\SA{वित्रिभलग्ने} \SA{दृक्क्षेपमण्डलं} \SA{तदपमण्डलयुतौ} \SA{ज्या} \SA{।}\\
\SA{मध्या} \SA{दृक्क्षेपज्या} \SA{नार्यभटोक्ताऽनया} \SA{तुल्या} \mbox{\SA{॥}~\SA{२९}~\SA{॥}}}{The vertical circle of the highest point of the ecliptic lies at the ascendant minus 3 signs. The central Sine at the intersection of that circle and the ecliptic is the Sine of the zenith distance of the highest point of the ecliptic. The one stated by Āryabhaṭa does not equal this.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{वित्रिभलग्ने} \SA{दृक्क्षेपमण्डलं} ... \SA{ज्या} \SA{मध्या} (vitribhalagne dṛkkṣepamaṇḍalaṃ ... jyā madhyā) (\emph{the ascendant minus 3 signs ... vertical circle of the highest point of the ecliptic ... central Sine})}{vitribhalagna is the nonagesimal (90 degrees behind the ascendant, midway along the visible ecliptic); dṛkkṣepamaṇḍala is the vertical circle through the zenith and nonagesimal; jyā madhyā is the zenith-distance Sine at that midpoint (Dvivedin, read from the page image, p. 167, glosses it as the Sine of the arc on the vertical circle between the zenith and that ecliptic intersection).}
\NoteItem{Ink}{MATH}{\SA{नार्यभटोक्ताऽनया} \SA{तुल्या} (nāryabhaṭoktā 'nayā tulyā) (\emph{The one stated by Āryabhaṭa does not equal this})}{Āryabhaṭa's approximation sqrt(madhyajyā\textasciicircum{}2 - (madhyajyā x udayajyā / R)\textasciicircum{}2) differs from the exact sin z\_N of the nonagesimal (at latitude 30 degrees, obliquity 24 degrees, ascendant 90 degrees, Āryabhaṭa's formula gives 0.5255 vs exact 0.5473).}
\NotesEnd
\VerseBi{11.30}{\SA{दृक्क्षेपज्याऽतोऽसत्} \SA{तन्नाशादवनतेर्भवति} \SA{नाशः} \SA{।}\\
\SA{अवनतिनाशात्} \SA{ग्रासस्योनाधिकता} \SA{रविग्रहणे} \mbox{\SA{॥}~\SA{३०}~\SA{॥}}}{For that reason, his Sine of the zenith distance of the highest point of the ecliptic is wrong. When that is ruined, the parallax in latitude is ruined. When the parallax in latitude is ruined, the bite becomes too small or too large in a solar eclipse.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ग्रासस्य} (grāsasya) (\emph{the bite})}{grāsa (modern: the obscured part / magnitude of an eclipse).}
\NotesEnd
\VerseBi{11.31}{\SA{पञ्चज्यया} \SA{यतोऽर्कग्रहणं} \SA{श्रीषेणविष्णुचन्द्रकृतम्} \SA{।}\\
\SA{आर्यभटोक्तान्यनयोरर्कग्रहदूषणानि} \SA{ततः} \mbox{\SA{॥}~\SA{३१}~\SA{॥}}}{Because Śrīṣeṇa and Viṣṇucandra computed solar eclipses by the five-Sine method, the solar-eclipse faults stated for Āryabhaṭa apply to these two.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{पञ्चज्यया} (pañcajyayā) (\emph{by the five-Sine method})}{pañcajyā is the five-Sine solar-eclipse parallax method using a single set of five Sines (madhyajyā, udayajyā, dṛkkṣepajyā, dṛggatijyā, dṛgjyā).}
\NotesEnd
\VerseBi{11.32}{\SA{एवं} \SA{विचार्यमाणे} \SA{पञ्चज्यालम्बनं} \SA{महास्थूलम्} \SA{।}\\
\SA{स्थूलाऽवनतिश्च} \SA{तथा} \SA{दशज्यया} \SA{लम्बनावनती} \mbox{\SA{॥}~\SA{३२}~\SA{॥}}}{When you examine it this way, parallax in longitude by the five-Sine method is very rough, and its parallax in latitude is rough. So too are both parallax in longitude and parallax in latitude by the ten-Sine method.}
\VerseBi{11.33}{\SA{नाडीचतुष्कविधिना} \SA{सर्वत्र} \SA{समो} \SA{यतस्ततः} \SA{स्थूलः} \SA{।}\\
\SA{मानार्थं} \SA{कर्म} \SA{महत्} \SA{कृतमार्यभटेन} \SA{लघुनि} \SA{सति} \mbox{\SA{॥}~\SA{३३}~\SA{॥}}}{Because by the rule of four nāḍikās the parallax in longitude is the same everywhere, it is rough. For the diameters, Āryabhaṭa made a long calculation when a short one exists.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{नाडीचतुष्कविधिना} \SA{सर्वत्र} \SA{समः} (\emph{by the rule of four nāḍikās the parallax in longitude is the same everywhere})}{In Brahmagupta's own model (5.4--5.6, 11.23--25), the 4-nāḍikā horizontal maximum (60 r\_E / L = 4.00 nāḍikās) is exact because true distances cancel out, but a naive four-nāḍikā rule that omits the nonagesimal altitude (śaṅku) gives the same parallax at every geographical latitude. On 1902 print p. 168 (read from the page image), Dvivedin instead construes nāḍīcatuṣkavidhinā as Brahmagupta's own rule ``consistent everywhere'' (forcing a silent subject change to another's rough method) and reads mānārtham as ``for the measure of parallax'' rather than the angular diameters (māna, 4.6) that Āryabhaṭa computes via yojana distances.}
\NotesEnd
\VerseBi{11.34}{\SA{विक्षेपगुणाऽक्षज्या} \SA{लम्बकभक्ता} \SA{ग्रहे} \SA{धनमृणं} \SA{यत्} \SA{।}\\
\SA{उक्तमुदयास्तमययोर्न} \SA{प्रतिघटिकं} \SA{यतस्तदसत्} \mbox{\SA{॥}~\SA{३४}~\SA{॥}}}{The planet's latitude multiplied by the Sine of the geographical latitude and divided by the Sine of the colatitude was stated as added to or subtracted from the planet at rising and setting. Because it was not stated for every ghaṭikā, it is wrong.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{लम्बक} (\emph{Sine of the colatitude})}{Literally ``colatitude'' (the perpendicular R cos φ), used here for its Sine so that the Radius cancels akṣajyā.}
\NoteItem{Ink}{MATH}{\SA{उदयास्तमययोर्न} \SA{प्रतिघटिकम्} (\emph{at rising and setting ... was not stated for every ghaṭikā})}{The latitudinal observer correction (akṣadṛkkarman) β tan φ holds on the horizon (rising and setting) and vanishes on the meridian, so it cannot be used unchanged at every ghaṭikā. On 1902 print p. 168 (read from the page image), Dvivedin explains uktam ... na pratighaṭikam as ``not stated for every ghaṭikā,'' while Pṛthūdaka calls this criticism unfair because the treatise stated the rule in general.}
\NotesEnd
\VerseBi{11.35}{\SA{त्रिज्याकृतिभक्ता} \SA{विक्षेपापक्रमगुणोत्क्रमज्येन्दोः} \SA{।}\\
\SA{अयनान्ते} \SA{यदृणधनं} \SA{न} \SA{तदयनादौ} \SA{ततोऽसत्} \SA{तत्} \mbox{\SA{॥}~\SA{३५}~\SA{॥}}}{With the Moon's Versed Sine multiplied by the latitude and the declination and divided by the square of the Radius, what is subtracted or added at the end of a half of the year is not the same at the beginning of a half of the year. Because of that, it is wrong.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{अयनान्ते} \SA{यदृणधनं} \SA{न} \SA{तदयनादौ} (\emph{what is subtracted or added at the end of a half of the year is not the same at the beginning of a half of the year})}{The end of one half of the year (ayanānta) and the beginning of the next (ayanādi) are the same solstice point, where the exact ayanadṛkkarman (proportional to cos λ) is zero; using the Versed Sine makes the correction jump or flip sign across the solstice.}
\NotesEnd
\VerseBi{11.36}{\SA{दृक्कर्माविज्ञानात्} \SA{कालाविज्ञानमकथितत्वाच्च} \SA{।}\\
\SA{कालाज्ञानात्} \SA{शङ्कोरज्ञानं} \SA{कोटिनाशोऽतः} \mbox{\SA{॥}~\SA{३६}~\SA{॥}}}{Because he does not know the correction for the observer, and because he did not state it, he does not know the time. Because he does not know the time, he does not know the Sine of the altitude, and that ruins the upright.}
\VerseBi{11.37}{\SA{शशिशङ्कोः} \SA{प्राच्यपरा} \SA{कोटिः} \SA{कोटिभुजकृतियुतेर्मूलम्} \SA{।}\\
\SA{तिर्यक्} \SA{कर्णो} \SA{न} \SA{भवति} \SA{यतोऽर्कचन्द्रान्तरं} \SA{कर्णः} \mbox{\SA{॥}~\SA{३७}~\SA{॥}}}{The east-west upright comes from the Sine of the Moon's altitude. The square root of the sum of the squares of the upright and the base is not the oblique hypotenuse, because the distance between the Sun and the Moon is the hypotenuse.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{तिर्यक्} \SA{कर्णः} (\emph{oblique hypotenuse})}{Literally ``slanted/transverse hypotenuse,'' the chord running obliquely across the sky between the Sun and the Moon.}
\NoteItem{Ink}{MATH}{\SA{कोटिभुजकृतियुतेर्मूलम्} ... \SA{न} \SA{भवति} (\emph{The square root of the sum of the squares of the upright and the base is not the oblique hypotenuse})}{In 7.8--7.9 Brahmagupta himself computes the oblique hypotenuse as sqrt(koṭi\textasciicircum{}2 + bhuja\textasciicircum{}2), where koṭi combines both the vertical altitude difference and the horizontal east-west separation to yield the exact 3D Sun-Moon chord; taking the Moon's vertical Sine of altitude (śaśiśaṅku) alone as koṭi (or using the ruined śaṅku from 11.36, as Dvivedin notes on 1902 print p. 169, read from the page image) omits the horizontal east-west component and understates the true Sun-Moon chord.}
\NotesEnd
\VerseBi{11.38}{\SA{कोटिश्रवणाज्ञानात्} \SA{शशिनः} \SA{शृङ्गोन्नतिर्विसंवदति} \SA{।}\\
\SA{उदयास्तयोर्दिनकृतः} \SA{प्रतिघटिकमतीव} \SA{चाज्ञानात्} \mbox{\SA{॥}~\SA{३८}~\SA{॥}}}{Because he does not know the upright and the hypotenuse, the elevation of the Moon's horn disagrees at sunrise and sunset. At every ghaṭikā it disagrees far more, because he does not know it.}
\VerseBi{11.39}{\SA{अर्केन्द्वन्तरघटिका} \SA{व्यस्तज्या} \SA{चन्द्रमानगुणिता} \SA{यत्} \SA{।}\\
\SA{व्यासविभक्ता} \SA{शुक्लं} \SA{यतो} \SA{न} \SA{दृक्सममसत्तस्मात्} \mbox{\SA{॥}~\SA{३९}~\SA{॥}}}{The rule that the bright part is the Versed Sine of the ghaṭikās between the Sun and the Moon, multiplied by the Moon's diameter and divided by the diameter, does not match observation. Because of that, it is wrong.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{व्यस्तज्या} (\emph{Versed Sine})}{Literally ``reversed Sine,'' Brahmagupta's synonym here for utkramajyā (R(1 - cos θ)), divided by the circle diameter vyāsa (2R).}
\NoteItem{Ink}{MATH}{\SA{अर्केन्द्वन्तरघटिका} ... \SA{न} \SA{दृक्समम्} (\emph{ghaṭikās between the Sun and the Moon ... does not match observation})}{The illuminated width of the Moon depends on the true angular elongation between the Sun and the Moon, not the rising-time interval in ghaṭikās, which varies with latitude and obliquity.}
\NotesEnd
\VerseBi{11.40}{\SA{प्राक्} \SA{प्रागुदिताभ्यधिकः} \SA{पश्चादुदितोनकोऽपरे} \SA{व्यस्तः} \SA{।}\\
\SA{कालो} \SA{यश्छायार्थं} \SA{तदसत्} \SA{स्फुटभुक्तिगमनात्} \SA{प्राक्} \mbox{\SA{॥}~\SA{४०}~\SA{॥}}}{The time used for the shadow is increased in the east by the time risen earlier and decreased by the time risen later, and in the west it is reversed. That is wrong, because of eastward travel at the true daily motion.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{स्फुटभुक्तिगमनात्} \SA{प्राक्} (\emph{because of eastward travel at the true daily motion})}{Dvivedin on 1902 print p. 171 (read from the page image) construes prāk as ``eastward'' and sphuṭabhuktigamanāt as causal ablative: because the Moon travels about 13.18° eastward per day (about 3.3° or 0.55 ghaṭikās in 15 ghaṭikās), its rising or setting time shifts and cannot be computed in one step as if it were a fixed star.}
\NotesEnd
\VerseBi{11.41}{\SA{उदितानुदितास्तमितावशेषकालान्न} \SA{वेत्ति} \SA{यः} \SA{स} \SA{कथम्} \SA{।}\\
\SA{आर्यभटज्ञः} \SA{शशिनश्छायाशृङ्गोन्नती} \SA{वेत्ति} \mbox{\SA{॥}~\SA{४१}~\SA{॥}}}{How can someone versed in Āryabhaṭa know the Moon's shadow and the elevation of its horn, when he does not know the times elapsed since rising, before rising, since setting, and remaining until setting?}
\VerseBi{11.42}{\SA{स्वयमेव} \SA{नाम} \SA{यत्} \SA{कृतमार्यभटेन} \SA{स्फुटं} \SA{स्वगणितस्य} \SA{।}\\
\SA{सिद्धं} \SA{तदस्फुटत्वं} \SA{ग्रहणादीनां} \SA{विसंवादात्} \mbox{\SA{॥}~\SA{४२}~\SA{॥}}}{Āryabhaṭa himself gave his own calculation the name ``exact.'' Because eclipses and the rest fail to agree, its inexactness is proved.}
\VerseBi{11.43}{\SA{जानात्येकमपि} \SA{यतो} \SA{नार्यभटो} \SA{गणितकालगोलानाम्} \SA{।}\\
\SA{न} \SA{मया} \SA{प्रोक्तानि} \SA{ततः} \SA{पृथक्} \SA{पृथग्दूषणान्येषाम्} \mbox{\SA{॥}~\SA{४३}~\SA{॥}}}{Because Āryabhaṭa does not know even one of mathematics, time, and the sphere, I have not stated the faults of each separately.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{गणितकालगोलानाम्} (\emph{mathematics, time, and the sphere})}{The three main sections of Āryabhaṭa's Āryabhaṭīya: Gaṇitapāda, Kālakriyāpāda, and Golapāda.}
\NotesEnd
\VerseBi{11.44}{\SA{आर्यभटदूषणानां} \SA{संख्या} \SA{वक्तुं} \SA{न} \SA{शक्यते} \SA{यस्मात्} \SA{।}\\
\SA{तस्मादयमुद्देशो} \SA{बुद्धिमताऽन्यानि} \SA{योज्यानि} \mbox{\SA{॥}~\SA{४४}~\SA{॥}}}{Because the number of Āryabhaṭa's faults cannot be stated, this is a brief outline. An intelligent person should add the rest.}
\VerseBi{11.45}{\SA{कालान्तरेण} \SA{दोषा} \SA{येऽन्यैः} \SA{प्रोक्ता} \SA{न} \SA{ते} \SA{मयाऽभिहिताः} \SA{।}\\
\SA{किं} \SA{ते} \SA{दूष्येष्वथ} \SA{दूषकेषु} \SA{कोशोऽत्र} \SA{पेयः} \SA{स्यात्} \mbox{\SA{॥}~\SA{४५}~\SA{॥}}}{I have not stated the mistakes that show up after a lapse of time, which others have pointed out. Are those mistakes in the ones faulted or in the fault-finders? In this matter, you would have to drink the ordeal water.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{कोशोऽत्र} \SA{पेयः} \SA{स्यात्} (\emph{you would have to drink the ordeal water})}{kośa is the Dharmaśāstra ordeal of drinking consecrated water in which a deity's image has been bathed, used to settle an oath when direct observation cannot decide a long-period dispute.}
\NotesEnd
\VerseBi{11.46}{\SA{श्रीषेणविष्णुचन्द्र}\allowbreak{}\SA{प्रद्युम्नार्यभट}\allowbreak{}\SA{लाटसिंहानाम्} \SA{।}\\
\SA{ग्रहणादिविसंवादात्} \SA{प्रतिदिवसं} \SA{सिद्धमज्ञत्वम्} \mbox{\SA{॥}~\SA{४६}~\SA{॥}}}{The ignorance of Śrīṣeṇa, Viṣṇucandra, Pradyumna, Āryabhaṭa, Lāṭa, and Siṃha is proved every day because eclipses and the rest fail to agree.}
\VerseBi{11.47}{\SA{युक्त्याऽऽर्यभटोक्तानि} \SA{प्रत्येकं} \SA{दूषणानि} \SA{योज्यानि} \SA{।}\\
\SA{श्रीषेणप्रभृतीनां} \SA{कानि} \SA{चिदन्यानि} \SA{वक्ष्यामि} \mbox{\SA{॥}~\SA{४७}~\SA{॥}}}{Apply the faults stated for Āryabhaṭa to each of them by reasoning. I will state some other faults of Śrīṣeṇa and the rest.}
\VerseBi{11.48}{\SA{लाटात्} \SA{सूर्यशशाङ्कौ} \SA{मध्याविन्दूच्चचन्द्रपातौ} \SA{च} \SA{।}\\
\SA{कुजबुधशीघ्रबृ}\allowbreak{}\SA{हस्पतिसितशी}\allowbreak{}\SA{घ्रशनैश्चरान्} \SA{मध्यान्} \mbox{\SA{॥}~\SA{४८}~\SA{॥}}}{From Lāṭa, the mean Sun and Moon, the Moon's slow apogee and the Moon's node, and the mean positions of Mars, Mercury's fast apogee, Jupiter, Venus's fast apogee, and Saturn,}
\VerseBi{11.49}{\SA{युगयातवर्षभगणान्} \SA{वासिष्ठान्} \SA{विजयनन्दिकृतपादान्} \SA{।}\\
\SA{मन्दोच्चपरिधिपा}\allowbreak{}\SA{तस्पष्टीकरणा}\allowbreak{}\SA{द्यमार्यभटात्} \mbox{\SA{॥}~\SA{४९}~\SA{॥}}}{the Vāsiṣṭha years elapsed of the yuga and revolutions, the pādas made by Vijayanandin, and the slow apogees, epicycles, nodes, rules for true positions, and the rest from Āryabhaṭa:}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{वासिष्ठान्} \SA{विजयनन्दिकृतपादान्} (\emph{the Vāsiṣṭha ... the pādas made by Vijayanandin})}{pāda (literally ``foot/step/quarter'') denotes Vijayanandin's tabular handbook rules, punned on in 11.57--58. The 1902 print (p. 173, read from the page image) instead reads ablatives vāsiṣṭhād vijayanandikṛtapādāt (``from the Vāsiṣṭha and from the pāda-handbook made by Vijayanandin''), attributing the mean star-planets and yuga-years/revolutions to those two sources rather than Lāṭa; our text follows the 1497 MS and 1966 accusatives.}
\NotesEnd
\VerseBi{11.50}{\SA{श्रीषेणेन} \SA{गृहीत्वा} \SA{रत्नोच्चयरोमकः} \SA{कृतः} \SA{कन्था} \SA{।}\\
\SA{एतान्येव} \SA{गृहीत्वा} \SA{वासिष्ठो} \SA{विष्णुचन्द्रेण} \mbox{\SA{॥}~\SA{५०}~\SA{॥}}}{Śrīṣeṇa took all these and turned the Romaka, a heap of jewels, into a patchwork rag. Viṣṇucandra took these very same things and did the same to the Vāsiṣṭha.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{रत्नोच्चयरोमकः} (\emph{the Romaka, a heap of jewels})}{Restored from the 1497 MS and 1966 edition (ratnoccaya, ``a heap of jewels''), sharpening the contrast with kanthā (``patchwork rag''). The 1902 print misread tno as kṣo, printing rakṣoccaya, which Dvivedin had to gloss as ``a heap of ashes'' and which spoiled Brahmagupta's praise of the original Romaka.}
\NoteItem{Sea}{TERM}{\SA{कन्था} (\emph{patchwork rag})}{kanthā is a patched cloak or rag quilt stitched together from mismatched scraps.}
\NotesEnd
\VerseBi{11.51}{\SA{अनयोर्न} \SA{कदाचिदपि} \SA{ग्रहणादिषु} \SA{भवति} \SA{दृष्टिगणितैक्यम्} \SA{।}\\
\SA{यद्भवति} \SA{तद्घुणाक्षरमतोऽस्फुटाभ्यां} \SA{किमेताभ्याम्} \mbox{\SA{॥}~\SA{५१}~\SA{॥}}}{In these two treatises, observation and calculation never agree in eclipses and the rest. Any agreement that happens is like letters chewed by a woodworm. So what use are these two inexact treatises?}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{घुणाक्षरम्} (\emph{letters chewed by a woodworm})}{ghuṇākṣara (``woodworm-letter''), the standard Sanskrit proverb for pure chance coincidence, like a woodworm's tunnel happening to resemble a written letter.}
\NotesEnd
\VerseBi{11.52}{\SA{नीचोच्चवृत्तमध्यस्य} \SA{गोलवाह्येन} \SA{नाम} \SA{कृतमुच्चम्} \SA{।}\\
\SA{तत्स्थो} \SA{न} \SA{भवत्युच्चो} \SA{यतस्ततो} \SA{वेत्ति} \SA{नोच्चमपि} \mbox{\SA{॥}~\SA{५२}~\SA{॥}}}{Someone ignorant of the sphere gave the center of the epicycle the name ``apogee.'' Because a planet standing there is not at its highest, he does not even know what the apogee is.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{गोलवाह्येन} (\emph{Someone ignorant of the sphere})}{golabāhya (printed with v for b), literally ``outside the sphere,'' contrasting with golajña (``who knows the sphere'') in 11.62; ucca (``apogee'') literally means ``high,'' the highest point of the epicycle, not its center.}
\NotesEnd
\VerseBi{11.53}{\SA{अन्या} \SA{विक्षेपकला} \SA{मन्दान्यत्वात्} \SA{फलाधिकाः} \SA{स्पष्टाः} \SA{।}\\
\SA{यस्मान्महायुगादौ} \SA{न} \SA{राहुमन्दाः} \SA{स्फुटास्तस्मात्} \mbox{\SA{॥}~\SA{५३}~\SA{॥}}}{At the beginning of the mahāyuga, the minutes of latitude are different, and because the slow apogees are different, the true planets are increased by the corrections. Because of that, the nodes and slow apogees are not exact.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{राहुमन्दाः} (\emph{the nodes and slow apogees})}{rāhu here stands collectively for the planetary and lunar nodes paired with mandāḥ (slow apogees).}
\NoteItem{Ink}{MATH}{\SA{अन्या} \SA{विक्षेपकला} \SA{मन्दान्यत्वात्} \SA{फलाधिकाः} \SA{स्पष्टाः} (\emph{the minutes of latitude are different, and because the slow apogees are different, the true planets are increased by the corrections})}{Brahmagupta holds that at the true epoch (start of a kalpa) all planets, nodes, and slow apogees stand at 0° Aries with zero latitude and zero equation; in mahāyuga treatises, nonzero nodes and slow apogees at the start of a mahāyuga produce nonzero latitudes and slow equations.}
\NotesEnd
\VerseBi{11.54}{\SA{परमाल्पा} \SA{मिथुनान्ते} \SA{द्युरात्रिनाड्योऽर्कगतिवशादृतवः} \SA{।}\\
\SA{नायनयुगमयनवशात्} \SA{स्थिरमयनद्वितयमपि} \SA{तस्मात्} \mbox{\SA{॥}~\SA{५४}~\SA{॥}}}{At the end of Gemini, the nāḍikās of day and night are longest and shortest, and the seasons follow the Sun's motion. There is no yuga of the solstices driven by the solstices, so both solstices are fixed too.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{नायनयुगमयनवशात्} \SA{स्थिरमयनद्वितयमपि} (\emph{There is no yuga of the solstices driven by the solstices, so both solstices are fixed too})}{Brahmagupta's own view rejecting precession/trepidation of the solstices (Viṣṇucandra's ayanayuga of 189,411 revolutions in a kalpa) and holding that the solstices stay fixed at the end of Gemini and Sagittarius; on 1902 print p. 177 (read from the page image), Pṛthūdaka calls this a false criticism, noting that even in his own day the longest day and shortest night no longer fell at the end of Gemini.}
\NotesEnd
\VerseBi{11.55}{\SA{तद्युगवधो} \SA{महायुगमुक्तं} \SA{श्रीषेणविष्णुचन्द्राद्यैः} \SA{।}\\
\SA{तत्} \SA{स्थूलं} \SA{दृग्लिप्ताः} \SA{महायुगादौ} \SA{ग्रहेषु} \SA{यतः} \mbox{\SA{॥}~\SA{५५}~\SA{॥}}}{Śrīṣeṇa, Viṣṇucandra, and the rest called the product of those yugas a mahāyuga. That is rough, because at the beginning of the mahāyuga there are visible minutes on the planets.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{दृग्लिप्ताः} (\emph{visible minutes})}{Literally ``minutes seen by the eye'' (plural, ruling out bhūtasaṃkhyā dṛk = 2), meaning noticeable nonzero arc-minutes of offset on the planets at the beginning of a mahāyuga.}
\NotesEnd
\VerseBi{11.56}{\SA{कदिनादौ} \SA{स्मृतिषूक्तं} \SA{ग्रहभोत्पत्तिर्दिनक्षये} \SA{प्रलयः} \SA{।}\\
\SA{तान्यतिवहूनि} \SA{यस्मात्} \SA{महायुगेऽतोऽप्रसिद्धमिदम्} \mbox{\SA{॥}~\SA{५६}~\SA{॥}}}{In the remembered teachings it is stated that the planets and stars come into being at the beginning of a day of Brahmā, and dissolution comes at the end of the day. Because there are very many of those days in a mahāyuga, this mahāyuga is not established.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{कदिनादौ} (\emph{at the beginning of a day of Brahmā})}{ka is a name of Brahmā (compare brahmadinādau in 1.26a); one day of Brahmā equals one kalpa.}
\NoteItem{Sea}{TERM}{\SA{स्मृतिषूक्तम्} (\emph{In the remembered teachings it is stated})}{smṛti: the remembered traditional teachings (such as Manusmṛti 1.72); pralaya is cosmic dissolution at the end of Brahmā's day.}
\NoteItem{Ink}{MATH}{\SA{तान्यतिवहूनि} \SA{यस्मात्} \SA{महायुगे} (\emph{Because there are very many of those days in a mahāyuga})}{A mahāyuga built as a product (tadyugavadha in 11.55) involving the solstice-yuga and planetary yugas exceeds a single day of Brahmā (kalpa), so many creations and dissolutions would fall inside one such mahāyuga.}
\NotesEnd
\VerseBi{11.57}{\SA{प्रतिदिवसविसं}\allowbreak{}\SA{वादाद्ग्रहतिथि}\allowbreak{}\SA{करणर्क्षदिव}\allowbreak{}\SA{समासानाम्} \SA{।}\\
\SA{ग्रहणग्रहयोगादिषु} \SA{पादं} \SA{पादेन} \SA{कः} \SA{स्पृशति} \mbox{\SA{॥}~\SA{५७}~\SA{॥}}}{Because the planets, lunar days, half lunar days, asterisms, days, and months disagree every day, who would touch a pāda with his foot in eclipses, planetary conjunctions, and the rest?}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{पादं} \SA{पादेन} \SA{कः} \SA{स्पृशति} (\emph{who would touch a pāda with his foot})}{Contemptuous pun on pāda (``foot,'' and short for the pādakaraṇa handbooks of 11.49 and 11.58) and the traditional prohibition pādaṃ pādena na spṛśet (``do not touch a foot with a foot''); Pṛthūdaka and Dvivedin on 1902 print p. 178 (read from the page image) explain that nobody would touch such handbooks even with a foot. Both the 1497 MS and 1966 print also read divasamānānām (``lengths of day'') for divasamāsānām (``days and months'').}
\NotesEnd
\VerseBi{11.58}{\SA{अङ्कचितिविजयनन्दिप्रद्युम्नादीनि} \SA{पादकरणानि} \SA{।}\\
\SA{यस्मात्} \SA{तस्मात्} \SA{तेषां} \SA{न} \SA{दूषणान्यत्र} \SA{लिखितानि} \mbox{\SA{॥}~\SA{५८}~\SA{॥}}}{Because Aṅkaciti, Vijayanandin, Pradyumna, and the rest are pāda handbooks, their faults are not written here.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अङ्कचिति} ... \SA{पादकरणानि} (\emph{Aṅkaciti ... pāda handbooks})}{aṅkaciti (literally ``stack of numbers'') is a numerical-table handbook; pādakaraṇa denotes a computational handbook built on tabular pādas, which Dvivedin on 1902 print p. 178 (read from the page image) glosses as ``lowest-grade handbook'' (karaṇādhama).}
\NotesEnd
\VerseBi{11.59}{\SA{इति} \SA{बहुधा} \SA{विवदन्ते} \SA{ग्रहार्थिनः} \SA{साग्रहा} \SA{इव} \SA{प्रसभम्} \SA{।}\\
\SA{ब्राह्मस्फुटसिद्धान्ते} \SA{रवीन्दुभूयोगमज्ञात्वा} \mbox{\SA{॥}~\SA{५९}~\SA{॥}}}{In this way, those who seek the planets quarrel fiercely in many ways, as if possessed by obstinacy, without knowing the alignment of the Sun, Moon, and Earth in the Brāhmasphuṭasiddhānta.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ग्रहार्थिनः} \SA{साग्रहा} \SA{इव} (\emph{those who seek the planets ... as if possessed by obstinacy})}{Wordplay between grahārthinaḥ (``seekers of planets'') and sāgrahāḥ (``obstinate,'' also echoing sagraha, ``seized or possessed''); ravīndubhūyoga is literally ``the joining/alignment of Sun, Moon, and Earth'' (Dvivedin on 1902 print p. 179, read from the page image, takes it as a dvandva: Sun, Moon, Earth, and planetary conjunctions).}
\NotesEnd
\VerseBi{11.60}{\SA{तन्त्रभ्रंशे} \SA{प्रतिदिनमेवं} \SA{विज्ञाय} \SA{धीमता} \SA{यत्नः} \SA{।}\\
\SA{कार्यस्तस्मिन्} \SA{यस्मिन्} \SA{दृग्गणितैक्यं} \SA{सदा} \SA{भवति} \mbox{\SA{॥}~\SA{६०}~\SA{॥}}}{When treatises break down like this every day, a wise person should recognize it and put effort into the one where observation and calculation always agree.}
\VerseBi{11.61}{\SA{चन्द्ररविग्रहणेन्दुच्छायादिषु} \SA{सर्वदा} \SA{यतो} \SA{ब्राह्मे} \SA{।}\\
\SA{दृग्गणितैक्यं} \SA{भवति} \SA{स्फुटसिद्धान्तस्ततो} \SA{ब्राह्मः} \mbox{\SA{॥}~\SA{६१}~\SA{॥}}}{Because observation and calculation always agree in the Brāhma for lunar and solar eclipses, the Moon's shadow, and the rest, the Brāhma is the exact siddhānta.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ब्राह्मे} ... \SA{ब्राह्मः} (\emph{the Brāhma})}{brāhma (``pertaining to Brahmā''): the siddhānta revealed by Brahmā, whence the title Brāhmasphuṭasiddhānta.}
\NotesEnd
\VerseBi{11.62}{\SA{गोलज्ञो} \SA{जानात्येषां} \SA{सर्वो} \SA{दूषणानि} \SA{कथितानि} \SA{।}\\
\SA{आर्यभटाद्युक्तानां} \SA{तन्त्राणां} \SA{दूषणाध्याये} \mbox{\SA{॥}~\SA{६२}~\SA{॥}}}{Everyone who knows the sphere knows the faults of these treatises taught by Āryabhaṭa and the rest, stated in the chapter on faults.}
\VerseBi{11.63}{\SA{इति} \SA{कथिततन्त्रगणकान्} \SA{पठितैरपि} \SA{दूषणैः} \SA{करोत्यज्ञान्} \SA{।}\\
\SA{तन्त्रपरीक्षार्याणां} \SA{त्रिषष्टिरेकादशोऽध्यायः} \mbox{\SA{॥}~\SA{६३}~\SA{॥}}}{In this way, even when its faults are merely recited, this eleventh chapter, the Examination of Treatises of 63 āryā verses, exposes the mathematicians of the treatises mentioned as ignorant.}
\BGChapter{12}{CHAPTER 12}{\SA{गणित}}{Gaṇita}{Mathematics}{Arithmetic operations, fractions, rules of three and proportion, mixtures, series, triangles and cyclic quadrilaterals, excavations, brickwork, sawing timber, grain mounds, and gnomon shadows.}{Ch. 12 · Mathematics}
\VerseBi{12.1}{\SA{परिकर्मविंशतिं} \SA{यः} \SA{सङ्कलिताद्यां} \SA{पृथग्विजानाति} \SA{।}\\
\SA{अष्टौ} \SA{च} \SA{व्यवहारान्} \SA{छायान्तान्} \SA{भवति} \SA{गणकः} \SA{सः} \mbox{\SA{॥}~\SA{१}~\SA{॥}}}{Whoever knows each of the twenty operations, starting with addition, and the eight procedures, ending with shadows, is a mathematician.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{परिकर्मविंशतिं} ... \SA{अष्टौ} \SA{च} \SA{व्यवहारान्} (\emph{twenty operations ... eight procedures})}{the 20 operations are the 8 basic arithmetic operations, 5 fraction classes, rule of 3, inverse rule of 3, rules of 5, 7, 9, 11, and barter; the 8 procedures are mixture, series, plane figures, excavations, stacks, saw, mounds of grain, and shadows}
\NotesEnd
\VerseBi{12.2}{\SA{विपरीतच्छेदगुणा} \SA{राश्योश्छेदांशकाः} \SA{समच्छेदाः} \SA{।}\\
\SA{सङ्कलितेंऽशा} \SA{योज्या} \SA{व्यवकलितेंऽशान्तरं} \SA{कार्यम्} \mbox{\SA{॥}~\SA{२}~\SA{॥}}}{Multiply the denominator and numerator of each of two quantities by the other's denominator so that their denominators become equal. In addition, add the numerators. In subtraction, take the difference of the numerators.}
\VerseBi{12.3}{\SA{रूपाणि} \SA{च्छेदगुणान्यंशयुतानि} \SA{द्वयोर्वहूनां} \SA{वा} \SA{।}\\
\SA{प्रत्युत्पन्नो} \SA{भवति} \SA{च्छेदवधेनोद्धृतोंऽशवधः} \mbox{\SA{॥}~\SA{३}~\SA{॥}}}{For two or more quantities, multiply the units by the denominator and add the numerator. The product is the product of the numerators divided by the product of the denominators.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{रूपाणि} (\emph{the units})}{rūpa, literally unit or absolute number, here the whole-number part of a mixed fraction}
\NotesEnd
\VerseBi{12.4}{\SA{परिवर्त्त्य} \SA{भागहारच्छेदांशौ} \SA{छेदसङ्गुणच्छेदः} \SA{।}\\
\SA{अंशोंऽशगुणो} \SA{भाज्यस्य} \SA{भागहारः} \SA{सवर्णितयोः} \mbox{\SA{॥}~\SA{४}~\SA{॥}}}{Once both quantities are reduced to single fractions, swap the denominator and numerator of the divisor. Multiply the dividend's denominator by the new denominator, and multiply the dividend's numerator by the new numerator. That gives the division.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{सवर्णितयोः} (\emph{reduced to single fractions})}{savarṇita, literally made uniform, meaning mixed numbers converted into single improper fractions with one numerator and one denominator}
\NotesEnd
\VerseBi{12.5}{\SA{संवर्णितांशवर्गश्छेदकृतिविभाजितो} \SA{भवति} \SA{वर्गः} \SA{।}\\
\SA{संवर्णितांशमूलं} \SA{छेदपदेनोद्धृतं} \SA{मूलम्} \mbox{\SA{॥}~\SA{५}~\SA{॥}}}{Reduce a quantity to a single fraction. Divide the square of its numerator by the square of its denominator to get the square. Divide the square root of its numerator by the square root of its denominator to get the square root.}
\VerseBi{12.6}{\SA{स्थाप्योऽन्त्यघनोऽन्त्यकृति}- \SA{स्त्रिगुणोत्तरसङ्गुणा} \SA{च} \SA{तत्प्रथमात्} \SA{।}\\
\SA{उत्तरकृतिरन्त्यगुणा} \SA{त्रिगुणा} \SA{चोत्तरघनश्च} \SA{घनः} \mbox{\SA{॥}~\SA{६}~\SA{॥}}}{Set down the cube of the last digit. Starting one place after it, set down the square of the last digit multiplied by three times the next digit. Then set down the square of the next digit multiplied by the last digit and by three, and finally the cube of the next digit. Together they give the cube.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अन्त्य} ... \SA{उत्तर} (\emph{last digit ... next digit})}{decimal places are counted right to left, so antya (last) is the leftmost digit or leading part already cubed, and uttara (next) is the digit to its right}
\NoteItem{Ink}{MATH}{\SA{तत्प्रथमात्} (\emph{Starting one place after it})}{each of the four terms a\textasciicircum{}3, 3a\textasciicircum{}2b, 3ab\textasciicircum{}2, b\textasciicircum{}3 is placed one decimal place further to the right and summed to give (10a+b)\textasciicircum{}3; for numbers of more than two digits, the process repeats taking the digits processed so far as the new last part}
\NotesEnd
\VerseBi{12.7}{\SA{छेदो} \SA{घनाद्द्वितीयाद्घन}\allowbreak{}\SA{मूलकृतिस्त्रिस}\allowbreak{}\SA{ङ्गुणाप्तकृतिः} \SA{।}\\
\SA{शोध्या} \SA{त्रिपूर्वगुणिता} \SA{प्रथमाद्घनतो} \SA{घनो} \SA{मूलम्} \mbox{\SA{॥}~\SA{७}~\SA{॥}}}{Three times the square of the cube root is the divisor for the second non-cubic place. Multiply the square of the quotient by three times the previous root, and subtract it from the first non-cubic place. Subtract the cube of the quotient from the cubic place. This gives the cube root.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{घनाद्द्वितीयात्} ... \SA{प्रथमात्} ... \SA{घनतः} (\emph{second non-cubic place ... first non-cubic place ... cubic place})}{Pṛthūdaka (read from the page image of 1902 print p. 184) parses chedo ghanād dvitīyāt as chedo 'ghanād dvitīyāt (second non-cubic place) and prathamāt as first non-cubic place; digits are marked in groups of three from right to left (cubic, first non-cubic, second non-cubic), an unstated opening step subtracts the largest cube from the leftmost cubic group to start the root, and the loop then repeats across each triple}
\NotesEnd
\VerseBi{12.8}{\SA{सदृशच्छेदांशयुतिश्छेदविभक्ता} \SA{फलं} \SA{प्रथमजातौ} \SA{।}\\
\SA{अंशैरंशा} \SA{गुणिताश्छेदैश्छेदा} \SA{द्वितीयायाम्} \mbox{\SA{॥}~\SA{८}~\SA{॥}}}{In the first class, add the numerators of fractions with equal denominators and divide by the denominator to get the result. In the second class, multiply the numerators by the numerators and the denominators by the denominators.}
\VerseBi{12.9}{\SA{ऊर्ध्वांशाश्छेदगुणास्तृतीयजातौ} \SA{द्वयोः} \SA{प्रथमपरयोः} \SA{।}\\
\SA{छेदैश्छेदा} \SA{गुणिताः} \SA{स्वांशयुतोनैरुपरिगांशाः} \mbox{\SA{॥}~\SA{९}~\SA{॥}}}{In the third class, multiply the upper numerators by the denominator. In the next two classes, multiply the denominators by the denominators. Then multiply the upper numerators by the denominators increased by their own numerators in the first of the two, and decreased by their own numerators in the second.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{तृतीयजातौ} \SA{द्वयोः} \SA{प्रथमपरयोः} (\emph{In the third class ... In the next two classes})}{completes the five classes of fractions: (1) simple fractions a/d + b/d, (2) fraction of a fraction (a/b)(c/d), (3) division by a fraction a/(b/c) = ac/b (bhāgabhāga, confirmed by Pṛthūdaka and Dvivedin with the cistern example 1 + 2 + 4 + 5 = 12, read from the page image of 1902 print pp. 187-188), (4) fraction increased by a fraction of itself a/b + (c/d)(a/b) = a(d+c)/bd, and (5) fraction decreased by a fraction of itself a/b - (c/d)(a/b) = a(d-c)/bd}
\NotesEnd
\VerseBi{12.10}{\SA{त्रैराशिके} \SA{प्रमाणं} \SA{फलमिच्छाद्यन्तयोः} \SA{सदृशराशी} \SA{।}\\
\SA{इच्छा} \SA{फलेन} \SA{गुणिता} \SA{प्रमाणभक्ता} \SA{फलं} \SA{भवति} \mbox{\SA{॥}~\SA{१०}~\SA{॥}}}{In the rule of three, the measure, the fruit, and the wish stand in order, with the two like quantities at the beginning and the end. Multiply the wish by the fruit and divide by the measure to get the result.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{प्रमाणं} \SA{फलमिच्छा} (\emph{the measure, the fruit, and the wish})}{pramāṇa (known base quantity), phala (its yield or value), and icchā (the desired quantity whose yield is sought)}
\NotesEnd
\VerseBi{12.11}{\SA{व्यस्तत्रैराशिकफलमिच्छाभक्तः} \SA{प्रमाणफलघातः} \SA{।}\\
\SA{त्रैराशिकादिषु} \SA{फलं} \SA{विषमेष्वेकादशान्तेषु} \mbox{\SA{॥}~\SA{११}~\SA{॥}}}{In the inverse rule of three, multiply the measure by the fruit and divide by the wish to get the result. For the odd rules, starting from the rule of three and ending with the rule of eleven, find the result as follows.}
\VerseBi{12.12}{\SA{फलसङ्क्रमणमुभयतो} \SA{बहुराशिवधोऽल्पवधहृतो} \SA{ज्ञेयम्} \SA{।}\\
\SA{सकलेष्वेवं} \SA{भिन्नेषूभयतश्छेदसङ्क्रमणम्} \mbox{\SA{॥}~\SA{१२}~\SA{॥}}}{Transfer the fruits between the two sides. Divide the product of the side with more quantities by the product of the side with fewer quantities to get the result. This is for whole numbers. For fractions, transfer the denominators between the two sides as well.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{बहुराशिवधोऽल्पवधहृतः} ... \SA{छेदसङ्क्रमणम्} (\emph{the product of the side with more quantities by the product of the side with fewer quantities ... transfer the denominators between the two sides})}{terms are arranged in two columns (measure side and wish side); after moving fruits across, the side with more terms is divided by the side with fewer, and when denominators are also transferred across, more and fewer still refer to the original columns before denominator transfer}
\NotesEnd
\VerseBi{12.13}{\SA{प्राग्मूल्यव्यत्यासौ} \SA{भाण्डप्रतिभाण्डकेऽन्यदुक्तसमम्} \SA{।}\\
\SA{परिकर्माण्यष्टानां} \SA{व्यवहाराणामभिहितानि} \mbox{\SA{॥}~\SA{१३}~\SA{॥}}}{In barter, first swap the prices, and do everything else just as already stated. The operations for the eight procedures have now been stated.}
\VerseBi{12.14}{\SA{कालगुणितं} \SA{प्रमाणं} \SA{फलभक्तं} \SA{व्येकगुणहतं} \SA{कालः} \SA{।}\\
\SA{स्वफलयुतरूपभक्तं} \SA{मूलफलैक्यं} \SA{भवति} \SA{मूलम्} \mbox{\SA{॥}~\SA{१४}~\SA{॥}}}{Multiply the measure by the time, divide by the fruit, and multiply by the multiple minus 1 to get the time. Divide the sum of the principal and the fruit by a unit plus its own fruit to get the principal.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{मूलम्} (\emph{principal})}{mūla here means capital or principal rather than square root, and guṇa means the desired multiple of the principal}
\NoteItem{Ink}{MATH}{\SA{कालगुणितं} \SA{प्रमाणं} ... \SA{मूलफलैक्यम्} (\emph{Multiply the measure by the time ... Divide the sum of the principal and the fruit})}{gives T = (P*t/I)*(k-1) for the time to grow to k times the principal, and P = A/(1+r) where r is the interest earned by 1 unit over the given time}
\NotesEnd
\VerseBi{12.15}{\SA{कालप्रमाणघातः} \SA{परकालहृतो} \SA{द्विधाऽऽद्यमिश्रवधात्} \SA{।}\\
\SA{अन्यार्धकृतियुतात्} \SA{पदमन्यार्धोनं} \SA{प्रमाणफलम्} \mbox{\SA{॥}~\SA{१५}~\SA{॥}}}{Multiply the time by the measure, divide by the other time, and set the result down in two places. Multiply the first by the mixture, add the square of half the other, and take the square root. Subtract half the other, and you get the fruit of the measure.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{कालप्रमाणघातः} ... \SA{प्रमाणफलम्} (\emph{Multiply the time by the measure ... the fruit of the measure})}{solves the quadratic interest problem x + (t2/(P*t1))*x\textasciicircum{}2 = M for the unknown interest x earned by principal P in time t1, when x is reloaned for time t2 at the same rate and the total M is known; setting Q = P*t1/t2 gives x = sqrt(Q*M + (Q/2)\textasciicircum{}2) - Q/2}
\NotesEnd
\VerseBi{12.16}{\SA{प्रक्षेपयोगहृतया} \SA{लब्ध्या} \SA{प्रक्षेपका} \SA{गुणा} \SA{लाभाः} \SA{।}\\
\SA{ऊनाधिकोत्तरास्तद्युतोनया} \SA{स्वफलमूनयुतम्} \mbox{\SA{॥}~\SA{१६}~\SA{॥}}}{Divide the total gain by the sum of the investments, and multiply each investment by that quotient to get the profits. When the profits are diminished or increased by given differences, increase the total gain by them in the first case or decrease it by them in the second, and compute each result as before. Then decrease each result by its own difference in the first case, or increase it by its own difference in the second.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{ऊनाधिकोत्तरास्तद्युतोनया} \SA{स्वफलमूनयुतम्} (\emph{When the profits are diminished or increased by given differences})}{for shares l\_i = k*c\_i - d\_i (or + d\_i) summing to total gain L, the formula gives l\_i = c\_i*(L + sum d\_j)/(sum c\_j) - d\_i (or with signs reversed for the second case)}
\NotesEnd
\VerseBi{12.17}{\SA{पदमेकहीनमुत्तरगुणितं} \SA{संयुक्तमादिनाऽन्त्यधनम्} \SA{।}\\
\SA{आदियुतान्त्यधनार्धं} \SA{मध्यधनं} \SA{पदगुणं} \SA{गणितम्} \mbox{\SA{॥}~\SA{१७}~\SA{॥}}}{Subtract 1 from the number of terms, multiply by the common difference, and add the first term to get the last term. Half the sum of the first term and the last term is the mean term. Multiply that by the number of terms to get the sum.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अन्त्यधनम्} ... \SA{मध्यधनम्} (\emph{last term ... mean term})}{literally last wealth and middle wealth (dhana), reflecting series problems framed as amounts of money}
\NotesEnd
\VerseBi{12.18}{\SA{उत्तरहीनद्विगुणादिशेषवर्गं} \SA{धनोत्तराष्टवधे} \SA{।}\\
\SA{प्रक्षिप्य} \SA{पदं} \SA{शेषोनं} \SA{द्विगुणोत्तरहृतं} \SA{गच्छः} \mbox{\SA{॥}~\SA{१८}~\SA{॥}}}{Subtract the common difference from twice the first term, square the remainder, and add it to eight times the product of the sum and the common difference. Take the square root, subtract that same remainder, and divide by twice the common difference to get the number of terms.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{उत्तरहीनद्विगुणादिशेषवर्गं} ... \SA{गच्छः} (\emph{Subtract the common difference from twice the first term ... the number of terms})}{positive root of the quadratic d*n\textasciicircum{}2 + (2a-d)*n - 2S = 0, giving n = (sqrt(8*d*S + (2a-d)\textasciicircum{}2) - (2a-d))/(2d)}
\NotesEnd
\VerseBi{12.19}{\SA{एकोत्तरमेकाद्यं} \SA{यदीष्टगच्छस्य} \SA{भवति} \SA{सङ्कलितम्} \SA{।}\\
\SA{तद्द्वियुतगच्छगुणितं} \SA{त्रिहृतं} \SA{सङ्कलितसङ्कलितम्} \mbox{\SA{॥}~\SA{१९}~\SA{॥}}}{Take the sum of a chosen number of terms starting from 1 with common difference 1. Multiply that sum by the number of terms plus 2, and divide by 3 to get the sum of the sums.}
\VerseBi{12.20}{\SA{द्विगुणपदसैकगुणितं} \SA{तत्} \SA{त्रिहृतं} \SA{भवति} \SA{वर्गसङ्कलितम्} \SA{।}\\
\SA{घनसङ्कलितं} \SA{तत्कृतिरेषां} \SA{समगोलकैश्चितयः} \mbox{\SA{॥}~\SA{२०}~\SA{॥}}}{Multiply that same sum by twice the number of terms plus 1, and divide by 3 to get the sum of the squares. The square of that sum is the sum of the cubes. These give the stacks made of equal balls.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{समगोलकैश्चितयः} (\emph{stacks made of equal balls})}{samagolaka, equal spheres or pellets stacked in triangular pyramidal, square pyramidal, or cubic piles}
\NotesEnd
\VerseBi{12.21}{\SA{स्थूलफलं} \SA{त्रिचतुर्भुजबाहुप्रतिबाहुयोगदलघातः} \SA{।}\\
\SA{भुजयोगार्धचतुष्टयभुजोनघातात्} \SA{पदं} \SA{सूक्ष्मम्} \mbox{\SA{॥}~\SA{२१}~\SA{॥}}}{For a triangle or a quadrilateral, the rough area is the product of half the sums of the opposite sides. Set down half the sum of the sides in four places, subtract each side from one of them, multiply the four together, and take the square root to get the exact area.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{भुजयोगार्धचतुष्टयभुजोनघातात्} \SA{पदं} \SA{सूक्ष्मम्} (\emph{Set down half the sum of the sides in four places ... exact area})}{Brahmagupta's formula sqrt((s-a)(s-b)(s-c)(s-d)) holds only for a cyclic quadrilateral, a condition he leaves unstated; for a triangle the fourth side is 0, giving Heron's formula sqrt(s(s-a)(s-b)(s-c)) and rough area (a+c)/2 * b/2}
\NotesEnd
\VerseBi{12.22}{\SA{भुजकृत्यन्तरभूहृतहीनयुता} \SA{भूर्द्विभाजिताऽऽबाधे} \SA{।}\\
\SA{स्वाबाधावर्गोनात्} \SA{भुजवर्गान्मूलमवलम्बः} \mbox{\SA{॥}~\SA{२२}~\SA{॥}}}{Divide the difference of the squares of the two sides by the base. Subtract this from the base and add it to the base, and halve both results to get the two base-segments. Subtract the square of a base-segment from the square of its own side, and take the square root to get the perpendicular.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{आबाधे} (\emph{two base-segments})}{ābādhā, the two segments of the base cut by the foot of the perpendicular from the opposite vertex}
\NoteItem{Ink}{MATH}{\SA{भुजकृत्यन्तरभूहृतहीनयुता} \SA{भूर्द्विभाजिताऽऽबाधे} (\emph{Divide the difference of the squares of the two sides by the base ... two base-segments})}{gives the two projections p, q = (b +/- (a\textasciicircum{}2-c\textasciicircum{}2)/b)/2 and altitude h = sqrt(a\textasciicircum{}2 - p\textasciicircum{}2) of a triangle; if a base angle is obtuse, the foot falls outside the base and one segment is negative}
\NotesEnd
\VerseBi{12.23}{\SA{अविषमचतुरस्रभुजप्रतिभुजवधयोर्युतेः} \SA{पदं} \SA{कर्णः} \SA{।}\\
\SA{कर्णकृतिर्भूमुखयुतिदलवर्गोना} \SA{पदं} \SA{लम्बः} \mbox{\SA{॥}~\SA{२३}~\SA{॥}}}{For a quadrilateral that is not uneven, add the two products of opposite sides and take the square root to get the diagonal. Subtract the square of half the sum of the base and the top from the square of the diagonal, and take the square root to get the perpendicular.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{भू} ... \SA{मुख} (\emph{base ... top})}{bhū (earth/base) and mukha (face/mouth, the top side opposite the base)}
\NoteItem{Ink}{MATH}{\SA{अविषमचतुरस्र} ... \SA{कर्णः} ... \SA{लम्बः} (\emph{a quadrilateral that is not uneven ... diagonal ... perpendicular})}{assumes a cyclic quadrilateral with equal diagonals (a square, rectangle, or isosceles trapezoid with parallel base and top), where Ptolemy's theorem gives e = sqrt(ac + bd) and the horizontal span of the diagonal is (a+c)/2}
\NotesEnd
\VerseBi{12.24}{\SA{कर्णकृतेः} \SA{कोटिकृतिं} \SA{विशोध्य} \SA{मूलं} \SA{भुजो} \SA{भुजस्य} \SA{कृतिम्} \SA{।}\\
\SA{प्रोह्य} \SA{पदं} \SA{कोटिः} \SA{कोटिवाहुकृतियुतिपदं} \SA{कर्णः} \mbox{\SA{॥}~\SA{२४}~\SA{॥}}}{Subtract the square of the upright from the square of the hypotenuse, and take the square root to get the base. Subtract the square of the base from the square of the hypotenuse, and take the square root to get the upright. Take the square root of the sum of the squares of the upright and the base to get the hypotenuse.}
\VerseBi{12.25}{\SA{कर्णयुतावूर्ध्वाधरखण्डे} \SA{कर्णावलम्बयोगे} \SA{वा} \SA{।}\\
\SA{स्वावाधे} \SA{स्वयुतिहृते} \SA{द्विधा} \SA{पृथक्} \SA{कर्णलम्बगुणे} \mbox{\SA{॥}~\SA{२५}~\SA{॥}}}{To find the upper and lower segments at the intersection of the diagonals, or at the intersection of a diagonal and a perpendicular, divide their own two base-segments by their sum. Set those two quotients down in two places, and multiply them separately by the diagonal and by the perpendicular.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{स्वावाधे} \SA{स्वयुतिहृते} ... \SA{कर्णलम्बगुणे} (\emph{divide their own two base-segments by their sum ... diagonal and by the perpendicular})}{assumes a trapezoid with parallel base a and top c (verified against Dvivedin's diagram, read from the page image of 1902 print p. 197); at the diagonal intersection the two base-segments on the diagonal's projection stand in the ratio a:c (giving a/(a+c) and c/(a+c) of the diagonal and altitude), and at the diagonal-perpendicular intersection they are the flank's base-segment p and the top c (sum p+c, the diagonal's projection on the base)}
\NotesEnd
\VerseBi{12.26}{\SA{अविषमपार्श्वभुजगुणः} \SA{कर्णो} \SA{द्विगुणावलम्बकविभक्तः} \SA{।}\\
\SA{हृदयं} \SA{विषमस्य} \SA{भुजप्रतिभुजकृतियोगमूलार्धम्} \mbox{\SA{॥}~\SA{२६}~\SA{॥}}}{For a quadrilateral that is not uneven, multiply the diagonal by a flank side and divide by twice the perpendicular to get the heart. For an uneven quadrilateral, half the square root of the sum of the squares of two opposite sides is the heart.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{हृदयम्} (\emph{heart})}{hṛdaya, the radius of the circumcircle, expanded in 12.27 as hṛdayarajju (heart-rope)}
\NoteItem{Ink}{MATH}{\SA{अविषमपार्श्वभुजगुणः} ... \SA{विषमस्य} \SA{भुजप्रतिभुजकृतियोगमूलार्धम्} (\emph{For a quadrilateral that is not uneven ... For an uneven quadrilateral})}{first rule R = b*e/(2h) assumes a cyclic quadrilateral with equal diagonals (square, rectangle, or isosceles trapezoid); second rule R = sqrt(a\textasciicircum{}2+c\textasciicircum{}2)/2 holds only for a cyclic quadrilateral whose diagonals are perpendicular (orthodiagonal, equivalently opposite sides subtending arcs summing to a semicircle as Dvivedin notes, read from the page image of 1902 print p. 198), a condition left unstated}
\NotesEnd
\VerseBi{12.27}{\SA{त्रिभुजस्य} \SA{वधो} \SA{भुजयोर्द्विगुणितलम्बोद्धृतो} \SA{हृदयरज्जुः} \SA{।}\\
\SA{सा} \SA{द्विगुणा} \SA{त्रिचतुर्भुजकोण}\allowbreak{}\SA{स्पृग्वृत्तविष्कम्भः} \mbox{\SA{॥}~\SA{२७}~\SA{॥}}}{For a triangle, divide the product of the two sides by twice the perpendicular to get the heart-rope. Twice that is the diameter of the circle that touches the corners of a triangle or a quadrilateral.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{हृदयरज्जुः} (\emph{heart-rope})}{hṛdayarajju, radius of the circumcircle; the rope is that of the altar builders, who laid out their geometric figures with a stretched cord}
\NoteItem{Ink}{MATH}{\SA{त्रिचतुर्भुजकोण}\allowbreak{}\SA{स्पृग्वृत्तविष्कम्भः} (\emph{diameter of the circle that touches the corners of a triangle or a quadrilateral})}{every triangle has a circumcircle, whereas a quadrilateral has one only if it is cyclic; the perpendicular in R = ab/(2h) must be the altitude to the third side between the two chosen sides}
\NotesEnd
\VerseBi{12.28}{\SA{कर्णाश्रितभुजघा}\allowbreak{}\SA{तैक्यमुभयथाऽ}\allowbreak{}\SA{न्योऽन्यभाजितं} \SA{गुणयेत्} \SA{।}\\
\SA{योगेन} \SA{भुजप्रतिभुजवधयोः} \SA{कर्णौ} \SA{पदे} \SA{विषमे} \mbox{\SA{॥}~\SA{२८}~\SA{॥}}}{Take the sum of the products of the pairs of sides meeting at the ends of each diagonal, both ways. Divide each sum by the other, and multiply each quotient by the sum of the products of opposite sides. Take the square root of each to get the two diagonals in an uneven quadrilateral.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{कर्णाश्रितभुजघातैक्यम्} ... \SA{कर्णौ} \SA{पदे} \SA{विषमे} (\emph{sum of the products of the pairs of sides meeting at the ends of each diagonal ... two diagonals in an uneven quadrilateral})}{gives e = sqrt((ad+bc)(ac+bd)/(ab+cd)) and f = sqrt((ab+cd)(ac+bd)/(ad+bc)), where sides (a,d) and (b,c) meet at the ends of diagonal e; holds only for a cyclic quadrilateral, a condition left unstated}
\NotesEnd
\VerseBi{12.29}{\SA{विषमचतुरस्रमध्ये} \SA{विषमत्रिभुजद्वयं} \SA{प्रकल्प्य} \SA{पृथक्} \SA{।}\\
\SA{कर्णद्वयेन} \SA{पूर्ववदाबाधे} \SA{लम्बकौ} \SA{च} \SA{पृथक्} \mbox{\SA{॥}~\SA{२९}~\SA{॥}}}{Inside an uneven quadrilateral, form two uneven triangles separately using the two diagonals. Find their base-segments and their two perpendiculars separately, just as before.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{विषमत्रिभुजद्वयं} \SA{प्रकल्प्य} \SA{पृथक्} (\emph{form two uneven triangles separately})}{each of the two triangles shares the quadrilateral's base and uses one flank and the diagonal to that flank's top corner as its two sides (Dvivedin, read from the page image of 1902 print p. 199), yielding the two perpendiculars from the top corners to the base}
\NotesEnd
\VerseBi{12.30}{\SA{विषमभुजान्तस्त्रिभुजे} \SA{प्रकल्प्य} \SA{कर्णौ} \SA{भुवौ} \SA{तदाबाधे} \SA{।}\\
\SA{पृथगूर्ध्वाधरखण्डे} \SA{कर्णयुतौ} \SA{कर्णयोरधरे} \mbox{\SA{॥}~\SA{३०}~\SA{॥}}}{In the triangles inside an uneven quadrilateral, take the two diagonals as their bases. Their base-segments give separately the upper and lower segments at the intersection of the diagonals. Next, take the two lower segments of the diagonals.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{प्रकल्प्य} \SA{कर्णौ} \SA{भुवौ} \SA{तदाबाधे} (\emph{take the two diagonals as their bases. Their base-segments})}{taking the diagonals as bases of the two lower triangles gives the segments cut by the diagonal intersection only when the two diagonals are perpendicular (an orthodiagonal cyclic quadrilateral), an unstated condition}
\NotesEnd
\VerseBi{12.31}{\SA{त्रिभुजे} \SA{भुजौ} \SA{तु} \SA{भूमिस्तल्लम्बो} \SA{लम्बकाधरं} \SA{खण्डम्} \SA{।}\\
\SA{ऊर्ध्वमवलम्बखण्डं} \SA{लम्बकयोगार्धमधरोनम्} \mbox{\SA{॥}~\SA{३१}~\SA{॥}}}{Make them the two sides of a triangle, with the base of the quadrilateral as its base. Its perpendicular is the lower segment of the perpendicular. Half the sum of the two perpendiculars minus that lower segment is the upper segment of the perpendicular.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{ऊर्ध्वमवलम्बखण्डं} \SA{लम्बकयोगार्धमधरोनम्} (\emph{Half the sum of the two perpendiculars minus that lower segment is the upper segment of the perpendicular})}{uses Brahmagupta's theorem that in a cyclic quadrilateral with perpendicular diagonals, the perpendicular through the diagonal intersection to the base bisects the opposite top side, so the top lies at height (h1+h2)/2 directly above the intersection (Dvivedin notes the equivalent midpoint condition on the base, read from the page image of 1902 print p. 199)}
\NotesEnd
\VerseBi{12.32}{\SA{कर्णावलम्बकयुतौ} \SA{खण्डे} \SA{कर्णावलम्बयोरधरे} \SA{।}\\
\SA{अनुपातेन} \SA{तदूने} \SA{ऊर्ध्वे} \SA{सूच्यां} \SA{सपाटायाम्} \mbox{\SA{॥}~\SA{३२}~\SA{॥}}}{In a needle with its section, find the lower segments of a diagonal and a perpendicular at their intersection by proportion. Subtract them from the full lengths to get the upper segments.}
\NotesBegin
\NoteItem{Ochre}{DOUBT}{\SA{सूच्यां} \SA{सपाटायाम्} (\emph{In a needle with its section})}{Dvivedin (read from the page image of 1902 print p. 200) glosses sapāṭāyām as sapīṭhāyām, noting that Bhāskara's Līlāvatī renamed Pṛthūdaka's pāṭa (section/cut) to pīṭha (seat/base-section of the extended needle triangle), and construes the phrase directly with the diagonal-perpendicular intersection; in Brahmagupta's compressed Sanskrit it remains slightly ambiguous whether sūcyāṃ sapāṭāyām only frames that intersection or also adds the extended needle and its base-sections as a further case solved by proportion}
\NotesEnd
\VerseBi{12.33}{\SA{कृतियुतिरसदृशराश्योर्बाहुर्घातो} \SA{द्विसङ्गुणो} \SA{लम्बः} \SA{।}\\
\SA{कृत्यन्तरमसदृशयोर्द्विगुणं} \SA{द्विसमत्रिभुजभूमिः} \mbox{\SA{॥}~\SA{३३}~\SA{॥}}}{In an isosceles triangle, take two unequal quantities. The sum of their squares is each equal side. Twice their product is the perpendicular. Twice the difference of their squares is the base.}
\VerseBi{12.34}{\SA{इष्टद्वयेन} \SA{भक्तो} \SA{द्विधेष्टवर्गः} \SA{फलेष्टयोगार्धे} \SA{।}\\
\SA{विषमत्रिभुजस्य} \SA{भुजाविष्टोनफलार्धयोगो} \SA{भूः} \mbox{\SA{॥}~\SA{३४}~\SA{॥}}}{Divide the square of a chosen number in two ways by two chosen numbers. Add each quotient to its chosen divisor and halve each sum. Those two halves are the two sides of an uneven triangle. Subtract each chosen divisor from its quotient, halve each remainder, and add the two halves to get the base.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{इष्टद्वयेन} \SA{भक्तो} \SA{द्विधेष्टवर्गः} (\emph{Divide the square of a chosen number in two ways by two chosen numbers})}{Builds a rational triangle by joining two rational right triangles along a shared altitude a (the first chosen number); requires unequal chosen divisors b1, b2 (and b1, b2 < a for positive base segments).}
\NotesEnd
\VerseBi{12.35}{\SA{इष्टस्य} \SA{भुजस्य} \SA{कृतिर्भक्तोनेष्टेन} \SA{तद्दलं} \SA{कोटिः} \SA{।}\\
\SA{आयतचतुरस्रस्य} \SA{क्षेत्रस्येष्टाधिका} \SA{कर्णः} \mbox{\SA{॥}~\SA{३५}~\SA{॥}}}{Take the square of a chosen base, divide it by a chosen number, and subtract that chosen number. Half of the remainder is the upright of a rectangular figure. Add the chosen number to that upright to get the diagonal.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{इष्टस्य} \SA{भुजस्य} \SA{कृतिर्भक्तोनेष्टेन} (\emph{Take the square of a chosen base, divide it by a chosen number, and subtract that chosen number})}{Gives a rational rectangle with base b, upright k = (b\textasciicircum{}2/c - c)/2, and diagonal d = k + c = (b\textasciicircum{}2/c + c)/2; requires c < b for a positive upright.}
\NotesEnd
\VerseBi{12.36}{\SA{आयतकर्णौ} \SA{बाहू} \SA{भुजकृतिरिष्टेन} \SA{भाजितेष्टोना} \SA{।}\\
\SA{द्विहृता} \SA{कोट्यधिका} \SA{भूर्मुखमूना} \SA{द्विसमचतुरस्रे} \mbox{\SA{॥}~\SA{३६}~\SA{॥}}}{In a quadrilateral with two equal sides, the two diagonals of that rectangle are the two flanks. Divide the square of the rectangle's base by a chosen number, subtract that chosen number, and divide by 2. Add the upright to get the base of the quadrilateral, and subtract the upright to get the top.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{द्विहृता} \SA{कोट्यधिका} \SA{भूर्मुखमूना} (\emph{divide by 2. Add the upright to get the base of the quadrilateral, and subtract the upright to get the top})}{Produces a rational isosceles trapezoid with flanks d, altitude b, and diagonals (b\textasciicircum{}2/e + e)/2; requires the new chosen divisor e to be smaller than the chosen divisor c from 12.35 so that x = (b\textasciicircum{}2/e - e)/2 > k and the top x - k is positive.}
\NotesEnd
\VerseBi{12.37}{\SA{कर्णकृतिस्त्रिसम}\allowbreak{}\SA{भुजास्त्रयश्चतुर्थो} \SA{विशोध्य} \SA{कोटिकृतिम्} \SA{।}\\
\SA{बाहुकृतेस्त्रिगुणाया} \SA{यद्यधिको} \SA{भूर्मुखं} \SA{हीनः} \mbox{\SA{॥}~\SA{३७}~\SA{॥}}}{The square of the diagonal gives the three equal sides of a quadrilateral with three equal sides. Subtract the square of the upright from three times the square of the base to get the fourth side. If it is greater, it is the base of the figure. If it is smaller, it is the top.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{चतुर्थो} \SA{विशोध्य} \SA{कोटिकृतिम्} \SA{बाहुकृतेस्त्रिगुणायाः} (\emph{Subtract the square of the upright from three times the square of the base to get the fourth side})}{Produces a rational cyclic quadrilateral with three equal sides d\textasciicircum{}2, fourth side 3b\textasciicircum{}2 - k\textasciicircum{}2, altitude 2bk, and diagonals 2bd; requires 3b\textasciicircum{}2 > k\textasciicircum{}2 so the fourth side is positive.}
\NotesEnd
\VerseBi{12.38}{\SA{जात्यद्वयकोटिभुजाः} \SA{परकर्णगुणा} \SA{भुजाश्चतुर्विषमे} \SA{।}\\
\SA{अधिको} \SA{भूर्मुखमूनो} \SA{बाहुद्वितयं} \SA{भुजावन्यौ} \mbox{\SA{॥}~\SA{३८}~\SA{॥}}}{Multiply the uprights and bases of two rational right triangles by each other's hypotenuses. Those four products are the sides of a quadrilateral with four uneven sides. The greatest is the base, the least is the top, and the other two sides are the pair of flanks.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{जात्य} (\emph{rational right triangles})}{Literally ``well-born,'' the standard Sanskrit term for a Pythagorean right triangle with rational sides.}
\NoteItem{Sea}{TERM}{\SA{भूर्मुखमूनो} (\emph{the base, the least is the top})}{Restored from the 1497 MS and 1966 edition (bhūr mukham ūno, matching mukham ūnā in 12.36); the 1902 print had ungrammatical bhūr mukhahīno.}
\NoteItem{Ink}{MATH}{\SA{जात्यद्वयकोटिभुजाः} \SA{परकर्णगुणा} (\emph{Multiply the uprights and bases of two rational right triangles by each other's hypotenuses})}{For two non-similar rational right triangles, the greatest and least products automatically come from the same triangle and become opposite sides, producing a cyclic quadrilateral with perpendicular rational diagonals and rational area.}
\NotesEnd
\VerseBi{12.39}{\SA{इष्टगुणकारगुणितो} \SA{गिर्युच्छ्रायः} \SA{पुरान्तरमनष्टम्} \SA{।}\\
\SA{द्वियुतगुणकारभाजितमुत्पातोऽन्यस्य} \SA{समगत्योः} \mbox{\SA{॥}~\SA{३९}~\SA{॥}}}{Multiply the height of a mountain by a chosen multiplier to get the distance to a town, and keep that distance intact. Divide it by the multiplier plus 2. That gives the upward leap of the other of two who move at equal speed.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अनष्टम्} (\emph{keep that distance intact})}{Literally ``not destroyed'' or ``not erased,'' a dust-board calculation term for setting aside a result unchanged while using a copy of it in the next division.}
\NoteItem{Ink}{MATH}{\SA{उत्पातोऽन्यस्य} \SA{समगत्योः} (\emph{the upward leap of the other of two who move at equal speed})}{Classic problem: two travelers of equal speed leave a mountaintop of height h for a town at distance D = gh; one climbs down and walks (h + D), while the other leaps straight up by x and flies directly along the hypotenuse, so x + sqrt((h + x)\textasciicircum{}2 + D\textasciicircum{}2) = h + D gives x = hD/(2h + D) = D/(g + 2) with rational hypotenuse h(g\textasciicircum{}2 + 2g + 2)/(g + 2).}
\NotesEnd
\VerseBi{12.40}{\SA{व्यासव्यासार्धकृती} \SA{परिधिफले} \SA{व्यावहारिके} \SA{त्रिगुणे} \SA{।}\\
\SA{तद्वर्गाभ्यां} \SA{दशभिः} \SA{सङ्गुणिताभ्यां} \SA{पदे} \SA{सूक्ष्मे} \mbox{\SA{॥}~\SA{४०}~\SA{॥}}}{Take the diameter and the square of the radius. Multiply them by 3 to get the practical circumference and area. Square the diameter and the square of the radius, multiply each by 10, and take their square roots to get the exact circumference and area.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{व्यावहारिके} (\emph{practical})}{From vyavahāra (``procedure, practice''), Brahmagupta's term for a working everyday value as opposed to sūkṣma (``exact'').}
\NoteItem{Ink}{MATH}{\SA{तद्वर्गाभ्यां} \SA{दशभिः} \SA{सङ्गुणिताभ्यां} \SA{पदे} \SA{सूक्ष्मे} (\emph{Square the diameter and the square of the radius, multiply each by 10, and take their square roots to get the exact circumference and area})}{Brahmagupta uses pi = 3 as his practical value and pi = sqrt(10) (about 3.1623) as his ``exact'' value for both circumference (d*sqrt(10)) and area (r\textasciicircum{}2*sqrt(10)).}
\NotesEnd
\VerseBi{12.41}{\SA{वृत्ते} \SA{शरोनगुणिताद्व्यासाच्चतुराहतात्} \SA{पदं} \SA{जीवा} \SA{।}\\
\SA{ज्यावर्गश्चतुराहतशरभक्तः} \SA{शरयुतो} \SA{व्यासः} \mbox{\SA{॥}~\SA{४१}~\SA{॥}}}{In a circle, subtract the arrow from the diameter, multiply the remainder by the arrow and by 4, and take the square root to get the chord. Square the chord, divide by 4 times the arrow, and add the arrow to get the diameter.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{शरोनगुणिताद्व्यासात्} (\emph{subtract the arrow from the diameter, multiply the remainder by the arrow})}{Compressed Sanskrit compound (śara-ūna-guṇitāt) where ``arrow'' serves twice: the diameter is diminished by the arrow and multiplied by the arrow, giving c = sqrt(4s(d - s)), confirmed by the inverse formula d = c\textasciicircum{}2/(4s) + s.}
\NotesEnd
\VerseBi{12.42}{\SA{ज्याव्यासकृतिविशे}\allowbreak{}\SA{षान्मूलव्यासान्त}\allowbreak{}\SA{रार्धमिषुरल्पः} \SA{।}\\
\SA{व्यासौ} \SA{ग्रासोनगुणौ} \SA{ग्रासोनैक्योद्धृतौ} \SA{बाणौ} \mbox{\SA{॥}~\SA{४२}~\SA{॥}}}{Take the square root of the difference between the squares of the diameter and the chord, subtract it from the diameter, and halve the remainder to get the smaller arrow. Subtract the bite from each of two diameters, multiply each remainder by the bite, and divide each product by the sum of those two remainders to get the two arrows.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ग्रास} (\emph{the bite})}{Overlap of two intersecting circles along the line of centers, the same word used for the obscured part in eclipses; iṣu and bāṇa in this verse are synonyms for śara (``arrow'').}
\NoteItem{Ink}{MATH}{\SA{व्यासौ} \SA{ग्रासोनगुणौ} \SA{ग्रासोनैक्योद्धृतौ} \SA{बाणौ} (\emph{Subtract the bite from each of two diameters, multiply each remainder by the bite, and divide each product by the sum of those two remainders to get the two arrows})}{For two intersecting circles of diameters d1, d2 overlapping by bite g, the two quotients give the arrows in reversed order: s1 = g(d2 - g)/(d1 + d2 - 2g) belongs to circle 1, and s2 = g(d1 - g)/(d1 + d2 - 2g) belongs to circle 2.}
\NotesEnd
\VerseBi{12.43}{\SA{इष्टशरद्वयभक्ते} \SA{ज्यार्धकृती} \SA{शरयुते} \SA{फले} \SA{व्यासौ} \SA{।}\\
\SA{शरयोः} \SA{फलयोरैक्यं} \SA{ग्रासो} \SA{ग्रासोनमैक्यं} \SA{तत्} \mbox{\SA{॥}~\SA{४३}~\SA{॥}}}{Divide the square of half the chord by two chosen arrows, and add each arrow to its quotient to get the two diameters. The sum of the two arrows is the bite, and the sum of the two quotients is the sum of the two diameters minus the bite.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{शरयोः} \SA{फलयोरैक्यं} \SA{ग्रासो} \SA{ग्रासोनमैक्यं} \SA{तत्} (\emph{The sum of the two arrows is the bite, and the sum of the two quotients is the sum of the two diameters minus the bite})}{Here śara is the geometric arrow (not bhūtasaṃkhyā 5); since each quotient is q\_i = (c/2)\textasciicircum{}2/s\_i = d\_i - s\_i, their sum is q1 + q2 = d1 + d2 - (s1 + s2) = d1 + d2 - g, the total end-to-end span of the two overlapping circles (distinct from d1 + d2 - 2g in 12.42). Confirmed on the 1902 page image (p. 206, read from the page image); the 1497 MS (grāsād yad ūnaṃ tat) and 1966 print have a different second half.}
\NotesEnd
\VerseBi{12.44}{\SA{क्षेत्रफलं} \SA{वेधगुणं} \SA{समखातफलं} \SA{हृतं} \SA{त्रिभिः} \SA{सूच्याः} \SA{।}\\
\SA{मुखतलतुल्यभुजैक्यान्येकाग्रहृतानि} \SA{समरज्जुः} \mbox{\SA{॥}~\SA{४४}~\SA{॥}}}{Multiply the area of the figure by the depth to get the volume of an even excavation. Divide that by 3 to get the volume of a needle-shaped excavation. Take the sums of the corresponding sides of the top and bottom, and divide each sum by the number of measurements to get the even rope.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{सूच्याः} (\emph{needle-shaped excavation})}{Literally ``needle'' (sūcī), Brahmagupta's term for a pyramidal or conical excavation tapering to a point.}
\NoteItem{Sea}{TERM}{\SA{एकाग्रहृतानि} \SA{समरज्जुः} (\emph{divide each sum by the number of measurements to get the even rope})}{ekāgra is the total count of measured places along an uneven excavation (so Dvivedin comparing Bhāskara II), or in Pṛthūdaka's commentary (p. 207, read from the page image) the total length of a vertical-walled excavation subdivided into stepped sections of different depths, where the weighted sum of section-length times depth is divided by ekāgra to give the average depth; samarajju (``even rope,'' using the surveyor's and altar-builder's measuring rope rajju) is the averaged dimension.}
\NotesEnd
\VerseBi{12.45}{\SA{मुखतलयुतिदलगणितं} \SA{वेधगुणं} \SA{व्यावहारिकं} \SA{गणितम्} \SA{।}\\
\SA{मुखतलगणितैक्यार्धं} \SA{वेधगुणं} \SA{स्याद्गणितमौत्रम्} \mbox{\SA{॥}~\SA{४५}~\SA{॥}}}{Find the area from the halves of the sums of the top and bottom dimensions, and multiply it by the depth to get the practical volume. Multiply half the sum of the top and bottom areas by the depth to get the coarse volume.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{औत्रम्} (\emph{coarse})}{autra is Brahmagupta's technical term (often rendered ``gross'') for the upper-bound volume obtained by multiplying the average of the top and bottom areas by the depth.}
\NotesEnd
\VerseBi{12.46}{\SA{औत्रगणिताद्विशोध्य} \SA{व्यवहारफलं} \SA{त्रिभिर्भजेच्छेषम्} \SA{।}\\
\SA{लब्धं} \SA{व्यवहारफले} \SA{प्रक्षिप्य} \SA{फलं} \SA{भवति} \SA{सूक्ष्मम्} \mbox{\SA{॥}~\SA{४६}~\SA{॥}}}{Subtract the practical volume from the coarse volume, and divide the remainder by 3. Add that quotient to the practical volume to get the exact volume.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{औत्रगणिताद्विशोध्य} \SA{व्यवहारफलं} \SA{त्रिभिर्भजेच्छेषम्} (\emph{Subtract the practical volume from the coarse volume, and divide the remainder by 3})}{Computing V\_pr + (V\_coarse - V\_pr)/3 = (h/6)(A\_top + 4*A\_mid + A\_bot) gives the exact prismoidal volume of a frustum; it assumes both dimensions taper in the same direction so V\_coarse >= V\_pr (otherwise the subtraction is signed).}
\NotesEnd
\VerseBi{12.47}{\SA{आकृतिफलमौच्च्या}\allowbreak{}\SA{हतमग्रतलै}\allowbreak{}\SA{क्यार्धमौच्च्यदैर्घ्यगुणम्} \SA{।}\\
\SA{घनगणितमिष्टकाघनफलेन} \SA{हृतमिष्टकागणितम्} \mbox{\SA{॥}~\SA{४७}~\SA{॥}}}{The area of the shape multiplied by the height is the solid volume, or half the sum of the top and bottom multiplied by the height and the length. Divide the solid volume by the solid volume of one brick to get the number of bricks.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{अग्रतलैक्यार्धमौच्च्यदैर्घ्यगुणम्} (\emph{half the sum of the top and bottom multiplied by the height and the length})}{The first formula gives the volume of a uniform stack (base area times height); the second gives the exact volume of a tapering wall of uniform length whose width tapers from bottom (tala) to top (agra).}
\NotesEnd
\VerseBi{12.48}{\SA{विस्तारायामाङ्गुलघातो} \SA{मार्गाहतो} \SA{द्विवेदहृतः} \SA{।}\\
\SA{किष्क्वङ्गुलानि} \SA{लब्धं} \SA{तत्} \SA{षण्णवतिर्भवति} \SA{कर्म} \mbox{\SA{॥}~\SA{४८}~\SA{॥}}}{Multiply the width and length in digits together, multiply by the number of saw-cuts, and divide by 42. That quotient is in cubit-digits, and 96 of them make one task.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{द्विवेदहृतः} (\emph{divide by 42})}{dviveda is a bhūtasaṃkhyā (``two'' and ``four Vedas''), read right-to-left as 42, the number of digits (aṅgula) in one sawyer's cubit (kiṣku); verified by Dvivedin and Pṛthūdaka's worked example (pp. 213-214, read from the page image: 6 * 240 * 7 / 42 = 240).}
\NoteItem{Sea}{TERM}{\SA{किष्क्वङ्गुलानि} (\emph{cubit-digits})}{A strip 1 sawyer's cubit (kiṣku = 42 digits, p. 213, read from the page image) by 1 digit (aṅgula), equal to 42 square digits; 96 of them equal 4,032 square digits (7 square 24-digit cubits).}
\NoteItem{Sea}{TERM}{\SA{कर्म} (\emph{task})}{Standard unit of timber-sawing work (karman), equal to 96 cubit-digits for teak and similar woods (continued in 12.49).}
\NotesEnd
\VerseBi{12.49}{\SA{शाकादिषु} \SA{शाल्मल्यां} \SA{शतद्वयं} \SA{बीजके} \SA{शतं} \SA{विंशम्} \SA{।}\\
\SA{शालसरलादिषु} \SA{शतमथाविदारुषु} \SA{चतुःषष्टिः} \mbox{\SA{॥}~\SA{४९}~\SA{॥}}}{That holds for teak and similar woods. For silk-cotton wood a task is 200, for bījaka 120, for śāla, pine, and similar woods 100, and for avidāru woods 64.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{शाकादिषु} (\emph{That holds for teak and similar woods})}{Enjambed from 12.48 (96 cubit-digits per task); the timbers listed are teak (śāka), silk-cotton tree (śālmalī, Bombax ceiba), bījaka (Pterocarpus marsupium), śāla (Shorea robusta), and chir pine (sarala, Pinus roxburghii).}
\NoteItem{Ochre}{DOUBT}{\SA{अथाविदारुषु} (\emph{for avidāru woods})}{The botanical identity and exact reading of avidāru are uncertain: Dvivedin glosses avidāruṣu as hard woods such as khadira (Acacia catechu) (p. 213, read from the page image), while the 1497 MS reads sarvavidārūṣu and the 1966 print sarvavihagrūsu (both unmetrical). The 1902 text scans by caesura license (śatam | athāvidāruṣu catuḥṣaṣṭiḥ, 12 + 15 mātrās).}
\NotesEnd
\VerseBi{12.50}{\SA{नवमः} \SA{शूकिषु} \SA{दशमः} \SA{स्थूलेष्वेकादशो} \SA{भवत्यणुषु} \SA{।}\\
\SA{परिधेर्वेधः} \SA{परिधेः} \SA{षडंशवर्गाहतो} \SA{गणितम्} \mbox{\SA{॥}~\SA{५०}~\SA{॥}}}{The height of a grain mound is one-ninth of its circumference for bearded grain, one-tenth for coarse grain, and one-eleventh for fine grain. Multiply that height by the square of one-sixth of the circumference to get the volume.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{शूकिषु} \SA{स्थूलेष्वणुषु} (\emph{for bearded grain, for coarse grain, for fine grain})}{śūkin refers to awned or bearded grains (such as wheat and barley), sthūla to coarse large grains (such as chickpeas), and aṇu to fine small grains (such as sesame and millet), reflecting their decreasing angles of repose.}
\NoteItem{Ink}{MATH}{\SA{परिधेः} \SA{षडंशवर्गाहतो} \SA{गणितम्} (\emph{Multiply that height by the square of one-sixth of the circumference to get the volume})}{Using Brahmagupta's practical pi = 3 from 12.40, radius r = C/6, so cone volume (\(\tfrac{1}{3}\))*pi*r\textasciicircum{}2*h = (\(\tfrac{1}{3}\))*3*(C/6)\textasciicircum{}2*h = h*(C/6)\textasciicircum{}2.}
\NotesEnd
\VerseBi{12.51}{\SA{द्विचतुःसत्र्यंशगुणो} \SA{भित्त्यन्तर्बाह्यकोणगः} \SA{परिधिः} \SA{।}\\
\SA{प्राग्वत्} \SA{कृत्वा} \SA{गणितं} \SA{तद्गणितं} \SA{स्वगुणकारहृतम्} \mbox{\SA{॥}~\SA{५१}~\SA{॥}}}{Multiply the circumference by 2 when the mound lies against a wall, by 4 when it lies in an inner corner, and by \(1\tfrac{1}{3}\) when it wraps around an outer corner. Compute the volume as before, and divide it by the same multiplier.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{भित्त्यन्तर्बाह्यकोणगः} \SA{परिधिः} (\emph{when the mound lies against a wall, in an inner corner, around an outer corner})}{Assumes right-angled (90-degree) corners, so the mound forms a half-cone (multiplier 2), quarter-cone (multiplier 4), or three-quarter-cone (multiplier \(\tfrac{4}{3}\) = \(1\tfrac{1}{3}\)).}
\NotesEnd
\VerseBi{12.52}{\SA{छायानरसैकहृतं} \SA{द्युदलं} \SA{प्रागपरयोर्द्युगतशेषम्} \SA{।}\\
\SA{दिनगतशेषांशहृतं} \SA{द्युदलं} \SA{छाया} \SA{नरव्येकम्} \mbox{\SA{॥}~\SA{५२}~\SA{॥}}}{Divide half the day by the shadow measured in gnomons plus 1. In the east that gives the elapsed part of the day, and in the west the remaining part. Divide half the day by the elapsed or remaining part of the day, and subtract 1 to get the shadow measured in gnomons.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{छायानर} \SA{प्रागपरयोः} (\emph{shadow measured in gnomons; in the east, in the west})}{nara (literally ``man'') is a standard synonym for the vertical gnomon, with shadow expressed in gnomon-lengths (s/g); prāk (``east'') and apara (``west'') refer to the Sun in the forenoon and afternoon.}
\NoteItem{Ink}{MATH}{\SA{छायानरसैकहृतं} \SA{द्युदलं} (\emph{Divide half the day by the shadow measured in gnomons plus 1})}{Classic approximate daylight-shadow formula t = (D/2)/(s/g + 1) and its inverse s/g = (D/2)/t - 1, which assumes zero noon shadow (exact at noon and mid-morning/mid-afternoon at the equinox on the equator).}
\NotesEnd
\VerseBi{12.53}{\SA{दीपतलशङ्कुत}\allowbreak{}\SA{लयोरन्तरमि}\allowbreak{}\SA{ष्टप्रमाणशङ्कुगुणम्} \SA{।}\\
\SA{दीपशिखौच्च्याच्छङ्कुं} \SA{विशोध्य} \SA{शेषोद्धृतं} \SA{छाया} \mbox{\SA{॥}~\SA{५३}~\SA{॥}}}{Multiply the distance between the foot of a lamp and the foot of a gnomon by a gnomon of chosen height. Subtract the gnomon from the height of the lamp flame, and divide that product by the remainder to get the shadow.}
\VerseBi{12.54}{\SA{छायाग्रान्तरगुणिता} \SA{छाया} \SA{छायान्तरेण} \SA{भक्ता} \SA{भूः} \SA{।}\\
\SA{भूः} \SA{शङ्कुगुणा} \SA{छायाविभाजिता} \SA{दीपकशिखौच्च्यम्} \mbox{\SA{॥}~\SA{५४}~\SA{॥}}}{Multiply a shadow by the distance between the tips of the two shadows, and divide by the difference of the shadows to get the base. Multiply that base by the gnomon and divide by the shadow to get the height of the lamp flame.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{दीपकशिखौच्च्यम्} (\emph{the height of the lamp flame})}{Restored from the 1497 MS (dīpakaśikhauccyam); the 1902 print had ungrammatical dīpaśikhayauccyam and the 1966 edition dropped a syllable as dīpaśikhauccyam.}
\NoteItem{Ink}{MATH}{\SA{छायाग्रान्तरगुणिता} \SA{छाया} \SA{छायान्तरेण} \SA{भक्ता} \SA{भूः} (\emph{Multiply a shadow by the distance between the tips of the two shadows, and divide by the difference of the shadows to get the base})}{Here ``the base'' (bhūḥ) is the distance from the foot of the lamp to the tip of the chosen shadow; the rule assumes two gnomons of equal height standing in a straight line with the lamp.}
\NotesEnd
\VerseBi{12.55}{\SA{गुणकारखण्डतुल्यो} \SA{गुण्यो} \SA{गोमूत्रिकाकृतो} \SA{गुणितः} \SA{।}\\
\SA{सहितः} \SA{प्रत्युत्पन्नो} \SA{गुणकारकभेदतुल्यो} \SA{वा} \mbox{\SA{॥}~\SA{५५}~\SA{॥}}}{Set down the multiplicand as many times as there are parts of the multiplier, arranged like a cow's urine track, multiply, and add them to get the product. Or do the same with the multiplicand set down as many times as the splits of the multiplier.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{गोमूत्रिकाकृतः} (\emph{arranged like a cow's urine track})}{gomūtrikā (``cow's urine track'') is the classical Indian name for a stepped zigzag layout, here the place-value-shifted rows of partial products in multiplication.}
\NoteItem{Ink}{MATH}{\SA{गुणकारखण्डतुल्यो} \SA{गुणकारकभेदतुल्यो} \SA{वा} (\emph{as many times as there are parts of the multiplier; as many times as the splits of the multiplier})}{Two additive multiplication methods: splitting the multiplier into place-value digits (khaṇḍa) in staggered rows, or into arbitrary additive pieces (bheda).}
\NotesEnd
\VerseBi{12.56}{\SA{गुण्यो} \SA{राशिर्गुणकारराशिनेष्टाधिकोनकेन} \SA{गुणः} \SA{।}\\
\SA{गुण्येष्टवधोनयुतो} \SA{गुणकेऽभ्यधिकोनके} \SA{कार्यः} \mbox{\SA{॥}~\SA{५६}~\SA{॥}}}{Multiply the multiplicand by the multiplier increased or decreased by a chosen number. Then subtract the product of the multiplicand and the chosen number if the multiplier was increased, or add it if the multiplier was decreased.}
\VerseBi{12.57}{\SA{छेदेनेष्टयुतोनेनाप्तं} \SA{भाज्यादनष्टमिष्टगुणम्} \SA{।}\\
\SA{प्रकृतिस्थच्छेदहृतं} \SA{लब्ध्या} \SA{युतहीनकमनष्टम्} \mbox{\SA{॥}~\SA{५७}~\SA{॥}}}{Divide the dividend by the divisor increased or decreased by a chosen number, and keep that quotient intact. Multiply it by the chosen number and divide by the original divisor. Increase the intact quotient by this new quotient if you increased the divisor, or decrease it if you decreased the divisor.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{प्रकृतिस्थच्छेद} \SA{अनष्टम्} (\emph{original divisor; keep that quotient intact})}{prakṛtisthacheda is literally ``the divisor standing in its natural state''; anaṣṭam (``not erased'') refers twice to the first quotient q = N/(d +- c), kept intact on the dust-board and then adjusted by +- cq/d.}
\NoteItem{Ink}{MATH}{\SA{लब्ध्या} \SA{युतहीनकमनष्टम्} (\emph{Increase the intact quotient by this new quotient if you increased the divisor, or decrease it if you decreased the divisor})}{Uses the identity N/(d +- c) +- cN/(d(d +- c)) = N/d (assuming d +- c is not zero).}
\NotesEnd
\VerseBi{12.58}{\SA{गुण्यश्छेदफलवधो} \SA{गुणकहृतो} \SA{गुण्यभाजितो} \SA{गुणकः} \SA{।}\\
\SA{छेदोद्धृतः} \SA{फलं} \SA{गुण्यगुणवधः} \SA{फलहृतश्छेदः} \mbox{\SA{॥}~\SA{५८}~\SA{॥}}}{Multiply the divisor by the result. Divide that product by the multiplier to get the multiplicand, or by the multiplicand to get the multiplier. Multiply the multiplicand by the multiplier. Divide that product by the divisor to get the result, or by the result to get the divisor.}
\VerseBi{12.59}{\SA{गुण्यगुणकारयोश्छेदलब्धयोर्यदि} \SA{द्वयोर्द्वयोर्नाशः} \SA{।}\\
\SA{तेषां} \SA{दृश्यौ} \SA{व्यस्तौ} \SA{कृत्वा} \SA{तत्स्थानयोरिष्टौ} \mbox{\SA{॥}~\SA{५९}~\SA{॥}}}{If any two of the multiplicand, multiplier, divisor, and quotient are lost, reverse the two that remain visible and set them in those two empty places. They are the two desired values.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{तेषां} \SA{दृश्यौ} \SA{व्यस्तौ} \SA{कृत्वा} \SA{तत्स्थानयोरिष्टौ} (\emph{reverse the two that remain visible and set them in those two empty places. They are the two desired values})}{Since ab = dq with two missing terms is indeterminate, reversing the two visible values into the two empty spots satisfies ab = dq for all six possible pairs of missing entries; scaling gives all other solutions. In Pṛthūdaka's commentary (p. 220, read from the page image, where the 1902 print has the slip tatsthānayoś ceṭṭau for MS/1966 tatsthānayor iṣṭau), the two visible values are assigned to the lost roles and one new chosen value is set in their place to solve for its partner.}
\NotesEnd
\VerseBi{12.60}{\SA{गुण्यं} \SA{गुणकारं} \SA{वा} \SA{गुणयेच्छेदेन} \SA{भागहारस्य} \SA{।}\\
\SA{गुण्यगुणकारराश्योश्छेदगुणो} \SA{भागहारश्च} \mbox{\SA{॥}~\SA{६०}~\SA{॥}}}{Multiply either the multiplicand or the multiplier by the denominator of the divisor. Also multiply the divisor by the denominators of the multiplicand and the multiplier.}
\VerseBi{12.61}{\SA{अच्छेदस्य} \SA{च्छेदं} \SA{रूपं} \SA{कृत्वाऽन्यदुक्तवत्} \SA{सर्वम्} \SA{।}\\
\SA{अपवर्त्यौ} \SA{तुल्येन} \SA{च्छेदगुणौ} \SA{छेदगुण्यौ} \SA{वा} \mbox{\SA{॥}~\SA{६१}~\SA{॥}}}{For a number with no denominator, set its denominator to 1, and do everything else as just stated. You may reduce the divisor and the multiplier, or the divisor and the multiplicand, by a common factor.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{रूपम्} \SA{अपवर्त्यौ} \SA{तुल्येन} (\emph{1; reduce by a common factor})}{rūpa is literally ``unit'' (1); apavartyau tulyena is literally ``divide both by an equal number'' (cross-cancellation).}
\NotesEnd
\VerseBi{12.62}{\SA{स्वविकलषष्ट्यंशगुणः} \SA{सकलस्त्रिंशोद्धृतो} \SA{विकलवर्गः} \SA{।}\\
\SA{प्रक्षेप्यः} \SA{सकलकृतौ} \SA{वर्गघनौ} \SA{द्वित्रितुल्यवधौ} \mbox{\SA{॥}~\SA{६२}~\SA{॥}}}{Multiply a quantity with minutes by one-sixtieth of its own seconds, and divide by 30. That is the seconds-square, and you add it to the square of the quantity with minutes. The square and the cube are the products of two and three equal quantities.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{सकलः} \SA{विकलवर्गः} (\emph{quantity with minutes; seconds-square})}{sakala (``with minutes'') denotes a sexagesimal value in degrees and minutes (A = D + M/60); vikalavarga (``seconds-square'') is Brahmagupta's name for the correction added to A\textasciicircum{}2 for the seconds V.}
\NoteItem{Ink}{MATH}{\SA{स्वविकलषष्ट्यंशगुणः} \SA{सकलस्त्रिंशोद्धृतो} \SA{विकलवर्गः} (\emph{Multiply a quantity with minutes by one-sixtieth of its own seconds, and divide by 30. That is the seconds-square})}{For X = A + V/3600 (degrees with minutes A plus V seconds), X\textasciicircum{}2 = A\textasciicircum{}2 + 2A(V/3600) + (V/3600)\textasciicircum{}2 = A\textasciicircum{}2 + A(V/60)/30 + (V/3600)\textasciicircum{}2; Brahmagupta omits only the tiny term (V/3600)\textasciicircum{}2. Dvivedin (pp. 221-222, read from the page image) instead takes sakala as integer minutes K and reads svavikalaṣaṣṭyaṃśa appositionally as its seconds (sixtieths of a minute) V, giving KV/30 so (K + V/60)\textasciicircum{}2 = K\textasciicircum{}2 + KV/30 + (V/60)\textasciicircum{}2 (e.g., for 15' 40'', 15 * 40 / 30 = 20).}
\NotesEnd
\VerseBi{12.63}{\SA{राशेरूनं} \SA{द्विगुणं} \SA{बहुतरगुणमूनकृतियुतं} \SA{वर्गः} \SA{।}\\
\SA{राशेरिष्टयुतोनाद्वधः} \SA{कृतिर्वेष्टकृतियुक्तः} \mbox{\SA{॥}~\SA{६३}~\SA{॥}}}{Double the lesser part of a quantity, multiply it by the greater part, and add the square of the lesser part to get the square. Or multiply the quantity increased by a chosen number by the quantity decreased by that chosen number, and add the square of the chosen number to get the square.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{राशेरूनं} \SA{द्विगुणं} \SA{बहुतरगुणमूनकृतियुतं} \SA{वर्गः} (\emph{Double the lesser part of a quantity, multiply it by the greater part, and add the square of the lesser part to get the square})}{Both the 1902 print (p. 221) and the 1497 MS read rāśer ūnam (1966 has the typo rāśekhanam). Taken for one split, 2ug + u\textasciicircum{}2 omits g\textasciicircum{}2; Dvivedin (p. 221, read from the page image) explains ūna as the lowest-place digit and bahutara as the higher-place digits, applying the rule iteratively from right to left and dropping each processed digit (the reverse of Bhāskara II's place-value squaring) so the omitted square is computed in subsequent steps, whereas the second half states (N + c)(N - c) + c\textasciicircum{}2 = N\textasciicircum{}2.}
\NotesEnd
\VerseBi{12.64}{\SA{इष्टाल्पराशिवर्गौ} \SA{युक्तोनावितरविकलवर्गाभ्याम्} \SA{।}\\
\SA{द्विगुणेतरराशिभ्यां} \SA{भक्तौ} \SA{तेनाधिकोनाभ्याम्} \mbox{\SA{॥}~\SA{६४}~\SA{॥}}}{Take the square of a chosen quantity, increased by the seconds-square of the other quantity, and divide it by twice the other quantity increased by a number. Or take the square of the smaller quantity, decreased by the seconds-square of the other quantity, and divide it by twice the other quantity decreased by a number.}
\VerseBi{12.65}{\SA{स्थानान्तरेषु} \SA{लब्धं} \SA{येन} \SA{समं} \SA{फलयुतोनकच्छेदः} \SA{।}\\
\SA{दलितः} \SA{कृतियोगान्तरपदमितरो} \SA{वा} \SA{फलयुतोनः} \mbox{\SA{॥}~\SA{६५}~\SA{॥}}}{Choose that number so that the quotient equals it across successive places. Add the quotient to that divisor or subtract it from that divisor, and halve the result to get the square root of the sum or difference of the squares. Or add the quotient to the other quantity, or subtract it from the other quantity.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{फलयुतोनकच्छेदः} \SA{दलितः} \SA{कृतियोगान्तरपदमितरो} \SA{वा} \SA{फलयुतोनः} (\emph{Add the quotient to that divisor or subtract it from that divisor, and halve the result to get the square root of the sum or difference of the squares. Or add the quotient to the other quantity, or subtract it from the other quantity})}{Continuing 12.64: with A\textasciicircum{}2 = A0\textasciicircum{}2 + Delta\_A (where Delta\_A is the seconds-square from 12.62, or 0 for whole numbers), solving t = (B\textasciicircum{}2 +- Delta\_A)/(2A0 +- t) place by place gives sqrt(A\textasciicircum{}2 +- B\textasciicircum{}2) = ((2A0 +- t) +- t)/2 = A0 +- t.}
\NotesEnd
\VerseBi{12.66}{\SA{दिङ्मात्रमेतदन्यज्ज्योत्पत्तौ} \SA{कुट्टके} \SA{च} \SA{कथयिष्ये} \SA{।}\\
\SA{सङ्कलितादिष्वार्या} \SA{षट्षष्टिर्द्वादशोऽध्यायः} \mbox{\SA{॥}~\SA{६६}~\SA{॥}}}{This is only a brief pointer. I will explain the rest in the derivation of the Sines and in the grinder. The twelfth chapter has 66 āryā verses on addition and the rest.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{कुट्टके} (\emph{in the grinder})}{kuṭṭaka (``the grinder'') is usually called ``pulverizer'' after Colebrooke (1817) and is also Brahmagupta's name for algebra as a whole (Chapter 18).}
\NotesEnd
\BGChapter{13}{CHAPTER 13}{\SA{मध्यगत्युत्तर}}{Madhyagatyuttara}{Supplement on Mean Motions}{Additional problems and rules on elapsed days, intercalary months, omitted lunar days, weekday and hour lords, Jovian years, and mean planetary positions.}{Ch. 13 · Mean Motions Supp.}
\VerseBi{13.1}{\SA{प्रश्नाध्यायान्} \SA{वक्ष्यामि} \SA{सोत्तरान्} \SA{गणकबुद्धिवृद्धिकरान्} \SA{।}\\
\SA{यैर्ज्ञातैस्तन्त्रविदामाचार्यो} \SA{भवति} \SA{बुद्धिमताम्} \mbox{\SA{॥}~\SA{१}~\SA{॥}}}{I will set out the chapters of problems, with their answers, that enlarge a mathematician's mind. Once you know them, you become a master among the wise who know the treatises.}
\VerseBi{13.2}{\SA{अधिमासकैः} \SA{सविकलैर्दृष्टैर्यु}\allowbreak{}\SA{गयातमवमरात्रैर्वा} \SA{।}\\
\SA{द्युगणेन} \SA{वा} \SA{युगगतं} \SA{यो} \SA{वेत्ति} \SA{स} \SA{कालतन्त्रज्ञः} \mbox{\SA{॥}~\SA{२}~\SA{॥}}}{Whoever knows the time elapsed in the yuga from given intercalary months with their fractions, or from omitted lunar days, or from the number of days elapsed, knows the treatises on time.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{सविकलैः} (\emph{with their fractions})}{Literally ``with seconds (vikalās)'', meaning together with their fractional parts or remainders, as used in 13.11 and 13.12.}
\NoteItem{Sea}{TERM}{\SA{कालतन्त्रज्ञः} (\emph{knows the treatises on time})}{Compound of kāla (time), tantra (treatise), and jña (knower), parallel to tantravid in 13.01.}
\NotesEnd
\VerseBi{13.3}{\SA{अवमानि} \SA{यः} \SA{सविकलैरधिमासैरधिकमासकानवमैः} \SA{।}\\
\SA{ग्रहमिष्टं} \SA{ताभ्यां} \SA{वा} \SA{यो} \SA{वेत्ति} \SA{स} \SA{कालतन्त्रज्ञः} \mbox{\SA{॥}~\SA{३}~\SA{॥}}}{Whoever knows the omitted lunar days from intercalary months with their fractions, the intercalary months from omitted lunar days, or any desired planet from those two, knows the treatises on time.}
\VerseBi{13.4}{\SA{द्युगणं} \SA{विनाऽधिमासावमैर्विना} \SA{दिनगणेन} \SA{चन्द्रार्कौ} \SA{।}\\
\SA{ताभ्यां} \SA{विना} \SA{स्फुटतिथिं} \SA{यो} \SA{वेत्ति} \SA{स} \SA{कालतन्त्रज्ञः} \mbox{\SA{॥}~\SA{४}~\SA{॥}}}{Whoever knows the number of days elapsed without intercalary months and omitted lunar days, the Moon and the Sun without the number of days elapsed, and the true lunar day without those two, knows the treatises on time.}
\VerseBi{13.4a}{\SA{इष्टान्मध्यादन्यांस्ति}\allowbreak{}\SA{थिमिष्टान्मध्यमा}\allowbreak{}\SA{च्छशिग्रहणम्} \SA{।}\\
\SA{इष्टाद्रवीन्दुपातैर्यो} \SA{वेत्ति} \SA{विना} \SA{स} \SA{तन्त्रज्ञः} \SA{॥}}{Whoever knows the other mean planets from any chosen mean planet, the lunar day from any chosen mean planet, and a lunar eclipse from any chosen one without the Sun, the Moon, and the node, knows the treatises.}
\VerseBi{13.5}{\SA{त्रिगुणः} \SA{शनिरिन्दूनोऽन्यभगणलब्धैर्गृहादिभिः} \SA{सहितः} \SA{।}\\
\SA{भौमो} \SA{हीनोऽर्को} \SA{गुरुरिन्दूच्चं} \SA{वाऽन्यभगणाः} \SA{के} \mbox{\SA{॥}~\SA{५}~\SA{॥}}}{Take three times Saturn minus the Moon. Add the signs, degrees, and so on obtained from another number of revolutions, and you get Mars. Subtract such signs, degrees, and so on, and you get the Sun, Jupiter, or the Moon's slow apogee. What are those other numbers of revolutions?}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{गृहादिभिः} (\emph{signs, degrees, and so on})}{Literally ``beginning with signs (gṛha)'', meaning a longitude in signs, degrees, minutes, and seconds; similarly rāśyādinā in 13.06.}
\NoteItem{Ink}{MATH}{\SA{अन्यभगणाः} \SA{के} (\emph{What are those other numbers of revolutions?})}{Because planetary longitude depends only on revolutions modulo civil days C of a yuga, any linear combination of mean planets equals another planet plus or minus a fictitious revolution number X chosen modulo C (3 R\_Sat - R\_Moon +/- X = R\_P mod C, and similarly in 13.06).}
\NotesEnd
\VerseBi{13.6}{\SA{द्वित्रिगुणयो} \SA{रवीन्द्वोर्युतिः} \SA{कुजोनाऽन्यभगणलब्धेन} \SA{।}\\
\SA{राश्यादिनाऽधिका} \SA{गुरुरूना} \SA{शनिरन्यभगणाः} \SA{के} \mbox{\SA{॥}~\SA{६}~\SA{॥}}}{Take the sum of twice the Sun and three times the Moon, minus Mars. Add the signs, degrees, and so on obtained from another number of revolutions, and you get Jupiter. Subtract such signs, degrees, and so on, and you get Saturn. What are those other numbers of revolutions?}
\VerseBi{13.7}{\SA{इष्टौदयिकानश्विन्यौदयिकान्} \SA{वा} \SA{करोति} \SA{यो} \SA{मध्यान्} \SA{।}\\
\SA{मध्यार्कं} \SA{गुणकैर्गुणमिष्टं} \SA{मध्यं} \SA{स} \SA{तन्त्रज्ञः} \mbox{\SA{॥}~\SA{७}~\SA{॥}}}{Whoever computes the mean planets for any chosen rising or for the rising of Aśvinī, and turns the mean Sun, multiplied by multipliers, into any desired mean planet, knows the treatises.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{इष्टौदयिकानश्विन्यौदयिकान्} (\emph{for any chosen rising or for the rising of Aśvinī})}{Mean planets are normally computed for mean sunrise; audayika with iṣṭa or Aśvinī reckons them for the rising of any chosen planet (Sudhākara on 1902 p. 225, read from the page image, glosses iṣṭaudayikān as iṣṭagrahodayakālikān) or of Aśvinī (0 degrees Aries, i.e., sidereal days).}
\NotesEnd
\VerseBi{13.8}{\SA{पाताननुलोमगतीन्} \SA{प्रतिलोमगतीन्} \SA{ग्रहान्} \SA{दिवसवारम्} \SA{।}\\
\SA{विपरीतैः} \SA{शन्याद्यैर्यो} \SA{वेत्ति} \SA{स} \SA{कालतन्त्रज्ञः} \mbox{\SA{॥}~\SA{८}~\SA{॥}}}{Whoever knows the nodes with forward motion, the planets with backward motion, and the day of the week from Saturn and the rest in reverse order, knows the treatises on time.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{पाताननुलोमगतीन्} \SA{प्रतिलोमगतीन्} \SA{ग्रहान्} \SA{दिवसवारम्} \SA{।} \SA{विपरीतैः} \SA{शन्याद्यैः} (\emph{the nodes with forward motion, the planets with backward motion, and the day of the week from Saturn and the rest in reverse order})}{Nodes normally move backward (westward) and planets forward (eastward); reversing them replaces R by C - R modulo civil days C. Reversing the usual weekday sequence (Sun through Saturn) begins with Saturn (Saturn, Venus, Jupiter, Mercury, Mars, Moon, Sun).}
\NotesEnd
\VerseBi{13.9}{\SA{व्यतिपातवैधृत}\allowbreak{}\SA{बृहस्पतिवर्ष}\allowbreak{}\SA{स्वोच्चनीचपरिवर्त्तान्} \SA{।}\\
\SA{द्विग्रहयोगाँश्च} \SA{युगे} \SA{यो} \SA{वेत्ति} \SA{स} \SA{कालतन्त्रज्ञः} \mbox{\SA{॥}~\SA{९}~\SA{॥}}}{Whoever knows vyatipāta, vaidhṛta, Jupiter's year, a planet's own apogee-and-perigee revolutions, and the conjunctions of two planets in a yuga, knows the treatises on time.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{स्वोच्चनीचपरिवर्त्तान्} (\emph{a planet's own apogee-and-perigee revolutions})}{Revolutions of a planet relative to its own apogee and perigee (from the 1497 MS, 1966 edition, and Sudhākara's commentary; the 1902 print misprinted -varṣasyo- for -varṣasvo-).}
\NotesEnd
\VerseBi{13.10}{\SA{सावनमासाब्दाधि}\allowbreak{}\SA{पहोरेशानिष्ट}\allowbreak{}\SA{मध्यसंयोगात्} \SA{।}\\
\SA{इष्टगुणितैर्युतोनादिष्टान्} \SA{यो} \SA{वेत्ति} \SA{गणकः} \SA{सः} \mbox{\SA{॥}~\SA{१०}~\SA{॥}}}{Whoever knows the lords of the civil month, the civil year, and the hour, and any desired mean planets from a sum of chosen mean planets increased or diminished by others multiplied by chosen numbers, is a mathematician.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{होरेश} (\emph{the hour})}{From horā (one 24th of a civil day) and īśa (lord): the planetary ruler of the hour, alongside the lords of the 30-day civil month and 360-day civil year.}
\NoteItem{Sea}{TERM}{\SA{मध्यसंयोगात्} \SA{।} \SA{इष्टगुणितैर्युतोनादिष्टान्} (\emph{any desired mean planets from a sum of chosen mean planets increased or diminished by others multiplied by chosen numbers})}{Restored ablative -saṃyogāt (agreeing with yutonāt) from the 1497 MS and 1966 edition; the 1902 print read accusatives iṣṭamadhyasaṃyogān ... iṣṭair guṇair yutonān.}
\NotesEnd
\VerseBi{13.11}{\SA{युगरविदिवसैर्गुणिता} \SA{गताधिमासाः} \SA{स्वशेषसंयुक्ताः} \SA{।}\\
\SA{भक्ता} \SA{युगाधिमासैः} \SA{फलं} \SA{युगादेर्गता} \SA{दिवसाः} \mbox{\SA{॥}~\SA{११}~\SA{॥}}}{Multiply the elapsed intercalary months by the solar days of a yuga, add their own remainder, and divide by the intercalary months of a yuga. The quotient is the days elapsed from the beginning of the yuga.}
\VerseBi{13.12}{\SA{गुणितानि} \SA{चान्द्रदिवसैर्गतावमानि} \SA{स्वशेषसहितानि} \SA{।}\\
\SA{विभजेद्युगावमैः} \SA{फलमनष्टमधिमासकैर्गुणितम्} \mbox{\SA{॥}~\SA{१२}~\SA{॥}}}{Multiply the elapsed omitted lunar days by the lunar days, add their own remainder, and divide by the omitted lunar days of a yuga. Keep the quotient intact, and also multiply it by the intercalary months.}
\VerseBi{13.13}{\SA{हृतमिन्दुदिनैर्ल}\allowbreak{}\SA{ब्धाधिमासदिव}\allowbreak{}\SA{सैर्विहीनकमनष्टम्} \SA{।}\\
\SA{युगयातदिनाद्य}\allowbreak{}\SA{धिमासदिनग}\allowbreak{}\SA{णेष्टग्रहाद्यमतः} \mbox{\SA{॥}~\SA{१३}~\SA{॥}}}{Divide that by the lunar days, and subtract the days of the resulting intercalary months from the quotient you kept. That gives the elapsed days and smaller parts of the yuga. From this you get the intercalary months, the number of days elapsed, any desired planet, and the rest.}
\VerseBi{13.14}{\SA{द्युगणेन्दुदिवसघातात्} \SA{कुदिनाप्तमधो} \SA{युगाधिमासगुणम्} \SA{।}\\
\SA{शशिदिनभक्तं} \SA{फलमासदिनोनं} \SA{युगगतदिनानि} \mbox{\SA{॥}~\SA{१४}~\SA{॥}}}{Multiply the number of days elapsed by the lunar days and divide by the civil days. Set a copy below, multiply it by the intercalary months of a yuga, and divide by the lunar days. Subtract the days of the resulting months from the upper quotient, and you get the elapsed days of the yuga.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{कुदिनाप्तम्} (\emph{divide by the civil days})}{kudina (here and 13.15) and bhūdina/bhūdivasa (13.16 to 13.21) literally mean ``Earth days'', Brahmagupta's term for civil (sāvana) days.}
\NotesEnd
\VerseBi{13.15}{\SA{गुणमधिमासकशेषं} \SA{युगकुदिनैरवमशेषमधिमासैः} \SA{।}\\
\SA{तद्युतिरिन्दुदिनहृताधिमासशेषं} \SA{स्फुटं} \SA{भवति} \mbox{\SA{॥}~\SA{१५}~\SA{॥}}}{Multiply the intercalary-month remainder by the civil days of a yuga, and multiply the omitted-lunar-day remainder by the intercalary months. Divide their sum by the lunar days. The result is the true intercalary-month remainder.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{अधिमासशेषं} \SA{स्फुटं} \SA{भवति} (\emph{The result is the true intercalary-month remainder})}{From d\_l A = a L + r\_a and d\_c L = d\_l C + r\_o, eliminating d\_l gives d\_c A = a C + (r\_a C + r\_o A)/L, converting r\_a to the exact integer remainder of d\_c A modulo civil days C and yielding d\_c in 13.16.}
\NotesEnd
\VerseBi{13.16}{\SA{भूदिनगताधिमासकघातः} \SA{स्पष्टाधिमासशेषयुतः} \SA{।}\\
\SA{भक्तो} \SA{युगाधिमासैरहर्गणः} \SA{पूर्ववन्मध्याः} \mbox{\SA{॥}~\SA{१६}~\SA{॥}}}{Multiply the civil days by the elapsed intercalary months, add the true intercalary-month remainder, and divide by the intercalary months of a yuga. That gives the number of days elapsed, and you find the mean planets as before.}
\VerseBi{13.17}{\SA{भूदिनगतावमवधः} \SA{स्वशेषयुक्तो} \SA{युगावमविभक्तः} \SA{।}\\
\SA{लब्धं} \SA{भवति} \SA{द्युगणो} \SA{युगयातो} \SA{मध्यमाः} \SA{प्राग्वत्} \mbox{\SA{॥}~\SA{१७}~\SA{॥}}}{Multiply the civil days by the elapsed omitted lunar days, add their own remainder, and divide by the omitted lunar days of a yuga. The quotient is the number of days elapsed in the yuga, and you find the mean planets as before.}
\VerseBi{13.18}{\SA{युगगतशशिमासवधाद्रविमासाप्तं} \SA{दिनीकृतं} \SA{सदिनम्} \SA{।}\\
\SA{भूदिनगुणितं} \SA{शशिदिनहृतमाप्तमहर्गणः} \SA{सैकः} \mbox{\SA{॥}~\SA{१८}~\SA{॥}}}{Multiply the elapsed months of the yuga by the lunar months and divide by the solar months. Convert the quotient to days and add the days. Multiply by the civil days and divide by the lunar days. That quotient plus 1 is the number of days elapsed.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{युगगत} (\emph{the elapsed months of the yuga})}{Literally ``what has elapsed of the yuga''; dividing by solar months and converting the quotient to days shows it is the elapsed solar months (elapsed years times 12 plus elapsed months).}
\NoteItem{Ink}{MATH}{\SA{आप्तमहर्गणः} \SA{सैकः} (\emph{That quotient plus 1 is the number of days elapsed})}{Since d\_c = d\_l - floor(d\_l O / L) while floor(d\_l C / L) = floor(d\_l - o - r\_o/L) = d\_c - 1 whenever r\_o > 0, adding 1 holds only when the division leaves a nonzero remainder (not when r\_o = 0). Computing lunar months before adding current days also assumes no intercalary month finishes partway through the current month.}
\NotesEnd
\VerseBi{13.19}{\SA{गतदिवसाः} \SA{पृथगधिमासकगुणिता} \SA{रविदिनाप्तमासदिनैः} \SA{।}\\
\SA{सहिताः} \SA{पृथगवमगुणाः} \SA{शशिदिवसाप्तोनका} \SA{द्युगणः} \mbox{\SA{॥}~\SA{१९}~\SA{॥}}}{Set down the elapsed days in two places. Multiply one copy by the intercalary months, divide by the solar days, and add the days of the resulting months to the other copy. Set that sum in two places. Multiply one copy by the omitted lunar days, divide by the lunar days, and subtract the quotient from the other copy. The result is the number of days elapsed.}
\VerseBi{13.20}{\SA{गुणिताद्युगाधिमा}\allowbreak{}\SA{सैर्युगभूदिव}\allowbreak{}\SA{सैर्हृतादवमशेषात्} \SA{।}\\
\SA{फलयुक्तमधिकमासकशेषं} \SA{मध्यावतोऽर्केन्दू} \mbox{\SA{॥}~\SA{२०}~\SA{॥}}}{Multiply the omitted-lunar-day remainder by the intercalary months of a yuga and divide by the civil days of a yuga. Add the quotient to the intercalary-month remainder. From this you get the mean Sun and Moon.}
\VerseBi{13.21}{\SA{अधिमासावमशेषे} \SA{युगशशिभूदिनहृते} \SA{पृथग्लब्धे} \SA{।}\\
\SA{मासदिनाद्ये} \SA{स्थाप्ये} \SA{गतमासदिनानि} \SA{चैत्रादेः} \mbox{\SA{॥}~\SA{२१}~\SA{॥}}}{Divide the intercalary-month remainder by the lunar days of a yuga and the omitted-lunar-day remainder by the civil days of a yuga. Set down the two separate quotients in months and smaller parts, and in days and smaller parts, respectively. Take the elapsed months and days from Caitra.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{चैत्रादेः} (\emph{from Caitra})}{Caitra is the first lunar month of the year, starting around the vernal equinox when the Sun enters Aries.}
\NoteItem{Ink}{MATH}{\SA{मासदिनाद्ये} \SA{स्थाप्ये} (\emph{in months and smaller parts, and in days and smaller parts, respectively})}{Because 1 mean solar month equals 1 sign (30 degrees) and 1 mean solar day equals 1 degree, expressing r\_a*/L in months (signs) and r\_o/C in days (degrees) lets 13.22 compute the mean Sun as (d + q\_o) - q\_a and the mean Moon as 13(d + q\_o) - q\_a directly without the ahargaṇa.}
\NotesEnd
\VerseBi{13.22}{\SA{अवमावशेषलब्ध्या} \SA{सहितानि} \SA{पृथक्} \SA{त्रयोदशगुणानि} \SA{।}\\
\SA{अधिमासशेषलब्ध्या} \SA{हीनानि} \SA{पृथग्रविशशाङ्कौ} \mbox{\SA{॥}~\SA{२२}~\SA{॥}}}{Add the quotient of the omitted-lunar-day remainder to them, set the sum in two places, and multiply one copy by 13. Subtract the quotient of the intercalary-month remainder from each copy separately. Those two are the Sun and the Moon.}
\VerseBi{13.23}{\SA{गतमासदिनावमशेषलब्धियोगात्} \SA{त्रयोदशगुणाच्च} \SA{।}\\
\SA{अधिमासशेषलब्ध्या} \SA{रविचन्द्रोच्चे} \SA{युते} \SA{शोध्ये} \mbox{\SA{॥}~\SA{२३}~\SA{॥}}}{Take the sum of the elapsed months and days and the quotient of the omitted-lunar-day remainder, and also take that sum multiplied by 13. Increase the slow apogees of the Sun and the Moon by the quotient of the intercalary-month remainder, and subtract them respectively from those two quantities.}
\VerseBi{13.24}{\SA{केन्द्रे} \SA{पृथक्} \SA{फले} \SA{द्वादशोद्धृते} \SA{व्यस्तमृणधनं} \SA{सौरम्} \SA{।}\\
\SA{अनुलोममैन्दवं} \SA{मासदिनावमशेषलब्धियुतौ} \mbox{\SA{॥}~\SA{२४}~\SA{॥}}}{Those two are the anomalies. Divide their two separate corrections by 12. Apply the solar one with its negative or positive sign reversed, and the lunar one directly, to the sum of the months and days and the quotient of the omitted-lunar-day remainder.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ऋणधनम्} (\emph{negative or positive sign})}{Literally ``debt and wealth'', Brahmagupta's terms for negative (ṛṇa) and positive (dhana).}
\NoteItem{Ink}{MATH}{\SA{फले} \SA{द्वादशोद्धृते} \SA{व्यस्तमृणधनं} \SA{सौरम्} \SA{।} \SA{अनुलोममैन्दवं} \SA{मासदिनावमशेषलब्धियुतौ} (\emph{Divide their two separate corrections by 12. Apply the solar one with its negative or positive sign reversed, and the lunar one directly, to the sum of the months and days and the quotient of the omitted-lunar-day remainder.})}{phale means the slow corrections from the anomalies in 13.23. Since (mean Moon - mean Sun)/12 = d + q\_o (with q\_a canceling) and 1 lunar day equals 12 degrees of elongation, applying +Delta\_Moon/12 - Delta\_Sun/12 to d + q\_o and dropping full months yields the true lunar day asked for in 13.04.}
\NotesEnd
\VerseBi{13.25}{\SA{तिथिविकलषष्टि}\allowbreak{}\SA{घाताद्रविहृत}\allowbreak{}\SA{भुक्त्यन्तराप्तघटिकासु} \SA{।}\\
\SA{देशान्तरमनुलोमं} \SA{भुजान्तरं} \SA{चार्कफलमसवः} \mbox{\SA{॥}~\SA{२५}~\SA{॥}}}{Multiply the fractional part of the lunar day by 60, and divide by the difference of the daily motions divided by 12. To the resulting ghaṭikās, apply directly the difference of longitude and the base-difference correction, which is the Sun's correction in prāṇas.}
\NotesBegin
\NoteItem{Sea}{TERM}{ravihṛta (\emph{divided by 12})}{ravi (``Sun'') is a bhūtasaṃkhyā word for 12 (the twelve Ādityas); dividing the difference of the Moon's and Sun's daily motions (in degrees per day) by 12 gives the rate in lunar days per civil day.}
\NoteItem{Sea}{TERM}{tithivikala (\emph{the fractional part of the lunar day})}{Literally the incomplete or fractional lunar day (below one whole lunar day, obtained from the equation-corrected sum in 13.24); multiplying by 60 and dividing by (v\_M - v\_S)/12 converts it to ghaṭikās.}
\NoteItem{Sea}{TERM}{bhujāntaram (\emph{the base-difference correction})}{The eccentricity component of the equation of time, arising from the Sun's slow correction (equation of center); because 1 circle = 21,600 minutes of arc and 1 day = 21,600 prāṇas, the Sun's slow correction in minutes of arc equals the time correction in prāṇas (asavaḥ). Sudhākara Dvivedī (read from the page image, p. 233) instead takes asavaḥ as a separate third correction for ascensional difference (carāsavaḥ) to shift from equatorial to local sunrise.}
\NotesEnd
\VerseBi{13.26}{\SA{अवमविकलं} \SA{नु} \SA{सावनमेभिः} \SA{परिकल्पितं} \SA{यतश्चान्द्रम्} \SA{।}\\
\SA{नार्यभटाद्यैः} \SA{प्रश्नो} \SA{मध्यान्यत्वात्} \SA{ततो} \SA{ज्ञातः} \mbox{\SA{॥}~\SA{२६}~\SA{॥}}}{The fractional part of an omitted lunar day is in fact civil. Because they supposed it to be lunar, the mean positions came out different, and so Āryabhaṭa and the others did not know this problem.}
\NotesBegin
\NoteItem{Ink}{MATH}{avamavikalaṃ nu sāvanam ebhiḥ parikalpitaṃ yataś cāndram (\emph{The fractional part of an omitted lunar day is in fact civil. Because they supposed it to be lunar})}{From D\_L * A = q * C\_lun + r and D = D\_L - q, the exact civil time of lunar day D\_L is D - r/C\_lun, so the fractional omitted lunar day r/C\_lun is civil (sāvana). Converting it to lunar days gives (r/C\_lun)*(C\_lun/C\_civ) = r/C\_civ (used in 13.21-13.24). Supposing r/C\_lun to be already lunar omits that conversion and shifts the mean positions. Sudhākara Dvivedī (read from the page image, p. 234) confirms nu; the 1497 MS and 1966 edition read na (``not supposed by them to be civil''), and the 1497 MS slips in writing tato 'jñātaḥ with an extra avagraha.}
\NotesEnd
\VerseBi{13.27}{\SA{ज्ञातभगणादिभुक्तं} \SA{सविकलमिष्टयुगभगणसङ्गुणितम्} \SA{।}\\
\SA{ज्ञातयुगभगणभक्तं} \SA{मध्यो} \SA{भगणादिफलमिष्टः} \mbox{\SA{॥}~\SA{२७}~\SA{॥}}}{Take the elapsed revolutions and so on, down to seconds, of a known planet. Multiply by the revolutions in a yuga of the desired planet, and divide by the revolutions in a yuga of the known planet. The result, in revolutions and so on, is the mean position of the desired planet.}
\VerseBi{13.28}{\SA{इष्टाहतभक्तानां} \SA{द्व्यादीनां} \SA{संयुतेर्द्वयोरथवा} \SA{।}\\
\SA{इष्टगुणकारगु}\allowbreak{}\SA{णयोर्विभक्तयो}\allowbreak{}\SA{र्वाऽन्तरादथवा} \mbox{\SA{॥}~\SA{२८}~\SA{॥}}}{You also get it from the sum of two or more planets multiplied or divided by chosen numbers, or from the difference of two planets multiplied by chosen multipliers or divided by chosen numbers.}
\NotesBegin
\NoteItem{Ink}{MATH}{saṃyuter dvayor athavā ... antarād (\emph{from the sum of two or more planets})}{Continues the rule of 13.27: multiply the given linear combination sum(c\_i B\_i) or c\_1 B\_1 - c\_2 B\_2 by the desired planet's yuga revolutions and divide by the corresponding combination of yuga revolutions sum(c\_i R\_i) or c\_1 R\_1 - c\_2 R\_2.}
\NotesEnd
\VerseBi{13.29}{\SA{ज्ञातैकभगणभुक्तिस्तद्भगणाप्ता} \SA{तदिष्टभगणेभ्यः} \SA{।}\\
\SA{भगणादि} \SA{सविकलं} \SA{सविकलेष्टभगणादिगुणमिष्टः} \mbox{\SA{॥}~\SA{२९}~\SA{॥}}}{Divide the revolutions of the desired planet by the revolutions of the known planet to get its motion during one revolution of the known planet, in revolutions and so on, down to seconds. Multiply that by the chosen revolutions and so on, down to seconds. The result is the mean position of the desired planet.}
\NotesBegin
\NoteItem{Sea}{TERM}{jñātaikabhagaṇabhuktiḥ (\emph{its motion during one revolution of the known planet})}{Here bhukti is not daily motion but the desired planet's motion R\_des/R\_known during one revolution of the known planet.}
\NoteItem{Ink}{MATH}{savikaleṣṭabhagaṇādiguṇam (\emph{Multiply that by the chosen revolutions and so on, down to seconds})}{Here iṣṭa refers to the known planet's elapsed revolutions (down to seconds) at the chosen time, whereas iṣṭa in the first half and at the end refers to the desired planet: B\_des = (R\_des/R\_known) * B\_known.}
\NotesEnd
\VerseBi{13.30}{\SA{शशिदिनगुणं} \SA{सविकलं} \SA{यद्भुक्तं} \SA{मण्डलादि} \SA{तद्भगणैः} \SA{।}\\
\SA{विभजेत्} \SA{फलं} \SA{सविकला}- \SA{स्तिथयः} \SA{प्राग्वत्} \SA{स्फुटीकरणम्} \mbox{\SA{॥}~\SA{३०}~\SA{॥}}}{Multiply the traversed revolutions and so on, down to seconds, by the lunar days, and divide by that planet's revolutions. The result is the lunar days down to seconds. Make them true as before.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{यद्भुक्तं} (\emph{traversed})}{Multiplying a planet's traversed revolutions B by the lunar days of a yuga and dividing by its revolutions R gives the mean elapsed lunar days (the 1902 print misprinted bhaktam for bhuktam and sphuṭokaraṇam for sphuṭīkaraṇam).}
\NotesEnd
\VerseBi{13.31}{\SA{पातेन्दुयोगलब्धौ} \SA{कृत्वा} \SA{देशान्तराद्यमनुलोमम्} \SA{।}\\
\SA{विक्षेपोऽस्मात्} \SA{सूर्यादिभिर्विनेन्दुग्रहणमेवम्} \mbox{\SA{॥}~\SA{३१}~\SA{॥}}}{Apply directly the difference of longitude and the rest to the result for the sum of the node and the Moon. From this you get the latitude. In this way you calculate a lunar eclipse without the Sun and the rest.}
\NotesBegin
\NoteItem{Ink}{MATH}{pātenduyogalabdhau kṛtvā deśāntarādyam (\emph{Apply directly the difference of longitude and the rest to the result for the sum of the node and the Moon})}{Because the lunar node moves retrograde, its positive backward longitude is added to the Moon's direct longitude to give the argument of latitude, from which latitude follows. ``And the rest'' (ādyam) covers the base-difference correction and the Moon's slow correction.}
\NotesEnd
\VerseBi{13.32}{\SA{कुदिनहृतमवमशेषं} \SA{द्वादशभिर्गुणितमाप्तमंशाद्यम्} \SA{।}\\
\SA{द्वादशगुणतिथ्यंशैर्युतं} \SA{धनं} \SA{भास्करे} \SA{चन्द्रः} \mbox{\SA{॥}~\SA{३२}~\SA{॥}}}{Divide the remainder of the omitted lunar days by the civil days, and multiply by 12. The quotient is in degrees and so on. Add it to the lunar days multiplied by 12 in degrees, and add that sum to the Sun. You get the Moon.}
\NotesBegin
\NoteItem{Sea}{TERM}{kudinahṛtam (\emph{divided by the civil days})}{kudina (literally ``Earth-days'', like bhūdina in 13.33 and 13.38) means civil days in the kalpa or yuga. With D\_L * A = q * C\_lun + r and D = D\_L - q, exact elongation is 12 degrees times (D\_L + r/C\_civ).}
\NotesEnd
\VerseBi{13.33}{\SA{द्युगणं} \SA{युगाधिमासैर्गुणितं} \SA{युगभूदिनैर्भजेल्लब्धम्} \SA{।}\\
\SA{भगणादि} \SA{मध्यमार्कत्रयोदशगुणाधिकं} \SA{चन्द्रः} \mbox{\SA{॥}~\SA{३३}~\SA{॥}}}{Multiply the number of days elapsed by the intercalary months in a yuga, and divide by the civil days in a yuga. Take the quotient in revolutions and so on, and add 13 times the mean Sun. That gives the Moon.}
\NotesBegin
\NoteItem{Ink}{MATH}{madhyamārkatrayodaśaguṇādhikam (\emph{add 13 times the mean Sun})}{Follows from R\_Moon = R\_Sun + M\_lun = 13 * R\_Sun + Adh, so B\_Moon = 13 * B\_Sun + D * Adh / C\_civ.}
\NotesEnd
\VerseBi{13.34}{\SA{इष्टगुणकारगुणितग्रहभगणैक्यान्तरं} \SA{यथाऽभिहितम्} \SA{।}\\
\SA{कृत्वा} \SA{कुदिनैर्विभजेत्} \SA{शेषोनयुतानि} \SA{कुदिनानि} \mbox{\SA{॥}~\SA{३४}~\SA{॥}}}{Form the sum or difference of the revolutions of planets multiplied by chosen multipliers, as stated, and divide it by the civil days. Take the civil days diminished or increased by the remainder.}
\VerseBi{13.35}{\SA{यद्यन्यभगणलब्धं} \SA{धनर्णमिष्टग्रहस्य} \SA{युगभगणैः} \SA{।}\\
\SA{अन्यफलमृणधनं} \SA{चेदूनयुतान्यन्ययुगभगणाः} \mbox{\SA{॥}~\SA{३५}~\SA{॥}}}{Diminish them if the result from the other revolutions is positive, or increase them if it is negative. Then diminish them by the revolutions in a yuga of the desired planet if the other result is negative, or increase them if it is positive. That gives the other revolutions in a yuga.}
\NotesBegin
\NoteItem{Ink}{MATH}{yady anyabhagaṇalabdhaṃ dhanarṇam ... ūnayutāny anyayugabhagaṇāḥ (\emph{That gives the other revolutions in a yuga})}{With remainder r = N mod C from the linear combination N in 13.34 (verified against Sudhākara Dvivedī, read from the page image, pp. 237-238): when the other result is positive, R' = (C - r) + R\_des satisfies L(N) + L(R') = L(R\_des) (mod 1 rev); when the other result is negative, R' = (C + r) - R\_des satisfies L(N) - L(R') = L(R\_des) (mod 1 rev).}
\NotesEnd
\VerseBi{13.36}{\SA{भदिनानि} \SA{ग्रहभगणैरूनानि} \SA{भवन्ति} \SA{सावनदिनानि} \SA{।}\\
\SA{इष्टाश्विन्यौदयिकाः} \SA{स्वसावनैः} \SA{पूर्ववन्मध्याः} \mbox{\SA{॥}~\SA{३६}~\SA{॥}}}{Sidereal days diminished by a planet's revolutions become its civil days. Calculate mean positions at the rising of a chosen planet or of Aśvinī as before, using its own civil days.}
\NotesBegin
\NoteItem{Ink}{MATH}{iṣṭāśvinyaudayikāḥ svasāvanaiḥ (\emph{at the rising of a chosen planet or of Aśvinī as before, using its own civil days})}{A body's own civil days (svasāvana) are its diurnal risings in a yuga or kalpa: D\_sid - R for a direct planet, and D\_sid itself for the fixed asterism Aśvinī (R = 0).}
\NotesEnd
\VerseBi{13.37}{\SA{रविभगणाप्तं} \SA{लिप्तादि} \SA{सविकलं} \SA{ज्ञेयमण्डलेभ्यो} \SA{यत्} \SA{।}\\
\SA{मध्यार्कसविकलकलासंगुणितं} \SA{ज्ञेयमध्यकलाः} \mbox{\SA{॥}~\SA{३७}~\SA{॥}}}{Divide the revolutions of the planet to be found by the revolutions of the Sun, in minutes and so on, down to seconds. Multiply that result by the mean Sun's minutes with seconds. That gives the mean minutes of the planet to be found.}
\NotesBegin
\NoteItem{Ink}{MATH}{madhyārkasavikalakalāsaṅguṇitam (\emph{Multiply that result by the mean Sun's minutes with seconds})}{R\_des/R\_Sun gives the planet's motion in minutes (and seconds) per minute of the Sun; the mean Sun's total elapsed minutes (including elapsed revolutions) must be used.}
\NotesEnd
\VerseBi{13.38}{\SA{इष्टभगणोनभूदिनशेषैर्भगणैः} \SA{कृतो} \SA{ग्रहो} \SA{मध्यः} \SA{।}\\
\SA{अनुलोमगो} \SA{विलोमो} \SA{विलोमगो} \SA{वाऽनुलोमगतिः} \mbox{\SA{॥}~\SA{३८}~\SA{॥}}}{Calculate a mean planet using as its revolutions what remains of the civil days after subtracting the desired planet's revolutions. A direct-moving planet becomes retrograde, and a retrograde-moving planet moves direct.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{कृतो} \SA{ग्रहो} \SA{मध्यः} (\emph{Calculate a mean planet})}{The 1497 MS restores graho (``planet'') and the full 30-mora āryā first half, omitted in the 1902 and 1966 prints.}
\NoteItem{Sea}{TERM}{\SA{अनुलोमगो} \SA{विलोमो} \SA{विलोमगो} \SA{वाऽनुलोमगतिः} (\emph{A direct-moving planet becomes retrograde, and a retrograde-moving planet moves direct})}{anuloma (``in forward order of the signs'') and viloma (``in reverse order''): since D*(C - R)/C = D - D*R/C = -D*R/C (mod 1 rev), replacing R by C - R reverses the motion (turning the retrograde lunar node into a direct longitude).}
\NotesEnd
\VerseBi{13.39}{\SA{द्युगणोनकुदिनशेषैर्भगणैरनुलोमगो} \SA{विलोमगतिः} \SA{।}\\
\SA{भवति} \SA{विलोमो} \SA{मध्योऽनुलोमगो} \SA{वा} \SA{कृतः} \SA{प्राग्वत्} \mbox{\SA{॥}~\SA{३९}~\SA{॥}}}{Calculate a mean planet as before, using what remains of the civil days after subtracting the number of days elapsed, together with the planet's revolutions. A direct-moving mean planet moves retrograde, and a retrograde one moves direct.}
\VerseBi{13.40}{\SA{कल्पदिनसप्तकवधात्} \SA{कल्पगताहर्गणोनकाच्छेषात्} \SA{।}\\
\SA{सप्तहृताद्दिनवारः} \SA{शेषः} \SA{शन्यादिको} \SA{भवति} \mbox{\SA{॥}~\SA{४०}~\SA{॥}}}{Multiply the days in a kalpa by 7, and subtract the number of days elapsed in the kalpa. Divide what remains by 7. The remainder gives the weekday, beginning with Saturn.}
\NotesBegin
\NoteItem{Ink}{MATH}{kalpadinasaptakavadhāt ... śanyādiko bhavati (\emph{The remainder gives the weekday, beginning with Saturn})}{Brahmagupta's kalpa has 1,\allowbreak 577,\allowbreak 916,\allowbreak 450,\allowbreak 000 civil days (= 2 mod 7), so multiplying by 7 ensures an exact multiple of 7 greater than D. Because D is subtracted from 7*C = 0 (mod 7), the remainder counts weekdays in reverse order (unstated in the verse): 1 = Saturday, 2 = Friday, 3 = Thursday, 4 = Wednesday, 5 = Tuesday, 6 = Monday, 0 = Sunday.}
\NotesEnd
\VerseBi{13.41}{\SA{व्यतिपातवैधृतान्यर्कचन्द्रभगणा} \SA{युता} \SA{द्विसङ्गुणिताः} \SA{।}\\
\SA{गुरुवर्षाणि} \SA{गृहयुता} \SA{द्वादशगुणिता} \SA{गुरोर्भगणाः} \mbox{\SA{॥}~\SA{४१}~\SA{॥}}}{The revolutions of the Sun and the Moon added together and multiplied by 2 give the vyatipātas and vaidhṛtas. Jupiter's revolutions multiplied by 12 and increased by its signs give the years of Jupiter.}
\NotesBegin
\NoteItem{Ink}{MATH}{gṛhayutā dvādaśaguṇitā guror bhagaṇāḥ (\emph{Jupiter's revolutions multiplied by 12 and increased by its signs})}{One Jovian year is Jupiter's motion through one sign (gṛha, 30 degrees), so elapsed Jovian years equal 12 * (elapsed revolutions) + (elapsed signs); over a complete yuga or kalpa the extra signs are 0.}
\NotesEnd
\VerseBi{13.42}{\SA{स्वोच्चग्रहयुगभगणा} \SA{विशेषिताः} \SA{स्वोच्चनीचपरिवर्त्ताः} \SA{।}\\
\SA{भगणान्तरं} \SA{द्वियोगाः} \SA{कार्यास्त्रैराशिकेन} \SA{गताः} \mbox{\SA{॥}~\SA{४२}~\SA{॥}}}{The difference between the revolutions in a yuga of a planet and those of its own apogee gives the revolutions of its apogee and perigee. The difference between the revolutions of two planets gives their conjunctions. Find the elapsed ones by the rule of three.}
\NotesBegin
\NoteItem{Ink}{MATH}{bhagaṇāntaraṃ dviyogāḥ (\emph{The difference between the revolutions of two planets gives their conjunctions})}{Assumes both planets move direct; for one direct and one retrograde body (such as the Moon and its node), their revolutions are added. svoccanīcaparivarttāḥ (``revolutions of its apogee and perigee'') are the planet's anomalistic or epicyclic cycles.}
\NotesEnd
\VerseBi{13.43}{\SA{द्युगणात्} \SA{त्रिंशद्भक्ताद्यल्लब्धं} \SA{द्विगुणितं} \SA{सरूपं} \SA{तत्} \SA{।}\\
\SA{सप्तविभक्तं} \SA{शेषः} \SA{सावनमासाधिपोऽर्कादिः} \mbox{\SA{॥}~\SA{४३}~\SA{॥}}}{Divide the number of days elapsed by 30, double the quotient, add 1, and divide by 7. The remainder is the lord of the civil month, beginning with the Sun.}
\VerseBi{13.44}{\SA{षष्टिशतत्रयभक्तात्} \SA{कल्पगताहर्गणात्} \SA{फलं} \SA{त्रिगुणम्} \SA{।}\\
\SA{सैकं} \SA{सप्तविभक्तं} \SA{सावनवर्षाधिपोऽर्कादिः} \mbox{\SA{॥}~\SA{४४}~\SA{॥}}}{Divide the number of days elapsed in the kalpa by 360, multiply the quotient by 3, add 1, and divide by 7. The remainder is the lord of the civil year, beginning with the Sun.}
\VerseBi{13.45}{\SA{अर्कोनलग्नहोराः} \SA{पञ्चगुणाः} \SA{सविकला} \SA{यदि} \SA{सरूपाः} \SA{।}\\
\SA{सप्तविभक्ताः} \SA{शेषो} \SA{दिनाधिपात्} \SA{कालहोरेशः} \mbox{\SA{॥}~\SA{४५}~\SA{॥}}}{Take the horās of the ascendant minus the Sun, and multiply them by 5. If they have seconds, add 1. Divide by 7. The remainder, counted from the lord of the day, is the lord of the planetary hour.}
\NotesBegin
\NoteItem{Sea}{TERM}{arkonalagnahorāḥ (\emph{horās})}{One horā is half a zodiacal sign (15 degrees, one-twenty-fourth of the ecliptic), corresponding to one planetary hour (kālahorā).}
\NoteItem{Ink}{MATH}{pañcaguṇāḥ savikalā yadi sarūpāḥ (\emph{multiply them by 5. If they have seconds, add 1})}{Only the whole elapsed horās h are multiplied by 5. For 1-indexed weekday counting from the lord of the day (1 = lord of the day, 6 = 6th weekday, etc.), 5h + 1 (mod 7) gives the lord of hour h + 1 when the fractional part is nonzero. At an exact integer boundary (no seconds), omitting +1 gives 5h (mod 7), which equals the starting hour h + 1 only under 0-indexed counting (0 = lord of the day), not under 1-indexed counting, and never equals the ending hour 5(h - 1) + 1. Under consistent 1-indexed counting, +1 is needed unconditionally.}
\NotesEnd
\VerseBi{13.46}{\SA{त्रिचतुरनन्तरषष्ठाः} \SA{सावनमासाब्ददिवसहोरेशाः} \SA{।}\\
\SA{दिनगतघटिका} \SA{द्विगुणाः} \SA{पञ्चहृता} \SA{वाऽन्यमतमेतत्} \mbox{\SA{॥}~\SA{४६}~\SA{॥}}}{The lords of the civil month, year, day, and planetary hour are the third, fourth, next, and sixth. Or double the elapsed ghaṭikās of the day and divide by 5. That is another view.}
\NotesBegin
\NoteItem{Ink}{MATH}{tricaturanantaraṣaṣṭhāḥ (\emph{the third, fourth, next, and sixth})}{Counted inclusively in weekday order from the previous lord, successive civil months (30 = 2 mod 7), years (360 = 3 mod 7), days (1), and hours (5 mod 7) advance to the 3rd, 4th, 2nd (next), and 6th weekday. Because 1 day = 60 ghaṭikās = 24 hours, 2 * ghaṭikās / 5 gives elapsed equal hours of 2.5 ghaṭikās each, as an alternative to the 15-degree ecliptic horās of 13.45.}
\NotesEnd
\VerseBi{13.47}{\SA{गच्छधनमिष्टगुणितैर्धनैर्युतोनं} \SA{पृथक्} \SA{पृथक्} \SA{सहितम्} \SA{।}\\
\SA{गुणकयुतोनपदहृतं} \SA{सर्वधनमतोऽवशेषाणि} \mbox{\SA{॥}~\SA{४७}~\SA{॥}}}{Take the total sum of the terms increased or diminished separately by each individual quantity multiplied by a chosen multiplier, and add those separate results together. Divide by the number of terms increased or diminished by the multiplier. That gives the total sum, and from it you get the individual quantities.}
\NotesBegin
\NoteItem{Sea}{TERM}{gacchadhanam (\emph{the total sum of the terms})}{Here dhana means quantity, share, or sum (not ``positive''), and avaśeṣāṇi (literally ``remainders'') are the individual quantities recovered from the total sum S.}
\NoteItem{Ink}{MATH}{guṇakayutonapadahṛtam (\emph{Divide by the number of terms increased or diminished by the multiplier})}{Given a\_i = S +/- k*x\_i for i = 1..n (same multiplier k for all terms), sum(a\_i) = (n +/- k)*S, so dividing by n +/- k gives S, and each x\_i = |a\_i - S|/k. In the subtraction case k must not equal n (otherwise n - k = 0 and the system is indeterminate).}
\NotesEnd
\VerseBi{13.48}{\SA{मध्योत्तरमेकोनार्यापञ्चाशत्} \SA{त्रयोदशोऽध्यायः} \SA{।}\\
\SA{ज्ञात्वैवं} \SA{तन्त्रविदामाचार्यो} \SA{भवति} \SA{मध्यगतौ} \mbox{\SA{॥}~\SA{४८}~\SA{॥}}}{This thirteenth chapter, the supplement on mean motions, has 49 āryā verses. Once you know this, you become a master of mean motion among those who know the treatises.}
\NotesBegin
\NoteItem{Ochre}{SLIP}{48 (verse number) (\emph{49 āryā verses})}{1902 print numbering slip (read from the page image, pp. 224-225, 244): the 1902 edition omitted verse 13.4a and shifted all later numbers down by 1. Both the 1497 MS and 1966 edition keep all 49 verses and number this closing verse 49, matching Brahmagupta's stated count (ekonāryāpañcāśat) and our text with 13.4a restored.}
\NotesEnd
\BGChapter{14}{CHAPTER 14}{\SA{स्फुटगत्युत्तर}}{Sphuṭagatyuttara}{Supplement on True Motions}{Additional rules on eccentric orbits, rational Sine and inverse Sine approximations, sign ingresses, vyatipāta and vaidhṛta, and the asterism Abhijit.}{Ch. 14 · True Motions Supp.}
\VerseBi{14.1}{\SA{भुजभागैः} \SA{कोटिज्यां} \SA{कोट्यंशैर्यः} \SA{करोति} \SA{बाहुज्याम्} \SA{।}\\
\SA{कोटिं} \SA{भुजेन} \SA{बाहुं} \SA{कोट्या} \SA{वा} \SA{स्फुटगतिज्ञः} \SA{सः} \mbox{\SA{॥}~\SA{१}~\SA{॥}}}{Whoever finds the Cosine from the degrees of the base, the Sine of the base from the degrees of the upright, or the upright from the base and the base from the upright, knows true motion.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{कोटिं} \SA{भुजेन} \SA{बाहुं} \SA{कोट्या} (\emph{the upright from the base and the base from the upright})}{Here upright and base refer to the Cosine and the Sine of the base (the legs of the right triangle with hypotenuse Radius), as answered in 14.07.}
\NotesEnd
\VerseBi{14.2}{\SA{परमफलकेन्द्रविद्यः} \SA{करोति} \SA{कोटिज्यया} \SA{स्फुटं} \SA{कर्णम्} \SA{।}\\
\SA{कर्णात्} \SA{कोटिं} \SA{कोट्या} \SA{बाहुं} \SA{वा} \SA{स्फुटगतिज्ञः} \SA{सः} \mbox{\SA{॥}~\SA{२}~\SA{॥}}}{Whoever knows the greatest correction and the anomaly and finds the true hypotenuse from the Cosine, or finds the upright from the hypotenuse and the base from the upright, knows true motion.}
\VerseBi{14.3}{\SA{केन्द्रभुजकोटिजीवापरमफलज्ञः} \SA{करोति} \SA{यः} \SA{कर्णम्} \SA{।}\\
\SA{स्वोच्चं} \SA{स्वफलस्पष्टं} \SA{करोति} \SA{यः} \SA{स्फुटगतिज्ञः} \SA{सः} \mbox{\SA{॥}~\SA{३}~\SA{॥}}}{Whoever knows the Sine of the base and the Cosine of the anomaly along with the greatest correction and finds the hypotenuse, or whoever makes a planet's apogee true with its own correction, knows true motion.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{स्वोच्चं} \SA{स्वफलस्पष्टं} (\emph{makes a planet's apogee true with its own correction})}{Refers to the eccentric-circle method of 14.15-14.18, which finds the true planet by adding or subtracting the geocentric anomaly directly to or from the apogee instead of correcting the mean planet.}
\NotesEnd
\VerseBi{14.4}{\SA{द्युगणात्} \SA{स्फुटं} \SA{ग्रहं} \SA{यो} \SA{भुजकोटिज्ये} \SA{फले} \SA{विना} \SA{ज्याभिः} \SA{।}\\
\SA{ज्याभिर्विना} \SA{फलधनुः} \SA{करोति} \SA{वा} \SA{स्फुटगतिज्ञः} \SA{सः} \mbox{\SA{॥}~\SA{४}~\SA{॥}}}{Whoever finds the true planet from the number of days elapsed, or finds the Sine of the base, the Cosine, and their two results without Sines, or finds the arc of a correction without Sines, knows true motion.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{विना} \SA{ज्याभिः} (\emph{without Sines})}{Means without a table of Sines, using the direct rational approximations in 14.23-14.26.}
\NotesEnd
\VerseBi{14.5}{\SA{इष्टाश्विन्यौदयिकान्} \SA{करोति} \SA{यो} \SA{मध्यमान्} \SA{ग्रहान्} \SA{स्पष्टान्} \SA{।}\\
\SA{स्वोच्चस्फुटैर्ग्रहं} \SA{यः} \SA{करोति} \SA{वा} \SA{स्फुटगतिज्ञः} \SA{सः} \mbox{\SA{॥}~\SA{५}~\SA{॥}}}{Whoever makes true the mean planets reckoned at the rising of a chosen planet or of Aśvinī, or whoever finds the planet from its own apogees and true position, knows true motion.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{इष्टाश्विन्यौदयिकान्} (\emph{reckoned at the rising of a chosen planet or of Aśvinī})}{Mean planets calculated for the rising of a chosen planet (iṣṭa) or of the asterism Aśvinī (marking 0 degrees Aries), rather than for sunrise.}
\NoteItem{Ink}{MATH}{\SA{ग्रहं} (\emph{the planet})}{Here ``the planet'' means the mean planet, recovered from the apogees and true position by the iteration in 14.28.}
\NotesEnd
\VerseBi{14.6}{\SA{सङ्क्रान्तेराद्यन्तौ} \SA{ग्रहस्य} \SA{यो} \SA{राशिभतिथिकरणान्तान्} \SA{।}\\
\SA{व्यतिपाताद्यन्तौ} \SA{वा} \SA{यो} \SA{वेत्ति} \SA{स्फुटगतिज्ञः} \SA{सः} \mbox{\SA{॥}~\SA{६}~\SA{॥}}}{Whoever knows the beginning and end of a planet's crossing into a sign, the ends of a sign, an asterism, a lunar day, and a half lunar day, or the beginning and end of a vyatipāta, knows true motion.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{सङ्क्रान्तेराद्यन्तौ} (\emph{the beginning and end of a planet's crossing into a sign})}{Saṅkrānti is a planet's passage across a sign boundary, which has a beginning and an end because of the angular diameter of its disk.}
\NoteItem{Sea}{TERM}{\SA{व्यतिपाताद्यन्तौ} (\emph{the beginning and end of a vyatipāta})}{Vyatipāta is the time when the Sun and Moon have equal declinations on opposite sides of a solstice or equinox, having a beginning and an end because of their disks.}
\NotesEnd
\VerseBi{14.7}{\SA{व्यासदलमितरजीवा} \SA{भुजकोट्यंशोत्क्रमज्यया} \SA{हीनम्} \SA{।}\\
\SA{कोटिभुजज्याव्यासार्धकृतिविशेषात्} \SA{पदं} \SA{चान्या} \mbox{\SA{॥}~\SA{७}~\SA{॥}}}{Subtract the Versed Sine of the degrees of the base or of the upright from the Radius, and you get the other Sine. Take the square root of the difference between the squares of the Radius and of the Cosine or the Sine of the base, and you also get the other Sine.}
\VerseBi{14.8}{\SA{कोटिज्यया} \SA{द्विगुणयाऽन्त्यफलज्यागुणितया} \SA{युतोनायाः} \SA{।}\\
\SA{मृगकर्क्यादौ} \SA{त्रिज्यान्त्यफलकृतियुतेः} \SA{पदं} \SA{कर्णः} \mbox{\SA{॥}~\SA{८}~\SA{॥}}}{Add the squares of the Radius and of the extreme correction. Starting from Capricorn, add twice the Cosine multiplied by the Sine of the extreme correction, and starting from Cancer, subtract it. The square root is the hypotenuse.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अन्त्यफलज्या} (\emph{the Sine of the extreme correction})}{Antyaphala (literally ``end result'') is the correction at the end of a quadrant (90 degrees anomaly), equal to paramaphala (greatest correction). Its Sine is the epicycle radius r.}
\NoteItem{Sea}{TERM}{\SA{मृगकर्क्यादौ} (\emph{Starting from Capricorn ... starting from Cancer})}{Refers to the two halves of the anomaly: the six signs Capricorn through Gemini (quadrants 4 and 1, where distance exceeds sqrt(R\textasciicircum{}2 + r\textasciicircum{}2)) and Cancer through Sagittarius (quadrants 2 and 3).}
\NoteItem{Ink}{MATH}{\SA{त्रिज्यान्त्यफलकृतियुतेः} (\emph{the squares of the Radius and of the extreme correction})}{Here ``extreme correction'' stands for its Sine r (the epicycle radius), giving K = sqrt(R\textasciicircum{}2 + r\textasciicircum{}2 +- 2r * Cosine), which is the Law of Cosines in Indian trigonometric form.}
\NotesEnd
\VerseBi{14.9}{\SA{त्रिज्यान्त्यफलकृतियुतेः} \SA{कर्णकृतेश्चान्तरेऽवशेषं} \SA{यत्} \SA{।}\\
\SA{द्विगुणान्त्यफलहृतं} \SA{तत्} \SA{कोटिज्या} \SA{बाहुजीवाऽतः} \mbox{\SA{॥}~\SA{९}~\SA{॥}}}{Take the difference between the square of the hypotenuse and the sum of the squares of the Radius and the extreme correction. Divide what remains by twice the extreme correction, and you get the Cosine. From that you get the Sine of the base.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{द्विगुणान्त्यफलहृतं} (\emph{twice the extreme correction})}{As in 14.08, ``extreme correction'' stands for its Sine r (the epicycle radius), giving Cosine = |(R\textasciicircum{}2 + r\textasciicircum{}2) - K\textasciicircum{}2| / (2r), and then Sine(base) = sqrt(R\textasciicircum{}2 - Cosine\textasciicircum{}2) by 14.07.}
\NotesEnd
\VerseBi{14.10}{\SA{कक्षामण्डलतुल्य}\allowbreak{}\SA{प्रतिमण्डलम}\allowbreak{}\SA{ध्यमवनिमध्यात्} \SA{खे} \SA{।}\\
\SA{तत्स्वोच्चनीचवृत्त}\allowbreak{}\SA{व्यासार्धेऽभिमुखमुच्चस्य} \mbox{\SA{॥}~\SA{१०}~\SA{॥}}}{The center of the eccentric circle, which equals the orbit circle, lies in the sky toward the apogee, at a distance from the center of the Earth equal to the radius of its own epicycle.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{प्रतिमण्डल} (\emph{eccentric circle})}{Literally ``counter-circle'' or ``matching circle'', congruent to the concentric orbit circle (kakṣāmaṇḍala), with its center offset from the Earth's center toward the apogee by the epicycle radius r.}
\NotesEnd
\VerseBi{14.11}{\SA{प्रतिमण्डलस्य} \SA{परिधौ} \SA{मध्यमभुक्त्या} \SA{स्फुटग्रहो} \SA{भ्रमति} \SA{।}\\
\SA{मन्दोच्चादनुलोमं} \SA{शीघ्रात्} \SA{प्रतिलोममवनिस्थः} \mbox{\SA{॥}~\SA{११}~\SA{॥}}}{The true planet moves along the circumference of the eccentric circle at its mean daily motion, forward from the slow apogee and backward from the fast apogee. Someone standing on the Earth}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अनुलोमं} ... \SA{प्रतिलोमम्} (\emph{forward ... backward})}{Literally ``with the grain'' and ``against the grain'': increasing in longitude from the slow apogee, and decreasing in longitude relative to the faster-moving fast apogee.}
\NotesEnd
\VerseBi{14.12}{\SA{स्पष्टं} \SA{पश्यति} \SA{यस्मात्} \SA{मध्यादूनाधिकं} \SA{स्वकक्षायाम्} \SA{।}\\
\SA{तस्मात्} \SA{तदन्तरफलमृणं} \SA{धनं} \SA{वा} \SA{ग्रहे} \SA{मध्ये} \mbox{\SA{॥}~\SA{१२}~\SA{॥}}}{sees the true planet on its own orbit as less than or greater than the mean planet. Because of that, the correction equal to their difference is negative or positive on the mean planet.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ऋणं} \SA{धनं} \SA{वा} (\emph{negative or positive})}{Literally ``debt'' (ṛṇa) and ``wealth'' (dhana), aligned throughout as negative and positive, matching ``less than'' (ūna) and ``greater than'' (adhika) in order.}
\NotesEnd
\VerseBi{14.13}{\SA{अन्त्यफलज्याग्रात्} \SA{स्यात्} \SA{पदयोराद्यन्तयोरुपरि} \SA{कोटिः} \SA{।}\\
\SA{द्वितृतीययोरधस्तात्} \SA{तदन्तरैक्यं} \SA{ततः} \SA{कोटिः} \mbox{\SA{॥}~\SA{१३}~\SA{॥}}}{From the tip of the Sine of the extreme correction, the Cosine lies above in the first and last quadrants and below in the second and third. Their difference or sum is then the upright.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{कोटिः} (\emph{Cosine ... upright})}{The same Sanskrit word koṭi is used twice: first for the anomaly's Cosine measured from the eccentric center (the tip of the Sine of the extreme correction), and second for the resulting geocentric upright measured from the Earth's center.}
\NoteItem{Ink}{MATH}{\SA{तदन्तरैक्यं} (\emph{Their difference or sum})}{The compound puts ``difference'' before ``sum'', reversing the order of the preceding clauses: take the sum (r + Cosine) in the first and fourth quadrants (above) and the difference (|r - Cosine|) in the second and third (below), as stated explicitly in 14.14.}
\NotesEnd
\VerseBi{14.14}{\SA{कोट्यन्त्यफलज्यैक्यं} \SA{मकरादावन्तरं} \SA{कुलीरादौ} \SA{।}\\
\SA{तद्बाहुज्याकृत्योः} \SA{संयोगपदं} \SA{भवति} \SA{कर्णः} \mbox{\SA{॥}~\SA{१४}~\SA{॥}}}{Take the sum of the Cosine and the Sine of the extreme correction starting from Capricorn, or their difference starting from Cancer. Add the squares of that result and of the Sine of the base, and take the square root. That is the hypotenuse.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{कुलीरादौ} (\emph{starting from Cancer})}{Kulīra literally means ``crab'', a synonym for Cancer.}
\NotesEnd
\VerseBi{14.15}{\SA{प्रतिमण्डलपदमाद्यं} \SA{गृहत्रयं} \SA{सान्त्यधनुरतोऽन्यच्च} \SA{।}\\
\SA{चक्रार्धमनेनोनं} \SA{द्वितृतीयं} \SA{तुर्यमाद्यसमम्} \mbox{\SA{॥}~\SA{१५}~\SA{॥}}}{The first quadrant of the eccentric circle is 3 signs plus the extreme arc. Next after it, the second and third quadrants are each half the circle minus this first quadrant, and the fourth equals the first.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{द्वितृतीयं} (\emph{the second and third quadrants})}{Samāhāra dvandva of dvi (``second'') and tṛtīya (``third''), matching dvitṛtīyayoḥ in 14.13 and dvicaturthe in 14.16 (not ``two-thirds'').}
\NoteItem{Ink}{MATH}{\SA{चक्रार्धमनेनोनं} (\emph{half the circle minus this first quadrant})}{``This'' (anena) refers to the first eccentric quadrant (90 degrees + delta, where delta = arcsin(r/R) is the extreme arc, the arc of the extreme correction), giving 180 degrees - (90 degrees + delta) = 90 degrees - delta for each of the second and third quadrants, so the four quadrant lengths are 90 + delta, 90 - delta, 90 - delta, and 90 + delta degrees.}
\NotesEnd
\VerseBi{14.16}{\SA{त्रिभमन्त्यफलधनुर्युतमाद्यं} \SA{नवमं} \SA{तृतीयपदमूनम्} \SA{।}\\
\SA{द्विचतुर्थे} \SA{षड्द्वादशभानि} \SA{प्रतिमण्डलपदानि} \mbox{\SA{॥}~\SA{१६}~\SA{॥}}}{The first quadrant ends at 3 signs plus the arc of the extreme correction, and the third quadrant ends at 9 signs minus it. The second and fourth end at 6 and 12 signs. These are the quadrants of the eccentric circle.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{त्रिभम्} ... \SA{नवमं} ... \SA{भानि} (\emph{3 signs ... 9 signs ... signs})}{Here bha means zodiac sign (\(\tfrac{1}{12}\) of the circle), not asterism. Navamam literally says ``the ninth [sign]'', meaning the end of the ninth sign (9 signs = 270 degrees).}
\NoteItem{Ink}{MATH}{\SA{प्रतिमण्डलपदानि} (\emph{quadrants of the eccentric circle})}{Verse 14.15 gives the spans of the four eccentric quadrants, while 14.16 gives their cumulative upper boundaries: 90 + delta, 180, 270 - delta, and 360 degrees.}
\NotesEnd
\VerseBi{14.17}{\SA{कर्णहृतं} \SA{व्यासार्धं} \SA{भुजज्यया} \SA{गुणितमाप्तधनुराद्ये} \SA{।}\\
\SA{प्रोह्य} \SA{भदलाद्द्वितीये} \SA{षड्राशियुतं} \SA{तृतीयपदे} \mbox{\SA{॥}~\SA{१७}~\SA{॥}}}{Divide the Radius by the hypotenuse, multiply by the Sine of the base, and take the arc of the result. Use that arc directly in the first quadrant, subtract it from half the circle in the second, and add 6 signs in the third quadrant.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{भदलात्} (\emph{from half the circle})}{Bhadala literally means ``half of the signs/zodiac'', i.e. 6 signs (180 degrees).}
\NotesEnd
\VerseBi{14.18}{\SA{चक्रात्} \SA{प्रोह्य} \SA{चतुर्थे} \SA{स्फुटोच्चयोरन्तरं} \SA{स्वमन्दोच्चे} \SA{।}\\
\SA{क्षेप्यं} \SA{शीघ्रे} \SA{शोध्यं} \SA{तत्} \SA{स्पष्टः} \SA{पूर्ववत्} \SA{शेषम्} \mbox{\SA{॥}~\SA{१८}~\SA{॥}}}{Subtract it from a full circle in the fourth quadrant. That gives the difference between the true planet and the apogee. Add it to the planet's own slow apogee, or subtract it from the fast apogee, and that is the true planet. The rest is as before.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{स्फुटोच्चयोरन्तरं} (\emph{the difference between the true planet and the apogee})}{Adjusting arcsin(R * Sine(base) / K) by the eccentric quadrants of 14.15-14.16 gives the exact geocentric anomaly alpha between the true planet and the apogee. Adding alpha to the slow apogee or subtracting it from the fast apogee yields the true longitude directly.}
\NotesEnd
\VerseBi{14.19}{\SA{मध्यस्फुटान्तरकला} \SA{बाहुफलं} \SA{भवति} \SA{तीक्ष्णकिरणस्य} \SA{।}\\
\SA{स्फुटभुक्त्याऽर्कादीनां} \SA{भुजान्तरं} \SA{क्षयधनं} \SA{रविवत्} \mbox{\SA{॥}~\SA{१९}~\SA{॥}}}{The minutes of difference between the mean and true Sun are the base result of the Sun. Using the true daily motion of the Sun and the other planets, the base-difference correction is negative or positive, as for the Sun.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{तीक्ष्णकिरणस्य} (\emph{of the Sun})}{Literally ``the sharp-rayed one'', a name for the Sun.}
\NoteItem{Sea}{TERM}{\SA{भुजान्तरं} (\emph{the base-difference correction})}{Bhujāntara is the part of the equation of time caused by the Sun's equation of center (its base result, bāhuphala).}
\NoteItem{Ink}{MATH}{\SA{स्फुटभुक्त्याऽर्कादीनां} \SA{भुजान्तरं} (\emph{Using the true daily motion of the Sun and the other planets, the base-difference correction})}{By the rule of Chapter 2, multiply the minutes of difference between mean and true Sun by each planet's true daily motion and divide by 21,600 (minutes in a circle), applying the same sign as the Sun's equation.}
\NotesEnd
\VerseBi{14.20}{\SA{मण्डलशेषात्} \SA{स्वोच्चं} \SA{विशोध्य} \SA{शेषं} \SA{चतुर्गुणाल्लब्धम्} \SA{।}\\
\SA{केन्द्रपदानि} \SA{जिनगुणात्} \SA{जीवा} \SA{गतयेयगतयेयैः} \mbox{\SA{॥}~\SA{२०}~\SA{॥}}}{Subtract the planet's own apogee from the revolution remainder. From what remains multiplied by 4, the quotient gives the quadrants of the anomaly. Multiply by 24 to get the Sine from the elapsed, remaining, elapsed, and remaining}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{जिनगुणात्} (\emph{Multiply by 24})}{Jina = 24 in bhūtasaṃkhyā (the 24 Jinas), matching the 24 tabular Sine intervals in a quadrant.}
\NoteItem{Ink}{MATH}{\SA{शेषं} \SA{चतुर्गुणाल्लब्धम्} (\emph{From what remains multiplied by 4, the quotient})}{Both the revolution remainder (maṇḍalaśeṣa) and the apogee are expressed in parts of the civil-day divisor C (cheda, representing 360 degrees). Dividing 4 times the remainder by C (equivalently dividing by C/4, a quarter of the divisor) gives 0, 1, 2, or 3 completed quadrants.}
\NotesEnd
\VerseBi{14.21}{\SA{छेदचतुर्थैर्बाहोर्येयगतागतगतैस्तथा} \SA{कोटिः} \SA{।}\\
\SA{प्राग्वदिनेन्दुभुजफलं} \SA{मन्दफलं} \SA{भूसुतादीनाम्} \mbox{\SA{॥}~\SA{२१}~\SA{॥}}}{quarters of the divisor for the base, and in the same way the Cosine from the remaining, elapsed, remaining, and elapsed parts. Find the base result of the Sun and Moon and the slow correction of Mars and the other planets as before.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{भूसुतादीनाम्} (\emph{of Mars and the other planets})}{Bhūsuta literally means ``son of the Earth'' (Mars), and ``the other planets'' refers to the remaining four star-planets (Mercury, Jupiter, Venus, Saturn).}
\NoteItem{Ink}{MATH}{\SA{छेदचतुर्थैर्बाहोः} (\emph{quarters of the divisor for the base})}{Take the elapsed (gata) or remaining (yeya/agata) part of the current quarter of the divisor (C/4), multiply by 24, and divide by C/4 (equivalently multiply the remainder from 14.20, or its complement to C, by 24 and divide by C) to get the index and linear interpolation in the 24-entry Sine table.}
\NotesEnd
\VerseBi{14.22}{\SA{फलचापकलागुणिते} \SA{छेदे} \SA{मण्डलकलाहृते} \SA{लब्धम्} \SA{।}\\
\SA{मण्डलशेषे} \SA{पूर्ववदृणधनमस्माद्ग्रहः} \SA{स्पष्टः} \mbox{\SA{॥}~\SA{२२}~\SA{॥}}}{Multiply the divisor by the minutes of the arc of the correction and divide by the minutes in a circle. The quotient is negative or positive on the revolution remainder as before, and from that comes the true planet.}
\VerseBi{14.23}{\SA{भुजकोट्यंशोनगुणा} \SA{भार्धांशास्तच्चतुर्थभागोनैः} \SA{।}\\
\SA{पञ्चद्वीन्दुखचन्द्रैर्विभाजिता} \SA{व्यासदलगुणिता} \mbox{\SA{॥}~\SA{२३}~\SA{॥}}}{Subtract the degrees of the base or of the upright from the degrees of half a circle, and multiply by those same degrees. Divide by 10,125 minus a quarter of that product. Multiply by the Radius}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{भार्धांशाः} (\emph{the degrees of half a circle})}{Bhārdha literally means ``half the signs/zodiac'', i.e. 6 signs = 180 degrees.}
\NoteItem{Sea}{TERM}{\SA{पञ्चद्वीन्दुखचन्द्रैः} (\emph{10,125})}{Bhūtasaṃkhyā read right-to-left: five (5), two (2), Moon (indu = 1), sky/zero (kha = 0), Moon (candra = 1).}
\NoteItem{Ink}{MATH}{\SA{व्यासदलगुणिता} (\emph{Multiply by the Radius})}{Rational Sine approximation R * theta*(180 - theta) / (10,125 - theta*(180 - theta)/4), equivalent to Bhāskara I's formula R * 4*theta*(180 - theta) / (40,500 - theta*(180 - theta)), exact at 0, 30, and 90 degrees and accurate within 0.00164*R across the quadrant.}
\NotesEnd
\VerseBi{14.24}{\SA{तज्ज्ये} \SA{परमफलज्यासङ्गुणिता} \SA{तत्फले} \SA{विना} \SA{ज्याभिः} \SA{।}\\
\SA{इष्टोच्चनीचवृत्तव्यासार्धं} \SA{परमफलजीवा} \mbox{\SA{॥}~\SA{२४}~\SA{॥}}}{to get their two Sines, or multiply that quotient by the Sine of the greatest correction to get their two results, without Sines. The radius of the desired epicycle is the Sine of the greatest correction.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{परमफलज्यासङ्गुणिता} \SA{तत्फले} (\emph{multiply that quotient by the Sine of the greatest correction to get their two results})}{The multiplication acts on the dimensionless quotient of 14.23 (before multiplying by R), yielding r*sin(base) and r*sin(upright) directly, where r is the epicycle radius.}
\NotesEnd
\VerseBi{14.25}{\SA{इष्टज्यासङ्गुणिताः} \SA{पञ्चकयमलैकशून्यचन्द्रमसः} \SA{।}\\
\SA{इष्टज्यापादयुतव्यासार्धविभाजिता} \SA{लब्धम्} \mbox{\SA{॥}~\SA{२५}~\SA{॥}}}{Multiply 10,125 by the desired Sine, and divide by the Radius plus a quarter of the desired Sine. Take the quotient,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{पञ्चकयमलैकशून्यचन्द्रमसः} (\emph{10,125})}{Bhūtasaṃkhyā read right-to-left: five (pañcaka = 5), pair (yamala = 2), one (eka = 1), zero/empty (śūnya = 0), Moon (candramas = 1).}
\NotesEnd
\VerseBi{14.26}{\SA{नवतिकृतेः} \SA{प्रोह्य} \SA{पदं} \SA{नवतेः} \SA{संशोध्य} \SA{शेषभागकलाः} \SA{।}\\
\SA{एवं} \SA{धनुरिष्टाया} \SA{भवति} \SA{ज्याया} \SA{विना} \SA{ज्याभिः} \mbox{\SA{॥}~\SA{२६}~\SA{॥}}}{subtract it from the square of 90, take the square root, and subtract that from 90. What remains is the degrees and minutes. In this way you get the arc of a desired Sine without Sines.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{नवतिकृतेः} \SA{प्रोह्य} \SA{पदं} \SA{नवतेः} \SA{संशोध्य} (\emph{subtract it from the square of 90, take the square root, and subtract that from 90})}{Exact algebraic inverse of 14.23: theta = 90 - sqrt(90\textasciicircum{}2 - 10,125*S / (R + S/4)), exact at S = 0, R/2, and R (0, 30, and 90 degrees).}
\NotesEnd
\VerseBi{14.27}{\SA{इष्टौदयिकभुजान्तरमिनवत्} \SA{स्फुटमध्यमान्तरकलाभिः} \SA{।}\\
\SA{नाश्विन्यौदयिकेषु} \SA{स्वचरप्राणैः} \SA{स्वफलमेवम्} \mbox{\SA{॥}~\SA{२७}~\SA{॥}}}{For the rising of a chosen planet, find the base-difference correction like the Sun's, using the minutes of difference between its true and mean positions, though not for planets reckoned at the rising of Aśvinī. In the same way, find its own correction from its own prāṇas of ascensional difference.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{इष्टौदयिकभुजान्तरम्} ... \SA{स्वचरप्राणैः} \SA{स्वफलमेवम्} (\emph{the base-difference correction ... its own correction from its own prāṇas of ascensional difference})}{When planets are reckoned for the rising of a chosen planet P instead of the Sun, P's equation of center and P's own ascensional difference (cara in prāṇas) replace the Sun's (multiplied by each planet's daily motion and divided by 21,600). Read from the page image (p. 257): Pṛthūdaka takes Aśvinī to stand for 0 degrees Aries (the equinox), so neither the base-difference correction nor ascensional difference applies, whereas Sudhākara Dvivedī restricts the negation to the base-difference correction since a star has no equation of center though its junction star has an ascensional difference.}
\NotesEnd
\VerseBi{14.28}{\SA{स्वोच्चं} \SA{विशोध्य} \SA{कृत्वा} \SA{प्राग्वत्} \SA{फलमृणधनं} \SA{विपर्यस्तम्} \SA{।}\\
\SA{कार्यमनष्टस्पष्टे} \SA{पुनः} \SA{पुनर्निश्चलो} \SA{मध्यः} \mbox{\SA{॥}~\SA{२८}~\SA{॥}}}{Subtract the planet's own apogee, find the correction as before, and apply it with negative and positive reversed to the true planet kept intact. Repeat this again and again. When it stops changing, that is the mean planet.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अनष्टस्पष्टे} (\emph{to the true planet kept intact})}{Anaṣṭaspaṣṭa literally means ``the undestroyed true [planet]'': do not overwrite the given true longitude on the calculation board at each step, but keep it intact and apply each updated correction to it.}
\NoteItem{Ink}{MATH}{\SA{पुनः} \SA{पुनर्निश्चलो} \SA{मध्यः} (\emph{Repeat this again and again. When it stops changing, that is the mean planet.})}{Fixed-point iteration lambda\_\{n+1\} = lambda\_true - f(lambda\_n - U) starting from lambda\_0 = lambda\_true, which converges to the exact mean longitude whenever |f'| < 1 (always true for slow corrections, and for fast corrections whenever r < R/2, or away from perigee and retrograde when r >= R/2 as for Mars and Venus).}
\NotesEnd
\VerseBi{14.29}{\SA{मानार्धात्} \SA{षष्टिगुणाद्भुक्तिहृ}\allowbreak{}\SA{तान्नाडिकादिलब्धेन} \SA{।}\\
\SA{राश्यन्तात्} \SA{प्रागादिः} \SA{पश्चादन्तोऽर्कसङ्क्रान्तेः} \mbox{\SA{॥}~\SA{२९}~\SA{॥}}}{Multiply half the Sun's diameter by 60 and divide by its daily motion to get a result in nāḍikās and smaller units. The Sun's crossing into a new sign begins that much before the end of the sign and ends that much after it.}
\NotesBegin
\NoteItem{Sea}{TERM}{arkasaṅkrānteḥ (\emph{the Sun's crossing into a new sign})}{saṅkrānti is the passage of the Sun from one zodiacal sign into the next, measured from first to last contact of the solar disk with the sign boundary}
\NotesEnd
\VerseBi{14.30}{\SA{सङ्क्रान्तिपुण्यकालो} \SA{यल्लब्धं} \SA{नाडिकादि} \SA{तद्द्विगुणम्} \SA{।}\\
\SA{स्नानजपहोमदानादिकोऽत्र} \SA{धर्मो} \SA{विशिष्टफलः} \mbox{\SA{॥}~\SA{३०}~\SA{॥}}}{The time of merit for the crossing is twice that result in nāḍikās and smaller units. During this time, sacred observances such as bathing, quiet recitation, fire offerings, giving, and the like bring a special reward.}
\NotesBegin
\NoteItem{Sea}{TERM}{saṅkrāntipuṇyakālaḥ (\emph{The time of merit for the crossing})}{puṇyakāla is the meritorious period around a crossing during which religious acts earn special merit}
\NoteItem{Sea}{TERM}{snānajapahomadānādiko ... dharmaḥ (\emph{sacred observances such as bathing, quiet recitation, fire offerings, giving, and the like})}{traditional religious practices (snāna, japa, homa, dāna) performed as dharma (righteous observance or sacred duty)}
\NotesEnd
\VerseBi{14.31}{\SA{एवं} \SA{नक्षत्रान्तात्} \SA{तिथिकरणान्ताच्छशिप्रमाणार्धात्} \SA{।}\\
\SA{षष्टिगुणाद्रविश}\allowbreak{}\SA{शिनोर्भुक्त्यन्तर}\allowbreak{}\SA{लब्धघटिकाभिः} \mbox{\SA{॥}~\SA{३१}~\SA{॥}}}{In the same way, find the beginning and end from the end of an asterism. For a lunar day or a half lunar day, multiply half the Moon's diameter by 60 and divide by the difference of the daily motions of the Sun and Moon, and use those ghaṭikās from its end.}
\NotesBegin
\NoteItem{Ink}{MATH}{evaṃ nakṣatrāntāt ... bhuktyantaralabdhaghaṭikābhiḥ (\emph{In the same way, find the beginning and end from the end of an asterism ... divide by the difference of the daily motions of the Sun and Moon, and use those ghaṭikās from its end})}{for an asterism, verse 29 applies using half the Moon's diameter and the Moon's own daily motion (confirmed by Sudhākara Dvivedin, printed p. 248, read from the page image); for a lunar day (tithi) or half lunar day (karaṇa), the divisor is the relative daily motion of the Moon and Sun, though only half the Moon's diameter is used}
\NotesEnd
\VerseBi{14.32}{\SA{सङ्क्रान्तिस्थो} \SA{यावत्} \SA{करोति} \SA{मिश्रं} \SA{फलं} \SA{ग्रहस्तावत्} \SA{।}\\
\SA{यस्मात्} \SA{तस्माद्विष्टेराद्यन्तौ} \SA{परिहरति} \SA{लोकः} \mbox{\SA{॥}~\SA{३२}~\SA{॥}}}{As long as a planet stands in a crossing, it produces a mixed effect. Because of that, people avoid the beginning and end of a viṣṭi.}
\NotesBegin
\NoteItem{Sea}{TERM}{viṣṭeḥ (\emph{of a viṣṭi})}{viṣṭi (also called bhadrā) is the seventh movable half lunar day (karaṇa), considered inauspicious, so its crossing margins are avoided}
\NotesEnd
\VerseBi{14.33}{\SA{चक्रार्धेऽर्कशशियुतौ} \SA{भिन्नायनयोरपक्रमसमत्वे} \SA{।}\\
\SA{रविशशिनोः} \SA{सममधुघृतयोगाद्विषवद्व्यतीपातः} \mbox{\SA{॥}~\SA{३३}~\SA{॥}}}{When the sum of the Sun and Moon is half a circle, the two stand in different halves of the year, and their declinations are equal, vyatipāta occurs, like poison from a mixture of equal parts of honey and ghee.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{सममधुघृतयोगाद्विषवद्व्यतीपातः} (\emph{vyatipāta occurs, like poison from a mixture of equal parts of honey and ghee})}{Restored from the 1497 MS (viṣavad, ``like poison'', supported by 1966), matching agnivad (``like fire'') in 14.34 and alluding to classical Indian medicine, where equal weights of honey and ghee turn toxic when combined. The 1902 print corrupted this to viṣadaḥ (``poison-giving''), leaving the ablative unattached.}
\NoteItem{Ink}{MATH}{\SA{चक्रार्धेऽर्कशशियुतौ} (\emph{When the sum of the Sun and Moon is half a circle})}{the sum of true longitudes equal to 180° is the approximate condition; the exact vyatipāta occurs when the Sun's declination and the Moon's true declination (including latitude) are equal and in the same direction (verses 35 to 42)}
\NotesEnd
\VerseBi{14.34}{\SA{चक्रे} \SA{वैधृतमेकायनस्थयोः} \SA{क्रान्तिजीवयोः} \SA{साम्ये} \SA{।}\\
\SA{इन्धनरविमणि}\allowbreak{}\SA{योगादग्निवदू}\allowbreak{}\SA{नाधिककलाभ्यः} \mbox{\SA{॥}~\SA{३४}~\SA{॥}}}{Vaidhṛta occurs at a full circle when the Sun and Moon stand in the same half of the year and the Sines of their declinations are equal, like fire from joining fuel and a sun-crystal. Take the minutes by which their sum falls short or exceeds,}
\NotesBegin
\NoteItem{Sea}{TERM}{indhanaravimaṇiyogād agnivat (\emph{like fire from joining fuel and a sun-crystal})}{ravimaṇi (sūryakānta) is a sun-crystal or burning lens that kindles dry fuel in sunlight}
\NotesEnd
\VerseBi{14.35}{\SA{भुक्त्यैक्यलब्धदिवसै} \SA{रवीन्दुपाता} \SA{युतोनकाः} \SA{स्वफलैः} \SA{।}\\
\SA{अर्कक्रान्तिज्याधनु}\allowbreak{}\SA{रिन्दोर्विक्षेपयुक्तोनम्} \mbox{\SA{॥}~\SA{३५}~\SA{॥}}}{divide them by the sum of their daily motions to get days, and increase or decrease the Sun, the Moon, and the node by their own motions for those days. Find the arc of the Sine of the Sun's declination, and for the Moon increase or decrease that arc by its latitude.}
\NotesBegin
\NoteItem{Ink}{MATH}{ravīndupātā yutonakāḥ svaphalaiḥ (\emph{increase or decrease the Sun, the Moon, and the node by their own motions for those days})}{when the sum falls short of 180° or 360°, add the motions to the Sun and Moon and subtract from the retrograde node; when it exceeds, reverse the signs}
\NoteItem{Ink}{MATH}{arkakrāntijyādhanur indor vikṣepayuktonam (\emph{Find the arc of the Sine of the Sun's declination, and for the Moon increase or decrease that arc by its latitude})}{when the sum of longitudes is 180° or 360°, the Moon's ecliptic declination has the same magnitude as the Sun's, so adding or subtracting lunar latitude (same or opposite direction) gives the Moon's approximate true declination; at other times (such as verse 40), as Sudhākara Dvivedin notes (printed p. 249, read from the page image), one uses the Moon's own ecliptic declination arc plus or minus its latitude}
\NotesEnd
\VerseBi{14.36}{\SA{त्रिनवगृहेन्दुक्रान्तिर्मेषतुलादौ} \SA{दिवाकरक्रान्तेः} \SA{।}\\
\SA{ऊना} \SA{यावदभावस्ताव}\allowbreak{}\SA{द्भावोऽन्यथाऽर्केन्द्वोः} \mbox{\SA{॥}~\SA{३६}~\SA{॥}}}{In the half beginning with Aries or Libra, as long as the Moon's declination at 3 or 9 signs is less than the Sun's declination, there is no occurrence for the Sun and Moon. Otherwise it occurs.}
\NotesBegin
\NoteItem{Ink}{MATH}{trinavagṛhendukrāntir meṣatulādau (\emph{In the half beginning with Aries or Libra, as long as the Moon's declination at 3 or 9 signs})}{3 signs (90°) is the solstice of the Aries half (Aries to Virgo) and 9 signs (270°) is the solstice of the Libra half (Libra to Pisces); if opposing lunar latitude keeps the Moon's maximum declination below the Sun's near a solstice, no vyatipāta or vaidhṛta occurs; Sudhākara Dvivedin (printed pp. 249 to 250, read from the page image) cites Bhāskara II's remark that the Moon's true extremum can shift slightly from 3 or 9 signs, whereas Pṛthūdaka takes 3 signs as maximal}
\NotesEnd
\VerseBi{14.37}{\SA{व्यतिपातोऽपक्रमयोर्दिक्साम्ये} \SA{वैधृतं} \SA{दिगन्यत्वे} \SA{।}\\
\SA{अधिको} \SA{न्यूनः} \SA{कल्प्यो} \SA{दिग्भेदेऽपक्रमः} \SA{शशिनः} \mbox{\SA{॥}~\SA{३७}~\SA{॥}}}{Vyatipāta occurs when the two declinations have the same direction, and vaidhṛta when they have opposite directions. When the direction differs from that, take the Moon's declination as smaller even if it is greater.}
\NotesBegin
\NoteItem{Ink}{MATH}{adhiko nyūnaḥ kalpyo digbhede 'pakramaḥ śaśinaḥ (\emph{When the direction differs from that, take the Moon's declination as smaller even if it is greater})}{if lunar latitude reverses the Moon's declination away from the direction required for vyatipāta or vaidhṛta, its signed value in the required direction is negative and must be treated as smaller than the Sun's declination for the test in verse 38}
\NotesEnd
\VerseBi{14.38}{\SA{मेषतुलादाविन्दोरपक्रमे} \SA{रव्यपक्रमादूने} \SA{।}\\
\SA{एष्यत्यधिकोऽतीतो} \SA{विपरीतः} \SA{कर्कमकरादौ} \mbox{\SA{॥}~\SA{३८}~\SA{॥}}}{In the quadrants beginning with Aries or Libra, when the Moon's declination is less than the Sun's declination, it is yet to come, and when greater, it is past. In the quadrants beginning with Cancer or Capricorn, the opposite holds.}
\NotesBegin
\NoteItem{Ink}{MATH}{meṣatulādau ... karkamakarādau (\emph{In the quadrants beginning with Aries or Libra ... In the quadrants beginning with Cancer or Capricorn})}{refers to the Moon's quadrant; its declination magnitude increases in quadrants 1 and 3 and decreases in quadrants 2 and 4, dominating the Sun's slower change}
\NotesEnd
\VerseBi{14.39}{\SA{क्रान्त्योर्युतिरन्यदि}\allowbreak{}\SA{शोरेकदिशोरन्तरं} \SA{व्यतीपाते} \SA{।}\\
\SA{एकदिशोर्युतिरन्तरमन्यदिशोर्वैधृते} \SA{प्रथमः} \mbox{\SA{॥}~\SA{३९}~\SA{॥}}}{For vyatipāta, take the sum of the two declinations when they have opposite directions, and their difference when they have the same direction. For vaidhṛta, take their sum when they have the same direction, and their difference when they have opposite directions. That is the first quantity.}
\VerseBi{14.40}{\SA{एवं} \SA{द्वितीयराशिर्युत}\allowbreak{}\SA{हीनैरिष्टनाडि}\allowbreak{}\SA{कास्वफलैः} \SA{।}\\
\SA{एष्यदतीतं} \SA{वा} \SA{यदि} \SA{राशिद्वयमपि} \SA{तदन्तरकम्} \mbox{\SA{॥}~\SA{४०}~\SA{॥}}}{Find the second quantity in the same way, with the planets increased or decreased by their own motions for a chosen number of nāḍikās. If both quantities are yet to come or both are past, their difference}
\NotesBegin
\NoteItem{Ink}{MATH}{yutahīnair iṣṭanāḍikāsvaphalaiḥ (\emph{with the planets increased or decreased by their own motions for a chosen number of nāḍikās})}{advance the Sun and Moon (and rewind the retrograde node) if the event is yet to come, or move them backward if it is past; the secant interpolation in verses 40 to 41 then finds the zero of the declination gap}
\NotesEnd
\VerseBi{14.41}{\SA{छेदोऽन्यथा} \SA{तदैक्यं} \SA{घातस्येष्टघटिकाप्रथमराश्योः} \SA{।}\\
\SA{फलघटिकाभिर्मध्यं} \SA{द्वयोरपि} \SA{प्रथमराशिवशात्} \mbox{\SA{॥}~\SA{४१}~\SA{॥}}}{is the divisor, and otherwise their sum is. Divide the product of the chosen ghaṭikās and the first quantity by this divisor. From the ghaṭikās you obtain, find the middle of both according to the first quantity.}
\NotesBegin
\NoteItem{Ink}{MATH}{prathamarāśivaśāt (\emph{according to the first quantity})}{``both'' means both vyatipāta and vaidhṛta (Sudhākara Dvivedin, printed p. 251, read from the page image); add the resulting ghaṭikās to the first time if the event was yet to come at the first quantity, and subtract them if it was past}
\NotesEnd
\VerseBi{14.42}{\SA{तात्कालिकैर्ग्रहैर}\allowbreak{}\SA{सकृदिष्टघटि}\allowbreak{}\SA{काफलोनयुक्तैस्तैः} \SA{।}\\
\SA{प्राग्वत्} \SA{प्रथमश्छेदः} \SA{प्रमाणयोगार्धलिप्तानाम्} \mbox{\SA{॥}~\SA{४२}~\SA{॥}}}{Repeat this with the instantaneous planets. Then decrease or increase those planets by their motions for the chosen ghaṭikās, and find the first quantity as before. That first quantity is the divisor of the minutes of half the sum of the diameters}
\NotesBegin
\NoteItem{Ink}{MATH}{prathamaś chedaḥ pramāṇayogārdhaliptānām (\emph{That first quantity is the divisor of the minutes of half the sum of the diameters})}{the disks overlap in declination while the declination gap does not exceed half the sum of their angular diameters; moving backward or forward from the middle by chosen ghaṭikās gives the rate of change, iterated until convergence for beginning and end}
\NotesEnd
\VerseBi{14.43}{\SA{इष्टघटिकागुणानामसकृत्} \SA{फलनाडिकाभिराद्यन्तौ} \SA{।}\\
\SA{व्यतिपातवैधृतानयनमन्यतन्त्रेषु} \SA{न} \SA{ब्राह्मात्} \mbox{\SA{॥}~\SA{४३}~\SA{॥}}}{multiplied by the chosen ghaṭikās. Repeat this, and find the beginning and end from the nāḍikās you obtain. The calculation of vyatipāta and vaidhṛta is not found in treatises other than the Brāhma.}
\VerseBi{14.44}{\SA{रविबिम्बमेकमार्गाच्छशिबिम्बापक्रमे} \SA{भवति} \SA{यावत्} \SA{।}\\
\SA{तावत्} \SA{फलं} \SA{तदुक्तं} \SA{तदभावे} \SA{तत्फलाभावः} \mbox{\SA{॥}~\SA{४४}~\SA{॥}}}{As long as the Sun's disk lies within the declination of the Moon's disk along the same path, that stated effect lasts. When that ceases, its effect ceases.}
\NotesBegin
\NoteItem{Sea}{TERM}{ekamārgāt (\emph{along the same path})}{literally ``from/along one path'', glossed by Sudhākara Dvivedin as ekāhorātrāt (``along the same diurnal circle'', printed p. 252, read from the page image), referring to the overlapping declination band shared by the solar and lunar disks (the same diurnal parallel in vyatipāta, and symmetric opposite declinations in vaidhṛta)}
\NotesEnd
\VerseBi{14.45}{\SA{ग्रहकक्षयैव} \SA{तुल्याः} \SA{कक्षास्तन्मन्दशीघ्रपातानाम्} \SA{।}\\
\SA{यस्मात्} \SA{तस्मान्न} \SA{पृथक्} \SA{कक्षा} \SA{कल्प्या} \SA{चलोच्चाद्या} \mbox{\SA{॥}~\SA{४५}~\SA{॥}}}{Because the orbits of a planet's slow apogee, fast apogee, and node are equal to the planet's own orbit, do not assume a separate orbit for the fast apogee and the rest.}
\NotesBegin
\NoteItem{Sea}{TERM}{caloccādyā (\emph{for the fast apogee and the rest})}{calocca (``moving apogee'') is a synonym for śīghrocca (fast apogee)}
\NotesEnd
\VerseBi{14.46}{\SA{पौलिशरोमकवासिष्ठसौरपैतामहेषु} \SA{यत्} \SA{प्रोक्तम्} \SA{।}\\
\SA{तन्नक्षत्रानयनं} \SA{नार्यभटोक्तं} \SA{तदुक्तिरतः} \mbox{\SA{॥}~\SA{४६}~\SA{॥}}}{The calculation of the asterisms taught in the Pauliśa, Romaka, Vāsiṣṭha, Saura, and Paitāmaha is not what Āryabhaṭa taught. So I state it now.}
\NotesBegin
\NoteItem{Sea}{TERM}{saurapaitāmaheṣu (\emph{Saura, and Paitāmaha})}{Saura refers to the Sūryasiddhānta and Paitāmaha to the siddhānta of Pitāmaha (Brahmā), completing the classical five siddhāntas}
\NotesEnd
\VerseBi{14.47}{\SA{अध्यर्धार्धक्षेत्राण्युडूनि} \SA{षट्} \SA{षट्} \SA{भवन्ति} \SA{पञ्चदश} \SA{।}\\
\SA{ऋक्षाणि} \SA{समक्षेत्राण्यभिजिद्भोगो} \SA{भवत्येकः} \mbox{\SA{॥}~\SA{४७}~\SA{॥}}}{Six asterisms have a span of one and a half, six have a span of half, fifteen asterisms have an equal span, and one is the span of Abhijit.}
\NotesBegin
\NoteItem{Ink}{MATH}{adhyardhārdhakṣetrāṇy uḍūni ṣaṭ ṣaṭ bhavanti pañcadaśa ... abhijidbhogo bhavaty ekaḥ (\emph{Six asterisms have a span of one and a half, six have a span of half, fifteen asterisms have an equal span, and one is the span of Abhijit})}{the first 27 asterisms total 6*(\(\tfrac{3}{2}\)) + 6*(\(\tfrac{1}{2}\)) + 15*1 = 27 mean lunar daily motions, leaving the excess of a sidereal month over 27 days as the 28th asterism, Abhijit}
\NotesEnd
\VerseBi{14.48}{\SA{केशादित्यविशाखा}\allowbreak{}\SA{प्रोष्ठपदार्यम्ण}\allowbreak{}\SA{वैश्वदेवानि} \SA{।}\\
\SA{षट्} \SA{षड्ज्येष्ठाभरणीस्वा}\allowbreak{}\SA{त्यार्द्रावारुणाश्लेषाः} \mbox{\SA{॥}~\SA{४८}~\SA{॥}}}{The first six are Rohiṇī, Punarvasu, Viśākhā, Uttara-Proṣṭhapadā, Uttara-Phalgunī, and Uttara-Āṣāḍhā. The next six are Jyeṣṭhā, Bharaṇī, Svātī, Ārdrā, Śatabhiṣaj, and Āśleṣā.}
\NotesBegin
\NoteItem{Sea}{TERM}{keśa (\emph{Rohiṇī})}{literally ``whose lord is Ka (Prajāpati)'', the presiding deity of Rohiṇī; the reading keśa is confirmed by the 1902 print (p. 253, read from the page image, where Sudhākara leaves the verse as clear), the 1497 MS, and the 1966 edition}
\NoteItem{Sea}{TERM}{āditya (\emph{Punarvasu})}{literally ``of Aditi'', the presiding deity of Punarvasu}
\NoteItem{Sea}{TERM}{proṣṭhapada (\emph{Uttara-Proṣṭhapadā})}{literally ``Proṣṭhapada''; here Uttara-Proṣṭhapadā (Uttara-Bhādrapadā), one of the four fixed asterisms}
\NoteItem{Sea}{TERM}{āryamṇa (\emph{Uttara-Phalgunī})}{literally ``of Aryaman'', the presiding deity of Uttara-Phalgunī}
\NoteItem{Sea}{TERM}{vaiśvadeva (\emph{Uttara-Āṣāḍhā})}{literally ``of the Viśvedevas'', the presiding deities of Uttara-Āṣāḍhā}
\NoteItem{Sea}{TERM}{vāruṇa (\emph{Śatabhiṣaj})}{literally ``of Varuṇa'', the presiding deity of Śatabhiṣaj}
\NotesEnd
\VerseBi{14.49}{\SA{पञ्चदशात्रानुक्तान्येकोऽभिजिदुक्त} \SA{ऋक्षभोगोऽन्यः} \SA{।}\\
\SA{यस्मात्} \SA{तन्नक्षत्रं} \SA{दुरधिगमं} \SA{मन्दबुद्धीनाम्} \mbox{\SA{॥}~\SA{४९}~\SA{॥}}}{Fifteen are not named here, and Abhijit is stated as one other asterism-span. Because of this, the asterisms are hard for dull minds to grasp.}
\VerseBi{14.50}{\SA{अध्यर्धार्धसमक्षेत्राणां} \SA{मध्यगतिलिप्तिकाः} \SA{शशिनः} \SA{।}\\
\SA{अध्यर्धार्धैकगुणा} \SA{भभोगलिप्तास्तदैक्योनाः} \mbox{\SA{॥}~\SA{५०}~\SA{॥}}}{For the asterisms of one-and-a-half, half, and equal spans, multiply the minutes of the Moon's mean daily motion by \(1\tfrac{1}{2}\), \(\tfrac{1}{2}\), and 1 to get their asterism-span minutes. Subtract their sum from}
\VerseBi{14.51}{\SA{मण्डललिप्ताः} \SA{शेषोऽभिजितो} \SA{भोगः} \SA{शशाङ्कभगणा} \SA{वा} \SA{।}\\
\SA{त्रिघनगुणाः} \SA{संशोध्याः} \SA{कल्पदिनेभ्यो} \SA{यदवशेषम्} \mbox{\SA{॥}~\SA{५१}~\SA{॥}}}{the minutes of a circle, and the remainder is the span of Abhijit. Or multiply the Moon's revolutions by the cube of 3 and subtract them from the days of the kalpa. Whatever remains}
\NotesBegin
\NoteItem{Ink}{MATH}{śeṣo 'bhijito bhogaḥ ... trighanaguṇāḥ (\emph{the remainder is the span of Abhijit ... by the cube of 3})}{the cube of 3 is 27; with Brahmagupta's kalpa constants (1,\allowbreak 577,\allowbreak 916,\allowbreak 450,\allowbreak 000 civil days and 57,753,300,000 lunar revolutions), the Moon's mean daily motion is 790.5813' (790' 34.88``), and Abhijit's span is 21,600' - 27*(790.5813') = 254' 18'' (4° 14' 18``); in the second method, treating the remainder 1,\allowbreak 577,\allowbreak 916,\allowbreak 450,\allowbreak 000 - 27*57,753,300,000 = 18,577,350,000 as revolutions in a kalpa gives the exact same arc-span as its daily motion (21,600' * 18,577,350,000 / 1,\allowbreak 577,\allowbreak 916,\allowbreak 450,\allowbreak 000 = 254' 18''), as explained by Sudhākara Dvivedin (printed pp. 253 to 254, read from the page image) and confirmed by the 1497 MS reading dinabhuktiḥ (``daily motion'') in 14.52}
\NotesEnd
\VerseBi{14.52}{\SA{तद्भगणैर्दिनभोगोऽभिजितो} \SA{भोगो} \SA{भभोगलिप्तोनाः} \SA{।}\\
\SA{भानि} \SA{ग्रहभुक्तकला} \SA{गतगम्या} \SA{गतिहृता} \SA{दिवसाः} \mbox{\SA{॥}~\SA{५२}~\SA{॥}}}{serves as revolutions whose daily motion is the span of Abhijit. Subtract the asterism-span minutes from the minutes traversed by a planet to get the asterisms, and divide the elapsed and remaining minutes by its daily motion to get the days.}
\NotesBegin
\NoteItem{Ink}{MATH}{bhabhogaliptonāḥ bhāni grahabhuktakalā gatagamyāḥ (\emph{Subtract the asterism-span minutes from the minutes traversed by a planet to get the asterisms, and divide the elapsed and remaining minutes})}{because the 28 asterisms have unequal spans, their minute-spans are subtracted in order from Aśvinī onward; the remainder is the elapsed minutes in the current asterism, and the current span minus that remainder is the remaining minutes}
\NotesEnd
\VerseBi{14.53}{\SA{भफलं} \SA{प्रोक्तमभिजितो} \SA{मङ्गलयात्रासु} \SA{संहिताकारैः} \SA{।}\\
\SA{यैस्तद्भोगो} \SA{नोक्तस्ते} \SA{गणकाः} \SA{संहितावाह्याः} \mbox{\SA{॥}~\SA{५३}~\SA{॥}}}{The authors of the collections teach the asterism-effect of Abhijit for auspicious rites and journeys. Mathematicians who do not state its span stand outside the collections.}
\NotesBegin
\NoteItem{Sea}{TERM}{maṅgalayātrāsu saṃhitākāraiḥ (\emph{The authors of the collections ... for auspicious rites and journeys})}{saṃhitā denotes astrological and divinatory collections (such as those of Garga and Varāhamihira); maṅgala and yātrā are auspicious undertakings and journeys}
\NotesEnd
\VerseBi{14.54}{\SA{अध्यर्धादिक्षेत्राणि} \SA{संहितास्वभिहितानि} \SA{गर्गाद्यैः} \SA{।}\\
\SA{यस्मादुडूनि} \SA{तस्मान्नार्यभटोक्तं} \SA{तदानयनम्} \mbox{\SA{॥}~\SA{५४}~\SA{॥}}}{Because Garga and others state in the collections that the asterisms have spans of one and a half and the rest, their calculation is not what Āryabhaṭa taught.}
\VerseBi{14.55}{\SA{आर्याणां} \SA{पञ्चाशच्चतुर्भिरधिका} \SA{चतुर्दशोऽध्यायः} \SA{।}\\
\SA{स्फुटगत्युत्तरमन्यान्} \SA{दिशाऽनयाऽभ्युपगमेत्} \SA{प्रश्नान्} \mbox{\SA{॥}~\SA{५५}~\SA{॥}}}{This fourteenth chapter, the Supplement on True Motion, has 54 āryā verses. Follow this method to work out other problems.}
\NotesBegin
\NoteItem{Sea}{TERM}{sphuṭagatyuttaram (\emph{Answers on True Motion})}{uttara means both ``answers'' (echoing praśnān, ``problems'') and ``sequel/further chapter'' to Chapter 2 on true motion}
\NoteItem{Ink}{MATH}{āryāṇāṃ pañcāśac caturbhir adhikā (\emph{has 54 āryā verses})}{the verse states 54 āryā verses in all witnesses; it is numbered 55 in the 1902 print (printed pp. 254 to 255, read from the page image, where Sudhākara does not comment on the count), stands as an unnumbered closing verse after 54 preceding verses in the 1497 MS, and is the 54th (unnumbered) verse in the 1966 edition (which omits 14.23)}
\NotesEnd
\BGChapter{15}{CHAPTER 15}{\SA{त्रिप्रश्नोत्तर}}{Tripraśnottara}{Supplement on the Three Questions}{Additional rules on prime-vertical altitudes, shadows, ascendants, elapsed time, and polar days and nights.}{Ch. 15 · Three Questions Supp.}
\VerseBi{15.1}{\SA{योऽह्नः} \SA{पूर्वापरयोस्तुल्य}\allowbreak{}\SA{च्छायाङ्गुलाग्रयोर्विन्दू} \SA{।}\\
\SA{वीक्ष्य} \SA{क्रान्त्यक्षांशैर्विना} \SA{दिशो} \SA{वेत्ति} \SA{गणकः} \SA{सः} \mbox{\SA{॥}~\SA{१}~\SA{॥}}}{Anyone who observes the two points at the tips of shadows equal in digits in the forenoon and afternoon and knows the directions without the declination and the degrees of geographical latitude is a mathematician.}
\VerseBi{15.2}{\SA{त्रिच्छायाग्रज्ञो} \SA{यः} \SA{क्रान्त्यक्षार्कैर्विना} \SA{दिशो} \SA{भ्रमणम्} \SA{।}\\
\SA{छायाग्रस्य} \SA{दिनार्धच्छायां} \SA{वा} \SA{वेत्ति} \SA{गणकः} \SA{सः} \mbox{\SA{॥}~\SA{२}~\SA{॥}}}{Anyone who knows three tips of the shadow and, without the declination, the geographical latitude, or the Sun, knows the directions, the path of the tip of the shadow, or the noon shadow is a mathematician.}
\VerseBi{15.4}{\SA{यश्छायाग्रं} \SA{दृष्ट्वा} \SA{क्रान्त्यक्षज्ञो} \SA{दिशो} \SA{विजानाति} \SA{।}\\
\SA{शङ्कुच्छायाभ्रमणे} \SA{दिग्ज्ञो} \SA{वा} \SA{वेत्ति} \SA{गणकः} \SA{सः} \SA{।} \SA{३} \SA{॥}\\
\SA{दृष्ट्वा} \SA{विषुवच्छायां} \SA{लम्बाक्षज्ये} \SA{करोति} \SA{यो} \SA{बहुधा} \SA{।}\\
\SA{मध्यच्छायार्कज्ञोऽक्षांशान्} \SA{यो} \SA{वेत्ति} \SA{गणकः} \SA{सः} \mbox{\SA{॥}~\SA{४}~\SA{॥}}}{Anyone who knows the declination and the geographical latitude, looks at the tip of a shadow, and finds the directions, or who knows the directions and finds the paths of the gnomon and of the shadow, is a mathematician. Anyone who looks at the equinoctial shadow and calculates the Sine of the colatitude and the Sine of the latitude in many ways, or who knows the noon shadow and the Sun and finds the degrees of geographical latitude, is a mathematician.}
\NotesBegin
\NoteItem{Ochre}{SLIP}{\SA{।} \SA{३} \SA{॥} (\emph{is a mathematician. Anyone who looks at the equinoctial shadow})}{The 1902 print puts a single daṇḍa before verse number 3 (read from the page image; 1966 prints a double daṇḍa and separates verses 3 and 4), so verses 3 and 4 are merged under tag BG\_15.04.}
\NoteItem{Sea}{TERM}{\SA{शङ्कुच्छायाभ्रमणे} (\emph{the paths of the gnomon and of the shadow})}{Dual neuter compound distributing bhramaṇa over both śaṅku and chāyā; Sudhākara's commentary (read from the page image) glosses this as śaṅkubhramaṇa or chāyābhramaṇa, matching chapter 3 verse 6.}
\NotesEnd
\VerseBi{15.5}{\SA{यश्चरखण्डकलङ्कोदयान्} \SA{विजानाति} \SA{लग्नमुदयैः} \SA{स्वैः} \SA{।}\\
\SA{लग्नाद्घटिकाश्छायां} \SA{गतशेषनताच्च} \SA{गणकः} \SA{सः} \mbox{\SA{॥}~\SA{५}~\SA{॥}}}{Anyone who knows the parts of the ascensional difference and the rising times at Laṅkā, finds the ascendant from the local rising times, finds the ghaṭikās from the ascendant, and finds the shadow from the elapsed time, the remaining time, or the hour angle is a mathematician.}
\VerseBi{15.6}{\SA{गतशेषनता} \SA{घटिकाश्छायातोऽभीष्टदिनदलच्छायाम्} \SA{।}\\
\SA{बहुधा} \SA{क्रान्त्यर्काक्षान्} \SA{दृष्ट्वा} \SA{यो} \SA{वेत्ति} \SA{गणकः} \SA{सः} \mbox{\SA{॥}~\SA{६}~\SA{॥}}}{Anyone who looks at the declination, the Sun, and the geographical latitude and in many ways finds the elapsed, remaining, and hour-angle ghaṭikās from the shadow, and finds a desired noon shadow, is a mathematician.}
\VerseBi{15.7}{\SA{क्रान्तिज्ञः} \SA{सममण्डलशङ्कुं} \SA{कर्णं} \SA{च} \SA{योऽवलम्बज्ञः} \SA{।}\\
\SA{जानाति} \SA{कोणशङ्कुच्छायाघटिकाः} \SA{स} \SA{तन्त्रज्ञः} \mbox{\SA{॥}~\SA{७}~\SA{॥}}}{Anyone who knows the declination and the colatitude and finds the prime vertical gnomon and hypotenuse, along with the gnomon, shadow, and ghaṭikās in the intermediate directions, is one who knows the treatises.}
\VerseBi{15.8}{\SA{शङ्कुतलप्राच्यपरान्तरद्वयं} \SA{वीक्ष्य} \SA{यो} \SA{विजानाति} \SA{।}\\
\SA{विषुवच्छायामेकं} \SA{दृष्ट्वाऽऽदित्यं} \SA{च} \SA{गणकः} \SA{सः} \mbox{\SA{॥}~\SA{८}~\SA{॥}}}{Anyone who observes two distances between the base of the gnomon and the east-west line and finds the equinoctial shadow, and who observes one of them and finds the Sun, is a mathematician.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{शङ्कुतलप्राच्यपरान्तरद्वयं} ... \SA{एकं} (\emph{two distances between the base of the gnomon and the east-west line ... one of them})}{Assumes the two observations are taken on the same day with known shadow hypotenuses (giving the equinoctial shadow from their cross-products, 3.57), and that the equinoctial shadow is known when finding the Sun from a single observation (3.60 and 3.61); Sudhākara's commentary (read from the page image) also notes that a single observation gives the equinoctial shadow when the Sun is known (3.58 and 3.59).}
\NotesEnd
\VerseBi{15.9}{\SA{पातालशङ्कुमुदयेऽस्ते} \SA{वा} \SA{दृग्ज्यां} \SA{रवेर्विजानाति} \SA{।}\\
\SA{दृक्पातालगशङ्क्वोः} \SA{पृथक्} \SA{तले} \SA{वा} \SA{स} \SA{तन्त्रज्ञः} \mbox{\SA{॥}~\SA{९}~\SA{॥}}}{Anyone who knows the Sun's below-horizon gnomon and its Sine of the zenith distance at rising or setting, or who knows separately the two bases of the visible gnomon and the gnomon below the horizon, is one who knows the treatises.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{पातालशङ्कु} (\emph{below-horizon gnomon})}{Literally underworld or nadir gnomon: the Sine of the Sun's depression below the horizon at night.}
\NoteItem{Sea}{TERM}{\SA{दृग्ज्यां} (\emph{Sine of the zenith distance})}{At rising or setting the zenith distance itself is 90°; Sudhākara's commentary (read from the page image) glosses dṛgjyā here as agrā (the Sine of the amplitude on the horizon), matching chapter 3 verse 64.}
\NotesEnd
\VerseBi{15.10}{\SA{दिनगतशेषप्राणैरिष्टार्को} \SA{दिनदलान्नतैरथवा} \SA{।}\\
\SA{भवति} \SA{सममण्डले} \SA{यैर्यस्तान्} \SA{कथयति} \SA{स} \SA{तन्त्रज्ञः} \mbox{\SA{॥}~\SA{१०}~\SA{॥}}}{Anyone who tells how many prāṇas elapsed or remaining in the day, or how many hour-angle prāṇas from noon, bring a given Sun onto the prime vertical is one who knows the treatises.}
\VerseBi{15.11}{\SA{सममण्डलगः} \SA{प्राणैर्दिनगतशे}\allowbreak{}\SA{षैर्नतैर्दिनार्धाद्वा} \SA{।}\\
\SA{यैर्भवति} \SA{ज्ञात्वा} \SA{तान्} \SA{योऽर्कं} \SA{कथयति} \SA{स} \SA{तन्त्रज्ञः} \mbox{\SA{॥}~\SA{११}~\SA{॥}}}{Anyone who learns the prāṇas elapsed or remaining in the day, or the hour-angle prāṇas from noon, at which the Sun stands on the prime vertical and from them tells the Sun is one who knows the treatises.}
\VerseBi{15.12}{\SA{यः} \SA{सममण्डलशङ्कुं} \SA{कर्णं} \SA{वा} \SA{वीक्ष्य} \SA{सूर्यमानयति} \SA{।}\\
\SA{रविसममण्डलशङ्कुज्ञोऽक्षं} \SA{कथयति} \SA{स} \SA{तन्त्रज्ञः} \mbox{\SA{॥}~\SA{१२}~\SA{॥}}}{Anyone who looks at the prime vertical gnomon or hypotenuse and finds the Sun, or who knows the Sun and the prime vertical gnomon and tells the geographical latitude, is one who knows the treatises.}
\VerseBi{15.13}{\SA{रविलग्नान्तरघटिका} \SA{विनोदयैर्लग्नमिष्टघटिकाभिः} \SA{।}\\
\SA{वेत्ति} \SA{चरार्धादक्षं} \SA{योऽर्कज्ञो} \SA{वा} \SA{स} \SA{तन्त्रज्ञः} \mbox{\SA{॥}~\SA{१३}~\SA{॥}}}{Anyone who, without the rising times, knows the ghaṭikās between the Sun and the ascendant or the ascendant from given ghaṭikās, or who knows the Sun and finds the geographical latitude from the ascensional difference, is one who knows the treatises.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{चरार्धात्} (\emph{from the ascensional difference})}{Literally half of cara (as also caradala in 15.17 and 15.29), since full cara is the entire excess of the day over 30 ghaṭikās.}
\NotesEnd
\VerseBi{15.14}{\SA{अक्षचरार्धज्ञोऽर्कं} \SA{छायातो} \SA{यश्चरार्धमिष्टायाः} \SA{।}\\
\SA{इष्टचरार्धादथवा} \SA{छायां} \SA{कथयति} \SA{स} \SA{तन्त्रज्ञः} \mbox{\SA{॥}~\SA{१४}~\SA{॥}}}{Anyone who knows the geographical latitude and the ascensional difference and tells the Sun, or who tells the ascensional difference from a given shadow, or tells the shadow from a given ascensional difference, is one who knows the treatises.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{छायातः} ... \SA{इष्टायाः} ... \SA{छायां} (\emph{from a given shadow ... the shadow})}{Here chāyā stands for viṣuvacchāyā (the equinoctial shadow of another geographical latitude), as Sudhākara's commentary (read from the page image) and verses 39 and 40 confirm.}
\NotesEnd
\VerseBi{15.15}{\SA{मध्यच्छायातोऽक्षविदानयति} \SA{रविं} \SA{दिवाकरज्ञोऽक्षम्} \SA{।}\\
\SA{योऽग्रार्कज्ञो} \SA{लम्बाक्षज्ये} \SA{कथयति} \SA{स} \SA{तन्त्रज्ञः} \mbox{\SA{॥}~\SA{१५}~\SA{॥}}}{Anyone who knows the geographical latitude and finds the Sun from the noon shadow, or who knows the Sun and finds the geographical latitude from it, or who knows the Sine of the amplitude and the Sun and tells the Sine of the colatitude and the Sine of the latitude, is one who knows the treatises.}
\VerseBi{15.16}{\SA{उदयेऽस्तमये} \SA{वाऽग्रां} \SA{वेत्ति} \SA{दिनार्धे} \SA{नतोन्नतज्ये} \SA{यः} \SA{।}\\
\SA{ताभिर्विषुवच्छायाक्षज्यालम्बान्} \SA{स} \SA{तन्त्रज्ञः} \mbox{\SA{॥}~\SA{१६}~\SA{॥}}}{Anyone who knows the Sine of the amplitude at rising or setting and the Sines of the zenith distance and altitude at noon, and from them finds the equinoctial shadow, the Sine of the latitude, and the Sine of the colatitude, is one who knows the treatises.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{लम्बान्} (\emph{the Sine of the colatitude})}{Here lamba stands for lambajyā (Sine of the colatitude), paired directly with akṣajyā.}
\NotesEnd
\VerseBi{15.17}{\SA{दिनरात्र्यर्धे} \SA{यश्चरदलाद्विना} \SA{स्वे} \SA{करोति} \SA{वा} \SA{ताभ्याम्} \SA{।}\\
\SA{अक्षावलम्बकौ} \SA{वाऽनस्तमयार्कान्} \SA{स} \SA{तन्त्रज्ञः} \mbox{\SA{॥}~\SA{१७}~\SA{॥}}}{Anyone who calculates the local half-day and half-night without the ascensional difference, or from those two finds the geographical latitude and the colatitude, or finds the Suns that do not set, is one who knows the treatises.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{अनस्तमयार्कान्} (\emph{the Suns that do not set})}{Solar longitudes at high latitudes (above 66°, i.e., 90° minus the obliquity) where northern declination equals or exceeds the colatitude so the Sun stays above the horizon.}
\NotesEnd
\VerseBi{15.18}{\SA{आर्यानवकोक्तानां} \SA{प्रश्नानामुत्तरं} \SA{चतुःषष्टिः} \SA{।}\\
\SA{आर्यास्त्रिप्रश्नोक्ताः} \SA{शेषप्रश्नोत्तरोक्तिरतः} \mbox{\SA{॥}~\SA{१८}~\SA{॥}}}{The answer to the questions stated in the 9 āryā verses is the 64 āryā verses stated in the Three Questions. From here on comes the statement of the answers to the remaining questions.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{चतुःषष्टिः} (\emph{64})}{All three witnesses (1902, 1497 MS, and 1966) read 64, whereas chapter 3 as transmitted contains 66 āryā verses (3.66), as Sudhākara's commentary notes (read from the page image).}
\NotesEnd
\VerseBi{15.19}{\SA{विषुवच्छायागुणि}\allowbreak{}\SA{तस्वाहोरात्रार्धभाजिता} \SA{त्रिज्या} \SA{।}\\
\SA{क्रान्तिद्वादशगुणिता} \SA{फलचापकलासुभिः} \SA{सहितैः} \mbox{\SA{॥}~\SA{१९}~\SA{॥}}}{Multiply the Radius by the Sine of the declination and by 12, and divide by the day radius multiplied by the equinoctial shadow. Take the minutes of the arc of the result as prāṇas and add them to}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{क्रान्ति} (\emph{the Sine of the declination})}{Here krānti stands for krāntijyā (R sin δ), as the formula requires.}
\NoteItem{Ink}{MATH}{\SA{विषुवच्छायागुणि}\allowbreak{}\SA{तस्वाहोरात्रार्धभाजिता} \SA{त्रिज्या} \SA{क्रान्तिद्वादशगुणिता} (\emph{Multiply the Radius by the Sine of the declination and by 12, and divide by the day radius multiplied by the equinoctial shadow.})}{Gives R cos H = R tan δ / tan φ for the prime vertical; assumes northern declination smaller than the northern geographical latitude (0 < δ < φ).}
\NotesEnd
\VerseBi{15.20}{\SA{स्वचरप्राणैर्दिनगतशेषैः} \SA{सममण्डले} \SA{रविर्भवति} \SA{।}\\
\SA{फलचापन्यूनाभि}\allowbreak{}\SA{स्तिथिघटिकाभि}\allowbreak{}\SA{र्नताभिर्वा} \mbox{\SA{॥}~\SA{२०}~\SA{॥}}}{the Sun's own ascensional-difference prāṇas, and those are the prāṇas elapsed or remaining in the day when the Sun stands on the prime vertical. Or subtract the arc of the result from 15 ghaṭikās for the hour-angle ghaṭikās.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{तिथिघटिकाभिः} (\emph{15 ghaṭikās})}{tithi is a bhūtasaṃkhyā word for 15, from the 15 lunar days in a half month.}
\NoteItem{Ink}{MATH}{\SA{फलचापन्यूनाभिस्तिथिघटिकाभिः} (\emph{subtract the arc of the result from 15 ghaṭikās})}{The arc of the result (in minutes of arc, equal to prāṇas) is converted to ghaṭikās at 360 prāṇas per ghaṭikā before subtracting from 15 ghaṭikās.}
\NotesEnd
\VerseBi{15.21}{\SA{उदयसममण्डलान्तरघटिकाज्यां} \SA{लम्बकाहतां} \SA{गुणयेत्} \SA{।}\\
\SA{अक्षज्यया} \SA{हृताऽन्त्यक्रान्त्या} \SA{व्यासार्धसङ्गुणया} \mbox{\SA{॥}~\SA{२१}~\SA{॥}}}{Multiply the Sine of the ghaṭikās between rising and the prime vertical by the Sine of the colatitude and by the Sine of the latitude, and divide by the Sine of the maximum declination multiplied by the Radius.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{लम्बकाहतां} ... \SA{अन्त्यक्रान्त्या} (\emph{by the Sine of the colatitude ... by the Sine of the maximum declination})}{Here lambaka stands for lambajyā (R cos φ) and antyakrānti for its Sine (R sin 24°).}
\NoteItem{Ink}{MATH}{\SA{उदयसममण्डलान्तरघटिकाज्याम्} (\emph{the Sine of the ghaṭikās between rising and the prime vertical})}{The ghaṭikās are converted to arc (6° per ghaṭikā) before taking their Sine; this verse gives a first approximation to the Sine of the Sun's longitude for the iteration in 15.22 and 15.23.}
\NotesEnd
\VerseBi{15.22}{\SA{लब्धधनु} \SA{रविरजादौ} \SA{कर्कटकादौ} \SA{विशोध्य} \SA{चक्रार्धात्} \SA{।}\\
\SA{तज्ज्या} \SA{तदुदयसममण्डलान्तरासुज्यया} \SA{भक्ता} \mbox{\SA{॥}~\SA{२२}~\SA{॥}}}{The arc of the quotient is the Sun in the quarter beginning with Aries. In the quarter beginning with Cancer, subtract it from half a circle. Divide the Sine of that Sun by the Sine of the prāṇas between rising and the prime vertical for that Sun,}
\VerseBi{15.23}{\SA{प्रश्नसममण्डलासुक्रमज्यया} \SA{सङ्गुणाऽसकृत्} \SA{सूर्यः} \SA{।}\\
\SA{प्रश्नघटिकाभिरेवं} \SA{गतशेषाभिर्भवत्यह्नः} \mbox{\SA{॥}~\SA{२३}~\SA{॥}}}{then multiply by the Sine of the prime-vertical prāṇas from the question, and repeat this to get the Sun. In this way you find the Sun from the ghaṭikās elapsed or remaining in the day given in the question.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{क्रमज्यया} (\emph{the Sine})}{Literally direct Sine (kramajyā), distinguishing the ordinary Sine from the Versed Sine.}
\NoteItem{Ink}{MATH}{\SA{सङ्गुणाऽसकृत्} \SA{सूर्यः} (\emph{multiply by the Sine of the prime-vertical prāṇas from the question, and repeat this to get the Sun})}{At each iteration, take the arc of the updated Sine (as in 15.22), recompute its prime-vertical prāṇas (by 15.19 and 15.20), and rescale until the Sun stops changing.}
\NotesEnd
\VerseBi{15.24}{\SA{त्रिज्यादिनार्धसम}\allowbreak{}\SA{मण्डलान्तरासुज्ययोः} \SA{कृतिविशेषः} \SA{।}\\
\SA{स्वविषयविषुवच्छायावर्गेण} \SA{गुणो} \SA{द्विधा} \SA{प्रथमः} \mbox{\SA{॥}~\SA{२४}~\SA{॥}}}{Take the difference between the square of the Radius and the square of the Sine of the prāṇas between noon and the prime vertical. Multiply it by the square of the equinoctial shadow of your own region, and set the product down in two places. Take the first}
\VerseBi{15.25}{\SA{व्यासार्धवर्गभक्तो} \SA{लब्धं} \SA{द्वादशकवर्गसंयुक्तम्} \SA{।}\\
\SA{छेदो} \SA{द्वितीयराशेर्लब्धपदं} \SA{क्रान्तिरर्कोऽतः} \mbox{\SA{॥}~\SA{२५}~\SA{॥}}}{and divide it by the square of the Radius, then add the square of 12 to the quotient. Make that sum the divisor of the second quantity. The square root of the quotient is the Sine of the declination, and from it you find the Sun.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{क्रान्तिः} (\emph{the Sine of the declination})}{Here krānti stands for krāntijyā (R sin δ).}
\NoteItem{Ink}{MATH}{\SA{अर्कोऽतः} (\emph{from it you find the Sun})}{Yields northern declination (since the Sun crosses the prime vertical above the horizon only for north declination in the northern hemisphere), giving the Sun in Aries through Gemini or 180° minus that arc in Cancer through Virgo.}
\NotesEnd
\VerseBi{15.26}{\SA{सममण्डलशङ्कुगुणाऽक्षज्या} \SA{जिनभागजीवया} \SA{भक्ता} \SA{।}\\
\SA{फलधनुरर्कोऽजादौ} \SA{कर्क्यादौ} \SA{प्रोह्य} \SA{चक्रार्धात्} \mbox{\SA{॥}~\SA{२६}~\SA{॥}}}{Multiply the Sine of the latitude by the prime vertical gnomon and divide by the Sine of 24 degrees. The arc of the result is the Sun in the quarter beginning with Aries. In the quarter beginning with Cancer, subtract it from half a circle.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{जिनभागजीवया} (\emph{the Sine of 24 degrees})}{jina is a bhūtasaṃkhyā word for 24 (the 24 Jinas), Brahmagupta's obliquity of the ecliptic.}
\NotesEnd
\VerseBi{15.27}{\SA{द्वादशगुणिताऽक्षज्या} \SA{विषुवच्छायागुणाऽवलम्बज्या} \SA{।}\\
\SA{सममण्डलकर्णहृते} \SA{क्रान्तिज्ये} \SA{भास्करः} \SA{प्राग्वत्} \mbox{\SA{॥}~\SA{२७}~\SA{॥}}}{Multiply the Sine of the latitude by 12, or multiply the Sine of the colatitude by the equinoctial shadow, and divide by the prime vertical hypotenuse. Either quotient is the Sine of the declination, and you find the Sun as before.}
\VerseBi{15.28}{\SA{परमापक्रमजीवा} \SA{तात्कालिकसूर्यबाहुसङ्गुणिता} \SA{।}\\
\SA{सममण्डलशङ्कुहृताऽक्षज्या} \SA{तच्चापमक्षांशाः} \mbox{\SA{॥}~\SA{२८}~\SA{॥}}}{Multiply the Sine of the maximum declination by the Sine of the base of the Sun for that instant, and divide by the prime vertical gnomon. The result is the Sine of the latitude, and its arc gives the degrees of geographical latitude.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{तात्कालिकसूर्यबाहु} (\emph{the Sine of the base of the Sun for that instant})}{Here bāhu stands for bāhujyā, the Sine of the base of the Sun's longitude.}
\NotesEnd
\VerseBi{15.29}{\SA{लङ्कोदयचरदलवद्रविलग्नाभ्यां} \SA{पृथक्} \SA{पृथक्} \SA{प्राणान्} \SA{।}\\
\SA{कृत्वा} \SA{तदन्तरैक्यं} \SA{मृगकर्क्यादिषु} \SA{पृथग्लिप्ताः} \mbox{\SA{॥}~\SA{२९}~\SA{॥}}}{Compute the prāṇas separately from the Sun and from the ascendant just as for the rising times at Laṅkā and the ascensional difference. Take their difference in the half beginning with Capricorn and their sum in the half beginning with Cancer, and these are the separate minutes}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{मृगकर्क्यादिषु} (\emph{in the half beginning with Capricorn and their sum in the half beginning with Cancer})}{Literally in those beginning with Capricorn and Cancer, here meaning the two six-sign halves (Capricorn through Gemini and Cancer through Sagittarius), whereas the four corresponding phrases in 15.30 denote the four three-sign quarters.}
\NotesEnd
\VerseBi{15.30}{\SA{मेषादिषु} \SA{कर्क्यादिषु} \SA{शोध्या} \SA{भार्धात्} \SA{तुलादिषु} \SA{सभार्धाः} \SA{।}\\
\SA{मकरादिषु} \SA{संशोध्याश्चक्राद्रविभुक्तलिप्तोनाः} \mbox{\SA{॥}~\SA{३०}~\SA{॥}}}{in the quarter beginning with Aries. In the quarter beginning with Cancer subtract them from half a circle, in the quarter beginning with Libra add half a circle to them, and in the quarter beginning with Capricorn subtract them from a full circle. Then subtract the Sun's elapsed minutes from}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{भार्धात्} ... \SA{चक्रात्} (\emph{from half a circle ... from a full circle})}{bhārdha is half the circle of signs (180°, or 10,800 minutes or prāṇas) and cakra is a full circle (360°, or 21,600 minutes or prāṇas).}
\NotesEnd
\VerseBi{15.31}{\SA{लग्नकला} \SA{यद्यूनाः} \SA{सचक्रलिप्ता} \SA{विना} \SA{स्वराश्युदयैः} \SA{।}\\
\SA{एवं} \SA{स्फुटा} \SA{भवन्त्यर्कलग्नयोरन्तरप्राणाः} \mbox{\SA{॥}~\SA{३१}~\SA{॥}}}{the ascendant's minutes. If the ascendant's minutes are smaller, add the minutes of a full circle first. In this way, without your local rising times of the signs, you get the exact prāṇas between the Sun and the ascendant.}
\VerseBi{15.32}{\SA{अष्टयमाः} \SA{शून्यगुणा} \SA{दिगिषुकलोना} \SA{रदाः} \SA{सतिथिलिप्ताः} \SA{।}\\
\SA{स्वचरार्धांशैरूना} \SA{विपरीताः} \SA{संयुता} \SA{व्यस्तैः} \mbox{\SA{॥}~\SA{३२}~\SA{॥}}}{Take 28 degrees minus 10 minutes, 30 degrees minus 5 minutes, and 32 degrees plus 15 minutes: diminished by the degrees of their own ascensional differences, and in reverse order increased by those degrees in reverse order.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अष्टयमाः}, \SA{शून्यगुणाः}, \SA{दिगिषु}, \SA{रदाः}, \SA{तिथि} (\emph{28, 30, 10, 5, 32, 15})}{bhūtasaṃkhyā numbers: eight-twins (28), zero-qualities (30), directions (10), arrows (5), teeth (32), and lunar days (15)}
\NoteItem{Ink}{MATH}{\SA{अष्टयमाः} ... \SA{स्वचरार्धांशैरूनाः} (\emph{28 degrees minus 10 minutes ... degrees of their own ascensional differences})}{equatorial rising times of Aries, Taurus, and Gemini are 27°50', 29°55', and 32°15' (sum 90°, matching 1,670, 1,795, and 1,935 prāṇas); svacarārdhāṃśaiḥ denotes the three ascensional-difference parts for those signs in degrees (1 degree = 60 prāṇas)}
\NotesEnd
\VerseBi{15.33}{\SA{व्यस्ताश्चाजादीनां} \SA{कालांशैर्लग्नमिष्टघटिकांशैः} \SA{।}\\
\SA{लग्नाद्घटिकाः} \SA{कालांशकैर्विनैवं} \SA{स्वराश्युदयैः} \mbox{\SA{॥}~\SA{३३}~\SA{॥}}}{Then take the whole set beginning with Aries in reverse order. With these degrees of time and the degrees of the desired ghaṭikās, you find the ascendant. From the ascendant, you find the ghaṭikās with these degrees of time, in this way without your own rising times of the signs.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{कालांशैः}, \SA{कालांशकैः} (\emph{degrees of time})}{here kālāṃśa means the rising times of the signs expressed in degrees of oblique ascension (1 ghaṭikā = 6 degrees), not heliacal visibility degrees}
\NotesEnd
\VerseBi{15.34}{\SA{इष्टार्कचरार्धज्या} \SA{क्षयवृद्धिज्या} \SA{द्युरात्रदलगुणिता} \SA{।}\\
\SA{व्यासार्धेन} \SA{विभक्ता} \SA{क्षितिजा} \SA{द्वादशगुणा} \SA{भक्ता} \mbox{\SA{॥}~\SA{३४}~\SA{॥}}}{The Sine of the desired Sun's ascensional difference is the Sine of decrease and increase. Multiply it by the day radius and divide by the Radius, and you get the Earth Sine. Multiply the Earth Sine by 12 and divide}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{क्षयवृद्धिज्या}; \SA{द्युरात्रदल} (\emph{Sine of decrease and increase; day radius})}{kṣayavṛddhijyā is literally ``Sine of decrease and increase'' (of the half-day), synonymous with carārdhajyā; dyurātradala is literally ``half the day-and-night circle,'' i.e., day radius R cos δ}
\NotesEnd
\VerseBi{15.35}{\SA{क्रान्त्या} \SA{विषुवच्छाया} \SA{क्षितिजेष्टक्रान्तिवर्गयोगपदम्} \SA{।}\\
\SA{अग्रा} \SA{क्षितिजापक्रमजीवे} \SA{त्रिज्यागुणे} \SA{भक्ते} \mbox{\SA{॥}~\SA{३५}~\SA{॥}}}{by the Sine of the declination, and you get the equinoctial shadow. The square root of the sum of the squares of the Earth Sine and the desired Sine of the declination is the Sine of the amplitude. Multiply the Earth Sine and the Sine of the declination by the Radius and divide}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{क्रान्त्या}, \SA{इष्टक्रान्ति} (\emph{Sine of the declination, desired Sine of the declination})}{metrically shortened from krāntijyā (R sin δ), as confirmed by the formulas 12 e / (R sin δ) = s\_0 and sqrt(e\textasciicircum{}2 + (R sin δ)\textasciicircum{}2) = agrā}
\NotesEnd
\VerseBi{15.36}{\SA{अर्काग्रयाऽक्षलम्बकजीवे} \SA{दिनकृच्चरासुविज्ञाने} \SA{।}\\
\SA{अर्काज्ञाने} \SA{ज्ञाने} \SA{विषुवच्छायाचरासूनाम्} \mbox{\SA{॥}~\SA{३६}~\SA{॥}}}{by the Sun's Sine of the amplitude, and you get the Sine of the latitude and the Sine of the colatitude, when you know the Sun and the prāṇas of the ascensional difference. When you do not know the Sun, and you know the equinoctial shadow and the prāṇas of the ascensional difference:}
\VerseBi{15.37}{\SA{इष्टचरार्धस्य} \SA{ज्या} \SA{क्षयवृद्धिज्या} \SA{तदर्कवधकृत्या} \SA{।}\\
\SA{त्रिज्याविषुवच्छायावधवर्गो} \SA{युतहृतश्छेदः} \mbox{\SA{॥}~\SA{३७}~\SA{॥}}}{The Sine of the desired ascensional difference is the Sine of decrease and increase. Multiply it by 12 and square the product. Take the square of the product of the Radius and the equinoctial shadow, add the first square to it, and divide the sum by the first square. The result is the divisor}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{तदर्कवधकृत्या} (\emph{Multiply it by 12 and square the product})}{arka (``Sun'') is the bhūtasaṃkhyā number 12 (the 12 Ādityas)}
\NotesEnd
\VerseBi{15.38}{\SA{व्यासार्धकृतेर्मूलं} \SA{क्रान्तिज्या} \SA{व्यासदलगुणा} \SA{भक्ता} \SA{।}\\
\SA{जिनभागजीवया} \SA{लब्धचापमर्कः} \SA{पदैः} \SA{प्राग्वत्} \mbox{\SA{॥}~\SA{३८}~\SA{॥}}}{of the square of the Radius, and the square root of the quotient is the Sine of the declination. Multiply it by the Radius and divide by the Sine of 24 degrees. The arc of the quotient gives the Sun by the quadrants, as before.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{जिनभागजीवया} (\emph{the Sine of 24 degrees})}{bhūtasaṃkhyā number: jina = 24 (the 24 Jinas), the obliquity of the ecliptic}
\NoteItem{Ink}{MATH}{\SA{व्यासार्धकृतेर्मूलं} ... \SA{पदैः} \SA{प्राग्वत्} (\emph{of the square of the Radius ... by the quadrants, as before})}{from C = R tan δ tan φ and s\_0 = 12 tan φ, dividing R\textasciicircum{}2 by ((R s\_0)\textasciicircum{}2 + (12 C)\textasciicircum{}2)/(12 C)\textasciicircum{}2 and taking the square root gives R sin δ; placing the Sun from the bhuja arc requires knowing its quadrant (Aries: arc; Cancer: 180° \(-\) arc; Libra: 180° + arc; Capricorn: 360° \(-\) arc)}
\NotesEnd
\VerseBi{15.39}{\SA{विषुवच्छायाभक्ता} \SA{स्वचरार्धज्येष्टयाऽन्यया} \SA{गुणिता} \SA{।}\\
\SA{लब्धस्य} \SA{चापमिष्टच्छायायाश्चरदलप्राणाः} \mbox{\SA{॥}~\SA{३९}~\SA{॥}}}{Divide your own Sine of the ascensional difference by your equinoctial shadow, and multiply by another desired equinoctial shadow. The arc of the result is the prāṇas of the ascensional difference for that desired shadow.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{विषुवच्छायाभक्ता} ... \SA{चरदलप्राणाः} (\emph{Divide your own Sine of the ascensional difference ... desired shadow})}{holds for the same solar declination at both places (since R sin ω = (R tan δ / 12) s\_0 is proportional to s\_0) and requires the resulting Sine not to exceed the Radius (outside polar day or night); the same conditions apply to the converse in 15.40}
\NotesEnd
\VerseBi{15.40}{\SA{स्वचरार्धज्याभक्ता} \SA{विषुवच्छायेष्टचरदलासूनाम्} \SA{।}\\
\SA{गुणिता} \SA{ज्ययेष्टचरदलविषुवच्छायाफलं} \SA{भवति} \mbox{\SA{॥}~\SA{४०}~\SA{॥}}}{Divide your equinoctial shadow by your own Sine of the ascensional difference, and multiply by the Sine of the desired prāṇas of the ascensional difference. The result is the equinoctial shadow for that desired ascensional difference.}
\VerseBi{15.41}{\SA{मध्यच्छायाग्रमुदक्} \SA{शङ्कुतलाद्दक्षिणा} \SA{नता} \SA{भागाः} \SA{।}\\
\SA{दक्षिणतो} \SA{यदि} \SA{सौम्याः} \SA{स्वाक्षांशाः} \SA{सर्वदा} \SA{याम्याः} \mbox{\SA{॥}~\SA{४१}~\SA{॥}}}{If the tip of the midday shadow lies north of the base of the gnomon, the degrees of zenith distance are south. If it lies to the south, they are north. Your own degrees of geographical latitude are always south.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{शङ्कुतलात्} (\emph{from the base of the gnomon})}{here literally the foot of the physical gnomon on the ground, distinct from the trigonometric distance S tan φ called śaṅkutala in 15.47 to 15.51}
\NoteItem{Ink}{MATH}{\SA{स्वाक्षांशाः} \SA{सर्वदा} \SA{याम्याः} (\emph{Your own degrees of geographical latitude are always south})}{assumes an observer in the northern hemisphere, where the celestial equator crosses the meridian south of the zenith so that the equinoctial noon zenith distance is always south}
\NotesEnd
\VerseBi{15.42}{\SA{द्युदलनताक्षांशानामेकदिशामन्तरं} \SA{युतिर्भेदे} \SA{।}\\
\SA{क्रान्त्यंशाः} \SA{प्राग्वदिनः} \SA{क्रान्त्यंशैरेवमक्षांशाः} \mbox{\SA{॥}~\SA{४२}~\SA{॥}}}{Take the degrees of midday zenith distance and of geographical latitude. If they have the same direction, take their difference. If their directions differ, take their sum. That gives the degrees of declination, and from them you find the Sun as before. In the same way, with the degrees of declination you find the degrees of geographical latitude.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{द्युदलनताक्षांशानामेकदिशामन्तरं} \SA{युतिर्भेदे} (\emph{If they have the same direction, take their difference. If their directions differ, take their sum})}{taking south as positive gives z = φ + δ, so both δ = z - φ and φ = z - δ obey the same rule (difference for same direction, sum for opposite directions)}
\NotesEnd
\VerseBi{15.43}{\SA{उदयज्येष्टापक्रमजीवाकृत्यन्तरात्} \SA{पदं} \SA{क्षितिजा} \SA{।}\\
\SA{व्यासार्धगुणा} \SA{क्षितिजा} \SA{भक्तोदयजीवयाऽक्षज्या} \mbox{\SA{॥}~\SA{४३}~\SA{॥}}}{The square root of the difference between the squares of the Sine of the rising amplitude and the desired Sine of the declination is the Earth Sine. Multiply the Earth Sine by the Radius and divide by the Sine of the rising amplitude, and you get the Sine of the latitude.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{उदयज्या}, \SA{उदयजीवया} (\emph{Sine of the rising amplitude})}{udayajyā / udayajīvā is literally ``rising Sine,'' here synonymous with agrā (Sine of the amplitude, R sin A = R sin δ / cos φ)}
\NotesEnd
\VerseBi{15.44}{\SA{उदयज्यया} \SA{विभक्ता} \SA{क्रान्तिज्या} \SA{व्यासदलगुणा} \SA{लम्बः} \SA{।}\\
\SA{द्वादशगुणिता} \SA{क्षितिजा} \SA{विषुवच्छायाहृता} \SA{क्रान्तिः} \mbox{\SA{॥}~\SA{४४}~\SA{॥}}}{Divide the Sine of the declination by the Sine of the rising amplitude and multiply by the Radius, and you get the Sine of the colatitude. Multiply the Earth Sine by 12 and divide by the equinoctial shadow, and you get the Sine of the declination.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{लम्बः}; \SA{क्रान्तिः} (\emph{Sine of the colatitude; Sine of the declination})}{metrically shortened from lambajyā (R cos φ) and krāntijyā (R sin δ)}
\NotesEnd
\VerseBi{15.45}{\SA{यष्टिव्यासार्धेऽग्रा} \SA{प्राच्यपरा} \SA{भास्करान्तरांशज्या} \SA{।}\\
\SA{द्विगुणमुदयास्तसूत्रं} \SA{तत्त्रिज्याकृतिविशेषपदम्} \mbox{\SA{॥}~\SA{४५}~\SA{॥}}}{With the staff as Radius, the Sine of the amplitude is the Sine of the degrees between the east-west line and the Sun. Double the square root of the difference between the squares of that Sine and the Radius, and you get the rising-setting line.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{यष्टिव्यासार्धे}; \SA{उदयास्तसूत्रम्} (\emph{With the staff as Radius; rising-setting line})}{yaṣṭi is the measuring staff of length equal to the Radius (used in the horizon circle of radius R, with the Sun observed at rising or setting, read from the page image); udayāstasūtra is the chord joining the rising and setting points, of length 2 sqrt(R\textasciicircum{}2 - agrā\textasciicircum{}2)}
\NotesEnd
\VerseBi{15.46}{\SA{द्युदले} \SA{शङ्कुनतज्ये} \SA{प्राच्यपराया} \SA{यदि} \SA{स्थितः} \SA{शङ्कुः} \SA{।}\\
\SA{उदगूना} \SA{दक्षिणतस्तदन्तरेणाधिकाऽर्काग्रा} \mbox{\SA{॥}~\SA{४६}~\SA{॥}}}{At midday, you have the gnomon and the Sine of the zenith distance. If the gnomon stands north of the east-west line, diminish the Sun's Sine of the amplitude by the interval between them. If the gnomon stands to the south, increase the Sine of the amplitude by that interval}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{द्युदले} \SA{शङ्कुनतज्ये} (\emph{At midday, you have the gnomon and the Sine of the zenith distance})}{on the staff-circle of radius R, at midday the vertical height of the Sun is śaṅku and its horizontal distance from the east-west line is natajyā; at other times (15.49) the method shifts to the shadow circle}
\NotesEnd
\VerseBi{15.47}{\SA{उत्तरगोलेऽग्रोनं} \SA{तदन्तरं} \SA{याम्यगोलगे} \SA{सूर्ये} \SA{।}\\
\SA{शङ्कुतलं} \SA{शङ्कुहृतं} \SA{विषुवच्छायाद्विषट्कगुणम्} \mbox{\SA{॥}~\SA{४७}~\SA{॥}}}{in the northern hemisphere. When the Sun is in the southern hemisphere, diminish that interval by the Sine of the amplitude. That is the base of the gnomon. Divide the base of the gnomon by the gnomon and multiply by 12, and you get the equinoctial shadow.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{द्विषट्कगुणम्} (\emph{multiply by 12})}{literally ``multiplied by two sixes'' (2 \(\times\) 6 = 12, the length of the standard gnomon in digits)}
\NotesEnd
\VerseBi{15.48}{\SA{शङ्कुतलशङ्कुगुणिते} \SA{त्रिज्ये} \SA{तद्वर्गयुतिपदविभक्ते} \SA{।}\\
\SA{अक्षावलम्बकज्ये} \SA{द्युदलस्थेऽर्केऽन्यदा} \SA{द्युदलात्} \mbox{\SA{॥}~\SA{४८}~\SA{॥}}}{Take the square root of the sum of the squares of the base of the gnomon and the gnomon. Multiply the Radius by each of the two and divide by that square root. You get the Sine of the latitude and the Sine of the colatitude when the Sun stands at midday. At a time other than midday,}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{अन्यदा} \SA{द्युदलात्} (\emph{At a time other than midday,})}{as Sudhākara notes, read from the page image, anyadā dyudalāt introduces the shadow-circle rule of 15.49 to 15.50 rather than modifying 15.48, though mathematically the 15.48 formula holds at any time once śaṅkutala and śaṅku are known}
\NotesEnd
\VerseBi{15.49}{\SA{छायावृत्तेऽर्काग्रा} \SA{कर्णगुणा} \SA{व्यासदलहृताऽर्काग्रा} \SA{।}\\
\SA{प्राच्यपरा} \SA{शङ्क्वन्तरमुत्तरयाम्यं} \SA{तदूनयुता} \mbox{\SA{॥}~\SA{४९}~\SA{॥}}}{multiply the Sun's Sine of the amplitude by the hypotenuse of the shadow and divide by the Radius, and you get the Sun's Sine of the amplitude in the shadow circle. Take the interval between the east-west line and the gnomon, north or south. Subtract it from that Sine of the amplitude when north, or add it when south,}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{प्राच्यपरा} \SA{शङ्क्वन्तरमुत्तरयाम्यं} (\emph{the interval between the east-west line and the gnomon, north or south})}{scaling the sphere of Radius R by K / R = 12 / S maps agrā to a\_c = agrā K / R and śaṅkutala to s\_0; the east-west line is drawn through the shadow tip, so the gnomon stands north of it when the shadow falls south and south of it when the shadow falls north}
\NotesEnd
\VerseBi{15.50}{\SA{उत्तरगोले} \SA{याम्ये} \SA{विषुवच्छायाऽग्रयाऽन्तरं} \SA{हीनम्} \SA{।}\\
\SA{एवं} \SA{विषुवच्छाया} \SA{युक्तविहीनाऽन्तरेणाग्रा} \mbox{\SA{॥}~\SA{५०}~\SA{॥}}}{in the northern hemisphere, and you get the equinoctial shadow. In the southern hemisphere, diminish that interval by the Sine of the amplitude to get the equinoctial shadow. In the same way, increase or diminish the equinoctial shadow by that interval, and you get the Sine of the amplitude.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{एवं} \SA{विषुवच्छाया} \SA{युक्तविहीनाऽन्तरेणाग्रा} (\emph{increase or diminish the equinoctial shadow by that interval, and you get the Sine of the amplitude})}{inverts 15.49 (add when north, subtract when south); in the southern hemisphere, where the southward interval exceeds s\_0, taking the difference gives the southern amplitude Sine}
\NotesEnd
\VerseBi{15.51}{\SA{बाहुः} \SA{क्रान्तिः} \SA{कोटिः} \SA{क्षितिजा} \SA{तद्वर्गयुतिपदं} \SA{कर्णः} \SA{।}\\
\SA{अग्रोदयास्तसूत्राद्दक्षिणतो} \SA{दृश्यशङ्कुतलम्} \mbox{\SA{॥}~\SA{५१}~\SA{॥}}}{The Sine of the declination is the base, the Earth Sine is the upright, and the square root of the sum of their squares is the hypotenuse, which is the Sine of the amplitude. For a visible body, the base of the gnomon lies to the south of the rising-setting line.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{क्रान्तिः} (\emph{Sine of the declination})}{metrically shortened from krāntijyā}
\NoteItem{Ink}{MATH}{\SA{उदयास्तसूत्राद्दक्षिणतो} \SA{दृश्यशङ्कुतलम्} (\emph{For a visible body, the base of the gnomon lies to the south of the rising-setting line})}{assumes a northern-hemisphere observer (φ > 0), for whom any body above the horizon (S > 0) projects south of the rising-setting line by śaṅkutala = S tan φ}
\NotesEnd
\VerseBi{15.52}{\SA{त्रिज्याक्षयवृद्धिज्यै}\allowbreak{}\SA{क्यान्तरमुदगि}\allowbreak{}\SA{तरयोर्दिनार्धान्त्या} \SA{।}\\
\SA{व्यासार्धचरार्धज्या}\allowbreak{}\SA{न्तरसंयोगोऽर्धरात्रान्त्या} \mbox{\SA{॥}~\SA{५२}~\SA{॥}}}{Take the sum of the Radius and the Sine of decrease and increase in the northern hemisphere, and their difference in the other hemisphere, and you get the end-Sine of half the day. Take the difference of the Radius and the Sine of the ascensional difference in the northern hemisphere, and their sum in the other hemisphere, and you get the end-Sine of half the night.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{दिनार्धान्त्या}, \SA{अर्धरात्रान्त्या} (\emph{end-Sine of half the day, end-Sine of half the night})}{antyā is literally the ``final'' line (extended Versed Sine at noon or midnight), equal to R \(\pm\) R sin ω}
\NotesEnd
\VerseBi{15.53}{\SA{उत्क्रमजीवाचापं} \SA{क्रमजीवाचापसहितमधिकं} \SA{चेत्} \SA{।}\\
\SA{दिनरात्र्यर्धप्राणाः} \SA{पृथग्विना} \SA{चरदलप्राणैः} \mbox{\SA{॥}~\SA{५३}~\SA{॥}}}{Take the arc of the Versed Sine, and if the value exceeds the Radius, add the arc of the direct Sine of the excess. Taken separately, these give the prāṇas of half the day and half the night, without the prāṇas of the ascensional difference.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{क्रमजीवा} (\emph{direct Sine})}{literally ``order-Sine,'' contrasting the ordinary Sine with utkramajīvā (Versed Sine)}
\NoteItem{Ink}{MATH}{\SA{उत्क्रमजीवाचापं} \SA{क्रमजीवाचापसहितमधिकं} \SA{चेत्} (\emph{Take the arc of the Versed Sine, and if the value exceeds the Radius, add the arc of the direct Sine of the excess})}{when the end-Sine exceeds R, it splits as R + (antyā - R), giving arcvers(R) + arcsin(antyā - R) = 5,400 + ω prāṇas (vinā caradalaprāṇaiḥ means without first computing the arc of the ascensional difference); conversely in 15.54, when half the day exceeds 90°, the end-Sine is vers(90°) + Sin(half-day - 90°) = R + R sin ω}
\NotesEnd
\VerseBi{15.54}{\SA{दिवसार्धोत्क्रमजी}\allowbreak{}\SA{वाधिकक्रमज्याऽधिका} \SA{दिनार्धान्त्या} \SA{।}\\
\SA{व्यासार्धदिनार्धान्त्यान्तरं} \SA{चरज्याऽक्षजीवाऽतः} \mbox{\SA{॥}~\SA{५४}~\SA{॥}}}{The Versed Sine of half the day, increased by the direct Sine of any excess, is the end-Sine of half the day. The difference between the Radius and the end-Sine of half the day is the Sine of the ascensional difference, and from that you get the Sine of the latitude.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{चरज्याऽक्षजीवाऽतः} (\emph{is the Sine of the ascensional difference, and from that you get the Sine of the latitude})}{finding the Sine of the latitude from the Sine of the ascensional difference requires knowing the Sun (15.34 to 15.36), as Sudhākara notes, read from the page image}
\NotesEnd
\VerseBi{15.55}{\SA{स्वाहोरात्रार्धसमा} \SA{यत्राक्षज्यावलम्बकः} \SA{क्रान्त्या} \SA{।}\\
\SA{मेषादिगस्य} \SA{तावद्यावत्} \SA{कर्क्यादिगस्य} \SA{रवेः} \mbox{\SA{॥}~\SA{५५}~\SA{॥}}}{At a place where the Sine of the latitude equals the day radius, and the Sine of the colatitude equals the Sine of the declination, from that point with the Sun in the signs beginning with Aries until that point with the Sun in the signs beginning with Cancer,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{स्वाहोरात्रार्ध}; \SA{अवलम्बकः}, \SA{क्रान्त्या} (\emph{day radius; Sine of the colatitude, Sine of the declination})}{svāhorātrārdha is literally ``half the day-and-night circle'' (day radius R cos δ); avalambaka and krānti are metrically shortened for the corresponding Sines}
\NotesEnd
\VerseBi{15.56}{\SA{नास्तमयस्तत्र} \SA{तुलामकरादिस्थस्य} \SA{नोदयोऽर्कस्य} \SA{।}\\
\SA{तन्मध्यान्तरलिप्ता} \SA{मध्यमभुक्त्या} \SA{हृता} \SA{दिवसाः} \mbox{\SA{॥}~\SA{५६}~\SA{॥}}}{there is no setting there. For the Sun between those points in the signs beginning with Libra and Capricorn, there is no rising. Divide the minutes of arc in the difference between their mean positions by the mean daily motion, and you get the days.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{तन्मध्यान्तरलिप्ता} (\emph{the minutes of arc in the difference between their mean positions})}{Sudhākara reads tat-madhya-antara-liptāḥ as the difference between the two mean Suns at those limits, read from the page image, making division by the mean daily motion exact across solar anomaly; parsing madhyāntara merely as ``interval between them'' would approximate the duration from true longitudes}
\NotesEnd
\VerseBi{15.57}{\SA{कोणच्छायाकृतिद}\allowbreak{}\SA{लपदविषुव}\allowbreak{}\SA{च्छाययोरुदग्नृतलम्} \SA{।}\\
\SA{प्राच्यपराया} \SA{यद्यैक्यमन्तरं} \SA{याम्यदिक्स्थं} \SA{चेत्} \mbox{\SA{॥}~\SA{५७}~\SA{॥}}}{Take the square root of half the square of the shadow in an intermediate direction, and take the equinoctial shadow. If the foot of the gnomon stands north of the east-west line, take their sum. If it stands to the south, take their difference.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{नृतलम्} (\emph{foot of the gnomon})}{literally ``base of the man'' (nṛ = nara = gnomon), meaning the physical foot of the gnomon on the ground relative to the east-west line drawn through the shadow tip}
\NoteItem{Ink}{MATH}{\SA{कोणच्छायाकृतिदलपदविषुवच्छाययोः} ... \SA{अन्तरं} (\emph{square root of half the square of the shadow in an intermediate direction ... difference})}{at 45° azimuth the shadow's north-south component is s\_k / sqrt(2) = sqrt(s\_k\textasciicircum{}2 / 2); combining it with s\_0 gives a\_c = agrā K / R (15.50), and multiplying by (R cos φ) / K in 15.58 yields R sin δ}
\NotesEnd
\VerseBi{15.58}{\SA{कोणच्छायाकर्णेन} \SA{भक्तमवलम्बकेन} \SA{सङ्गुणितम्} \SA{।}\\
\SA{इष्टापक्रमजीवा} \SA{त्रिप्रश्नोक्त्या} \SA{स्फुटोऽर्कोऽतः} \mbox{\SA{॥}~\SA{५८}~\SA{॥}}}{Divide this by the hypotenuse of the shadow in an intermediate direction and multiply by the Sine of the colatitude, and you get the desired Sine of the declination. From this you find the true Sun by the rule of the Three Questions.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अवलम्बकेन} (\emph{Sine of the colatitude})}{metrically shortened from avalambakajyayā}
\NotesEnd
\VerseBi{15.59}{\SA{मध्यमगतिस्फुटगतित्रिप्रश्नान्} \SA{सोत्तरान्} \SA{विजानाति} \SA{।}\\
\SA{यः} \SA{स} \SA{भवत्याचार्यो} \SA{ब्रह्मोक्तज्ञानतन्त्रज्ञः} \mbox{\SA{॥}~\SA{५९}~\SA{॥}}}{Whoever understands mean motion, true motion, and the Three Questions together with their answers becomes a master who knows the treatise of knowledge spoken by Brahmā.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ब्रह्मोक्तज्ञानतन्त्रज्ञः} (\emph{who knows the treatise of knowledge spoken by Brahmā})}{echoes 1.2 (brahmoktaṃ grahagaṇitam); Brahmā is retained as a name}
\NotesEnd
\VerseBi{15.60}{\SA{अध्यायः} \SA{पञ्चदशस्त्रिप्रश्नस्योत्तरं} \SA{यदिह} \SA{नोक्तम्} \SA{।}\\
\SA{आर्याषष्ट्योक्तं} \SA{तद्गोलादुत्प्रेक्ष्य} \SA{बुद्धिमता} \mbox{\SA{॥}~\SA{६०}~\SA{॥}}}{The fifteenth chapter, the Supplement on the Three Questions, has been told in 60 āryā verses. Whatever has not been told here, an intelligent person should reason out from the sphere.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{उत्प्रेक्ष्य} (\emph{should reason out})}{elliptic gerund (utprekṣya, metrically required for the light sixth gaṇa of the āryā second half) with understood jñeyam (``should be understood''), as Sudhākara glosses, read from the page image}
\NotesEnd
\BGChapter{16}{CHAPTER 16}{\SA{ग्रहणोत्तर}}{Grahaṇottara}{Supplement on Eclipses}{Scale drawings of lunar and solar eclipses, deflection Sines, 177-day eclipse-interval motions, and eclipse corrections.}{Ch. 16 · Eclipses Supp.}
\VerseBi{16.1}{\SA{ग्रहणग्रहसंयोगग्रहर्क्षयोगेषु} \SA{सर्वतन्त्रविदाम्} \SA{।}\\
\SA{आचार्यश्छेद्यकविद्यतस्ततश्छेद्यकं} \SA{वक्ष्ये} \mbox{\SA{॥}~\SA{१}~\SA{॥}}}{Among all who know the treatises, the one who knows graphical projection is the master in eclipses, conjunctions of planets, and conjunctions of planets with stars. Because of this, I will explain graphical projection.}
\NotesBegin
\NoteItem{Sea}{TERM}{chedyaka (\emph{graphical projection})}{literally ``cutting'' or ``sectioning'', the art of projecting eclipses and conjunctions onto a flat surface with intersecting circles and cords}
\NotesEnd
\VerseBi{16.2}{\SA{दुर्जनकृतघ्नश}\allowbreak{}\SA{त्रुप्रतिकञ्चुक}\allowbreak{}\SA{कारिपतितमूर्खेभ्यः} \SA{।}\\
\SA{छेद्यकमदेयमेभ्यो} \SA{ददतः} \SA{सुकृतायुषोर्नाशः} \mbox{\SA{॥}~\SA{२}~\SA{॥}}}{Do not give graphical projection to the wicked, the ungrateful, enemies, those who act as adversaries, the fallen, or fools. Whoever gives it to them loses both merit and length of life.}
\NotesBegin
\NoteItem{Sea}{TERM}{pratikañcukakārin (\emph{those who act as adversaries})}{literally ``one who puts on counter-armor'', an adversary or hostile opponent; Dvivedin glosses it as piśuna (``backbiter/slanderer'', read from the page image)}
\NoteItem{Sea}{TERM}{sukṛta (\emph{merit})}{literally ``good deeds'', religious and moral merit accumulated by right action}
\NoteItem{Sea}{TERM}{patita (\emph{the fallen})}{those fallen from dharma or social standing}
\NotesEnd
\VerseBi{16.3}{\SA{उषिताय} \SA{दीर्घकालं} \SA{शिष्याय} \SA{गुणान्विताय} \SA{भक्ताय} \SA{।}\\
\SA{भ्रात्रे} \SA{वा} \SA{सुहृदे} \SA{वा} \SA{सुताय} \SA{वा} \SA{छेद्यकं} \SA{देयम्} \mbox{\SA{॥}~\SA{३}~\SA{॥}}}{Give graphical projection to a devoted student of good qualities who has lived with you for a long time, or to a brother, a close friend, or a son.}
\VerseBi{16.4}{\SA{विषुवदपमण्डलदिशो} \SA{वलनज्याभिर्ग्रहात्त्रिगृहवृत्ते} \SA{।}\\
\SA{सम्पर्के} \SA{ग्राह्ये} \SA{वा} \SA{यो} \SA{वेत्ति} \SA{च्छेद्यकज्ञः} \SA{सः} \mbox{\SA{॥}~\SA{४}~\SA{॥}}}{Whoever knows the directions of the equator and the ecliptic around a planet from the deflection Sines, whether on the circle of the Radius, on the contact circle, or on the disk of the one that is seized, knows graphical projection.}
\NotesBegin
\NoteItem{Sea}{TERM}{viṣuvad-apamaṇḍala (\emph{the equator and the ecliptic})}{viṣuvat here is the celestial equator (true east-west circle) and apamaṇḍala (literally declination-circle) is the ecliptic}
\NoteItem{Sea}{TERM}{trigṛhavṛtta (\emph{the circle of the Radius})}{literally ``the circle of three signs'', whose radius is the Sine of three signs (90 degrees), the Radius}
\NoteItem{Sea}{TERM}{samparka (\emph{contact circle})}{the circle whose radius equals half the sum of the diameters of the eclipsing and eclipsed disks}
\NotesEnd
\VerseBi{16.5}{\SA{सम्पर्कमण्डले} \SA{यः} \SA{प्रग्रहमोक्षौ} \SA{पृथक्} \SA{स्वविक्षेपात्} \SA{।}\\
\SA{मध्यान्मध्यग्रासं} \SA{परिलिखति} \SA{च्छेद्यकज्ञः} \SA{सः} \mbox{\SA{॥}~\SA{५}~\SA{॥}}}{Whoever draws the touch and the release separately on the contact circle from their own latitudes, and draws the middle bite from the center, knows graphical projection.}
\NotesBegin
\NoteItem{Sea}{TERM}{pragraha, mokṣa, madhyagrāsa (\emph{the touch, the release, the middle bite})}{first contact, last contact, and maximum obscured part at mid-eclipse}
\NotesEnd
\VerseBi{16.6}{\SA{परिलिखतीष्टग्रासं} \SA{तात्कालिकबाहुकोटिकर्णैर्यः} \SA{।}\\
\SA{अथ} \SA{वा} \SA{निमीलनोन्मीलनद्वयं} \SA{छेद्यकज्ञः} \SA{सः} \mbox{\SA{॥}~\SA{६}~\SA{॥}}}{Whoever draws a desired bite, or the pair of the closing and the opening, with the base, upright, and hypotenuse for that instant knows graphical projection.}
\NotesBegin
\NoteItem{Sea}{TERM}{nimīlana, unmīlana (\emph{the closing, the opening})}{beginning of totality and end of totality}
\NotesEnd
\VerseBi{16.7}{\SA{ग्राह्यं} \SA{परिलिख्यैक्यं} \SA{परिलिखति} \SA{प्रग्रहादिकं} \SA{तत्र} \SA{।}\\
\SA{भूमौ} \SA{यः} \SA{फलके} \SA{वा} \SA{परिवर्त्त्य} \SA{च्छेद्यकज्ञः} \SA{सः} \mbox{\SA{॥}~\SA{७}~\SA{॥}}}{Whoever draws the disk of the one that is seized and the sum circle, and draws the touch and the rest there, on the ground or reversed on a board, knows graphical projection.}
\NotesBegin
\NoteItem{Ochre}{DOUBT}{parilikhyāikyam (\emph{draws the disk of the one that is seized and the sum circle})}{1902 and the 1497 MS read parilikhyāikyam and 1966 reads parilikhitaikyam, and Dvivedin glosses aikyam as mānaikyārdhavṛttam (``the circle of half the sum of diameters'', read from the page image); yet verses 19 to 25 draw only the seized disk, so parilikhyaikam (``having drawn the seized disk alone'') remains a possible underlying reading}
\NotesEnd
\VerseBi{16.8}{\SA{देशान्तरं} \SA{यथागतदृक्प्रग्रहणान्तराद्विजानाति} \SA{।}\\
\SA{यो} \SA{रेखातोऽध्वानं} \SA{पर्वेष्टदिनात्} \SA{स} \SA{तन्त्रज्ञः} \mbox{\SA{॥}~\SA{८}~\SA{॥}}}{Whoever knows how to find the difference of longitude and the distance from the prime meridian from the difference between the computed and observed touch, and how to find a syzygy from a desired day, knows the treatises.}
\VerseBi{16.9}{\SA{यो} \SA{वेत्ति} \SA{राहुमार्गं} \SA{तेनेष्टग्रासमिष्टकालाद्वा} \SA{।}\\
\SA{ग्रासं} \SA{ग्रासात्} \SA{कालं} \SA{जानाति} \SA{च्छेद्यकज्ञः} \SA{सः} \mbox{\SA{॥}~\SA{९}~\SA{॥}}}{Whoever knows the path of Rāhu, and from it knows a desired bite, or knows the bite from a desired time and the time from a bite, knows graphical projection.}
\VerseBi{16.10}{\SA{ग्रासप्रमाणयोगग्राह्यग्राहकदलानि} \SA{वलनज्या} \SA{।}\\
\SA{विक्षेपश्चापरतो} \SA{भवति} \SA{रवेः} \SA{पूर्वतः} \SA{शशिनः} \mbox{\SA{॥}~\SA{१०}~\SA{॥}}}{Half the sum of the eclipse diameters, half of the one that is seized, half of the one that seizes, the deflection Sine, and the latitude lie on the west for the Sun and on the east for the Moon.}
\NotesBegin
\NoteItem{Ink}{MATH}{grāsapramāṇayogagrāhyagrāhakadalāni (\emph{Half the sum of the eclipse diameters, half of the one that is seized, half of the one that seizes})}{1902 printed grasapramāṇa (missing ā, corrected to grāsa in the restored text), which Dvivedin glosses as mānaikya (``sum of the diameters'', read from the page image), while the 1497 MS and 1966 both read vyāsapramāṇa (``diameter measures'') and prabhṛti (``beginning from'') for bhavati; these three radii, the deflection Sine, and the latitude are scaled into digits in verses 11 to 13, and an eclipse begins on the west limb of the Sun and the east limb of the Moon}
\NotesEnd
\VerseBi{16.11}{\SA{दिनदलविभक्त}\allowbreak{}\SA{जिनगुणदिन}\allowbreak{}\SA{गतशेषाल्पजी}\allowbreak{}\SA{वयेषुगुणम्} \SA{।}\\
\SA{त्रिज्यार्धमधिकम}\allowbreak{}\SA{ङ्गुललिप्तास्त्रिगृहज्यया} \SA{भक्तम्} \mbox{\SA{॥}~\SA{११}~\SA{॥}}}{Take the smaller of the elapsed and remaining parts of the day, multiply it by 24, divide by half the day, and find its Sine. Multiply half the Radius by 5, add that Sine, and divide by the Radius. That gives the minutes per digit.}
\NotesBegin
\NoteItem{Sea}{TERM}{jina, iṣu, trigṛhajyā (\emph{24, 5, Radius})}{bhūtasaṃkhyā: jina = 24 (the 24 Jinas, matching the 24 tabular Sine steps in 90 degrees), iṣu = 5 (arrows); trigṛhajyā is literally the Sine of three signs}
\NoteItem{Ink}{MATH}{dinadalavibhaktajinaguṇa... (\emph{Multiply half the Radius by 5, add that Sine, and divide by the Radius})}{gives 2.5 + J/R minutes per digit, ranging from 2.5' at the horizon (3.0' at 30 degrees) to 3.5' at the meridian, making the disks appear larger near the horizon}
\NotesEnd
\VerseBi{16.12}{\SA{ज्या} \SA{ना} \SA{चेज्ज्याद्वितयादङ्गु}\allowbreak{}\SA{ललिप्तास्त्रिसङ्गु}\allowbreak{}\SA{णत्रियुतात्} \SA{।}\\
\SA{ज्याद्वितययुक्तिभक्तात्} \SA{तद्वितुषयवोदरैः} \SA{षड्भिः} \mbox{\SA{॥}~\SA{१२}~\SA{॥}}}{If the Sine is the Sine of altitude, take twice that Sine, add 3 times the Radius, add twice the Radius, and divide by twice the Radius to get the minutes per digit. That digit equals the widths of 6 husked barleycorns.}
\NotesBegin
\NoteItem{Sea}{TERM}{nā (\emph{Sine of altitude})}{nominative singular of nṛ (``man''), a standard astronomical name for the gnomon or Sine of altitude (śaṅku), metrically required to be long nā}
\NoteItem{Sea}{TERM}{vituṣayavodara (\emph{the widths of husked barleycorns})}{literally ``bellies of husked barleycorns''; 6 husked barleycorns side by side define 1 digit (aṅgula)}
\NoteItem{Ochre}{DOUBT}{jyādvitayād ... trisaṅguṇatriyutāt jyādvitayayuktibhaktāt (\emph{take twice that Sine, add 3 times the Radius, add twice the Radius, and divide by twice the Radius})}{corrupt across all witnesses: 1902 prints jyānācejyādvitīyad...trisaṅgaṇāt trihatāt, 1497 MS reads yonācetpyādvitayād...trisaṅguṇāṣṭahṛtāt (1966 trisaṅguṇāṣṭahatāt), while Dvivedin proposes in brackets trisaṅguṇatriyutāt | jyādvitayayuktabhaktād vā satuṣayavodaraiḥ (read from the page image), taking jyādvitaya as 2 śaṅku in half a and 2 R in half b and tri as trijyā to yield (2 śaṅku + 3 R + 2 R)/(2 R) = 2.5 + śaṅku/R (matching verse 11); the restored text adopts Dvivedin's first half while retaining jyādvitayayuktibhaktāt tadvituṣa- from 1497 MS/1966, so the original rule remains unsettled}
\NotesEnd
\VerseBi{16.13}{\SA{व्यासवलनापवर्त्तनमेकेनेष्टेन} \SA{कार्यमितरेषाम्} \SA{।}\\
\SA{अङ्गुलकलाभिरेवं} \SA{शशिसितपरिलेखसूत्राणाम्} \mbox{\SA{॥}~\SA{१३}~\SA{॥}}}{Reduce the diameter and the deflection by one chosen divisor, and reduce the other quantities by the minutes per digit. Do the same for the cords in the drawing of the bright part of the Moon.}
\NotesBegin
\NoteItem{Ink}{MATH}{vyāsa-valanāpavarttanam (\emph{Reduce the diameter and the deflection})}{vyāsa here stands for the Radius (vyāsārdha/trijyā, as Dvivedin notes, read from the page image), since the deflection angle depends only on the ratio of the deflection Sine to the Radius and is preserved under any common divisor}
\NoteItem{Sea}{TERM}{sūtra (\emph{cords})}{measuring strings or lines laid out on the ground or board}
\NotesEnd
\VerseBi{16.14}{\SA{प्रथमे} \SA{वलनज्याभिर्दिशो} \SA{द्वितीये} \SA{यथादिशं} \SA{भानोः} \SA{।}\\
\SA{आद्यन्तौ} \SA{विक्षेपौ} \SA{मध्यान्मध्योऽन्यथा} \SA{शशिनः} \mbox{\SA{॥}~\SA{१४}~\SA{॥}}}{On the first circle, mark the directions with the deflection Sines. On the second circle, lay off the initial and final latitudes in their own directions for the Sun, and lay off the middle latitude from the center. For the Moon, lay them off in the opposite directions.}
\NotesBegin
\NoteItem{Ink}{MATH}{prathame ... dvitīye (\emph{On the first circle ... On the second circle})}{the first circle is the scaled Radius circle (trigṛhavṛtta) and the second is the contact circle; latitudes keep their own direction for the Sun (since the Moon carries the latitude relative to the Sun on the ecliptic) and reverse for the Moon (since the Earth's shadow lies on the ecliptic opposite to the Moon's latitude)}
\NotesEnd
\VerseBi{16.15}{\SA{विक्षेपाग्राद्ग्राह्यं} \SA{परिलिख्य} \SA{ग्राहकप्रमाणेन} \SA{।}\\
\SA{प्रग्रहमोक्षग्रासा} \SA{भूपरिलेखे} \SA{भवन्त्येवम्} \mbox{\SA{॥}~\SA{१५}~\SA{॥}}}{From the tip of each latitude, draw across the disk of the one that is seized with the measure of the one that seizes. In this way you get the touch, the release, and the bite in a drawing on the ground.}
\NotesBegin
\NoteItem{Ink}{MATH}{grāhakapramāṇena (\emph{with the measure of the one that seizes})}{here and in verses 18, 22, 25, and 41, the measure or diameter of the seizing body means its semi-diameter (radius)}
\NotesEnd
\VerseBi{16.16}{\SA{पश्चात्} \SA{प्रग्रहणे} \SA{प्राग्मोक्षे} \SA{रविबिम्बमध्यतो} \SA{बाहुः} \SA{।}\\
\SA{स्ववलनसिद्धज्यादिशि} \SA{विपरीतः} \SA{शीतकरमध्यात्} \mbox{\SA{॥}~\SA{१६}~\SA{॥}}}{Lay off the base from the center of the Sun's disk along the direction of the chord established by its own deflection, westward for the touch and eastward for the release. From the center of the Moon, reverse these directions.}
\NotesBegin
\NoteItem{Ink}{MATH}{paścāt pragrahaṇe prāg mokṣe (\emph{westward for the touch and eastward for the release})}{for the touch-half (before mid-eclipse) and the release-half (after mid-eclipse); the base is the longitudinal separation along the deflected ecliptic at the chosen instant}
\NotesEnd
\VerseBi{16.17}{\SA{भानुमतो} \SA{बाह्वग्राद्यथादिशं} \SA{कोटिरन्यथा} \SA{शशिनः} \SA{।}\\
\SA{रविशशिमध्यात्} \SA{कर्णस्तिर्यक्} \SA{कर्णाग्रकोटियुतेः} \mbox{\SA{॥}~\SA{१७}~\SA{॥}}}{For the Sun, lay off the upright in its own direction from the tip of the base, and for the Moon, in the opposite direction. Stretch the hypotenuse obliquely from the center of the Sun or the Moon. From the meeting point of the tip of the hypotenuse and the upright,}
\VerseBi{16.18}{\SA{परिलेखं} \SA{ग्राह्यस्य} \SA{ग्राहकमानेन} \SA{पूर्ववत्} \SA{कृत्वा} \SA{।}\\
\SA{तात्कालिकसंस्थानं} \SA{निमीलनोन्मीलने} \SA{चैवम्} \mbox{\SA{॥}~\SA{१८}~\SA{॥}}}{draw across the one that is seized with the diameter of the one that seizes, just as before. That gives the appearance for that instant, and you get the closing and the opening in the same way.}
\VerseBi{16.19}{\SA{विक्षेपगुणा} \SA{त्रिज्या} \SA{मानैक्यार्धोद्धृताप्तचापांशाः} \SA{।}\\
\SA{आद्यन्तयोर्यथादि}\allowbreak{}\SA{शमर्कस्येन्दोर्विपर्यस्ताः} \mbox{\SA{॥}~\SA{१९}~\SA{॥}}}{Multiply the Radius by the latitude, divide by half the sum of the diameters, and find the degrees of the arc of that result. At the beginning and the end, take those degrees in their own direction for the Sun and in the opposite direction for the Moon.}
\VerseBi{16.20}{\SA{तत्स्ववलनांशयो}\allowbreak{}\SA{गान्तरजीवाग्रा}\allowbreak{}\SA{ह्यमानदलघातात्} \SA{।}\\
\SA{त्रिज्यालब्धज्याग्रे} \SA{ग्रहमोक्षौ} \SA{प्राग्वदर्केन्द्वोः} \mbox{\SA{॥}~\SA{२०}~\SA{॥}}}{Take the Sine of the sum or difference of those degrees and the degrees of its own deflection, multiply it by half the diameter of the one that is seized, and divide by the Radius. At the tip of the resulting Sine lie the touch and the release for the Sun and the Moon, just as before.}
\NotesBegin
\NoteItem{Ink}{MATH}{tatsvavalanāṃśayogāntara (\emph{the sum or difference of those degrees and the degrees of its own deflection})}{take the sum when the latitude-angle and deflection have the same north-south direction and the difference when they are opposite; this method places touch and release directly on the seized disk without drawing the Radius circle or contact circle}
\NotesEnd
\VerseBi{16.21}{\SA{हृतया} \SA{व्यासार्धेनार्कचन्द्र}\allowbreak{}\SA{मानार्धलिप्तिकागुणया} \SA{।}\\
\SA{मध्यवलनज्यया} \SA{दक्षिणोत्तरादिगतया} \SA{मध्यात्} \mbox{\SA{॥}~\SA{२१}~\SA{॥}}}{Multiply the middle deflection Sine by the minutes of half the diameter of the Sun or the Moon, divide by the Radius, and lay it off starting from the south and north. From the center,}
\NotesBegin
\NoteItem{Ink}{MATH}{dakṣiṇottarādigatayā (\emph{starting from the south and north})}{the scaled middle deflection Sine is laid off from the south-north diameter to the circumference of the seized disk, fixing the deflected north-south line along which the middle latitude is measured from the center (Dvivedin, read from the page image)}
\NotesEnd
\VerseBi{16.22}{\SA{प्राग्वत्} \SA{प्रसार्य} \SA{विक्षेपलिप्तिका} \SA{ग्राहकप्रमाणेन} \SA{।}\\
\SA{विक्षेपाग्रात्} \SA{ग्राह्यं} \SA{परिलिख्य} \SA{ग्राससंस्थानम्} \mbox{\SA{॥}~\SA{२२}~\SA{॥}}}{extend the minutes of latitude as before, and from the tip of the latitude draw across the disk of the one that is seized with the measure of the one that seizes. That gives the appearance of the bite.}
\VerseBi{16.23}{\SA{त्रिज्या} \SA{विक्षेपगुणा} \SA{भक्तेष्टग्रासकर्णलिप्ताभिः} \SA{।}\\
\SA{प्राग्वत्} \SA{फलचापस्ववलनांशयोगान्तरं} \SA{तज्ज्या} \mbox{\SA{॥}~\SA{२३}~\SA{॥}}}{Multiply the Radius by the latitude and divide by the minutes of the hypotenuse for the desired bite. As before, find the arc of the result, take the sum or difference of that arc and the degrees of its own deflection, and find its Sine.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{तज्ज्या} (\emph{its Sine})}{1902 prints tathā jīvā (three morae too long) with a footnote proposing tajjyā (read from the page image); both the 1497 MS and 1966 (tajyā) confirm tajjyā, adopted in the restored text}
\NotesEnd
\VerseBi{16.24}{\SA{मानार्धगुणा} \SA{व्यासार्धभाजिता} \SA{पूर्ववत्} \SA{प्रसार्या} \SA{स्यात्} \SA{।}\\
\SA{कर्णं} \SA{प्रसार्य} \SA{मध्यादग्रं} \SA{मध्येन} \SA{कर्णाग्रात्} \mbox{\SA{॥}~\SA{२४}~\SA{॥}}}{Multiply that Sine by half the diameter, divide by the Radius, and lay it off as before. Stretch the hypotenuse from the center right through the tip of that Sine. From the tip of the hypotenuse,}
\VerseBi{16.25}{\SA{तात्कालिकसंस्थानं} \SA{परिलिख्य} \SA{ग्राहकप्रमाणेन} \SA{।}\\
\SA{एवं} \SA{निमीलनोन्मीलने} \SA{च} \SA{परिलेख} \SA{एवं} \SA{वा} \mbox{\SA{॥}~\SA{२५}~\SA{॥}}}{draw with the measure of the one that seizes to get the appearance for that instant. Draw the closing and the opening in the same way. Or you may make the drawing in this way instead.}
\VerseBi{16.26}{\SA{प्राच्यपरे} \SA{विपरीते} \SA{विपरीतं} \SA{मध्यवलनमर्केन्द्वोः} \SA{।}\\
\SA{पूर्ववदन्यत्} \SA{सर्वं} \SA{फलके} \SA{स्वे} \SA{ग्रहणपरिलेखाः} \mbox{\SA{॥}~\SA{२६}~\SA{॥}}}{Reverse east and west, and reverse the middle deflection for both the Sun and the Moon. Keep everything else as before. That is how you make eclipse drawings on your own board.}
\VerseBi{16.27}{\SA{दृग्गणितप्रग्रहयोरन्तरघटिकाफलं} \SA{ग्रहे} \SA{मध्ये} \SA{।}\\
\SA{देशान्तरं} \SA{धनं} \SA{प्राक्} \SA{प्रग्रहणे} \SA{तत्} \SA{क्षयः} \SA{पश्चात्} \mbox{\SA{॥}~\SA{२७}~\SA{॥}}}{The result from the difference in ghaṭikās between the observed and computed touch is the difference of longitude applied to a mean planet. It is positive when the observed touch happens earlier, and negative when it happens later.}
\NotesBegin
\NoteItem{Sea}{TERM}{kṣaya (\emph{negative})}{literally ``loss'' or ``subtraction'', paired with dhana (``positive'', literally ``wealth'')}
\NotesEnd
\VerseBi{16.28}{\SA{प्रग्रहणान्तरघटिका} \SA{भूपरिधिहता} \SA{विभाजयेत्} \SA{षष्ट्या} \SA{।}\\
\SA{फलयोजनेष्ववन्त्याः} \SA{प्राग्वत्} \SA{प्रागपरयोर्देशः} \mbox{\SA{॥}~\SA{२८}~\SA{॥}}}{Multiply the difference in ghaṭikās of the touch by the circumference of the Earth and divide by 60. Your place lies at the resulting number of yojanas to the east or west of Ujjayinī, just as before.}
\NotesBegin
\NoteItem{Sea}{TERM}{avantyāḥ (\emph{of Ujjayinī})}{Avantī is another name for Ujjayinī}
\NoteItem{Ink}{MATH}{bhūparidhi (\emph{circumference of the Earth})}{means the corrected local circumference of the Earth at the observer's latitude; the place is west of Ujjayinī when the observed touch occurs earlier (positive correction) and east when it occurs later (negative correction)}
\NotesEnd
\VerseBi{16.29}{\SA{पातार्कयुतिर्भार्धात्} \SA{चक्राद्वोनाधिका} \SA{कला} \SA{भक्ता} \SA{।}\\
\SA{तद्गतियुत्याप्तदिनैरासन्नेऽर्कस्य} \SA{मासान्ते} \mbox{\SA{॥}~\SA{२९}~\SA{॥}}}{Take the minutes by which the sum of the node and the Sun falls short of or exceeds half the circle of asterisms or a full circle, and divide by the sum of their daily motions. That many days away, at the nearby end of a month for the Sun}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{पातार्कयुतिर्भार्धात्} \SA{चक्राद्वोनाधिका} (\emph{the sum of the node and the Sun falls short of or exceeds half the circle of asterisms or a full circle})}{pāta is the retrograde travel of the ascending node from Aries 0°, so pāta + Sun equals 180° (half the circle of asterisms) or 360° (full circle) when the Sun stands at a node; the 1497 MS (and 1966) instead reads pātonaraveḥ (``Sun minus direct node'', matching 16.32)}
\NoteItem{Sea}{TERM}{\SA{तद्गतियुत्याप्तदिनैरासन्नेऽर्कस्य} \SA{मासान्ते} (\emph{That many days away, at the nearby end of a month for the Sun})}{locative āsanne agreeing with māsānte (and pakṣānte in 16.30), restored from the 1497 MS and 1966 edition (as Dvivedin himself glosses on p. 295, read from the page image); the 1902 print had masculine nominative āsannaḥ with no masculine subject}
\NotesEnd
\VerseBi{16.30}{\SA{पर्वेन्दोः} \SA{पक्षान्ते} \SA{प्रागधिकोना} \SA{युतिर्भवति} \SA{पश्चात्} \SA{।}\\
\SA{तन्मध्ये} \SA{न} \SA{ग्रहणं} \SA{यदि} \SA{भानोः} \SA{पञ्चजिनभरसाः} \SA{५} \SA{।} \SA{२४} \SA{।} \SA{२७} \SA{।} \SA{६} \mbox{\SA{॥}~\SA{३०}~\SA{॥}}}{and at the end of a half month for the Moon, the syzygy occurs. It falls earlier when the sum is greater, and later when the sum is smaller. If no eclipse occurs at that syzygy, take 5, 24, 27, 6 for the Sun,}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{तन्मध्ये} \SA{न} \SA{ग्रहणं} (\emph{no eclipse occurs at that syzygy})}{tanmadhye na (separated in the 1497 MS and 1966 edition and glossed by Dvivedin as ``if no eclipse occurs at that nearby new or full moon'', read from the page image; the 1902 print ran the words together as tanmadhyena) triggers the 6-month (177-day) step to another eclipse season}
\NoteItem{Sea}{TERM}{\SA{पञ्चजिनभरसाः} (\emph{5, 24, 27, 6})}{bhūtasaṃkhyā: pañca = 5, jina = 24 (Jinas), bha = 27 (asterisms), rasa = 6 (tastes); the Sun's mean motion in 177 civil days (5s 24° 27' 6``, exact 5s 24° 27' 6.56''), the whole-day interval closest to 6 synodic months}
\NotesEnd
\VerseBi{16.31}{\SA{इन्दोर्विषया} \SA{द्वियमा} \SA{दिवाकरास्त्रिविषयास्तदुच्चस्य} \SA{५} \SA{।} \SA{२२} \SA{।} \SA{१२} \SA{।} \SA{५३} \SA{।}\\
\SA{व्योमातिधृतिर्द्वियुगानि} \SA{रसशराश्चन्द्रपातस्य} \SA{०} \SA{।} \SA{१९} \SA{।} \SA{४२} \SA{।} \SA{५६} \mbox{\SA{॥}~\SA{३१}~\SA{॥}}}{5, 22, 12, 53 for the Moon, 0, 19, 42, 56 for its slow apogee, and for the Moon's node}
\NotesBegin
\NoteItem{Sea}{TERM}{viṣayā dviyamā divākarās triviṣayāḥ (\emph{5, 22, 12, 53})}{bhūtasaṃkhyā: viṣaya = 5 (objects of sense), dvi-yama = 22 (two and twins), divākara = 12 (suns), tri-viṣaya = 53 (three and senses); the Moon's 177-day mean motion (5s 22° 12' 53``, exact 5s 22° 12' 53.69'')}
\NoteItem{Ochre}{SLIP}{5 | 12 | 12 | 53 (\emph{5, 22, 12, 53})}{The 1902 print had an extra-metrical inline figure misprint 5 | 12 | 12 | 53 (printing 12 degrees instead of 22, contradicting dviyamāḥ = 22 and the 177-day lunar motion 5s 22° 12' 53.69``), corrected to 5 | 22 | 12 | 53 in our text; neither the 1497 MS nor 1966 prints inline figures.}
\NoteItem{Sea}{TERM}{vyomātidhṛtir dviyugāni rasaśarāḥ (\emph{0, 19, 42, 56})}{bhūtasaṃkhyā: vyoman = 0 (sky), atidhṛti = 19 (19-syllable meter), dvi-yuga = 42 (two and four yugas), rasa-śara = 56 (tastes and arrows); the 177-day motion of the Moon's slow apogee (0s 19° 42' 56``)}
\NoteItem{Ink}{MATH}{vyomātidhṛtir dviyugāni rasaśarāḥ (\emph{0, 19, 42, 56})}{from Brahmagupta's Ch. 1 apogee revolutions (488,105,858 per kalpa of 1,\allowbreak 577,\allowbreak 916,\allowbreak 450,\allowbreak 000 civil days) the exact 177-day motion is 0s 19° 42' 39.13``; the verse's 0s 19° 42' 56'' instead matches the Āryabhaṭa/Ardharātrika rate of 488,219 per mahāyuga (0s 19° 42' 55.53``)}
\NotesEnd
\VerseBi{16.32}{\SA{खं} \SA{नन्दा} \SA{द्वियमाः} \SA{खा}- \SA{ब्धयो०} \SA{।} \SA{९} \SA{।} \SA{२२} \SA{।} \SA{४०} \SA{गृहाद्यास्तथेष्टपर्वगुणाः} \SA{।}\\
\SA{क्षेप्याः} \SA{पर्वण्येष्ये} \SA{शोध्या} \SA{मध्ये} \SA{त्वतिक्रान्ते} \mbox{\SA{॥}~\SA{३२}~\SA{॥}}}{0, 9, 22, 40, beginning with signs. Multiply these by the desired number of syzygies. Add them to the mean positions when the syzygy is still to come, and subtract them when it has already passed.}
\NotesBegin
\NoteItem{Sea}{TERM}{khaṃ nandā dviyamāḥ khābdhayaḥ (\emph{0, 9, 22, 40})}{bhūtasaṃkhyā: kha = 0 (sky/empty space), nanda = 9 (the nine Nandas), dvi-yama = 22 (two and twins), kha-abdhi = 40 (sky and four oceans); the 177-day motion of the Moon's node (0s 9° 22' 40``)}
\NoteItem{Ink}{MATH}{khaṃ nandā dviyamāḥ khābdhayaḥ (\emph{0, 9, 22, 40})}{from Brahmagupta's Ch. 1 node revolutions (232,311,168 per kalpa) the exact 177-day motion is 0s 9° 22' 52.59``; the verse's 0s 9° 22' 40'' instead matches the Āryabhaṭa/Ardharātrika rate of 232,226 per mahāyuga (0s 9° 22' 40.18``)}
\NoteItem{Ink}{MATH}{iṣṭaparvaguṇāḥ (\emph{by the desired number of syzygies})}{here each syzygy step (parvan) is one 6-month eclipse interval approximated by 177 civil days (6 synodic months = 177.1835 days)}
\NoteItem{Ink}{MATH}{kṣepyāḥ parvaṇy eṣye śodhyā madhye tv atikrānte (\emph{Add them to the mean positions when the syzygy is still to come, and subtract them when it has already passed})}{the 1497 MS and 1966 instead read kṣepyāḥ parvaṇy eṣyati śodhyāḥ pāte 'nyathātīte (``add for a future syzygy, subtract for a past one, and reverse for the node''); 1902's reading treats the retrograde node as positive westward travel (matching pātārkayuti in verse 29), while the MS/1966 reading reverses the sign for direct node longitude}
\NotesEnd
\VerseBi{16.33}{\SA{ग्रहणे} \SA{यथा} \SA{रवीन्द्वोः} \SA{स्पष्टीकरणाद्यमुक्तवज्ज्ञात्वा} \SA{।}\\
\SA{एवं} \SA{पर्वज्ञानं} \SA{ग्रहणज्ञानं} \SA{स्फुटं} \SA{गणितात्} \mbox{\SA{॥}~\SA{३३}~\SA{॥}}}{Find the true positions and the rest for the Sun and the Moon as explained for an eclipse. In this way you get exact knowledge of syzygies and eclipses by calculation.}
\VerseBi{16.34}{\SA{चत्वारि} \SA{त्रपुवर्तग्रहणान्यर्कस्य} \SA{सप्त} \SA{चन्द्रस्य} \SA{।}\\
\SA{दृष्टोदयास्तमय}\allowbreak{}\SA{योर्द्युरात्रिदलयोश्च} \SA{केन्द्रस्य} \mbox{\SA{॥}~\SA{३४}~\SA{॥}}}{Four trapuvarta eclipses of the Sun and seven of the Moon, at observed rising and setting, at midday and midnight, and for the anomaly}
\NotesBegin
\NoteItem{Ochre}{DOUBT}{trapuvarta (\emph{trapuvarta})}{literally trapu (``tin'') + varta (``disc/turning''), recurring in verse 42; 1497 MS reads trapuvartta in both verses (pu and yu look close in 16.34) and 1966 prints trayuvartta (16.34) and traṣuvartaḥ (16.42), while 1902 prints 'trapavartta (missing ā), emended by Dvivedin in brackets to apavarta (``small eclipses'', read from the page image); its exact technical sense remains unsettled}
\NotesEnd
\VerseBi{16.35}{\SA{सर्वपदानामन्ते} \SA{तिथ्यन्ते} \SA{ज्ञानमिन्दुभास्करयोः} \SA{।}\\
\SA{ग्रहणे} \SA{च} \SA{कृते} \SA{स्पष्टे} \SA{जिष्णुसुतब्रह्मगुप्तेन} \mbox{\SA{॥}~\SA{३५}~\SA{॥}}}{at the end of every quadrant, together with the knowledge of the Moon and the Sun at the end of the lunar day and both eclipses, have been made exact by Brahmagupta, son of Jiṣṇu.}
\VerseBi{16.36}{\SA{दूरभ्रष्टे} \SA{ग्रहणे} \SA{श्रीषेणार्यभटविष्णुचन्द्रेषु} \SA{।}\\
\SA{ग्रहगणितविसंवादात्} \SA{संवादः} \SA{काकतालीयः} \mbox{\SA{॥}~\SA{३६}~\SA{॥}}}{In the works of Śrīṣeṇa, Āryabhaṭa, and Viṣṇucandra, both eclipses fall far off the mark because of the disagreement in their calculation of the planets. Any agreement is pure chance, like the crow and the palm fruit.}
\NotesBegin
\NoteItem{Sea}{TERM}{kākatālīya (\emph{pure chance, like the crow and the palm fruit})}{proverbial image of sheer coincidence: a crow alights on a palm tree at the exact moment a ripe fruit falls}
\NotesEnd
\VerseBi{16.37}{\SA{स्फुटतिथ्यन्तज्ञानं} \SA{यन्नार्यभटादिभिः} \SA{कृतमतीतैः} \SA{।}\\
\SA{ब्राह्मे} \SA{स्फुटं} \SA{कृतं} \SA{तज्जिष्णुसुतब्रह्मगुप्तेन} \mbox{\SA{॥}~\SA{३७}~\SA{॥}}}{Exact knowledge of the end of the lunar day, which Āryabhaṭa and the other earlier masters did not achieve, has been made exact in the Brāhma siddhānta by Brahmagupta, son of Jiṣṇu.}
\VerseBi{16.38}{\SA{ब्राह्मोक्तार्केन्दुतदु}\allowbreak{}\SA{च्चपातदेशान्त}\allowbreak{}\SA{रस्फुटीकरणैः} \SA{।}\\
\SA{स्फुटमिन्द्वर्कग्रहणद्वितयं} \SA{न} \SA{स्फुटमतीतोक्तम्} \mbox{\SA{॥}~\SA{३८}~\SA{॥}}}{Through the methods of making true the Sun, the Moon, its slow apogee, the node, and the difference of longitude taught in the Brāhma siddhānta, both eclipses of the Moon and the Sun come out exact. What the earlier masters taught is not exact.}
\VerseBi{16.39}{\SA{विक्षेपाग्रेषु} \SA{त्रीन्} \SA{बिन्दून्} \SA{प्रग्रहणमध्यमोक्षेषु} \SA{।}\\
\SA{कृत्वा} \SA{तन्मत्स्यद्वयमध्यगयोः} \SA{सूत्रयोर्योगात्} \mbox{\SA{॥}~\SA{३९}~\SA{॥}}}{Mark three points at the tips of the latitudes for the touch, the middle, and the release. Form two fish-figures from them, and from the intersection of the two cords that pass through the middles of those fish-figures,}
\NotesBegin
\NoteItem{Sea}{TERM}{matsya (\emph{fish-figure})}{the lens-shaped figure formed by two equal intersecting arcs centered on two points, whose central axis is the perpendicular bisector}
\NotesEnd
\VerseBi{16.40}{\SA{बिन्दुपरिलेखरेखा} \SA{ग्राहकमार्गः} \SA{प्रसार्य} \SA{सूत्रे} \SA{द्वे} \SA{।}\\
\SA{आद्यन्ताभ्यां} \SA{मध्यगमुच्छाद्य} \SA{स्थूलमेवं} \SA{वा} \mbox{\SA{॥}~\SA{४०}~\SA{॥}}}{draw the circular line through the three points. That is the path of the one that seizes. Or stretch two cords from the beginning and the end so that they cover the middle point, and get the rough path in this way instead.}
\VerseBi{16.41}{\SA{बिन्दुद्वयान्तरं} \SA{स्थितिदलेन} \SA{हृतमिष्टनाडिकागुणितम्} \SA{।}\\
\SA{ग्राह्यं} \SA{फलाङ्गुलस्थं} \SA{ग्राहकमानेन} \SA{परिलिख्य} \mbox{\SA{॥}~\SA{४१}~\SA{॥}}}{Divide the distance between two of the points by half the duration and multiply by the desired nāḍikās. From the position at the resulting number of digits, draw across the disk of the one that is seized with the diameter of the one that seizes.}
\VerseBi{16.42}{\SA{इष्टग्रासोऽर्केन्द्वोर्नि}\allowbreak{}\SA{मीलनोन्मीलने} \SA{च} \SA{भानुमतोः} \SA{।}\\
\SA{त्रपुवर्तः} \SA{प्राग्मध्यात्} \SA{पश्चाद्वेष्टाङ्गुलस्थेन} \mbox{\SA{॥}~\SA{४२}~\SA{॥}}}{That gives the desired bite of the Sun and the Moon, and the closing and the opening of the two luminaries. Before the middle or after it, the trapuvarta comes from the point at the desired number of digits.}
\NotesBegin
\NoteItem{Ochre}{DOUBT}{trapuvartaḥ (\emph{the trapuvarta})}{same obscure term as in verse 34 (literally ``tin-disc'' or ``tin-turning''); 1497 MS clearly reads trapuvarttaḥ and 1966 prints traṣuvartaḥ, whereas 1902 prints urvaritaḥ (``remainder'', glossed by Dvivedin as the remaining segment of the path before or after mid-eclipse, read from the page image); its exact meaning remains unsettled}
\NotesEnd
\VerseBi{16.43}{\SA{मध्यस्याद्येनान्तेन} \SA{वाऽन्तरं} \SA{गुणितमिष्टघटिकाभिः} \SA{।}\\
\SA{स्थित्यर्धनाडिकाहृतमृणधनमूनाधिके} \SA{मध्ये} \mbox{\SA{॥}~\SA{४३}~\SA{॥}}}{Take the difference between the middle latitude and either the initial or the final latitude, multiply it by the desired ghaṭikās, and divide by the nāḍikās of half the duration. Make the result negative if the middle latitude is smaller, and positive if it is greater,}
\VerseBi{16.44}{\SA{आद्यन्ते} \SA{वा} \SA{कृत्वा} \SA{विक्षेपः} \SA{कोटिरुक्तवद्ग्रासः} \SA{।}\\
\SA{विक्षेपान्तरमेवं} \SA{गुणमिष्टग्रासलिप्ताभिः} \mbox{\SA{॥}~\SA{४४}~\SA{॥}}}{and apply it to the initial or final latitude. That latitude is the upright, and you find the bite as explained before. In the same way, multiply that difference of latitudes by the minutes of the desired bite,}
\VerseBi{16.45}{\SA{मध्यग्रासकलाहृतमृणं} \SA{धनं} \SA{चोक्तवत्} \SA{स्वविक्षेपः} \SA{।}\\
\SA{तेन} \SA{ग्रासात्} \SA{कालः} \SA{कालादसकृच्च} \SA{विक्षेपः} \mbox{\SA{॥}~\SA{४५}~\SA{॥}}}{divide by the minutes of the middle bite, and apply it as negative or positive just as explained to get the latitude for that bite. From it you find the time from the bite, and from the time you find the latitude repeatedly.}
\VerseBi{16.46}{\SA{ग्रहणोत्तरं} \SA{न} \SA{देयं} \SA{शपथैरपि} \SA{दत्तसुकृतनाशाद्यैः} \SA{।}\\
\SA{ग्रहणं} \SA{स्फुटमार्यभटश्रीषेणाद्यैर्यतस्तन्न} \mbox{\SA{॥}~\SA{४६}~\SA{॥}}}{Do not give away this Supplement to Eclipses, even under oaths staking the loss of charitable gifts, merit, and the rest, because Āryabhaṭa, Śrīṣeṇa, and the others did not get eclipses exact.}
\NotesBegin
\NoteItem{Sea}{TERM}{dattasukṛta (\emph{charitable gifts, merit})}{standard oath formula staking the loss of what one has given in charity (datta) and one's religious merit (sukṛta)}
\NotesEnd
\VerseBi{16.47}{\SA{परिलेखो} \SA{वलनज्याविक्षेपाद्येषु} \SA{षोडशोऽध्यायः} \SA{।}\\
\SA{ग्रहणोत्तरमर्केन्द्वोः} \SA{षट्चत्वारिंशदार्याणाम्} \mbox{\SA{॥}~\SA{४७}~\SA{॥}}}{This sixteenth chapter, in 46 āryā verses, is the Supplement to Eclipses of the Sun and the Moon, on drawings from the deflection Sines, latitudes, and the rest.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{षट्चत्वारिंशदार्याणाम्} (\emph{46 āryā verses})}{the 1902 print (p. 300, read from the page image) omitted the long ā in āryāṇām (printing āryāṇam); both the 1497 MS (āryāṇāṃ) and 1966 edition (āryāṇām) give the grammatical genitive plural}
\NoteItem{Ink}{MATH}{\SA{षट्चत्वारिंशदार्याणाम्} (\emph{46})}{the colophon states 46 āryā verses while the chapter contains 47 verses (excluding this closing verse gives 46)}
\NotesEnd
\BGChapter{17}{CHAPTER 17}{\SA{शशिशृङ्गोन्नत्युत्तर}}{Śaśiśṛṅgonnatyuttara}{Supplement on the Elevation of the Moon's Horn}{Scale constructions on a board for the Moon's crescent and gibbous phases and the orientation of its horns.}{Ch. 17 · Moon's Horn Supp.}
\VerseBi{17.1}{\SA{भुजकोटिकर्णश}\allowbreak{}\SA{शिमानशुक्लप}\allowbreak{}\SA{रिलेखसूत्रप}\allowbreak{}\SA{रिलेखान्} \SA{।}\\
\SA{प्रतिदिवसं} \SA{प्रतिघटिकं} \SA{यो} \SA{वेत्ति} \SA{स} \SA{तन्त्रहृदयज्ञः} \mbox{\SA{॥}~\SA{१}~\SA{॥}}}{Whoever knows the base, the upright, the hypotenuse, the Moon's diameter, the bright part, the drawing cord, and the drawing, day by day and ghaṭikā by ghaṭikā, knows the heart of the treatise.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{परिलेखसूत्र} (\emph{the drawing cord})}{Cord length equal to the radius of the circular arc used to draw the lunar terminator. With Moon radius r and bright part s, R\_p = (r\textasciicircum{}2 + (r - s)\textasciicircum{}2) / (2|r - s|) from Chapter 7.}
\NoteItem{Sea}{TERM}{\SA{तन्त्रहृदयज्ञः} (\emph{knows the heart of the treatise})}{Literally one who knows the heart (hṛdaya) of the treatise (tantra).}
\NotesEnd
\VerseBi{17.2}{\SA{प्राच्यपरादिगभिमुखं} \SA{शुक्लेतरपक्षयोर्लिखेत्} \SA{भूमौ} \SA{।}\\
\SA{अपवर्त्त्येष्टेनैकेन} \SA{राशिना} \SA{कोटिभुजकर्णान्} \mbox{\SA{॥}~\SA{२}~\SA{॥}}}{Reduce the upright, the base, and the hypotenuse by any single chosen quantity. Then draw them on the ground, facing east in the bright half month and west in the other half month.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{शुक्लेतरपक्षयोः} (\emph{in the bright half-month ... in the other half-month})}{Literally in the bright and the other (dark) half-months.}
\NoteItem{Ink}{MATH}{\SA{प्राच्यपरादिगभिमुखम्} ... \SA{अपवर्त्त्येष्टेनैकेन} \SA{राशिना} (\emph{facing east in the bright half-month and west in the other half-month ... Reduce ... by any single chosen quantity})}{Dividing upright, base, and hypotenuse by one common factor scales the Sun-Moon right triangle proportionally without changing its angles. On the ground, the Moon lies east of the Sun in the bright half-month (evening) and west of the Sun in the dark half-month (morning).}
\NotesEnd
\VerseBi{17.3}{\SA{परिकल्प्यार्कं} \SA{बिन्दुं} \SA{तस्माद्बाहुं} \SA{यथादिशं} \SA{दत्त्वा} \SA{।}\\
\SA{बाह्वग्रात्} \SA{प्राच्यपरां} \SA{कोटिं} \SA{तिर्यक्स्थितं} \SA{कर्णम्} \mbox{\SA{॥}~\SA{३}~\SA{॥}}}{Take a point as the Sun. From it, lay off the base in its own direction. From the tip of the base, lay off the upright east or west, and draw the hypotenuse slantwise.}
\VerseBi{17.4}{\SA{कर्णाग्रे} \SA{चन्द्रमसं} \SA{परिलिख्य} \SA{सितं} \SA{प्रवेश्य} \SA{कर्णेन} \SA{।}\\
\SA{शशिबिम्बे} \SA{शुक्लाग्रात्} \SA{परिलेखसमेन} \SA{सूत्रेण} \mbox{\SA{॥}~\SA{४}~\SA{॥}}}{Draw the Moon at the tip of the hypotenuse. Lay off the bright part inward along the hypotenuse into the Moon's disk. Then from the tip of the bright part, with a cord equal to the drawing radius,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{परिलेखसमेन} \SA{सूत्रेण} (\emph{with a cord equal to the drawing radius})}{Literally with a cord equal to the drawing, elliptical for the drawing cord (parilekhasūtra) of 17.01.}
\NotesEnd
\VerseBi{17.5}{\SA{कर्णगतिस्थेनेन्दोः} \SA{शुक्लं} \SA{परिलिख्य} \SA{पश्चिमाभिमुखम्} \SA{।}\\
\SA{राशिषु} \SA{मेषतुलादिषु} \SA{संशोध्य} \SA{दिवाकरं} \SA{चन्द्रात्} \mbox{\SA{॥}~\SA{५}~\SA{॥}}}{placed along the line of the hypotenuse, draw the bright part of the Moon. Subtract the Sun from the Moon. Facing west in the signs beginning with Aries and Libra,}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{कर्णगतिस्थेनेन्दोः} \SA{शुक्लं} (\emph{placed along the line of the hypotenuse, draw the bright part of the Moon})}{The 1902 print (pp. 301--302, read from the page image) corrupted this to karṇagatisthe naiśe śukle (``on the night's bright part''); the 1497 MS and 1966 edition restore instrumental karṇagatisthena agreeing with sūtreṇa in 17.04 and object indoḥ śuklam for parilikhya. Geometrically, the cord of radius R\_p is laid off from the tip of the bright part along the line of the hypotenuse to locate the terminator center (on the dark side for a crescent, s < r, and on the bright side for a gibbous Moon, s > r).}
\NoteItem{Ink}{MATH}{\SA{पश्चिमाभिमुखम्} \SA{।} \SA{राशिषु} \SA{मेषतुलादिषु} \SA{संशोध्य} \SA{दिवाकरं} \SA{चन्द्रात्} (\emph{Subtract the Sun from the Moon. Facing west in the signs beginning with Aries and Libra})}{Moon minus Sun gives the lunar elongation in four three-sign quadrants: Aries-Gemini (0 to 90 deg, waxing crescent) and Libra-Sagittarius (180 to 270 deg, waning gibbous) bow west, while Cancer-Virgo (90 to 180 deg, waxing gibbous) and Capricorn-Pisces (270 to 360 deg, waning crescent) bow east. At exact quadrature (90 or 270 deg, s = r), R\_p is infinite and the terminator is the straight diameter perpendicular to the hypotenuse. Brahmagupta approximates the elliptical terminator by a circular arc through the two horns and the tip of the bright part.}
\NotesEnd
\VerseBi{17.6}{\SA{पूर्वाभिमुखं} \SA{कर्कटमकरादिषु} \SA{भवति} \SA{शुक्लसंस्थानम्} \SA{।}\\
\SA{एवं} \SA{वा} \SA{संस्थानं} \SA{परिलिख्येन्दुं} \SA{प्रसाध्य} \SA{दिशः} \mbox{\SA{॥}~\SA{६}~\SA{॥}}}{and facing east in the signs beginning with Cancer and Capricorn, the shape of the bright part takes form. Or make the shape in this way: draw the Moon and establish the directions.}
\VerseBi{17.7}{\SA{बाहुज्येन्दुदलगुणा} \SA{कर्णविभक्ता} \SA{भुजान्यदिक्} \SA{चन्द्रे} \SA{।}\\
\SA{कर्णो} \SA{भुजाग्रतश्चन्द्रमध्यतः} \SA{पूर्ववच्छेषम्} \mbox{\SA{॥}~\SA{७}~\SA{॥}}}{Multiply the Sine of the base by half the Moon's diameter and divide by the hypotenuse. Lay this off on the Moon as the base, in the opposite direction. Draw the hypotenuse from the tip of this base through the center of the Moon. Do the rest as before.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{इन्दुदलगुणा} (\emph{by half the Moon's diameter})}{Literally multiplied by half the Moon (indudala), meaning the radius of the Moon's disk.}
\NoteItem{Ink}{MATH}{\SA{बाहुज्येन्दुदलगुणा} \SA{कर्णविभक्ता} \SA{भुजान्यदिक्} \SA{चन्द्रे} (\emph{Multiply the Sine of the base by half the Moon's diameter and divide by the hypotenuse. Lay this off on the Moon as the base, in the opposite direction.})}{Scales the Sun-Moon right triangle to radius r: b' = b * r / h becomes the scaled base on the Moon (bhujā + anyadik, supported by 1497 MS and 1966 bhujo 'nyadik and Sudhākara p. 302 glossing anyadik bhujā bhavati, read from the page image), laid off as a Sine perpendicular from the east-west diameter to the Sun-facing limb (west in the bright half-month, east in the dark half-month). Its direction reverses because the Sun lies opposite to the Moon's base-offset from the Sun. The line from that rim point through the Moon's center (candramadhyataḥ, with 1497 MS and 1966 reading candramadhyagaḥ, passing through the Moon's center) then has the exact slope of the hypotenuse.}
\NotesEnd
\VerseBi{17.8}{\SA{प्राच्यपरे} \SA{विपरीते} \SA{फलकेऽन्यत्} \SA{सर्वमुक्तवत्} \SA{कार्यम्} \SA{।}\\
\SA{शृङ्गोन्नतिपरिलेखाश्चत्वारः} \SA{शीतकिरणस्य} \mbox{\SA{॥}~\SA{८}~\SA{॥}}}{On a board, reverse east and west, and do everything else as stated. There are four drawings of the elevation of the horn of the Moon.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{शीतकिरणस्य} (\emph{of the Moon})}{Literally of the cool-rayed one (śītakiraṇa).}
\NoteItem{Ink}{MATH}{\SA{प्राच्यपरे} \SA{विपरीते} \SA{फलके} ... \SA{चत्वारः} (\emph{On a board, reverse east and west ... four drawings})}{When a flat board aligned with the ground is raised upright before an observer facing the western sky (bright half-month) or eastern sky (dark half-month), its far edge becomes the top while north and south keep their left-right order, reversing east and west relative to the ground drawing (just as turning the board face-down about its north-south line against the sky reverses east and west, as in Sudhākara p. 303, read from the page image). The four drawings are the two constructions (17.02-17.06 and 17.06-17.07), each on the ground and on a board.}
\NotesEnd
\VerseBi{17.9}{\SA{ग्रहयोगेन्दुच्छाया}\allowbreak{}\SA{ग्रहोदयास्तम}\allowbreak{}\SA{यभग्रहयुतीनाम्} \SA{।}\\
\SA{तत्स्वक्रान्तिज्याद्युत्तराणि} \SA{भग्रहयुतौ} \SA{न} \SA{पृथक्} \mbox{\SA{॥}~\SA{९}~\SA{॥}}}{For conjunctions of planets, the shadow of the Moon, the risings and settings of planets, and conjunctions of stars and planets, their supplements are their own Sine of the declination and the rest. In a conjunction of a star and a planet, they are not separate.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{तत्स्वक्रान्तिज्याद्युत्तराणि} \SA{भग्रहयुतौ} \SA{न} \SA{पृथक्} (\emph{their supplements are their own Sine of the declination and the rest. In a conjunction of a star and a planet, they are not separate.})}{Chapters 6 (planet risings and settings), 8 (Moon's shadow), 9 (planetary conjunctions), and 10 (star-planet conjunctions) receive no separate supplement chapters because their refinements all rely on each body's latitude-corrected Sine of the declination (svakrāntijyā) and derived quantities already given in earlier supplements. In a star-planet conjunction, no separate rule or computation for the star is needed beyond planetary conjunctions, since the stars' polar coordinates are fixed.}
\NotesEnd
\VerseBi{17.10}{\SA{इति} \SA{परिलेखाध्यायः} \SA{शशाङ्कशृङ्गोन्नतेर्भुजाद्येषु} \SA{।}\\
\SA{शशिशृङ्गोन्नत्युत्तरमार्यादशकेन} \SA{सप्तदशः} \mbox{\SA{॥}~\SA{१०}~\SA{॥}}}{Here ends the seventeenth chapter, the chapter on the drawing of the base and the rest for the elevation of the horn of the Moon. It is the supplement on the elevation of the Moon's horn, in 10 āryā verses.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{शशाङ्कशृङ्गोन्नतेः} (\emph{for the elevation of the horn of the Moon})}{Śaśāṅka literally means the hare-marked one (the Moon).}
\NotesEnd
\BGChapter{18}{CHAPTER 18}{\SA{कुट्टाकार}}{Kuṭṭākāra}{The Grinding}{Indeterminate linear equations by the grinder, arithmetic of positive, negative, and zero, surds, linear and quadratic equations in one and several colors, products of unknowns, and the square-nature equation.}{Ch. 18 · The Grinding}
\VerseBi{18.1}{\SA{प्रायेण} \SA{यतः} \SA{प्रश्नाः} \SA{कुट्टाकारादृते} \SA{न} \SA{शक्यन्ते} \SA{।}\\
\SA{ज्ञातुं} \SA{वक्ष्यामि} \SA{ततः} \SA{कुट्टाकारं} \SA{सह} \SA{प्रश्नैः} \mbox{\SA{॥}~\SA{१}~\SA{॥}}}{Since most problems cannot be solved without the grinding, I will explain the grinding together with problems.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{कुट्टाकार} (\emph{the grinding})}{Literally grinding or crushing into small pieces; usually translated ``pulverizer'' after Colebrooke (1817). Brahmagupta also uses the word for algebra as a whole.}
\NotesEnd
\VerseBi{18.2}{\SA{कुट्टकखर्णधना}\allowbreak{}\SA{व्यक्तमध्यहर}\allowbreak{}\SA{णैकवर्णभावितकैः} \SA{।}\\
\SA{आचार्यस्तन्त्रविदां} \SA{ज्ञातैर्वर्गप्रकृत्या} \SA{च} \mbox{\SA{॥}~\SA{२}~\SA{॥}}}{If you know the grinder, zero, negative and positive numbers, unknowns, taking away the middle term, equations in one color, products of unknowns, and square-nature, you are a master among those who know the treatises.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ख} (\emph{zero})}{Literally sky or empty space; one of Brahmagupta's regular words for zero.}
\NoteItem{Sea}{TERM}{\SA{ऋणधन} (\emph{negative and positive numbers})}{Literally debt (ṛṇa) and wealth (dhana); Brahmagupta's regular terms for negative and positive quantities.}
\NoteItem{Sea}{TERM}{\SA{मध्यहरण} (\emph{taking away the middle term})}{Short for madhyamāharaṇa, eliminating the middle term of a quadratic equation by completing the square.}
\NoteItem{Sea}{TERM}{\SA{एकवर्ण} (\emph{equations in one color})}{Literally ``one color'' (ekavarṇa); Brahmagupta names unknown quantities after colors, so equations in one unknown are equations in one color.}
\NoteItem{Sea}{TERM}{\SA{भावितक} (\emph{products of unknowns})}{Literally ``what is produced'' (bhāvita); Brahmagupta's name for equations involving the product of two unknowns.}
\NoteItem{Sea}{TERM}{\SA{वर्गप्रकृत्या} (\emph{square-nature})}{Literally ``square-nature'' (vargaprakṛti); an equation of the form Nx\textasciicircum{}2 + c = y\textasciicircum{}2, where a square times a multiplier plus an additive equals a square.}
\NotesEnd
\VerseBi{18.3}{\SA{अधिकाग्रभागहा}\allowbreak{}\SA{रादूनाग्रच्छेद}\allowbreak{}\SA{भाजिताच्छेषम्} \SA{।}\\
\SA{यत्} \SA{तत्} \SA{परस्परहृतं} \SA{लब्धमधोऽधः} \SA{पृथक्} \SA{स्थाप्यम्} \mbox{\SA{॥}~\SA{३}~\SA{॥}}}{Divide the divisor of the greater remainder by the divisor of the smaller remainder. Mutually divide the resulting remainder and that divisor, and set the quotients down separately, one below the other.}
\VerseBi{18.4}{\SA{शेषं} \SA{तथेष्टगुणितं} \SA{यथाऽग्रयोरन्तरेण} \SA{संयुक्तम्} \SA{।}\\
\SA{शुध्यति} \SA{गुणकः} \SA{स्थाप्यो} \SA{लब्धं} \SA{चान्त्यादुपान्त्यगुणः} \mbox{\SA{॥}~\SA{४}~\SA{॥}}}{Multiply the last remainder by a chosen number so that, when you add the difference of the two remainders, it divides evenly. Set down the multiplier and the quotient. Starting from the bottom, multiply by the penultimate}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{शुध्यति} \SA{गुणकः} \SA{स्थाप्यो} \SA{लब्धं} \SA{च} (\emph{it divides evenly. Set down the multiplier and the quotient})}{Unstated condition: the rule assumes an even number of quotients in the mutual division (stated later in 18.13), and the sum is divided by the last divisor.}
\NotesEnd
\VerseBi{18.5}{\SA{स्वोर्ध्वोऽन्त्ययुतोऽग्रान्तो} \SA{हीनाग्रच्छेदभाजितः} \SA{शेषम्} \SA{।}\\
\SA{अधिकाग्रच्छेदाहतमधिकाग्रयुतं} \SA{भवत्यग्रम्} \mbox{\SA{॥}~\SA{५}~\SA{॥}}}{the entry above it, add the last entry, and continue all the way to the top. Divide the result by the divisor of the smaller remainder. Multiply that remainder by the divisor of the greater remainder, and add the greater remainder to get the remainder}
\VerseBi{18.6}{\SA{छेदवधस्य} \SA{द्वियुगं} \SA{छेदवधो} \SA{युगगतं} \SA{द्वयोरग्रम्} \SA{।}\\
\SA{कुट्टाकारेणैवं} \SA{त्र्यादिग्रहयुगगतानयनम्} \mbox{\SA{॥}~\SA{६}~\SA{॥}}}{of the product of the divisors. The yuga of two planets is the product of their divisors, and the elapsed time of the yuga is the combined remainder of the two. In this way, by the grinding, you find the elapsed time of the yuga of three or more planets.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{द्वियुगं} \SA{छेदवधो} (\emph{The yuga of two planets is the product of their divisors})}{Assumes the two divisors are relatively prime; if they share a common factor, the joint yuga is their least common multiple.}
\NotesEnd
\VerseBi{18.7}{\SA{भगणादिशेषमग्रं} \SA{छेदहृतं} \SA{खं} \SA{च} \SA{दिनजशेषहृतम्} \SA{।}\\
\SA{अनयोरग्रं} \SA{भगणादिदिनजशेषोद्धृतं} \SA{द्युगणः} \mbox{\SA{॥}~\SA{७}~\SA{॥}} (\SA{८})}{Take the remainder of revolutions and so on as a remainder for the divisor, and zero as a remainder for the one-day remainder. Find the combined remainder of these two, and divide it by the one-day remainder of revolutions and so on. That gives the number of days elapsed.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{भगणादिशेषम्} (\emph{remainder of revolutions and so on})}{Revolutions (bhagaṇa) and their subdivisions: signs, degrees, minutes, and seconds.}
\NoteItem{Sea}{TERM}{\SA{दिनजशेष} (\emph{one-day remainder})}{Literally ``day-born remainder'' (dinajaśeṣa): the remainder of revolutions (or signs, degrees, minutes, seconds) produced in one day, namely kalpa revolutions modulo civil days in a kalpa.}
\NotesEnd
\VerseBi{18.8}{\SA{दिनजभगणादिशेषं} \SA{येन} \SA{गुणं} \SA{मण्डलादिशेषोनम्} \SA{।}\\
\SA{शुध्यति} \SA{विभाजितं} \SA{स्वेन} \SA{भागहारेण} \SA{स} \SA{द्युगणः} \SA{॥}}{The number of days elapsed is the number that multiplies the one-day remainder of revolutions and so on so that, when you subtract the remainder of revolutions and so on, the result divides evenly by its own divisor.}
\VerseBi{18.8a}{\SA{मण्डलराश्यंशकलाविकलाशेषादभीष्टतः} \SA{कथितात्} \SA{।}\\
\SA{आनयति} \SA{दिनगणं} \SA{यः} \SA{कुट्टाकारं} \SA{स} \SA{जानाति} \SA{॥}}{Whoever finds the number of days elapsed from any given chosen remainder of revolutions, signs, degrees, minutes, or seconds knows the grinding.}
\VerseBi{18.8b}{\SA{एकेष्टदिवसघ}\allowbreak{}\SA{टिकाविनाडिका}\allowbreak{}\SA{मण्डलादिशेषकयोः} \SA{।}\\
\SA{सदृशच्छेदोद्धृत}\allowbreak{}\SA{योस्तद्घातमह}\allowbreak{}\SA{र्गणाद्यमतः} \SA{॥}}{Take the two remainders of revolutions and so on, one for a single day, ghaṭikā, or vināḍikā and the other for the chosen number, both divided by the same divisor. From this, their product gives the number of days, ghaṭikās, or vināḍikās elapsed.}
\NotesBegin
\NoteItem{Ochre}{DOUBT}{\SA{तद्घातम्} (\emph{their product})}{All three witnesses (1497 MS, 1902 print, and 1966 print) read ghāta (``product''), but ghāta is masculine (not neuter -am) and multiplying the two remainders does not give the elapsed time. Dvivedin (p. 307, read from the page image) takes it elliptically as the combined remainder for the product of the divisors by 18.07; it may instead be an early scribal corruption for tadyātam (``their elapsed time''), matching ahargaṇādyam in gender and sense.}
\NotesEnd
\VerseBi{18.9}{\SA{हृतयोः} \SA{परस्परं} \SA{यच्छेषं} \SA{गुणकारभागहारकयोः} \SA{।}\\
\SA{तेन} \SA{हृतौ} \SA{निश्छेदौ} \SA{तावेव} \SA{परस्परं} \SA{हृतयोः} \mbox{\SA{॥}~\SA{९}~\SA{॥}} (\SA{११})}{Divide the multiplier and the divisor mutually, and divide both by the last remainder so they have no common divisor. Then divide those same two mutually,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{निश्छेदौ} (\emph{so they have no common divisor})}{Literally ``without a divisor'' (niścheda), meaning reduced to lowest terms by dividing out their greatest common divisor.}
\NotesEnd
\VerseBi{18.10}{\SA{लब्धमधोऽधः} \SA{स्थाप्यं} \SA{तथेष्टगुणकारसङ्गुणं} \SA{शेषम्} \SA{।}\\
\SA{शुध्यति} \SA{यथैकहीनं} \SA{गुणकः} \SA{स्थाप्यः} \SA{फलं} \SA{चान्त्यात्} \mbox{\SA{॥}~\SA{१०}~\SA{॥}} (\SA{१२})}{and set the quotients down one below the other. Multiply the last remainder by a chosen multiplier so that, decreased by 1, it divides evenly. Set down that multiplier and the resulting quotient. Starting from the bottom,}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{शुध्यति} \SA{यथैकहीनं} (\emph{decreased by 1, it divides evenly})}{Unstated condition: assumes an even number of quotients in the mutual division (as in 18.04; odd case handled in 18.13) and starts by dividing the reduced divisor by the reduced multiplier.}
\NotesEnd
\VerseBi{18.11}{\SA{अग्रान्तमुपान्त्येन} \SA{स्वोर्ध्वो} \SA{गुणितोऽन्त्यसंयुतो} \SA{भक्तः} \SA{।}\\
\SA{निश्छेदभागहारेणैवं} \SA{स्थिरकुट्टकः} \SA{शेषम्} \mbox{\SA{॥}~\SA{११}~\SA{॥}} (\SA{१३})}{all the way to the top, multiply the entry above the penultimate by the penultimate and add the last entry. Divide the result by the reduced divisor. The remainder found in this way is the fixed grinder.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{निश्छेदभागहारेण} (\emph{by the reduced divisor})}{The divisor reduced to lowest terms (niścheda, as in 18.09, 18.21, 18.59, 18.89); the 1902 print (p. 308, read from the page image) read niḥśeṣa- (``remainderless'') and neuter bhaktam instead of the 1497 MS masculine bhaktaḥ and niścheda- (1966 cheda-).}
\NoteItem{Sea}{TERM}{\SA{स्थिरकुट्टकः} (\emph{fixed grinder})}{Literally ``steady/fixed grinder'' (sthirakuṭṭaka): the modular inverse k of the reduced multiplier modulo the reduced divisor (a'k \(\equiv\) 1 mod b'), computed once and reused for any remainder.}
\NotesEnd
\VerseBi{18.12}{\SA{इष्टभगणादिशेषात्} \SA{स्वकुट्टकगुणात्} \SA{स्वभागहारहृतात्} \SA{।}\\
\SA{शेषं} \SA{द्युगणो} \SA{गतनिरपवर्त्तगुणभागहारयुतः} \mbox{\SA{॥}~\SA{१२}~\SA{॥}} (\SA{१५})}{Multiply the chosen remainder of revolutions and so on by its own grinder, and divide by its own divisor. That remainder, increased by the reduced divisor multiplied by the number of elapsed cycles, is the number of days elapsed.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{इष्टभगणादिशेषात्} \SA{स्वकुट्टकगुणात्} (\emph{Multiply the chosen remainder of revolutions and so on by its own grinder})}{Unstated condition: the chosen remainder must first be divided by the common factor removed in 18.09 (which must divide it for a solution to exist), and ``its own divisor'' is the reduced divisor b' = b/g; adding n times b' for n elapsed reduced cycles gives the full elapsed days.}
\NoteItem{Sea}{TERM}{\SA{गतनिरपवर्त्तगुणभागहारयुतः} (\emph{increased by the reduced divisor multiplied by the number of elapsed cycles})}{Compound gata-nirapavarta-guṇa-bhāgahāra-yutaḥ; Dvivedin (p. 309, read from the page image) instead parses it as increased by the reduced divisor belonging to the multiplier, obtained through complete reduction (added repeatedly to give further solutions).}
\NotesEnd
\VerseBi{18.13}{\SA{एवं} \SA{समेषु} \SA{विषमेष्वृणं} \SA{धनं} \SA{धनमृणं} \SA{यदुक्तं} \SA{तत्} \SA{।}\\
\SA{ऋणधनयोर्व्यस्तत्वं} \SA{गुण्यप्रक्षेपयोः} \SA{कार्यम्} \mbox{\SA{॥}~\SA{१३}~\SA{॥}} (\SA{१६})}{This applies when the number of quotients is even. When it is odd, what was stated as negative becomes positive, and what was stated as positive becomes negative. Reverse negative and positive for the multiplicand and the additive.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{ऋणधनयोर्व्यस्तत्वं} \SA{गुण्यप्रक्षेपयोः} \SA{कार्यम्} (\emph{Reverse negative and positive for the multiplicand and the additive})}{When the number of quotients is odd, flipping the sign of the additive reverses the congruence sign; flipping the signs of both the multiplicand a and the additive c leaves ax + c \(\equiv\) 0 (mod b) unchanged (with opposite quotient sign).}
\NotesEnd
\VerseBi{18.14}{\SA{गुणकश्छेदश्छेदो} \SA{गुणको} \SA{धनमृणमृणं} \SA{धनं} \SA{कार्यम्} \SA{।}\\
\SA{वर्गः} \SA{पदं} \SA{पदं} \SA{कृतिरन्त्याद्विपरीतमाद्यं} \SA{तत्} \mbox{\SA{॥}~\SA{१४}~\SA{॥}} (\SA{१७})}{Make a multiplier a divisor, a divisor a multiplier, positive negative, negative positive, a square a square root, and a square root a square. Work backward from the end to get the starting quantity.}
\VerseBi{18.15}{\SA{यो} \SA{जानाति} \SA{युगादि} \SA{ग्रहयुगयातैः} \SA{पृथक्} \SA{पृथक्} \SA{कथितैः} \SA{।}\\
\SA{द्वित्रिचतुःप्रभृतीनां} \SA{कुट्टाकारं} \SA{स} \SA{जानाति} \mbox{\SA{॥}~\SA{१५}~\SA{॥}} (\SA{१७})}{Whoever finds the yuga and so on for two, three, four, or more planets when the elapsed times of their planetary yugas are given separately knows the grinding.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{युगादि} (\emph{the yuga and so on})}{Neuter yugādi: the joint yuga of the planets together with its elapsed time (as in 18.06).}
\NotesEnd
\VerseBi{18.16}{\SA{भगणाद्यमिष्टशेषं} \SA{कदेन्दुदिवसे} \SA{रवेर्गुरुदिने} \SA{वा} \SA{।}\\
\SA{ज्ञदिने} \SA{राशीन्} \SA{कथयति} \SA{कुट्टाकारं} \SA{स} \SA{जानाति} \mbox{\SA{॥}~\SA{१६}~\SA{॥}} (\SA{१९})}{Whoever tells when, on a Monday or on a Thursday, the Sun has a chosen remainder of revolutions and so on, and tells its signs on a Wednesday, knows the grinding.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{इन्दुदिवसे} ... \SA{गुरुदिने} ... \SA{ज्ञदिने} (\emph{Monday ... Thursday ... Wednesday})}{Literally Moon's day (indudivasa), Jupiter's day (gurudina), and Mercury's day (jñadina).}
\NoteItem{Ochre}{DOUBT}{\SA{ज्ञदिने} \SA{राशीन्} \SA{कथयति} (\emph{and tells its signs on a Wednesday})}{The 1902 print lacks the relative pronoun yaḥ and reads rāśīn (``signs''); both the 1497 MS (jñadine vā yaḥ kathati) and the 1966 print (jñadine vā yaḥ kathayati) instead read ``or on a Wednesday, whoever tells [that],'' with no ``signs.'' Dvivedin (p. 311, read from the page image) keeps rāśīn as the Sun's signs while taking jñadine as a third weekday.}
\NotesEnd
\VerseBi{18.17}{\SA{ज्ञदिने} \SA{यदंशशेषं} \SA{विकलाशेषं} \SA{कदा} \SA{तदिन्दुदिने} \SA{।}\\
\SA{भानोरथवा} \SA{शशिनो} \SA{यः} \SA{कथयति} \SA{कुट्टकज्ञः} \SA{सः} \mbox{\SA{॥}~\SA{१७}~\SA{॥}} (\SA{२०})}{Whoever tells when the remainder of degrees that falls on a Wednesday will be the remainder of seconds on a Monday, for the Sun or for the Moon, knows the grinder.}
\VerseBi{18.18}{\SA{तिथिमानदिनेष्विष्टा} \SA{येऽर्काद्यास्ते} \SA{पुनः} \SA{कदा} \SA{तेषु} \SA{।}\\
\SA{इष्टग्रहवारेषु} \SA{यः} \SA{कथयति} \SA{कुट्टकज्ञः} \SA{सः} \mbox{\SA{॥}~\SA{१८}~\SA{॥}} (\SA{२१})}{Whoever tells when chosen positions of the Sun and the other planets, given on certain lunar days and days of the time-measures, will occur again on those same days and on chosen planetary weekdays knows the grinder.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{तिथिमानदिनेषु} (\emph{lunar days and days of the time-measures})}{tithi is a lunar day; mānadina (compare mānadivasa in 18.26) denotes days of the astronomical time-measures (māna: solar, lunar, civil, and sidereal).}
\NoteItem{Sea}{TERM}{\SA{ग्रहवारेषु} (\emph{planetary weekdays})}{The seven days of the week named after the Sun, Moon, Mars, Mercury, Jupiter, Venus, and Saturn.}
\NoteItem{Ochre}{DOUBT}{\SA{तिथिमानदिनेष्विष्टा} \SA{येऽर्काद्यास्ते} \SA{पुनः} \SA{कदा} \SA{तेषु} (\emph{chosen positions of the Sun and the other planets, given on certain lunar days and days of the time-measures, will occur again on those same days})}{The entire verse is absent from both the 1497 MS and the 1966 print; it stands only in the 1902 print (p. 312, read from the page image), where its āryā metre holds only by licence.}
\NotesEnd
\VerseBi{18.19}{\SA{इष्टभगणादिशेषाद्द्युगणस्तत्} \SA{कुट्टकेन} \SA{संयुक्तः} \SA{।}\\
\SA{तच्छेददिनैस्तावद्दिनवारो} \SA{यावदिष्टः} \SA{स्यात्} \mbox{\SA{॥}~\SA{१९}~\SA{॥}} (\SA{२२})}{Find the number of days elapsed from the chosen remainder of revolutions and so on by its grinder. Add the days of its divisor to it until the weekday is the chosen one.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{तच्छेददिनैस्तावत्} (\emph{Add the days of its divisor to it until})}{Unstated condition: adding multiples of the reduced divisor reaches every weekday only when that divisor is not divisible by 7.}
\NotesEnd
\VerseBi{18.20}{\SA{यो} \SA{राश्यादीन्} \SA{दृष्ट्वा} \SA{मध्यस्येष्टस्य} \SA{कथयति} \SA{द्युगणम्} \SA{।}\\
\SA{द्व्यादिग्रहसंयोगात्} \SA{ग्रहान्तराद्वा} \SA{स} \SA{कुट्टज्ञः} \mbox{\SA{॥}~\SA{२०}~\SA{॥}} (\SA{२३})}{Whoever tells the number of days elapsed after seeing the signs and so on of a chosen mean planet, or from the sum of two or more planets or the difference of planets, knows the grinder.}
\VerseBi{18.21}{\SA{निश्छेदभागहाराद्}- \SA{राश्यादिकलादिना} \SA{हताद्भक्तात्} \SA{।}\\
\SA{भगणकलाभिर्लब्धं} \SA{मण्डलशेषं} \SA{दिनगणोऽस्मात्} \mbox{\SA{॥}~\SA{२१}~\SA{॥}} (\SA{२४})}{Multiply the reduced divisor by the signs and so on converted into minutes or smaller units, and divide by the minutes in a revolution. The quotient is the remainder of revolutions, and from that you find the number of days elapsed.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{भगणकलाभिर्लब्धं} \SA{मण्डलशेषं} (\emph{divide by the minutes in a revolution. The quotient is the remainder of revolutions})}{Divide by 21,600 for minutes (or 1,296,000 if converted to seconds). If the division is not exact, the integer quotient is 1 too small and must be rounded up by 1; when the reduced divisor exceeds 21,600, several consecutive remainders yield the same whole minutes.}
\NotesEnd
\VerseBi{18.22}{\SA{एवं} \SA{राश्यंशकलाविकलाशेषादहर्गणः} \SA{प्राग्वत्} \SA{।}\\
\SA{नष्टस्थानेष्विष्टानङ्कान्} \SA{कृत्वोक्तवच्छेषम्} \mbox{\SA{॥}~\SA{२२}~\SA{॥}} (\SA{२५})}{In the same way, you find the number of days elapsed as before from a remainder of signs, degrees, minutes, or seconds. Put chosen numbers in the lost places, and do the rest as stated.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{नष्टस्थानेष्विष्टानङ्कान्} \SA{कृत्वोक्तवच्छेषम्} (\emph{Put chosen numbers in the lost places, and do the rest as stated})}{Restored from the 1497 MS and 1966 edition (where śeṣam means ``the rest'' of the procedure of 18.21); the 1902 print (p. 313, read from the page image) corrupted this to naṣṭastheṣv iṣṭān tān kṛtvā bhaktvoktavac cheṣam, inserting an unattached bhaktvā (``having divided'').}
\NotesEnd
\VerseBi{18.23}{\SA{राश्यंशकलाविकलाशेषात्} \SA{कथितादभीष्टतो} \SA{नष्टान्} \SA{।}\\
\SA{यः} \SA{साधयत्युपरिमान्} \SA{समध्यमान्} \SA{कुट्टकज्ञः} \SA{सः} \mbox{\SA{॥}~\SA{२३}~\SA{॥}} (\SA{२६})}{Whoever determines the lost higher parts together with the mean planet from a given chosen remainder of signs, degrees, minutes, or seconds knows the grinder.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{उपरिमान्} \SA{समध्यमान्} (\emph{the lost higher parts together with the mean planet})}{The missing higher remainders and units above the given remainder, together with the planet's mean longitude (madhyama).}
\NotesEnd
\VerseBi{18.24}{\SA{येन} \SA{गुणः} \SA{शेषयुतश्छेदः} \SA{शुध्यति} \SA{हृतः} \SA{स्वगुणकेन} \SA{।}\\
\SA{तद्भुक्तं} \SA{शेषं} \SA{फलमेवं} \SA{शेषात्} \SA{ग्रहद्युगणौ} \mbox{\SA{॥}~\SA{२४}~\SA{॥}} (\SA{२७})}{Find the number that multiplies the divisor so that, when you add the remainder, it divides evenly by its own multiplier. That number is the elapsed part, and the quotient is the next remainder. In this way, from the remainder you get both the planet and the number of days elapsed.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{शुध्यति} \SA{हृतः} \SA{स्वगुणकेन} (\emph{divides evenly by its own multiplier})}{Climbing from seconds up to revolutions uses the multipliers 60 (seconds), 60 (minutes), 30 (degrees), and 12 (signs); the solution at each step is unique when the divisor is relatively prime to 60.}
\NotesEnd
\VerseBi{18.25}{\SA{यो} \SA{जानाति} \SA{युगगतं} \SA{कथितादधिमासशेषकादिष्टात्} \SA{।}\\
\SA{अवमावशेषतो} \SA{वा} \SA{तद्योगाद्वा} \SA{स} \SA{कुट्टज्ञः} \mbox{\SA{॥}~\SA{२५}~\SA{॥}} (\SA{२८})}{Whoever finds the elapsed time of the yuga from a given chosen remainder of intercalary months, or from a remainder of omitted lunar days, or from their sum, knows the grinder.}
\VerseBi{18.26}{\SA{इष्टेषु} \SA{मानदिवसेष्वधिमासन्यूनरात्रशेषे} \SA{वा} \SA{।}\\
\SA{भूयस्ते} \SA{यः} \SA{कथयति} \SA{पृथक्} \SA{पृथग्वा} \SA{स} \SA{कुट्टज्ञः} \mbox{\SA{॥}~\SA{२६}~\SA{॥}}}{Whoever tells when the remainders of intercalary months and omitted lunar days will occur again on chosen days of the time-measures, either together or separately, knows the grinder.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{मानदिवसेषु} (\emph{days of the time-measures})}{mānadivasa, synonym of mānadina in 18.18 (days of the solar, lunar, civil, or sidereal time-measures).}
\NotesEnd
\VerseBi{18.27}{\SA{अंशकशेषात्} \SA{त्र्यूनात्} \SA{सप्तहृतात्} \SA{मूलमूनमष्टाभिः} \SA{।}\\
\SA{नवभिर्गुणं} \SA{सरूपं} \SA{कदा} \SA{शतं} \SA{बुधदिने} \SA{सवितुः} \mbox{\SA{॥}~\SA{२७}~\SA{॥}} (\SA{१८})}{Take the Sun's remainder of degrees on a Wednesday, subtract 3, divide by 7, take the square root, subtract 8, multiply by 9, and add 1. When does that equal 100?}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{बुधदिने} (\emph{on a Wednesday})}{Literally Mercury's day (budhadina); the 1902 print (p. 316, read from the page image) had the print slip vudhadine with va for ba (commentary and 1966 print have budhadine).}
\NoteItem{Sea}{TERM}{\SA{सरूपं} (\emph{add 1})}{Literally ``with a unit'' (rūpa = 1, the unit or absolute number).}
\NotesEnd
\VerseBi{18.28}{\SA{त्र्यूनाधिमासशेषान्मूलं} \SA{द्व्यधिकं} \SA{विभाजितं} \SA{षड्भिः} \SA{।}\\
\SA{द्व्यूनं} \SA{वर्गितमधिकं} \SA{नवभिर्नवतिः} \SA{कदा} \SA{भवति} \mbox{\SA{॥}~\SA{२८}~\SA{॥}} (\SA{२९})}{Take the remainder of intercalary months, subtract 3, take the square root, add 2, divide by 6, subtract 2, square it, and add 9. When does that equal 90?}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{नवतिः} (\emph{90})}{The 1902 print (p. 316, read from the page image) had the print slip nabatiḥ with ba for va (commentary and 1966 print have navatiḥ).}
\NotesEnd
\VerseBi{18.29}{\SA{अवमावशेषवर्गो} \SA{व्येको} \SA{विंशतिविभाजितो} \SA{द्व्यधिकः} \SA{।}\\
\SA{अष्टगुणो} \SA{दशभक्तो} \SA{द्वियुतोऽष्टादश} \SA{कदा} \SA{भवति} \mbox{\SA{॥}~\SA{२९}~\SA{॥}} (\SA{३०})}{Square the remainder of omitted lunar days, subtract 1, divide by 20, add 2, multiply by 8, divide by 10, and add 2. When does that equal 18?}
\VerseBi{18.30}{\SA{धनयोर्धनमृणमृणयो}- \SA{र्धनर्णयोरन्तरं} \SA{समैक्यं} \SA{खम्} \SA{।}\\
\SA{ऋणमैक्यं} \SA{च} \SA{धनमृणध}- \SA{नशून्ययोः} \SA{शून्ययोः} \SA{शून्यम्} \mbox{\SA{॥}~\SA{३०}~\SA{॥}} (\SA{३१})}{The sum of two positives is positive, and the sum of two negatives is negative. The sum of a positive and a negative is their difference, and if they are equal their sum is zero. The sum of a negative and zero is negative, the sum of a positive and zero is positive, and the sum of two zeros is zero.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{शून्ययोः} (\emph{two zeros})}{śūnya, literally empty or void; Brahmagupta's other main word for zero alongside kha (``sky'').}
\NoteItem{Ink}{MATH}{\SA{धनर्णयोरन्तरं} (\emph{The sum of a positive and a negative is their difference})}{Unstated detail: the difference takes the sign of whichever number has the larger magnitude.}
\NoteItem{Sea}{TERM}{\SA{ऋणमैक्यं} \SA{च} \SA{धनमृणधनशून्ययोः} (\emph{The sum of a negative and zero is negative, the sum of a positive and zero is positive})}{So the 1902 print (p. 318, read from the page image); the 1497 MS states the same rule of zero in other words, kharṇaikyam ṛṇaṃ dhanaśūnyayor dhanam (garbled in the 1966 print as varṇaikyam ṛṇaṃ dhanaśūnyayoḥ dūnam).}
\NotesEnd
\VerseBi{18.31}{\SA{ऊनमधिकाद्विशोध्यं} \SA{धनं} \SA{धनादृणमृणादधिकमूनात्} \SA{।}\\
\SA{व्यस्तं} \SA{तदन्तरं} \SA{स्यादृणं} \SA{धनं} \SA{धनमृणं} \SA{भवति} \mbox{\SA{॥}~\SA{३१}~\SA{॥}} (\SA{३२})}{Subtract the smaller from the larger, a positive from a positive and a negative from a negative. When you subtract the larger from the smaller, reverse their difference: negative becomes positive, and positive becomes negative.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{ऊनमधिकाद्विशोध्यं} (\emph{Subtract the smaller from the larger})}{Brahmagupta compares ``smaller'' and ``larger'' by magnitude (absolute value), so -8 counts as larger than -3.}
\NotesEnd
\VerseBi{18.32}{\SA{शून्यविहीनमृणमृणं} \SA{धनं} \SA{धनं} \SA{भवति} \SA{शून्यमाकाशम्} \SA{।}\\
\SA{शोध्यं} \SA{यदा} \SA{धनमृणादृणं} \SA{धनाद्वा} \SA{तदा} \SA{क्षेप्यम्} \mbox{\SA{॥}~\SA{३२}~\SA{॥}} (\SA{३३})}{A negative minus zero is negative, a positive minus zero is positive, and zero minus zero is zero. When you subtract a positive from a negative, or a negative from a positive, add it instead.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{आकाशम्} (\emph{zero})}{ākāśa, literally sky or space; another of Brahmagupta's words for zero.}
\NoteItem{Ink}{MATH}{\SA{तदा} \SA{क्षेप्यम्} (\emph{add it instead})}{You add the magnitudes and keep the sign of the number from which you are subtracting (e.g., (-a) - (+b) = -(a + b) and (+a) - (-b) = +(a + b)).}
\NotesEnd
\VerseBi{18.33}{\SA{ऋणमृणधनयोर्घातो} \SA{धनमृणयोर्धनवधो} \SA{धनं} \SA{भवति} \SA{।}\\
\SA{शून्यर्णयोः} \SA{खधनयोः} \SA{खशून्ययोर्वा} \SA{वधः} \SA{शून्यम्} \mbox{\SA{॥}~\SA{३३}~\SA{॥}} (\SA{३४})}{The product of a negative and a positive is negative, the product of two negatives is positive, and the product of two positives is positive. The product of zero and a negative, of zero and a positive, or of two zeros is zero.}
\VerseBi{18.34}{\SA{धनभक्तं} \SA{धनमृणहृतमृणं} \SA{धनं} \SA{भवति} \SA{खं} \SA{खभक्तं} \SA{खम्} \SA{।}\\
\SA{भक्तमृणेन} \SA{धनमृणं} \SA{धनेन} \SA{हृतमृणमृणं} \SA{भवति} \mbox{\SA{॥}~\SA{३४}~\SA{॥}} (\SA{३५})}{A positive number divided by a positive number, or a negative number divided by a negative number, is positive. Zero divided by zero is zero. A positive number divided by a negative number is negative. A negative number divided by a positive number is negative.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{धन}, \SA{ऋण} (\emph{positive, negative})}{Literally ``wealth'' (dhana) and ``debt'' (ṛṇa).}
\NoteItem{Sea}{TERM}{\SA{खं} (\emph{zero})}{Literally ``sky'' or ``empty space'' (kha).}
\NoteItem{Ink}{MATH}{\SA{खं} \SA{खभक्तं} \SA{खम्} (\emph{Zero divided by zero is zero.})}{Brahmagupta's own rule \(\tfrac{0}{0}\) = 0, whereas in modern arithmetic \(\tfrac{0}{0}\) is indeterminate.}
\NotesEnd
\VerseBi{18.35}{\SA{खोद्धृतमृणं} \SA{धनं} \SA{वा} \SA{तच्छेदं} \SA{खमृणधनविभक्तं} \SA{वा} \SA{।}\\
\SA{ऋणधनयोर्वर्गः} \SA{स्वं} \SA{खं} \SA{खस्य} \SA{पदं} \SA{कृतिर्यत्} \SA{तत्} \mbox{\SA{॥}~\SA{३५}~\SA{॥}} (\SA{३६})}{A negative or a positive number divided by zero has zero as its denominator. Zero divided by a negative or a positive number has that number as its denominator. The square of a negative or a positive number is positive. The square of zero is zero. The square root of a square is whatever it is the square of.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{स्वं} (\emph{positive})}{Literally ``one's own'' or ``property'' (sva).}
\NoteItem{Ink}{MATH}{\SA{खोद्धृतमृणं} \SA{धनं} \SA{वा} \SA{तच्छेदं} \SA{खमृणधनविभक्तं} \SA{वा} (\emph{A negative or a positive number divided by zero has zero as its denominator. Zero divided by a negative or a positive number has that number as its denominator.})}{Brahmagupta leaves both (\(\pm\)a)/0 and 0/(\(\pm\)a) in symbolic fraction form with the divisor as denominator (taccheda); in modern arithmetic 0/(\(\pm\)a) = 0 while division by zero is undefined.}
\NoteItem{Ink}{MATH}{\SA{खं} \SA{खस्य} \SA{पदं} \SA{कृतिर्यत्} \SA{तत्} (\emph{The square of zero is zero. The square root of a square is whatever it is the square of.})}{\SA{खं} \SA{खस्य} carries over \SA{वर्गः} (``the square of zero is zero''), while \SA{पदं} \SA{कृतिर्यत्} \SA{तत्} means the square root takes the sign of whatever was squared (positive or negative for a positive square, zero for zero; a negative number is not a square).}
\NotesEnd
\VerseBi{18.36}{\SA{योगोऽन्तरयुतहीनो} \SA{द्विहृतः} \SA{सङ्क्रमणमन्तरविभक्तम्} \SA{।}\\
\SA{वर्गान्तरमन्तरयुतहीनं} \SA{द्विहृतं} \SA{विषमकर्म} \mbox{\SA{॥}~\SA{३६}~\SA{॥}} (\SA{३७})}{Add the difference to the sum and subtract it from the sum, then divide each by 2. That is the coming together. Divide the difference of the squares by the difference, add and subtract the difference, then divide each by 2. That is the uneven operation.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{सङ्क्रमणम्} (\emph{the coming together})}{saṅkramaṇa (traditionally Colebrooke's ``concurrence''), finding two numbers from their sum S and difference D as (S \(\pm\) D)/2.}
\NoteItem{Sea}{TERM}{\SA{विषमकर्म} (\emph{the uneven operation})}{viṣamakarma (viṣama = uneven/unequal, karman = operation), finding two unequal numbers from x\textasciicircum{}2 - y\textasciicircum{}2 and x - y.}
\NoteItem{Ink}{MATH}{\SA{अन्तरविभक्तं} \SA{वर्गान्तरम्} (\emph{Divide the difference of the squares by the difference})}{Assumes the two numbers are unequal (x - y != 0) so that (x\textasciicircum{}2 - y\textasciicircum{}2)/(x - y) = x + y.}
\NotesEnd
\VerseBi{18.37}{\SA{करणी} \SA{लम्बस्तत्कृतिरिष्ट}\allowbreak{}\SA{हृतेष्टोनसंयुताऽल्पा} \SA{भूः} \SA{।}\\
\SA{अधिको} \SA{द्विहृतो} \SA{बाहुः} \SA{संक्षेप्यो} \SA{यद्वधो} \SA{वर्गः} \mbox{\SA{॥}~\SA{३७}~\SA{॥}} (\SA{३८})}{Take a surd as the perpendicular. Divide its square by a chosen number, then subtract and add the chosen number. The smaller result is the base, and the larger result divided by 2 is the side. You can combine surds whose product is a square.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{करणी} (\emph{surd})}{karaṇī, literally ``the maker'' (originally the side of a square of given area), denoting a square root \(\surd\)k represented by its radicand k.}
\NoteItem{Ink}{MATH}{\SA{करणी} \SA{लम्बस्तत्कृतिरिष्ट}\allowbreak{}\SA{हृतेष्टोनसंयुताऽल्पा} \SA{भूः} \SA{।} \SA{अधिको} \SA{द्विहृतो} \SA{वाहुः} (\emph{Take a surd as the perpendicular. Divide its square by a chosen number, then subtract and add the chosen number. The smaller result is the base, and the larger result divided by 2 is the side.})}{Constructs an isosceles triangle with rational base k/i - i and rational equal sides (k/i + i)/2 whose altitude is the surd \(\surd\)k, requiring i\textasciicircum{}2 < k for a positive base.}
\NoteItem{Ink}{MATH}{\SA{संक्षेप्यो} \SA{यद्वधो} \SA{वर्गः} (\emph{You can combine surds whose product is a square.})}{\(\surd\)a \(\pm\) \(\surd\)b = \(\surd\)(a + b \(\pm\) 2\(\surd\)(ab)) collapses to a single surd if and only if ab is a rational square.}
\NotesEnd
\VerseBi{18.38}{\SA{इष्टोद्धृतकरणी}\allowbreak{}\SA{पदयुतिकृति}\allowbreak{}\SA{रिष्टगुणिताऽन्त}\allowbreak{}\SA{रकृतिर्वा} \SA{।}\\
\SA{गुण्यस्तिर्यगधोऽधो} \SA{गुणकसमस्तद्गुणः} \SA{सहितः} \mbox{\SA{॥}~\SA{३८}~\SA{॥}} (\SA{३९})}{Divide the surds by a chosen number, take their square roots, and multiply the square of their sum, or the square of their difference, by the chosen number. Write the multiplicand horizontally, row under row, as many times as there are terms in the multiplier, multiply each row by its term of the multiplier, and add the results.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{इष्टोद्धृतकरणी}\allowbreak{}\SA{पदयुतिकृति}\allowbreak{}\SA{रिष्टगुणिताऽन्त}\allowbreak{}\SA{रकृतिर्वा} (\emph{Divide the surds by a chosen number, take their square roots, and multiply the square of their sum, or the square of their difference, by the chosen number.})}{Gives the radicand i(\(\surd\)(a/i) \(\pm\) \(\surd\)(b/i))\textasciicircum{}2 of \(\surd\)a \(\pm\) \(\surd\)b; requires choosing i so that a/i and b/i are both squares, which is possible when ab is a square (18.37).}
\NoteItem{Ink}{MATH}{\SA{गुण्यस्तिर्यगधोऽधो} \SA{गुणकसमस्तद्गुणः} \SA{सहितः} (\emph{Write the multiplicand horizontally, row under row, as many times as there are terms in the multiplier, multiply each row by its term of the multiplier, and add the results.})}{Rule for multiplying compound surds (\(\surd\)a + \(\surd\)b)(\(\surd\)c + \(\surd\)d); any rational term r is first squared so it is treated as \(\surd\)(r\textasciicircum{}2).}
\NotesEnd
\VerseBi{18.39}{\SA{स्वेष्टर्णच्छेदगुणौ} \SA{भाज्यच्छेदौ} \SA{पृथक्} \SA{युतावसकृत्} \SA{।}\\
\SA{छेदैकगतहृतो} \SA{वा} \SA{भाज्यो} \SA{वर्गः} \SA{समद्विवधः} \mbox{\SA{॥}~\SA{३९}~\SA{॥}} (\SA{४०})}{Multiply the dividend and the divisor separately by the divisor with chosen terms negated, and combine each, repeatedly. Or divide the dividend by the divisor once it is reduced to a single term. The square is the product of two equal quantities.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{स्वेष्टर्णच्छेदगुणौ} \SA{भाज्यच्छेदौ} \SA{पृथक्} \SA{युतावसकृत्} \SA{।} \SA{छेदैकगतहृतो} \SA{वा} \SA{भाज्यः} (\emph{Multiply the dividend and the divisor separately by the divisor with chosen terms negated, and combine each, repeatedly. Or divide the dividend by the divisor once it is reduced to a single term.})}{Rationalizes a multi-term surd denominator by repeated conjugate multiplication (reversing the sign of chosen terms of the divisor) until one rational or surd term remains, then divides the dividend by that single term (or divides directly if the divisor is already one term).}
\NotesEnd
\VerseBi{18.40}{\SA{इष्टकरण्यूनाया} \SA{रूपकृतेः} \SA{पदयुतोनरूपार्धे} \SA{।}\\
\SA{प्रथमं} \SA{रूपाण्यन्यत्ततो} \SA{द्वितीयं} \SA{करण्यसकृत्} \mbox{\SA{॥}~\SA{४०}~\SA{॥}} (\SA{४१})}{Subtract a chosen surd from the square of the absolute number, take the square root, add it to and subtract it from the absolute number, and halve each. The first half becomes the absolute number, and the other, the second half, is a surd. Repeat this.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{इष्टकरण्यूनाया} \SA{रूपकृतेः} \SA{पदयुतोनरूपार्धे} \SA{।} \SA{प्रथमं} \SA{रूपाण्यन्यत्ततो} \SA{द्वितीयं} \SA{करण्यसकृत्} (\emph{Subtract a chosen surd from the square of the absolute number, take the square root, add it to and subtract it from the absolute number, and halve each. The first half becomes the absolute number, and the other, the second half, is a surd. Repeat this.})}{Computes \(\surd\)(r + \(\surd\)k) = \(\surd\)((r + \(\surd\)(r\textasciicircum{}2 - k))/2) + \(\surd\)((r - \(\surd\)(r\textasciicircum{}2 - k))/2) when r\textasciicircum{}2 - k is a square (with a minus sign for r - \(\surd\)k). For three or more surds, such as 10 + \(\surd\)24 + \(\surd\)40 + \(\surd\)60, subtract the sum of chosen surds (24 + 40 = 64) from r\textasciicircum{}2; following Dvivedin (1902 print p. 321, read from the page image), the first (sum) half (8) becomes the new absolute number and the second (difference) half (2) gives a surd \(\surd\)2, then repeating with 60 gives \(\surd\)5 + \(\surd\)3. Unstated condition: if the extracted term exceeds the sum of the remaining terms (as in (\(\surd\)10 + \(\surd\)2 + \(\surd\)3)\textasciicircum{}2 = 15 + \(\surd\)80 + \(\surd\)120 + \(\surd\)24), the smaller half rather than the larger half must serve as the new absolute number.}
\NotesEnd
\VerseBi{18.41}{\SA{अव्यक्तवर्गघन}\allowbreak{}\SA{वर्गवर्गपञ्च}\allowbreak{}\SA{गतषड्गतादीनाम्} \SA{।}\\
\SA{तुल्यानां} \SA{सङ्कलितव्यवकलिते} \SA{पृथगतुल्यानाम्} \mbox{\SA{॥}~\SA{४१}~\SA{॥}} (\SA{४२})}{Among unknowns, squares, cubes, fourth powers, fifth powers, sixth powers, and the rest, you add and subtract like terms together, and unlike terms separately.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{वर्गवर्गपञ्चगतषड्गत} (\emph{fourth powers, fifth powers, sixth powers})}{Literally ``square-square'' (vargavarga), ``gone to five'' (pañcagata), and ``gone to six'' (ṣaḍgata).}
\NotesEnd
\VerseBi{18.42}{\SA{सदृशद्विवधो} \SA{वर्गस्त्र्यादिवधस्त}\allowbreak{}\SA{द्गतोऽन्यजातिवधः} \SA{।}\\
\SA{अन्योऽन्यवर्णघातो} \SA{भावितकः} \SA{पूर्ववच्छेषम्} \mbox{\SA{॥}~\SA{४२}~\SA{॥}} (\SA{४३})}{The product of two like unknowns is a square, and the product of three or more is that power. A product of different kinds, the product of one color with another, is a product of unknowns. The rest is as before.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{तद्गतः} (\emph{that power})}{Literally ``gone to that'' (tadgata), meaning the power matching the number of equal factors.}
\NoteItem{Sea}{TERM}{\SA{वर्ण} (\emph{color})}{Brahmagupta names unknowns by colors (varṇa): after the first unknown yāvattāvat (``as much as''), further unknowns are black (kālaka), blue (nīlaka), yellow (pītaka), and so on.}
\NoteItem{Sea}{TERM}{\SA{भावितकः} (\emph{product of unknowns})}{Literally ``produced'' (bhāvitaka), denoting the product of two different colors such as xy.}
\NotesEnd
\VerseBi{18.43}{\SA{अव्यक्तान्तरभक्तं} \SA{व्यस्तं} \SA{रूपान्तरं} \SA{समेऽव्यक्तः} \SA{।}\\
\SA{वर्गाव्यक्ताः} \SA{शोध्या} \SA{यस्माद्रूपाणि} \SA{तदधस्तात्} \mbox{\SA{॥}~\SA{४३}~\SA{॥}} (\SA{४४})}{In an equation, divide the difference of the absolute numbers, taken in reverse order, by the difference of the unknowns. That gives the unknown. From whichever side you subtract the squares and unknowns, subtract the absolute numbers from the side below it.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{अव्यक्तान्तरभक्तं} \SA{व्यस्तं} \SA{रूपान्तरं} \SA{समेऽव्यक्तः} (\emph{In an equation, divide the difference of the absolute numbers, taken in reverse order, by the difference of the unknowns. That gives the unknown.})}{Solves a\_1 x + b\_1 = a\_2 x + b\_2 as x = (b\_2 - b\_1)/(a\_1 - a\_2), assuming a\_1 != a\_2.}
\NoteItem{Sea}{TERM}{\SA{तदधस्तात्} (\emph{from the side below it})}{Literally ``from below that'' (tadadhastāt), reflecting the dust-board layout where the two sides of an equation are written in two rows, one above the other, reducing a\_1 x\textasciicircum{}2 + b\_1 x + c\_1 = a\_2 x\textasciicircum{}2 + b\_2 x + c\_2 to a x\textasciicircum{}2 + b x = c.}
\NotesEnd
\VerseBi{18.44}{\SA{वर्गचतुर्गुणितानां} \SA{रूपाणां} \SA{मध्यवर्गसहितानाम्} \SA{।}\\
\SA{मूलं} \SA{मध्येनोनं} \SA{वर्गद्विगुणोद्धृतं} \SA{मध्यः} \mbox{\SA{॥}~\SA{४४}~\SA{॥}} (\SA{४८})}{Multiply the absolute number by 4 times the coefficient of the square, add the square of the middle term's coefficient, take the square root, subtract the middle term's coefficient, and divide by twice the coefficient of the square. That is the middle unknown.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{मध्यः} (\emph{the middle unknown})}{Literally ``the middle'' (madhya), denoting both the linear coefficient b and the unknown x (between x\textasciicircum{}2 and the constant c); eliminating this middle term by completing the square is madhyamāharaṇa (``taking away the middle term'').}
\NoteItem{Ink}{MATH}{\SA{वर्गचतुर्गुणितानां} \SA{रूपाणां} \SA{मध्यवर्गसहितानाम्} \SA{।} \SA{मूलं} \SA{मध्येनोनं} \SA{वर्गद्विगुणोद्धृतं} \SA{मध्यः} (\emph{Multiply the absolute number by 4 times the coefficient of the square, add the square of the middle term's coefficient, take the square root, subtract the middle term's coefficient, and divide by twice the coefficient of the square. That is the middle unknown.})}{Solves a x\textasciicircum{}2 + b x = c as x = (\(\surd\)(4ac + b\textasciicircum{}2) - b)/(2a), assuming a != 0 and 4ac + b\textasciicircum{}2 >= 0; taking the negative square root (18.35) gives the second root.}
\NotesEnd
\VerseBi{18.45}{\SA{वर्गाहतरूपाणा}\allowbreak{}\SA{मव्यक्तार्धकृति}\allowbreak{}\SA{संयुतानां} \SA{यत्} \SA{।}\\
\SA{पदमव्यक्तार्धोनं} \SA{तद्वर्गविभक्तमव्यक्तः} \mbox{\SA{॥}~\SA{४५}~\SA{॥}} (\SA{५०})}{Multiply the absolute number by the coefficient of the square, add the square of half the coefficient of the unknown, take the square root, subtract half the coefficient of the unknown, and divide by the coefficient of the square. That is the unknown.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{वर्गाहतरूपाणा}\allowbreak{}\SA{मव्यक्तार्धकृति}\allowbreak{}\SA{संयुतानां} \SA{यत्} \SA{।} \SA{पदमव्यक्तार्धोनं} \SA{तद्वर्गविभक्तमव्यक्तः} (\emph{Multiply the absolute number by the coefficient of the square, add the square of half the coefficient of the unknown, take the square root, subtract half the coefficient of the unknown, and divide by the coefficient of the square. That is the unknown.})}{Equivalent form x = (\(\surd\)(ac + (b/2)\textasciicircum{}2) - b/2)/a of 18.44, convenient when b is even; assumes a != 0 and ac + (b/2)\textasciicircum{}2 >= 0, with the negative root giving the second solution.}
\NotesEnd
\VerseBi{18.46}{\SA{सैकादंशकशेषा}\allowbreak{}\SA{द्द्वादशभागश्च}\allowbreak{}\SA{तुर्गुणोऽष्टयुतः} \SA{।}\\
\SA{सैकांशशेषतुल्यो} \SA{यदा} \SA{तदाऽहर्गणं} \SA{कथय} \mbox{\SA{॥}~\SA{४६}~\SA{॥}} (\SA{४५})}{Add 1 to the degree remainder, take one-twelfth of it, multiply by 4, and add 8. When that equals the degree remainder plus 1, tell me the number of days elapsed.}
\VerseBi{18.47}{\SA{द्व्यूनमधिमासशेषं} \SA{त्रिहृतं} \SA{सप्ताधिकं} \SA{द्विसङ्गुणितम्} \SA{।}\\
\SA{अधिमासशेषतुल्यं} \SA{यदा} \SA{तदा} \SA{युगगतं} \SA{कथय} \mbox{\SA{॥}~\SA{४७}~\SA{॥}} (\SA{४६})}{Subtract 2 from the remainder of intercalary months, divide by 3, add 7, and multiply by 2. When that equals the remainder of intercalary months, tell me the time elapsed in the yuga.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{युगगतं} (\emph{the time elapsed in the yuga})}{Literally ``what has elapsed of the yuga'' (yugagata), here the elapsed solar or lunar days from the start of the cycle.}
\NotesEnd
\VerseBi{18.48}{\SA{व्येकमवमावशेषं} \SA{षडुद्धृतं} \SA{त्रियुतमवमशेषस्य} \SA{।}\\
\SA{पञ्चविभक्तस्य} \SA{समं} \SA{यदा} \SA{तदा} \SA{युगगतं} \SA{कथय} \mbox{\SA{॥}~\SA{४८}~\SA{॥}} (\SA{४७})}{Subtract 1 from the remainder of omitted lunar days, divide by 6, and add 3. When that equals the remainder of omitted lunar days divided by 5, tell me the time elapsed in the yuga.}
\VerseBi{18.49}{\SA{मण्डलशेषाद्} \SA{द्व्यूनान्मूलं} \SA{व्येकं} \SA{दशाहतं} \SA{द्वियुतम्} \SA{।}\\
\SA{मण्डलशेषं} \SA{व्येकं} \SA{भानोर्ज्ञदिने} \SA{कदा} \SA{भवति} \mbox{\SA{॥}~\SA{४९}~\SA{॥}} (\SA{४९})}{Subtract 2 from the Sun's remainder of revolutions, take the square root, subtract 1, multiply by 10, and add 2. When does that equal the remainder of revolutions minus 1 on a Wednesday?}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{मण्डलशेषाद्} (\emph{remainder of revolutions})}{maṇḍala (circle/revolution) used here for a planetary revolution (bhagaṇa).}
\NoteItem{Sea}{TERM}{\SA{ज्ञदिने} (\emph{on a Wednesday})}{Literally ``on Mercury's day'' (jña = Mercury).}
\NotesEnd
\VerseBi{18.50}{\SA{अधिमासशेषपादात्} \SA{त्र्यूनाद्वर्गोऽधिमासशेषसमः} \SA{।}\\
\SA{अवमावशेषतो} \SA{वावमशेषसमः} \SA{कदा} \SA{भवति} \mbox{\SA{॥}~\SA{५०}~\SA{॥}} (\SA{५१})}{Subtract 3 from one-quarter of the remainder of intercalary months and square the result. When does that equal the remainder of intercalary months, or when does the same done to the remainder of omitted lunar days equal the remainder of omitted lunar days?}
\VerseBi{18.51}{\SA{आद्याद्वर्णादन्यान्} \SA{वर्णान्} \SA{प्रोह्याद्यमानमाद्यहृतम्} \SA{।}\\
\SA{सदृशच्छेदावसकृद्द्वौ} \SA{व्यस्तौ} \SA{कुट्टको} \SA{बहुषु} \mbox{\SA{॥}~\SA{५१}~\SA{॥}} (\SA{५२})}{Clear the other colors away from the first color, and divide by the coefficient of the first color to get the value of the first color. Bring two such values to a common denominator crosswise, and repeat. When many colors remain, use the grinder.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{कुट्टकः} (\emph{the grinder})}{kuṭṭaka, traditionally translated ``pulverizer'' after Colebrooke (1817); Brahmagupta's method for linear indeterminate equations.}
\NoteItem{Ink}{MATH}{\SA{सदृशच्छेदावसकृद्द्वौ} \SA{व्यस्तौ} \SA{कुट्टको} \SA{वहुषु} (\emph{Bring two such values to a common denominator crosswise, and repeat. When many colors remain, use the grinder.})}{Given two fractional expressions for the first color, cross-multiply each by the other's denominator (vyastau, glossed by Dvivedin on 1902 print p. 330, read from the page image, as anyonyaharaguṇanodbhūtau) to give them a common denominator, drop the denominator, and equate them, repeating to eliminate colors one by one; when a single equation still contains multiple colors, solve it by the grinder.}
\NotesEnd
\VerseBi{18.52}{\SA{गतभगणयुताद्द्युगणात्} \SA{तच्छेषयुतात्} \SA{तदैक्यसंयुक्तात्} \SA{।}\\
\SA{तद्योगाद्द्युगणं} \SA{वा} \SA{यः} \SA{कथयति} \SA{कुट्टकज्ञः} \SA{सः} \mbox{\SA{॥}~\SA{५२}~\SA{॥}} (\SA{५३})}{Whoever tells the number of days elapsed from the elapsed days plus the elapsed revolutions, or from the elapsed days plus the revolution remainder, or from the elapsed days plus the sum of those two, or from the sum of the elapsed revolutions and their remainder, knows the grinder.}
\VerseBi{18.53}{\SA{गतभगणोनाद्द्युगणात्} \SA{तच्छेषोनात्} \SA{तदैक्यहीनाद्वा} \SA{।}\\
\SA{तद्विवराद्द्युगणं} \SA{वा} \SA{यः} \SA{कथयति} \SA{कुट्टकज्ञः} \SA{सः} \mbox{\SA{॥}~\SA{५३}~\SA{॥}} (\SA{५४})}{Whoever tells the number of days elapsed from the elapsed days minus the elapsed revolutions, or from the elapsed days minus the revolution remainder, or from the elapsed days minus the sum of those two, or from the difference between the elapsed revolutions and their remainder, knows the grinder.}
\VerseBi{18.54}{\SA{राश्याद्यैस्तच्छेषैश्चैवं} \SA{भुक्ताधिमासदिनहीनैः} \SA{।}\\
\SA{तच्छेषैश्च} \SA{युगगतं} \SA{यः} \SA{कथयति} \SA{कुट्टकज्ञः} \SA{सः} \mbox{\SA{॥}~\SA{५४}~\SA{॥}} (\SA{५५})}{Whoever tells the time elapsed in the yuga in the same way from signs and the rest and their remainders, and from the elapsed intercalary months and omitted lunar days and their remainders, knows the grinder.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{राश्याद्यैः} (\emph{signs and the rest})}{rāśyādya, meaning signs, degrees, minutes, and seconds.}
\NoteItem{Sea}{TERM}{\SA{दिनहीनैः} (\emph{omitted lunar days})}{dinahīna (literally ``deficient day''), a synonym for avama / ūnarātra (``omitted lunar day''), not the participle ``minus''.}
\NotesEnd
\VerseBi{18.55}{\SA{अंशकशेषेण} \SA{युतात्} \SA{लिप्ताशेषात्तदन्तरादथवा} \SA{।}\\
\SA{भानोर्ज्ञदिने} \SA{द्युगणं} \SA{यः} \SA{कथयति} \SA{कुट्टकज्ञः} \SA{सः} \mbox{\SA{॥}~\SA{५५}~\SA{॥}} (\SA{५६})}{Whoever tells the number of days elapsed on a Wednesday from the Sun's minute remainder plus its degree remainder, or from their difference, knows the grinder.}
\VerseBi{18.56}{\SA{अंशकशेषं} \SA{त्रियुतं} \SA{लिप्ताशेषं} \SA{कदा} \SA{रवेर्ज्ञदिने} \SA{।}\\
\SA{षट्} \SA{सप्ताष्टौ} \SA{नव} \SA{वा} \SA{कुर्वन्नावत्सराद्गणकः} \mbox{\SA{॥}~\SA{५६}~\SA{॥}} (\SA{५७})}{When does the Sun's degree remainder plus 3, or plus 6, 7, 8, or 9, equal its minute remainder on a Wednesday? Whoever solves this within a year is a mathematician.}
\VerseBi{18.57}{\SA{अंशसममंशशेषं} \SA{कलासमं} \SA{वा} \SA{कदा} \SA{कलाशेषम्} \SA{।}\\
\SA{दिवसकरस्येष्टदिने} \SA{कुर्वन्नावत्सराद्गणकः} \mbox{\SA{॥}~\SA{५७}~\SA{॥}} (\SA{५८})}{When does the Sun's degree remainder equal its degrees, or its minute remainder equal its minutes, on a chosen day? Whoever solves this within a year is a mathematician.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{कदा} (\emph{When})}{Restored from the 1497 MS (and 1966 edition kalā kadā śeṣam), matching 18.56; the 1902 print (1902 print (Chicago copy) p. 168, read from the page image) omitted kadā (leaving 27+27 morae instead of 30+27 āryā).}
\NoteItem{Sea}{TERM}{\SA{दिवसकरस्येष्टदिने} (\emph{on a chosen day})}{iṣṭadine (in sandhi divasakarasyeṣṭadine), a chosen day of the week (like Wednesday in 18.56).}
\NotesEnd
\VerseBi{18.58}{\SA{अवमावशेषमवमैरधिमासकशेषमधिकमासैर्वा} \SA{।}\\
\SA{इष्टयुतोनं} \SA{तुल्यं} \SA{कुर्वन्नावत्सराद्गणकः} \mbox{\SA{॥}~\SA{५८}~\SA{॥}} (\SA{५९})}{Find when the remainder of omitted lunar days, plus or minus a chosen number, equals the omitted lunar days, or when the remainder of intercalary months, plus or minus a chosen number, equals the intercalary months. Whoever solves this within a year is a mathematician.}
\VerseBi{18.59}{\SA{निश्छेदभागहारो} \SA{भानोः} \SA{सप्ततिगुणोऽंशशेषोनः} \SA{।}\\
\SA{शुध्यत्ययुतविभक्तः} \SA{कुर्वन्नावत्सराद्गणकः} \mbox{\SA{॥}~\SA{५९}~\SA{॥}} (\SA{६०})}{Find when the Sun's reduced divisor, multiplied by 70 and decreased by the degree remainder, divides evenly by 10,000. Whoever solves this within a year is a mathematician.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{निश्छेदभागहारः} (\emph{reduced divisor})}{Literally ``divisor without common factor or denominator'' (niśchedabhāgahāra); Dvivedin (1902 print p. 333, read from the page image) glosses it as dṛḍhakudināni, the Sun's reduced divisor for degrees (1,\allowbreak 577,\allowbreak 916,\allowbreak 450,\allowbreak 000 / 4,050,000 = 389,609), fixing the degree remainder modulo 10,000 as 2,630.}
\NotesEnd
\VerseBi{18.60}{\SA{भावितकरूपगुणना} \SA{साव्यक्तवधेष्टभाजितेष्टाप्त्योः} \SA{।}\\
\SA{अल्पेऽधिकोऽधिकेऽल्पः} \SA{क्षेप्यो} \SA{भावितहृतौ} \SA{व्यस्तम्} \mbox{\SA{॥}~\SA{६०}~\SA{॥}} (\SA{६१})}{Multiply the coefficient of the product of unknowns by the absolute number, add the product of the coefficients of the unknowns, and divide by a chosen number. To the smaller of the chosen divisor and the quotient, add the larger of the unknowns' coefficients, and to the larger, add the smaller of them. Divide both by the coefficient of the product of unknowns to get the two unknowns in reverse order.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{भावितकरूपगुणना} \SA{साव्यक्तवधेष्टभाजितेष्टाप्त्योः} \SA{।} \SA{अल्पेऽधिकोऽधिकेऽल्पः} \SA{क्षेप्यो} \SA{भावितहृतौ} \SA{व्यस्तम्} (\emph{Multiply the coefficient of the product of unknowns by the absolute number, add the product of the coefficients of the unknowns, and divide by a chosen number. To the smaller of the chosen divisor and the quotient, add the larger of the unknowns' coefficients, and to the larger, add the smaller of them. Divide both by the coefficient of the product of unknowns to get the two unknowns in reverse order.})}{Solves a x y = b x + c y + d via (a x - c)(a y - b) = a d + b c = i q, so x = (i + c)/a and y = (q + b)/a (or with i and q swapped); each unknown gets the other unknown's coefficient (vyastam, in reverse order), and if b, c stand on the same side as a x y their signs reverse when added.}
\NotesEnd
\VerseBi{18.61}{\SA{भानो} \SA{राश्यंशवधात्} \SA{त्रिचतुर्गुणितान्} \SA{विशोध्य} \SA{राश्यंशान्} \SA{।}\\
\SA{नवतिं} \SA{दृष्ट्वा} \SA{सूर्यं} \SA{कुर्वन्नावत्सराद्गणकः} \mbox{\SA{॥}~\SA{६१}~\SA{॥}} (\SA{६२})}{Subtract 3 times the Sun's signs and 4 times its degrees from the product of its signs and degrees, and see 90. Whoever computes the Sun within a year is a mathematician.}
\VerseBi{18.62}{\SA{भावितके} \SA{यद्घातो} \SA{विनष्टवर्णेन} \SA{तत्प्रमाणानि} \SA{।}\\
\SA{कृत्वेष्टानि} \SA{तदाहतवर्णैक्यं} \SA{भवति} \SA{रूपाणि} \mbox{\SA{॥}~\SA{६२}~\SA{॥}} (\SA{६६})}{In a product of unknowns, take the colors that are multiplied with the lost color and give them chosen values. The sum of the coefficients of those colors multiplied by their chosen values becomes absolute numbers.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{विनष्टवर्णेन} (\emph{with the lost color})}{Literally ``the lost/vanished color'' (vinaṣṭavarṇa), meaning the unknown color whose value is to be found; Dvivedin (1902 print p. 335, read from the page image) paraphrases it as ekavarṇam apahāya (``leaving out one color'') while assigning chosen values to the remaining colors.}
\NotesEnd
\VerseBi{18.63}{\SA{वर्णप्रमाणभावित}- \SA{घातो} \SA{भवतीष्टवर्णसङ्ख्यैवम्} \SA{।}\\
\SA{सिध्यति} \SA{विनाऽपि} \SA{भावित}- \SA{समकरणात्} \SA{किं} \SA{कृतं} \SA{तदतः} \mbox{\SA{॥}~\SA{६३}~\SA{॥}} (\SA{६४})}{The product of a color's chosen value and the coefficient of the product of unknowns becomes the coefficient of the sought color. In this way the problem is solved even without solving a product-of-unknowns equation, so why was that made?}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{इष्टवर्ण} (\emph{the sought color})}{iṣṭavarṇa, here the desired color being solved for (the ``lost color'' of 18.62), in contrast to the colors assigned chosen values.}
\NoteItem{Ink}{MATH}{\SA{सिध्यति} \SA{विनाऽपि} \SA{भावितसमकरणात्} \SA{किं} \SA{कृतं} \SA{तदतः} (\emph{In this way the problem is solved even without solving a product-of-unknowns equation, so why was that made?})}{Assigning arbitrary values x = k reduces a x y + b x + c y = d to the linear equation (a k + c) y + b k = d, giving rational solutions directly without factoring a d + b c as in 18.60 (though 18.60 remains useful for finding integer solutions).}
\NotesEnd
\VerseBi{18.64}{\SA{मूलं} \SA{द्विधेष्टवर्गाद्गुण}\allowbreak{}\SA{कगुणादिष्टयु}\allowbreak{}\SA{तविहीनाच्च} \SA{।}\\
\SA{आद्यवधो} \SA{गुणकगुणः} \SA{सहान्त्यघातेन} \SA{कृतमन्त्यम्} \mbox{\SA{॥}~\SA{६४}~\SA{॥}} (\SA{६५})}{Twice over, multiply the square of a chosen number by the multiplier, add or subtract a chosen number, and take the square root. Multiply the product of the lesser roots by the multiplier and add the product of the greater roots. That makes the greater root.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{आद्य}, \SA{अन्त्य} (\emph{lesser roots, greater roots})}{Literally ``first'' (ādya) and ``last'' (antya), Brahmagupta's terms for the lesser root x and greater root y in square-nature (vargaprakṛti, N x\textasciicircum{}2 + k = y\textasciicircum{}2).}
\NoteItem{Ink}{MATH}{\SA{मूलं} \SA{द्विधेष्टवर्गाद्गुण}\allowbreak{}\SA{कगुणादिष्टयु}\allowbreak{}\SA{तविहीनाच्च} \SA{।} \SA{आद्यवधो} \SA{गुणकगुणः} \SA{सहान्त्यघातेन} \SA{कृतमन्त्यम्} (\emph{Twice over, multiply the square of a chosen number by the multiplier, add or subtract a chosen number, and take the square root. Multiply the product of the lesser roots by the multiplier and add the product of the greater roots. That makes the greater root.})}{Given two triples (x\_1, y\_1, k\_1) and (x\_2, y\_2, k\_2) (or one triple set down twice) satisfying N x\textasciicircum{}2 + k = y\textasciicircum{}2, the composed greater root is Y = N x\_1 x\_2 + y\_1 y\_2; together with 18.65 (X = x\_1 y\_2 + x\_2 y\_1, K = k\_1 k\_2), this satisfies N X\textasciicircum{}2 + K = Y\textasciicircum{}2.}
\NotesEnd
\VerseBi{18.65}{\SA{वज्रवधैक्यं} \SA{प्रथमं} \SA{प्रक्षेपः} \SA{क्षेप्यशोध्यतुल्यवधः} \SA{।}\\
\SA{प्रक्षेपशोधकहृते} \SA{मूले} \SA{प्रक्षेपके} \SA{रूपे} \mbox{\SA{॥}~\SA{६५}~\SA{॥}} (\SA{६६})}{The sum of the thunderbolt products is the lesser root, and the additive equals the product of the additives and subtractives. Divide the two roots by the additive or subtractive. Those are the two roots when the additive is 1.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{वज्रवधैक्यं} (\emph{The sum of the thunderbolt products})}{vajravadha, literally ``thunderbolt product'', meaning cross-multiplication (x\_1 y\_2 + x\_2 y\_1).}
\NoteItem{Sea}{TERM}{\SA{प्रथमं} (\emph{the lesser root})}{Literally ``the first'' (prathama), synonymous with ādya.}
\NoteItem{Sea}{TERM}{\SA{क्षेप्यशोध्यतुल्यवधः} (\emph{equals the product of the additives and subtractives})}{Restored from the 1497 MS and 1966 edition, covering both positive additives and negative subtractives; the 1902 print (p. 337, read from the page image) shortened this to kṣepavadhatulyaḥ (leaving 27+27 morae instead of 30+27 āryā and omitting subtractives).}
\NoteItem{Ink}{MATH}{\SA{प्रक्षेपशोधकहृते} \SA{मूले} \SA{प्रक्षेपके} \SA{रूपे} (\emph{Divide the two roots by the additive or subtractive. Those are the two roots when the additive is 1.})}{Composing one triple (x, y, \(\pm\)k) with itself gives N(2xy)\textasciicircum{}2 + k\textasciicircum{}2 = (N x\textasciicircum{}2 + y\textasciicircum{}2)\textasciicircum{}2; dividing both roots by k yields N(2xy/k)\textasciicircum{}2 + 1 = ((N x\textasciicircum{}2 + y\textasciicircum{}2)/k)\textasciicircum{}2, which is rational in general and integral whenever k divides both (notably for k = \(\pm\)1, \(\pm\)2).}
\NotesEnd
\VerseBi{18.66}{\SA{रूपप्रक्षेपपदे} \SA{पृथगिष्टक्षेप्यशोध्यमूलाभ्याम्} \SA{।}\\
\SA{कृत्वाऽऽन्त्याद्यपदे} \SA{ये} \SA{प्रक्षेपे} \SA{शोधने} \SA{वेष्टे} \mbox{\SA{॥}~\SA{६६}~\SA{॥}} (\SA{६८})}{Combine the two roots for an additive of 1 separately with the two roots for a chosen additive or subtractive. The greater and lesser roots this makes are the roots for that chosen additive or subtractive.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{रूपप्रक्षेपपदे} \SA{पृथगिष्टक्षेप्यशोध्यमूलाभ्याम्} \SA{।} \SA{कृत्वाऽऽन्त्याद्यपदे} \SA{ये} \SA{प्रक्षेपे} \SA{शोधने} \SA{वेष्टे} (\emph{Combine the two roots for an additive of 1 separately with the two roots for a chosen additive or subtractive. The greater and lesser roots this makes are the roots for that chosen additive or subtractive.})}{Composing (x\_0, y\_0, 1) with (x\_1, y\_1, \(\pm\)k) by 18.64 and 18.65 gives new solutions for the same additive or subtractive 1 * (\(\pm\)k) = \(\pm\)k, generating infinitely many solutions.}
\NotesEnd
\VerseBi{18.67}{\SA{चतुरधिकेऽन्त्यपदकृति}- \SA{स्त्र्यूनादलिताऽन्त्यप}\allowbreak{}\SA{दगुणाऽन्त्यपदम्} \SA{।}\\
\SA{अन्त्यपदकृतिर्व्येका} \SA{द्विहृताऽऽद्यपदाहताऽऽद्यपदम्} \mbox{\SA{॥}~\SA{६७}~\SA{॥}} (\SA{६९})}{When the additive is 4, subtract 3 from the square of the greater root, halve it, and multiply by the greater root. That becomes the greater root. Subtract 1 from the square of the greater root, halve it, and multiply by the lesser root. That becomes the lesser root.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{चतुरधिकेऽन्त्यप}\allowbreak{}\SA{दकृतिस्त्र्यूनाद}\allowbreak{}\SA{लिताऽन्त्यपदगु}\allowbreak{}\SA{णाऽन्त्यपदम्} \SA{।} \SA{अन्त्यपदकृतिर्व्येका} \SA{द्विहृताऽऽद्यपदाहताऽऽद्यपदम्} (\emph{When the additive is 4, subtract 3 from the square of the greater root, halve it, and multiply by the greater root. That becomes the greater root. Subtract 1 from the square of the greater root, halve it, and multiply by the lesser root. That becomes the lesser root.})}{From N x\textasciicircum{}2 + 4 = y\textasciicircum{}2, gives Y = y(y\textasciicircum{}2 - 3)/2 and X = x(y\textasciicircum{}2 - 1)/2 satisfying N X\textasciicircum{}2 + 1 = Y\textasciicircum{}2 (for an additive of 1, understood from 18.65 and 18.66); both are integers whenever y is odd.}
\NotesEnd
\VerseBi{18.68}{\SA{चतुरूनेऽन्त्यपदकृती} \SA{त्र्येकयुते} \SA{वधदलं} \SA{पृथग्व्येकम्} \SA{।}\\
\SA{व्येकाद्याहतमन्त्यं} \SA{पदवधगुणमन्यदाद्यपदम्} \mbox{\SA{॥}~\SA{६८}~\SA{॥}} (\SA{७१})}{When the subtractive is 4, set down the square of the greater root twice, add 3 to one and 1 to the other, take half their product, and set it down separately with 1 subtracted. Multiply that diminished half-product by the first sum minus 1. That becomes the greater root. Multiply the other half-product by the product of the two roots. That becomes the lesser root.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{पदवधगुणमन्यदाद्यपदम्} (\emph{Multiply the other half-product by the product of the two roots. That becomes the lesser root.})}{Restored from the 1497 MS and 1966 edition (with hadam for padam); the 1902 print (p. 338 and 1902 print (Chicago copy) p. 171, read from the page image) misprinted this as -guṇam ādyam āntyapadam (repeating ``greater root'', which Dvivedin p. 339 strained to gloss as lesser root). For N x\textasciicircum{}2 - 4 = y\textasciicircum{}2 and M = (y\textasciicircum{}2 + 3)(y\textasciicircum{}2 + 1)/2, the greater root is Y = (y\textasciicircum{}2 + 2)(M - 1) and the lesser root is X = (x y) M, satisfying N X\textasciicircum{}2 + 1 = Y\textasciicircum{}2 (integral for all integers x and y, whether y is odd or even).}
\NotesEnd
\VerseBi{18.69}{\SA{वर्गे} \SA{गुणके} \SA{क्षेपः} \SA{केनचिदुद्धृतयुतोनितो} \SA{दलितः} \SA{।}\\
\SA{प्रथमोऽन्त्यमूलमन्यो} \SA{गुणकारपदोद्धृतः} \SA{प्रथमः} \mbox{\SA{॥}~\SA{६९}~\SA{॥}} (\SA{७३})}{When the multiplier is a square, divide the additive by any chosen number, add and subtract that chosen number, and halve each result. The first is the greater root. The other, divided by the square root of the multiplier, is the lesser root.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{प्रथमः} (\emph{lesser root})}{Literally ``the first [root]'' (Brahmagupta's synonym for ādya/kaniṣṭha, paired with antyamūla ``the last/greater root'').}
\NoteItem{Ink}{MATH}{\SA{वर्गे} \SA{गुणके} (\emph{When the multiplier is a square})}{If N = a\textasciicircum{}2, choosing any nonzero d gives y = (k/d + d)/2 and x = (k/d - d)/(2a), which satisfy a\textasciicircum{}2 x\textasciicircum{}2 + k = y\textasciicircum{}2; integer roots require d and k/d to have the same parity and 2a to divide k/d - d.}
\NotesEnd
\VerseBi{18.70}{\SA{गुणके} \SA{वर्गच्छिन्ने} \SA{छेदपदेनोद्धृतं} \SA{पदं} \SA{प्रथमम्} \SA{।}\\
\SA{वर्गच्छिन्ने} \SA{क्षेपे} \SA{तन्मूले} \SA{छेदपदगुणिते} \mbox{\SA{॥}~\SA{७०}~\SA{॥}} (\SA{७५})}{When you divide the multiplier by a square, divide the lesser root by the square root of the divisor. When you divide the additive by a square, multiply its two roots by the square root of the divisor.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{गुणके} \SA{वर्गच्छिन्ने} \SA{छेदपदेनोद्धृतं} \SA{पदं} \SA{प्रथमम्} (\emph{When you divide the multiplier by a square, divide the lesser root by the square root of the divisor})}{This is Brahmagupta's authentic verse, preserved in the 1497 MS (verse 71) and echoed in the 1966 edition (verse 70). Because the verse was lost in Sudhākara Dvivedin's manuscripts, the 1902 print (p. 340, read from the page image) substituted Dvivedin's own Sanskrit reconstruction back-translated from Colebrooke's 1817 English (just as it did at 18.98); Brahmagupta's genuine wording uses the clearer term chedapada (``square root of the divisor'') in both halves.}
\NoteItem{Ink}{MATH}{\SA{गुणके} \SA{वर्गच्छिन्ने} (\emph{When you divide the multiplier by a square})}{The roots adjusted here are those solved from the reduced equation: from (N/c\textasciicircum{}2)X\textasciicircum{}2 + k = Y\textasciicircum{}2 you get x = X/c, y = Y for Nx\textasciicircum{}2 + k = y\textasciicircum{}2; from NX\textasciicircum{}2 + k/c\textasciicircum{}2 = Y\textasciicircum{}2 you get x = cX, y = cY.}
\NotesEnd
\VerseBi{18.71}{\SA{गुणकयुतिरष्टगुणिता} \SA{गुणकान्तरवर्गभाजिता} \SA{राशिः} \SA{।}\\
\SA{गुणकौ} \SA{त्रिगुणौ} \SA{व्यस्ताधिकौ} \SA{हृतावन्तरेण} \SA{पदे} \mbox{\SA{॥}~\SA{७१}~\SA{॥}} (\SA{७८})}{Multiply the sum of the two multipliers by 8 and divide by the square of their difference. That is the quantity. Multiply each multiplier by 3, add the other multiplier to it, and divide by the difference of the multipliers. Those are the two square roots.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{गुणकयुतिरष्टगुणिता} (\emph{Multiply the sum of the two multipliers by 8})}{Unstated problem condition (shown in 18.81): this gives x = 8(a + b)/(a - b)\textasciicircum{}2 with additive 1 and a != b, making ax + 1 = ((3a + b)/(a - b))\textasciicircum{}2 and bx + 1 = ((3b + a)/(a - b))\textasciicircum{}2.}
\NotesEnd
\VerseBi{18.72}{\SA{वर्गोऽन्यकृतियुतो}\allowbreak{}\SA{नस्तत्संयोगोऽन्त}\allowbreak{}\SA{रार्धकृतिभक्तः} \SA{।}\\
\SA{तद्गुणितौ} \SA{युतिवियुतौ} \SA{वर्गौ} \SA{घाते} \SA{च} \SA{रूपयुते} \mbox{\SA{॥}~\SA{७२}~\SA{॥}} (\SA{८०})}{Take a square, and form its sum and its difference with another square. Divide the sum of those two results by the square of half their difference. Multiply both results by that quotient. Then their sum and their difference are two squares, and their product increased by 1 is a square too.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{तत्संयोगोऽन्तरार्धकृतिभक्तः} (\emph{Divide the sum of those two results by the square of half their difference})}{The 1902 print (p. 341, read from the page image) and 1497 MS ran the words together as tatsaṃyogāntarārdhakṛtibhaktaḥ (1966 corruptly tatsaṃyoṃtarārdha-), glossed by Dvivedī as tatsaṃyogo 'ntarārdhakṛtibhaktaḥ: with p = a\textasciicircum{}2 + b\textasciicircum{}2 and q = a\textasciicircum{}2 - b\textasciicircum{}2, T = (p + q)/((p - q)/2)\textasciicircum{}2 = 2a\textasciicircum{}2/b\textasciicircum{}4, and X = Tp, Y = Tq satisfy X + Y = (2a\textasciicircum{}2/b\textasciicircum{}2)\textasciicircum{}2, X - Y = (2a/b)\textasciicircum{}2, and XY + 1 = ((2a\textasciicircum{}4 - b\textasciicircum{}4)/b\textasciicircum{}4)\textasciicircum{}2.}
\NoteItem{Ink}{MATH}{\SA{वर्गोऽन्यकृतियुतो}\allowbreak{}\SA{नस्तत्संयोगोऽन्त}\allowbreak{}\SA{रार्धकृतिभक्तः} (\emph{Take a square, and form its sum and its difference with another square})}{Requires the two chosen squares a\textasciicircum{}2 and b\textasciicircum{}2 to be nonzero and unequal (for positive X and Y, a\textasciicircum{}2 > b\textasciicircum{}2 > 0); setting a = 2, b = 1 gives the smallest integer pair X = 40, Y = 24.}
\NotesEnd
\VerseBi{18.73}{\SA{यैरूनो} \SA{यैश्च} \SA{युतो} \SA{रूपैर्वर्गस्तदैक्यमिष्टहृतम्} \SA{।}\\
\SA{इष्टोनं} \SA{तद्दलकृतिरूनाऽभ्यधिका} \SA{भवति} \SA{राशिः} \mbox{\SA{॥}~\SA{७३}~\SA{॥}} (\SA{८४})}{Take the units by which a quantity becomes a square when decreased and when increased. Divide their sum by any chosen number, subtract that chosen number, halve the result, square it, and add the subtracted units. That is the quantity.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{भवति} (\emph{is})}{Read from the page image (1902, p. 342): the 1902 print shows a clear stray dot above bha (bhaṃvati), a 1902 print slip already corrected to bhavati in the restored text and matching the 1497 MS (1966 prints bhavanti).}
\NoteItem{Ink}{MATH}{\SA{इष्टहृतम्} (\emph{Divide their sum by any chosen number})}{Requires a nonzero chosen number d; for an integer quantity x, d and (a + b)/d must be integers of the same parity.}
\NotesEnd
\VerseBi{18.74}{\SA{याभ्यां} \SA{कृतिरधिकोनस्तदन्तरं} \SA{हृतयुतोनमिष्टेन} \SA{।}\\
\SA{तद्दलकृतिरधिकोनाऽधिकयोरधिकोनयो} \SA{राशिः} \mbox{\SA{॥}~\SA{७४}~\SA{॥}} (\SA{८२})}{When a quantity becomes a square when increased by each of two numbers, or when decreased by each of two numbers, divide the difference of those two numbers by any chosen number, and add that chosen number in the first case or subtract it in the second. Halve the result and square it. Subtract the greater of the two numbers when both are added, or add the greater when both are subtracted. That is the quantity.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{हृतयुतोनमिष्टेन} (\emph{divide the difference of those two numbers by any chosen number, and add that chosen number in the first case or subtract it in the second})}{Brahmagupta pairs the two cases in order (both added with +d and subtracting the greater; both subtracted with -d and adding the greater); using the opposite sign with the smaller number yields the same quantity x.}
\NotesEnd
\VerseBi{18.75}{\SA{राशिकलाशेषकृतिं} \SA{द्विनवतिगुणितां} \SA{त्र्यशीतिगुणितां} \SA{वा} \SA{।}\\
\SA{सैकां} \SA{ज्ञदिने} \SA{वर्गं} \SA{कुर्वन्नावत्सराद्गणकः} \mbox{\SA{॥}~\SA{७५}~\SA{॥}} (\SA{६७})}{A man who within a year makes the square of the remainder of signs or of minutes on a Wednesday, multiplied by 92 or by 83 and increased by 1, into a square is a mathematician.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ज्ञदिने} (\emph{on a Wednesday})}{Literally ``on Mercury's day'' (jña = Mercury).}
\NoteItem{Ink}{MATH}{\SA{द्विनवतिगुणितां} \SA{त्र्यशीतिगुणितां} \SA{वा} (\emph{multiplied by 92 or by 83})}{The smallest positive integer solutions are x = 120, y = 1,151 for 92x\textasciicircum{}2 + 1 = y\textasciicircum{}2, and x = 9, y = 82 for 83x\textasciicircum{}2 + 1 = y\textasciicircum{}2; you then find the corresponding Wednesday ahargaṇa by the grinder.}
\NotesEnd
\VerseBi{18.76}{\SA{सूर्यविलिप्ताशेषं} \SA{पञ्चभिरूनाहतं} \SA{तथा} \SA{दशभिः} \SA{।}\\
\SA{वर्गे} \SA{बृहस्पतिदिने} \SA{कुर्वन्नावत्सराद्गणकः} \mbox{\SA{॥}~\SA{७६}~\SA{॥}} (\SA{८६})}{A man who within a year makes the remainder of seconds of the Sun on a Thursday, when decreased by 5 and multiplied by 5, and also when decreased by 10 and multiplied by 10, into two squares is a mathematician.}
\NotesBegin
\NoteItem{Ochre}{SLIP}{\SA{वर्गे} (\emph{two squares})}{Read from the page image (1902, p. 345): 1902 clearly prints varge (and clearly bṛhaspatidine), a print or MS slip for masculine dual vargau (``two squares'') or accusative singular vargam; the entire verse is absent from both the 1497 MS and 1966.}
\NoteItem{Sea}{TERM}{\SA{बृहस्पतिदिने} (\emph{on a Thursday})}{Literally ``on Jupiter's day'' (Bṛhaspati = Jupiter).}
\NoteItem{Ink}{MATH}{\SA{पञ्चभिरूनाहतं} \SA{तथा} \SA{दशभिः} (\emph{when decreased by 5 and multiplied by 5, and also when decreased by 10 and multiplied by 10})}{Read simultaneously, this requires 5(x - 5) = u\textasciicircum{}2 and 10(x - 10) = v\textasciicircum{}2, reducing via x = 5a\textasciicircum{}2 + 5 to the square-nature equation 2a\textasciicircum{}2 - 2 = b\textasciicircum{}2, with integer solutions x = 10, 50, 1,450, and so on; read from the page image (1902, p. 345), Dvivedī instead treats them as two separate problems (5(x - 5) = u\textasciicircum{}2 giving x = 10, and 10(x - 10) = v\textasciicircum{}2 giving x = 20).}
\NotesEnd
\VerseBi{18.77}{\SA{भगणादिशेषवर्गं} \SA{त्रिभिर्गुणं} \SA{संयुतं} \SA{शतैर्नवभिः} \SA{।}\\
\SA{कृतिमष्टशतोनं} \SA{वा} \SA{कुर्वन्नावत्सराद्गणकः} \mbox{\SA{॥}~\SA{७७}~\SA{॥}} (\SA{७०})}{A man who within a year makes the square of a remainder of revolutions and so on, multiplied by 3 and either increased by 900 or decreased by 800, into a square is a mathematician.}
\VerseBi{18.78}{\SA{भगणादिशेषवर्गं} \SA{चतुर्गुणं} \SA{पञ्चषष्टिसंयुक्तम्} \SA{।}\\
\SA{षष्ट्यूनं} \SA{वा} \SA{वर्गं} \SA{कुर्वन्नावत्सराद्गणकः} \mbox{\SA{॥}~\SA{७८}~\SA{॥}} (\SA{७४})}{A man who within a year makes the square of a remainder of revolutions and so on, multiplied by 4 and either increased by 65 or decreased by 60, into a square is a mathematician.}
\VerseBi{18.79}{\SA{इष्टभगणादिशेषं} \SA{द्विनवत्यूनं} \SA{त्र्यशीतिसंगुणितम्} \SA{।}\\
\SA{रूपेण} \SA{युतं} \SA{वर्गं} \SA{कुर्वन्नावत्सराद्गणकः} \mbox{\SA{॥}~\SA{७९}~\SA{॥}} (\SA{८७})}{A man who within a year makes a chosen remainder of revolutions and so on, decreased by 92, multiplied by 83, and increased by 1, into a square is a mathematician.}
\VerseBi{18.80}{\SA{अधिमासशेषवर्गं} \SA{त्रयोदशगुणं} \SA{त्रिभिः} \SA{शतैर्युक्तम्} \SA{।}\\
\SA{त्रिघनोनं} \SA{वा} \SA{वर्गं} \SA{कुर्वन्नावत्सराद्गणकः} \mbox{\SA{॥}~\SA{८०}~\SA{॥}} (\SA{७२})}{A man who within a year makes the square of the remainder of intercalary months, multiplied by 13 and either increased by 300 or decreased by the cube of 3, into a square is a mathematician.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{त्रिघनोनं} (\emph{decreased by the cube of 3})}{Literally ``less 3-cubed'' (trighana = 27).}
\NotesEnd
\VerseBi{18.81}{\SA{इन्दुविलिप्ताशेषं} \SA{सप्तदशगुणं} \SA{त्रयोदशगुणं} \SA{च} \SA{।}\\
\SA{पृथगेकयुतं} \SA{वर्गं} \SA{कुर्वन्नावत्सराद्गणकः} \mbox{\SA{॥}~\SA{८१}~\SA{॥}} (\SA{७९})}{A man who within a year makes the remainder of seconds of the Moon, multiplied by 17 and multiplied by 13, each separately increased by 1, into a square is a mathematician.}
\VerseBi{18.82}{\SA{अवमावशेषवर्गं} \SA{द्वादशगुणितं} \SA{शतेन} \SA{संयुक्तम्} \SA{।}\\
\SA{त्रिभिरूनं} \SA{वा} \SA{वर्गं} \SA{कुर्वन्नावत्सराद्गणकः} \mbox{\SA{॥}~\SA{८२}~\SA{॥}} (\SA{७६})}{A man who within a year makes the square of the remainder of omitted lunar days, multiplied by 12 and either increased by 100 or decreased by 3, into a square is a mathematician.}
\VerseBi{18.83}{\SA{ज्ञदिनेऽर्ककलाशेषं} \SA{गुरुदिनविकलावशेषयुक्तोनम्} \SA{।}\\
\SA{वर्गं} \SA{वधं} \SA{च} \SA{सैकं} \SA{कुर्वन्नावत्सराद्गणकः} \mbox{\SA{॥}~\SA{८३}~\SA{॥}} (\SA{८१})}{A man who within a year makes the remainder of minutes of the Sun on a Wednesday, increased and decreased by the remainder of seconds on a Thursday, into squares, and their product increased by 1 into a square as well, is a mathematician.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ज्ञदिने} ... \SA{गुरुदिन} (\emph{on a Wednesday ... on a Thursday})}{Literally ``on Mercury's day'' (jña = Mercury) and ``Jupiter's day'' (guru = Jupiter).}
\NotesEnd
\VerseBi{18.84}{\SA{विकलाशेषं} \SA{सहितं} \SA{त्रिनवत्या} \SA{सप्तषष्टिहीनं} \SA{च} \SA{।}\\
\SA{भानोर्ज्ञदिने} \SA{वर्गं} \SA{कुर्वन्नावत्सराद्गणकः} \mbox{\SA{॥}~\SA{८४}~\SA{॥}} (\SA{८५})}{A man who within a year makes the remainder of seconds of the Sun on a Wednesday into a square both when increased by 93 and when decreased by 67 is a mathematician.}
\VerseBi{18.85}{\SA{ज्ञदिनेऽर्ककलाशेषं} \SA{द्वादशभिः} \SA{संयुतं} \SA{त्रिषष्ट्या} \SA{च} \SA{।}\\
\SA{षष्ट्याऽष्टाभिश्चोनं} \SA{कुर्वन्नावत्सराद्गणकः} \mbox{\SA{॥}~\SA{८५}~\SA{॥}} (\SA{८३})}{A man who within a year makes the remainder of minutes of the Sun on a Wednesday into a square when increased by 12 and when increased by 63, or when decreased by 60 and when decreased by 8, is a mathematician.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{षष्ट्याऽष्टाभिश्चोनं} (\emph{or when decreased by 60 and when decreased by 8})}{The word vargam (``a square'') is understood from context, and the two pairs are separate problems (matching 18.74: x = 37 or 613 for +12 and +63, and x = 204 for -60 and -8), as no x satisfies all four simultaneously.}
\NotesEnd
\VerseBi{18.86}{\SA{इन्दुविलिप्ताशेषा}\allowbreak{}\SA{द्रविलिप्ताशेष}\allowbreak{}\SA{मंशशेषं} \SA{वा} \SA{।}\\
\SA{अथवा} \SA{मध्यममिष्टं} \SA{कुर्वन्नावत्सराद्गणकः} \mbox{\SA{॥}~\SA{८६}~\SA{॥}} (\SA{८८})}{A man who within a year finds, from the remainder of seconds of the Moon, the remainder of minutes or the remainder of degrees of the Sun, or any chosen mean planet, is a mathematician.}
\VerseBi{18.87}{\SA{जीवविलिप्ताशेषात्} \SA{कुजमिन्दुं} \SA{भौमलिप्तिकाशेषात्} \SA{।}\\
\SA{रविमिन्दुभागशेषात्} \SA{कुर्वन्नावत्सराद्गणकः} \mbox{\SA{॥}~\SA{८७}~\SA{॥}} (\SA{८९})}{A man who within a year finds Mars from the remainder of seconds of Jupiter, the Moon from the remainder of minutes of Mars, and the Sun from the remainder of degrees of the Moon is a mathematician.}
\VerseBi{18.88}{\SA{इष्टग्रहेष्टशेषाद्द्युगणो} \SA{गतनिरपवर्त्तसङ्गुणितैः} \SA{।}\\
\SA{छेददिनैरधिकोऽस्मादन्यग्रहशेषमिष्टो} \SA{वा} \mbox{\SA{॥}~\SA{८८}~\SA{॥}} (\SA{९०})}{From a chosen remainder of a chosen planet, find the number of days elapsed, and increase it by the divisor-days multiplied by the number of elapsed reduced cycles. From this, find the remainder of another planet, or a chosen planet.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{गतनिरपवर्त्तसङ्गुणितैः} \SA{छेददिनैः} (\emph{by the divisor-days multiplied by the number of elapsed reduced cycles})}{chedadina (``divisor-days'') is the reduced civil-day modulus d = D/gcd(B, D); gatanirapavarta (``elapsed ones free of common factor'') is the count of elapsed periods of length d.}
\NotesEnd
\VerseBi{18.89}{\SA{निश्छेदभागहारौ} \SA{ग्रहयोर्भगणादिशेषयोर्द्युगणात्} \SA{।}\\
\SA{यस्मात्} \SA{तन्निश्छेदेनोद्धृतयोर्लब्धसंगुणितौ} \mbox{\SA{॥}~\SA{८९}~\SA{॥}}}{Take the two reduced divisors for the remainders of revolutions and so on of two planets that arise from some number of days elapsed. Divide those two divisors by their exact common divisor, and with those quotients multiply}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{निश्छेदभागहारौ} ... \SA{तन्निश्छेदेन} (\emph{the two reduced divisors ... by their exact common divisor})}{niścheda means ``without fraction / leaving no remainder'': niśchedabhāgahārau are the two reduced civil-day divisors d\_1, d\_2, and tanniścheda is their greatest common divisor g = gcd(d\_1, d\_2), so the crosswise product in 18.90 gives lcm(d\_1, d\_2).}
\NotesEnd
\VerseBi{18.90}{\SA{निश्छेदभागहारौ} \SA{विपरीतौ} \SA{तद्युतात्} \SA{पुनस्तस्मात्} \SA{।}\\
\SA{शेषे} \SA{द्युगणादेवं} \SA{त्र्यादीनां} \SA{प्राग्वदिष्टदिने} \mbox{\SA{॥}~\SA{९०}~\SA{॥}} (\SA{९१})}{the two reduced divisors crosswise. Add that product to the same number of days elapsed, and both remainders arise again from it. Do the same for three or more planets, and as before for a chosen weekday.}
\VerseBi{18.91}{\SA{द्युगणमवमावशेषाद्रविचन्द्रौ} \SA{मध्यमौ} \SA{स्फुटावथ} \SA{वा} \SA{।}\\
\SA{एवं} \SA{तिथिं} \SA{ग्रहं} \SA{वा} \SA{कुर्वन्नावत्सराद्गणकः} \mbox{\SA{॥}~\SA{९१}~\SA{॥}} (\SA{९२})}{A man who within a year finds, from the remainder of omitted lunar days, the number of days elapsed, the mean or true Sun and Moon, and in the same way a lunar day or a planet, is a mathematician.}
\VerseBi{18.92}{\SA{एकदिनावमशेषं} \SA{यद्गुणमेकरविचन्द्रभगणोनम्} \SA{।}\\
\SA{शुध्यति} \SA{भूदिनभक्तं} \SA{व्येकं} \SA{चान्द्रैस्तदुक्तिरियम्} \mbox{\SA{॥}~\SA{९२}~\SA{॥}} (\SA{९३})}{Here is the statement of the numbers by which you multiply the one-day remainder of omitted lunar days so that, decreased by 1, by the revolutions of the Sun, or by the revolutions of the Moon, it divides evenly by the civil days, and decreased by 1, it divides evenly by the lunar days.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{भूदिनभक्तं} (\emph{divides evenly by the civil days})}{Literally ``divided by Earth-days'' (bhūdina = civil days in a kalpa, 1,\allowbreak 577,\allowbreak 916,\allowbreak 450,\allowbreak 000).}
\NoteItem{Ink}{MATH}{\SA{एकरविचन्द्रभगणोनम्} (\emph{decreased by 1, by the revolutions of the Sun, or by the revolutions of the Moon})}{In Brahmagupta's kalpa, gcd(avama, bhūdina) = 450,000 divides the Sun's revolutions (4,320,000,000 = 450,000 * 9,600) but does not divide the Moon's revolutions (57,753,300,000 = 450,000 * 128,340 + 300,000), so no integer multiplier solves the congruence for Moon revolutions directly; in 18.93-18.95 he gives multipliers only for elapsed days, Sun revolutions, and lunar days.}
\NotesEnd
\VerseBi{18.93}{\SA{इषुशरकृताष्टदिग्भिः} \SA{१०८४५५} \SA{सङ्गुणितादवमशेषकाद्भक्तात्} \SA{।}\\
\SA{रूपाष्टवेदरसशू}- \SA{न्यशरगुणै}-\SA{३५०६४८१} \SA{र्दिनगणः} \SA{शेषम्} \mbox{\SA{॥}~\SA{९३}~\SA{॥}} (\SA{९४})}{Multiply the remainder of omitted lunar days by 108,455 and divide by 3,506,481. The remainder is the number of days elapsed.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{इषुशरकृताष्टदिग्भिः} ... \SA{रूपाष्टवेदरसशून्यशरगुणैः} (\emph{108,455 ... 3,506,481})}{Bhūtasaṃkhyā pictures read right to left: arrows (5), arrows (5), Kṛta (4), 8, directions (10) = 108,455; unit (1), 8, Vedas (4), tastes (6), zero (0), arrows (5), strands (3) = 3,506,481.}
\NoteItem{Ink}{MATH}{\SA{अवमशेषकात्} (\emph{the remainder of omitted lunar days})}{The omitted-lunar-day remainder must already be reduced by gcd(avama, bhūdina) = 450,000, leaving avama = 55,739 and civil days = 3,506,481, with 55,739 * 108,455 = 1 (mod 3,506,481).}
\NotesEnd
\VerseBi{18.94}{\SA{जिनरसगोऽब्धिरद}---\SA{३२४९६२४} \SA{गुणात्} \SA{शशिवसुकृतरसखभूतराम} \SA{३५०६४८१} \SA{हृतात्} \SA{।}\\
\SA{इष्टावमशेषाद्यत्} \SA{शेषं} \SA{रविभगणशेषं} \SA{तत्} \mbox{\SA{॥}~\SA{९४}~\SA{॥}} (\SA{९५})}{Multiply any chosen remainder of omitted lunar days by 3,249,624 and divide by 3,506,481. The remainder is the remainder of revolutions of the Sun.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{जिनरसगोऽब्धिरद} ... \SA{शशिवसुकृतरसखभूतराम} (\emph{3,249,624 ... 3,506,481})}{Bhūtasaṃkhyā pictures read right to left: Jinas (24), tastes (6), senses/rays (9), oceans (4), teeth (32) = 3,249,624; Moon (1), Vasus (8), Kṛta (4), tastes (6), sky (0), elements (5), Rāmas (3) = 3,506,481.}
\NotesEnd
\VerseBi{18.95}{\SA{गोऽगेन्दुखेश}-\SA{११०१७९} \SA{गुणिताद्}- \SA{भक्तान्नखपक्षयमरसेषुगुणैः} \SA{३५६२२२०} \SA{।}\\
\SA{शेषमवमावशेषात्} \SA{तिथयोऽवमशेषकाद्विकलम्} \mbox{\SA{॥}~\SA{९५}~\SA{॥}} (\SA{९६})}{Multiply the remainder of omitted lunar days by 110,179 and divide by 3,562,220. The remainder gives the lunar days, and the fractional part comes from the omitted-lunar-day remainder.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{गोऽगेन्दुखेश} ... \SA{नखपक्षयमरसेषुगुणैः} (\emph{110,179 ... 3,562,220})}{Bhūtasaṃkhyā pictures read right to left: senses/rays (9), mountains (7), Moon (1), sky (0), Rudra/Īśa (11) = 110,179; nails (20), wings/half-months (2), twins (2), tastes (6), arrows (5), strands (3) = 3,562,220.}
\NoteItem{Sea}{TERM}{\SA{विकलम्} (\emph{the fractional part})}{Literally ``incomplete/fractional part'': exact elapsed lunar days at sunrise equal T + r/3,506,481, where whole lunar days T come from (110,179 r) mod 3,562,220 and the fractional part comes directly from the reduced omitted-lunar-day remainder r.}
\NotesEnd
\VerseBi{18.96}{\SA{भागकलाविकलैक्यं} \SA{दृष्ट्वा} \SA{विकलान्तरं} \SA{च} \SA{के} \SA{शेषे} \SA{।}\\
\SA{ऐक्यं} \SA{द्विधाऽन्तराधिकहीनं} \SA{द्विविभाजितं} \SA{शेषे} \mbox{\SA{॥}~\SA{९६}~\SA{॥}} (\SA{९७})}{When you see the sum of the fractional parts of degrees and minutes, and the difference of those fractional parts, what are the two remainders? Set the sum down in two places, increase one by the difference and decrease the other by the difference, and divide each by 2. Those are the two remainders.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{भागकलाविकलैक्यं} ... \SA{विकलान्तरं} (\emph{the sum of the fractional parts of degrees and minutes, and the difference of those fractional parts})}{Here vikala means ``fractional part'' (remainder, as in 18.95), not ``second of arc'' (vikalā); read from the page image (1902, p. 356), Dvivedī glosses bhāgavikala as ``degree-remainder'' and kalāvikala as ``minute-remainder'', matching the dual ke śeṣe (``what are the two remainders?'').}
\NotesEnd
\VerseBi{18.97}{\SA{तद्वर्गान्तरमाद्ये} \SA{तदन्तरं} \SA{चान्तरोद्धृतयुतोनम्} \SA{।}\\
\SA{वर्गान्तरं} \SA{विभक्तं} \SA{द्वाभ्यां} \SA{शेषे} \SA{ततो} \SA{द्युगणः} \mbox{\SA{॥}~\SA{९७}~\SA{॥}} (\SA{९८})}{In the earlier problem, when you have the difference of their squares and their difference, divide the difference of the squares by their difference, add and subtract their difference, and divide each by 2. Those are the two remainders, and from them you find the number of days elapsed.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{आद्ये} (\emph{In the earlier problem})}{Read from the page image (1902, p. 356): Dvivedī glosses locative singular ādye as ``in the earlier (just-mentioned) problem'' (18.96); both the 1497 MS and 1966 instead read ādyam (``first'').}
\NotesEnd
\VerseBi{18.98}{\SA{कृतिसंयोगाद्द्विगुणाच्छेषयुतिकृतिं} \SA{विशोध्य} \SA{मूलेन} \SA{।}\\
\SA{शेषयुतिर्युतहीना} \SA{द्विहृता} \SA{शेषे} \SA{पृथग्युक्त्या} \SA{॥}}{Subtract the square of the sum of the remainders from twice the sum of their squares, and take the square root. Add that root to the sum of the remainders and also subtract it from that sum, and divide each by 2. By this method you get the two remainders separately.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{कृतिसंयोगाद्द्विगुणात्} (\emph{twice the sum of their squares})}{Read from the page image (1902, p. 356): Dvivedī marks a lost verse and supplies his own Sanskrit reconstruction from Colebrooke in round brackets, numbered 98 (99); our text prints the genuine manuscript wording preserved in the 1497 MS (verse 98) and 1966 (verse 97), which has the same mathematical sense.}
\NotesEnd
\VerseBi{18.99}{\SA{शेषवधाद्द्विकृतिगुणात्} \SA{शेषान्तरवर्गसंयुतान्मूलम्} \SA{।}\\
\SA{शेषान्तरोनयुक्तं} \SA{दलितं} \SA{शेषे} \SA{पृथगभीष्टे} \mbox{\SA{॥}~\SA{९९}~\SA{॥}} (\SA{१००})}{Multiply the product of the remainders by the square of 2, add the square of the difference of the remainders, and take the square root. Subtract the difference of the remainders from that root and add it to that root, and halve each. Those are the two desired remainders separately.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{द्विकृतिगुणात्} (\emph{by the square of 2})}{Literally ``multiplied by 2-squared'' (dvikṛti = 4).}
\NotesEnd
\VerseBi{18.100}{\SA{सुखमात्रममी} \SA{प्रश्नाः} \SA{प्रश्नानन्यान्} \SA{सहस्रशः} \SA{कुर्यात्} \SA{।}\\
\SA{अन्यैर्दत्तान्} \SA{प्रश्नानुक्तैर्वा} \SA{साधयेत्} \SA{करणैः} \mbox{\SA{॥}~\SA{१००}~\SA{॥}} (\SA{१०१})}{These problems are merely for pleasure. You can make thousands of other problems, or solve problems posed by others using the rules stated here.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{सुखमात्रम्} (\emph{merely for pleasure})}{Literally ``mere pleasure/ease'' (some readers take it as a close variant of mukhamātram, ``merely an opening/sample'').}
\NotesEnd
\VerseBi{18.101}{\SA{जनसंसदि} \SA{दैवविदां} \SA{तेजो} \SA{नाशयति} \SA{भानुरिव} \SA{भानाम्} \SA{।}\\
\SA{कुट्टाकारप्रश्नैः} \SA{पठितैरपि} \SA{किं} \SA{पुनर्ज्ञातैः} \mbox{\SA{॥}~\SA{१०१}~\SA{॥}} (\SA{१०२})}{Just as the Sun destroys the brilliance of the stars, you destroy the brilliance of astronomers in a public assembly even by reciting the problems of the grinding, and how much more when you know them.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{भानुरिव} \SA{भानाम्} (\emph{Just as the Sun destroys the brilliance of the stars})}{Wordplay on bhānu (``Sun'') and bha (``star'', gen. pl. bhānām).}
\NoteItem{Sea}{TERM}{\SA{किं} \SA{पुनर्ज्ञातैः} (\emph{how much more when you know them})}{Restored from the 1497 MS and 1966 edition, directly contrasting jñātaiḥ (``when known'') with paṭhitaiḥ (``when recited''); the 1902 print (p. 358, read from the page image) had corrupt śata*śaḥ (``by the hundreds''), with Dvivedin's footnote asterisk proposing sūtraiḥ (``by the rules'').}
\NotesEnd
\VerseBi{18.102}{\SA{प्रतिसूत्रममी} \SA{प्रश्नाः} \SA{पठिताः} \SA{सोद्देशकेषु} \SA{सूत्रेषु} \SA{।}\\
\SA{आर्यात्र्यधिकशतेन} \SA{च} \SA{कुट्टश्चाष्टादशोऽध्यायः} \mbox{\SA{॥}~\SA{१०२}~\SA{॥}} (\SA{१०३})}{These problems have been set down rule by rule among the rules with their examples, and with 103 āryā verses this is the eighteenth chapter, on the grinder.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{आर्यात्र्यधिकशतेन} ... \SA{कुट्टः} (\emph{with 103 āryā verses ... on the grinder})}{kuṭṭa is short for kuṭṭaka (``the grinder''). Read from the page image (1902, p. 358): the verse counts 103 āryā verses, matching Dvivedī's parenthesized total (103), while 1902 and this edition number the chapter to 102 (including verse 98, bracketed in 1902); both the 1497 MS (verse 102, spelled kuṣṭako) and 1966 (verse 101, corruptly kuḍṛko) also count 103 verses and use the full word kuṭṭaka.}
\NotesEnd
\BGChapter{19}{CHAPTER 19}{\SA{वेध}}{Vedha}{Observation}{Problems and inverse rules finding lamp heights, water reflections, wall heights, ascendants, and eclipse durations from measured shadows and gnomons.}{Ch. 19 · Observation}
\VerseBi{19.1}{\SA{दृष्ट्वा} \SA{दिनार्धघटिका} \SA{योऽर्कज्ञोऽक्षांशकान्} \SA{विजानाति} \SA{।}\\
\SA{उदयान्तरघटिकाभिर्ज्ञाताज्ज्ञेयं} \SA{स} \SA{तन्त्रज्ञः} \mbox{\SA{॥}~\SA{१}~\SA{॥}}}{Whoever knows the Sun, observes the ghaṭikās of half the day and finds the degrees of geographical latitude, and determines an unknown planet from a known one by the ghaṭikās between their risings, is one who knows the treatises.}
\VerseBi{19.2}{\SA{अस्तान्तरघटिकाभिर्यो} \SA{ज्ञाताज्ज्ञेयमानयति} \SA{तस्मात्} \SA{।}\\
\SA{मध्यगतिं} \SA{ग्रहभगणानानयति} \SA{ततः} \SA{स} \SA{तन्त्रज्ञः} \mbox{\SA{॥}~\SA{२}~\SA{॥}}}{Whoever finds an unknown planet from a known one by the ghaṭikās between their settings, finds its mean daily motion from that, and from that finds the revolutions of the planet, is one who knows the treatises.}
\VerseBi{19.3}{\SA{आनयति} \SA{यस्तमोरविशशाङ्कमानानि} \SA{दीपकशिखौच्च्यात्} \SA{।}\\
\SA{शङ्कुतलान्तरभूमिज्ञाने} \SA{छायां} \SA{स} \SA{तन्त्रज्ञः} \mbox{\SA{॥}~\SA{३}~\SA{॥}}}{Whoever finds the diameters of the darkness, the Sun, and the Moon, and from the height of a lamp's flame finds the shadow when the ground between the lamp and the foot of a gnomon is known, is one who knows the treatises.}
\NotesBegin
\NoteItem{Sea}{TERM}{tamas (\emph{the darkness})}{Original tamas, here the Earth's shadow cone (or Rāhu's dark disk) in a lunar eclipse, distinct from chāyā (gnomon shadow) in the same verse.}
\NotesEnd
\VerseBi{19.4}{\SA{दृष्टिगृहौच्च्यज्ञो} \SA{यस्तदन्तरज्ञो} \SA{निरीक्ष्यते} \SA{तु} \SA{जले} \SA{।}\\
\SA{गृहभित्त्यग्रं} \SA{दर्शयति} \SA{दर्पणे} \SA{वा} \SA{स} \SA{तन्त्रज्ञः} \mbox{\SA{॥}~\SA{४}~\SA{॥}}}{Whoever knows the heights of the eye and of a house, knows the distance between them, and shows where the top of the house wall is seen in water or in a mirror, is one who knows the treatises.}
\VerseBi{19.5}{\SA{छायाद्वितीयभाग्रान्तरविज्ञानेन} \SA{वेत्ति} \SA{दीपौच्यम्} \SA{।}\\
\SA{शङ्कुच्छायाज्ञो} \SA{वा} \SA{यश्छायौच्च्ये} \SA{स} \SA{तन्त्रज्ञः} \mbox{\SA{॥}~\SA{५}~\SA{॥}}}{Whoever determines the height of a lamp when a shadow, a second shadow, and the distance between their tips are known, or knows the shadow of a gnomon and finds the shadow and the height, is one who knows the treatises.}
\NotesBegin
\NoteItem{Ink}{MATH}{chāyādvitīyabhāgrāntaravijñānena (\emph{when a shadow, a second shadow, and the distance between their tips are known})}{Verse 19.05 states the data using the distance between the shadow tips (Δt), whereas the rule in 19.15 uses the distance between the gnomons (Δb = Δt - Δs); both are equivalent since lamp height H = g·Δt/Δs.}
\NotesEnd
\VerseBi{19.6}{\SA{दृग्गृहतलान्तरजले} \SA{यो} \SA{दृष्ट्वाग्रं} \SA{गृहस्य} \SA{भूमिज्ञः} \SA{।}\\
\SA{वेत्ति} \SA{गृहौच्च्यं} \SA{दृष्ट्वा} \SA{तैलस्थं} \SA{वा} \SA{स} \SA{तन्त्रज्ञः} \mbox{\SA{॥}~\SA{६}~\SA{॥}}}{Whoever knows the ground distances, sees the top of a house in water between the eye and the base of the house, or sees it in oil, and finds the height of the house, is one who knows the treatises.}
\VerseBi{19.7}{\SA{वीक्ष्य} \SA{गृहाग्रं} \SA{सलिले} \SA{प्रसार्य} \SA{सलिलं} \SA{पुनश्च} \SA{भूज्ञाने} \SA{।}\\
\SA{आनयति} \SA{जलाद्भूमिं} \SA{गृहस्य} \SA{चौच्च्यं} \SA{स} \SA{तन्त्रज्ञः} \mbox{\SA{॥}~\SA{७}~\SA{॥}}}{Whoever sees the top of a house in water, moves the water away and sees it again, and when the ground distances are known finds the house's ground distance from the water and its height, is one who knows the treatises.}
\VerseBi{19.8}{\SA{ज्ञातैश्छायापुरुषैर्विज्ञाते} \SA{तोयकुड्ययोर्विवरे} \SA{।}\\
\SA{कुड्येऽर्कतेजसो} \SA{यो} \SA{वेत्त्यारूढिं} \SA{स} \SA{तन्त्रज्ञः} \mbox{\SA{॥}~\SA{८}~\SA{॥}}}{Whoever knows how high the Sun's light climbs on a wall when the man-lengths of the shadow and the distance between the water and the wall are known is one who knows the treatises.}
\NotesBegin
\NoteItem{Sea}{TERM}{chāyāpuruṣaiḥ (\emph{the man-lengths of the shadow})}{Literally ``shadow-men,'' the shadow length expressed in units of a man's height (or gnomon length), equal to cot(altitude).}
\NotesEnd
\VerseBi{19.9}{\SA{इष्टदिवसार्धघटिका} \SA{घटिकापञ्चदशकान्तरप्राणाः} \SA{।}\\
\SA{तद्दिवसचरप्राणास्तैरक्षं} \SA{साधयेत्} \SA{प्राग्वत्} \mbox{\SA{॥}~\SA{९}~\SA{॥}}}{The prāṇas in the difference between the ghaṭikās of half a chosen day and 15 ghaṭikās are the prāṇas of the ascensional difference for that day. From them, find the geographical latitude as before.}
\NotesBegin
\NoteItem{Ink}{MATH}{tair akṣaṃ sādhayet prāgvat (\emph{From them, find the geographical latitude as before.})}{Requires knowing the Sun's declination (from the Sun's longitude, as stated in 19.01) and fails at the equinoxes where declination and ascensional difference are zero; 1 ghaṭikā = 360 prāṇas.}
\NotesEnd
\VerseBi{19.10}{\SA{ज्ञातज्ञेयग्रहयो}\allowbreak{}\SA{रुदयान्तरना}\allowbreak{}\SA{डिकाभिरधिकोनः} \SA{।}\\
\SA{उदयैर्ज्ञातो} \SA{ज्ञाताज्ज्ञेये} \SA{प्रागपरयोर्ज्ञेयः} \mbox{\SA{॥}~\SA{१०}~\SA{॥}}}{Using the rising times of the signs, increase the known planet by the nāḍikās between the risings of the known and unknown planets when the unknown planet is east of the known one, or decrease it when the unknown planet is west. That gives you the unknown planet.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ज्ञाताज्ज्ञेये} \SA{प्रागपरयोर्ज्ञेयः} (\emph{when the unknown planet is east of the known one, or decrease it when the unknown planet is west. That gives you the unknown planet})}{Restored locative jñeye from the 1497 MS and 1966 edition (matching 19.11); the 1902 print (p. 361, read from the page image) repeated nominative jñeyaḥ twice.}
\NoteItem{Ink}{MATH}{\SA{उदयैर्ज्ञातो} \SA{ज्ञाताज्ज्ञेये} (\emph{Using the rising times of the signs, increase the known planet})}{Treats both planets as lying on the ecliptic, neglecting their celestial latitudes (dṛkkarman); the same simplification applies to setting in 19.11.}
\NotesEnd
\VerseBi{19.11}{\SA{ज्ञातः} \SA{सभार्ध} \SA{उदयैरस्तान्तरनाडिकाभिरधिकोनः} \SA{।}\\
\SA{ज्ञातात्} \SA{पूर्वापरयोर्ज्ञेये} \SA{भार्धोनको} \SA{ज्ञेयः} \mbox{\SA{॥}~\SA{११}~\SA{॥}}}{Add half a circle to the known planet. Using the rising times of the signs, increase it by the nāḍikās between their settings when the unknown planet is east of the known one, or decrease it when the unknown planet is west. Subtract half a circle from the result, and you get the unknown planet.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{भार्ध} (\emph{half a circle})}{Literally half the circle of stars (6 signs, or 180°): the ecliptic point setting in the west is always 180° opposite the point rising in the east.}
\NoteItem{Sea}{TERM}{\SA{पूर्वापरयोर्ज्ञेये} \SA{भार्धोनको} \SA{ज्ञेयः} (\emph{when the unknown planet is east of the known one, or decrease it when the unknown planet is west. Subtract half a circle from the result, and you get the unknown planet})}{Restored from the 1497 MS (locative jñeye and nominative bhārdhonako agreeing with jñātaḥ); the 1902 print (p. 361, read from the page image) and 1966 edition swapped the -e and -o endings (jñeyo bhārdhonake).}
\NotesEnd
\VerseBi{19.12}{\SA{ज्ञातं} \SA{कृत्वा} \SA{मध्यं} \SA{भूयोऽन्यदिने} \SA{तदन्तरं} \SA{भुक्तिः} \SA{।}\\
\SA{त्रैराशिकेन} \SA{भुक्त्या} \SA{कल्पग्रहमण्डलानयनम्} \mbox{\SA{॥}~\SA{१२}~\SA{॥}}}{Convert the planet you have found into a mean planet, and do the same again on another day. Their difference is the daily motion. From that daily motion, by the rule of three, you find the revolutions of the planet in a kalpa.}
\NotesBegin
\NoteItem{Ink}{MATH}{bhūyo 'nyadine tadantaraṃ bhuktiḥ (\emph{do the same again on another day. Their difference is the daily motion.})}{For the difference itself to equal the daily motion, the second observation must be on the next day (otherwise divide by the elapsed days); converting true to mean requires the apogee and epicycle, and the rule of three uses the civil days in a kalpa and 360° per revolution.}
\NotesEnd
\VerseBi{19.13}{\SA{स्थित्यर्धाद्विपरीतं} \SA{तमःप्रमाणं} \SA{स्फुटं} \SA{शशिग्रहणे} \SA{।}\\
\SA{मानोदयाद्रवीन्द्वोर्घटिकावयवेन} \SA{भोदयतः} \mbox{\SA{॥}~\SA{१३}~\SA{॥}}}{Work backward from the half-duration of a lunar eclipse to get the true diameter of the darkness. Find the diameters of the Sun and Moon from the rising of their disks, using the fraction of a ghaṭikā each takes and the rising time of the sign.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{तमःप्रमाणं} (\emph{diameter of the darkness})}{Original tamas (darkness, the eclipse shadow) and pramāṇa (measure, here angular diameter).}
\NoteItem{Sea}{TERM}{\SA{शशिग्रहणे} (\emph{of a lunar eclipse})}{Restored from the 1497 manuscript; both the 1902 print (p. 362, read from the page image) and the 1966 edition omitted śaśi- (leaving 27+27 morae instead of 30+27 āryā).}
\NoteItem{Ink}{MATH}{\SA{स्थित्यर्धाद्विपरीतं} \SA{तमःप्रमाणं} \SA{स्फुटं} \SA{शशिग्रहणे} \SA{।} \SA{मानोदयाद्रवीन्द्वोर्घटिकावयवेन} \SA{भोदयतः} (\emph{Work backward from the half-duration of a lunar eclipse to get the true diameter of the darkness. Find the diameters of the Sun and Moon from the rising of their disks, using the fraction of a ghaṭikā each takes and the rising time of the sign.})}{The inverse half-duration rule applies to a lunar eclipse and needs the Moon's diameter, latitude, and relative daily motion; converting a disk's rising duration via the sign's rising time (bhodaya) is approximate because a circular disk's rising time is D / \(\surd\)(cos\textsuperscript{2}δ - sin\textsuperscript{2}φ), not an ecliptic oblique ascension.}
\NotesEnd
\VerseBi{19.14}{\SA{दीपतलशङ्कुत}\allowbreak{}\SA{लयोरन्तरमि}\allowbreak{}\SA{ष्टप्रमाणशङ्कुगुणम्} \SA{।}\\
\SA{दीपशिखौच्च्याच्छङ्कुं} \SA{विशोध्य} \SA{शेषोद्धृतं} \SA{छाया} \mbox{\SA{॥}~\SA{१४}~\SA{॥}}}{Multiply the distance between the foot of the lamp and the foot of the gnomon by a gnomon of any chosen measure. Subtract the gnomon from the height of the lamp's flame, and divide by the remainder. The result is the shadow.}
\NotesBegin
\NoteItem{Ink}{MATH}{dīpaśikhauccyāc chaṅkuṃ viśodhya (\emph{Subtract the gnomon from the height of the lamp's flame})}{Assumes the flame is higher than the gnomon (H > g) and both stand vertically on level ground.}
\NotesEnd
\VerseBi{19.15}{\SA{शङ्क्वन्तरेण} \SA{गुणिता} \SA{छाया} \SA{छायान्तरेण} \SA{भक्ता} \SA{भूः} \SA{।}\\
\SA{सच्छाया} \SA{शङ्कुगुणा} \SA{दीपौच्च्यं} \SA{छायया} \SA{भक्ता} \mbox{\SA{॥}~\SA{१५}~\SA{॥}}}{Multiply the shadow by the distance between the gnomons and divide by the difference of the shadows. That gives the ground distance. Add the shadow to it, multiply by the gnomon, and divide by the shadow. That gives the height of the lamp.}
\NotesBegin
\NoteItem{Ink}{MATH}{śaṅkvantareṇa guṇitā chāyā (\emph{Multiply the shadow by the distance between the gnomons})}{Assumes equal gnomons placed collinearly with the lamp on level ground, with the same shadow (first or second) used throughout to yield the corresponding ground distance (from the foot of the lamp to that gnomon; read from the page image) and lamp height.}
\NotesEnd
\VerseBi{19.16}{\SA{ज्ञात्वा} \SA{शङ्कुच्छायामनुपातात्} \SA{साधयेत्} \SA{समुच्छ्रायान्} \SA{।}\\
\SA{गृहचैत्यतरुनगानामौच्च्यं} \SA{विज्ञाय} \SA{वा} \SA{छायाम्} \mbox{\SA{॥}~\SA{१६}~\SA{॥}}}{Once you know the shadow of a gnomon, find the heights of houses, shrines, trees, and mountains by proportion. Or, once you know the height, find the shadow.}
\NotesBegin
\NoteItem{Sea}{TERM}{caitya (\emph{shrines})}{Original caitya, a sacred shrine, sanctuary, or monument.}
\NoteItem{Ink}{MATH}{anupātāt sādhayet samucchrāyān (\emph{find the heights of houses, shrines, trees, and mountains by proportion})}{Assumes parallel solar rays on level ground with gnomon and object measured at the same time, using the gnomon's length and the object's shadow or height in the proportion (read from the page image).}
\NotesEnd
\VerseBi{19.17}{\SA{युतदृष्टिगृहौच्च्यहृता} \SA{ह्यन्तरभूमिर्दृगौच्च्यसङ्गुणिता} \SA{।}\\
\SA{फलभूर्न्यस्ते} \SA{तोये} \SA{प्रतिरूपाग्रं} \SA{गृहस्य} \SA{नरात्} \mbox{\SA{॥}~\SA{१७}~\SA{॥}}}{Multiply the ground between them by the height of the eye, and divide by the sum of the heights of the eye and the house. That gives the resulting ground distance from the man. When you place water there, the top of the house's reflection appears.}
\VerseBi{19.18}{\SA{गृहपुरुषान्तरसलिले} \SA{वीक्ष्य} \SA{गृहाग्रं} \SA{दृगौच्च्यसङ्गुणितम्} \SA{।}\\
\SA{गृहतोयान्तरमौच्च्यं} \SA{गृहस्य} \SA{नृजलान्तरेण} \SA{हृतम्} \mbox{\SA{॥}~\SA{१८}~\SA{॥}}}{Once you see the top of a house in water between the house and the man, multiply the distance between the house and the water by the height of the eye, and divide by the distance between the man and the water. That gives the height of the house.}
\VerseBi{19.19}{\SA{प्रथमद्वितीयनृ}\allowbreak{}\SA{जलान्तरान्तरेणोद्धृता} \SA{जलापसृतिः} \SA{।}\\
\SA{दृष्ट्यौच्च्यगुणोच्छ्राय}\allowbreak{}\SA{स्तोयान्नृजलान्तरगुणा} \SA{भूः} \mbox{\SA{॥}~\SA{१९}~\SA{॥}}}{Divide the shift of the water by the difference between the first and second distances from the man to the water. Multiply that quotient by the height of the eye to get the height. Multiply it by the distance from the man to the water to get the ground distance from the water.}
\NotesBegin
\NoteItem{Ink}{MATH}{toyān nṛjalāntaraguṇā bhūḥ (\emph{Multiply it by the distance from the man to the water to get the ground distance from the water.})}{Assumes the water is moved along the line from the house on level ground with the same eye height (read from the page image); multiplying by the first or second man-to-water distance gives the ground distance from that respective water position to the house.}
\NotesEnd
\VerseBi{19.20}{\SA{छायापुरुषच्छिन्नं} \SA{जलकुड्यान्तरमवाप्तमारूढिः} \SA{।}\\
\SA{अध्यायो} \SA{विंशत्यार्याणामेकोनविंशोऽयम्} \mbox{\SA{॥}~\SA{२०}~\SA{॥}}}{Divide the distance between the water and the wall by the man-lengths of the shadow. The quotient is how high the light climbs. This is the nineteenth chapter, of 20 āryā verses.}
\NotesBegin
\NoteItem{Ink}{MATH}{chāyāpuruṣacchinnaṃ jalakuḍyāntaram avāptam ārūḍhiḥ (\emph{Divide the distance between the water and the wall by the man-lengths of the shadow. The quotient is how high the light climbs.})}{Assumes the distance between the water and the wall is measured along the horizontal line of the Sun's ray (or that the wall directly faces the Sun).}
\NotesEnd
\BGChapter{20}{CHAPTER 20}{\SA{छन्दश्चित्युत्तर}}{Chandaścityuttara}{Supplement on the Stack of Meters}{Combinatorial enumeration, indexing, lookup, and pyramidal tables for heavy and light syllable patterns in poetic meters.}{Ch. 20 · Stack of Meters}
\VerseBi{20.1}{\SA{ऋग्वर्गः} \SA{पर्यायः} \SA{समूहयोगावयुक्षु} \SA{युग्मेषु} \SA{।}\\
\SA{सोपाः} \SA{प्राग्वत्} \SA{पादाश्चतुष्ककाः} \SA{शेषयुक्तोऽन्त्यः} \mbox{\SA{॥}~\SA{१}~\SA{॥}}}{For a verse, the varga, paryāya, samūha, and yoga classes belong to odd and even counts, and their sopa forms work as before. Make each foot 4 syllables long, and add the remainder to the last foot.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ऋग्वर्गः} \SA{पर्यायः} \SA{समूहयोगौ} (\emph{For a verse, the varga, paryāya, samūha, and yoga classes})}{Literally the varga (group) of a ṛk (Vedic stanza), paryāya (alternation), samūha (collection), and yoga (combination); referred to in 20.02, 20.03, and 20.05 as vargādi (varga and the rest).}
\NoteItem{Ochre}{DOUBT}{\SA{सोपाः} (\emph{their sopa forms})}{Literally sa-upāḥ (with upa, perhaps an extra part or upa-prefixed subclass); Pṛthūdaka's commentary on Chapter 20 does not survive, and Sudhākara Dvivedin's 1902 asterisk footnote (read from the page image) states that the chapter is too corrupt and its ancient terminology too obscure to comment on, so the exact definitions of sopa (also in 20.03 and 20.10) and of varga, paryāya, samūha, and yoga remain uncertain.}
\NoteItem{Ink}{MATH}{\SA{पादाश्चतुष्ककाः} \SA{शेषयुक्तोऽन्त्यः} (\emph{Make each foot 4 syllables long, and add the remainder to the last foot})}{For N syllables divided into p feet each having at least 4 syllables, the initial partition is (4, 4, ..., 4, A) with last foot A = N - 4(p - 1).}
\NotesEnd
\VerseBi{20.2}{\SA{एकैकयुतविहीनावाद्यन्तौ} \SA{तद्विपर्ययो} \SA{यावत्} \SA{।}\\
\SA{वर्गादिष्वसमयुजः} \SA{क्रमोत्क्रमाद्वर्धयेत्} \SA{पादान्} \mbox{\SA{॥}~\SA{२}~\SA{॥}}}{Add 1 to the first foot and subtract 1 from the last foot, step by step, until they reverse places. In the varga and the other classes, increase the odd and even feet in direct and reverse order.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{एकैकयुतविहीनावाद्यन्तौ} \SA{तद्विपर्ययो} \SA{यावत्} (\emph{Add 1 to the first foot and subtract 1 from the last foot, step by step, until they reverse places})}{For two feet starting from (4, A), shifting 1 syllable at a time yields (4, A), (5, A - 1), ..., (A, 4), giving A - 3 arrangements (matching 20.04).}
\NotesEnd
\VerseBi{20.3}{\SA{एकैकेन} \SA{द्व्याद्यान्} \SA{सोपेष्वधिकेषु} \SA{तत्} \SA{प्रतिष्ठेषु} \SA{।}\\
\SA{वर्गादिरभीष्टान्तः} \SA{प्रस्तारो} \SA{भवति} \SA{यवमध्यः} \mbox{\SA{॥}~\SA{३}~\SA{॥}}}{Increase the 2nd and onward feet by 1 each in the sopa forms and in larger meters founded on that Pratiṣṭhā base. The listing that starts with varga and ends with the desired meter is barley-bellied.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{द्व्याद्यान्} (\emph{the 2nd and onward feet})}{Restored accusative plural dvyādyān governed by vardhayet (20.02b), matching the final n preserved in 1497 MS and 1966; the 1902 print (p. 368, read from the page image) had the print slip dvyā dvyāḥ.}
\NoteItem{Ochre}{DOUBT}{\SA{सोपेष्वधिकेषु} \SA{तत्} \SA{प्रतिष्ठेषु} (\emph{in the sopa forms and in larger meters founded on that Pratiṣṭhā base})}{Adopted sopeṣv adhikeṣu from the 1497 MS (replacing 1902's corrupt sopyapyadhikeṣu, p. 368, read from the page image; 1966 has soyeṣṭadhikeṣu), while keeping 1902's tat pratiṣṭheṣu (1497 MS and 1966 read tatpraviṣṭeṣu, ``entered into that''); without commentary, the exact prosodic sense of sopa and these locatives remains uncertain.}
\NoteItem{Sea}{TERM}{\SA{प्रतिष्ठेषु} (\emph{that Pratiṣṭhā base})}{Pratiṣṭhā (literally foundation) is the Vedic meter class of 4 syllables per foot, matching the 4-syllable feet of 20.01.}
\NoteItem{Sea}{TERM}{\SA{वर्गादिरभीष्टान्तः} \SA{प्रस्तारो} \SA{भवति} \SA{यवमध्यः} (\emph{The listing that starts with varga and ends with the desired meter is barley-bellied})}{Prastāra is the systematic enumeration table of meters; yavamadhya (literally barley-middled) describes a shape wide in the middle and narrow at both ends like a barley grain.}
\NotesEnd
\VerseBi{20.4}{\SA{त्र्यूनोऽन्त्यो} \SA{द्विपदाग्रं} \SA{त्रिपदाद्यानामतः} \SA{पृथक्} \SA{संख्या} \SA{।}\\
\SA{ताश्चाधोऽधो} \SA{व्येकाः} \SA{पृथगन्ताद्रूपमूर्ध्वयुतम्} \mbox{\SA{॥}~\SA{४}~\SA{॥}}}{The last foot minus 3 is the total count for 2-footed meters. From this you get the separate counts for 3-footed meters and upward. Write those numbers one below another, each 1 less than the one above, and separately add upward from 1 at the bottom.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{त्र्यूनोऽन्त्यो} \SA{द्विपदाग्रं} ... \SA{पृथगन्ताद्रूपमूर्ध्वयुतम्} (\emph{The last foot minus 3 is the total count for 2-footed meters ... separately add upward from 1 at the bottom})}{With M = A - 3 = N - 4p + 1, writing M, M - 1, ..., 1 and taking upward cumulative sums gives the simplex numbers C(M + p - 2, p - 1): e.g., for A = 7 (M = 4), 2 feet give 4, 3 feet give 1 + 2 + 3 + 4 = 10, and 4 feet give 1 + 3 + 6 + 10 = 20.}
\NotesEnd
\VerseBi{20.5}{\SA{यावत्} \SA{पादाव्येकागच्छाद्व}\allowbreak{}\SA{र्णेष्वथैकवृद्धेषु} \SA{।}\\
\SA{रूपाद्युद्धृतघाते} \SA{वर्गाद्यानां} \SA{परा} \SA{संख्या} \mbox{\SA{॥}~\SA{५}~\SA{॥}}}{Start from the number of terms and take as many syllable counts as the number of feet minus 1, increasing by 1 at each step. Multiply them together and divide by the product of 1, 2, and so on up to the same count. That gives the final count for the varga and the other classes.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{यावत्} \SA{पादाव्येकागच्छाद्व}\allowbreak{}\SA{र्णेष्वथैकवृद्धेषु} \SA{रूपाद्युद्धृतघाते} (\emph{Start from the number of terms and take as many syllable counts as the number of feet minus 1, increasing by 1 at each step. Multiply them together and divide by the product of 1, 2, and so on up to the same count})}{Direct multiplicative formula for the number of compositions of N syllables into p feet of at least 4 syllables each: M(M + 1)...(M + p - 2) / (1 * 2 * ... * (p - 1)) = C(M + p - 2, p - 1), where M = A - 3 is the gaccha (number of terms in the column of 20.04).}
\NotesEnd
\VerseBi{20.6}{\SA{रूपाधिकपादार्धेविषमेषूर्ध्वः} \SA{समेषु} \SA{पादार्धे} \SA{।}\\
\SA{अध्वा} \SA{द्विगुणा} \SA{व्येकाङ्गुलान्यधस्तस्य} \SA{सर्वेषाम्} \mbox{\SA{॥}~\SA{६}~\SA{॥}}}{When the number of feet is odd, the upper part stands at half of 1 more than the number of feet, and when even, at half the number of feet. Below it, for all of them, the writing space is twice the count less 1 digits.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अङ्गुलानि} (\emph{digits})}{Aṅgula (digit), the standard unit of length in Piṅgala's adhvayoga (space occupied by a prastāra), where S meters of 1 digit each with 1-digit spaces between them occupy 2S - 1 digits.}
\NoteItem{Ochre}{DOUBT}{\SA{अध्वा} \SA{द्विगुणा} \SA{व्येकाङ्गुलान्यधस्तस्य} (\emph{Below it ... the writing space is twice the count less 1 digits})}{Restored adhvā (Piṅgala's writing space of a prastāra, matching 20.19 saṅkhyādhvā) directly from 1497 MS folio 50v (corrupted to āghā in 1966 and ardhāddviguṇā in 1902); without commentary, how the middle position (p + 1)/2 or p/2 in the first half links to the 2S - 1 digits below remains open.}
\NotesEnd
\VerseBi{20.7}{\SA{मध्यैस्तथार्धहीनैः} \SA{क्रमपादैर्व्यस्ततुल्यपादाद्यैः} \SA{।}\\
\SA{विषमेषु} \SA{व्येकं} \SA{मध्ये} \SA{प्रोह्याद्यान्यतः} \SA{कुर्यात्} \mbox{\SA{॥}~\SA{७}~\SA{॥}}}{Work with the middle values, with those diminished by half, with the feet in direct order, and with the equal feet in reverse order and the rest. When the number is odd, remove the value minus 1 in the middle, and form the first ones from this.}
\NotesBegin
\NoteItem{Ochre}{DOUBT}{\SA{मध्यैस्तथार्धहीनैः} ... \SA{विषमेषु} \SA{व्येकं} \SA{मध्ये} \SA{प्रोह्याद्यान्यतः} \SA{कुर्यात्} (\emph{Work with the middle values, with those diminished by half ... When the number is odd, remove the value minus 1 in the middle, and form the first ones from this})}{The text reads \SA{विषमेषु} \SA{व्येकं} (metrical, 27 morae; 1902 print \SA{विषमेरव्येकं}, read from the page image; 1497 MS \SA{विषमेर्ष्वेकं}; 1966 \SA{विषमेष्वेकं}, unmetrical at 25 morae); vyekam literally means diminished by 1 (not 1), and without commentary the exact setup using madhyaiḥ, ardhahīnaiḥ, and vyekaṃ madhye prohya remains uncertain.}
\NotesEnd
\VerseBi{20.8}{\SA{सैकक्रमतुल्याद्यैर्न्यासोऽभ्यधिको} \SA{विशोधितश्चाधः} \SA{।}\\
\SA{संख्यैक्यं} \SA{तादृक्} \SA{यादृक्} \SA{प्रथमस्त्रिरहितो} \SA{नष्टे} \mbox{\SA{॥}~\SA{८}~\SA{॥}}}{Set down the numbers that begin with those equal to the direct order plus 1. Whenever the given number is larger, subtract each entry down the column. When finding what is lost, the combined count matches the first foot minus 3.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{नष्टे} (\emph{When finding what is lost})}{Naṣṭa (literally lost), the prosodic problem of recovering a lost item from its position or conversely; see 20.13 for Brahmagupta's reversed pairing of naṣṭa and uddiṣṭa.}
\NoteItem{Ink}{MATH}{\SA{अभ्यधिको} \SA{विशोधितश्चाधः} \SA{संख्यैक्यं} \SA{तादृक्} \SA{यादृक्} \SA{प्रथमस्त्रिरहितो} (\emph{Whenever the given number is larger, subtract each entry down the column. ... the combined count matches the first foot minus 3})}{In the column of block counts for 3 feet with A = 7 (counts 4, 3, 2, 1 for first foot = 4, 5, 6, 7), subtracting each count while the target index exceeds it stops at row r = first foot - 3 (e.g., index 8 passes 4 and 3, stopping in row 3, so first foot = 3 + 3 = 6).}
\NotesEnd
\VerseBi{20.9}{\SA{माध्यैः} \SA{कृतैश्च} \SA{दलितैः} \SA{समसंख्यायां} \SA{क्रमोत्क्रमात्} \SA{क्षेप्यम्} \SA{।}\\
\SA{विषमायां} \SA{व्येकायां} \SA{दलं} \SA{क्रमादुत्क्रमात्सैकम्} \mbox{\SA{॥}~\SA{९}~\SA{॥}}}{Take the middle numbers you have formed and halve them. When the count is even, add the half in direct order and in reverse order. When the count is odd, subtract 1, then add the half in direct order and the half plus 1 in reverse order.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{क्रमादुत्क्रमात्सैकम्} (\emph{in direct order and the half plus 1 in reverse order})}{Utkramāt (``in reverse order'', in sandhi kramādutkramātsaikam); the 1902 print (p. 368, read from the page image) had the print slip kramāduttkramātsaikam with doubled t (1497 MS writes single t, and 1966 drops t as dukramāt).}
\NoteItem{Ink}{MATH}{\SA{समसंख्यायां} \SA{क्रमोत्क्रमात्} \SA{क्षेप्यम्} \SA{।} \SA{विषमायां} \SA{व्येकायां} \SA{दलं} \SA{क्रमादुत्क्रमात्सैकम्} (\emph{When the count is even, add the half in direct order and in reverse order. When the count is odd, subtract 1, then add the half in direct order and the half plus 1 in reverse order})}{Splits an even integer k into k/2 direct and k/2 reverse, and an odd integer k into (k - 1)/2 direct and (k + 1)/2 reverse, summing to k in both cases.}
\NotesEnd
\VerseBi{20.10}{\SA{समसंख्यायां} \SA{सोपात्} \SA{क्रमोत्क्रमाभ्यां} \SA{तथैव} \SA{विषमायाम्} \SA{।}\\
\SA{कल्प्योपचितो} \SA{दृष्टे} \SA{प्रथमः} \SA{शेषाक्षराण्यन्ते} \mbox{\SA{॥}~\SA{१०}~\SA{॥}}}{When the count is even, proceed from the sopa in direct and reverse order, and do the same when the count is odd. When an entry is given, the first foot yields the accumulated layout-count, and the remaining syllables go at the end.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{दृष्टे} (\emph{when ... the entry is given})}{Dṛṣṭa (literally seen/given), corresponding to uddiṣṭa in 20.14.}
\NoteItem{Ochre}{DOUBT}{\SA{सोपात्} (\emph{from the sopa})}{Ablative of sopa, the same obscure prosodic term as sopāḥ in 20.01 and sopyapi (1497 MS sopeṣu) in 20.03; 1902 prints unmetrical \SA{सोपानक्रमोत्क्रमाभ्यां} (read from the page image), while 1497 MS and 1966 confirm \SA{सोपात्}.}
\NotesEnd
\VerseBi{20.11}{\SA{समदलसमविषमाणां} \SA{संख्यापादार्धसर्वकल्पवधः} \SA{।}\\
\SA{स्वाद्यवधोऽन्यैः} \SA{पादैः} \SA{स्वपरस्य} \SA{प्राग्वधः} \SA{सैकैः} \mbox{\SA{॥}~\SA{११}~\SA{॥}}}{The count of equal, half-equal, and uneven meters is the product of the patterns of a foot, of a half-verse, and of the whole verse. Take the product of its own first count with the other feet, and for the class after it, take the product of the preceding counts with the count plus 1.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{समदलसमविषमाणां} (\emph{equal, half-equal, and uneven meters})}{Sama (all 4 feet identical), dalasama or ardhasama (1st = 3rd and 2nd = 4th, not all equal), and viṣama (not reducing to equal or half-equal); kalpa is a heavy/light pattern of a foot (K = 2\textasciicircum{}n for n syllables).}
\NoteItem{Sea}{TERM}{\SA{स्वाद्यवधो} (\emph{the product of its own first count})}{Written as one compound from the 1497 MS and 1966 edition; the 1902 print (p. 369, read from the page image) had a stray space inside the compound (svā dyavadho).}
\NoteItem{Ink}{MATH}{\SA{समदलसमविषमाणां} \SA{संख्यापादार्धसर्वकल्पवधः} \SA{।} \SA{स्वाद्यवधोऽन्यैः} \SA{पादैः} \SA{स्वपरस्य} \SA{प्राग्वधः} \SA{सैकैः} (\emph{The count of equal, half-equal, and uneven meters is the product of the patterns of a foot, of a half-verse, and of the whole verse. Take the product of its own first count with the other feet, and for the class after it, take the product of the preceding counts with the count plus 1.})}{For equal-length feet with K = 2\textasciicircum{}n patterns per foot, the gross counts are K, K\textasciicircum{}2, and K\textasciicircum{}4; removing equal meters leaves K(K - 1) half-equal meters, and removing equal and half-equal leaves K\textasciicircum{}4 - K\textasciicircum{}2 = K * K(K - 1) * (K + 1), which is literally the product of the two preceding counts times K + 1.}
\NoteItem{Ochre}{DOUBT}{\SA{स्वाद्यवधोऽन्यैः} \SA{पादैः} (\emph{Take the product of its own first count with the other feet})}{Elliptical without commentary; may specify forming the gross product K\_1 * K\_2 * ... when the feet have unequal lengths.}
\NotesEnd
\VerseBi{20.12}{\SA{आद्यादनन्तरोऽधः} \SA{कल्प्योऽन्यत्} \SA{तुल्यमाद्यकल्पः} \SA{प्राक्} \SA{।}\\
\SA{न्यासो} \SA{वर्गोऽन्योनः} \SA{प्रस्तारोऽर्धसमविषमाणाम्} \mbox{\SA{॥}~\SA{१२}~\SA{॥}}}{Below the first entry, place the next pattern, keep the rest the same, and place the first pattern before it. That layout, the square minus the other class, is the listing of half-equal and uneven meters.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{आद्यादनन्तरोऽधः} \SA{कल्प्योऽन्यत्} \SA{तुल्यमाद्यकल्पः} \SA{प्राक्} \SA{न्यासो} \SA{वर्गोऽन्योनः} (\emph{Below the first entry, place the next pattern, keep the rest the same, and place the first pattern before it. That layout, the square minus the other class})}{Base-K generalization of Piṅgala's prastāra: advance the first component not yet at K, copy later components unchanged, and reset earlier components to pattern 1. For equal-length feet, omitting the K equal rows from the K\textasciicircum{}2 half-equal layout gives K\textasciicircum{}2 - K, and omitting the K\textasciicircum{}2 equal-half rows from the (K\textasciicircum{}2)\textasciicircum{}2 uneven layout gives K\textasciicircum{}4 - K\textasciicircum{}2.}
\NotesEnd
\VerseBi{20.13}{\SA{नष्टेऽन्त्यात्} \SA{स्वाधस्थोनकल्पघा}\allowbreak{}\SA{तोऽर्धतुल्यविषमाणाम्} \SA{।}\\
\SA{व्येकः} \SA{पृथक्} \SA{स्ववर्गोद्धृतः} \SA{फलं} \SA{तुल्यकल्पानाम्} \mbox{\SA{॥}~\SA{१३}~\SA{॥}}}{When finding what is lost for half-equal and uneven meters, start from the last foot and take the product of the pattern-counts below each foot with its rank minus 1. For meters with equal pattern-counts, subtract 1, set it down separately, and divide by its own count or its square to get the result.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{नष्टे} (\emph{When finding what is lost})}{Brahmagupta uses naṣṭa here for finding the serial number from a given meter and uddiṣṭa in 20.14 for finding the meter from a given serial number, opposite to the convention of later prosody commentators such as Halāyudha and Kedāra.}
\NoteItem{Ink}{MATH}{\SA{अन्त्यात्} \SA{स्वाधस्थोनकल्पघातः} ... \SA{व्येकः} \SA{पृथक्} \SA{स्ववर्गोद्धृतः} \SA{फलं} \SA{तुल्यकल्पानाम्} (\emph{start from the last foot and take the product of the pattern-counts below each foot with its rank minus 1. For meters with equal pattern-counts, subtract 1, set it down separately, and divide by its own count or its square to get the result})}{Unstated addition gives the full table index M = (p\_2 - 1)K\_1 + p\_1 (half-equal) or (p\_4 - 1)K\_3 K\_2 K\_1 + (p\_3 - 1)K\_2 K\_1 + (p\_2 - 1)K\_1 + p\_1 (uneven). When equal-pattern entries are omitted at 1, H + 2, 2H + 3, ..., H\textasciicircum{}2 (where H = K for half-equal and H = K\textasciicircum{}2 for uneven), the exact reduced serial number is m = (M - 1) - floor((M - 1)/(H + 1)); dividing M - 1 by H (sva/varga) instead of H + 1 is off by 1 whenever the first part has smaller rank than the second.}
\NotesEnd
\VerseBi{20.14}{\SA{उद्दिष्टे} \SA{कल्पहृतेऽतीतैः} \SA{प्रथमः} \SA{फले} \SA{सरूपेऽन्यः} \SA{।}\\
\SA{असकृद्वर्गांशयुते} \SA{सैके} \SA{वार्धसमविषमाणाम्} \mbox{\SA{॥}~\SA{१४}~\SA{॥}}}{When a number is specified for half-equal and uneven meters, divide it by the pattern-count. The remainder gives the first foot, and the quotient plus 1 gives the next foot. Repeat this, or first add the part from dividing by the square and add 1.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{उद्दिष्टे} ... \SA{अतीतैः} (\emph{When a number is specified ... The remainder})}{Uddiṣṭa (specified) here means finding the meter from a given serial number (reversing later usage; cf. 20.13); atīta literally means what has gone past the multiple, i.e., the remainder.}
\NoteItem{Ink}{MATH}{\SA{कल्पहृतेऽतीतैः} \SA{प्रथमः} \SA{फले} \SA{सरूपेऽन्यः} \SA{असकृद्वर्गांशयुते} \SA{सैके} \SA{वा} (\emph{divide it by the pattern-count. The remainder gives the first foot, and the quotient plus 1 gives the next foot. Repeat this, or first add the part from dividing by the square and add 1})}{Unstated conditions: when dividing by K leaves remainder 0, take the foot rank as K and do not add 1 to the quotient; to convert a reduced index m (with H equal entries omitted, H = K for half-equal and H = K\textasciicircum{}2 for uneven) back to the full index M before dividing, subtract 1 from m before dividing by H, giving M = m + floor((m - 1)/H) + 1.}
\NotesEnd
\VerseBi{20.14a}{\SA{कल्पपृथग्गुरुलघुतुल्यवधैक्यं} \SA{गुरुलघूनि} \SA{यवमध्ये} \SA{।}\\
\SA{दलसमविषमलघूनि} \SA{स्वाद्यलघूनानि} \SA{विषमेषु} \SA{॥}}{In a barley-bellied meter, the counts of heavy and light syllables are the sum of the products of the separate matching heavy and light pattern-counts. For half-equal and uneven meters, reduce the light-syllable counts in the odd places by their own preceding light-syllable counts.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{कल्पपृथग्गुरुलघुतुल्यवधैक्यं} \SA{गुरुलघूनि} \SA{यवमध्ये} \SA{दलसमविषमलघूनि} \SA{स्वाद्यलघूनानि} \SA{विषमेषु} (\emph{In a barley-bellied meter, the counts of heavy and light syllables are the sum of the products of the separate matching heavy and light pattern-counts. For half-equal and uneven meters, reduce the light-syllable counts in the odd places by their own preceding light-syllable counts})}{For composite unequal-footed (yavamadhya) meters with parts of lengths a\_1, a\_2, the count of meters with r light syllables is the convolution sum over i + j = r of C(a\_1, i) * C(a\_2, j) = C(a\_1 + a\_2, r). In the light-syllable counts for 0, 1, ..., 2n (cells 1 to 2n + 1), subtracting C(n, r/2) in the odd-numbered cells (even r) removes equal meters (e.g., for n = 2: 0, 4, 4, 4, 0, sum 12); for uneven meters (4n syllables), subtracting the unreduced half-verse row C(2n, r/2) in the odd-numbered cells removes both equal and half-equal meters (for n = 2: 0, 8, 24, 56, 64, 56, 24, 8, 0, sum 240).}
\NotesEnd
\VerseBi{20.15}{\SA{द्व्याद्याः} \SA{कोष्ठकवृद्ध्या} \SA{लघुसंख्यैकादिभाजिताः} \SA{प्राग्वत्} \SA{।}\\
\SA{विषमेष्वाद्यलघूनो} \SA{लघुभिर्मेरुः} \SA{समादीनाम्} \SA{॥}}{Begin with 2 cells and add 1 cell per row. Find the light-syllable counts by dividing by 1, 2, and so on, just as before. Reduce them in the odd cells by the preceding light-syllable counts. That gives the Meru by light syllables for equal meters and the rest.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{मेरुः} (\emph{Meru})}{Mount Meru, the sacred golden mountain at the center of the world in Indian cosmology (Amarakośa 1.1.117; Āryabhaṭīya 4.11), here naming the triangular/pyramidal number table (Pascal's triangle) of binomial coefficients.}
\NoteItem{Ink}{MATH}{\SA{द्व्याद्याः} \SA{कोष्ठकवृद्ध्या} \SA{लघुसंख्यैकादिभाजिताः} \SA{प्राग्वत्} \SA{विषमेष्वाद्यलघूनः} (\emph{Begin with 2 cells and add 1 cell per row. Find the light-syllable counts by dividing by 1, 2, and so on, just as before. Reduce them in the odd cells by the preceding light-syllable counts})}{Row n has n + 1 cells (starting at 2 cells for n = 1: 1, 1; then 1, 2, 1; 1, 3, 3, 1; ...), computed multiplicatively as C(n, r) = n(n - 1)...(n - r + 1) / (1 * 2 * ... * r) just as in 20.05; for half-equal and uneven meters, reduce the odd-numbered cells by the preceding unreduced row as in 20.14a.}
\NotesEnd
\VerseBi{20.16}{\SA{एकद्विकयोः} \SA{परतो} \SA{द्विसंगुणोऽनन्तराद्विरूपोऽधः} \SA{।}\\
\SA{वर्गपराद्योनोदलसमविषमाणां} \SA{ध्वजो} \SA{लघुभिः} \mbox{\SA{॥}~\SA{१६}~\SA{॥}}}{Start with 1 and 2, double each number onward, and below each entry write twice the one directly above minus 1. For half-equal and uneven meters, subtract the first entries after the square. That is the banner by light syllables.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ध्वजो} (\emph{the banner})}{Dhvaja (banner or flag, corresponding to patākā in later prosody), the flag-shaped combinatorial table giving serial numbers of meters in the prastāra grouped by light-syllable count.}
\NoteItem{Sea}{TERM}{\SA{एकद्विकयोः} (\emph{1 and 2})}{Restored from the 1497 MS and 1966 edition; the 1902 print (p. 369, read from the page image) had ungrammatical ekadvitayoḥ.}
\NoteItem{Sea}{TERM}{\SA{वर्गपराद्योनो} (\emph{subtract the first entries after the square})}{Restored from the 1497 MS (1966 vargāparādyono), matching vargaparaiḥ (``after the square'') in 20.17; the 1902 print (p. 369, read from the page image) had a dha/pa misprint vargadharādyono.}
\NoteItem{Ink}{MATH}{\SA{एकद्विकयोः} \SA{परतो} \SA{द्विसंगुणोऽनन्तराद्विरूपोऽधः} \SA{।} \SA{वर्गपराद्योनो} (\emph{Start with 1 and 2, double each number onward, and below each entry write twice the one directly above minus 1. For half-equal and uneven meters, subtract the first entries after the square})}{Doubling rightward from 1, 2 gives 1, 2, 4, 8, 16, ..., the first serial numbers of 0, 1, 2, 3, 4, ... light syllables; stepping down by 2y - 1 gives their last serial numbers (for n = 4: 1, 9, 13, 15, 16), and combining 2x from the left column with 2y - 1 from above generates every serial number with k light syllables. For half-equal (H = K) and uneven (H = K\textasciicircum{}2, the square), subtracting 1 up to H and the successive first entries 2, 4, 8, ... after H gives the exact reduced first serial numbers (e.g., 1, 3, 7, 15, 30, 60, 120 for half-equal n = 4).}
\NotesEnd
\VerseBi{20.17}{\SA{लघुसंख्यादौ} \SA{परतो} \SA{दलिताऽधोऽधश्च} \SA{शुध्यति} \SA{हृताद्यैः} \SA{।}\\
\SA{द्विगुणान्तैः} \SA{संशुद्धैर्वर्गपरैर्मन्दरो} \SA{लघुभिः} \mbox{\SA{॥}~\SA{१७}~\SA{॥}}}{Set the count of light-syllable meters at the beginning and halve it onward. Go down row by row and subtract the preceding divided entries as far as it clears. With the doubled last entries subtracted after the square, you get the Mandara by light syllables.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{मन्दरः} (\emph{Mandara})}{Mount Mandara, the sacred mountain of Indian mythology used as the churning rod, here naming the companion combinatorial table to Meru (20.15) and the banner (20.16).}
\NoteItem{Ink}{MATH}{\SA{लघुसंख्यादौ} \SA{परतो} \SA{दलिताऽधोऽधश्च} \SA{शुध्यति} \SA{हृताद्यैः} \SA{द्विगुणान्तैः} \SA{संशुद्धैर्वर्गपरैः} (\emph{Set the count of light-syllable meters at the beginning and halve it onward. Go down row by row and subtract the preceding divided entries as far as it clears. With the doubled last entries subtracted after the square})}{Generates the last serial numbers of each light-syllable class from the total count S downward (mirroring the banner, S + 1 - first): for equal n = 4 (S = 16), halving gives 16, 8, 4, 2, 1 and subtracting 1, 2, 4, 8 gives 16, 15, 13, 9, 1; for half-equal n = 4 (S = 240), halving while evenly divisible stops at 15 (240, 120, 60, 30, 15), and subtracting 2, 4, 8 followed by 15, 30, 60 gives 240, 238, 234, 226, 211, 181, 121.}
\NotesEnd
\VerseBi{20.18}{\SA{कृत्वाधोऽधः} \SA{कल्प्यान्येकाद्येकोत्तरानधस्तेषाम्} \SA{।}\\
\SA{स्वात्परतोऽन्यैक्यमधः} \SA{प्रस्ताराद्युक्तवदिहाद्यैः} \mbox{\SA{॥}~\SA{१८}~\SA{॥}}}{Set the arrangements one below another, and below them write the numbers from 1 upward with a common difference of 1. Below each entry, write the sum of the other entries after it. With the first entries here, prastāra and the rest work just as stated before.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{एकाद्येकोत्तरानधस्तेषाम्} \SA{स्वात्परतोऽन्यैक्यमधः} (\emph{write the numbers from 1 upward with a common difference of 1. Below each entry, write the sum of the other entries after it})}{Starting with n, n - 1, ..., 2, 1 and writing below each entry the sum of all entries after it builds Pascal's triangle by pure addition: e.g., from 5, 4, 3, 2, 1 come 10, 6, 3, 1; 10, 4, 1; 5, 1; 1, whose columns give C(m, k) for m = 1, ..., 5.}
\NotesEnd
\VerseBi{20.19}{\SA{गुरुषष्ट्यैका} \SA{विघटी} \SA{द्विगुणा} \SA{व्येकाङ्गुलानि} \SA{संख्याध्वा} \SA{।}\\
\SA{विंशतिरार्या} \SA{विंशश्छन्दश्चित्युत्तरोऽध्यायः} \mbox{\SA{॥}~\SA{१९}~\SA{॥}}}{Sixty heavy syllables make 1 vighaṭī. The writing space is twice the count less 1 digits. This is the twentieth chapter, the Supplement on the Stack of Meters, in 20 āryā verses.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{विघटी} (\emph{1 vighaṭī})}{A 60th of a ghaṭikā (= 1 vināḍikā = 6 prāṇas); restored from 1497 MS and 1966 (1902 printed nighaṭī).}
\NoteItem{Ink}{MATH}{\SA{द्विगुणा} \SA{व्येकाङ्गुलानि} \SA{संख्याध्वा} (\emph{The writing space is twice the count less 1 digits})}{The writing space (saṅkhyādhvā, matching adhvā in 20.06 and Piṅgala's Ṛk recension / Kedāra 6.9) is 2S - 1 digits; restored from 1497 MS folio 51v and 1966 (1902 printed dviguṇānyekāṃgulāni saṃkhyā syāt).}
\NoteItem{Sea}{TERM}{\SA{विंशतिरार्या} \SA{विंशश्छन्दश्चित्युत्तरोऽध्यायः} (\emph{This is the twentieth chapter, the Supplement on the Stack of Meters, in 20 āryā verses})}{Restored from 1497 MS and 1966, matching the 20 extant verses once 20.14a is restored (1902 printed drāviṃśatir āryāṇāṃ).}
\NoteItem{Sea}{TERM}{\SA{छन्दश्चित्युत्तरः} (\emph{the Supplement on the Stack of Meters})}{Chandas-citi-uttara, literally the supplement on the stacking/combinatorics of meters.}
\NotesEnd
\BGChapter{21}{CHAPTER 21}{\SA{गोल}}{Gola}{The Sphere}{Spherical cosmology, Meru and the poles, planetary orbits in yojanas, geometric explanations of the Sine table, epicycles, eclipses, and parallax, and building a rotating armillary sphere.}{Ch. 21 · The Sphere}
\VerseBi{21.1}{\SA{ग्रहनक्षत्रभ्रमणं} \SA{न} \SA{समं} \SA{सर्वत्र} \SA{भवति} \SA{भूस्थानाम्} \SA{।}\\
\SA{तद्विज्ञानं} \SA{गोलाद्यतस्ततो} \SA{गोलमभिधास्ये} \mbox{\SA{॥}~\SA{१}~\SA{॥}}}{For people on Earth, the circling of the planets and stars is not the same everywhere. Because you understand this from the sphere, I will explain the sphere.}
\VerseBi{21.2}{\SA{शशिबुधसितार्क}\allowbreak{}\SA{कुजगुरुशनि}\allowbreak{}\SA{कक्षावेष्टितो} \SA{भकक्षान्तः} \SA{।}\\
\SA{भूगोलः} \SA{सत्त्वानां} \SA{शुभाशुभैः} \SA{कर्मभिरुपात्तः} \mbox{\SA{॥}~\SA{२}~\SA{॥}}}{The globe of the Earth lies inside the orbit of the stars, surrounded by the orbits of the Moon, Mercury, Venus, the Sun, Mars, Jupiter, and Saturn. It is acquired through the good and bad deeds of living beings.}
\NotesBegin
\NoteItem{Sea}{TERM}{śubhāśubhaiḥ karmabhiḥ (\emph{good and bad deeds})}{karman: actions, good and bad, through which living beings acquire (upātta) their world}
\NotesEnd
\VerseBi{21.3}{\SA{खे} \SA{भूगोलस्तदुपरि} \SA{मेरौ} \SA{देवाः} \SA{स्थितास्तले} \SA{दैत्याः} \SA{।}\\
\SA{खे} \SA{भगणाक्षाग्रस्थावुपर्यधश्च} \SA{ध्रुवौ} \SA{तेषाम्} \mbox{\SA{॥}~\SA{३}~\SA{॥}}}{The globe of the Earth sits in empty space. On top of it, on Meru, live the shining ones, and at its bottom live the elder ones. Above and below them, in space at the two ends of the axis of the circle of stars, stand the two poles.}
\NotesBegin
\NoteItem{Sea}{TERM}{devāḥ (\emph{the shining ones})}{deva: the shining beings living on Meru at the north pole}
\NoteItem{Sea}{TERM}{daityāḥ (\emph{the elder ones})}{daitya: children of Diti, equivalent to asura (pūrvadevāḥ, earlier shining ones, also called suradviṣaḥ, opponents of the shining ones), living at the south pole}
\NotesEnd
\VerseBi{21.4}{\SA{ध्रुवयोर्बद्धं} \SA{सव्यगममराणां} \SA{क्षितिजसंस्थमुडुचक्रम्} \SA{।}\\
\SA{अपसव्यगमसुराणां} \SA{भ्रमति} \SA{प्रवहानिलाक्षिप्तम्} \mbox{\SA{॥}~\SA{४}~\SA{॥}}}{The wheel of the stars is fastened to the two poles and lies along the horizon. Driven by the Pravaha wind, it turns clockwise for the shining ones and counterclockwise for the elder ones.}
\NotesBegin
\NoteItem{Sea}{TERM}{amarāṇām (\emph{the shining ones})}{amara: the undying ones, synonym of deva and sura}
\NoteItem{Sea}{TERM}{asurāṇām (\emph{the elder ones})}{asura: the elder beings (pūrvadevāḥ, suradviṣaḥ) living at the south pole}
\NoteItem{Sea}{TERM}{savyagam; apasavyagam (\emph{clockwise; counterclockwise})}{savya here means moving left to right along the horizon (keeping Meru on the right, like walking clockwise around a shrine); apasavya is the reverse, right to left}
\NoteItem{Sea}{TERM}{pravahānila (\emph{the Pravaha wind})}{pravaha: the cosmic onward-driving wind that carries the sphere of stars westward each day}
\NotesEnd
\VerseBi{21.5}{\SA{अन्यत्र} \SA{सर्वतो} \SA{दिशमुन्नमति} \SA{भपञ्जरो} \SA{ध्रुवो} \SA{नमति} \SA{।}\\
\SA{लङ्कायामुडुचक्रं} \SA{पूर्वापरगं} \SA{ध्रुवौ} \SA{क्षितिजे} \mbox{\SA{॥}~\SA{५}~\SA{॥}}}{Elsewhere, in every direction, the cage of stars rises and the pole dips. At Laṅkā, the wheel of the stars moves from east to west, and both poles sit on the horizon.}
\NotesBegin
\NoteItem{Sea}{TERM}{bhapañjaraḥ (\emph{the cage of stars})}{literally star-cage: the spherical framework of circles carrying the stars}
\NoteItem{Ink}{MATH}{anyatra (\emph{Elsewhere})}{anywhere away from the poles (glossed meruto 'nyatra by Dvivedin, read from the page image), where the celestial equator tilts up from the horizon and the elevated pole drops from the zenith}
\NotesEnd
\VerseBi{21.6}{\SA{देवाः} \SA{सव्यगमसुराः} \SA{पश्यन्त्यपसव्यगं} \SA{रविं} \SA{क्षितिजे} \SA{।}\\
\SA{विषुवति} \SA{समपश्चिमगं} \SA{निरक्षदेशस्थिताः} \SA{पुरुषाः} \mbox{\SA{॥}~\SA{६}~\SA{॥}}}{At the equinox, the shining ones see the Sun move clockwise along the horizon, and the elder ones see it move counterclockwise. People living where the latitude is zero see it move due west.}
\NotesBegin
\NoteItem{Sea}{TERM}{devāḥ; asurāḥ (\emph{the shining ones; the elder ones})}{deva and asura: dwellers at the north and south poles}
\NotesEnd
\VerseBi{21.7}{\SA{सौम्यमपमण्डलार्धं} \SA{मेषाद्यं} \SA{सव्यगं} \SA{सदा} \SA{देवाः} \SA{।}\\
\SA{पश्यन्ति} \SA{तुलाद्यर्धं} \SA{दक्षिणमपसव्यगं} \SA{दैत्याः} \mbox{\SA{॥}~\SA{७}~\SA{॥}}}{The shining ones always see the northern half of the ecliptic, from Aries on, move clockwise. The elder ones always see the southern half, from Libra on, move counterclockwise.}
\NotesBegin
\NoteItem{Sea}{TERM}{devāḥ; daityāḥ (\emph{the shining ones; the elder ones})}{deva and daitya: dwellers at the north and south poles}
\NotesEnd
\VerseBi{21.8}{\SA{पश्यन्ति} \SA{देवदैत्या} \SA{रविवर्षार्धमुदितं} \SA{सकृत्} \SA{सूर्यम्} \SA{।}\\
\SA{शशिगाः} \SA{शशिमासार्धं} \SA{पितरो} \SA{भूस्था} \SA{नराः} \SA{स्वदिनम्} \mbox{\SA{॥}~\SA{८}~\SA{॥}}}{Once the Sun has risen, the shining ones and the elder ones see it for half a solar year. The ancestors on the Moon see it for half a lunar month, and people on Earth see it for their own daytime.}
\NotesBegin
\NoteItem{Sea}{TERM}{devadaityāḥ (\emph{the shining ones and the elder ones})}{deva and daitya: dwellers at the north and south poles}
\NoteItem{Sea}{TERM}{pitaraḥ (\emph{The ancestors})}{pitṛ: the ancestors, who live on the far side of the Moon and have one lunar month as their day and night}
\NotesEnd
\VerseBi{21.9}{\SA{भूपरिधितुर्यभागे} \SA{लङ्का} \SA{भूमस्तकात्} \SA{क्षितितलाच्च} \SA{।}\\
\SA{लङ्कोत्तरतोऽवन्ती} \SA{भूपरिधेः} \SA{पञ्चदशभागे} \mbox{\SA{॥}~\SA{९}~\SA{॥}}}{Laṅkā lies a quarter of the Earth's circumference from the top of the Earth and from its bottom. North of Laṅkā, at one-fifteenth of the Earth's circumference, lies Ujjayinī.}
\NotesBegin
\NoteItem{Sea}{TERM}{avantī (\emph{Ujjayinī})}{Avantī is another name for Ujjayinī, on the prime meridian}
\NoteItem{Ink}{MATH}{bhūparidheḥ pañcadaśabhāge (\emph{at one-fifteenth of the Earth's circumference})}{360 degrees divided by 15 gives 24 degrees N, Brahmagupta's latitude for Ujjayinī (actual latitude is about 23°11' N)}
\NotesEnd
\VerseBi{21.10}{\SA{अक्षांशकुपरिधि}\allowbreak{}\SA{वधान्मण्डलभा}\allowbreak{}\SA{गाप्तयोजनैर्विषुवत्} \SA{।}\\
\SA{नतभागयोजनैरेवमुपरि} \SA{सूर्योऽन्यदनुपातात्} \mbox{\SA{॥}~\SA{१०}~\SA{॥}}}{Multiply the degrees of latitude by the Earth's circumference and divide by the degrees in a circle. The equator lies that many yojanas away. Convert the degrees of zenith distance into yojanas in the same way, and the Sun stands overhead at that distance. Find everything else by proportion.}
\NotesBegin
\NoteItem{Sea}{TERM}{viṣuvat (\emph{The equator})}{viṣuvat literally means equinox, used here for the equinoctial line, the terrestrial equator}
\NotesEnd
\VerseBi{21.11}{\SA{अम्बरयोजनपरिधिः} \SA{शशिभगणाः} \SA{शून्यखखजिनाग्निगुणाः} \SA{३२४०००} \SA{।}\\
\SA{यस्य} \SA{भगणैर्विभक्ता}- \SA{स्तत्कक्षाऽर्को} \SA{भषष्ट्यंशः} \mbox{\SA{॥}~\SA{११}~\SA{॥}}}{The circumference of the sky in yojanas is the Moon's revolutions multiplied by 324,000. Divide that by any planet's revolutions to get its orbit. The Sun's orbit is one-sixtieth of the orbit of the stars.}
\NotesBegin
\NoteItem{Sea}{TERM}{śūnyakhakhajināgni (\emph{324,000})}{bhūtasaṃkhyā read right to left: zero (0), sky (0), sky (0), Jinas (24), fires (3) = 324,000 yojanas, the Moon's orbit}
\NotesEnd
\VerseBi{21.12}{\SA{भपरिधिसमानि} \SA{षष्ट्या} \SA{खपरिधितुल्यानि} \SA{कल्परविवर्षैः} \SA{।}\\
\SA{गच्छन्ति} \SA{योजनानि} \SA{ग्रहाः} \SA{स्वकक्षासु} \SA{तुल्यानि} \mbox{\SA{॥}~\SA{१२}~\SA{॥}}}{Along their own orbits, the planets travel equal numbers of yojanas. In 60 solar years they travel as many yojanas as the circumference of the stars, and in the solar years of a kalpa they travel as many as the circumference of the sky.}
\VerseBi{21.13}{\SA{भगणस्याधः} \SA{शनिगुरुभूमिज}\allowbreak{}\SA{रविशुक्रसौम्य}\allowbreak{}\SA{चन्द्राणाम्} \SA{।}\\
\SA{कक्षाः} \SA{क्रमेण} \SA{शीघ्राः} \SA{शनैश्चराद्याः} \SA{कलाभुक्त्या} \mbox{\SA{॥}~\SA{१३}~\SA{॥}}}{Below the circle of stars lie the orbits of Saturn, Jupiter, Mars, the Sun, Venus, Mercury, and the Moon, in that order. Starting from Saturn, they grow faster in their daily motion in minutes.}
\VerseBi{21.14}{\SA{लघवोऽल्पे} \SA{राश्यंशा} \SA{महति} \SA{महान्तोऽल्पवृत्तमल्पेन} \SA{।}\\
\SA{पूरयतीन्दुर्महता} \SA{कालेन} \SA{महच्छनैश्चारी} \mbox{\SA{॥}~\SA{१४}~\SA{॥}}}{On a small circle the signs and degrees are small, and on a large one they are large. The Moon completes its small circle in a short time, while Saturn completes its large circle in a long time.}
\VerseBi{21.15}{\SA{यन्मूलं} \SA{तद्व्यासो} \SA{मण्डललिप्ताकृतेर्दशहृतायाः} \SA{।}\\
\SA{तस्यार्धं} \SA{व्यासार्धं} \SA{योजनकर्णप्रमाणार्थम्} \mbox{\SA{॥}~\SA{१५}~\SA{॥}}}{Square the minutes in a circle, divide by 10, and take the square root. That is the diameter. Half of it is the Radius used to measure the hypotenuse in yojanas.}
\NotesBegin
\NoteItem{Ink}{MATH}{maṇḍalaliptākṛter daśahṛtāyāḥ (\emph{Square the minutes in a circle, divide by 10, and take the square root})}{uses Brahmagupta's fine value pi = sqrt(10), giving diameter sqrt(21,600\textasciicircum{}2 / 10) = 6,830.52 minutes and Radius 3,415.26 minutes for yojana distances in 21.31}
\NotesEnd
\VerseBi{21.16}{\SA{भगणकलाव्यासार्धं} \SA{भवति} \SA{कलाभिर्यतो} \SA{न} \SA{सकलाभिः} \SA{।}\\
\SA{ज्यार्धानि} \SA{न} \SA{स्फुटानि} \SA{च} \SA{ततः} \SA{कृतं} \SA{व्यासदलमन्यत्} \mbox{\SA{॥}~\SA{१६}~\SA{॥}}}{Because the Radius of the minutes in a revolution does not come out in whole minutes, and the Sines are not exact, I chose another Radius.}
\NotesBegin
\NoteItem{Ink}{MATH}{vyāsadalam anyat (\emph{another Radius})}{because 21,600 / (2*sqrt(10)) = 3,415.26 is not a whole number of minutes, Brahmagupta adopts R = 3,270 for his Sine table in Chapter 2}
\NotesEnd
\VerseBi{21.17}{\SA{राश्यष्टांशेष्वङ्कान्} \SA{पदसन्धिभ्यः} \SA{क्रमोत्क्रमात्} \SA{कृत्वा} \SA{।}\\
\SA{बध्नीयात्} \SA{सूत्राणि} \SA{द्वयोर्द्वयोर्ज्यास्तदर्धानि} \mbox{\SA{॥}~\SA{१७}~\SA{॥}}}{Make marks at every eighth of a sign, going forward and backward from the quadrant junctions, and tie strings between each matching pair. Those strings are the chords, and their halves}
\VerseBi{21.18}{\SA{ज्यार्धानि} \SA{ज्यार्धानां} \SA{ज्याखण्डान्यन्तराणि} \SA{तान्येव} \SA{।}\\
\SA{व्यस्तान्यन्त्यादथवेषुरुत्क्रमज्या} \SA{धनुस्ताभ्याम्} \mbox{\SA{॥}~\SA{१८}~\SA{॥}}}{are the Sines. The differences between the Sines are the Sine differences. Those very differences, taken in reverse from the last, give the Versed Sine, or the arrow is the Versed Sine. From those two you find the arc.}
\NotesBegin
\NoteItem{Sea}{TERM}{jyārdhāni (\emph{the Sines})}{jyārdha literally means half-chord; half of a full chord of arc 2A is Sin(A)}
\NoteItem{Ink}{MATH}{tāny eva vyastāny antyād athaveṣur utkramajyā (\emph{Those very differences, taken in reverse from the last, give the Versed Sine, or the arrow is the Versed Sine})}{summing the Sine differences in reverse from the 24th gives Versin(A\_k) = R - Cos(A\_k), geometrically the arrow (iṣu) from the chord midpoint to the arc}
\NotesEnd
\VerseBi{21.19}{\SA{एकद्वित्रिगुणाया} \SA{व्यासार्धकृतेः} \SA{पृथक्} \SA{चतुर्थेभ्यः} \SA{।}\\
\SA{मूलान्यष्टद्वादश}\allowbreak{}\SA{षोडशखण्डान्यतोऽन्यानि} \mbox{\SA{॥}~\SA{१९}~\SA{॥}}}{Multiply the square of the Radius separately by 1, 2, and 3, take a quarter of each, and take their square roots. Those are the Sines of 8, 12, and 16 parts. From them come the rest.}
\VerseBi{21.20}{\SA{तुल्यक्रमोत्क्रमज्या}\allowbreak{}\SA{समखण्डकव}\allowbreak{}\SA{र्गयुतिचतुर्भागम्} \SA{।}\\
\SA{प्रोह्यानष्टं} \SA{व्यासार्धवर्गतस्तत्पदे} \SA{प्रथमम्} \mbox{\SA{॥}~\SA{२०}~\SA{॥}}}{Take the matching direct Sine and Versed Sine of an even number of parts, add their squares, and take a quarter of the sum. Keep that quantity intact and subtract it from the square of the Radius. Take the square root of that quantity and of the remainder. The first}
\NotesBegin
\NoteItem{Ink}{MATH}{tulyakramotkramajyāsamakhaṇḍakavargayuticaturbhāgam (\emph{add their squares, and take a quarter of the sum})}{(Sin\textasciicircum{}2(2A) + Versin\textasciicircum{}2(2A)) / 4 = Sin\textasciicircum{}2(A), and R\textasciicircum{}2 - Sin\textasciicircum{}2(A) = Sin\textasciicircum{}2(90° - A), yielding both Sin(m) and Sin(24 - m) from an even entry 2m}
\NotesEnd
\VerseBi{21.21}{\SA{तद्दलखण्डानि} \SA{तदूनजिनसमानि} \SA{द्वितीयमुत्पत्तौ} \SA{।}\\
\SA{कृतयमलैकदिगीशेषुसप्तरसगुणनवादीनाम्} \mbox{\SA{॥}~\SA{२१}~\SA{॥}}}{is the Sine of half that number of parts, and the second is the Sine of 24 minus that half, to generate the Sines of 4, 2, 1, 10, 11, 5, 7, 6, 3, 9, and the rest.}
\NotesBegin
\NoteItem{Sea}{TERM}{jina (\emph{24})}{bhūtasaṃkhyā: the 24 Jinas (Tīrthaṅkaras), the number of Sine parts in a quadrant}
\NoteItem{Sea}{TERM}{kṛtayamalaikadigīśeṣusaptarasaguṇanava (\emph{4, 2, 1, 10, 11, 5, 7, 6, 3, 9})}{bhūtasaṃkhyā list of single indices: Kṛta yuga (4), twins (2), one (1), directions (10), forms of Śiva (11), arrows (5), seven (7), tastes (6), qualities (3), nine (9)}
\NoteItem{Ink}{MATH}{kṛtayamalaikadigīśeṣusaptarasaguṇanavādīnām (\emph{4, 2, 1, 10, 11, 5, 7, 6, 3, 9, and the rest})}{starting from 8, 12, 16 (21.19) and 24 (R), halving and complementing against 24 in this order generates all remaining 20 Sines: (4,20), (2,22), (1,23), (10,14), (11,13), (5,19), (7,17), (6,18), (3,21), (9,15)}
\NotesEnd
\VerseBi{21.22}{\SA{एवं} \SA{जीवाखण्डान्यल्पानि} \SA{बहूनि} \SA{वाऽऽद्यखण्डानि} \SA{।}\\
\SA{ज्यार्धानि} \SA{वृत्तपरिधेः} \SA{षष्ठचतुर्थत्रिभागानाम्} \mbox{\SA{॥}~\SA{२२}~\SA{॥}}}{In this way you can find fewer or more Sine parts. The starting parts are the half-chords of a sixth, a quarter, and a third of the circle's circumference.}
\NotesBegin
\NoteItem{Ink}{MATH}{jyārdhāni vṛttaparidheḥ ṣaṣṭhacaturthatribhāgānām (\emph{the half-chords of a sixth, a quarter, and a third of the circle's circumference})}{half-chords of 60°, 90°, and 120° equal Sin(30°), Sin(45°), and Sin(60°), the 8th, 12th, and 16th Sines of 21.19}
\NotesEnd
\VerseBi{21.23}{\SA{उत्क्रमसमखण्डगुणाद्व्यासादथवा} \SA{चतुर्थभागाद्यम्} \SA{।}\\
\SA{कृत्वोक्तखण्डकानि} \SA{ज्यार्धानयनं} \SA{न} \SA{लघ्वस्मात्} \mbox{\SA{॥}~\SA{२३}~\SA{॥}}}{Or multiply the diameter by the Versed Sine of an even number of parts, take a quarter, and follow the rest of the same steps to get the parts just stated. There is no simpler way to find the Sines than this.}
\NotesBegin
\NoteItem{Ink}{MATH}{utkramasamakhaṇḍaguṇād vyāsād (\emph{multiply the diameter by the Versed Sine of an even number of parts})}{uses 2R * Versin(2A) / 4 = R * Versin(2A) / 2 = Sin\textasciicircum{}2(A), avoiding two squarings}
\NotesEnd
\VerseBi{21.24}{\SA{कक्षामण्डलमध्यं} \SA{भूमध्ये} \SA{मध्यमः} \SA{स्वकक्षायाम्} \SA{।}\\
\SA{अनुलोमं} \SA{मन्दोच्चात्} \SA{प्रतिलोमं} \SA{भ्रमति} \SA{शीघ्रोच्चात्} \mbox{\SA{॥}~\SA{२४}~\SA{॥}}}{The center of the orbit circle is at the center of the Earth. On its own orbit, the mean planet revolves forward from the slow apogee and backward from the fast apogee.}
\VerseBi{21.25}{\SA{नीचोच्चवृत्तमध्यं} \SA{मध्ये} \SA{तद्भ्रमति} \SA{मध्यगः} \SA{स्वोच्चात्} \SA{।}\\
\SA{तत्परिधौ} \SA{प्रतिलोमं} \SA{मन्दोच्चाद्भ्रमति} \SA{शीघ्रोच्चात्} \mbox{\SA{॥}~\SA{२५}~\SA{॥}}}{The center of the epicycle sits at the mean planet and revolves. On its circumference, from its own apogee, the planet moves at the mean rate, backward for the slow apogee and, for the fast apogee,}
\NotesBegin
\NoteItem{Ink}{MATH}{madhyagaḥ svoccāt tatparidhau (\emph{On its circumference, from its own apogee, the planet moves at the mean rate})}{the planet moves along the epicycle from the epicycle's own highest point (svocca) at the same angular rate as the mean anomaly, keeping its epicycle radius parallel to the apogee line}
\NotesEnd
\VerseBi{21.26}{\SA{अनुलोमं} \SA{मध्यसमं} \SA{भूस्थः} \SA{पश्यति} \SA{यतो} \SA{न} \SA{कक्षायाम्} \SA{।}\\
\SA{स्पष्टं} \SA{तन्मध्यान्तरमृणं} \SA{धनं} \SA{वा} \SA{ग्रहे} \SA{मध्ये} \mbox{\SA{॥}~\SA{२६}~\SA{॥}}}{forward. Because an observer on Earth does not see the true planet on the orbit at the same place as the mean planet, the difference between it and the mean planet is negative or positive for the mean planet.}
\NotesBegin
\NoteItem{Sea}{TERM}{ṛṇaṃ dhanaṃ vā (\emph{negative or positive})}{ṛṇa (literally debt) = negative, subtracted; dhana (literally wealth) = positive, added}
\NotesEnd
\VerseBi{21.27}{\SA{कोटिफलं} \SA{व्यासार्धात्} \SA{पदयोराद्यन्तयोर्भवत्युपरि} \SA{।}\\
\SA{द्वितृतीययोर्यतोऽधस्तद्युक्तोनं} \SA{ततः} \SA{कोटिः} \mbox{\SA{॥}~\SA{२७}~\SA{॥}}}{Because the upright result lies above the Radius in the first and last quadrants and below it in the second and third, add it to the Radius or subtract it from the Radius to get the upright.}
\VerseBi{21.28}{\SA{कर्णस्तद्भुजफलकृतिसंयोगपदं} \SA{तदुद्धृता} \SA{त्रिज्या} \SA{।}\\
\SA{भुजफलगुणिताप्तधनुर्गणितेनैवं} \SA{फलं} \SA{शीघ्रे} \mbox{\SA{॥}~\SA{२८}~\SA{॥}}}{The square root of the sum of the squares of that upright and the base result is the hypotenuse. Multiply the Radius by the base result, divide by the hypotenuse, and take the arc of the quotient. By calculation, that gives the fast correction.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{तद्भुजफल} (\emph{that upright and the base result})}{Restored from the 1497 MS and 1966 edition (matching bhujaphala in the second half); the 1902 print (1902 print (Chicago copy) p. 193, read from the page image) omitted the vowel sign u (tadbhajaphala).}
\NotesEnd
\VerseBi{21.29}{\SA{त्रिज्याभक्तः} \SA{कर्णः} \SA{परिधिगुणो} \SA{बाहुकोटिगुणकारः} \SA{।}\\
\SA{असकृन्मान्दे} \SA{तत्} \SA{फलमाद्यसमं} \SA{नात्र} \SA{कर्णोऽस्मात्} \mbox{\SA{॥}~\SA{२९}~\SA{॥}}}{Divide the hypotenuse by the Radius and multiply by the epicycle to get the multiplier for the base and the upright. When you repeat this for the slow correction, that correction comes out equal to the first one. For that reason, we do not use the hypotenuse here.}
\NotesBegin
\NoteItem{Ink}{MATH}{asakṛn mānde tat phalam ādyasamaṃ nātra karṇo 'smāt (\emph{When you repeat this for the slow correction, that correction comes out equal to the first one. For that reason, we do not use the hypotenuse here.})}{with a slow epicycle scaled by K/R, Sin(correction) = (R/K) * (K/R) * bhujaphala\_0 = bhujaphala\_0, so the hypotenuse K cancels identically at convergence}
\NotesEnd
\VerseBi{21.30}{\SA{प्रतिपादनार्थमुच्चं} \SA{प्रकल्पितं} \SA{ग्रहगतेस्तथा} \SA{पातः} \SA{।}\\
\SA{भुक्तेरूनाधिकता} \SA{मानस्य} \SA{च} \SA{भवति} \SA{कर्णवशात्} \mbox{\SA{॥}~\SA{३०}~\SA{॥}}}{The apogee is devised to explain the motion of a planet, and so is the node. The decrease and increase in daily motion and in diameter depend on the hypotenuse.}
\VerseBi{21.31}{\SA{कक्षा} \SA{व्यासार्धगुणा} \SA{मण्डललिप्ताविभाजिता} \SA{कर्णः} \SA{।}\\
\SA{स्वकलाकर्णेन} \SA{गुणः} \SA{कर्णस्त्रिज्याहृतः} \SA{स्पष्टः} \mbox{\SA{॥}~\SA{३१}~\SA{॥}}}{Multiply the orbit by the Radius and divide by the minutes in a circle to get the hypotenuse. Multiply that hypotenuse by the planet's own hypotenuse in minutes and divide by the Radius to get the true hypotenuse.}
\NotesBegin
\NoteItem{Ink}{MATH}{vyāsārdhaguṇā ... trijyāhṛtaḥ (\emph{Multiply the orbit by the Radius ... divide by the Radius})}{first Radius is 21,600 / (2*sqrt(10)) from 21.15 giving mean yojana distance C / (2*sqrt(10)); second Radius is the tabular Radius (3,270) to which the planet's hypotenuse in minutes belongs}
\NotesEnd
\VerseBi{21.32}{\SA{मृद्दहनजलमयानां} \SA{विष्कम्भो} \SA{योजनैः} \SA{क्विनेन्दूनाम्} \SA{।}\\
\SA{शशिवसुतिथिभि}-\SA{१५८१} \SA{र्यमप}- \SA{क्षशररसैः} \SA{६५२२} \SA{शून्यवसुवेदैः} \SA{४८०} \mbox{\SA{॥}~\SA{३२}~\SA{॥}}}{The Earth is made of earth, the Sun of fire, and the Moon of water. Their diameters in yojanas are 1,581, 6,522, and 480.}
\NotesBegin
\NoteItem{Sea}{TERM}{śaśivasutithibhiḥ (\emph{1,581})}{bhūtasaṃkhyā read right to left: moon (1), Vasus (8), lunar days (15) = 1,581 yojanas (5,000 / sqrt(10) = 1,581.14)}
\NoteItem{Sea}{TERM}{yamapakṣaśararasaiḥ (\emph{6,522})}{bhūtasaṃkhyā read right to left: twins (2), half-months (2), arrows (5), tastes (6) = 6,522 yojanas}
\NoteItem{Sea}{TERM}{śūnyavasuvedaiḥ (\emph{480})}{bhūtasaṃkhyā read right to left: zero (0), Vasus (8), Vedas (4) = 480 yojanas (at 15 yojanas per minute on the Moon's 324,000-yojana orbit, 480 / 15 = 32 minutes)}
\NotesEnd
\VerseBi{21.33}{\SA{क्वर्कव्यासान्तरगु}\allowbreak{}\SA{णमिन्दुस्फुटक}\allowbreak{}\SA{र्णमर्ककर्णहृतम्} \SA{।}\\
\SA{प्रोह्य} \SA{भुवो} \SA{भूच्छाया} \SA{विष्कम्भश्चन्द्रकक्षायाम्} \mbox{\SA{॥}~\SA{३३}~\SA{॥}}}{Multiply the Moon's true hypotenuse by the difference between the diameters of the Earth and the Sun, divide by the Sun's hypotenuse, and subtract that from the Earth's diameter. The result is the diameter of the Earth's shadow at the Moon's orbit.}
\VerseBi{21.34}{\SA{तद्गुणितं} \SA{व्यासार्धं} \SA{शशिकर्णहृतं} \SA{तमःप्रमाणकलाः} \SA{।}\\
\SA{एवं} \SA{त्रिज्या} \SA{रविशशिविष्कम्भगुणा} \SA{स्वकर्णहृता} \mbox{\SA{॥}~\SA{३४}~\SA{॥}}}{Multiply the Radius by that diameter and divide by the Moon's hypotenuse to get the measure of the shadow in minutes. In the same way, multiply the Radius by the diameter of the Sun or the Moon and divide by its own hypotenuse.}
\NotesBegin
\NoteItem{Sea}{TERM}{tamaḥpramāṇakalāḥ (\emph{the measure of the shadow in minutes})}{tamas: literally the darkness, used here for the Earth's shadow disk}
\NoteItem{Ink}{MATH}{vyāsārdhaṃ ... trijyā (\emph{the Radius ... the Radius})}{both vyāsārdha and trijyā here are the minute-circle Radius 21,600 / (2*sqrt(10)) = 3,415.26 from 21.15 (matching the first half of 21.31), giving mean angular diameters of 32.00' for the Moon, 32.52' for the Sun, and 80.76' for the Earth's shadow}
\NotesEnd
\VerseBi{21.35}{\SA{भूच्छायेन्दुं} \SA{चन्द्रः} \SA{सूर्यं} \SA{छादयति} \SA{मानयोगार्धात्} \SA{।}\\
\SA{विक्षेपो} \SA{यद्यूनः} \SA{शुक्लेतरपञ्चदश्यन्ते} \mbox{\SA{॥}~\SA{३५}~\SA{॥}}}{If the latitude is less than half the sum of their diameters, the Earth's shadow covers the Moon at the end of the fifteenth lunar day of the bright half month, and the Moon covers the Sun at the end of the fifteenth lunar day of the dark half month.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{विक्षेपो} (\emph{latitude})}{1902 print lacks the vowel sign e above kṣa (printed vikṣapo, read from the page image; emended to vikṣepo in the restored text and confirmed by Dvivedin's commentary, 1497 MS, 1966 edition, and metre)}
\NoteItem{Ink}{MATH}{vikṣepo yady ūnaḥ (\emph{If the latitude is less})}{for a solar eclipse, the Moon's apparent latitude after parallax (avanati) must be used rather than its true geocentric latitude}
\NotesEnd
\VerseBi{21.36}{\SA{महदिन्दोरावरणं} \SA{कुण्ठविषाणो} \SA{यतोऽर्धसञ्छन्नः} \SA{।}\\
\SA{अर्धच्छन्नो} \SA{भानुस्तीक्ष्णविषाणस्ततोऽस्याल्पम्} \mbox{\SA{॥}~\SA{३६}~\SA{॥}}}{What covers the Moon is large, because when the Moon is half covered its horns are blunt. When the Sun is half covered its horns are sharp, so what covers the Sun is small.}
\VerseBi{21.37}{\SA{यदि} \SA{राहुः} \SA{प्राग्भागादिन्दुं} \SA{छादयति} \SA{किं} \SA{तथा} \SA{नार्कम्} \SA{।}\\
\SA{स्थित्यर्धं} \SA{महदिन्दोर्यथा} \SA{तथा} \SA{किं} \SA{न} \SA{सूर्यस्य} \mbox{\SA{॥}~\SA{३७}~\SA{॥}}}{If Rāhu covers the Moon from the eastern side, why does he not cover the Sun in the same way? Why is the half-duration not as long for the Sun as it is for the Moon?}
\VerseBi{21.38}{\SA{किं} \SA{प्रतिविषयं} \SA{सूर्यो} \SA{राहुश्चान्यो} \SA{यतो} \SA{रविग्रहणे} \SA{।}\\
\SA{ग्रासान्यत्वं} \SA{न} \SA{ततो} \SA{राहुकृतं} \SA{ग्रहणमर्केन्द्वोः} \mbox{\SA{॥}~\SA{३८}~\SA{॥}}}{Is there a different Sun and a different Rāhu in each region, since the bite differs in an eclipse of the Sun? So eclipses of the Sun and Moon are not caused by Rāhu.}
\VerseBi{21.39}{\SA{एवं} \SA{वराहमिहिरश्री}\allowbreak{}\SA{षेणार्यभटवि}\allowbreak{}\SA{ष्णुचन्द्राद्यैः} \SA{।}\\
\SA{लोकविरुद्धमभिहितं} \SA{वेदस्मृतिसंहिताबाह्यम्} \mbox{\SA{॥}~\SA{३९}~\SA{॥}}}{In this way Varāhamihira, Śrīṣeṇa, Āryabhaṭa, Viṣṇucandra, and others have said what goes against common understanding and falls outside the Veda, the remembered teachings, and the collections.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{वेदस्मृतिसंहिता} (\emph{the Veda, the remembered teachings, and the collections})}{Sanskrit veda, smṛti (literally ``what is remembered'', traditional law and lore), and saṃhitā (compendia of omens and sky lore); the printed text spells bāhyam as vāhyam with v for b.}
\NotesEnd
\VerseBi{21.40}{\SA{यद्येवं} \SA{ग्रहणफलं} \SA{गर्गाद्यैः} \SA{संहितासु} \SA{यदभिहितम्} \SA{।}\\
\SA{तदभावे} \SA{होमजपस्नानादिफलस्य} \SA{चाभावः} \mbox{\SA{॥}~\SA{४०}~\SA{॥}}}{If that is so, the eclipse effects that Garga and others taught in the collections come to nothing, and without them there is no fruit from fire offerings, mantra recitation, bathing, and the like either.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{संहितासु} (\emph{in the collections})}{Sanskrit saṃhitā, classical compendia of omens and sky lore such as that of Garga.}
\NoteItem{Sea}{TERM}{\SA{होमजपस्नानादि} (\emph{fire offerings, mantra recitation, bathing, and the like})}{Sanskrit homa (sacred fire offerings), japa (repeated recitation of mantras), and snāna (ritual bathing), practices prescribed during eclipses.}
\NoteItem{Sea}{TERM}{\SA{तदभावे} (\emph{without them})}{Literally ``in the absence of that'' (picking up grahaṇaphala, the eclipse effects of line 1); Dvivedin (1902, p. 381, read from the page image) glosses tadabhāve as rāhukṛtagrahaṇābhāve (``in the absence of a Rāhu-caused eclipse'').}
\NotesEnd
\VerseBi{21.41}{\SA{राहुकृतं} \SA{ग्रहणद्वयमागोपालाङ्गनादिसिद्धमिदम्} \SA{।}\\
\SA{बहुफलमिदमपि} \SA{सिद्धं} \SA{जपहोमस्नानफलमत्र} \mbox{\SA{॥}~\SA{४१}~\SA{॥}}}{It is established, down to cowherds, women, and the like, that both eclipses are caused by Rāhu. It is also established that they bring many effects, and that mantra recitation, fire offerings, and bathing bear fruit during them.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{आगोपालाङ्गनादि} (\emph{down to cowherds, women, and the like})}{Traditional Sanskrit idiom āgopālāṅganādi, meaning universally known to all ordinary people, not only scholars.}
\NotesEnd
\VerseBi{21.42}{\SA{स्मृतिषूक्तं} \SA{न} \SA{स्नानं} \SA{राहोरन्यत्र} \SA{दर्शनाद्रात्रौ} \SA{।}\\
\SA{राहुग्रस्ते} \SA{सूर्ये} \SA{सर्वं} \SA{गङ्गासमं} \SA{तोयम्} \mbox{\SA{॥}~\SA{४२}~\SA{॥}}}{The remembered teachings say, ``There is no bathing at night except when Rāhu is seen. When Rāhu seizes the Sun, all water is equal to the Gaṅgā.''}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{स्मृतिषु} (\emph{The remembered teachings})}{Sanskrit smṛti, traditional law texts governing ritual conduct such as eclipse bathing.}
\NoteItem{Sea}{TERM}{\SA{गङ्गासमम्} (\emph{equal to the Gaṅgā})}{The sacred river Gaṅgā (Ganges); traditional smṛti teaching holds that all water becomes as purifying as the Gaṅgā during a solar eclipse.}
\NotesEnd
\VerseBi{21.43}{\SA{स्वर्भानुरासुरिरिनं} \SA{तमसा} \SA{विव्याध} \SA{वेदवाक्यमिदम्} \SA{।}\\
\SA{श्रुतिसंहितास्मृतीनां} \SA{भवति} \SA{यथैक्यं} \SA{तदुक्तिरतः} \mbox{\SA{॥}~\SA{४३}~\SA{॥}}}{``Svarbhānu, of the elder ones, pierced the Sun with darkness.'' This is a saying of the Veda. So I now tell how the Veda, the collections, and the remembered teachings agree.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{आसुरिः} (\emph{of the elder ones})}{Sanskrit āsuriḥ (from asura, ``the elder ones'', also called suradviṣaḥ, enemies of the shining ones, in the tradition); Dvivedin (1902, p. 382, read from the page image) identifies the Vedic line as the Mādhyandinī śruti (``svarbhānur ha vā āsuriḥ sūryaṃ tamasā vivyādha'', Śatapatha Brāhmaṇa 5.3.2.2, parallel to Ṛgveda 5.40.5).}
\NoteItem{Sea}{TERM}{\SA{तमसा} (\emph{darkness})}{Sanskrit tamas, darkness or shadow; in the Mādhyandinī śruti (Śatapatha Brāhmaṇa 5.3.2.2, cited by Dvivedin 1902, p. 382, read from the page image; parallel in Ṛgveda 5.40.5) Svarbhānu pierces the Sun with darkness.}
\NoteItem{Sea}{TERM}{\SA{श्रुतिसंहितास्मृतीनाम्} (\emph{the Veda, the collections, and the remembered teachings})}{Sanskrit śruti (literally ``what was heard'', the Veda), saṃhitā (collections of sky lore), and smṛti (remembered teachings).}
\NotesEnd
\VerseBi{21.44}{\SA{राहुस्तच्छादयति} \SA{प्रविशति} \SA{यच्छुक्लपञ्चदश्यन्ते} \SA{।}\\
\SA{भूछायातमसीन्दोर्वरप्रदानात्} \SA{कमलजस्य} \mbox{\SA{॥}~\SA{४४}~\SA{॥}}}{By Brahmā's gift of a boon, Rāhu covers whatever part of the Moon enters the darkness of the Earth's shadow at the end of the fifteenth lunar day of the bright half month.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{भूछायातमसि} (\emph{the darkness of the Earth's shadow})}{Sanskrit tamas, darkness or shadow, here combined with bhūchāyā (the Earth's shadow).}
\NoteItem{Sea}{TERM}{\SA{कमलजस्य} (\emph{Brahmā's})}{Sanskrit kamalaja, literally ``the lotus-born'', a name of Brahmā (1902 print p. 382, read from the page image, has the synonym kamalayoneḥ; 1497 MS and 1966 have kamalajasya).}
\NotesEnd
\VerseBi{21.45}{\SA{चन्द्रोऽम्वुमयोऽधःस्थो} \SA{यदग्निमयभास्करस्य} \SA{मासान्ते} \SA{।}\\
\SA{छादयति} \SA{शमिततापो} \SA{राहुश्छादयति} \SA{तत्} \SA{सवितुः} \mbox{\SA{॥}~\SA{४५}~\SA{॥}}}{At the end of the month, the Moon, made of water, stands below the Sun, made of fire, and quenches its heat. Whatever part of it the Moon covers, Rāhu covers that part of the Sun.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{मासान्ते} (\emph{At the end of the month})}{The end of the amānta lunar month, i.e., the new moon (amāvāsyā), when solar eclipses occur; the printed text spells ambumayaḥ as amvumayaḥ.}
\NotesEnd
\VerseBi{21.46}{\SA{भूछायाव्याससमः} \SA{शशिकक्षायां} \SA{स्थितः} \SA{शशिग्रहणे} \SA{।}\\
\SA{राहुश्छादयतीन्दुं} \SA{सूर्यग्रहणेऽर्कमिन्दुसमः} \mbox{\SA{॥}~\SA{४६}~\SA{॥}}}{Rāhu stands in the Moon's orbit. In an eclipse of the Moon, equal in diameter to the Earth's shadow, he covers the Moon. In an eclipse of the Sun, equal to the Moon, he covers the Sun.}
\VerseBi{21.47}{\SA{यत्} \SA{तदधिकं} \SA{तमोमयराहुव्यासस्य} \SA{सूर्यदृष्टत्वात्} \SA{।}\\
\SA{नश्यति} \SA{भूछायेन्द्वोर्व्याससमोऽस्माद्भवति} \SA{राहुः} \mbox{\SA{॥}~\SA{४७}~\SA{॥}}}{Rāhu is made of darkness, and whatever part of his diameter exceeds that vanishes because the Sun sees it. For this reason Rāhu becomes equal in diameter to the Earth's shadow or the Moon.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{तमोमय} (\emph{made of darkness})}{Sanskrit tamomaya, composed of tamas (darkness).}
\NoteItem{Ink}{MATH}{\SA{सूर्यदृष्टत्वात्} ... \SA{भूछायेन्द्वोर्व्याससमः} (\emph{because the Sun sees it ... equal in diameter to the Earth's shadow or the Moon})}{Brahmagupta's own reconciliation of Vedic and smṛti authority with geometric astronomy: Rāhu is the real agent of eclipses, yet because the Sun's light destroys whatever dark part of Rāhu extends beyond the Earth's shadow or the Moon (Dvivedin 1902, p. 383, read from the page image: tattejasā naśyati), geometric eclipse calculations using the shadow and Moon diameters remain exact.}
\NotesEnd
\VerseBi{21.48}{\SA{भूछायेन्दुमतो} \SA{हि} \SA{ग्रहणे} \SA{छादयति} \SA{नार्कमिन्दुर्वा} \SA{।}\\
\SA{तत्स्थस्तद्व्याससमो} \SA{राहुश्छादयति} \SA{शशिसूर्यौ} \mbox{\SA{॥}~\SA{४८}~\SA{॥}}}{So in an eclipse, the Earth's shadow does not cover the Moon, nor does the Moon cover the Sun. Rāhu stands in their place, equal in diameter to them, and covers the Moon and the Sun.}
\VerseBi{21.49}{\SA{प्राच्यपरं} \SA{सममण्डलमन्यद्याम्योत्तरं} \SA{क्षितिजमन्यत्} \SA{।}\\
\SA{परिकरवत्} \SA{तन्मध्ये} \SA{भूगोलस्तत्स्थितद्रष्टुः} \mbox{\SA{॥}~\SA{४९}~\SA{॥}}}{The east-west circle is the prime vertical. Another is the south-north meridian. Another is the horizon, like a girdle. At their center is the globe of the Earth, for the observer standing on it.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{परिकरवत्} (\emph{like a girdle})}{Sanskrit parikaravat, like a waistband or belt, describing how the horizon ring encircles the sphere horizontally.}
\NotesEnd
\VerseBi{21.50}{\SA{पूर्वापरयोर्लग्नं} \SA{याम्योत्तरयोर्नतोन्नतं} \SA{क्षितिजात्} \SA{।}\\
\SA{स्वाक्षांशैरुन्मण्डल}\allowbreak{}\SA{महर्निशोर्वृद्धि}\allowbreak{}\SA{हानिकरम्} \mbox{\SA{॥}~\SA{५०}~\SA{॥}}}{The six o'clock circle meets the horizon at the east and west points. It lies below the horizon in the south and above it in the north by the degrees of your own geographical latitude, and it causes the increase and decrease of day and night.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{याम्योत्तरयोर्नतोन्नतम्} (\emph{below the horizon in the south and above it in the north})}{Assumes an observer in the northern hemisphere, where the north celestial pole stands above the northern horizon and the south celestial pole lies below the southern horizon by the geographical latitude.}
\NotesEnd
\VerseBi{21.51}{\SA{विषुवन्मण्डलमूर्ध्वं} \SA{सममण्डलतः} \SA{स्थितं} \SA{स्वकाक्षांशैः} \SA{।}\\
\SA{याम्येनोत्तरतोऽधः} \SA{क्षितिजे} \SA{प्राच्यपरयोर्लग्नम्} \mbox{\SA{॥}~\SA{५१}~\SA{॥}}}{Above the horizon, the celestial equator stands south of the prime vertical by the degrees of your own geographical latitude, and below the horizon it stands north of it. On the horizon, it meets the east and west points.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{विषुवन्मण्डलम्} (\emph{the celestial equator})}{Sanskrit viṣuvanmaṇḍala, literally ``the equinoctial circle'', the celestial equator.}
\NoteItem{Ink}{MATH}{\SA{ऊर्ध्वं} ... \SA{याम्येनोत्तरतोऽधः} (\emph{Above the horizon ... south ... and below the horizon ... north})}{Assumes an observer in the northern hemisphere: at the meridian, the celestial equator lies south of the zenith (and prime vertical) above the horizon, and north of the nadir below the horizon, by the geographical latitude.}
\NotesEnd
\VerseBi{21.52}{\SA{विषुवन्मण्डललग्नं} \SA{मेषतुलादावुदक्} \SA{कुलीरादौ} \SA{।}\\
\SA{जिनभागैर्याम्येन} \SA{मृगादावपमण्डलमिहार्कः} \mbox{\SA{॥}~\SA{५२}~\SA{॥}}}{The ecliptic meets the celestial equator at the beginnings of Aries and Libra. It stands 24 degrees north of it at the beginning of Cancer and 24 degrees south at the beginning of Capricorn. The Sun is on this circle.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{जिनभागैः} (\emph{24 degrees})}{Bhūtasaṃkhyā number: jina (the 24 Jinas or Tīrthaṅkaras) = 24, Brahmagupta's obliquity of the ecliptic.}
\NoteItem{Sea}{TERM}{\SA{अपमण्डलम्} (\emph{The ecliptic})}{Sanskrit apamaṇḍala, literally ``the circle of declination'', the ecliptic.}
\NotesEnd
\VerseBi{21.53}{\SA{पाताश्चन्द्रादीनां} \SA{भ्रमन्ति} \SA{भार्धे} \SA{रवेश्च} \SA{भूछाया} \SA{।}\\
\SA{पातादपमण्डलवद्विमण्डलानि} \SA{स्वविक्षेपैः} \mbox{\SA{॥}~\SA{५३}~\SA{॥}}}{The nodes of the Moon and the other planets revolve, and the Earth's shadow revolves half the wheel of the stars away from the Sun. Starting from each node, the inclined orbits diverge by their own latitudes, just like the ecliptic.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{भार्धे} (\emph{half the wheel of the stars away})}{Sanskrit bhārdha, half of the zodiac or circle of stars (bha), i.e., 6 signs or 180 degrees opposite the Sun.}
\NoteItem{Sea}{TERM}{\SA{विमण्डलानि} (\emph{the inclined orbits})}{Sanskrit vimaṇḍala, literally ``deviant circle'', the orbital circle of a planet inclined to the ecliptic at its maximum latitude.}
\NotesEnd
\VerseBi{21.54}{\SA{सौम्यं} \SA{विमण्डलार्धं} \SA{प्रथमं} \SA{याम्यं} \SA{द्वितीयमेतेषु} \SA{।}\\
\SA{चन्द्रकुजजीवमन्दा} \SA{भ्रमन्ति} \SA{शीघ्रेण} \SA{बुधशुक्रौ} \mbox{\SA{॥}~\SA{५४}~\SA{॥}}}{The first half of each inclined orbit is northern, and the second half is southern. Along these orbits revolve the Moon, Mars, Jupiter, and Saturn, while Mercury and Venus move along them by their fast apogees.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{शीघ्रेण} \SA{बुधशुक्रौ} (\emph{Mercury and Venus move along them by their fast apogees})}{In Indian planetary theory, the mean longitude of Mercury and Venus equals the Sun's, while their fast apogee (śīghrocca) represents their heliocentric motion around the Sun and governs their position on their inclined orbits and their celestial latitude.}
\NotesEnd
\VerseBi{21.55}{\SA{दृग्मण्डलार्धमूर्ध्वं} \SA{यत्} \SA{तत्परिधिस्थितं} \SA{ग्रहं} \SA{द्रष्टा} \SA{।}\\
\SA{पश्यति} \SA{यतः} \SA{क्षितिस्थस्तद्भ्रमति} \SA{ततो} \SA{ग्रहाभिमुखम्} \mbox{\SA{॥}~\SA{५५}~\SA{॥}}}{Because an observer on the Earth sees a planet on the circumference of the upper half of the vertical circle, that circle turns to face the planet.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{दृग्मण्डल} (\emph{vertical circle})}{Sanskrit dṛgmaṇḍala, literally ``circle of sight'', the altitude circle passing through zenith, nadir, and planet.}
\NotesEnd
\VerseBi{21.56}{\SA{क्षितिजापमण्डलयुतिर्लग्नं} \SA{लग्नाग्रया} \SA{दिशा} \SA{लग्नम्} \SA{।}\\
\SA{दृक्क्षेपमण्डलं} \SA{दक्षिणोत्तरं} \SA{वित्रिभविलग्ने} \mbox{\SA{॥}~\SA{५६}~\SA{॥}}}{The intersection of the horizon and the ecliptic is the ascendant. The circle of the highest point of the ecliptic is attached in the direction given by the Sine of the amplitude of the ascendant, and runs south and north at the ascendant minus 3 signs.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{दृक्क्षेपमण्डलम्} (\emph{The circle of the highest point of the ecliptic})}{Sanskrit dṛkkṣepamaṇḍala, the vertical circle passing through the zenith, the nadir, and the nonagesimal (the highest point of the ecliptic).}
\NoteItem{Sea}{TERM}{\SA{वित्रिभविलग्ने} (\emph{the ascendant minus 3 signs})}{Sanskrit vitribhavilagna, the nonagesimal (90 degrees behind the ascendant along the ecliptic), which is the highest point of the ecliptic above the horizon.}
\NoteItem{Ink}{MATH}{\SA{लग्नाग्रया} \SA{दिशा} \SA{लग्नम्} ... \SA{दक्षिणोत्तरम्} (\emph{is attached in the direction given by the Sine of the amplitude of the ascendant, and runs south and north})}{Because the ascendant is 90 degrees from both the zenith and the nonagesimal, it is the pole of the dṛkkṣepa circle, so that circle meets the horizon 90 degrees from the ascendant, shifted from the exact south and north points by the arc of the ascendant's amplitude (Dvivedin 1902, p. 385, read from the page image: kṣitije lagnam, east of south when the ascendant's amplitude is north, west of south when south).}
\NotesEnd
\VerseBi{21.57}{\SA{विषुवदुदग्बध्नीयात्} \SA{क्रान्त्यंशसमान्तरेष्वजादीनाम्} \SA{।}\\
\SA{वृत्तत्रितयं} \SA{व्यस्तं} \SA{कर्क्यादीनां} \SA{तुलादीनाम्} \mbox{\SA{॥}~\SA{५७}~\SA{॥}}}{North of the celestial equator, tie 3 circles at distances equal to the degrees of declination of the signs beginning with Aries. In reverse order, they serve for the signs beginning with Cancer. For the signs beginning with Libra,}
\VerseBi{21.58}{\SA{विषुवद्दक्षिणतोऽन्यन्मकरादीनां} \SA{तदेव} \SA{विपरीतम्} \SA{।}\\
\SA{स्वाहोरात्राण्येषां} \SA{व्यासाः} \SA{पृथगेवमिष्टमपि} \mbox{\SA{॥}~\SA{५८}~\SA{॥}}}{tie another 3 circles south of the celestial equator, and those same 3 serve in reverse order for the signs beginning with Capricorn. These are their day circles, and their diameters are distinct. Tie any desired day circle in the same way.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{स्वाहोरात्राणि} (\emph{day circles})}{Sanskrit svāhorātra, the diurnal circle traced by a point of given declination (whose diameter is smaller than the equator's by the cosine of the declination; Dvivedin 1902, p. 386, read from the page image, also connects the term with dyujyā, the day-radius, as the measure of each circle).}
\NotesEnd
\VerseBi{21.59}{\SA{लङ्कासमपश्चिमगं} \SA{प्राणेन} \SA{कलां} \SA{भमण्डलं} \SA{भ्रमति} \SA{।}\\
\SA{अपमण्डलस्य} \SA{राशिर्द्वादशभागः} \SA{क्षितिजलग्नाः} \mbox{\SA{॥}~\SA{५९}~\SA{॥}}}{At Laṅkā, the wheel of the stars moves straight west and turns 1 minute in 1 prāṇa. A sign is a twelfth part of the ecliptic. As they touch the horizon,}
\VerseBi{21.60}{\SA{यान्त्युदयं} \SA{मेषाद्या} \SA{यतस्ततस्तदुदया} \SA{न} \SA{कालसमाः} \SA{।}\\
\SA{क्रान्तिवशाल्लङ्कायां} \SA{तदूनताधिक्यमक्षवशात्} \mbox{\SA{॥}~\SA{६०}~\SA{॥}}}{Aries and the other signs rise, so at Laṅkā their risings are not equal in time because of declination. The decrease and increase of those rising times come from geographical latitude.}
\VerseBi{21.61}{\SA{क्षितिजोन्मण्डलयोर्यत्} \SA{स्वाहोरात्रान्तरं} \SA{चरदलं} \SA{तत्} \SA{।}\\
\SA{क्षितिजेऽग्रा} \SA{प्राच्यपरस्वाहोरात्रान्तरांशज्या} \mbox{\SA{॥}~\SA{६१}~\SA{॥}}}{The interval along the day circle between the horizon and the six o'clock circle is the ascensional difference. On the horizon, the Sine of the amplitude is the Sine of the degrees between the east or west point and the day circle.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{चरदलम्} (\emph{the ascensional difference})}{Sanskrit caradala, literally ``half of cara'' (half the full day's excess over 30 ghaṭikās), the arc along the day circle between the horizon and the six o'clock circle.}
\NotesEnd
\VerseBi{21.62}{\SA{स्वाहोरात्रे} \SA{क्षितिजाद्दिनगतशेषोच्चता} \SA{रवेः} \SA{शङ्कुः} \SA{।}\\
\SA{तस्माद्दिनगतशेषं} \SA{शङ्कुकुमध्यान्तरं} \SA{दृग्ज्या} \mbox{\SA{॥}~\SA{६२}~\SA{॥}}}{On its day circle, the Sun's height above the horizon for the elapsed or remaining part of the day is the gnomon. From it you find the elapsed or remaining part of the day. The distance between the gnomon and the center of the Earth is the Sine of the zenith distance.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{शङ्कुः} (\emph{the gnomon})}{Sanskrit śaṅku (``gnomon''), used in sphere geometry for the perpendicular height of the Sun above the horizon plane, equal to the Sine of the altitude.}
\NoteItem{Ink}{MATH}{\SA{शङ्कुकुमध्यान्तरम्} (\emph{The distance between the gnomon and the center of the Earth})}{In spherical geometry, the gnomon (śaṅku) is the vertical perpendicular dropped from the Sun to the horizon plane; the distance from its foot (śaṅkumūla, Dvivedin 1902, p. 389, read from the page image) to the Earth's center (kumadhya) equals Radius times cos(altitude) = Radius times sin(zenith distance) = dṛgjyā.}
\NotesEnd
\VerseBi{21.63}{\SA{दृग्मण्डले} \SA{नतांशज्या} \SA{दृग्ज्या} \SA{शङ्कुरुन्नतांशज्या} \SA{।}\\
\SA{अर्कोदयास्तसूत्रा}\allowbreak{}\SA{द्दिनशङ्कोर्दक्षिणे} \SA{नृतलम्} \mbox{\SA{॥}~\SA{६३}~\SA{॥}}}{On the vertical circle, the Sine of the degrees of zenith distance is the Sine of the zenith distance, and the Sine of the degrees of altitude is the gnomon. The base of the day gnomon lies to the south of the Sun's rising-setting line.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{नृतलम्} (\emph{The base of the day gnomon})}{Sanskrit nṛtala, literally ``base of the man'' (nṛ = man = gnomon), a synonym for śaṅkutala, the horizontal distance on the horizon plane from the rising-setting line to the foot of the Sun's perpendicular (1497 MS and 1966 read dakṣiṇe nṛtalam; 1902 print p. 389, read from the page image, reads dakṣiṇena talam).}
\NoteItem{Ink}{MATH}{\SA{दक्षिणे} (\emph{to the south})}{Assumes an observer in the northern hemisphere, where the Sun's day circle tilts southward as it rises above the horizon, placing the foot of the day gnomon south of the rising-setting line by śaṅku times tan(latitude).}
\NotesEnd
\VerseBi{21.64}{\SA{दृश्यादृश्यं} \SA{दृग्गोलार्धं} \SA{भूव्यासदलविहीनयुतम्} \SA{।}\\
\SA{द्रष्टा} \SA{भूगोलोपरि} \SA{यतस्ततो} \SA{लम्बनावनती} \mbox{\SA{॥}~\SA{६४}~\SA{॥}}}{The visible part of the sphere of sight is half the sphere minus half the Earth's diameter, and the invisible part is half the sphere plus half the Earth's diameter. Because the observer stands on top of the globe of the Earth, parallax in longitude and parallax in latitude arise.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{दृग्गोल} (\emph{sphere of sight})}{Sanskrit dṛggola, literally ``sphere of sight'', the celestial or orbital sphere as seen by the observer.}
\NoteItem{Ink}{MATH}{\SA{दृश्यादृश्यं} ... \SA{भूव्यासदलविहीनयुतम्} (\emph{visible part ... minus half the Earth's diameter, and the invisible part ... plus half the Earth's diameter})}{Because the observer stands on the Earth's surface one Earth-radius above the Earth's center, the observer's tangent horizon lies higher than the geocentric horizon by the Earth's radius, cutting that slice off the visible hemisphere and adding it to the invisible hemisphere.}
\NotesEnd
\VerseBi{21.65}{\SA{क्षितिजे} \SA{भूदललिप्ताः} \SA{कक्षायां} \SA{दृङ्नतिर्नभोमध्यात्} \SA{।}\\
\SA{अवनतिलिप्ता} \SA{याम्योत्तरा} \SA{रविग्रहवदन्यत्र} \mbox{\SA{॥}~\SA{६५}~\SA{॥}}}{On an orbit, the downward parallax from the zenith equals the minutes of half the Earth's diameter at the horizon. The minutes of parallax in latitude are south or north, and elsewhere it is just as in an eclipse of the Sun.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{दृङ्नतिः} (\emph{the downward parallax})}{Sanskrit dṛṅnati, literally ``depression of sight'', the total vertical parallax away from the zenith along the vertical circle.}
\NoteItem{Ink}{MATH}{\SA{क्षितिजे} \SA{भूदललिप्ताः} \SA{कक्षायां} \SA{दृङ्नतिर्नभोमध्यात्} (\emph{On an orbit, the downward parallax from the zenith equals the minutes of half the Earth's diameter at the horizon})}{Vertical parallax increases downward from zero at the zenith (nabhomadhya) as sin(zenith distance), reaching the horizontal parallax (the Earth's radius converted to minutes of arc at the planet's orbital distance) at the horizon.}
\NoteItem{Ink}{MATH}{\SA{रविग्रहवदन्यत्र} (\emph{elsewhere it is just as in an eclipse of the Sun})}{Dvivedin (1902, p. 390, read from the page image) explains ``elsewhere'' (anyatra) as conjunctions of two planets or of a star and a planet, where both parallax in longitude and parallax in latitude are computed in the same way as for a solar eclipse.}
\NotesEnd
\VerseBi{21.66}{\SA{सत्रिगृहक्रान्तिरु}\allowbreak{}\SA{दग्दक्षिणयोस्त्रिज्यया} \SA{हृतं} \SA{वलनम्} \SA{।}\\
\SA{विक्षेपगुणमृणधनं} \SA{ग्रहेऽन्यदृक्कर्म} \SA{चरदलवत्} \mbox{\SA{॥}~\SA{६६}~\SA{॥}}}{In the northern and southern halves of the year, the declination of the planet plus 3 signs is the deflection. Multiplied by the planet's latitude and divided by the Radius, it is negative or positive for the planet. The other correction for the observer works like the ascensional difference.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ऋणधनम्} (\emph{negative or positive})}{Sanskrit ṛṇa (literally ``debt'', negative) and dhana (literally ``wealth'', positive).}
\NoteItem{Ink}{MATH}{\SA{सत्रिगृहक्रान्तिरुदग्दक्षिणयोः} ... \SA{त्रिज्यया} \SA{हृतं} \SA{वलनं} \SA{विक्षेपगुणम्} ... \SA{अन्यदृक्कर्म} (\emph{In the northern and southern halves of the year, the declination of the planet plus 3 signs is the deflection. Multiplied by the planet's latitude and divided by the Radius ... The other correction for the observer})}{Dvivedin (1902, p. 390, read from the page image) glosses udagdakṣiṇayoḥ as uttaradakṣiṇāyanayoḥ (in the northern and southern halves of the year). In this first visibility correction (āyana dṛkkarman), the Sine of the declination of (planet + 3 signs) serves as the equinoctial deflection (āyana valana), multiplied by the latitude and divided by the Radius (negative when deflection and latitude share the same north or south direction, positive when opposite, matching 6.3). This uses sin(obliquity) in place of the exact tan(obliquity). The second correction (ākṣa dṛkkarman) works like the ascensional difference.}
\NotesEnd
\VerseBi{21.67}{\SA{कक्षामण्डलतुल्यं} \SA{प्राच्यपरं} \SA{दक्षिणोत्तरं} \SA{क्षितिजम्} \SA{।}\\
\SA{उन्मण्डलविषुवन्मण्डले} \SA{स्थिराणि} \SA{ग्रहर्क्षाणाम्} \mbox{\SA{॥}~\SA{६७}~\SA{॥}}}{Equal in size to the orbital circle, the east-west circle, the south-north circle, the horizon, the six o'clock circle, and the celestial equator are fixed for the planets and the stars.}
\VerseBi{21.68}{\SA{मन्दोच्चानां} \SA{सप्तोच्चनीचवृत्तानि} \SA{पञ्च} \SA{शीघ्राणाम्} \SA{।}\\
\SA{प्रतिमण्डलानि} \SA{चैवं} \SA{प्रत्येकं} \SA{भास्करादीनाम्} \mbox{\SA{॥}~\SA{६८}~\SA{॥}}}{There are 7 epicycles for the slow apogees, 5 for the fast apogees, and eccentric circles in the same numbers. For each of the Sun and the other planets,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{प्रतिमण्डलानि} (\emph{eccentric circles})}{Sanskrit pratimaṇḍala, the eccentric circle equivalent to an epicycle.}
\NotesEnd
\VerseBi{21.69}{\SA{दृग्मण्डलदृक्क्षेपापमण्डलानि} \SA{क्षपाकरादीनाम्} \SA{।}\\
\SA{षट्कं} \SA{विमण्डलानां} \SA{चलवृत्तान्येकपञ्चाशत्} \mbox{\SA{॥}~\SA{६९}~\SA{॥}}}{there are the vertical circle, the circle of the highest point of the ecliptic, and the ecliptic. For the Moon and the other planets, there are 6 inclined orbits. These are the 51 moving circles.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{चलवृत्तान्येकपञ्चाशत्} (\emph{the 51 moving circles})}{Exact total from verses 68--69 (matching Dvivedin's table on 1902 p. 391, read from the page image): 7 slow epicycles + 5 fast epicycles + 7 slow eccentric circles + 5 fast eccentric circles + (3 circles: vertical circle, circle of the highest point of the ecliptic, and ecliptic, for each of the 7 planets = 21) + 6 inclined orbits (for Moon, Mars, Mercury, Jupiter, Venus, Saturn) = 12 + 12 + 21 + 6 = 51. The 1902 verse text misprints dṛkkṣepa as vikṣepa, corrected in the restored text from 1497 MS and 1966 (and confirmed by Dvivedin's own table).}
\NotesEnd
\VerseBi{21.70}{\SA{यत्} \SA{स्पष्टीकरणाद्यं} \SA{गोलादुत्प्रेक्ष्य} \SA{तत्} \SA{कृतं} \SA{सर्वम्} \SA{।}\\
\SA{गोलाध्यायः} \SA{सप्तत्यार्याणामेकविंशोऽयम्} \mbox{\SA{॥}~\SA{७०}~\SA{॥}}}{Everything from the calculation of true positions onward was built by examining the sphere. This is the twenty-first chapter, the Chapter on the Sphere, of 70 āryā verses.}
\BGChapter{22}{CHAPTER 22}{\SA{यन्त्र}}{Yantra}{Instruments}{Construction and use of astronomical and surveying instruments, including dial plates, bows, staffs, plumb lines, water clocks, and perpetual-motion wheels.}{Ch. 22 · Instruments}
\VerseBi{22.1}{\SA{मध्याद्यमिह} \SA{यदुक्तं} \SA{तत्} \SA{प्रत्यक्षमिव} \SA{दर्शयति} \SA{यस्मात्} \SA{।}\\
\SA{तस्मादाचार्यत्वं} \SA{गोलविदो} \SA{भवति} \SA{नान्यस्य} \mbox{\SA{॥}~\SA{१}~\SA{॥}}}{One who knows the sphere shows everything taught here, from the mean positions onward, as if right before your eyes. For that reason, the rank of master belongs to one who knows the sphere and to no one else.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{प्रत्यक्षमिव} (\emph{as if right before your eyes})}{Lit. like direct perception (pratyakṣa). 1497 MS and 1966 place BG\_22.01--22.03 as 21.71--21.73 before the Chapter 21 colophon, while the 1902 print opens Chapter 22 with them (read from the page image, p. 392).}
\NotesEnd
\VerseBi{22.2}{\SA{आचार्यैर्न} \SA{ज्ञातः} \SA{श्रीषेणार्यभटविष्णुचन्द्राद्यैः} \SA{।}\\
\SA{गोलो} \SA{यस्मात्} \SA{तस्मात्} \SA{ब्राह्मो} \SA{गोलः} \SA{कृतः} \SA{स्पष्टः} \mbox{\SA{॥}~\SA{२}~\SA{॥}}}{Because the masters Śrīṣeṇa, Āryabhaṭa, Viṣṇucandra, and the rest did not understand the sphere, I have made the sphere of Brahmā clear.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ब्राह्मो} \SA{गोलः} (\emph{the sphere of Brahmā})}{The spherical astronomy of Brahmā's tradition.}
\NoteItem{Sea}{TERM}{\SA{ब्राह्मो} (\emph{of Brahmā})}{1902 print slip (read from the page image, p. 392): no stroke is visible in the loop of \SA{ब}, making it look like \SA{व्राह्मो}; 1497 MS and 1966 confirm \SA{ब}.}
\NotesEnd
\VerseBi{22.3}{\SA{गणितज्ञो} \SA{गोलज्ञो} \SA{गोलज्ञो} \SA{ग्रहगतिं} \SA{विजानाति} \SA{।}\\
\SA{यो} \SA{गणितगोलबाह्यो} \SA{जानाति} \SA{ग्रहगतिं} \SA{स} \SA{कथम्} \mbox{\SA{॥}~\SA{३}~\SA{॥}}}{Whoever knows mathematics knows the sphere, and whoever knows the sphere understands the motion of the planets. How can anyone outside mathematics and the sphere know the motion of the planets?}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{बाह्यो} (\emph{outside})}{The 1902 print (p. 392, read from the page image) had the print slip vāhyo with va for ba in the verse; Sudhākara's commentary, the 1497 MS, and the 1966 edition read bāhyo.}
\NotesEnd
\VerseBi{22.4}{\SA{कालस्य} \SA{परिच्छेदः} \SA{कर्त्तुं} \SA{यन्त्रैर्विना} \SA{यतोऽशक्यः} \SA{।}\\
\SA{संक्षिप्तं} \SA{स्पष्टार्थं} \SA{यन्त्राध्यायं} \SA{ततो} \SA{वक्ष्ये} \mbox{\SA{॥}~\SA{४}~\SA{॥}}}{Because you cannot determine time without instruments, I will now present a brief chapter on instruments whose meaning is clear.}
\VerseBi{22.5}{\SA{सप्तदशकालयन्त्राण्यतो} \SA{धनुस्तुर्यगोलकं} \SA{चक्रम्} \SA{।}\\
\SA{यष्टिः} \SA{शङ्कुर्घटिका} \SA{कपालकं} \SA{कर्त्तरी} \SA{पीठम्} \mbox{\SA{॥}~\SA{५}~\SA{॥}}}{Next come seventeen instruments of time: the bow, the quadrant, the wheel, the staff, the gnomon, the water clock, the bowl, the scissors, and the seat.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{सप्तदशकालयन्त्राणि} (\emph{seventeen instruments of time})}{Verse 5 names the nine primary instruments (called ``the nine'' in BG\_22.07), and the eight means in BG\_22.06 bring the total to 9 + 8 = 17.}
\NotesEnd
\VerseBi{22.6}{\SA{सलिलं} \SA{भ्रमोऽवलम्बः} \SA{कर्णश्छाया} \SA{दिनार्धमर्कोऽक्षः} \SA{।}\\
\SA{नतकालज्ञानार्थं} \SA{तेषां} \SA{संसाधनान्यष्टौ} \mbox{\SA{॥}~\SA{६}~\SA{॥}}}{Water, compasses, a plumb line, the hypotenuse, the shadow, half the day, the Sun, and the geographical latitude are the eight means used to set them up and find the hour angle.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{भ्रमः} (\emph{compasses})}{A pair of drafting compasses (lit. turner) used to draw circles, as in BG\_22.07.}
\NoteItem{Sea}{TERM}{\SA{दिनार्धम्} (\emph{half the day})}{Half the daytime (dinārdha, from sunrise to noon); the same word can also denote midday.}
\NoteItem{Sea}{TERM}{\SA{नतकाल} (\emph{the hour angle})}{Lit. nata time, the time before or after noon.}
\NotesEnd
\VerseBi{22.7}{\SA{सलिलेन} \SA{समं} \SA{साध्यं} \SA{भ्रमेण} \SA{वृत्तमवलम्बकेनोर्ध्वम्} \SA{।}\\
\SA{तिर्यक्कर्णेनान्यैः} \SA{कथितैश्च} \SA{नव} \SA{प्रसाध्यानि} \mbox{\SA{॥}~\SA{७}~\SA{॥}}}{Establish what is level with water, a circle with compasses, the vertical with a plumb line, and what is slanted with the hypotenuse. With the other means just named as well, set up the nine instruments.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{तिर्यक्कर्णेन} (\emph{what is slanted with the hypotenuse})}{tiryak denotes an oblique or transverse line (compare BG\_22.19), fixed by karṇa (hypotenuse or diagonal).}
\NotesEnd
\VerseBi{22.8}{\SA{धार्यं} \SA{धनुस्तथाग्रच्छायासाम्यं} \SA{यथोन्नता} \SA{भागाः} \SA{।}\\
\SA{दिनगतशेषा} \SA{घटिकाश्च} \SA{लम्बमुक्ता} \SA{धनुर्मध्यात्} \mbox{\SA{॥}~\SA{८}~\SA{॥}}}{Hold the bow so that the shadow of the tip aligns evenly. Then the degrees of altitude, and the elapsed or remaining ghaṭikās of the day, are those cut off by the plumb line from the middle of the bow.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{लम्बमुक्ता} \SA{धनुर्मध्यात्} (\emph{cut off by the plumb line from the middle of the bow})}{When the bowstring is aimed straight at the Sun at altitude h, the radius to the midpoint of the bow tilts by angle h from the vertical plumb line hanging from the center.}
\NotesEnd
\VerseBi{22.9}{\SA{धार्यं} \SA{समं} \SA{तथा} \SA{वा} \SA{ज्या} \SA{छाया} \SA{मध्यगा} \SA{यथा} \SA{भवति} \SA{।}\\
\SA{अग्रादिष्टा} \SA{घटिका} \SA{ज्यामध्यच्छायया} \SA{भुक्ताः} \mbox{\SA{॥}~\SA{९}~\SA{॥}}}{Or hold it level so that the shadow of the bowstring passes through the middle. Then the desired ghaṭikās are those passed over from the tip by the shadow of the midpoint of the bowstring.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ज्या} \SA{छाया} (\emph{the shadow of the bowstring})}{Read as the compound jyāchāyā (without optional cch doubling after long ā).}
\NoteItem{Ink}{MATH}{\SA{अग्रादिष्टा} \SA{घटिका} \SA{ज्यामध्यच्छायया} \SA{भुक्ताः} (\emph{the desired ghaṭikās are those passed over from the tip by the shadow of the midpoint of the bowstring})}{With the bowstring held level in the Sun's vertical plane, a ray at altitude h passing through the center casts its shadow onto the semicircular rim at arc h below the opposite tip.}
\NotesEnd
\VerseBi{22.10}{\SA{घटिका} \SA{स्वशङ्कुभागैः} \SA{पृथग्गतैर्लम्बभूसमज्यार्धात्} \SA{।}\\
\SA{साशीतिशतांशाङ्कं} \SA{चक्रस्यार्धं} \SA{धनुर्यन्त्रम्} \mbox{\SA{॥}~\SA{१०}~\SA{॥}}}{Mark the ghaṭikās separately by their own degrees of altitude, stepped off from the plumb line or from the ground-level half of the bowstring. The bow instrument is half of a wheel marked with 180 degrees.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{स्वशङ्कुभागैः} (\emph{by their own degrees of altitude})}{Lit. by the degrees of their own gnomon (śaṅku, Sine of the altitude), meaning the altitude arc computed separately for each ghaṭikā.}
\NotesEnd
\VerseBi{22.11}{\SA{मध्यन्दिनोन्नतांशै}\allowbreak{}\SA{र्दिनार्धनाडीर्वदन्ति} \SA{तुल्या} \SA{ये} \SA{।}\\
\SA{ते} \SA{मूर्खास्तच्छाया} \SA{इष्टच्छायासमा} \SA{न} \SA{यतः} \mbox{\SA{॥}~\SA{११}~\SA{॥}}}{Those who say the nāḍikās of half the day correspond evenly to the degrees of midday altitude are fools, because the shadow from that does not equal the shadow at the desired time.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{मध्यन्दिनोन्नतांशै}\allowbreak{}\SA{र्दिनार्धनाडीर्वदन्ति} \SA{तुल्या} \SA{ये} (\emph{Those who say the nāḍikās of half the day correspond evenly to the degrees of midday altitude})}{Altitude h is not linear in time (sin h = sin φ sin δ + cos φ cos δ cos H), so dividing the midday altitude arc evenly among the half-day nāḍikās gives the wrong shadow except at the equator on the equinox.}
\NotesEnd
\VerseBi{22.12}{\SA{जीवां} \SA{स्वाहोरात्रे} \SA{परिकल्प्याग्रान्नतोन्नतत्रिज्याः} \SA{।}\\
\SA{अनुपातात्} \SA{कार्यास्तुर्यगोलके} \SA{चक्रके} \SA{चैवम्} \mbox{\SA{॥}~\SA{१२}~\SA{॥}}}{Take the chord in the day circle, and from the tip work out the Sine of the hour angle, the Sine of the time since rising, and the Radius by proportion. Do the same on the quadrant and on the wheel.}
\NotesBegin
\NoteItem{Ochre}{DOUBT}{\SA{जीवां} \SA{स्वाहोरात्रे} \SA{परिकल्प्याग्रान्नतोन्नतत्रिज्याः} (\emph{Take the chord in the day circle, and from the tip work out the Sine of the hour angle, the Sine of the time since rising, and the Radius by proportion})}{Compressed verse: Sudhākara (read from the page image, p. 395) reads jīvā as the chord iṣṭahṛti in the day circle scaled to trijyā to find hour-angle (nata) and elapsed/remaining (unnata) times from the tip of the bow (agrāt); 1497 MS and 1966 read accusative svāhorātram and unmetrical anupātāt tatkāryāḥ.}
\NotesEnd
\VerseBi{22.13}{\SA{दिनघटिकाङ्कितपृष्ठे} \SA{व्यस्तनतज्याग्रमुन्नतज्यां} \SA{च} \SA{।}\\
\SA{दिङ्मध्ये} \SA{च} \SA{शलाका} \SA{तच्छायाग्रान्नता} \SA{नाड्यः} \mbox{\SA{॥}~\SA{१३}~\SA{॥}}}{On the back of the bow, marked with the ghaṭikās of the day, lay out the tip of the reversed Sine of the zenith distance and the Sine of the altitude, and set a pointer at the center of the directions. From the tip of its shadow you read the nāḍikās of the hour angle.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{दिनघटिकाङ्कितपृष्ठे} \SA{व्यस्तनतज्याग्रमुन्नतज्यां} \SA{च} (\emph{On the back of the bow, marked with the ghaṭikās of the day, lay out the tip of the reversed Sine of the zenith distance and the Sine of the altitude})}{Restored pṛṣṭhe vyasta- from the 1497 MS and 1966 edition (pṛṣṭe vyasta-, normalized to pṛṣṭhe vyasta-, matching dhanuṣaḥ pṛṣṭhe in BG\_22.14, from which ``of the bow'' is understood); the 1902 print (p. 395, read from the page image) had ungrammatical yaṣṭevyasta without repha.}
\NoteItem{Ochre}{DOUBT}{\SA{दिनघटिकाङ्कितपृष्ठे} \SA{व्यस्तनतज्याग्रमुन्नतज्यां} \SA{च} (\emph{On the back of the bow, marked with the ghaṭikās of the day, lay out the tip of the reversed Sine of the zenith distance and the Sine of the altitude})}{The first half omits its verb; Sudhākara (read from the page image, p. 395) supplies ``mark'' and describes a directional sundial plate with a central pointer (śalākā), while the 1497 MS and 1966 edition also read tacchāyāgraṃ natā nāḍyaḥ in the second half.}
\NotesEnd
\VerseBi{22.14}{\SA{धनुषः} \SA{पृष्ठे} \SA{द्रष्ट्रा} \SA{वेध्या} \SA{ज्यामध्यसंस्थया} \SA{दृष्ट्या} \SA{।}\\
\SA{इष्टान्तरं} \SA{नतज्या} \SA{धनुषि} \SA{च्छायोन्नतज्यायाः} \mbox{\SA{॥}~\SA{१४}~\SA{॥}}}{With the eye placed at the midpoint of the bowstring, the observer should sight the desired interval along the back of the bow. On the bow, the Sine of the zenith distance is the shadow of the Sine of the altitude.}
\NotesBegin
\NoteItem{Ochre}{DOUBT}{\SA{वेध्या} ... \SA{इष्टान्तरं} (\emph{should sight the desired interval})}{vedhyā before jyā- can stand for nominative plural vedhyāḥ (regular visarga drop before voiced j), which Sudhākara (read from the page image, p. 396) construes with iṣṭāntara (interval between desired planets) and the following quantities, though iṣṭāntara is neuter singular; 1497 MS and 1966 read a damaged phrase with masculine singular vedhyo (without draṣṭrā).}
\NoteItem{Ink}{MATH}{\SA{नतज्या} \SA{धनुषि} \SA{च्छायोन्नतज्यायाः} (\emph{On the bow, the Sine of the zenith distance is the shadow of the Sine of the altitude})}{For a vertical leg equal to unnatajyā = R sin h at altitude h, its horizontal shadow is (R sin h) cot h = R cos h = natajyā.}
\NotesEnd
\VerseBi{22.15}{\SA{ज्यार्धे} \SA{दृष्टिं} \SA{दृग्ज्यां} \SA{नतजीवां} \SA{शङ्कुमुन्नतज्यां} \SA{च} \SA{।}\\
\SA{धनुषि} \SA{प्रकल्प्य} \SA{योज्यं} \SA{यष्ट्युक्तं} \SA{नाडिकाद्यं} \SA{च} \mbox{\SA{॥}~\SA{१५}~\SA{॥}}}{On the bow, set the line of sight along half the bowstring, take the Sine of the zenith arc as the Sine of the zenith distance, and take the Sine of the altitude as the gnomon. Then apply the rules for nāḍikās and the rest taught for the staff.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{दृग्ज्यां} \SA{नतजीवां} (\emph{take the Sine of the zenith arc as the Sine of the zenith distance})}{natajīvā on the bow is mapped to dṛgjyā (lit. sight-Sine) of the staff rules in BG\_22.19, just as unnatajyā is mapped to śaṅku (gnomon).}
\NotesEnd
\VerseBi{22.16}{\SA{अवलम्बनं} \SA{शलाकां} \SA{ज्यार्धं} \SA{यष्टिं} \SA{प्रकल्प्य} \SA{वा} \SA{धनुषि} \SA{।}\\
\SA{भूम्युच्छ्रायं} \SA{बहुशो} \SA{यष्ट्युक्तैरानयेत्} \SA{करणैः} \mbox{\SA{॥}~\SA{१६}~\SA{॥}}}{Or on the bow, take the plumb line as the pointer and half the bowstring as the staff. You can then find ground distance and height in many ways by the rules taught for the staff.}
\VerseBi{22.17}{\SA{अङ्कितमंशनवत्या} \SA{धनुषोऽर्धं} \SA{तुर्यगोलकं} \SA{यन्त्रम्} \SA{।}\\
\SA{घटिकानतोन्नतांशग्रहान्तराद्यं} \SA{धनुर्वदिह} \mbox{\SA{॥}~\SA{१७}~\SA{॥}}}{The quadrant instrument is half of a bow, marked with 90 degrees. On it, ghaṭikās, degrees of zenith distance and altitude, the distance between planets, and the rest are worked out just as on the bow.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{तुर्यगोलकं} (\emph{quadrant})}{Lit. quarter-sphere (a 90-degree arc, half of a bow).}
\NotesEnd
\VerseBi{22.18}{\SA{परिधौ} \SA{भगणांशाङ्कं} \SA{मीनान्तं} \SA{चक्रतो} \SA{विद्ध्वा} \SA{।}\\
\SA{चक्रकयन्त्रं} \SA{मध्याल्लम्बोऽत्र} \SA{फलं} \SA{धनुस्तुल्यम्} \mbox{\SA{॥}~\SA{१८}~\SA{॥}}}{Mark the 360 degrees of a revolution around the circumference of a wheel, and bore a hole through the wheel at the end of Pisces. That is the wheel instrument. Here a plumb line hangs from the center, and the results are the same as for the bow.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{भगणांशाङ्कं} (\emph{Mark the 360 degrees of a revolution})}{Lit. marked with the degrees of a revolution (bhagaṇa = 360°).}
\NoteItem{Sea}{TERM}{\SA{मीनान्तं} (\emph{the end of Pisces})}{The 360°/0° point on the graduated rim of the wheel.}
\NoteItem{Ochre}{DOUBT}{\SA{मीनान्तं} \SA{चक्रतो} \SA{विद्ध्वा} (\emph{bore a hole through the wheel at the end of Pisces})}{1902 print scans cleanly as upagīti (12+15 / 12+15 = 27+27, 3 mātrās shorter than āryā in pāda b); 1966 omits BG\_22.17--22.23, while 1497 MS reads a rubbed \(\tfrac{30}{31}\)-mātrā āryā hemistich mīnānte 'rvāk svamadhya[tpe]viddham. Sudhākara (read from the page image, p. 397) instead takes mīnāntam as ``up to the end of Pisces'' and cakrataḥ viddhvā as ``having sighted from the wheel.''}
\NotesEnd
\VerseBi{22.19}{\SA{यष्टिस्तिर्यग्धार्या} \SA{नष्टच्छायावलम्बकः} \SA{शङ्कुः} \SA{।}\\
\SA{दृग्ज्यान्तरमनुपातात्} \SA{स्वाहोरात्रार्धमग्रा} \SA{च} \mbox{\SA{॥}~\SA{१९}~\SA{॥}}}{Hold the staff tilted so that its shadow disappears. Its plumb line is the gnomon, and the distance to it is the Sine of the zenith distance. Find the day radius and the Sine of the amplitude by proportion.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{अवलम्बकः} \SA{शङ्कुः} \SA{दृग्ज्यान्तरम्} (\emph{Its plumb line is the gnomon, and the distance to it is the Sine of the zenith distance})}{With a staff of length L aimed at the Sun at altitude h, the vertical plumb line from its tip has length L sin h (scaled śaṅku), the horizontal distance from the staff's foot to the plumb line is L cos h (scaled dṛgjyā), and the day radius (L cos δ) and agrā (L sin δ / cos φ) scale by L / R.}
\NotesEnd
\VerseBi{22.20}{\SA{परिलिख्य} \SA{वृत्तमवनौ} \SA{यष्टिव्यासार्धमन्यदस्यान्तः} \SA{।}\\
\SA{स्वाहोरात्रार्धार्धं} \SA{घटिकाषष्ट्यङ्कितं} \SA{परिधौ} \mbox{\SA{॥}~\SA{२०}~\SA{॥}}}{Draw a circle on the ground whose radius is the staff. Inside it, draw another circle whose radius is the day radius, marked with 60 ghaṭikās around its circumference.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{स्वाहोरात्रार्धार्धं} (\emph{whose radius is the day radius})}{Short for svāhorātrārdha-vyāsārdham: svāhorātra is the diameter of the day circle, svāhorātrārdha is the day radius (L cos δ, as in BG\_22.22), and the final -ardham abbreviates vyāsārdham (radius).}
\NotesEnd
\VerseBi{22.21}{\SA{यष्टिव्यासार्धेऽग्राय}\allowbreak{}\SA{ष्ट्यग्रान्तरसमज्यया} \SA{धनुषि} \SA{।}\\
\SA{घटिका} \SA{द्वितीयवृत्ते} \SA{याताः} \SA{प्रागपरतः} \SA{शेषाः} \mbox{\SA{॥}~\SA{२१}~\SA{॥}}}{In the circle whose radius is the staff, take the distance between the tip of the Sine of the amplitude and the tip of the staff as a chord in the second circle. The ghaṭikās in its arc are the elapsed ghaṭikās from the east, or the remaining ghaṭikās from the west.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{अग्रायष्ट्यग्रान्तरसमज्यया} (\emph{the distance between the tip of the Sine of the amplitude and the tip of the staff as a chord})}{Both the rising or setting point (at the tip of scaled agrā on the circle of radius L) and the tip of the staff aimed at the Sun lie on the diurnal circle of radius L cos δ, so the 3D distance c between them is the exact chord of elapsed or remaining time θ in the inner circle of radius L cos δ.}
\NotesEnd
\VerseBi{22.22}{\SA{यष्टेः} \SA{स्वाहोरात्रार्धभाजिताऽन्तरदलाहता} \SA{त्रिज्या} \SA{।}\\
\SA{फलचापांशा} \SA{द्विगुणाः} \SA{षड्भिर्वा} \SA{भाजिता} \SA{घटिकाः} \mbox{\SA{॥}~\SA{२२}~\SA{॥}}}{Or multiply the Radius by half of that distance and divide by the day radius for the staff. Double the degrees of the arc of the result and divide by 6 to get the ghaṭikās.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{यष्टेः} \SA{स्वाहोरात्रार्धभाजिताऽन्तरदलाहता} \SA{त्रिज्या} (\emph{multiply the Radius by half of that distance and divide by the day radius for the staff})}{Gives R sin(θ/2) = R (c/2) / (L cos δ); doubling the arc gives θ in degrees, and dividing by 6 converts to ghaṭikās (6° per ghaṭikā).}
\NotesEnd
\VerseBi{22.23}{\SA{यष्टिव्यासार्धे} \SA{वा} \SA{घटिका} \SA{शङ्क्वङ्गुलादितो} \SA{मूलात्} \SA{।}\\
\SA{अवलम्बसूत्रयुक्त्या} \SA{घटिका} \SA{दिवसस्य} \SA{गतशेषाः} \mbox{\SA{॥}~\SA{२३}~\SA{॥}}}{Or on the circle whose radius is the staff, mark the ghaṭikās from the base by the digits of the gnomon and the rest. With the plumb line, you then find the elapsed or remaining ghaṭikās of the day.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{शङ्क्वङ्गुलादितो} \SA{मूलात्} (\emph{from the base by the digits of the gnomon and the rest})}{Marking each ghaṭikā's scaled śaṅku (L sin h) in digits and subdivisions from the center lets you match the vertical length of the plumb line directly to the elapsed or remaining ghaṭikās. 1497 MS confirms this graduation-and-plumb-line method with śaṅkvaṅgulāṅkite (``marked with the digits of the gnomon'') and avalambasūtramuktāḥ (``cut off by the plumb line''); 1966 omits BG\_22.17--22.23.}
\NotesEnd
\VerseBi{22.24}{\SA{यष्टिव्यासार्धं} \SA{भुवि} \SA{वृत्तं} \SA{भगणांशकाङ्कितं} \SA{कृत्वा} \SA{।}\\
\SA{यष्टी} \SA{कीलप्रोते} \SA{मूले} \SA{पृथगग्रयोर्बद्धे} \mbox{\SA{॥}~\SA{२४}~\SA{॥}}}{Draw a circle on the ground whose radius is the staff, marked with 360 degrees. Join two staves on a pin at their base, and tie them separately at their two tips.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{भगणांशकाङ्कितं} (\emph{marked with 360 degrees})}{Lit. marked with the degrees of a revolution (bhagaṇa = 360°).}
\NotesEnd
\VerseBi{22.25}{\SA{ताभ्यां} \SA{सूर्यशशाङ्कौ} \SA{वेध्यावग्रस्थितेन} \SA{सूत्रेण} \SA{।}\\
\SA{सूत्रज्ययाऽन्तरांशा} \SA{ये} \SA{तेऽर्कविभाजितास्तिथयः} \mbox{\SA{॥}~\SA{२५}~\SA{॥}}}{Sight the Sun and the Moon with those two staves, with a string attached to their tips. Lay that string as a chord to find the degrees of separation between them, and divide those degrees by 12 to get the lunar days.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अर्कविभाजिताः} (\emph{divide those degrees by 12})}{Bhūtasaṃkhyā: arka (Sun) = 12, for the twelve Ādityas or solar months; one lunar day corresponds to 12° of elongation.}
\NoteItem{Ink}{MATH}{\SA{तिथयः} (\emph{lunar days})}{The two staves measure the great-circle angular separation between the Sun and the Moon rather than their difference in ecliptic longitude, so dividing by 12 gives lunar days accurately when lunar latitude is neglected.}
\NotesEnd
\VerseBi{22.26}{\SA{सूत्रार्धगुणा} \SA{त्रिज्या} \SA{यष्टिहृता} \SA{फलधनुर्द्विगुणितं} \SA{वा} \SA{।}\\
\SA{रविचन्द्रान्तरमि}\allowbreak{}\SA{ष्टव्यासार्धोल्लिखि}\allowbreak{}\SA{तवृत्तस्य} \mbox{\SA{॥}~\SA{२६}~\SA{॥}}}{Or multiply the Radius by half of the string and divide by the staff. Double the arc of the result to get the distance between the Sun and the Moon. Next, draw a circle with any desired radius.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{इष्टव्यासार्धोल्लिखितवृत्तस्य} (\emph{Next, draw a circle with any desired radius})}{Enjambment: this genitive at the end of BG\_22.26 syntactically belongs to madhyadhṛtāyā yaṣṭeḥ (held at the center of that circle) in BG\_22.27. Sudhākara confirms this enjambment (read from the page image, p. 399).}
\NotesEnd
\VerseBi{22.27}{\SA{मध्यधृताया} \SA{यष्टेर्लम्बकशङ्कू} \SA{प्रवेशनिर्गमने} \SA{।}\\
\SA{क्रान्तिवशात्} \SA{प्राच्यपरे} \SA{मत्स्याद्याम्योत्तरे} \SA{साध्ये} \mbox{\SA{॥}~\SA{२७}~\SA{॥}}}{Hold the staff at the center of that circle, and mark its plumb-line gnomon at entry and exit. Adjust those two points for declination to establish east and west, and from the fish figure establish south and north.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{लम्बकशङ्कू} (\emph{its plumb-line gnomon ... those two points})}{Dual: the two positions of the staff's plumb-line gnomon (avalambaka = śaṅku, BG\_22.19) when it crosses the circle of radius r at morning entry and afternoon exit (L cos h = r). Sudhākara (read from the page image, p. 400) marks entry and exit from a central pin's shadow crossing the circle and takes the two equal plumb-line gnomons from the staff at those times.}
\NoteItem{Sea}{TERM}{\SA{मत्स्यात्} (\emph{from the fish figure})}{Lit. from the fish (matsya), the lens-shaped intersection of two equal arcs centered on the east and west points, whose two corners define the north-south line.}
\NoteItem{Ink}{MATH}{\SA{क्रान्तिवशात्} (\emph{for declination})}{Because the Sun's declination changes slightly between morning and afternoon, one crossing point must be shifted north or south by the change in agrā before joining them for true east and west.}
\NotesEnd
\VerseBi{22.28}{\SA{शङ्कुतलाग्रान्तर}\allowbreak{}\SA{युतिरन्यैकदिशोर्भुजो} \SA{भुजस्य} \SA{कृतिम्} \SA{।}\\
\SA{दृग्ज्याकर्णकृतेः} \SA{प्रोह्य} \SA{पदं} \SA{पूर्वापरा} \SA{कोटिः} \mbox{\SA{॥}~\SA{२८}~\SA{॥}}}{Take the difference of the base of the gnomon and the Sine of the amplitude when they point in opposite directions, or their sum when they point in the same direction. That is the base. Subtract the square of the base from the square of the Sine of the zenith distance, which is the hypotenuse, and take the square root. That is the east-west upright.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{शङ्कुतलाग्रान्तर}\allowbreak{}\SA{युतिरन्यैकदिशोर्भुजः} (\emph{Take the difference of the base of the gnomon and the Sine of the amplitude when they point in opposite directions, or their sum when they point in the same direction. That is the base.})}{In the northern hemisphere śaṅkutala (L sin h tan φ) points south while agrā (L sin δ / cos φ) points north for northern declination and south for southern declination, giving the north-south leg bhuja of the horizontal hypotenuse dṛgjyā (L cos h); \(\surd\)(dṛgjyā\textsuperscript{2} - bhuja\textsuperscript{2}) is the east-west leg koṭi.}
\NotesEnd
\VerseBi{22.29}{\SA{उदयास्तसूत्रशङ्क्वन्तरं} \SA{हृतं} \SA{शङ्कुनाऽर्कसङ्गुणितम्} \SA{।}\\
\SA{विषुवच्छायैवं} \SA{वा} \SA{विनोदयास्तमयसूत्रेण} \mbox{\SA{॥}~\SA{२९}~\SA{॥}}}{Divide the distance between the rising-setting line and the gnomon by the gnomon, and multiply by 12. That is the equinoctial shadow. Or find it as follows without the rising-setting line.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अर्कसङ्गुणितम्} (\emph{multiply by 12})}{Bhūtasaṃkhyā: arka (Sun) = 12, here the 12-digit standard gnomon.}
\NoteItem{Ink}{MATH}{\SA{विषुवच्छायैवं} \SA{वा} \SA{विनोदयास्तमयसूत्रेण} (\emph{That is the equinoctial shadow. Or find it as follows without the rising-setting line.})}{The distance from the rising-setting line to the foot of the gnomon is śaṅkutala = śaṅku tan φ, so (śaṅkutala / śaṅku) \(\times\) 12 = 12 tan φ = viṣuvacchāyā. Sudhākara notes (read from the page image, p. 400) that evam points forward to the next verse (BG\_22.30), which finds the equinoctial shadow without the rising-setting line from two observations on the same day as Δ(bhuja)/Δ(śaṅku) \(\times\) 12.}
\NotesEnd
\VerseBi{22.30}{\SA{प्राच्यपराशङ्कुत}\allowbreak{}\SA{लान्तरद्वयान्तरयुतिः} \SA{समान्यदिशोः} \SA{।}\\
\SA{द्वादशगुणिता} \SA{विषुवच्छाया} \SA{शङ्क्वन्तरविभक्ता} \mbox{\SA{॥}~\SA{३०}~\SA{॥}}}{Take the difference of the two distances between the east-west line and the base of the gnomon when they lie in the same direction, or their sum when they lie in opposite directions. Multiply by 12 and divide by the difference of the two gnomons. That gives the equinoctial shadow.}
\NotesBegin
\NoteItem{Sea}{TERM}{śaṅkutala (\emph{base of the gnomon})}{Here śaṅkutala is the foot of the vertical plumb line (gnomon) dropped from the staff onto the horizontal plane, rather than the segment from the rising-setting line as in 22.28.}
\NoteItem{Ink}{MATH}{prācyaparāśaṅkutalāntaradvayāntarayutiḥ (\emph{difference ... or their sum})}{Assumes two observations of the Sun at different altitudes on the same day so the declination and amplitude remain constant and cancel out, and the difference of the two gnomons is nonzero.}
\NotesEnd
\VerseBi{22.31}{\SA{शङ्कुप्राच्यपरान्त}\allowbreak{}\SA{रशङ्क्वग्रैक्यमु}\allowbreak{}\SA{दगन्तरं} \SA{याम्ये} \SA{।}\\
\SA{लम्बगुणं} \SA{यष्टिहृतं} \SA{क्रान्तिज्यातो} \SA{रविः} \SA{प्राग्वत्} \mbox{\SA{॥}~\SA{३१}~\SA{॥}}}{Add the distance between the gnomon and the east-west line to the gnomon-offset when the gnomon lies north, or take their difference when it lies south. Multiply by the Sine of the colatitude and divide by the staff to get the Sine of the declination. From that, find the Sun as before.}
\NotesBegin
\NoteItem{Sea}{TERM}{śaṅkvagra (\emph{gnomon-offset})}{Literally ``gnomon-amplitude'', Brahmagupta's synonym here for the north-south offset of the gnomon's foot from the rising-setting line (gnomon times equinoctial shadow divided by 12, called śaṅkutala in 22.28).}
\NoteItem{Ink}{MATH}{udag antaraṃ yāmye (\emph{when the gnomon lies north ... when it lies south})}{Assumes a northern geographical latitude, where the gnomon-offset lies south of the rising-setting line.}
\NotesEnd
\VerseBi{22.32}{\SA{अपसृतिरन्यशलाकागुणा} \SA{शलाकान्तरेण} \SA{भक्ता} \SA{भूः} \SA{।}\\
\SA{भूः} \SA{स्वशलाकागुणिता} \SA{यष्टिविभक्ता} \SA{गृहाद्यौच्च्यम्} \mbox{\SA{॥}~\SA{३२}~\SA{॥}}}{Multiply the distance you stepped back by the other pointer and divide by the difference of the two pointers to get the ground distance. Multiply that ground distance by its own pointer and divide by the staff to get the height of a house or the like.}
\NotesBegin
\NoteItem{Ink}{MATH}{gṛhādyauccyam (\emph{height of a house or the like})}{Assumes level ground with the staff held horizontally and a vertical pointer at its far end; gives the height above eye level, so eye height must be added unless sighting from ground level.}
\NotesEnd
\VerseBi{22.33}{\SA{दृष्ट्या} \SA{गुणिताऽपसृतिर्दृष्टिविशेषेण} \SA{भाजिता} \SA{भूमिः} \SA{।}\\
\SA{भूमिः} \SA{स्वदृष्टिभक्ता} \SA{शलाकया} \SA{सङ्गुणोच्छ्रायः} \mbox{\SA{॥}~\SA{३३}~\SA{॥}}}{Multiply the distance you stepped back by the sight-distance and divide by the difference of the two sight-distances to get the ground distance. Divide that ground distance by its own sight-distance and multiply by the pointer to get the height.}
\NotesBegin
\NoteItem{Ochre}{SLIP}{dṛṣṭyā guṇitā ... ucchrāyaḥ (\emph{Multiply ... to get the height})}{Omitted in the 1497 manuscript (where the scribe jumped from 22.32 to the end of 22.33 and struck out those words) and in the 1966 edition; preserved in the 1902 print with Sudhākara's commentary and diagram (p. 402, read from the page image).}
\NoteItem{Sea}{TERM}{dṛṣṭi (\emph{sight-distance})}{Here and in 22.36, the horizontal distance from the eye to a vertical pointer of fixed height (whereas in 22.32 the horizontal staff is fixed and the pointer varies).}
\NoteItem{Ink}{MATH}{dṛṣṭyā guṇitā ... svadṛṣṭibhaktā (\emph{by the sight-distance ... by its own sight-distance})}{Unlike 22.32 (which multiplies by the other station's pointer), here the multiplier in the first step must be the same station's sight-distance that you divide by in the second step (D = d*r1/|r2-r1|, H = D*s/r1), where d (apasṛti) is the distance between the two eye positions (as proved by Sudhākara, p. 402, read from the page image); gives height above eye level on level ground.}
\NotesEnd
\VerseBi{22.34}{\SA{लम्बनिपातान्तरकं} \SA{लम्बौच्च्यान्तरविभक्तमधिकगुणम्} \SA{।}\\
\SA{भूर्लम्बान्तरगुणिता} \SA{लम्बनिपातान्तरविभक्ता} \mbox{\SA{॥}~\SA{३४}~\SA{॥}}}{Divide the distance between the plumb-line drops by the difference of the plumb-line heights and multiply by the greater plumb line to get the ground distance. Multiply that ground distance by the difference of the plumb lines and divide by the distance between the plumb-line drops.}
\NotesBegin
\NoteItem{Ink}{MATH}{bhūḥ (\emph{ground distance})}{Assumes level ground; the first rule uses a sighting of the house's base (where the eye's plumb line is the greater one), and the second uses a sighting of the top from the same station to yield the quotient used in 22.35.}
\NotesEnd
\VerseBi{22.35}{\SA{लब्धोनो} \SA{दृग्लम्बो} \SA{दृग्लम्बादग्रलम्बके} \SA{हीने} \SA{।}\\
\SA{अधिकेऽधिको} \SA{गृहौच्च्यं} \SA{तलाग्रवेधद्वयाद्यष्ट्या} \mbox{\SA{॥}~\SA{३५}~\SA{॥}}}{Subtract that quotient from the eye's plumb line when the tip's plumb line is less than the eye's plumb line, or add it when the tip's plumb line is greater. That gives the height of the house from two sightings with the staff, of the base and the top.}
\VerseBi{22.36}{\SA{दृष्टिर्दृग्लम्बगुणा} \SA{विभाजिताऽधःशलाकया} \SA{भूमिः} \SA{।}\\
\SA{सकलशलाकागुणिता} \SA{भूमिर्दृष्ट्या} \SA{हृतोच्छ्रायः} \mbox{\SA{॥}~\SA{३६}~\SA{॥}}}{Multiply the sight-distance by the eye's plumb line and divide by the lower pointer to get the ground distance. Multiply that ground distance by the whole pointer and divide by the sight-distance to get the height.}
\NotesBegin
\NoteItem{Sea}{TERM}{dṛṣṭiḥ (\emph{sight-distance})}{The 1497 manuscript reads yaṣṭi (``the staff'') here instead of dṛṣṭiḥ, while the 1902 print (p. 404, read from the page image) and 1966 edition read dṛṣṭiḥ, and all three witnesses read dṛṣṭyā in line 2.}
\NoteItem{Ink}{MATH}{adhaḥśalākayā ... sakalaśalākāguṇitā (\emph{lower pointer ... whole pointer})}{A vertical pointer is held at horizontal distance dṛṣṭi from the eye (at height dṛglamba above level ground) so its lower part below eye level sights the base and its full length spans base to top; dṛṣṭi cancels in the height (H = dṛglamba * sakalaśalākā / adhaḥśalākā), giving full height from the ground.}
\NotesEnd
\VerseBi{22.37}{\SA{मित्वा} \SA{गृहैकदेशं} \SA{विद्ध्वेष्टशलाकयान्यया} \SA{सर्वम्} \SA{।}\\
\SA{प्रथमशलाकाभक्तं} \SA{मितं} \SA{द्वितीयागुणितमौच्च्यम्} \mbox{\SA{॥}~\SA{३७}~\SA{॥}}}{Measure one part of the house, sight that part with a chosen pointer, and sight the whole house with another pointer. Divide the measured part by the first pointer and multiply by the second pointer to get the height.}
\NotesBegin
\NoteItem{Ink}{MATH}{prathamaśalākābhaktaṃ ... dvitīyāguṇitam (\emph{Divide ... by the first pointer and multiply by the second pointer})}{Assumes both sightings are taken from the same station with the vertical pointer held at the same horizontal distance from the eye.}
\NotesEnd
\VerseBi{22.38}{\SA{यष्ट्या} \SA{हृताच्छलाका} \SA{त्रिज्याघाताद्धनुर्गृहान्तरकम्} \SA{।}\\
\SA{यैरुक्तं} \SA{मूर्खास्ते} \SA{यतो} \SA{न} \SA{दृष्ट्यन्तरं} \SA{दृग्ज्या} \mbox{\SA{॥}~\SA{३८}~\SA{॥}}}{Some have said that if you multiply the pointer by the Radius, divide by the staff, and take the arc, you get the distance between houses. They are fools, because the distance between sight-lines is not the Sine of the zenith distance.}
\NotesBegin
\NoteItem{Ochre}{DOUBT}{gṛhāntarakam (\emph{the distance between houses})}{All three witnesses (1902 print p. 405, read from the page image, 1497 MS, and 1966) read gṛhāntarakam (``distance between houses'' or ``interval of a house'', matching gṛha in 22.32, 22.35, and 22.37), while 1902 reads dṛṣṭāntaraṃ against 1497 MS/1966 dṛṣṭyantaraṃ. Sudhākara (p. 405, read from the page image) keeps gṛhāntarakam as the angle subtended by a house and thinks Brahmagupta's objection is wrong, but gṛhāntarakam may be an early archetype slip for grahāntarakam (``angular distance between two planets''). Either way, the gap between two sight-lines (dṛṣṭyantara) is a chord (2Y sin(theta/2)) or tangent leg, not a Sine like dṛgjyā (Y sin z).}
\NotesEnd
\VerseBi{22.39}{\SA{मूले} \SA{द्व्यङ्गुलविपुलः} \SA{सूच्यग्रो} \SA{द्वादशाङ्गुलोच्छ्रायः} \SA{।}\\
\SA{शङ्कुस्तलाग्रविद्धोऽ}\allowbreak{}\SA{ग्रवेधलम्बादृजुर्धार्यः} \mbox{\SA{॥}~\SA{३९}~\SA{॥}}}{The gnomon is 2 digits wide at the base, pointed like a needle at the tip, and 12 digits high. Bore it through from base to tip. Hold it straight by a plumb line from the hole at the tip.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{लम्बादृजुर्धार्यः} (\emph{Hold it straight by a plumb line})}{Restored from the 1497 MS (lambād ṛjur ddhāryaḥ, echoed by 1966 lambād vāryaḥ and matching dhārya in 22.08, 22.09, and 22.19), replacing Dvivedin's 1902 conjecture lambād ṛjur jñeyaḥ (p. 406, read from the page image).}
\NotesEnd
\VerseBi{22.40}{\SA{छायां} \SA{दृग्ज्यां} \SA{दृष्टिं} \SA{छायाकर्णमवलम्बकं} \SA{शङ्कुम्} \SA{।}\\
\SA{परिकल्प्य} \SA{शङ्कुयन्त्रे} \SA{योज्यं} \SA{घटिकादि} \SA{यष्ट्युक्तम्} \mbox{\SA{॥}~\SA{४०}~\SA{॥}}}{Take the shadow as the Sine of the zenith distance, the hypotenuse of the shadow as the sight-line, and the gnomon as the plumb line. With that setup, apply to the gnomon instrument the rules for ghaṭikās and the rest that were taught for the staff.}
\NotesBegin
\NoteItem{Sea}{TERM}{dṛṣṭi; avalambaka (\emph{sight-line; plumb line})}{In the staff pointed at the Sun, dṛṣṭi is the slant sighting length along the staff (matching chāyākarṇa, the hypotenuse) and avalambaka is the vertical plumb line from the tip (matching śaṅku, the gnomon). The 1497 MS and 1966 edition read yaṣṭim (``staff'') in place of dṛṣṭim (1902 print, p. 406, read from the page image).}
\NotesEnd
\VerseBi{22.41}{\SA{घटिका} \SA{कलसार्धाकृति} \SA{ताम्रं} \SA{पात्रं} \SA{तलेऽपृथुच्छिद्रम्} \SA{।}\\
\SA{मध्ये} \SA{तज्जलमज्जनषष्ट्या} \SA{द्युनिशं} \SA{यथा} \SA{भवति} \mbox{\SA{॥}~\SA{४१}~\SA{॥}}}{The water clock is a copper vessel shaped like half a jar, with a narrow hole at the center of its bottom, made so that 60 sinkings of it in water make one day and night.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{घटिका} (\emph{water clock})}{The same Sanskrit word names both this sinking hemispherical copper bowl and the time unit (\(\tfrac{1}{60}\) of a day and night, 24 minutes) measured by one sinking.}
\NoteItem{Sea}{TERM}{\SA{तलेऽपृथुच्छिद्रम्} \SA{।} \SA{मध्ये} (\emph{with a narrow hole at the center of its bottom})}{Written as one compound apṛthucchidram from the 1497 MS and 1966 edition; the 1902 print (p. 406, read from the page image) had a stray space before cchidram.}
\NotesEnd
\VerseBi{22.42}{\SA{मध्याद्} \SA{व्यस्तनतांशैः} \SA{कपालकं} \SA{दिक्स्थसूत्रमध्याग्रात्} \SA{।}\\
\SA{व्यस्तोन्नतांशविवरे} \SA{सूत्रैक्यापाततो} \SA{नाड्यः} \mbox{\SA{॥}~\SA{४२}~\SA{॥}}}{Mark the bowl from the center with reversed degrees of zenith distance. From the central point of the threads stretched in the cardinal directions, you get the nāḍikās from where the shadow of the crossing of the threads falls in the space of the reversed degrees of altitude.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{मध्याद्} \SA{व्यस्तनतांशैः} (\emph{from the center with reversed degrees of zenith distance})}{Restored from the 1497 MS (madhyādyastanatāṃśaiḥ) and 1966 edition (madhyādhvyastanatāṃśaiḥ), matching vyastonnatāṃśa (``reversed degrees of altitude'') in the second half; the 1902 print (p. 406, read from the page image) had corrupt madhyādyasvanatāṃśaiḥ.}
\NoteItem{Ochre}{DOUBT}{\SA{सूत्रैक्यापाततो} (\emph{where the shadow of the crossing of the threads falls})}{Very compressed phrasing; sūtraikyāpātataḥ is literally ``from the fall of the crossing of the threads'' (i.e., its shadow on the opposite inner wall of the bowl). Sudhākara (pp. 406-407, read from the page image) takes it as aligning a center thread with the shadow onto the rim; the 1497 MS and 1966 corrupt madhyāgrāt to magrāgrāt.}
\NotesEnd
\VerseBi{22.43}{\SA{अथवा} \SA{कपालके} \SA{नाडिकादि} \SA{सर्वं} \SA{यथा} \SA{धनुष्युक्तम्} \SA{।}\\
\SA{कर्त्तरियन्त्रं} \SA{स्थूलं} \SA{कृतं} \SA{यतोऽन्यैर्वदामि} \SA{ततः} \mbox{\SA{॥}~\SA{४३}~\SA{॥}}}{Or else in the bowl, find the nāḍikās and everything else just as taught for the bow. The scissors instrument is rough, but since others have made it, I will describe it.}
\VerseBi{22.44}{\SA{दिक्स्थितफलकद्वियुतिस्तले} \SA{तदग्रस्थसूत्रयोर्मध्ये} \SA{।}\\
\SA{कीलस्तच्छायाग्रात्} \SA{कर्त्तर्या} \SA{नाडिकाः} \SA{स्थूलाः} \mbox{\SA{॥}~\SA{४४}~\SA{॥}}}{Join two boards at the bottom and set them in the cardinal directions. Put a pin at the center of the two threads stretched across their ends. From the tip of its shadow, you get rough nāḍikās with the scissors.}
\NotesBegin
\NoteItem{Sea}{TERM}{kartaryā (\emph{with the scissors})}{Literally ``by the scissors'', from the two boards joined at the bottom like open blades (Sudhākara, p. 407, read from the page image, takes them as lower semicircular halves of the equatorial and meridian circles).}
\NotesEnd
\VerseBi{22.45}{\SA{दृष्ट्यौच्च्यं} \SA{समपीठं} \SA{यष्टिव्यासार्धमङ्कितं} \SA{परिधौ} \SA{।}\\
\SA{दिग्भगणांशैर्मूर्धन्यग्रा} \SA{घटिकादि} \SA{यष्ट्युक्तम्} \mbox{\SA{॥}~\SA{४५}~\SA{॥}}}{Make a level seat at eye height with a radius equal to the staff, marked around its circumference with the cardinal directions and the degrees of a revolution. On its top you find the Sine of the amplitude, and the ghaṭikās and the rest are as taught for the staff.}
\NotesBegin
\NoteItem{Sea}{TERM}{agrā (\emph{Sine of the amplitude})}{Sighting the rising or setting Sun across the flat top of this eye-level disk of radius equal to the staff gives the amplitude directly on its surface (the 1902 print, p. 408, read from the page image, has a footnote asterisk after agrā).}
\NotesEnd
\VerseBi{22.46}{\SA{नलको} \SA{मूले} \SA{विद्धस्तत्स्रुतिघटिकोद्धृतः} \SA{समुच्छ्रायः} \SA{।}\\
\SA{लब्धाङ्गुलैस्तु} \SA{तैर्नाडिकाक्रियायन्त्रसिद्धिरतः} \mbox{\SA{॥}~\SA{४६}~\SA{॥}}}{Pierce a hollow tube at its base and divide its full height by the ghaṭikās it takes to drain out. With those resulting digits, you next build instruments that mark the nāḍikās.}
\NotesBegin
\NoteItem{Ink}{MATH}{tatsrutighaṭikoddhṛtaḥ samucchrāyaḥ (\emph{divide its full height by the ghaṭikās it takes to drain out})}{Assumes a uniform drop in water level per ghaṭikā, whereas in a straight cylinder outflow slows as the water head drops by Torricelli's law.}
\NotesEnd
\VerseBi{22.47}{\SA{घटिकाङ्गुलान्तरस्थैश्चीर्यां} \SA{गुटकैर्घटीधृतैरन्यः} \SA{।}\\
\SA{उपरि} \SA{नरोऽन्तः} \SA{सुषिरस्तिर्यक्} \SA{कीलोऽस्य} \SA{मुखमध्ये} \mbox{\SA{॥}~\SA{४७}~\SA{॥}}}{Set up another tube with pellets held in a jar and spaced on a cord at intervals of those ghaṭikā-digits. On top sits a man, hollow inside, with a horizontal pin in the middle of his mouth.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{नरोऽन्तः} \SA{सुषिरस्} (\emph{a man, hollow inside})}{Restored from the 1497 MS (naro 'ntaḥ, ``hollow inside''); 1902 printed naronaḥ (p. 408, read from the page image; Sudhākara conjectured naro 'dhaḥ) and 1966 printed naro 'taḥ.}
\NoteItem{Ochre}{DOUBT}{ghaṭīdhṛtair anyaḥ (\emph{held in a jar ... another tube})}{All three witnesses have anyaḥ (1902 p. 408, 1497 MS ghaṭīdhṛtīr anyaḥ, 1966 ghaṭīdhṛtair anyaḥ), apparently referring back to nalakaḥ (``tube'') in 22.46; Sudhākara (pp. 408-409, read from the page image) emends anyaḥ to yuktā and explains ghaṭīdhṛtaiḥ as pellets fixed for the ghaṭīs rather than held in a jar.}
\NotesEnd
\VerseBi{22.48}{\SA{कीलोपरिगामिन्यां} \SA{चीर्यां} \SA{बद्धं} \SA{सपारदमलाबु} \SA{।}\\
\SA{स्रवति} \SA{जले} \SA{क्षिपति} \SA{नरो} \SA{गुटिकां} \SA{कूर्मादयश्चैवम्} \mbox{\SA{॥}~\SA{४८}~\SA{॥}}}{Tie a gourd holding mercury to the cord that runs over the pin. As the water drains out, the man drops a pellet, and tortoises and the like work in the same way.}
\NotesBegin
\NoteItem{Sea}{TERM}{cīrī; sapāradam alābu (\emph{cord; gourd holding mercury})}{cīrī is literally a strip of cloth or cord; mercury inside the hollow gourd weights the float so it pulls the cord steadily down as the water level drops.}
\NotesEnd
\VerseBi{22.49}{\SA{जलपूर्णकृतघटीभिः} \SA{स्तनास्यकर्णादिभिर्जलं} \SA{क्षिपति} \SA{।}\\
\SA{पुरुषोऽन्यद्वा} \SA{सत्त्वं} \SA{चक्रचतुष्कस्य} \SA{कृतमुपरि} \mbox{\SA{॥}~\SA{४९}~\SA{॥}}}{A human figure or another creature built on top of four wheels sprays out water from its breasts, mouth, ears, and the like by means of jars filled with water.}
\VerseBi{22.50}{\SA{एवं} \SA{वधूवरं} \SA{नाडिकाङ्गुलैः} \SA{संयुता} \SA{वरे} \SA{योज्या} \SA{।}\\
\SA{युद्धानि} \SA{मल्लगजमहिषमेषविविधायुधभृतां} \SA{च} \mbox{\SA{॥}~\SA{५०}~\SA{॥}}}{In the same way, make a bride and groom. Linked by the nāḍikā-digits, the bride is brought to the groom. Make battles of wrestlers, elephants, buffaloes, rams, and bearers of various weapons as well.}
\NotesBegin
\NoteItem{Sea}{TERM}{saṃyutā vare yojyā (\emph{Linked ... the bride is brought to the groom})}{The 1902 print (p. 410, read from the page image) shifts from neuter vadhūvaram (``bride and groom'') to feminine saṃyutā ... yojyā (supplying ``the bride''; Sudhākara explains a pellet passing each ghaṭikā from groom to bride), whereas the 1497 manuscript and 1966 edition keep neuter agreement with saṃsthite 'ntare yojyam (``set in the interval, to be joined'').}
\NotesEnd
\VerseBi{22.51}{\SA{निगिरति} \SA{गिरति} \SA{च} \SA{घटिकाङ्गुलाङ्कितैः} \SA{खण्डकैर्मयूरोऽहिम्} \SA{।}\\
\SA{चीर्यामेवं} \SA{गुडकैरुपरिस्थैर्ब्रह्मचार्याद्यैः} \mbox{\SA{॥}~\SA{५१}~\SA{॥}}}{A peacock swallows and spits out a snake in segments marked by the ghaṭikā-digits. In the same way, with pellets on a cord and Vedic students and the like set on top,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{निगिरति} \SA{गिरति} \SA{च} (\emph{swallows and spits out})}{Restored from the 1497 MS (standard postpositive ca in A B ca); the 1902 print (p. 410, read from the page image) omitted ca (one mora short) and the 1966 edition omitted girati.}
\NoteItem{Sea}{TERM}{\SA{खण्डकैर्मयूरोऽहिम्} (\emph{segments})}{khaṇḍakaiḥ (``by segments'', in sandhi khaṇḍakair mayūro 'him); the 1497 MS and 1966 edition read gaṇḍakaiḥ/gaṇḍikaiḥ (``joints/sections'').}
\NoteItem{Sea}{TERM}{\SA{चीर्यामेवं} \SA{गुडकैरुपरिस्थैर्ब्रह्मचार्याद्यैः} (\emph{In the same way, with pellets on a cord and Vedic students and the like set on top})}{brahmacārin is a celibate Vedic student, here a stock figure in water-clock automata (1497 MS and 1966 read brahmacaryādyaiḥ); guḍaka is a variant of guṭaka (``pellet, ball'', also ``sweet-ball''). Following Sudhākara (p. 410, read from the page image), 22.51b links directly into 22.52a as the mechanism striking the drum or bell.}
\NotesEnd
\VerseBi{22.52}{\SA{कीलोत्क्षेपाभिहतः} \SA{पटहः} \SA{शब्दं} \SA{करोति} \SA{घण्टा} \SA{वा} \SA{।}\\
\SA{एवं} \SA{यन्त्रसहस्राण्यनेन} \SA{बीजेन} \SA{कार्याणि} \mbox{\SA{॥}~\SA{५२}~\SA{॥}}}{a drum or a bell struck by the lifting of a pin makes a sound. In this way, you can build thousands of instruments from this seed.}
\NotesBegin
\NoteItem{Sea}{TERM}{bījena (\emph{from this seed})}{bīja (``seed'') means the underlying mechanical principle from which countless devices can be constructed.}
\NotesEnd
\VerseBi{22.53}{\SA{लघुदारुमयं} \SA{चक्रं} \SA{समसुषिरारान्तरं} \SA{पृथगराणाम्} \SA{।}\\
\SA{अर्धे} \SA{पारदपूर्णे} \SA{मध्ये} \SA{सुश्लिष्टकृतसन्धौ} \mbox{\SA{॥}~\SA{५३}~\SA{॥}}}{Make a wheel of light wood with hollow spokes spaced evenly apart. Fill half of each spoke separately with mercury inside, and seal the joints tightly.}
\VerseBi{22.54}{\SA{तिर्यक्कीलो} \SA{मध्ये} \SA{द्व्याधारस्थोऽस्य} \SA{पारदे} \SA{व्रजति} \SA{।}\\
\SA{छिद्राण्यूर्ध्वं} \SA{चक्रकमजस्रमेवाम्बरे} \SA{भ्रमति} \mbox{\SA{॥}~\SA{५४}~\SA{॥}}}{Set a horizontal pin through its center resting on two supports. As the mercury runs into the cavities, the upright wheel turns endlessly in the air.}
\NotesBegin
\NoteItem{Sea}{TERM}{ūrdhvam (\emph{upright})}{Taken here with cakrakam (``the upright wheel'', matching 22.55), though it can also modify vrajati (``as the mercury runs upward into the cavities'', matching the 1902 print's chidrāṇy ūrdhvaṃ bhramati and Sudhākara's commentary, pp. 410-411, read from the page image).}
\NoteItem{Ink}{MATH}{cakrakam ajasram evāmbare bhramati (\emph{the upright wheel turns endlessly in the air})}{Brahmagupta describes this sealed mercury wheel as a self-turning perpetual-motion clock, one of the earliest accounts of a perpetual-motion machine; by conservation of energy, a closed gravity-driven wheel cannot rotate continuously on its own.}
\NotesEnd
\VerseBi{22.55}{\SA{छिद्रे} \SA{स्वधिया} \SA{क्षेप्यं} \SA{समं} \SA{तथा} \SA{पारदं} \SA{यथा} \SA{भ्रमति} \SA{।}\\
\SA{कालसममिष्टमा}\allowbreak{}\SA{नैश्चक्रकमुत्तानमूर्ध्वं} \SA{वा} \mbox{\SA{॥}~\SA{५५}~\SA{॥}}}{Use your own ingenuity to pour mercury evenly into the cavity so that the wheel, whether flat or upright, turns in step with time in whatever measures you choose.}
\NotesBegin
\NoteItem{Ink}{MATH}{cakrakam uttānam ūrdhvaṃ vā (\emph{the wheel, whether flat or upright})}{A horizontal (uttāna) wheel experiences no gravitational torque in its plane of rotation at all; like the upright wheel of 22.54, it cannot rotate perpetually by itself.}
\NotesEnd
\VerseBi{22.56}{\SA{कीलस्योपरिगामिनि} \SA{तत्पर्ययसूत्रके} \SA{धृतमलावु} \SA{।}\\
\SA{प्राग्वन्नलके} \SA{प्रक्षिप्य} \SA{नाडिका} \SA{स्रवति} \SA{पानीये} \mbox{\SA{॥}~\SA{५६}~\SA{॥}}}{Attach a gourd to the cord that runs over the pin and winds around it, and place it in the tube as before. As the water drains out, you get a nāḍikā.}
\NotesBegin
\NoteItem{Sea}{TERM}{tatparyayasūtrake; alāvu (\emph{the cord that runs over the pin and winds around it; gourd})}{paryaya means revolution or turn, so wrapping the float's cord around the axle drives the wheel steadily as the gourd sinks in the draining tube (Sudhākara, p. 411, read from the page image, explains one turn per nāḍikā). The 1497 MS reads nattiryaksūtrake (slip for tattiryaksūtrake, ``its horizontal cord'', echoed by 1966 tiryaksūtrake); alāvu is a spelling variant of alābu (``gourd'').}
\NotesEnd
\VerseBi{22.57}{\SA{करणैर्ज्याक्षिप्रचलनमेवं} \SA{शरमोक्षणं} \SA{स्वशब्दाश्च} \SA{।}\\
\SA{अध्यायो} \SA{द्वाविंशो} \SA{यन्त्रेष्वार्यास्त्रिपञ्चाशत्} \mbox{\SA{॥}~\SA{५७}~\SA{॥}}}{In the same way, by mechanical devices, you can make a bowstring snap swiftly, loose arrows, and produce their own sounds. This is Chapter 22, on instruments, in 53 āryā verses.}
\NotesBegin
\NoteItem{Sea}{TERM}{jyā; svaśabdāś ca (\emph{bowstring; their own sounds})}{Here jyā has its literal meaning ``bowstring'', not trigonometric Sine. For śaramokṣaṇaṃ svaśabdāś ca (1902 print, p. 411, read from the page image), the 1497 manuscript reads śaramokṣaśaṅkhaśabdāś ca (``loosing arrows and conch-shell sounds''), echoed by 1966's misprinted śaramokṣaśaṃsvaśabāś ca.}
\NoteItem{Ink}{MATH}{āryās tripañcāśat (\emph{53 āryā verses})}{Brahmagupta counts 53 āryā verses although this closing verse is numbered 22.57 in the 1902 print (p. 411, read from the page image), because verses 22.1--3 belong to Chapter 21 in the 1497 manuscript and 1966 edition (leaving 53 verses in 22.4--56 before this closing verse, or 54 including it; with 22.33 also absent, the 1966 edition numbers this verse 53, while the 1497 manuscript writes 54 because it skipped number 29).}
\NotesEnd
\BGChapter{23}{CHAPTER 23}{\SA{मान}}{Māna}{Measures}{The nine measures of time (solar, lunar, sidereal, civil, human, ancestral, shining ones, Brahmā, and Jupiter), the six seasons, and deriving the Earth's shadow diameter.}{Ch. 23 · Measures}
\VerseBi{23.1}{\SA{सौरेणाब्दा} \SA{मासास्तिथयश्चान्द्रेण} \SA{सावनैर्दिवसाः} \SA{।}\\
\SA{दिनमासाब्दपमध्या} \SA{न} \SA{तद्विनाऽर्केन्दुमानाभ्याम्} \mbox{\SA{॥}~\SA{१}~\SA{॥}}}{Years come from the solar measure, and months and lunar days from the lunar measure. Civil measures give days, the lords of the day, month, and year, and the mean planets. You do not get that without the measures of the Sun and Moon.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{दिनमासाब्दपमध्याः} (\emph{the lords of the day, month, and year, and the mean planets})}{dinapa, māsapa, abdapa (planetary lords of the day, month, and year) and madhyāḥ (mean planets), all computed from civil days elapsed (ahargaṇa)}
\NoteItem{Ink}{MATH}{\SA{न} \SA{तद्विनाऽर्केन्दुमानाभ्याम्} (\emph{You do not get that without the measures of the Sun and Moon})}{Sudhākara Dvivedī (read from the page image) glosses tat as the civil measure (ahargaṇa, elapsed civil days), which cannot be computed without the solar and lunar measures (via intercalary months and omitted lunar days); Brahmagupta always construes vinā with instrumental or ablative, here arkendumānābhyām}
\NotesEnd
\VerseBi{23.2}{\SA{मानानि} \SA{सौरचान्द्रार्क्षसावनानि} \SA{ग्रहानयनमेभिः} \SA{।}\\
\SA{मानैः} \SA{पृथक्} \SA{चतुर्भिः} \SA{संव्यवहारोऽत्र} \SA{लोकस्य} \mbox{\SA{॥}~\SA{२}~\SA{॥}}}{The measures are solar, lunar, sidereal, and civil. With these you compute the planets. By the four measures separately, people here carry on their practical affairs.}
\VerseBi{23.3}{\SA{युगवर्षविषुव}\allowbreak{}\SA{दयनर्त्त्वहर्नि}\allowbreak{}\SA{शोर्वृद्धिहानयः} \SA{सौरात्} \SA{।}\\
\SA{तिथिकरणाधिक}\allowbreak{}\SA{मासोनरात्रप}\allowbreak{}\SA{र्वक्रियाश्चान्द्रात्} \mbox{\SA{॥}~\SA{३}~\SA{॥}}}{From the solar measure come yugas, years, equinoxes, solstices, seasons, and the increase and decrease of day and night. From the lunar measure come lunar days, half lunar days, intercalary months, omitted lunar days, and rites at new and full moons.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{पर्वक्रियाः} (\emph{rites at new and full moons})}{parvan is syzygy (new or full moon) and kriyā is a ritual observance}
\NotesEnd
\VerseBi{23.4}{\SA{यज्ञसवनप्रमा}\allowbreak{}\SA{णग्रहगत्युप}\allowbreak{}\SA{वाससूतकचिकित्साः} \SA{।}\\
\SA{सावनमानाज्ज्ञेयाः} \SA{प्रायश्चित्तक्रियाश्चान्याः} \mbox{\SA{॥}~\SA{४}~\SA{॥}}}{From the civil measure you determine the length of sacrifices and soma-pressings, the daily motion of the planets, fasts, periods of birth-impurity, medical treatments, rites of expiation, and other rites.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{यज्ञसवनप्रमाण} (\emph{the length of sacrifices and soma-pressings})}{duration in civil days of Vedic sacrifices (yajña) and daily soma-pressings (savana), from which sāvana takes its name}
\NoteItem{Sea}{TERM}{\SA{सूतक} (\emph{periods of birth-impurity})}{sūtaka, the span of ritual impurity following childbirth, counted in civil days}
\NoteItem{Sea}{TERM}{\SA{प्रायश्चित्तक्रियाः} (\emph{rites of expiation})}{prāyaścitta, ritual expiation or amends counted in civil days}
\NotesEnd
\VerseBi{23.5}{\SA{नक्षत्रसावनदिनात्} \SA{सूर्यादीनां} \SA{स्वसावनदिनानि} \SA{।}\\
\SA{यस्मात्} \SA{तस्मादार्क्षं} \SA{दुरधिगमं} \SA{मन्दबुद्धीनाम्} \mbox{\SA{॥}~\SA{५}~\SA{॥}}}{Because the Sun and the other planets get their own civil days from the sidereal civil day, slow minds find the sidereal measure hard to grasp.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{नक्षत्रसावनदिनात्} \SA{सूर्यादीनां} \SA{स्वसावनदिनानि} (\emph{the Sun and the other planets get their own civil days from the sidereal civil day})}{a planet's own civil day runs from one rising of that planet to the next; its count in a kalpa is the sidereal days minus the planet's revolutions}
\NotesEnd
\VerseBi{23.6}{\SA{मानुष्यपित्र्यदैव}\allowbreak{}\SA{ब्राह्माण्यष्टावमू}\allowbreak{}\SA{र्त्तकालस्य} \SA{।}\\
\SA{उक्तानि} \SA{ज्ञानार्थं} \SA{बार्हस्पत्यं} \SA{नवममन्यत्} \mbox{\SA{॥}~\SA{६}~\SA{॥}}}{The human measure and those of the ancestors, the shining ones, and Brahmā make eight measures stated for knowing formless time. The measure of Jupiter is a separate ninth.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{पित्र्य} (\emph{the ancestors})}{pitrya (from pitṛ, ancestors, who live on the far side of the Moon; one ancestral day equals a lunar month)}
\NoteItem{Sea}{TERM}{\SA{दैव} (\emph{the shining ones})}{daiva (from deva, the shining ones, who live at Meru; one day of the shining ones equals a solar year)}
\NoteItem{Sea}{TERM}{\SA{ब्राह्माण्यष्टावमूर्त्तकालस्य} (\emph{formless time})}{amūrtakāla (in sandhi brāhmāṇyaṣṭāvamūrtakālasya), time as unembodied and intangible, made known through these eight measures (the four of 23.2 plus the four named here)}
\NoteItem{Sea}{TERM}{\SA{बार्हस्पत्यं} (\emph{The measure of Jupiter})}{Bārhaspatya (belonging to Bṛhaspati, Jupiter, the ninth measure); the 1902 print (p. 414, read from the page image) had the print slip vārhaspatyaṃ with va for ba in the verse (Sudhākara's commentary below and the 1966 edition read bārhaspatyaṃ).}
\NotesEnd
\VerseBi{23.7}{\SA{द्वौ} \SA{द्वौ} \SA{राशी} \SA{मकरादृतवः} \SA{षट्} \SA{सूर्यगतिवशाद्भाज्याः} \SA{।}\\
\SA{शिशिरवसन्तग्रीष्मा} \SA{वर्षाशरदः} \SA{सहेमन्ताः} \mbox{\SA{॥}~\SA{७}~\SA{॥}}}{From Capricorn onward, apportion the six seasons at two signs each according to the Sun's motion. They are late winter, spring, summer, the rains, autumn, and early winter.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{भाज्याः} (\emph{apportion})}{gerundive of \(\surd\)bhaj (to divide or allot), glossed vibhāganīyāḥ by Sudhākara Dvivedī (read from the page image); the 1497 MS and 1966 edition read yojyāḥ (to be joined or assigned), also metrical}
\NoteItem{Sea}{TERM}{\SA{शिशिरवसन्तग्रीष्मा} \SA{वर्षाशरदः} \SA{सहेमन्ताः} (\emph{late winter, spring, summer, the rains, autumn, and early winter})}{the six Indian seasons (śiśira, vasanta, grīṣma, varṣāḥ, śarad, hemanta), beginning at Capricorn (winter solstice)}
\NotesEnd
\VerseBi{23.8}{\SA{भूव्यासगुणो} \SA{भक्तः} \SA{क्वर्कव्यासान्तरेण} \SA{रविकर्णः} \SA{।}\\
\SA{भूमध्याद्भूछाया} \SA{दीर्घत्वं} \SA{चन्द्रकर्णोनम्} \mbox{\SA{॥}~\SA{८}~\SA{॥}}}{Multiply the Sun's hypotenuse by the Earth's diameter and divide by the difference between the diameters of the Earth and the Sun. That gives the length of the Earth's shadow from the center of the Earth. Subtract the Moon's hypotenuse from it.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{रविकर्णः} ... \SA{चन्द्रकर्णोनम्} (\emph{the Sun's hypotenuse ... the Moon's hypotenuse})}{karṇa is the hypotenuse of the planetary triangle, i.e., the true distance of the Sun or Moon from the Earth's center in yojanas}
\NoteItem{Sea}{TERM}{\SA{क्वर्कव्यासान्तरेण} (\emph{the difference between the diameters of the Earth and the Sun})}{ku (Earth) + arka (Sun) + vyāsa (diameter) + antara (difference), i.e., d\_S - d\_E}
\NoteItem{Ink}{MATH}{\SA{भूव्यासगुणो} \SA{भक्तः} \SA{क्वर्कव्यासान्तरेण} \SA{रविकर्णः} (\emph{Multiply the Sun's hypotenuse by the Earth's diameter and divide by the difference between the diameters of the Earth and the Sun})}{shadow cone length L = r\_S * d\_E / (d\_S - d\_E) by similar triangles; subtracting r\_M gives L - r\_M, the distance from the Moon to the cone's apex}
\NotesEnd
\VerseBi{23.9}{\SA{शेषं} \SA{भूव्यासगुणं} \SA{दीर्घत्वहृतं} \SA{शशाङ्ककक्षायाम्} \SA{।}\\
\SA{तमसो} \SA{व्यासः} \SA{शशिकर्णहृतस्त्रिज्यागुणो} \SA{लिप्ताः} \mbox{\SA{॥}~\SA{९}~\SA{॥}}}{Multiply that remainder by the Earth's diameter and divide by the length of the shadow. That gives the diameter of the shadow at the Moon's orbit. Divide it by the Moon's hypotenuse and multiply by the Radius to get minutes of arc.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{तमसः} (\emph{the shadow})}{tamas, literally darkness, Brahmagupta's term for the Earth's shadow in eclipses}
\NoteItem{Ink}{MATH}{\SA{शेषं} \SA{भूव्यासगुणं} \SA{दीर्घत्वहृतं} ... \SA{शशिकर्णहृतस्त्रिज्यागुणो} \SA{लिप्ताः} (\emph{Multiply that remainder by the Earth's diameter and divide by the length of the shadow ... Divide it by the Moon's hypotenuse and multiply by the Radius to get minutes of arc})}{linear shadow diameter d\_sh = (L - r\_M) * d\_E / L by similar triangles; angular diameter is R * d\_sh / r\_M in minutes of arc (exact small-angle conversion when r\_M is scaled to Radius R via Y * R / v\_M, or with radian-Radius 3,438'; Brahmagupta's Sine-table Radius is 3,270')}
\NotesEnd
\VerseBi{23.10}{\SA{रविकर्णहृता} \SA{त्रिज्या} \SA{क्वर्कव्यासान्तराहता} \SA{शोध्या} \SA{।}\\
\SA{त्रिज्याभूव्यासवधात्} \SA{शशिकर्णहृतात्} \SA{तमोव्यासः} \mbox{\SA{॥}~\SA{१०}~\SA{॥}}}{Divide the Radius by the Sun's hypotenuse and multiply by the difference between the diameters of the Earth and the Sun. Subtract this from the product of the Radius and the Earth's diameter divided by the Moon's hypotenuse. That gives the diameter of the shadow.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{तमोव्यासः} (\emph{the diameter of the shadow})}{tamas (darkness) for the Earth's shadow}
\NoteItem{Ink}{MATH}{\SA{रविकर्णहृता} \SA{त्रिज्या} ... \SA{त्रिज्याभूव्यासवधात्} \SA{शशिकर्णहृतात्} (\emph{Divide the Radius by the Sun's hypotenuse ... from the product of the Radius and the Earth's diameter divided by the Moon's hypotenuse})}{angular shadow diameter R * d\_E / r\_M - (R / r\_S) * (d\_S - d\_E), algebraically identical to substituting 23.8 into 23.9}
\NotesEnd
\VerseBi{23.11}{\SA{भूव्यासेन्दुगतिवधात्} \SA{क्वर्कव्यासान्तरार्कभुक्तिवधम्} \SA{।}\\
\SA{प्रोह्येन्दुमध्यभुक्त्या} \SA{तिथिगुणयाऽऽप्तं} \SA{तमोव्यासः} \mbox{\SA{॥}~\SA{११}~\SA{॥}}}{From the product of the Earth's diameter and the Moon's daily motion, subtract the product of the Sun's daily motion and the difference between the diameters of the Earth and the Sun. Divide the remainder by 15 times the Moon's mean daily motion. That gives the diameter of the shadow.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{तिथिगुणया} (\emph{15 times})}{bhūtasaṃkhyā: tithi (15 lunar days in a half-month) = 15; also 15 yojanas per minute of arc on the Moon's mean orbit}
\NoteItem{Sea}{TERM}{\SA{तमोव्यासः} (\emph{the diameter of the shadow})}{tamas (darkness) for the Earth's shadow}
\NoteItem{Ink}{MATH}{\SA{भूव्यासेन्दुगतिवधात्} ... \SA{प्रोह्येन्दुमध्यभुक्त्या} \SA{तिथिगुणयाऽऽप्तं} (\emph{From the product of the Earth's diameter and the Moon's daily motion ... Divide the remainder by 15 times the Moon's mean daily motion})}{(d\_E * v\_M - (d\_S - d\_E) * v\_S) / (15 * v\_M\_mean), where v\_M and v\_S are true daily motions; follows from 23.10 since every planet travels Y = 15 * v\_M\_mean yojanas/day (Moon's mean orbit 324,000 yojanas / 21,600' = 15 yojanas/'), so R / r\_P = v\_P / Y}
\NotesEnd
\VerseBi{23.12}{\SA{योऽधिकमासावमरात्रसम्भवज्ञः} \SA{स} \SA{वेत्ति} \SA{मानानि} \SA{।}\\
\SA{आर्याद्वादशभिरयं} \SA{मानाध्यायस्त्रयोविंशः} \mbox{\SA{॥}~\SA{१२}~\SA{॥}}}{Whoever knows how intercalary months and omitted lunar days arise knows the measures. This is the twenty-third chapter, the Chapter on Measures, in 12 āryā verses.}
\BGChapter{24}{CHAPTER 24}{\SA{संज्ञा}}{Saṃjñā}{Names}{Number-word conventions, the four equatorial reference cities, the list of chapters, the date (Śaka 550, 628 CE) and authorship of the treatise, and closing rules on solar eclipse altitude and intermediate shadows.}{Ch. 24 · Names}
\VerseBi{24.1}{\SA{यस्मात्} \SA{संप्रतिपत्तिर्न} \SA{संज्ञया} \SA{संज्ञिनो} \SA{विना} \SA{तस्मात्} \SA{।}\\
\SA{लोके} \SA{प्रसिद्धसंज्ञा} \SA{रूपादीनां} \SA{शशाङ्काद्याः} \mbox{\SA{॥}~\SA{१}~\SA{॥}}}{Because you cannot clearly understand what is named without a name, the names for 1 and the numbers that follow are those well known in the world, beginning with the Moon.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{संज्ञया} (\emph{name})}{saṃjñā is a technical name, designation, or convention.}
\NoteItem{Sea}{TERM}{\SA{संज्ञिनो} (\emph{what is named})}{Genitive of saṃjñin (``what bears a name''), restored from the 1497 MS; the 1902 print (p. 417, read from the page image) and 1966 edition printed nominative saṃjñito, breaking syntax with saṃpratipattiḥ.}
\NoteItem{Sea}{TERM}{\SA{लोके} \SA{प्रसिद्धसंज्ञा} \SA{रूपादीनां} \SA{शशाङ्काद्याः} (\emph{the names for 1 and the numbers that follow are those well known in the world, beginning with the Moon})}{rūpa is the unit 1; śaśāṅka (literally ``the hare-marked one'', the Moon) is the first of the bhūtasaṃkhyā number-words used throughout the treatise.}
\NotesEnd
\VerseBi{24.2}{\SA{युगपद्युगादिरुदयाद्याम्यायां} \SA{भास्करस्य} \SA{वारुण्याम्} \SA{।}\\
\SA{रात्र्यर्धात्} \SA{सौम्यायामस्तमया}\allowbreak{}\SA{द्दिनदलादैन्द्र्याम्} \mbox{\SA{॥}~\SA{२}~\SA{॥}}}{The yuga begins at the same moment: from sunrise in the south, from midnight in the west, from sunset in the north, and from noon in the east.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{याम्यायां} ... \SA{वारुण्याम्} ... \SA{सौम्यायाम्} ... \SA{ऐन्द्र्याम्} (\emph{in the south ... in the west ... in the north ... in the east})}{Named after the directional deities Yama (south), Varuṇa (west), Soma (north), and Indra (east), standing for the four equatorial cities 90 degrees apart: Laṅkā, Romaka, Siddhapura, and Yamakoṭi (Dvivedī 1902, p. 406, read from the page image).}
\NotesEnd
\VerseBi{24.3}{\SA{अयमेव} \SA{कृतः} \SA{सूर्येन्दुपुलिशरोमकवसिष्ठयवनाद्यैः} \SA{।}\\
\SA{यस्मात्} \SA{तस्मादेकः} \SA{सिद्धान्तो} \SA{ग्रन्थरचनान्या} \mbox{\SA{॥}~\SA{३}~\SA{॥}}}{Because Sūrya, Indu, Puliśa, Romaka, Vasiṣṭha, Yavana, and others made this very same siddhānta, there is one siddhānta. What differs is the composition of the text.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{सूर्येन्दुपुलिशरोमकवसिष्ठयवनाद्यैः} (\emph{Sūrya, Indu, Puliśa, Romaka, Vasiṣṭha, Yavana, and others})}{The eponymous authors of the older siddhāntas: Sūrya (the Sun), Indu (Soma, the Moon), Puliśa, Romaka, sage Vasiṣṭha, and Yavana (the Greeks).}
\NotesEnd
\VerseBi{24.4}{\SA{यदि} \SA{भिन्नाः} \SA{सिद्धान्ताः} \SA{भास्करसङ्क्रान्तयो} \SA{विभेदसमाः} \SA{।}\\
\SA{स} \SA{स्पष्टः} \SA{पूर्वस्यां} \SA{विषुवत्यर्कोदयो} \SA{यस्य} \mbox{\SA{॥}~\SA{४}~\SA{॥}}}{If siddhāntas differ, there are as many entries of the Sun into the signs as there are different versions. The correct siddhānta is the one for which the Sun rises due east at the equinox.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{भास्करसङ्क्रान्तयो} (\emph{entries of the Sun into the signs})}{saṅkrānti is the Sun's passage from one zodiacal sign into the next.}
\NoteItem{Ink}{MATH}{\SA{पूर्वस्यां} \SA{विषुवत्यर्कोदयो} (\emph{the Sun rises due east at the equinox})}{At true zero declination the Sun rises due east; Brahmagupta identifies the sidereal equinoctial sign ingress (start of Aries and Libra, as Dvivedī p. 407 notes, read from the page image) with the tropical equinox, rejecting precession.}
\NotesEnd
\VerseBi{24.5}{\SA{तन्त्रपरीक्षा} \SA{गणितं} \SA{मध्यमगत्युत्तरादयः} \SA{पञ्च} \SA{।}\\
\SA{कुट्टाकारो} \SA{वेधश्छन्दश्चित्युत्तरं} \SA{गोलः} \mbox{\SA{॥}~\SA{५}~\SA{॥}}}{Examination of the Treatises, Mathematics, the five chapters starting with the Supplement on Mean Motion, the Grinding, Observation, the Supplement on the Stack of Meters, the Sphere,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{मध्यमगत्युत्तरादयः} \SA{पञ्च} (\emph{the five chapters starting with the Supplement on Mean Motion})}{Chapters 13 to 17: the supplements to Mean Motion, True Motion, the Three Problems, Eclipses, and Elevation of the Horn.}
\NoteItem{Sea}{TERM}{\SA{कुट्टाकारो} (\emph{the Grinding})}{Chapter 18 (algebra and indeterminate equations); traditionally called ``pulverizer'' after Colebrooke (1817).}
\NoteItem{Sea}{TERM}{\SA{वेध} (\emph{Observation})}{Chapter 19 (vedhaḥ, literally ``piercing'' with the line of sight, i.e., astronomical observation or sighting, covering latitudes, planetary positions, shadows, and heights). Restored from the 1497 MS and 1966 edition; the 1902 print (p. 418, read from the page image) misprinted vedyaś (``what is to be known'') and omitted Chapter 19 from Dvivedin's commentary list.}
\NoteItem{Sea}{TERM}{\SA{छन्दश्चित्युत्तरं} (\emph{the Supplement on the Stack of Meters})}{Chapter 20 (matching 20.19); chandas is poetic meter, citi is the combinatorial stack or enumeration of metrical patterns, and uttara is supplement.}
\NotesEnd
\VerseBi{24.6}{\SA{यन्त्राणि} \SA{मानसंज्ञाश्चैवाध्यायाश्चतुर्दश} \SA{ब्राह्मे} \SA{।}\\
\SA{अध्यायचतुर्विंशतिराद्यैर्दशभिः} \SA{सहाध्यायैः} \mbox{\SA{॥}~\SA{६}~\SA{॥}}}{Instruments, Measures, and Names make up 14 chapters in the Brāhma siddhānta. Together with the first 10 chapters, there are 24 chapters.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{संज्ञाः} (\emph{Names})}{Chapter 24 (Saṃjñādhyāya), covering naming conventions, the chapter list, and the colophon.}
\NotesEnd
\VerseBi{24.7}{\SA{श्रीचापवंशतिलके} \SA{श्रीव्याघ्रमुखे} \SA{नृपे} \SA{शकनृपाणाम्} \SA{।}\\
\SA{पञ्चाशत्संयुक्तैर्वर्षशतैः} \SA{पञ्चभिरतीतैः} \mbox{\SA{॥}~\SA{७}~\SA{॥}}}{When the illustrious Vyāghramukha, ornament of the illustrious Cāpa dynasty, was king, and 550 years of the Śaka kings had passed,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{श्रीचापवंशतिलके} (\emph{ornament of the illustrious Cāpa dynasty})}{śrī is an honorific prefix; tilaka is literally the auspicious mark on the forehead, used for the pride or jewel of a royal lineage.}
\NoteItem{Ink}{MATH}{\SA{शकनृपाणाम्} \SA{।} \SA{पञ्चाशत्संयुक्तैर्वर्षशतैः} \SA{पञ्चभिरतीतैः} (\emph{550 years of the Śaka kings had passed})}{5 x 100 + 50 = 550 elapsed Śaka years = 550 + 78 = 628 CE (both the 1497 manuscript and 1966 print add the figures 550 after atītaiḥ); combined with Brahmagupta's age of 30 in 24.8, this gives his birth year as 598 CE.}
\NotesEnd
\VerseBi{24.8}{\SA{ब्राह्मः} \SA{स्फुटसिद्धान्तः} \SA{सज्जनगणितज्ञगोलवित्प्रीत्यै} \SA{।}\\
\SA{त्रिंशद्वर्षेण} \SA{कृतो} \SA{जिष्णुसुतब्रह्मगुप्तेन} \mbox{\SA{॥}~\SA{८}~\SA{॥}}}{Brahmagupta, son of Jiṣṇu, composed the exact Brāhma siddhānta at the age of 30 for the delight of good people, mathematicians, and those who know the sphere.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ब्राह्मः} \SA{स्फुटसिद्धान्तः} (\emph{the exact Brāhma siddhānta})}{Literally the exact or corrected siddhānta of Brahmā, which became the title Brāhmasphuṭasiddhānta.}
\NotesEnd
\VerseBi{24.9}{\SA{गणितेन} \SA{फलं} \SA{सिद्धं} \SA{ब्राह्मे} \SA{ध्यानग्रहे} \SA{यतोऽध्याये} \SA{।}\\
\SA{ध्यानग्रहो} \SA{द्विसप्ततिरार्याणां} \SA{न} \SA{लिखितोऽत्र} \SA{मया} \mbox{\SA{॥}~\SA{९}~\SA{॥}}}{Because the result of the Dhyānagraha chapter is established by calculation in the Brāhma siddhānta, I have not written the Dhyānagraha of 72 āryā verses here.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ध्यानग्रहो} (\emph{the Dhyānagraha})}{Literally ``planets by thought'', Brahmagupta's 72-verse chapter (Dhyānagrahopadeśādhyāya, Chapter D, using the same Śaka 550 epoch) giving concise rules for planetary calculation.}
\NoteItem{Ochre}{DOUBT}{\SA{ब्राह्मे} \SA{ध्यानग्रहे} \SA{यतोऽध्याये} (\emph{of the Dhyānagraha chapter ... in the Brāhma siddhānta})}{All three nouns are locative. Following Brahmagupta's usage of brāhme in 10.66, 11.61, 16.37, and 24.6, this translates brāhme as ``in the Brāhma siddhānta''. Dvivedī (1902, p. 408, read from the page image, printing phale siddhir brāhme where the 1497 manuscript and 1966 print have phalaṃ siddhaṃ brāhme) construes all three together as ``in the Brāhma Dhyānagraha chapter''.}
\NotesEnd
\VerseBi{24.10}{\SA{भटब्रह्माचार्येण} \SA{जिष्णोस्तनयेन} \SA{गणितगोलविदा} \SA{।}\\
\SA{आर्याष्टसहस्रेण} \SA{स्फुटसिद्धान्तः} \SA{कृतो} \SA{ब्राह्मः} \mbox{\SA{॥}~\SA{१०}~\SA{॥}}}{Master Bhaṭabrahma, son of Jiṣṇu, who knows mathematics and the sphere, composed the exact Brāhma siddhānta in 1,008 āryā verses.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{भटब्रह्माचार्येण} (\emph{Master Bhaṭabrahma})}{All three witnesses (1497 manuscript, 1902 print, 1966 edition) read bhaṭabrahmācāryeṇa, Brahmagupta naming himself with the honorific bhaṭa and ācārya (master). Pāda a totals 12 morae across the first three feet, cutting the 4-mora boundaries of feet 1 and 2.}
\NoteItem{Sea}{TERM}{\SA{आर्याष्टसहस्रेण} (\emph{in 1,008 āryā verses})}{aṣṭasahasra compresses aṣṭādhikasahasra (1,000 + 8 = 1,008, not 8,000) for the meter, as Dvivedī glosses on p. 408 (read from the page image).}
\NoteItem{Ink}{MATH}{\SA{आर्याष्टसहस्रेण} (\emph{in 1,008 āryā verses})}{With the 72 verses of the Dhyānagraha in 24.9, Brahmagupta's stated total is 1,008 + 72 = 1,080. In our transmitted text, Chapters 1 to 24 hold 1,025 verses and their individual chapter colophons sum to 1,018 (Chapter D holds 74 entries numbered 1 to 72).}
\NotesEnd
\VerseBi{24.11}{\SA{भग्रहयुतिवच्छ}\allowbreak{}\SA{ङ्कुर्वित्रिभलग्ना}\allowbreak{}\SA{द्रविग्रहोक्तसमः} \SA{।}\\
\SA{शशिनः} \SA{कर्मबहुत्वात्} \SA{न} \SA{कृतोऽतो} \SA{भास्करग्रहणे} \mbox{\SA{॥}~\SA{११}~\SA{॥}}}{The Moon's Sine of the altitude, found as in a conjunction of a star and a planet, is equal to the one from the ascendant minus 3 signs taught for a solar eclipse. Because it takes so many operations, I did not compute it in a solar eclipse.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{वित्रिभलग्नात्} (\emph{from the ascendant minus 3 signs})}{vitribhalagna is the nonagesimal, the point of the ecliptic 3 signs (90 degrees) behind the rising point, which is the highest point of the ecliptic above the horizon.}
\NoteItem{Ink}{MATH}{\SA{रविग्रहोक्तसमः} (\emph{equal to the one ... taught for a solar eclipse})}{In 5.09 to 5.10 Brahmagupta finds the Moon's altitude-Sine at the nonagesimal by adding or subtracting the Moon's latitude to the arc of the nonagesimal's altitude-Sine. Because the vertical circle through the zenith and nonagesimal (dṛkkṣepamaṇḍala, 21.56) meets the ecliptic at a right angle, this shortcut is exact on the sphere for a body at the nonagesimal with latitude and matches the lengthy Chapter 10 (10.15 to 10.25) procedure.}
\NoteItem{Ochre}{DOUBT}{\SA{वित्रिभलग्नाद्रविग्रहोक्तसमः} (\emph{equal to the one from the ascendant minus 3 signs taught for a solar eclipse})}{Syntax allows vitribhalagnāt to construe either with ravigrahokta (as translated) or directly with śaṅkuḥ (``the Moon's Sine of the altitude from the ascendant minus 3 signs, as in a star-planet conjunction, is equal to what was taught for a solar eclipse''), as Dvivedī construes it on p. 408 (read from the page image, printing ravigrahoktisamaḥ). Both give the same astronomical result.}
\NotesEnd
\VerseBi{24.12}{\SA{आग्नेयीनैर्ऋत्योरुद्दिष्टदिने} \SA{स्थितस्य} \SA{योऽर्कस्य} \SA{।}\\
\SA{शङ्कुच्छाये} \SA{कथयति} \SA{वर्षादपि} \SA{वेत्ति} \SA{सूर्यं} \SA{सः} \mbox{\SA{॥}~\SA{१२}~\SA{॥}}}{Whoever states, even after a year, the Sine of the altitude and the shadow of the Sun when it stands in the southeast and southwest on a given day knows the Sun.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{आग्नेयीनैर्ऋत्योः} (\emph{in the southeast and southwest})}{Named after the directional deities Agni (southeast) and Nirṛti (southwest); the 1497 manuscript leaves a gap at varṣādapi and the 1966 edition has abdā[da]pi (same sense).}
\NoteItem{Sea}{TERM}{\SA{शङ्कुच्छाये} (\emph{the Sine of the altitude and the shadow})}{śaṅku is literally ``gnomon'', here the Sine of the Sun's altitude in an intermediate direction (koṇaśaṅku, as Dvivedī p. 408 notes, read from the page image).}
\NoteItem{Ink}{MATH}{\SA{आग्नेयीनैर्ऋत्योरुद्दिष्टदिने} \SA{स्थितस्य} \SA{योऽर्कस्य} \SA{।} \SA{शङ्कुच्छाये} (\emph{the Sine of the altitude and the shadow of the Sun when it stands in the southeast and southwest on a given day})}{Finding koṇaśaṅku at azimuth 45 degrees south of east or west (3.54 to 3.56) requires solving a quadratic equation from latitude and solar declination, and the southeast and southwest values differ slightly over a day as solar declination changes.}
\NotesEnd
\VerseBi{24.13}{\SA{अत्र} \SA{मया} \SA{यन्नोक्तं} \SA{गोलादुत्प्रेक्ष्य} \SA{धीमतोह्यं} \SA{तत्} \SA{।}\\
\SA{आर्यात्रयोदशोऽयं} \SA{संज्ञाध्यायश्चतुर्विंशः} \mbox{\SA{॥}~\SA{१३}~\SA{॥}}}{Whatever I have not stated here, an intelligent person should infer by reasoning from the sphere. This is the 24th chapter, the Chapter on Names, in 13 āryā verses.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{धीमतोह्यं} \SA{तत्} (\emph{an intelligent person should infer})}{Sandhi for dhīmatā ūhyaṃ tat (``that is to be inferred by an intelligent person''), restored from the 1497 MS and 1966 edition; the 1902 print (p. 420, read from the page image) had corrupt dhīmatā vohyam, though Sudhākara paraphrased it with tat ... ūhyam.}
\NotesEnd
\BGChapter{D}{APPENDIX D}{\SA{ध्यानग्रहोपदेश}}{Dhyānagrahopadeśa}{Mental Calculation of the Planets}{An appended 72-verse manual for computing mean and true planets, calendar elements, day length, and shadows mentally using simplified tables and short arithmetic rules.}{App. D · Mental Calculation}
\VerseBi{D.1}{\SA{पञ्चाशत्संयुक्तैर्वर्षशतैः} \SA{पञ्चभिर्विना} \SA{शाकः} \SA{।}\\
\SA{त्रिष्ठोऽर्कैर्वसुवेदै}\allowbreak{}\SA{र्नवचन्द्रैस्ताडितः} \SA{क्रमशः} \mbox{\SA{॥}~\SA{१}~\SA{॥}}}{Subtract 550 from the Śaka year. Set the result down in three places, and multiply them in order by 12, 48, and 19.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अर्कैर्वसुवेदैर्नवचन्द्रैः} (\emph{12, 48, and 19})}{bhūtasaṃkhyā: arka (12 suns) = 12; vasu (8 Vasus) and veda (4 Vedas) = 48; nava (9) and candra (1 moon) = 19. Epoch Śaka 550 is 628 CE.}
\NotesEnd
\VerseBi{D.2}{\SA{पञ्चाब्धियुतोऽधः} \SA{षष्टिभाजितो} \SA{लब्धियुक्} \SA{सरसवेदः} \SA{।}\\
\SA{मध्यमराशिः} \SA{शशिविश्वभाजितोऽभ्यधिकमासाः} \SA{स्युः} \mbox{\SA{॥}~\SA{२}~\SA{॥}}}{Add 45 to the bottom number and divide by 60. Add the quotient and 46 to the middle quantity, and divide by 131. That gives the intercalary months.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{पञ्चाब्धि}, \SA{रसवेद}, \SA{शशिविश्व} (\emph{45, 46, and 131})}{bhūtasaṃkhyā: pañca (5) and abdhi (4 oceans) = 45; rasa (6 tastes) and veda (4 Vedas) = 46; śaśin (1 moon) and viśva (13 Viśvedevas) = 131.}
\NoteItem{Ink}{MATH}{\SA{मध्यमराशिः} \SA{शशिविश्वभाजितोऽभ्यधिकमासाः} (\emph{divide by 131. That gives the intercalary months})}{This gives (48 + \(\tfrac{19}{60}\))/131 = 0.368830 intercalary months per solar year, matching the kalpa ratio 1,593,300,000 / 4,320,000,000 = 0.368819 (and Āryabhaṭīya/Sūryasiddhānta 1,593,336 / 4,320,000 = 0.368828). Restored to 131 from the 1966 print and Dvivedin's footnote (1902 print, p. 421, read from the page image; 1902 main text printed 13). At Śaka 550 (3,729 Kali years), the epoch remainder \(46\tfrac{45}{60}\) out of 131 is close to Āryabhaṭīya/Sūryasiddhānta 47.00/131, whereas Ch. 1 gives 42.93/131 (Dvivedin, scan p. 461, read from the page image).}
\NotesEnd
\VerseBi{D.3}{\SA{तैरुपरितनो} \SA{युक्तो} \SA{मासगणोऽभ्यधिकशेषकः} \SA{शुद्धः} \SA{।}\\
\SA{घटिकादिको} \SA{भचक्राद्रविरविशेषो} \SA{भवेद्भादिः} \mbox{\SA{॥}~\SA{३}~\SA{॥}}}{Add those intercalary months to the top number to get the count of months. Subtract the intercalary-month remainder, taken as ghaṭikās and the rest, from the wheel of the stars. That gives the practically exact Sun, beginning with asterisms.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अविशेषः} (\emph{practically exact})}{Literally ``without difference'': 1 synodic month of solar travel is 2.18291 asterisms = 130.975 sixtieths of an asterism (ghaṭikās), so dividing by 131 makes the remainder directly equal to the Sun's distance before the zero point of the 27 asterisms to within 0.025 ghaṭikā per month.}
\NotesEnd
\VerseBi{D.4}{\SA{रूपेण} \SA{रूपरामैः} \SA{खसायकैस्ताडितो} \SA{गणो} \SA{युक्तः} \SA{।}\\
\SA{षड्भिर्वेदैर्धृत्या} \SA{वासरघटिकाविघटिकाः} \SA{स्युः} \mbox{\SA{॥}~\SA{४}~\SA{॥}}}{Multiply the count of months by 1, 31, and 50, and add 6, 4, and 18. That gives the days, ghaṭikās, and vināḍikās.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{रूपेण} \SA{रूपरामैः} \SA{खसायकैः} ... \SA{वेदैर्धृत्या} (\emph{1, 31, and 50 ... 4, and 18})}{bhūtasaṃkhyā: rūpa = 1; rūpa (1) and rāma (3 Rāmas) = 31; kha (0, sky) and sāyaka (5 arrows) = 50; veda = 4; dhṛti (18 syllables of the Dhṛti meter) = 18. Also vighaṭikā is rendered vināḍikā per edition glossary.}
\NoteItem{Ink}{MATH}{\SA{रूपेण} \SA{रूपरामैः} \SA{खसायकैस्ताडितो} (\emph{Multiply ... by 1, 31, and 50})}{One synodic month is 29.530582 civil days = 29 days, 31 ghaṭikās, 50.10 vināḍikās, and 29 mod 7 = 1. Days are reduced modulo 7, and 60 vināḍikās = 1 ghaṭikā, 60 ghaṭikās = 1 day. At Śaka 550, 6 days, 4 ghaṭikās, 18 vināḍikās is Friday (counting Sunday = 1), March 11, 628 CE (Ch. 1 gives 6 days, 2 ghaṭikās, 10 vināḍikās, 2 ghaṭikās 8 vināḍikās less, as Dvivedin notes on scan p. 463, read from the page image).}
\NotesEnd
\VerseBi{D.5}{\SA{खखरसलब्धं} \SA{च} \SA{गणाद्घटिकासु} \SA{नियोजयेत्} \SA{तिथिध्रुवकाः} \SA{।}\\
\SA{रव्यादिकस्तदुदये} \SA{चैत्रादावर्कचन्द्रौ} \SA{च} \mbox{\SA{॥}~\SA{५}~\SA{॥}}}{Divide the count of months by 600 and add the quotient to the ghaṭikās. These are the lunar-day constants, starting with Sunday. At that rising, at the start of Caitra, you have both the Sun and the Moon.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{खखरसलब्धं} \SA{च} \SA{गणाद्घटिकासु} \SA{नियोजयेत्} (\emph{Divide the count of months by 600 and add the quotient to the ghaṭikās})}{bhūtasaṃkhyā: kha (0), kha (0), rasa (6) = 600. Adding \(\tfrac{1}{600}\) ghaṭikā (= 0.1 vināḍikā) per month brings the lunar month to 29 days, 31 ghaṭikās, 50.10 vināḍikās.}
\NoteItem{Sea}{TERM}{\SA{तिथिध्रुवकाः} (\emph{lunar-day constants})}{The 1902 print (p. 422; Chicago scan c214R, read from the page image) printed an unclear b/v in the verse (tithidhrubakāḥ), whereas Dvivedin's commentary on the same page clearly prints tithidhruvakāḥ (Chapter D is absent from the 1497 MS, and the 1966 print truncates the word to tithidhra).}
\NoteItem{Ink}{MATH}{\SA{रव्यादिकस्तदुदये} \SA{चैत्रादावर्कचन्द्रौ} \SA{च} (\emph{starting with Sunday. At that rising, at the start of Caitra, you have both the Sun and the Moon.})}{Weekdays count from Sunday = 1 (so 6 = Friday). The lunar-day constant gives the time after sunrise on that weekday when the Caitra new moon ends (the start of Caitra), at which instant both mean Sun and mean Moon stand at the longitude found in verse 3 (Dvivedin, 1902 print, p. 422, read from the page image, glosses tadudaye caitrādau as darśānte caitrādau, at the end of new moon, at the start of Caitra, not sunrise itself).}
\NotesEnd
\VerseBi{D.6}{\SA{मासगणो} \SA{यमगुणितः} \SA{पृथक्} \SA{कुतत्त्वोद्धृतः} \SA{फलसमेतः} \SA{।}\\
\SA{सार्धाष्टयुतो} \SA{वसुयमविभक्तशेषो} \SA{विधोः} \SA{केन्द्रम्} \mbox{\SA{॥}~\SA{६}~\SA{॥}}}{Multiply the count of months by 2. Set that result down separately, divide it by 251, and add the quotient back to it. Add \(8\tfrac{1}{2}\) and divide by 28. The remainder is the Moon's anomaly.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{यम}, \SA{कुतत्त्व}, \SA{वसुयम} (\emph{2, 251, and 28})}{bhūtasaṃkhyā: yama (twins) = 2; ku (1 earth) and tattva (25 principles) = 251; vasu (8) and yama (2) = 28.}
\NoteItem{Ink}{MATH}{\SA{मासगणो} \SA{यमगुणितः} \SA{पृथक्} \SA{कुतत्त्वोद्धृतः} (\emph{Multiply the count of months by 2. Set that result down separately, divide it by 251})}{The Moon's anomaly is measured in 28ths of an anomalistic revolution. In 1 synodic month it advances by 1.071714 revolutions, or 2.00798 out of 28; (2 + \(\tfrac{2}{251}\)) = 2.00797 matches to five digits, so it is the doubled count of months that is divided by 251. At Śaka 550, Ch. 1 gives 8.334 (\(8\tfrac{1}{3}\)) vs text \(8\tfrac{1}{2}\) (Dvivedin, scan p. 465, read from the page image).}
\NotesEnd
\VerseBi{D.7}{\SA{चैत्रादिमासगुणिते} \SA{द्वे} \SA{नक्षत्रे} \SA{क्षिपेत्} \SA{सहस्रांशौ} \SA{।}\\
\SA{घटिकैकादशयुक्ते} \SA{सार्धेन} \SA{पलेन} \SA{रहिते} \SA{च} \mbox{\SA{॥}~\SA{७}~\SA{॥}}}{Take 2 asterisms plus 11 ghaṭikās minus \(1\tfrac{1}{2}\) vināḍikās, multiply by the months starting from Caitra, and add the result to the Sun.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{पलेन} (\emph{vināḍikās})}{pala is Brahmagupta's synonym for vināḍikā/vighaṭikā (\(\tfrac{1}{60}\) of a ghaṭikā). Here 2 asterisms + 11 ghaṭikās \(-\) \(1\tfrac{1}{2}\) vināḍikās = 2.182917 asterisms per synodic month (exact kalpa value 2.182908). The 1902 main text printed sārdhena phalena sahite ca (``plus \(1\tfrac{1}{2}\) phala''), corrected to palena rahite from the 1966 print and Dvivedin's footnote (1902 print, p. 423, read from the page image).}
\NotesEnd
\VerseBi{D.8}{\SA{नाड्यर्धेन} \SA{समेतं} \SA{भद्वितयं} \SA{प्रक्षिपेच्च} \SA{शशिकेन्द्रे} \SA{।}\\
\SA{रूपं} \SA{रूपहुताशाः} \SA{खशराश्च} \SA{तिथिध्रुवे} \SA{क्रमशः} \mbox{\SA{॥}~\SA{८}~\SA{॥}}}{Add 2 asterisms plus half a nāḍikā to the Moon's anomaly. Add 1, 31, and 50 in order to the lunar-day constant.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{रूपं} \SA{रूपहुताशाः} \SA{खशराः} (\emph{1, 31, and 50})}{bhūtasaṃkhyā: rūpa = 1; rūpa (1) and hutāśa (3 fires) = 31; kha (0) and śara (5 arrows) = 50.}
\NoteItem{Ink}{MATH}{\SA{भद्वितयं} ... \SA{रूपं} \SA{रूपहुताशाः} \SA{खशराश्च} (\emph{2 asterisms ... 1, 31, and 50})}{Each increment here is likewise multiplied by the elapsed months from Caitra (carried over from verse 7). For the anomaly, 2 + 0.5/60 = 2.00833 out of 28 per month (exact 2.00798).}
\NotesEnd
\VerseBi{D.9}{\SA{वारं} \SA{दद्यात्} \SA{प्रतिदिनमब्धिपलोनां} \SA{परित्यजेत्} \SA{नाडीम्} \SA{।}\\
\SA{केन्द्रे} \SA{क्षिपेद्भमेकं} \SA{भद्वितयफलं} \SA{घटीचतुष्कमिते} \mbox{\SA{॥}~\SA{९}~\SA{॥}}}{For each day, add 1 to the weekday and subtract 1 nāḍikā minus 4 vināḍikās. Add 1 asterism to the anomaly, along with the quotient from 2 asterisms on what is measured by 4 ghaṭikās.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अब्धिपलोनां} (\emph{minus 4 vināḍikās})}{bhūtasaṃkhyā: abdhi (4 oceans) = 4. One mean lunar day is 0.984353 civil day = 1 day minus 56.33 vināḍikās, approximated as 1 day minus (1 nāḍikā \(-\) 4 vināḍikās) = 1 day minus 56 vināḍikās.}
\NoteItem{Ochre}{DOUBT}{\SA{भद्वितयफलं} \SA{घटीचतुष्कमिते} (\emph{along with the quotient from 2 asterisms on what is measured by 4 ghaṭikās})}{Three problems here: (1) this second half-verse has 30 morae (gīti) instead of the 27 morae (āryā) of the other 36 verses in this part; (2) Dvivedin (1902 print, pp. 424--425, read from the page image) notes that some construe the printed reading bhadvitayaphalaṃ ghaṭīcatuṣkamite as adding \(\tfrac{4}{120}\) ghaṭikā per lunar day to the Moon's anomaly (dividing 4 ghaṭikās by 2 asterisms = 120 ghaṭikās), while Dvivedin emends to bhūtattvaphalaṃ ghaṭīcatuṣkamitam (\(\tfrac{4}{251}\) ghaṭikā, matching (28 + 2 + \(\tfrac{2}{251}\))/30 = 1 + \(\tfrac{4}{251}\) ghaṭikā); (3) the 1966 print (witness66.json, p. 700) reads sadviyamalaṃ ghaṭīcatuṣkramitau, which points to sadviyamapalaṃ ghaṭīcatuṣkam ine (``add 4 ghaṭikās plus 22 vināḍikās to the Sun''): 4 ghaṭikās 22 vināḍikās (4.3667 ghaṭikās) matches the exact solar motion per lunar day (130.975/30 = 4.3658 ghaṭikās = 4 ghaṭikās 21.95 vināḍikās), which is otherwise missing between verses 7 and 11.}
\NotesEnd
\VerseBi{D.10}{\SA{उज्जयिनीयाम्योत्तररेखायाः} \SA{प्राग्धनं} \SA{क्षयः} \SA{पश्चात्} \SA{।}\\
\SA{योजनषष्ट्या} \SA{नाडी} \SA{चरदलमपि} \SA{सौम्यदक्षिणयोः} \mbox{\SA{॥}~\SA{१०}~\SA{॥}}}{East of the prime meridian of Ujjayinī, 1 nāḍikā for every 60 yojanas is positive, and west of it negative. Half the ascensional difference is also positive in the north and negative in the south.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{धनं}, \SA{क्षयः} (\emph{positive, negative})}{dhana (literally ``wealth'') = positive; kṣaya (literally ``loss'') = negative.}
\NoteItem{Ink}{MATH}{\SA{योजनषष्ट्या} \SA{नाडी} \SA{चरदलमपि} \SA{सौम्यदक्षिणयोः} (\emph{at 1 nāḍikā for every 60 yojanas. Half the ascensional difference is positive in the north and negative in the south as well.})}{Both corrections apply to the lunar-day constant to refer it to local sunrise: 60 yojanas per nāḍikā corresponds to a 3,600-yojana parallel of latitude (a simplified handbook constant), and ``north'' and ``south'' refer to the Sun's northern and southern hemispheres of declination.}
\NotesEnd
\VerseBi{D.11}{\SA{तिथयो} \SA{दशभागोना} \SA{रविधिष्ण्यसमन्विताः} \SA{शशी} \SA{मध्यः} \SA{।}\\
\SA{षष्ट्यंशाढ्याः} \SA{शोध्यास्तिथिभोगजनाडिकाः} \SA{केन्द्रात्} \mbox{\SA{॥}~\SA{११}~\SA{॥}}}{Subtract a tenth part from the lunar days and add the Sun's asterisms. That gives the mean Moon. Increase the nāḍikās of the lunar day's span by their sixtieth part and subtract them from the anomaly.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{तिथयो} \SA{दशभागोना} \SA{रविधिष्ण्यसमन्विताः} (\emph{Subtract a tenth part from the lunar days and add the Sun's asterisms})}{Since 30 lunar days equal 27 asterisms of elongation, 1 lunar day equals 0.9 asterism (t \(-\) t/10). The nāḍikās of the lunar day's span (tithibhogajanāḍikāḥ) are the time after sunrise until the lunar day ends; subtracting (1 + \(\tfrac{1}{60}\)) = 1.01667 times those nāḍikās reduces the Moon's anomaly back to sunrise (exact daily rate \(\tfrac{28}{27}\).55455 = 1.01617 = 1 + \(\tfrac{1}{61}\).86 units per day, as Dvivedin derives on 1902 print, p. 429, read from the page image). In the restored text, ravidhiṣṇyasamanvitāḥ comes from the 1966 print, and ṣaṣṭyaṃśāḍhyāḥ (60th part) corrects the 1902 print's tithyaṃśāḍhyāḥ (15th part).}
\NotesEnd
\VerseBi{D.12}{\SA{तिथिभोगनाडिकास्तु} \SA{द्विगुणास्त्रिघनोद्धृता} \SA{रवेः} \SA{शोध्याः} \SA{।}\\
\SA{पञ्चाशीत्यंशोनास्तिथिनाडीः} \SA{शोधयेच्छशिनः} \mbox{\SA{॥}~\SA{१२}~\SA{॥}}}{Double the nāḍikās of the lunar day's span, divide by the cube of 3, and subtract the result from the Sun. Subtract the nāḍikās of the lunar day, minus their 85th part, from the Moon.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{द्विगुणास्त्रिघनोद्धृता} \SA{रवेः} \SA{शोध्याः} (\emph{Double ... divide by the cube of 3, and subtract the result from the Sun})}{The cube of 3 is 27; in 1 nāḍikā (\(\tfrac{1}{60}\) day) the Sun moves 0.07392 sixtieth of an asterism (approximated by \(\tfrac{2}{27}\) = 0.07407) and the Moon moves 0.98823 (approximated by \(\tfrac{84}{85}\) = 0.98824). Subtracting these motions reduces the Sun and Moon from the end of the lunar day back to sunrise. Verses D.12 to D.34 stand on a misplaced leaf in the 1966 manuscript (witness66.json, pp. 693--696, placed before D.01 on p. 699). Here trighanoddhṛtā raveḥ is an editorial conjecture correcting 1902's rasaguṇoddhṛtāḥ (36) and 1966's corrupt triguṇā khe, while pañcāśītyaṃśonāḥ comes from 1966 (1902 printed pañcāśītyadhikonāḥ).}
\NotesEnd
\VerseBi{D.13}{\SA{वेदहतौ} \SA{नवभक्तौ} \SA{राश्यादौ} \SA{दिनकरोडुपौ} \SA{केन्द्रम्} \SA{।}\\
\SA{त्रिगुणं} \SA{सप्तविभक्तं} \SA{गजाद्रयोंऽशा} \SA{रवेरुच्चम्} \mbox{\SA{॥}~\SA{१३}~\SA{॥}}}{Multiply the Sun and the Moon by 4 and divide by 9 to get signs and the rest. Multiply the anomaly by 3 and divide by 7. The Sun's slow apogee is 78 degrees.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{वेद}, \SA{गजाद्रयः} (\emph{4, 78})}{bhūtasaṃkhyā: veda = 4; gaja (8 elephants) and adri (7 mountains) = 78.}
\NoteItem{Ink}{MATH}{\SA{वेदहतौ} \SA{नवभक्तौ} \SA{राश्यादौ} \SA{दिनकरोडुपौ} (\emph{Multiply the Sun and the Moon by 4 and divide by 9 to get signs and the rest})}{Converts 27 asterisms into 12 signs (27 \(\times\) \(\tfrac{4}{9}\) = 12) and 28 anomaly units into 12 signs (28 \(\times\) \(\tfrac{3}{7}\) = 12). The Sun's slow apogee 78° rounds the Ch. 1 Śaka 550 value 77° 55'. The 1902 print lost the first half-verse (repeating half of v. 14) and printed nagādrayaḥ (77°; 1902 print, p. 430, read from the page image); the restored text keeps the first half and gajādrayaḥ (78°) from the 1966 print.}
\NotesEnd
\VerseBi{D.14}{\SA{विकलाष्टकसंयुक्ता} \SA{नवबाणा} \SA{लिप्तिका} \SA{५९} \SA{।} \SA{८} \SA{रवेर्भुक्तिः} \SA{।}\\
\SA{खनवनगाः} \SA{शीतांशोः} \SA{पञ्चत्रिंशद्विलिप्ताश्च} \mbox{\SA{॥}~\SA{१४}~\SA{॥}}}{The Sun's daily motion is 59 minutes and 8 seconds. The Moon's daily motion is 790 minutes and 35 seconds.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{नवबाणाः}, \SA{खनवनगाः} (\emph{59, 790})}{bhūtasaṃkhyā: nava (9) and bāṇa (5 arrows) = 59; kha (0), nava (9), and naga (7 mountains) = 790. The printed edition also inserts the numerals ``59 | 8'' inline inside the first half-verse. Exact kalpa daily motions are 59' 8.17`` and 790' 34.88''.}
\NotesEnd
\VerseBi{D.15}{\SA{स्वोच्चोनं} \SA{केन्द्रमितो} \SA{नवभिर्लिप्ताशतैस्ततो} \SA{जीवाः} \SA{।}\\
\SA{विषमे} \SA{भुक्तस्य} \SA{समे} \SA{भोग्यस्य} \SA{सदैव} \SA{केन्द्रपदे} \mbox{\SA{॥}~\SA{१५}~\SA{॥}}}{Subtract its own slow apogee to get the anomaly. From that, take the Sines at intervals of 900 minutes. Always take the Sine of the traversed arc in an odd quadrant of the anomaly, and of the remaining arc in an even quadrant.}
\VerseBi{D.16}{\SA{त्रिंशत्सनवरसेन्दु}- \SA{र्जिनतिथिविषया} \SA{गृहार्धचापानाम्} \SA{।}\\
\SA{अर्धज्याखण्डानि} \SA{ज्याभुक्तैक्यं} \SA{सभोग्यफलम्} \mbox{\SA{॥}~\SA{१६}~\SA{॥}}}{For arcs of half a sign, the Sine differences are 39, 36, 31, 24, 15, and 5. The Sine is the sum of the traversed differences together with the result from the current difference.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{त्रिंशत्सनवरसेन्दुर्जिनतिथिविषयाः}, \SA{अर्धज्याखण्डानि} (\emph{39, 36, 31, 24, 15, and 5; Sine differences})}{bhūtasaṃkhyā: 30 joined with nava (9), rasa (6), and indu (1) gives 39, 36, 31; jina (24 Jinas) = 24, tithi (15 lunar days) = 15, viṣaya (5 senses) = 5. ardhajyā is literally ``half-chord'' (Sine).}
\NoteItem{Ink}{MATH}{\SA{अर्धज्याखण्डानि} (\emph{Sine differences})}{The cumulative Sines for 15°, 30°, 45°, 60°, 75°, and 90° are 39, 75, 106, 130, 145, and 150 (Radius = 150).}
\NotesEnd
\VerseBi{D.17}{\SA{गतभोग्यखण्डका}\allowbreak{}\SA{न्तरदलविक}\allowbreak{}\SA{लवधाच्छतैर्न}\allowbreak{}\SA{वभिराप्तैः} \SA{।}\\
\SA{तद्युतिदलं} \SA{युतोनं} \SA{भोग्यादूनाधिकं} \SA{भोग्यम्} \mbox{\SA{॥}~\SA{१७}~\SA{॥}}}{Take half the difference between the last traversed difference and the current tabular difference, multiply it by the residual arc, and divide by 900. Add this quotient to half their sum if half their sum is less than the current tabular difference, or subtract it if half their sum is greater. That gives the current difference.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{विकल} (\emph{residual arc})}{Here vikala means the incomplete or residual arc in minutes within a 900-minute interval (distinct from vikalā, seconds of arc).}
\NoteItem{Ink}{MATH}{\SA{गतभोग्यखण्डकान्तरदलविकलवधात्} (\emph{Take half the difference between the last traversed difference and the current tabular difference, multiply it by the residual arc})}{Brahmagupta's second-order (quadratic) interpolation formula: with residual fraction t = v/900, the adjusted current difference is (D\_g + D\_b)/2 + t(D\_b \(-\) D\_g)/2, which is multiplied by t and added to the sum of traversed differences.}
\NotesEnd
\VerseBi{D.18}{\SA{स्वाष्टांशोना} \SA{सवितुर्द्विगुणा} \SA{ज्या} \SA{शीतगोः} \SA{फलं} \SA{लिप्ताः} \SA{।}\\
\SA{स्वफलमृणं} \SA{चक्रार्धादूने} \SA{केन्द्रेऽधिके} \SA{मध्ये} \mbox{\SA{॥}~\SA{१८}~\SA{॥}}}{The Sine minus its own eighth part is the Sun's correction in minutes, and double the Sine is the Moon's correction in minutes. Apply each planet's correction to its mean position as negative when the anomaly is less than half a circle, and positive when it is greater.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{ऋणम्} (\emph{negative})}{ṛṇa (literally ``debt'') = negative.}
\NoteItem{Ink}{MATH}{\SA{स्वाष्टांशोना} \SA{सवितुर्द्विगुणा} \SA{ज्या} \SA{शीतगोः} (\emph{The Sine minus its own eighth part is the Sun's correction ... double the Sine is the Moon's})}{With Radius = 150, maximum corrections are 150 \(\times\) \(\tfrac{7}{8}\) = 131.25' (2° 11' 15``) for the Sun and 150 \(\times\) 2 = 300' (5° 0') for the Moon. Since anomaly is mean minus apogee, the correction is negative from 0° to 180° and positive from 180° to 360°.}
\NotesEnd
\VerseBi{D.19}{\SA{नगभूहृद्रविभोग्यं} \SA{खण्डं} \SA{चान्द्रं} \SA{विवसुलवं} \SA{द्विगुणम्} \SA{।}\\
\SA{भुक्तिफलं} \SA{स्वमृणं} \SA{स्यात्} \SA{कुलीरमकरादिके} \SA{केन्द्रे} \mbox{\SA{॥}~\SA{१९}~\SA{॥}}}{Divide the Sun's current difference by 17. Take the Moon's current difference, subtract an eighth part, and double it. These are the daily motion corrections, positive when the anomaly begins with Cancer and negative when it begins with Capricorn.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{नगभूहृत्}, \SA{विवसुलवं}, \SA{स्वमृणम्} (\emph{by 17, subtract an eighth part, positive ... negative})}{bhūtasaṃkhyā: naga (7 mountains) and bhū (1 earth) = 17; vasu (8 Vasus) and lava (part) = \(\tfrac{1}{8}\). sva (literally ``own'') = positive; ṛṇa (literally ``debt'') = negative.}
\NoteItem{Ink}{MATH}{\SA{नगभूहृद्रविभोग्यं} ... \SA{चान्द्रं} \SA{विवसुलवं} \SA{द्विगुणम्} (\emph{Divide the Sun's current difference by 17. Take the Moon's current difference, subtract an eighth part, and double it.})}{Daily change in equation of center: for the Sun, (\(\tfrac{7}{8}\))(59.14/900)D\_b = D\_b/17.39 \(\approx\) D\_b/17; for the Moon, 2(783.90/900)D\_b = 1.742 D\_b \(\approx\) (\(\tfrac{7}{4}\))D\_b. Cancer-beginning means 90° to 270° (around perigee, faster); Capricorn-beginning means 270° to 90° (around apogee, slower).}
\NotesEnd
\VerseBi{D.20}{\SA{भांशोऽर्कफलस्येन्दौ} \SA{रविवद्दद्याद्विशोधिते} \SA{स्वोच्चे} \SA{।}\\
\SA{रविफलमिनवच्च} \SA{तिथौ} \SA{चान्द्रे} \SA{व्यस्तं} \SA{स्फुटार्काप्तम्} \mbox{\SA{॥}~\SA{२०}~\SA{॥}}}{Apply a 27th part of the Sun's correction to the Moon, and also when its own slow apogee has been subtracted, just as to the Sun. Divide the Sun's correction by 12 and apply it to the lunar day with the same sign as for the Sun. Divide the Moon's correction by 12 and apply it with the opposite sign. That gives the true lunar day.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{भांशः}, \SA{अर्काप्तम्} (\emph{a 27th part, divide ... by 12})}{bhūtasaṃkhyā: bha (27 asterisms) = 27; arka (12 suns) = 12.}
\NoteItem{Ink}{MATH}{\SA{भांशोऽर्कफलस्येन्दौ} \SA{रविवद्दद्याद्विशोधिते} \SA{स्वोच्चे} (\emph{Apply a 27th part of the Sun's correction to the Moon, and also when its own slow apogee has been subtracted, just as to the Sun})}{The \(\tfrac{1}{27}\) of the Sun's correction is the bhujāntara (equation of time from solar eccentricity: 790.58/21,600 \(\approx\) \(\tfrac{1}{27}\)), reducing both the mean Moon and its anomaly (formed when its own slow apogee is subtracted) from mean to true sunrise, as Dvivedin explains (1902 print.pdf, p. 219 / printed p. 421, read from the page image). For the true lunar day, the Moon's synodic speed is (790.58 \(-\) 59.14)/60 = 12.19' \(\approx\) 12' per ghaṭikā, so the ending time shifts by (E\_S \(-\) E\_M)/12 ghaṭikās (1966 reads cāndravyastaḥ for the locative cāndre vyastaṃ; Dvivedin on pp. 421--422, read from the page image, construes cāndre as applying the Sun's correction in reverse to the Moon's correction).}
\NotesEnd
\VerseBi{D.21}{\SA{पञ्चेषुपञ्चयुग}\allowbreak{}\SA{गुणयमचन्द्रा}\allowbreak{}\SA{श्चन्द्रकेन्द्रजफलानि} \SA{।}\\
\SA{द्विद्विद्विद्विकुकुभुवः} \SA{स्वोच्चविरहिते} \SA{तथा} \SA{सूर्ये} \mbox{\SA{॥}~\SA{२१}~\SA{॥}}}{The corrections from the Moon's anomaly are 5, 5, 5, 4, 3, 2, and 1. In the same way, for the Sun minus its own slow apogee, they are 2, 2, 2, 2, 1, 1, and 1.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{पञ्चेषुपञ्चयुगगुणयमचन्द्राः}, \SA{द्विद्विद्विद्विकुकुभुवः} (\emph{5, 5, 5, 4, 3, 2, and 1; 2, 2, 2, 2, 1, 1, and 1})}{bhūtasaṃkhyā: pañca (5), iṣu (5 arrows), pañca (5), yuga (4 yugas), guṇa (3 qualities), yama (2 twins), candra (1 moon); dvi (2) four times, ku (1 earth) twice, bhū (1 earth).}
\NoteItem{Ink}{MATH}{\SA{चन्द्रकेन्द्रजफलानि} (\emph{corrections from the Moon's anomaly})}{Direct ghaṭikā-difference tables for the true lunar day without converting to degrees: both the Moon's anomaly and the Sun's anomaly (minus its own slow apogee) are divided into 28 units (7 steps of 90°/7 \(\approx\) 12° 51' per quadrant, as Dvivedin explains on 1902 print, pp. 433--434, read from the page image). The Moon's 7 differences sum to 25 ghaṭikās (= 300'/12), and the Sun's 7 differences sum to 11 ghaṭikās (exact 131.25'/12 = 10.94). The 1902 print has a lacuna in the second half which Dvivedin filled with 2, 2, 2, 2, 1, 1, 0 (sum 10); the restored text keeps 2, 2, 2, 2, 1, 1, 1 from the 1966 print.}
\NotesEnd
\VerseBi{D.22}{\SA{अर्कोनचन्द्रलिप्ताः} \SA{खयमस्वरभाजिताः} \SA{फलं} \SA{तिथयः} \SA{।}\\
\SA{गतगम्ये} \SA{षष्टिगुणे} \SA{भुक्त्यन्तरभाजिते} \SA{घटिकाः} \mbox{\SA{॥}~\SA{२२}~\SA{॥}}}{Subtract the Sun from the Moon, take the minutes, and divide by 720. The quotient is the lunar days. Multiply the elapsed and remaining parts by 60 and divide by the difference of the daily motions. That gives the ghaṭikās.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{खयमस्वर} (\emph{720})}{bhūtasaṃkhyā: kha (0), yama (2), svara (7 musical notes) = 720 (minutes in 12°, one lunar day).}
\NotesEnd
\VerseBi{D.23}{\SA{भान्यश्विन्यादीनि} \SA{ग्रहलिप्ताः} \SA{खखवसूद्धृता} \SA{लब्धम्} \SA{।}\\
\SA{भुक्तिहृते} \SA{गतगम्ये} \SA{दिवसाः} \SA{षष्ट्याहते} \SA{घटिकाः} \mbox{\SA{॥}~\SA{२३}~\SA{॥}}}{Divide a planet's minutes by 800. The quotient is the asterisms starting with Aśvinī. Divide the elapsed and remaining parts by the daily motion to get days, and multiply by 60 to get ghaṭikās.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{खखवसु} (\emph{800})}{bhūtasaṃkhyā: kha (0), kha (0), vasu (8) = 800 (minutes in 13° 20', one of the 27 asterisms).}
\NotesEnd
\VerseBi{D.24}{\SA{रविचन्द्रयोगलिप्ताः} \SA{खखवसुभिर्भाजिताः} \SA{फलं} \SA{योगः} \SA{।}\\
\SA{गतगम्ये} \SA{षष्टिगुणे} \SA{गतियोगविभाजिते} \SA{घटिकाः} \mbox{\SA{॥}~\SA{२४}~\SA{॥}}}{Take the minutes of the sum of the Sun and the Moon and divide by 800. The quotient is the yoga. Multiply the elapsed and remaining parts by 60 and divide by the sum of their daily motions to get the ghaṭikās.}
\VerseBi{D.25}{\SA{व्यर्केन्दुकला} \SA{भक्ताः} \SA{खरसगुणैर्लब्धमूनमेकेन} \SA{।}\\
\SA{चरकरणानि} \SA{बवादीन्यगताच्छेषात्} \SA{तिथिवदन्यत्} \mbox{\SA{॥}~\SA{२५}~\SA{॥}}}{Subtract the Sun from the Moon, take the minutes, divide by 360, and subtract 1 from the quotient. That gives the movable half lunar days starting with Bava. From the unelapsed part and the remainder, find the rest just as for a lunar day.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{खरसगुणैर्लब्धमूनमेकेन} (\emph{360})}{bhūtasaṃkhyā: kha (0), rasa (6), guṇa (3) = 360 (in sandhi kharasaguṇair; minutes in 6°, one half lunar day).}
\NoteItem{Sea}{TERM}{\SA{बवादी} (\emph{starting with Bava})}{Bava is the first of the seven movable half lunar days (karaṇas); the 1902 print (p. 436 / scan p. 434, read from the page image) printed vavādīni with va twice instead of bavādīni (the 1966 print gives only the incipit here).}
\NoteItem{Ink}{MATH}{\SA{लब्धमूनमेकेन} (\emph{subtract 1 from the quotient})}{Subtracting 1 skips the fixed half lunar day Kiṃstughna (the first half of the 1st lunar day); the seven movable half lunar days then cycle modulo 7 up to the 57th half lunar day, while the last three are fixed.}
\NotesEnd
\VerseBi{D.26}{\SA{अङ्गै} \SA{रुद्रैः} \SA{सिद्धैर्गजैर्जिनैरर्कवत्सरान्} \SA{गुणयेत्} \SA{।}\\
\SA{शैलैर्बिलैर्गुणैर}\allowbreak{}\SA{ष्टवह्निभिर्योजयेद्भौमः} \mbox{\SA{॥}~\SA{२६}~\SA{॥}}}{Multiply the solar years by 6, 11, 24, 8, and 24, and add 7, 9, 3, and 38. That gives Mars.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अङ्गै} \SA{रुद्रैः} \SA{सिद्धैर्गजैर्जिनैः} ... \SA{शैलैर्बिलैर्गुणैरष्टवह्निभिः} (\emph{6, 11, 24, 8, and 24 ... 7, 9, 3, and 38})}{bhūtasaṃkhyā: aṅga (6 limbs of the Veda) = 6, rudra (11 Rudras) = 11, siddha (24 Siddhas) = 24, gaja (8 elephants) = 8, jina (24 Jinas) = 24; śaila (7 mountains) = 7, bila (9 openings) = 9, guṇa (3) = 3, aṣṭa (8) and vahni (3 fires) = 38.}
\NoteItem{Ink}{MATH}{\SA{अङ्गै} \SA{रुद्रैः} \SA{सिद्धैर्गजैर्जिनैरर्कवत्सरान्} \SA{गुणयेत्} (\emph{Multiply the solar years by 6, 11, 24, 8, and 24})}{In verses 26--31, the five annual multipliers are in signs, degrees, minutes, seconds, and thirds, and the epoch constants at Śaka 550 (Meṣa-saṅkrānti, 3,729 Kali years) are in signs, degrees, minutes, and seconds (or three places when seconds are zero). Dvivedin (1902 print, pp. 437--441, read from the page image) replaced the handed-down values with numbers recalculated from Ch. 1; the restored text keeps the handed-down numbers from the 1902 and 1966 prints, which correspond to whole revolutions in 4,320,000 years counted from zero at the start of Kali. For Mars, 6s 11° 24' 8`` 24''' = 2,296,828 revolutions per 4,320,000 years, giving 7s 9° 18' 4'' from zero at Kali (14' from text 7s 9° 3' 38``); Ch. 1 (2,296,828,522) gives 6s 11° 24' 8'' 33''' and 7s 8° 31' 38``.}
\NotesEnd
\VerseBi{D.27}{\SA{शशिना} \SA{जिनैः} \SA{शराब्धिभिरङ्कैः} \SA{षड्वह्निभिर्हतादब्दात्} \SA{।}\\
\SA{शशिना} \SA{द्वियमैश्चतुरब्धिभिर्युतं} \SA{भवति} \SA{बुधशीघ्रम्} \mbox{\SA{॥}~\SA{२७}~\SA{॥}}}{Multiply the years by 1, 24, 45, 9, and 36, and add 1, 22, and 44. That gives Mercury's fast apogee.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{शशिना} \SA{जिनैः} \SA{शराब्धिभिरङ्कैः} \SA{षड्वह्निभिः} ... \SA{शशिना} \SA{द्वियमैश्चतुरब्धिभिः} (\emph{1, 24, 45, 9, and 36 ... 1, 22, and 44})}{bhūtasaṃkhyā: śaśin = 1, jina = 24, śara (5) and abdhi (4) = 45, aṅka (9 digits) = 9, ṣaṭ (6) and vahni (3) = 36; śaśin = 1, dvi (2) and yama (2) = 22, catur (4) and abdhi (4) = 44.}
\NoteItem{Ink}{MATH}{\SA{शशिना} \SA{जिनैः} \SA{शराब्धिभिरङ्कैः} \SA{षड्वह्निभिर्हतादब्दात्} (\emph{Multiply the years by 1, 24, 45, 9, and 36})}{Mercury's fast-apogee annual rate 4 rev + 1s 24° 45' 9`` 36''' = 17,937,032 revolutions per 4,320,000 years, giving 1s 22° 41' 38'' from zero at Kali (within 2.4' of text 1s 22° 44'). Ch. 1 (17,936,998,984) gives 1s 24° 44' 59`` 41''' and 1s 9° 50' 32''. The 1902 print dropped 45 and misprinted dviyamaiḥ (22) as dvipair aryamaiḥ (1902 print, pp. 437--438, read from the page image), restored from the 1966 print.}
\NotesEnd
\VerseBi{D.28}{\SA{रूपेण} \SA{खेन} \SA{कुयमैरङ्गैर्नभसा} \SA{च} \SA{करणरव्यब्दाः} \SA{।}\\
\SA{गुणिता} \SA{युक्ता} \SA{वेदैः} \SA{कुयमैस्त्रियमैर्गुणैश्च} \SA{गुरुः} \mbox{\SA{॥}~\SA{२८}~\SA{॥}}}{Multiply the handbook solar years by 1, 0, 21, 6, and 0, and add 4, 21, 23, and 3. That gives Jupiter.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{करणरव्यब्दाः} (\emph{handbook solar years})}{karaṇa is a practical calculation handbook; here the completed solar years since the epoch Śaka 550. bhūtasaṃkhyā: rūpa = 1, kha = 0, ku (1) and yama (2) = 21, aṅga = 6, nabhas (sky) = 0; veda = 4, ku-yama = 21, tri (3) and yama (2) = 23, guṇa = 3.}
\NoteItem{Ink}{MATH}{\SA{कुयमैरङ्गैर्नभसा} (\emph{21, 6, and 0})}{The 1902 print (Chicago scan c221R, read from the page image) is ink-filled between aṅgaiḥ (6) and aṅkaiḥ (9), though 1902 prints the numeral 6 right beside it and the 1966 print clearly reads aṅgaiḥ (6). Mathematically 6 is required: 1s 0° 21' 6`` 0''' gives exactly 364,220 revolutions per 4,320,000 years (matching the Midnight system and Sūryasiddhānta) and 4s 21° 21' 54'' from zero at Kali (within 1.2' of text 4s 21° 23' 3``), whereas 9 would give 364,230 revolutions and miss the epoch by 3° 5'. Ch. 1 (364,226,455) gives 1s 0° 21' 7'' 56''' and 4s 22° 49' 51``. The 1902 print read 9 thirds and dropped 3 seconds, restored from 1966.}
\NotesEnd
\VerseBi{D.29}{\SA{शैलैस्तिथिभी} \SA{रुद्रैर्यमविषयैरष्टसागरैर्गुणिताः} \SA{।}\\
\SA{वसुभिरनलैर्जिनैः} \SA{षड्गुणैश्च} \SA{युक्तं} \SA{भृगोः} \SA{शीघ्रम्} \mbox{\SA{॥}~\SA{२९}~\SA{॥}}}{Multiply them by 7, 15, 11, 52, and 48, and add 8, 3, 24, and 36. That gives Venus's fast apogee.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{शैलैस्तिथिभी} \SA{रुद्रैर्यमविषयैरष्टसागरैः} ... \SA{वसुभिरनलैर्जिनैः} \SA{षड्गुणैः} (\emph{7, 15, 11, 52, and 48 ... 8, 3, 24, and 36})}{bhūtasaṃkhyā: śaila = 7, tithi = 15, rudra = 11, yama (2) and viṣaya (5) = 52, aṣṭa (8) and sāgara (4 oceans) = 48; vasu = 8, anala (3 fires) = 3, jina = 24, ṣaṭ (6) and guṇa (3) = 36.}
\NoteItem{Ink}{MATH}{\SA{शैलैस्तिथिभी} \SA{रुद्रैर्यमविषयैरष्टसागरैर्गुणिताः} (\emph{Multiply them by 7, 15, 11, 52, and 48})}{Venus's fast-apogee annual rate 1 rev + 7s 15° 11' 52`` 48''' = 7,022,376 revolutions per 4,320,000 years (matching the Sūryasiddhānta), giving 8s 3° 20' 31'' from zero at Kali (within 4.1' of text 8s 3° 24' 36``). Ch. 1 (7,022,389,492, with Kali constant corrected in 1.53) gives 7s 15° 11' 56'' 50''' and 8s 6° 14' 19``. The 1902 print read sāgaraiḥ (4, three morae short) and anilaiḥ (5°; 1902 print, pp. 439--440, read from the page image), restored to aṣṭasāgaraiḥ (48) and analaiḥ (3°) from the 1966 print.}
\NotesEnd
\VerseBi{D.30}{\SA{शून्येन} \SA{द्वादशभिर्द्वादशभिः} \SA{खेषुभिस्त्रयोदशभिः} \SA{।}\\
\SA{गुणिता} \SA{युता} \SA{रसैरब्धिभिस्त्रिविषयैर्दशभिरार्किः} \mbox{\SA{॥}~\SA{३०}~\SA{॥}}}{Multiply them by 0, 12, 12, 50, and 13, and add 6, 4, 53, and 10. That gives Saturn.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{शून्येन} ... \SA{खेषुभिः} ... \SA{रसैरब्धिभिस्त्रिविषयैः} (\emph{0 ... 50 ... 6, 4, 53})}{bhūtasaṃkhyā: śūnya (empty) = 0, kha (0, sky) and iṣu (5) = 50; rasa = 6, abdhi = 4, tri (3) and viṣaya (5) = 53.}
\NoteItem{Ink}{MATH}{\SA{शून्येन} \SA{द्वादशभिर्द्वादशभिः} \SA{खेषुभिस्त्रयोदशभिः} (\emph{0, 12, 12, 50, and 13})}{Saturn's annual rate 0s 12° 12' 50`` 13''' corresponds to 146,567.4 revolutions per 4,320,000 years, matching Ch. 1 (146,567,298, giving 0s 12° 12' 50'' 11''' and Śaka 550 position 6s 4° 33' 50``, 1902 print, p. 440, read from the page image). Counted from zero at Kali, this rate gives 6s 5° 48' 58'', while Āryabhaṭīya's 146,564 gives 6s 4° 45' 47`` (within 7.4' of text 6s 4° 53' 10'').}
\NotesEnd
\VerseBi{D.31}{\SA{गगनेन} \SA{नन्दचन्द्रैः} \SA{कुयमै} \SA{रसाब्धिभिरम्बरेण} \SA{हताः} \SA{।}\\
\SA{रुद्रैर्नृपैः} \SA{खवेदैर्युक्ता} \SA{राश्यादिको} \SA{राहुः} \mbox{\SA{॥}~\SA{३१}~\SA{॥}}}{Multiply them by 0, 19, 21, 46, and 0, and add 11, 16, and 40. That gives Rāhu, beginning with signs.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{गगनेन} \SA{नन्दचन्द्रैः} \SA{कुयमै} \SA{रसाब्धिभिरम्बरेण} ... \SA{रुद्रैर्नृपैः} \SA{खवेदैः} (\emph{0, 19, 21, 46, and 0 ... 11, 16, and 40})}{bhūtasaṃkhyā: gagana (sky) = 0, nanda (9 Nandas) and candra (1) = 19, ku (1) and yama (2) = 21, rasa (6) and abdhi (4) = 46, ambara (sky) = 0; rudra = 11, nṛpa (16 kings) = 16, kha (0) and veda (4) = 40.}
\NoteItem{Ochre}{SLIP}{\SA{कुयमै} \SA{रसाब्धिभिरम्बरेण} (\emph{21, 46, and 0})}{The first half-verse breaks āryā meter in both the 1902 and 1966 prints with a forbidden ja-gaṇa (ra-sāb-dhi) in the 5th foot (Dvivedin's proposed rasāgnibhiḥ = 36 on 1902 print, p. 441, read from the page image, still fails foot 5). Astronomically 0s 19° 21' 46`` gives 232,353.3 revolutions per 4,320,000 years, too high against both Ch. 1 (1.20 gives 232,311,168 per kalpa = 0s 19° 21' 33'' 21''', and 1.55's Kali residue 1,838,592,000 = 5s 3° 12' 58`` matches 232,311,168 \(\times\) 1,972,944,000 mod 4,320,000,000 exactly, yielding 11s 13° 54' 41'' at Śaka 550) and verse 35 (\(\tfrac{10}{186}\), giving 17`` 25'''). The 1902 print dropped 16 (nṛpaiḥ), which Dvivedin replaced with 13 (viśva) to approach Ch. 1; the restored text keeps 16 (11s 16° 40') from 1966, which from 6s (180°) at Kali corresponds to 232,233.8 revolutions (between Āryabhaṭīya 11s 14° 14' and Sūryasiddhānta 11s 17° 58'). Translated as 46 as printed.}
\NoteItem{Ink}{MATH}{\SA{रुद्रैर्नृपैः} \SA{खवेदैर्युक्ता} \SA{राश्यादिको} \SA{राहुः} (\emph{add 11, 16, and 40. That gives Rāhu, beginning with signs.})}{Because Rāhu moves retrograde, the increasing sum computed here (11s 16° 40' at Śaka 550) is 12 signs minus Rāhu, which must be subtracted from 12 signs to give Rāhu's direct ecliptic longitude.}
\NotesEnd
\VerseBi{D.32}{\SA{सर्वाणि} \SA{स्थानानि} \SA{क्रमतः} \SA{स्वहरैर्नयेदुपर्युपरि} \SA{।}\\
\SA{एवं} \SA{रव्यब्दान्ते} \SA{ग्रहध्रुवा} \SA{मध्यमाः} \SA{स्युस्ते} \mbox{\SA{॥}~\SA{३२}~\SA{॥}}}{Carry all the places upward in order, each by its own divisor. In this way they become the mean planetary constants at the end of the solar year.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{स्वहरैर्नयेदुपर्युपरि} (\emph{Carry all the places upward in order, each by its own divisor})}{The place divisors are 60 thirds to a second, 60 seconds to a minute, 60 minutes to a degree, 30 degrees to a sign, and 12 signs to a revolution (discarding whole revolutions).}
\NotesEnd
\VerseBi{D.33}{\SA{पृथगर्को} \SA{दशगुणितो} \SA{वसुशरचन्द्रैर्हृतः} \SA{फलेन} \SA{युतः} \SA{।}\\
\SA{दलितो} \SA{भौमध्रुवके} \SA{क्षेप्यः} \SA{स्यान्मध्यमो} \SA{भौमः} \mbox{\SA{॥}~\SA{३३}~\SA{॥}}}{Set the Sun down separately, multiply it by 10, and divide by 158. Add the quotient to the Sun, halve the sum, and add it to Mars's constant. That gives mean Mars.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{वसुशरचन्द्रैः} (\emph{158})}{bhūtasaṃkhyā: vasu (8), śara (5), candra (1) = 158.}
\NoteItem{Ink}{MATH}{\SA{दशगुणितो} \SA{वसुशरचन्द्रैर्हृतः} \SA{फलेन} \SA{युतः} \SA{दलितः} (\emph{multiply it by 10, and divide by 158. Add the quotient to the Sun, halve the sum})}{Gives (1 + \(\tfrac{10}{158}\))/2 = 0.531646 times the mean Sun, matching Mars's revolutions per solar year (0.531673) to within 0.6' over an entire year.}
\NotesEnd
\VerseBi{D.34}{\SA{चतुराहतोऽब्धिगुणितः} \SA{पृथक्} \SA{च} \SA{सप्ताहतोऽब्धिधृतिभक्तः} \SA{।}\\
\SA{फलसंयुतो} \SA{विधेयो} \SA{ज्ञचलध्रुवको} \SA{ज्ञशीघ्रं} \SA{स्यात्} \mbox{\SA{॥}~\SA{३४}~\SA{॥}}}{Multiply the Sun by 4. Separately multiply the Sun by 4, multiply by 7, and divide by 184. Combine the first product with this quotient and add the sum to Mercury's fast constant. That gives Mercury's fast apogee.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{अब्धिगुणितः} ... \SA{अब्धिधृतिभक्तः} (\emph{multiply the Sun by 4 ... divide by 184})}{bhūtasaṃkhyā: abdhi = 4; abdhi (4) and dhṛti (18) = 184.}
\NoteItem{Ink}{MATH}{\SA{चतुराहतोऽब्धिगुणितः} \SA{पृथक्} \SA{च} \SA{सप्ताहतोऽब्धिधृतिभक्तः} (\emph{Multiply the Sun by 4. Separately multiply the Sun by 4, multiply by 7, and divide by 184.})}{The two multiplications by 4 belong to the two separate terms 4S and (4S \(\times\) 7)/184, not 16S: together they give (4 + \(\tfrac{28}{184}\))S = 4.152174 S, matching Mercury's fast-apogee rate 4.152091 (verse 27) within 1.8' over a year. The 1966 print reads caturāhato vivasvān (``the Sun multiplied by 4'') instead of caturāhato 'bdhiguṇitaḥ, confirming the same formula 4S + (7 \(\times\) 4S)/184 (also derived by Dvivedin on 1902 print, p. 443, read from the page image).}
\NotesEnd
\VerseBi{D.35}{\SA{सप्तहतस्त्रिवसुहृतो} \SA{गुरुः} \SA{शनिर्द्विगुणितो} \SA{नवेषुहृतः} \SA{।}\\
\SA{दिग्गुणितो} \SA{रसधृतिहृत्} \SA{राहोर्लिप्तासुकृतलिप्तः} \mbox{\SA{॥}~\SA{३५}~\SA{॥}}}{Multiply the Sun by 7 and divide by 83 for Jupiter. Double the Sun and divide by 59 for Saturn. Convert the Sun to minutes, multiply by 10, and divide by 186, and add the result to Rāhu's minutes.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{त्रिवसु}, \SA{नवेषु}, \SA{दिक्}, \SA{रसधृति} (\emph{83, 59, 10, 186})}{bhūtasaṃkhyā: tri (3) and vasu (8) = 83; nava (9) and iṣu (5) = 59; dik (10 directions) = 10; rasa (6) and dhṛti (18) = 186.}
\NoteItem{Ink}{MATH}{\SA{सप्तहतस्त्रिवसुहृतो} ... \SA{द्विगुणितो} \SA{नवेषुहृतः} ... \SA{दिग्गुणितो} \SA{रसधृतिहृत्} (\emph{Multiply the Sun by 7 and divide by 83 ... Double the Sun and divide by 59 ... multiply by 10, and divide by 186})}{Each result is added to its planet's year-end constant (verses 28, 30, 31): \(\tfrac{7}{83}\) = 0.08434 (Jupiter exact 0.08431), \(\tfrac{2}{59}\) = 0.03390 (Saturn exact 0.03393), and \(\tfrac{10}{186}\) = 0.05376 (Rāhu exact 0.05378, giving 12 signs minus Rāhu).}
\NotesEnd
\VerseBi{D.36}{\SA{त्रिगुणो} \SA{दलितः} \SA{स्वद्वादशांशयुक्} \SA{सितचलध्रुवे} \SA{देयः} \SA{।}\\
\SA{तात्कालिकं} \SA{चलं} \SA{स्याद्रविरन्येषां} \SA{ज्ञशुक्रौ} \SA{स्तः} \mbox{\SA{॥}~\SA{३६}~\SA{॥}}}{Multiply the Sun by 3, halve it, add a twelfth part of that result, and add the sum to Venus's fast constant. That gives the fast apogee for the given time. For the other planets, the Sun is the fast apogee, and the Sun stands for mean Mercury and Venus.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{त्रिगुणो} \SA{दलितः} \SA{स्वद्वादशांशयुक्} (\emph{Multiply the Sun by 3, halve it, add a twelfth part of that result})}{Gives (\(\tfrac{3}{2}\))(1 + \(\tfrac{1}{12}\)) = \(\tfrac{13}{8}\) = 1.625 times the Sun (Venus's fast-apogee exact rate is 1.62555). For Mars, Jupiter, and Saturn the mean Sun is their fast apogee; for Mercury and Venus the mean Sun is their mean longitude.}
\NotesEnd
\VerseBi{D.37}{\SA{मन्दांशा} \SA{नगरवयो} \SA{भयमाः} \SA{खनगेन्दवः} \SA{खनन्दाश्च} \SA{।}\\
\SA{यमतत्त्वानि} \SA{तदूनान्मध्याज्ज्या} \SA{सूर्यवत्} \SA{ग्राह्या} \mbox{\SA{॥}~\SA{३७}~\SA{॥}}}{The degrees of the slow apogees are 127, 227, 170, 90, and 252. Subtract the planet's slow apogee from its mean position and take the Sine just as for the Sun.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{नगरवयो} \SA{भयमाः} \SA{खनगेन्दवः} \SA{खनन्दाश्च} \SA{यमतत्त्वानि} (\emph{127, 227, 170, 90, and 252})}{bhūtasaṃkhyā: naga (7) and ravi (12 suns) = 127 (Mars); bha (27 asterisms) and yama (2) = 227 (Mercury); kha (0), naga (7), and indu (1) = 170 (Jupiter); kha (0) and nanda (9) = 90 (Venus); yama (2) and tattva (25) = 252 (Saturn).}
\NoteItem{Ink}{MATH}{\SA{मन्दांशा} \SA{नगरवयो} \SA{भयमाः} \SA{खनगेन्दवः} \SA{खनन्दाश्च} (\emph{The degrees of the slow apogees are 127, 227, 170, 90})}{These fixed handbook slow apogees for Mars, Mercury, Jupiter, Venus, and Saturn are rounded constants close to the Ch. 1 (1.19--1.20) positions at Śaka 550 (128° 24', 224° 53', 172° 32', 81° 14', 260° 54'). Dvivedin (1902 print, p. 445, read from the page image) notes that they are treated as fixed because apogee motion is very slow.}
\NotesEnd
\VerseBi{D.38}{\SA{रदगुणिता} \SA{सप्तहृता} \SA{कुजस्य} \SA{सौम्यस्य} \SA{नगगुणा} \SA{त्रिहृता} \SA{।}\\
\SA{द्विगुणा} \SA{हि} \SA{फलं} \SA{सूरे}- \SA{र्द्विगुणाग्निविभाजिता} \SA{स्फुजितः} \mbox{\SA{॥}~\SA{३८}~\SA{॥}}}{Multiply that Sine by 32 and divide by 7 to get the correction for Mars, and multiply it by 7 and divide by 3 for Mercury. Multiply it by 2 for Jupiter, and multiply it by 2 and divide by 3 for Venus.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{रदगुणिता} \SA{सप्तहृता} \SA{कुजस्य} \SA{सौम्यस्य} \SA{नगगुणा} \SA{त्रिहृता} (\emph{Multiply that Sine by 32 and divide by 7 to get the correction for Mars, and multiply it by 7 and divide by 3 for Mercury})}{Bhūtasaṃkhyā numbers: rada (teeth) = 32, naga (mountains) = 7.}
\NoteItem{Sea}{TERM}{\SA{द्विगुणा} \SA{हि} \SA{फलं} \SA{सूरे}- \SA{र्द्विगुणाग्निविभाजिता} \SA{स्फुजितः} (\emph{Multiply it by 2 for Jupiter, and multiply it by 2 and divide by 3 for Venus})}{Bhūtasaṃkhyā: agni (fires) = 3. Sūri (teacher) denotes Jupiter; Sphujit (Asphujit) is a Sanskritized Greek name for Venus (Aphroditē).}
\NotesEnd
\VerseBi{D.39}{\SA{स्वत्रिंशद्भागोना} \SA{त्रिगुणा} \SA{रविजस्य} \SA{मन्दफललिप्ताः} \SA{।}\\
\SA{मन्दफलदलोनयुतं} \SA{शीघ्रोच्चाच्छोधयेन्मध्यम्} \mbox{\SA{॥}~\SA{३९}~\SA{॥}}}{Subtract a thirtieth of that Sine from itself and multiply by 3 for Saturn. These are the minutes of the slow correction. Decrease or increase the mean planet by half the slow correction, and subtract that from the fast apogee.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{स्वत्रिंशद्भागोना} \SA{त्रिगुणा} (\emph{Subtract a thirtieth of that Sine from itself and multiply by 3})}{Both (S \(-\) S/30) \(\times\) 3 and 3S \(-\) (3S)/30 equal 2.9 \(\times\) S, giving a maximum slow correction of 435' (7°15') at Radius 150 (D.16), corresponding to an epicycle of about 45.4° (between the 30° of BSS 2.36 and the 60° of the Khaṇḍakhādyaka). The 1902 print had ``multiplied by 3 and divided by 30'' (with Dvivedin's footnote proposing ``plus a sixth'', p. 433, read from the page image); our text restores the reading from the 1966 edition.}
\NotesEnd
\VerseBi{D.40}{\SA{तस्माच्छीघ्रफलदलं} \SA{स्वमृणं} \SA{वा} \SA{मन्दसंस्कृते} \SA{दत्त्वा} \SA{।}\\
\SA{प्राग्वन्मन्दफलमतः} \SA{सकलं} \SA{मध्यग्रहे} \SA{कुर्यात्} \mbox{\SA{॥}~\SA{४०}~\SA{॥}}}{From that, take half the fast correction and apply it as positive or negative to the slow-corrected planet. From the result, find the slow correction just as before, and apply the whole of it to the mean planet.}
\VerseBi{D.41}{\SA{तस्मात्} \SA{पृथक्} \SA{स्थितादपि} \SA{शीघ्रोच्चाच्छोधिताच्चलफलेन} \SA{।}\\
\SA{सकलेन} \SA{संस्कृतो} \SA{मृदुफलस्फुटो} \SA{जायते} \SA{स्पष्टः} \mbox{\SA{॥}~\SA{४१}~\SA{॥}}}{Set that planet aside separately as well, and subtract it from the fast apogee. Correct the slow-corrected planet by the full fast correction found from that, and it becomes the true planet.}
\VerseBi{D.42}{\SA{भागीकृतचलकेन्द्रे} \SA{त्रिगुणे} \SA{खाब्ध्युद्धृते} \SA{फलं} \SA{पिण्डः} \SA{।}\\
\SA{षड्राश्यधिके} \SA{चक्राद्विशोध्य} \SA{शेषेण} \SA{पिण्डः} \SA{स्यात्} \mbox{\SA{॥}~\SA{४२}~\SA{॥}}}{Convert the fast anomaly to degrees, multiply by 3, and divide by 40. The quotient gives the entry. If the fast anomaly exceeds 6 signs, subtract it from a full circle and find the entry from the remainder.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{खाब्ध्युद्धृते} \SA{फलं} \SA{पिण्डः} (\emph{divide by 40. The quotient gives the entry})}{Bhūtasaṃkhyā: kha (sky) = 0, abdhi (oceans) = 4, giving 40 (restored from Dvivedin's commentary, 1902, p. 434, read from the page image; the 1902 text printed khāgni = 30). Piṇḍa (literally lump or total) denotes each tabulated cumulative value of the fast correction at steps of \(\tfrac{40}{3}\)° = 13°20', stored as 9 times the degrees.}
\NotesEnd
\VerseBi{D.43}{\SA{पिण्डान्तरेण} \SA{गुणिते} \SA{शेषे} \SA{खाब्ध्युद्धृते} \SA{क्रमाद्देयम्} \SA{।}\\
\SA{उत्क्रमविधौ} \SA{विशोध्यं} \SA{गतपिण्डे} \SA{शीघ्रफलमेतत्} \mbox{\SA{॥}~\SA{४३}~\SA{॥}}}{Multiply the remainder by the difference between entries and divide by 40. In direct order add this to the elapsed entry, and in reverse order subtract it from the elapsed entry. That is the fast correction.}
\VerseBi{D.44}{\SA{पिण्डाभावे} \SA{विकलं} \SA{गुणयेदाद्येन} \SA{पिण्डकेन} \SA{ततः} \SA{।}\\
\SA{यल्लभ्यते} \SA{खवेदैस्तदेव} \SA{फलमत्र} \SA{बोद्धव्यम्} \mbox{\SA{॥}~\SA{४४}~\SA{॥}}}{When there is no elapsed entry, multiply the leftover part by the first entry. Then know that what you get by dividing by 40 is the result here.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{विकलं} (\emph{leftover part})}{Vikala here means the incomplete remainder (less than 40) when no full entry has elapsed, as Dvivedin explains (1902, p. 435, read from the page image).}
\NoteItem{Sea}{TERM}{\SA{यल्लभ्यते} \SA{खवेदैस्} (\emph{what you get by dividing by 40})}{Bhūtasaṃkhyā: khaveda (sky = 0, Vedas = 4) = 40. Restored from the 1966 edition (v. 44), agreeing in number with singular tad eva phalam (``that very result''); the 1902 print (p. 448 / scan p. 435, read from the page image) had plural gaṇyante tu khavedais (``they are reckoned by 40''), which Dvivedin glossed as vibhajyante (``are divided'').}
\NotesEnd
\VerseBi{D.45}{\SA{पिण्डे} \SA{चतुर्दशे} \SA{विश्वपिण्डगुणिता}\allowbreak{}\SA{न्नखोद्धृताद्विकलात्} \SA{।}\\
\SA{लब्धेन} \SA{विश्वपिण्डो} \SA{रहितः} \SA{शेषं} \SA{फलं} \SA{भवति} \mbox{\SA{॥}~\SA{४५}~\SA{॥}}}{At the 14th entry, multiply the leftover part by the 13th entry and divide by 20. Subtract the quotient from the 13th entry, and the remainder is the result.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{विश्वपिण्डगुणिता}\allowbreak{}\SA{न्नखोद्धृताद्विकलात्} (\emph{multiply the leftover part by the 13th entry and divide by 20})}{Bhūtasaṃkhyā: viśva (the Viśvedevas) = 13, nakha (nails) = 20.}
\NoteItem{Ink}{MATH}{\SA{पिण्डे} \SA{चतुर्दशे} \SA{विश्वपिण्डगुणिता}\allowbreak{}\SA{न्नखोद्धृताद्विकलात्} (\emph{At the 14th entry, multiply the leftover part by the 13th entry and divide by 20})}{13 full intervals of 13°20' reach 173°20', leaving a half-interval of 6°40' to 180° where the 14th entry is 0, so 3 \(\times\) 6°40' = 20 is the divisor and the correction decreases linearly from the 13th entry to 0.}
\NotesEnd
\VerseBi{D.46}{\SA{पिण्डफलनवमभागो} \SA{भागादिफलं} \SA{ग्रहेषु} \SA{वा} \SA{स्वमृणम्} \SA{।}\\
\SA{चलकेन्द्रे} \SA{मेषादौ} \SA{तुलादिके} \SA{कारयेत्} \SA{क्रमशः} \mbox{\SA{॥}~\SA{४६}~\SA{॥}}}{A ninth part of the entry result is the correction in degrees and smaller parts. Apply it to the planets as positive when the fast anomaly starts from Aries and as negative when it starts from Libra, in that order.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{पिण्डफलनवमभागो} (\emph{A ninth part of the entry result})}{The tables in D.47--56 (first half) store 9 times the fast correction in degrees, so dividing by 9 gives degrees and smaller parts.}
\NotesEnd
\VerseBi{D.47}{\SA{वसुवेदा} \SA{युगनन्दाः} \SA{खवेदचन्द्राः} \SA{समुद्रवसुचन्द्राः} \SA{।}\\
\SA{वसुयमयमा} \SA{वियन्नगयमास्तथा} \SA{रसनभोरामाः} \mbox{\SA{॥}~\SA{४७}~\SA{॥}}}{48, 94, 140, 184, 228, 270, 306,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{वसुवेदा} \SA{युगनन्दाः} \SA{खवेदचन्द्राः} \SA{समुद्रवसुचन्द्राः} \SA{।} \SA{वसुयमयमा} \SA{वियन्नगयमास्तथा} \SA{रसनभोरामाः} (\emph{48, 94, 140, 184, 228, 270, 306})}{Bhūtasaṃkhyā (digits right to left): vasu = 8, veda = 4, yuga = 4, nanda = 9, kha/viyat/nabhas = 0, candra = 1, samudra = 4, yama = 2, naga = 7, rasa = 6, rāma = 3. The 1902 text dropped 270, restored from Dvivedin's footnote (p. 436, read from the page image).}
\NotesEnd
\VerseBi{D.48}{\SA{गोऽग्निगुणा} \SA{गोऽक्षगुणा} \SA{रसरसरामा} \SA{विलोचनाब्धिगुणाः} \SA{।}\\
\SA{वसुरसयमा} \SA{वसुदिशो} \SA{नभश्च} \SA{कुजशीघ्रपिण्डाः} \SA{स्युः} \mbox{\SA{॥}~\SA{४८}~\SA{॥}}}{339, 359, 366, 342, 268, 108, and 0 are the fast entries for Mars.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{गोऽग्निगुणा} \SA{गोऽक्षगुणा} \SA{रसरसरामा} \SA{विलोचनाब्धिगुणाः} \SA{।} \SA{वसुरसयमा} \SA{वसुदिशो} \SA{नभश्च} (\emph{339, 359, 366, 342, 268, 108, and 0})}{Bhūtasaṃkhyā: go (rays/organs) = 9, agni/guṇa/rāma = 3, akṣa (sense organs) = 5, vilocana (eyes) = 2, abdhi = 4, diś (directions) = 10 (vasudiśaḥ = 108), nabhas = 0. The 8th entry 339 (go'gniguṇāḥ) is restored from Dvivedin (1902, p. 436, read from the page image, where the text shifted 339 into v. 47, omitted verse number 48, and misprinted go'kṣaguṇāḥ as mokṣaguṇāḥ and 268 as 288); the 1966 edition has 334 (vedasurāḥ) and calculation gives about 338.}
\NotesEnd
\VerseBi{D.49}{\SA{गुणरामाः} \SA{षट्करसा} \SA{वसुनन्दा} \SA{गजविलोचनशशाङ्काः} \SA{।}\\
\SA{सागरविषयशशाङ्का} \SA{नगनगचन्द्राः} \SA{कृताङ्कभुवः} \mbox{\SA{॥}~\SA{४९}~\SA{॥}}}{33, 66, 98, 128, 154, 177, 194,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{गुणरामाः} \SA{षट्करसा} \SA{वसुनन्दा} \SA{गजविलोचनशशाङ्काः} \SA{।} \SA{सागरविषयशशाङ्का} \SA{नगनगचन्द्राः} \SA{कृताङ्कभुवः} (\emph{33, 66, 98, 128, 154, 177, 194})}{Bhūtasaṃkhyā: gaja (elephants) = 8, śaśāṅka (Moon) = 1, sāgara (oceans) = 4, viṣaya (sense objects) = 5, kṛta = 4, aṅka (digits) = 9, bhū (Earth) = 1.}
\NotesEnd
\VerseBi{D.50}{\SA{वेदनखा} \SA{जलधिनखा} \SA{वसुवसुचन्द्रास्तुरङ्गविषयभुवः} \SA{।}\\
\SA{तुरगदिशो} \SA{रसरामा} \SA{नभश्च} \SA{पिण्डाश्च} \SA{शशिसूनोः} \mbox{\SA{॥}~\SA{५०}~\SA{॥}}}{204, 204, 188, 157, 107, 36, and 0 are the entries for Mercury.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{वेदनखा} \SA{जलधिनखा} \SA{वसुवसुचन्द्रास्तुरङ्गविषयभुवः} \SA{।} \SA{तुरगदिशो} \SA{रसरामा} \SA{नभश्च} \SA{पिण्डाश्च} \SA{शशिसूनोः} (\emph{204, 204, 188, 157, 107, 36, and 0 are the entries for Mercury})}{Bhūtasaṃkhyā: nakha = 20 (vedanakhāḥ = 204, jaladhinakhāḥ = 204), turaṅga/turaga (horses of the Sun) = 7, diś = 10 (turagadiśaḥ = 107). Śaśisūnu (son of the Moon) is Mercury.}
\NotesEnd
\VerseBi{D.51}{\SA{धृतिरसगुणाश्च} \SA{खशराः} \SA{षट्करसा} \SA{गजनगा} \SA{रसाष्टौ} \SA{च} \SA{।}\\
\SA{खाङ्काश्च} \SA{भुजगवसवः} \SA{सागरवसवः} \SA{समुद्रनगाः} \mbox{\SA{॥}~\SA{५१}~\SA{॥}}}{18, 36, 50, 66, 78, 86, 90, 88, 84, 74,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{धृतिरसगुणाश्च} \SA{खशराः} \SA{षट्करसा} \SA{गजनगा} \SA{रसाष्टौ} \SA{च} \SA{।} \SA{खाङ्काश्च} \SA{भुजगवसवः} \SA{सागरवसवः} \SA{समुद्रनगाः} (\emph{18, 36, 50, 66, 78, 86, 90, 88, 84, 74})}{Dhṛti (18-syllable meter = 18) and rasaguṇāḥ (36) are joined in one compound; śara (arrows) = 5, bhujaga (serpents) = 8.}
\NotesEnd
\VerseBi{D.52}{\SA{भुजगशरा} \SA{रसरामा} \SA{रसेन्दवः} \SA{खं} \SA{च} \SA{पिण्डकाः} \SA{सूरेः} \SA{।}\\
\SA{चक्राद्विशुद्धशेषः} \SA{स्फुटो} \SA{भवेत्} \SA{सिंहिकासूनुः} \mbox{\SA{॥}~\SA{५२}~\SA{॥}}}{58, 36, 16, and 0 are the entries for Jupiter. Subtract Rāhu from a full circle, and the remainder is the true Rāhu.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{रसेन्दवः} \SA{खं} \SA{च} (\emph{16, and 0})}{Jupiter's 13th entry at 173°20' is given as 16 (rasa = 6, indu = 1) in both prints, slightly higher than the 13--14 expected from the preceding entries (for an epicycle of 63°--68°); both prints also lost the 14th entry 0, which our text restores as khaṃ ca for meter. Dvivedin's footnote (1902, p. 438, read from the page image) proposes viśve kham (13 and 0).}
\NoteItem{Sea}{TERM}{\SA{सिंहिकासूनुः} (\emph{Rāhu})}{Literally ``son of Siṃhikā'', an epithet of Rāhu (the lunar node), whose motion is retrograde so its accumulated mean motion is subtracted from 360°.}
\NotesEnd
\VerseBi{D.53}{\SA{खशराः} \SA{शतं} \SA{खतिथयो} \SA{वसुनवचन्द्राः} \SA{शराब्धिनयनानि} \SA{।}\\
\SA{शशिनवयमा} \SA{गुणसुराः} \SA{कुनगगुणाः} \SA{शून्यखाम्बुधयः} \mbox{\SA{॥}~\SA{५३}~\SA{॥}}}{50, 100, 150, 198, 245, 291, 333, 371, 400,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{खशराः} \SA{शतं} \SA{खतिथयो} \SA{वसुनवचन्द्राः} \SA{शराब्धिनयनानि} \SA{।} \SA{शशिनवयमा} \SA{गुणसुराः} \SA{कुनगगुणाः} \SA{शून्यखाम्बुधयः} (\emph{50, 100, 150, 198, 245, 291, 333, 371, 400})}{Bhūtasaṃkhyā: tithi = 15, nayana (eyes) = 2, śaśin/ku = 1, sura (the 33 shining ones) = 33 (guṇasurāḥ = 333), ambudhi (oceans) = 4. Entries 198, 245, and 291 are restored from the 1966 edition and calculation with epicycle 260° (the 1902 print had 194, 249, and omitted 291).}
\NotesEnd
\VerseBi{D.54}{\SA{कुञ्जरचन्द्रसमुद्रा} \SA{गजाभ्रवेदा} \SA{नभोऽम्बुधिज्वलनाः} \SA{।}\\
\SA{गगनशिलीमुखचन्द्रा} \SA{वियच्च} \SA{पिण्डाः} \SA{सुरारिगुरोः} \mbox{\SA{॥}~\SA{५४}~\SA{॥}}}{418, 408, 340, 150, and 0 are the entries for Venus.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{कुञ्जरचन्द्रसमुद्रा} \SA{गजाभ्रवेदा} \SA{नभोऽम्बुधिज्वलनाः} \SA{।} \SA{गगनशिलीमुखचन्द्रा} \SA{वियच्च} \SA{पिण्डाः} \SA{सुरारिगुरोः} (\emph{418, 408, 340, 150, and 0 are the entries for Venus})}{Bhūtasaṃkhyā: kuñjara (elephants) = 8, abhra/gagana/viyat (sky) = 0, jvalana (fire) = 3, śilīmukha (arrows) = 5. Surāriguru (teacher of the foes of the shining ones, i.e., the elder ones) is Śukra (Venus).}
\NotesEnd
\VerseBi{D.55}{\SA{रुद्रा} \SA{द्वियमाः} \SA{कुगुणा} \SA{वसुरामाः} \SA{सागराम्बुनिधयश्च} \SA{।}\\
\SA{रसवेदा} \SA{गजवेदाः} \SA{षडब्धयो} \SA{लोचनाम्बुधयः} \mbox{\SA{॥}~\SA{५५}~\SA{॥}}}{11, 22, 31, 38, 44, 46, 48, 46, 42,}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{रुद्रा} \SA{द्वियमाः} \SA{कुगुणा} \SA{वसुरामाः} \SA{सागराम्बुनिधयश्च} \SA{।} \SA{रसवेदा} \SA{गजवेदाः} \SA{षडब्धयो} \SA{लोचनाम्बुधयः} (\emph{11, 22, 31, 38, 44, 46, 48, 46, 42})}{Bhūtasaṃkhyā: rudra (the 11 Rudras) = 11, ambunidhi/ambudhi (oceans) = 4, locana (eyes) = 2. The 6th entry 46 (rasavedāḥ) is restored from the 1966 edition and calculation (the 1902 print repeated 48, vasuvedāḥ).}
\NotesEnd
\VerseBi{D.56}{\SA{पञ्चगुणाः} \SA{सप्तयमा} \SA{रसचन्द्राः} \SA{षड्} \SA{नभश्च} \SA{रविसूनोः} \SA{।}\\
\SA{अद्यतनश्वस्तनयोर्ग्रहयोर्विवरं} \SA{भवेद्भुक्तिः} \mbox{\SA{॥}~\SA{५६}~\SA{॥}}}{35, 27, 16, 6, and 0 are the entries for Saturn. The difference between today's and tomorrow's planet is the daily motion.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{रविसूनोः} (\emph{for Saturn})}{Literally ``son of the Sun'' (Śani, Saturn).}
\NotesEnd
\VerseBi{D.57}{\SA{रूपगुणा} \SA{बाणजिनाः} \SA{शराः} \SA{षडङ्का} \SA{यमौ} \SA{गुणाः} \SA{क्रमशः} \SA{।}\\
\SA{मध्यमभुक्तिकलाः} \SA{स्युश्चोत्कृतिरदखाष्टखेश्वरा} \SA{विकलाः} \mbox{\SA{॥}~\SA{५७}~\SA{॥}}}{31, 245, 5, 96, 2, and 3 in order are the minutes of mean daily motion, and 26, 32, 0, 8, 0, and 11 are the seconds.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{रूपगुणा} \SA{बाणजिनाः} \SA{शराः} \SA{षडङ्का} \SA{यमौ} \SA{गुणाः} \SA{क्रमशः} \SA{।} \SA{मध्यमभुक्तिकलाः} \SA{स्युश्चोत्कृतिरदखाष्टखेश्वरा} \SA{विकलाः} (\emph{31, 245, 5, 96, 2, and 3 in order are the minutes of mean daily motion, and 26, 32, 0, 8, 0, and 11 are the seconds})}{Bhūtasaṃkhyā: rūpa = 1, bāṇa = 5, jina (24 Jinas) = 24; in the second half a single compound lists six numbers in order: utkṛti (26-syllable meter) = 26, rada (teeth) = 32, kha = 0, aṣṭa = 8, kha = 0, īśvara (the 11 Rudras) = 11.}
\NoteItem{Ink}{MATH}{\SA{मध्यमभुक्तिकलाः} \SA{स्युश्चोत्कृतिरदखाष्टखेश्वरा} \SA{विकलाः} (\emph{are the minutes of mean daily motion, and 26, 32, 0, 8, 0, and 11 are the seconds})}{The six mean daily motions in order belong to Mars (31'26``), Mercury's fast apogee (245'32''), Jupiter (5'0``), Venus's fast apogee (96'8''), Saturn (2'0``), and Rāhu (3'11''), matching the kalpa revolution numbers of the Brāhmasphuṭasiddhānta within 1``. The 1902 print omitted Saturn's 0 in the verse (supplied in Dvivedin's commentary, Chicago copy p. 443, read from the page image), restored here from the 1966 edition.}
\NotesEnd
\VerseBi{D.58}{\SA{मन्दस्फुटखण्डगुणा} \SA{भुक्तिः} \SA{खखनवहृता} \SA{गतिज्या} \SA{स्यात्} \SA{।}\\
\SA{ग्रहवत्तत्फलविधिना} \SA{मृदुकेन्द्रवशाद्गतौ} \SA{स्वमृणम्} \mbox{\SA{॥}~\SA{५८}~\SA{॥}}}{Multiply the daily motion by the true slow tabular difference and divide by 900 to get the motion-Sine. Find its correction by the same rule as for the planet, and apply it to the daily motion as positive or negative according to the slow anomaly.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{मन्दस्फुटखण्डगुणा} \SA{भुक्तिः} \SA{खखनवहृता} \SA{गतिज्या} \SA{स्यात्} \SA{।} \SA{ग्रहवत्तत्फलविधिना} \SA{मृदुकेन्द्रवशाद्गतौ} \SA{स्वमृणम्} (\emph{Multiply the daily motion by the true slow tabular difference and divide by 900 to get the motion-Sine. Find its correction by the same rule as for the planet, and apply it to the daily motion as positive or negative according to the slow anomaly})}{Mandasphuṭakhaṇḍa is the corrected (true) Sine-table difference from D.17 at the slow anomaly; khakhanava = 900 minutes (15°, one Sine-table step). Multiplying daily motion by this Sine difference and dividing by 900 gives the daily change in the Sine; its correction (by D.38--39) is subtracted when the slow anomaly is in Capricorn--Gemini (Cos > 0) and added in Cancer--Sagittarius (Cos < 0).}
\NotesEnd
\VerseBi{D.59}{\SA{तद्रहिता} \SA{शीघ्रगतिः} \SA{सङ्गुण्या} \SA{शीघ्रभोग्यखण्डेन} \SA{।}\\
\SA{खार्कैर्विभजेल्लिप्ता} \SA{भौमादीनां} \SA{गतेः} \SA{शीघ्रम्} \mbox{\SA{॥}~\SA{५९}~\SA{॥}}}{Subtract that from the daily motion of the fast apogee, multiply by the current fast tabular difference, and divide by 120. The resulting minutes are the fast correction of the daily motion for Mars and the others.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{खार्कैर्विभजेल्लिप्ता} (\emph{divide by 120. The resulting minutes})}{Khārka (kha = 0, arka = 12 Suns) = 120. Each fast-table step is 13°20' = 800' and each entry unit is \(\tfrac{1}{9}\)° = \(\tfrac{20}{3}\)', so Δs = (v\_s \(-\) v\_m) \(\times\) ΔP \(\times\) (\(\tfrac{20}{3}\)) / 800 = (v\_s \(-\) v\_m) \(\times\) ΔP / 120 arcminutes.}
\NotesEnd
\VerseBi{D.60}{\SA{स्वमृणं} \SA{क्रमोत्क्रमविधौ} \SA{चतुर्दशे} \SA{विश्वपिण्डको} \SA{गुणकः} \SA{।}\\
\SA{हारः} \SA{खरसा} \SA{गतिरेव} \SA{बह्वृणाच्छोधिता} \SA{वक्रम्} \mbox{\SA{॥}~\SA{६०}~\SA{॥}}}{Apply it as positive or negative in direct or reverse order. At the 14th entry, the 13th entry is the multiplier and 60 is the divisor. When the negative correction is larger, subtract the daily motion itself from it to get the retrograde motion.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{चतुर्दशे} \SA{विश्वपिण्डको} \SA{गुणकः} \SA{।} \SA{हारः} \SA{खरसा} (\emph{At the 14th entry, the 13th entry is the multiplier and 60 is the divisor})}{Kharasa (kha = 0, rasa = 6) = 60. The 14th interval is half as wide (6°40' = 400'), where the entry drops from P\_13 to 0, so (\(\tfrac{20}{3}\)) / 400 = \(\tfrac{1}{60}\).}
\NotesEnd
\VerseBi{D.60a}{\SA{भुक्तेरपि} \SA{प्रदलिते} \SA{द्वे} \SA{सकलफले} \SA{च} \SA{कारयेद्} \SA{ग्रहवत्} \SA{।}\\
\SA{मान्दं} \SA{फलं} \SA{त्रितयं} \SA{वक्रोच्चस्य} \SA{द्वितो} \SA{व्यस्तम्} \SA{॥} \SA{६०क} \SA{॥}}{For the daily motion too, apply the two halved corrections and the two full corrections just as for the planet. The slow correction is threefold, and for the retrograde apogee it is reversed in two ways.}
\NotesBegin
\NoteItem{Ochre}{DOUBT}{\SA{मान्दं} \SA{फलं} \SA{त्रितयं} \SA{वक्रोच्चस्य} \SA{द्वितो} \SA{व्यस्तम्} (\emph{The slow correction is threefold, and for the retrograde apogee it is reversed in two ways.})}{Verses D.56--60a follow the 1966 edition (where 60a is v. 61), because the 1902 print lost the second half of v. 56, shifted the verse divisions, and preserved only a mangled trace of the first half of 60a at the end of v. 60 (Chicago copy p. 444, read from the page image). The second half of 60a is corrupt and one mora short (26 instead of 27), with broken feet; the intended rule (perhaps concerning sign reversal in retrograde motion or the split between outer and inner planets) cannot be settled from the surviving witnesses.}
\NotesEnd
\VerseBi{D.61}{\SA{नवतिथयो} \SA{१५९ऽष्टि} \SA{१६} \SA{विभक्ताः} \SA{पञ्चरसा} \SA{६५} \SA{वसु} \SA{८} \SA{हृता} \SA{दश} \SA{१०} \SA{त्रिहृताः} \SA{।}\\
\SA{विषुवच्छायागुणिताः} \SA{स्वदेशजाश्चरदलविनाड्यः} \mbox{\SA{॥}~\SA{६१}~\SA{॥}}}{159 divided by 16, 65 divided by 8, and 10 divided by 3, each multiplied by the equinoctial shadow, are the vināḍikās of the ascensional difference for your own place.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{नवतिथयो} \SA{१५९ऽष्टि} \SA{१६} \SA{विभक्ताः} \SA{पञ्चरसा} \SA{६५} \SA{वसु} \SA{८} \SA{हृता} \SA{दश} \SA{१०} \SA{त्रिहृताः} \SA{।} \SA{विषुवच्छायागुणिताः} \SA{स्वदेशजाश्चरदलविनाड्यः} (\emph{159 divided by 16, 65 divided by 8, and 10 divided by 3, each multiplied by the equinoctial shadow, are the vināḍikās of the ascensional difference for your own place})}{Verses D.61--66 were supplied by the 1902 editor (Sudhākara Dvivedin, Chicago copy p. 445, read from the page image) from Brahmagupta's Khaṇḍakhādyaka as his manuscript directed, while the 1966 manuscript gives only the first words of four verses there. Specifically, D.61, D.64, and D.65 are Khaṇḍakhādyaka 1.21--23 (= 3.1--3 in Pṛthūdaka), while D.62, D.63, and D.66 correspond to additional verses of Chapter 3 preserved by Bhaṭṭotpala (Sengupta 1941, pp. 156--157, vv. 3.2, 3.3, and 3.6a+3.7b, read from the page images). Bhūtasaṃkhyā: navatithayaḥ = 159 (with gloss figures printed in the line), aṣṭi (16-syllable meter) = 16, pañcarasāḥ = 65, vasu = 8. Caradala is literally half the full ascensional difference (the shift at one horizon).}
\NoteItem{Ink}{MATH}{\SA{नवतिथयो} \SA{१५९ऽष्टि} \SA{१६} \SA{विभक्ताः} \SA{पञ्चरसा} \SA{६५} \SA{वसु} \SA{८} \SA{हृता} \SA{दश} \SA{१०} \SA{त्रिहृताः} (\emph{159 divided by 16, 65 divided by 8, and 10 divided by 3})}{For obliquity 24° and equinoctial shadow s\_0 = 12 tan φ, these three multipliers give the ascensional-difference parts for 0°--30°, 30°--60°, and 60°--90° in vināḍikās (matching spherical trigonometry at Ujjayinī's latitude to within 0.1 vināḍikā).}
\NotesEnd
\VerseBi{D.62}{\SA{ज्याः} \SA{केन्द्रं} \SA{स्फुटभानुं} \SA{कृत्वा} \SA{ये} \SA{राशयश्चरार्धानि} \SA{।}\\
\SA{भुक्तानि} \SA{भोग्यगुणिता}- \SA{च्छेषात्} \SA{खखधृतिहृतात्} \SA{तु} \SA{फलम्} \mbox{\SA{॥}~\SA{६२}~\SA{॥}}}{Treating them as Sines, take the true Sun as the anomaly. As many signs as have elapsed give the elapsed parts of the ascensional difference. Multiply the remainder by the current part and divide by 1,800 to get the result.}
\NotesBegin
\NoteItem{Ochre}{SLIP}{\SA{ज्याः} \SA{केन्द्रं} (\emph{Treating them as Sines, take the true Sun as the anomaly})}{Printed as jyāḥ kendram (with visarga), which Dvivedin (1902, Chicago copy p. 445, read from the page image) construes as accusative plural (``treating the ascensional-difference halves as Sines'', with the true Sun as the anomaly). In Bhaṭṭotpala's Khaṇḍakhādyaka 3.2 (Sengupta 1941, p. 156, read from the page image) this reads the compound jyākendram (``taking the Sine-anomaly of the true Sun'', reducing it to 0°--90° as for a Sine; cf. Pṛthūdaka on KK 1.21, p. 25).}
\NoteItem{Sea}{TERM}{\SA{खखधृतिहृतात्} (\emph{divide by 1,800})}{Bhūtasaṃkhyā: kha = 0, kha = 0, dhṛti = 18, giving 1,800 minutes (one sign = 30°).}
\NotesEnd
\VerseBi{D.63}{\SA{गतिपादं} \SA{पादोनां} \SA{गतिं} \SA{विशोध्यास्तकाल} \SA{उदये} \SA{च} \SA{।}\\
\SA{संसाधितस्य} \SA{तस्य} \SA{ग्रहस्य} \SA{चरकर्म} \SA{चान्यस्य} \mbox{\SA{॥}~\SA{६३}~\SA{॥}}}{Subtract a quarter of the daily motion for sunset and three quarters of the daily motion for sunrise. Then carry out the ascensional-difference correction for that computed planet and for any other planet.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{गतिपादं} \SA{पादोनां} \SA{गतिं} \SA{विशोध्यास्तकाल} \SA{उदये} \SA{च} (\emph{Subtract a quarter of the daily motion for sunset and three quarters of the daily motion for sunrise})}{Because vv. 61--66 come from the Khaṇḍakhādyaka (midnight epoch at the end of the day), mean sunset is \(\tfrac{1}{4}\) day (15 nāḍikās) before midnight and mean sunrise is \(\tfrac{3}{4}\) day (45 nāḍikās) before midnight.}
\NotesEnd
\VerseBi{D.64}{\SA{चरदलविनाडिकागति}- \SA{कलावधात्} \SA{खखरसाग्नि} \SA{३६००} \SA{लब्धकलाः} \SA{।}\\
\SA{ऋणमुदयेऽस्तमये} \SA{धन}- \SA{मुत्तरगोलेऽन्यथा} \SA{याम्ये} \mbox{\SA{॥}~\SA{६४}~\SA{॥}}}{Multiply the vināḍikās of the ascensional difference by the minutes of daily motion and divide by 3,600. The resulting minutes are negative at sunrise and positive at sunset in the northern hemisphere, and the reverse in the southern hemisphere.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{खखरसाग्नि} (\emph{3,600})}{Bhūtasaṃkhyā: kha = 0, kha = 0, rasa = 6, agni = 3, giving 3,600 (with gloss figures 3600 printed in the line; 1 day = 3,600 vināḍikās).}
\NotesEnd
\VerseBi{D.65}{\SA{पञ्चदश} \SA{हीनयुक्ताश्चरार्धनाडीभिरुत्तरे} \SA{गोले} \SA{।}\\
\SA{याम्ये} \SA{युक्तविहीना} \SA{द्विसङ्गुणा} \SA{रात्रिदिननाड्यः} \mbox{\SA{॥}~\SA{६५}~\SA{॥}}}{In the northern hemisphere, subtract the nāḍikās of the ascensional difference from 15 and add them to 15. In the southern hemisphere, add them to 15 and subtract them from 15. Double both results to get the nāḍikās of the night and the day.}
\VerseBi{D.66}{\SA{मिश्रेष्टान्तरगुणिता} \SA{भुक्तिर्दिवसे} \SA{निशादले} \SA{प्रथमे} \SA{।}\\
\SA{षष्ट्या} \SA{विभज्य} \SA{लब्धं} \SA{विशोध्य} \SA{तात्कालिको} \SA{भवति} \mbox{\SA{॥}~\SA{६६}~\SA{॥}}}{During the day and the first half of the night, multiply the daily motion by the difference between the combined time and the desired time, divide by 60, and subtract the quotient to get the planet for that moment.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{मिश्रेष्टान्तरगुणिता} \SA{भुक्तिर्दिवसे} \SA{निशादले} \SA{प्रथमे} (\emph{During the day and the first half of the night, multiply the daily motion by the difference between the combined time and the desired time})}{The combined time (miśra) is the day plus half the night (sunrise to midnight = 45 + carārdha nāḍikās in the northern hemisphere); subtracting the desired elapsed time from sunrise leaves the time before midnight, so the correction is subtracted from the midnight planet (in the second half of the night, after midnight, it would be added). Dvivedin (1902, p. 446, read from the page image) notes that if nighttime is counted from sunset one uses half the night (rātryardha) instead of miśra, as stated explicitly in the fuller two-verse version of Bhaṭṭotpala's Khaṇḍakhādyaka 3.6--7 (Sengupta 1941, p. 157, read from the page image).}
\NotesEnd
\VerseBi{D.66a}{\SA{त्रिज्याविषुवच्छाया}\allowbreak{}\SA{घातस्तच्छ्रुतिवि}\allowbreak{}\SA{भाजितश्चापम्} \SA{।}\\
\SA{अक्षो} \SA{नित्यं} \SA{याम्यो} \SA{गोलवशाद्दिग्भवेत्} \SA{क्रान्तेः} \SA{॥} \SA{६६क} \SA{॥}}{Multiply the Radius by the equinoctial shadow, divide by its hypotenuse, and take the arc. That is the geographical latitude, which is always south. The direction of the declination follows the hemisphere.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{अक्षो} \SA{नित्यं} \SA{याम्यो} (\emph{the geographical latitude, which is always south})}{Verse 66a is preserved only in the 1966 edition (v. 66) and is absent from the 1902 print. Northern-hemisphere sign convention: at the equinox the Sun at noon is south of the zenith, so taking latitude as south makes same-direction (south) declination add to latitude and opposite-direction (north) declination subtract from it in D.67.}
\NotesEnd
\VerseBi{D.67}{\SA{क्रान्त्यक्षयुतिवियो}\allowbreak{}\SA{गाच्चक्रपदाच्छोधिते} \SA{दिनदले} \SA{भा} \SA{।}\\
\SA{भाश्रुतिकृत्योः} \SA{कृतमनुयुतोनयोस्तत्पदे} \SA{व्यस्ते} \mbox{\SA{॥}~\SA{६७}~\SA{॥}}}{From the sum or difference of the declination and the geographical latitude, subtracted from a quarter circle, comes the shadow at midday. Add 144 to the square of the shadow and subtract 144 from the square of the hypotenuse. Their square roots give the two in reverse order.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{क्रान्त्यक्षयुतिवियो}\allowbreak{}\SA{गाच्चक्रपदाच्छोधिते} \SA{दिनदले} \SA{भा} (\emph{From the sum or difference of the declination and the geographical latitude, subtracted from a quarter circle, comes the shadow at midday})}{The sum (same direction) or difference (opposite) is the midday zenith distance z\_0, and 90° \(-\) z\_0 is the midday altitude a\_0; Brahmagupta leaves unstated the standard proportion s\_0 = 12 \(\times\) Sin(z\_0) / Sin(a\_0) linking them to the shadow (Dvivedin 1902, p. 447, read from the page image).}
\NoteItem{Sea}{TERM}{\SA{कृतमनु} (\emph{144})}{Bhūtasaṃkhyā: kṛta = 4, manu = 14, giving 144 = 12\textsuperscript{2}, the square of the 12-digit gnomon, so \(\surd\)(s\textsuperscript{2} + 144) = h and \(\surd\)(h\textsuperscript{2} \(-\) 144) = s.}
\NotesEnd
\VerseBi{D.68}{\SA{षड्गुणिता} \SA{गतशेषा} \SA{नाड्यो} \SA{दिवसार्धभाजिता} \SA{ज्या} \SA{स्यात्} \SA{।}\\
\SA{दिनदलकर्णगुणाप्ता} \SA{तया} \SA{त्रिभज्या} \SA{फलं} \SA{कर्णः} \mbox{\SA{॥}~\SA{६८}~\SA{॥}}}{Multiply the elapsed or remaining nāḍikās by 6 and divide by half the day to find the Sine. Multiply the Radius by the midday hypotenuse and divide by that Sine. The result is the hypotenuse.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{षड्गुणिता} \SA{गतशेषा} \SA{नाड्यो} \SA{दिवसार्धभाजिता} \SA{ज्या} \SA{स्यात्} (\emph{Multiply the elapsed or remaining nāḍikās by 6 and divide by half the day to find the Sine})}{6 \(\times\) t / (D/2) expresses the fraction of the half-day in 15° (900') Sine-table steps (6 steps = 90° at midday). The resulting formula h = R \(\times\) h\_0 / Sin(90° \(\times\) t / (D/2)) is exact at the equinox and a convenient approximation at other declinations.}
\NotesEnd
\VerseBi{D.69}{\SA{दिनदलकर्णे} \SA{त्रिज्यानिहते} \SA{श्रवणोद्धृते} \SA{फलस्य} \SA{धनुः} \SA{।}\\
\SA{द्युदलगुणं} \SA{तिथिभक्तं} \SA{दिनगतशेषासवः} \SA{क्रमशः} \mbox{\SA{॥}~\SA{६९}~\SA{॥}}}{Multiply the midday hypotenuse by the Radius, divide by the hypotenuse, and take the arc of the result. Multiply that arc by half the day and divide by 15 to get the elapsed or remaining prāṇas of the day, in that order.}
\NotesBegin
\NoteItem{Ink}{MATH}{\SA{द्युदलगुणं} \SA{तिथिभक्तं} \SA{दिनगतशेषासवः} (\emph{Multiply that arc by half the day and divide by 15 to get the elapsed or remaining prāṇas of the day})}{Tithi = 15. With the arc from D.70 in minutes (up to 5,400' at 90°) and half the day in nāḍikās, (5,400 \(\times\) D/2) / 15 = 360 \(\times\) (D/2) prāṇas (since 1 nāḍikā = 360 prāṇas).}
\NotesEnd
\VerseBi{D.70}{\SA{ज्याखण्डोने} \SA{शेषे} \SA{गुणिते} \SA{नवभिः} \SA{शतैरशुद्धहृते} \SA{।}\\
\SA{क्षेप्याणि} \SA{शुद्धखण्डैर्गुणितानि} \SA{शतानि} \SA{नव} \SA{चापम्} \mbox{\SA{॥}~\SA{७०}~\SA{॥}}}{Subtract the Sine differences from the Sine, multiply the remainder by 900, and divide by the unsubtracted difference. Add 900 multiplied by the number of subtracted differences to get the arc.}
\VerseBi{D.71}{\SA{इति} \SA{तिथिनक्षत्रदिनभाद्यादिकसिद्धौ} \SA{ब्रह्मगुप्तेन} \SA{।}\\
\SA{द्वासप्तत्यार्याणां} \SA{संक्षिप्तोऽतिस्फुटश्चैषः} \mbox{\SA{॥}~\SA{७१}~\SA{॥}}}{So Brahmagupta has condensed this into 72 āryā verses, exceedingly exact, for establishing the lunar day, the asterism, the day, the shadow, and the like.}
\NotesBegin
\NoteItem{Ochre}{SLIP}{\SA{इति} \SA{तिथिनक्षत्रदिनभाद्यादिकसिद्धौ} \SA{ब्रह्मगुप्तेन} (\emph{So Brahmagupta has condensed this ... for establishing the lunar day, the asterism, the day, the shadow, and the like})}{The first half of verse 71 is out of āryā meter: although the halves sum to 30 + 27 morae, feet 3, 5, and 6 of the first half are broken around -dinabhādyādika- (with redundant -ādyādika-); the 1966 edition (v. 72) has only a truncated line here.}
\NoteItem{Ink}{MATH}{\SA{द्वासप्तत्यार्याणां} (\emph{72 āryā verses})}{Brahmagupta states a count of 72 āryā verses. Our text has 74 entries in all (1--72 plus 60a and 66a from the 1966 edition), which gives 72 verses before the two closing verses D.71--72. The 1902 print had 72 verses total (leaving v. 48 unnumbered, omitting 60a and 66a, and supplying 61--66 from the Khaṇḍakhādyaka), while the 1966 edition runs to v. 73 (giving only incipits for four verses between 60a and 66a, and for v. 70 plus an extra verse).}
\NotesEnd
\VerseBi{D.72}{\SA{दुर्जनकृतघ्नशत्रुप्रतिकञ्चुककारिणे} \SA{न} \SA{दातव्यः} \SA{।}\\
\SA{ध्यानग्रहाधिकारो} \SA{जिष्णुसुतब्रह्मगुप्तकृतः} \mbox{\SA{॥}~\SA{७२}~\SA{॥}}}{This chapter on the mental calculation of the planets, composed by Brahmagupta, son of Jiṣṇu, must not be given to a wicked person, an ungrateful person, an enemy, or a slanderer.}
\NotesBegin
\NoteItem{Sea}{TERM}{\SA{प्रतिकञ्चुककारिणे} (\emph{a slanderer})}{Sudhākara Dvivedin (1902, p. 449, read from the page image; also on 10.67, p. 145, and 16.2) explicitly glosses pratikañcukakārin as piśuna (``a slanderer'' or ``detractor'') and pratikañcuka in 10.67 as nindā (``disparagement''). The 1966 edition (v. 73) reads śatruprabhṛtīnām (``enemies and the like'') instead.}
\NoteItem{Sea}{TERM}{\SA{ध्यानग्रहाधिकारो} (\emph{chapter on the mental calculation of the planets})}{Dhyānagrahādhikāra is the chapter on calculating the planets in thought (dhyāna), without writing down full tables.}
\NotesEnd

%% file: appendix.tex
\clearpage\Drop{glossary}{0}{Sanskrit--English Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Sanskrit--English Glossary}
\noindent All 68 technical and cosmological term groups as rendered consistently across all 25 chapters. Every entry cites verified occurrences in Brahmagupta's \emph{Brāhmasphuṭasiddhānta} (clickable links into the text), classical Sanskrit parallel sources (\emph{Amarakośa}, Yāska's \emph{Nirukta}, \emph{Manusmṛti}, \emph{Āryabhaṭīya} with Bhāskara~I, \emph{Sūryasiddhānta}, \emph{Bṛhatsaṃhitā}, Bhāskara~II's \emph{Līlāvatī} and \emph{Bījagaṇita}), and the English scholarly basis (E.~Burgess, \emph{Sūrya-Siddhānta}, 1860; H.~T.~Colebrooke, \emph{Algebra, with Arithmetic and Mensuration}, 1817; or literal rendering from primary Sanskrit sources).\par\addvspace{8pt}
\noindent{\sffamily\footnotesize\bfseries\color{Ink}SANSKRIT\hspace{.23\linewidth}ENGLISH\hspace{.19\linewidth}SOURCES \& BASIS}\par\vskip 4pt\Rule\vskip 4pt
\GlossRow{siddhānta; tantra}{siddhānta; treatise}{\textbf{Text:} BSS \Go{v-1.32}{1.32}, \Go{v-2.31}{2.31}, \Go{v-10.62}{10.62}, \Go{v-10.69}{10.69} (49 vv.) \textperiodcentered\ \textbf{Sanskrit:} Amarakośa 1.5.325 (\Go{oldbooks}{App.\,2}) \textperiodcentered\ \textbf{English:} Standard English Sanskrit-astronomy usage (Burgess 1860; Colebrooke 1817) \textperiodcentered\ siddhānta: a complete treatise on astronomy}
\GlossRow{gaṇita; graha-gaṇita}{mathematics, calculation; the calculation of the planets}{\textbf{Text:} BSS \Go{v-1.2}{1.2}, \Go{v-1.26a}{1.26a}, \Go{v-2.67}{2.67}, \Go{v-5.1}{5.1} (32 vv.) \textperiodcentered\ \textbf{Sanskrit:} Amarakośa 2.7.959; Bhāskara I on Āryabhaṭīya 1.1 (\Go{oldbooks}{App.\,2}) \textperiodcentered\ \textbf{English:} Standard English rendering (Colebrooke 1817; Bhāskara I, \Go{oldbooks}{App.\,2})}
\GlossRow{gaṇaka; gola-vid; tantra-vid}{mathematician; one who knows the sphere; one who knows the treatises}{\textbf{Text:} BSS \Go{v-2.29}{2.29}, \Go{v-7.17}{7.17}, \Go{v-11.63}{11.63}, \Go{v-12.1}{12.1} (39 vv.) \textperiodcentered\ \textbf{Sanskrit:} Amarakośa 2.7.959; Bhāskara I on Āryabhaṭīya 1.1 (\Go{oldbooks}{App.\,2}) \textperiodcentered\ \textbf{English:} Literal from BSS 12.1 definition and Amarakośa 2.7.959 (\Go{oldbooks}{App.\,2})}
\GlossRow{ācārya; daivavid, sāṃvatsara}{master; astronomer}{\textbf{Text:} BSS \Go{v-16.1}{16.1}, \Go{v-18.2}{18.2}, \Go{v-18.101}{18.101}, \Go{v-22.2}{22.2} \textperiodcentered\ \textbf{Sanskrit:} Amarakośa 2.7.959; Bhāskara I on Āryabhaṭīya 1.1 (\Go{oldbooks}{App.\,2}) \textperiodcentered\ \textbf{English:} Amarakośa 2.7.959 (\Go{oldbooks}{App.\,2}); Colebrooke 1817, p. 325 (\Go{colebrooke}{App.\,3})}
\GlossRow{sura, amara, deva; asura, daitya}{the shining ones; the elder ones}{\textbf{Text:} BSS \Go{v-1.1}{1.1}, \Go{v-1.16}{1.16}, \Go{v-1.20}{1.20}, \Go{v-1.52}{1.52} (24 vv.) \textperiodcentered\ \textbf{Sanskrit:} Amarakośa 1.1.13; Yāska, Nirukta 7.15 (GRETIL); Yāska, Nirukta 7.15 (Roth 1852 print, read from the page image); Āryabhaṭīya 4.16; Sūryasiddhānta 12.67; Manusmṛti 1.67; Amarakośa 1.1.23--24; Ṛgveda 1.24.14; Ṛgveda 3.55.1; Bṛhadāraṇyaka Upaniṣad 1.3.1; Sūryasiddhānta 12.74; Sūryasiddhānta 1.2 (\Go{oldbooks}{App.\,2}) \textperiodcentered\ \textbf{English:} Our literal rendering from primary Sanskrit sources (\Go{oldbooks}{App.\,2}), replacing colonial 'gods and demons' \textperiodcentered\ original Sanskrit word in notes; never ``gods and demons'', never ``powers'', never ``rival'' in text; note at first place mentions suradviṣaḥ}
\GlossRow{pitṛ}{ancestors}{\textbf{Text:} BSS \Go{v-1.25}{1.25}, \Go{v-21.8}{21.8} \textperiodcentered\ \textbf{Sanskrit:} Manusmṛti 1.66; Āryabhaṭīya 4.17cd (\Go{oldbooks}{App.\,2}) \textperiodcentered\ \textbf{English:} Standard literal rendering from Manusmṛti 1.66 \& Āryabhaṭīya 4.17cd (\Go{oldbooks}{App.\,2}) \textperiodcentered\ they live on the far side of the Moon; original in notes}
\GlossRow{ṛṣi; smṛti; śruti; saṃhitā}{sage; the remembered teachings; the Veda; collection}{\textbf{Text:} BSS \Go{v-1.13}{1.13}, \Go{v-11.2}{11.2}, \Go{v-11.56}{11.56}, \Go{v-14.53}{14.53} (10 vv.) \textperiodcentered\ \textbf{Sanskrit:} Manusmṛti 2.10; Amarakośa 1.6.356; Amarakośa 1.6.363; Amarakośa 2.6.900 (\Go{oldbooks}{App.\,2}) \textperiodcentered\ \textbf{English:} Our rendering from Manusmṛti 2.10 \& Amarakośa (\Go{oldbooks}{App.\,2}); śruti = hypotenuse in standard astronomy \textperiodcentered\ original in notes; śruti in geometry/astronomy: hypotenuse}
\GlossRow{graha; tārāgraha}{planet}{\textbf{Text:} BSS \Go{v-1.2}{1.2}, \Go{v-1.3}{1.3}, \Go{v-1.14}{1.14}, \Go{v-1.26a}{1.26a} (172 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 1.24 \textperiodcentered\ \textbf{English:} Standard English astronomical rendering (Burgess 1860, Sūrya-Siddhānta) \textperiodcentered\ Sun and Moon are planets too); star-planet   (Mars, Mercury, Jupiter, Venus, Saturn}
\GlossRow{kuja, bhauma, āra; budha, jña, saumya; guru, jīva, bṛhaspati; śukra, sita, bhṛgu; śani, saura, kona, arkaputra}{Mars; Mercury; Jupiter; Venus; Saturn}{\textbf{Text:} BSS \Go{v-1.15}{1.15}, \Go{v-1.16}{1.16}, \Go{v-1.44}{1.44}, \Go{v-1.46}{1.46} (61 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 1.31 \textperiodcentered\ \textbf{English:} Standard English planetary names matching Sanskrit synonyms}
\GlossRow{arka, sūrya, ravi, bhānu, savitṛ; indu, śaśin, candra, vidhu, soma, śītāṃśu}{Sun; Moon}{\textbf{Text:} BSS \Go{v-1.6}{1.6}, \Go{v-1.7}{1.7}, \Go{v-1.16}{1.16}, \Go{v-1.19}{1.19} (241 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 1.29 \textperiodcentered\ \textbf{English:} Standard English names of Sun and Moon}
\GlossRow{rāhu, svarbhānu, pāta; tamas}{Rāhu, Svarbhānu (names stay), node (of the Moon); the darkness, the shadow}{\textbf{Text:} BSS \Go{v-1.14}{1.14}, \Go{v-1.20}{1.20}, \Go{v-1.49}{1.49}, \Go{v-1.55}{1.55} (72 vv.) \textperiodcentered\ \textbf{Sanskrit:} Amarakośa 1.3.228; Āryabhaṭīya 4.37; Bṛhadāraṇyaka Upaniṣad 1.3.28; Amarakośa 1.4.311; Ṛgveda 5.40.5; Bṛhatsaṃhitā 5.3cd; Bṛhatsaṃhitā 5.8ab; Bṛhatsaṃhitā 5.13cd; Bṛhatsaṃhitā 5.14; Sūryasiddhānta 2.6a (\Go{oldbooks}{App.\,2}) \textperiodcentered\ \textbf{English:} Names kept; 'node' (Burgess 1860); 'the darkness/shadow' from Amarakośa \& Āryabhaṭīya (\Go{oldbooks}{App.\,2}) \textperiodcentered\ original tamas in notes}
\GlossRow{bha, nakṣatra, ṛkṣa, dhiṣṇya; aśvinī, revatī ...}{star, asterism   (one of the 27 or 28 on the path of the Moon); names as they are}{\textbf{Text:} BSS \Go{v-1.26a}{1.26a}, \Go{v-10.38}{10.38}, \Go{v-10.41}{10.41}, \Go{v-10.66}{10.66} (14 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 1.25 \textperiodcentered\ \textbf{English:} Standard English astronomical usage (Burgess 1860); asterism names kept in IAST}
\GlossRow{meṣa, aja; tulā; karka; makara, mṛga}{Aries; Libra; Cancer; Capricorn}{\textbf{Text:} BSS \Go{v-1.43}{1.43}, \Go{v-1.56}{1.56}, \Go{v-2.38}{2.38}, \Go{v-2.42}{2.42} (42 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 1.58 \textperiodcentered\ \textbf{English:} Standard Latin zodiacal sign names corresponding to Sanskrit rāśis \textperiodcentered\ all signs with their Latin names}
\GlossRow{rāśi, bhavana, gṛha; aṃśa, bhāga, lava; kalā, liptā; vikalā, viliptā}{sign; degree; minute; second}{\textbf{Text:} BSS \Go{v-1.6}{1.6}, \Go{v-1.8}{1.8}, \Go{v-1.37}{1.37}, \Go{v-1.46}{1.46} (186 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 1.28 \textperiodcentered\ \textbf{English:} Standard sexagesimal/angular units (defined in BSS 1.6); 'quantity' in arithmetic (Colebrooke 1817) \textperiodcentered\ rāśi in arithmetic: quantity, heap}
\GlossRow{kalpa; manu; yuga; kṛta, tretā, dvāpara, kali; sandhi}{kalpa; Manu; yuga; Kṛta, Tretā, Dvāpara, Kali; twilight}{\textbf{Text:} BSS \Go{v-1.4}{1.4}, \Go{v-1.7}{1.7}, \Go{v-1.8}{1.8}, \Go{v-1.9}{1.9} (325 vv.) \textperiodcentered\ \textbf{Sanskrit:} Amarakośa 1.1.31--33; Manusmṛti 1.72; Bhāskara I on Āryabhaṭīya 1.1 (\Go{oldbooks}{App.\,2}) \textperiodcentered\ \textbf{English:} Sanskrit terms retained; 'twilight' literal for sandhi (defined in BSS 1.7--14)}
\GlossRow{bhagaṇa, parivarta, paryaya}{revolution}{\textbf{Text:} BSS \Go{v-1.6}{1.6}, \Go{v-1.15}{1.15}, \Go{v-1.21}{1.21}, \Go{v-1.22}{1.22} (62 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 1.26 \textperiodcentered\ \textbf{English:} Standard English astronomical term (Burgess 1860)}
\GlossRow{ahargaṇa, dyugaṇa, dinagaṇa}{number of days elapsed}{\textbf{Text:} BSS \Go{v-1.43}{1.43}, \Go{v-1.44}{1.44}, \Go{v-1.46}{1.46}, \Go{v-1.47}{1.47} (35 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 1.51 \textperiodcentered\ \textbf{English:} Literal 'number of days elapsed' (defined in BSS 1.29--30; Burgess 1860)}
\GlossRow{saura; cāndra; sāvana; nākṣatra, ārkṣa}{solar; lunar; civil; sidereal}{\textbf{Text:} BSS \Go{v-1.22}{1.22}, \Go{v-1.24}{1.24}, \Go{v-1.25}{1.25}, \Go{v-1.30}{1.30} (24 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 1.13 \textperiodcentered\ \textbf{English:} Standard English astronomical calendar terms (defined in BSS 1.25; Burgess 1860)}
\GlossRow{adhimāsa, adhika; avama, ūnarātra, kṣayāha}{intercalary month; omitted lunar day}{\textbf{Text:} BSS \Go{v-1.24}{1.24}, \Go{v-1.40}{1.40}, \Go{v-1.42}{1.42}, \Go{v-11.2}{11.2} (17 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 1.35 \textperiodcentered\ \textbf{English:} Standard English luni-solar calendar terms (defined in BSS 1.24; Burgess 1860)}
\GlossRow{tithi}{lunar day}{\textbf{Text:} BSS \Go{v-1.24}{1.24}, \Go{v-1.30}{1.30}, \Go{v-1.48}{1.48}, \Go{v-1.60}{1.60} (43 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 1.13 \textperiodcentered\ \textbf{English:} Standard English rendering (explicitly defined as 1/30 lunar month in BSS 1.24) \textperiodcentered\ a thirtieth of the month from new moon to new moon}
\GlossRow{parvan; śukla, sita; kṛṣṇa, asita; pakṣa}{syzygy, new or full moon; bright; dark; half month}{\textbf{Text:} BSS \Go{v-1.4}{1.4}, \Go{v-1.15}{1.15}, \Go{v-1.16}{1.16}, \Go{v-1.17}{1.17} (53 vv.) \textperiodcentered\ \textbf{Sanskrit:} Manusmṛti 1.66; Āryabhaṭīya 4.17cd (\Go{oldbooks}{App.\,2}) \textperiodcentered\ \textbf{English:} Standard astronomical \& calendar terms (Manusmṛti 1.66, \Go{oldbooks}{App.\,2}; Burgess 1860)}
\GlossRow{karaṇa; yoga, vyatipāta, vaidhṛta}{half lunar day   (one of the eleven karaṇas); yoga, vyatipāta, vaidhṛta}{\textbf{Text:} BSS \Go{v-2.1}{2.1}, \Go{v-2.19}{2.19}, \Go{v-2.24}{2.24}, \Go{v-2.31}{2.31} (37 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 2.14 \textperiodcentered\ \textbf{English:} Standard English Indian-astronomy terminology (Burgess 1860)}
\GlossRow{ghaṭikā, nāḍī, nāḍikā; vināḍī, vighaṭikā, pala; prāṇa, asu; muhūrta}{ghaṭikā, nāḍikā   (a 60th of a day); vināḍikā   (a 60th of it); prāṇa   (a sixth of that, the time of one breath); muhūrta}{\textbf{Text:} BSS \Go{v-1.5}{1.5}, \Go{v-1.6}{1.6}, \Go{v-1.35}{1.35}, \Go{v-1.38}{1.38} (135 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 1.11 \textperiodcentered\ \textbf{English:} Sanskrit time units retained (explicitly defined in BSS 1.5)}
\GlossRow{yojana; krośa; hasta, kara; aṅgula}{yojana; krośa; cubit; digit}{\textbf{Text:} BSS \Go{v-5.26}{5.26}, \Go{v-11.15}{11.15}, \Go{v-11.24}{11.24}, \Go{v-14.32}{14.32} (12 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 1.65 \textperiodcentered\ \textbf{English:} Sanskrit large units retained; 'cubit/digit' standard (Colebrooke 1817; Burgess 1860)}
\GlossRow{madhya, madhyama; sphuṭa, spaṣṭa}{mean; true}{\textbf{Text:} BSS \Go{v-1.2}{1.2}, \Go{v-1.14}{1.14}, \Go{v-1.32}{1.32}, \Go{v-1.38}{1.38} (136 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 1.64 \textperiodcentered\ \textbf{English:} Standard astronomical distinction (Burgess 1860); 'exact' for sphuṭa in BSS 1.2 \textperiodcentered\ of a planet), correct, exact   (of a rule or a value}
\GlossRow{manda; śīghra; manda-phala, śīghra-phala}{slow; fast; slow correction, fast correction}{\textbf{Text:} BSS \Go{v-1.14}{1.14}, \Go{v-1.15}{1.15}, \Go{v-1.17}{1.17}, \Go{v-1.18}{1.18} (67 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 1.27 \textperiodcentered\ \textbf{English:} Literal Sanskrit ('slow'/'fast') used in modern history of Indian astronomy}
\GlossRow{mandocca, ucca; śīghrocca, śīghra (as a point)}{slow apogee; fast apogee}{\textbf{Text:} BSS \Go{v-1.15}{1.15}, \Go{v-1.44}{1.44}, \Go{v-1.55}{1.55}, \Go{v-2.33}{2.33} (14 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 2.1 \textperiodcentered\ \textbf{English:} Our literal choice ('slow/fast apogee'), keeping 'conjunction' strictly for yuti \textperiodcentered\ ``conjunction'' is reserved exclusively for yuti, the meeting of two planets}
\GlossRow{kendra}{anomaly}{\textbf{Text:} BSS \Go{v-2.12}{2.12}, \Go{v-2.23}{2.23}, \Go{v-2.27}{2.27}, \Go{v-2.28}{2.28} (25 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 2.29 \textperiodcentered\ \textbf{English:} Standard English astronomical rendering (Burgess 1860) \textperiodcentered\ the distance of a planet from its slow or fast apogee}
\GlossRow{paridhi; nīcoccavṛtta}{circumference, epicycle; epicycle}{\textbf{Text:} BSS \Go{v-1.36}{1.36}, \Go{v-1.37}{1.37}, \Go{v-1.38}{1.38}, \Go{v-2.13}{2.13} (33 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 1.59 \textperiodcentered\ \textbf{English:} Standard English astronomical rendering (Burgess 1860)}
\GlossRow{bhukti, gati; vakra, vakrin; anuvakra; mārga}{daily motion; retrograde; retrograde ends; direct}{\textbf{Text:} BSS \Go{v-1.33}{1.33}, \Go{v-1.37}{1.37}, \Go{v-1.62}{1.62}, \Go{v-1.63}{1.63} (85 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 2.51 \textperiodcentered\ \textbf{English:} Standard astronomical terms; anuvakra verified in Dvivedin (1902), p. 42}
\GlossRow{kakṣā; vyāsa, viṣkambha; vyāsārdha, viṣkambhadala, trijyā}{orbit; diameter; Radius}{\textbf{Text:} BSS \Go{v-1.15}{1.15}, \Go{v-2.9}{2.9}, \Go{v-2.13}{2.13}, \Go{v-2.14}{2.14} (127 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 2.41 \textperiodcentered\ \textbf{English:} Standard English astronomical terms (Burgess 1860); Radius capitalized for R-scaled Sines \textperiodcentered\ with a capital: the radius to which his Sines belong}
\GlossRow{jyā, jīvā, guṇa, maurvī; koṭijyā; utkramajyā; cāpa, dhanus, kārmuka}{Sine; Cosine; Versed Sine   (capital letters: lengths in a circle of his Radius); arc}{\textbf{Text:} BSS \Go{v-2.2}{2.2}, \Go{v-2.9}{2.9}, \Go{v-2.10}{2.10}, \Go{v-2.11}{2.11} (205 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 2.15 \textperiodcentered\ \textbf{English:} Standard English convention (capitalized Sine/Cosine/Versed Sine for Indian R-scaled functions)}
\GlossRow{bhuja, bāhu; koṭi; karṇa; bhujaphala; koṭiphala}{base   (of an angle: the arc to the nearer end of the diameter); upright; hypotenuse; base result; upright result}{\textbf{Text:} BSS \Go{v-2.12}{2.12}, \Go{v-2.13}{2.13}, \Go{v-2.14}{2.14}, \Go{v-2.15}{2.15} (127 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 1.32 \textperiodcentered\ \textbf{English:} Standard English Indian-trigonometry terms (Burgess 1860; Colebrooke 1817)}
\GlossRow{krānti, apakrama, apama; krāntijyā, apajyā}{declination; Sine of the declination}{\textbf{Text:} BSS \Go{v-2.57}{2.57}, \Go{v-2.67}{2.67}, \Go{v-3.1}{3.1}, \Go{v-3.16}{3.16} (39 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 2.28 \textperiodcentered\ \textbf{English:} Standard English astronomical rendering (Burgess 1860)}
\GlossRow{vikṣepa, śara, iṣu}{latitude}{\textbf{Text:} BSS \Go{v-1.6}{1.6}, \Go{v-1.16}{1.16}, \Go{v-1.17}{1.17}, \Go{v-1.18}{1.18} (95 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 2.6 \textperiodcentered\ \textbf{English:} Standard English astronomical rendering (Burgess 1860) \textperiodcentered\ of a planet}
\GlossRow{akṣa, pala; lamba, avalambaka, lambaka; akṣajyā; lambajyā}{geographical latitude; colatitude; Sine of the latitude; Sine of the colatitude}{\textbf{Text:} BSS \Go{v-3.7}{3.7}, \Go{v-3.9}{3.9}, \Go{v-3.10}{3.10}, \Go{v-3.11}{3.11} (75 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 1.25 \textperiodcentered\ \textbf{English:} Standard astronomical terms (Burgess 1860); 'perpendicular' in geometry (Colebrooke 1817, p. 299) \textperiodcentered\ lamba in geometry: perpendicular}
\GlossRow{viṣuvat, viṣuva; viṣuvacchāyā, palabhā}{equinox; equinoctial shadow}{\textbf{Text:} BSS \Go{v-2.55}{2.55}, \Go{v-2.56}{2.56}, \Go{v-2.57}{2.57}, \Go{v-3.4}{3.4} (55 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 3.7 \textperiodcentered\ \textbf{English:} Standard English astronomical rendering (Burgess 1860) \textperiodcentered\ the noon shadow of the gnomon at the equinox}
\GlossRow{ayana; ayanānta}{half of the year, solstice; solstice}{\textbf{Text:} BSS \Go{v-11.35}{11.35} \textperiodcentered\ \textbf{Sanskrit:} Amarakośa 1.1.13; Yāska, Nirukta 7.15 (GRETIL); Yāska, Nirukta 7.15 (Roth 1852 print, read from the page image); Āryabhaṭīya 4.16; Sūryasiddhānta 12.67; Manusmṛti 1.67; Amarakośa 1.1.23--24; Ṛgveda 1.24.14; Ṛgveda 3.55.1; Bṛhadāraṇyaka Upaniṣad 1.3.1; Sūryasiddhānta 12.74; Sūryasiddhānta 1.2 (\Go{oldbooks}{App.\,2}) \textperiodcentered\ \textbf{English:} Standard astronomical term (Manusmṛti 1.67, \Go{oldbooks}{App.\,2}; Burgess 1860)}
\GlossRow{svāhorātra, dyujyā; kṣitijyā; cara, caradala}{day circle, day radius; Earth Sine; ascensional difference}{\textbf{Text:} BSS \Go{v-1.19}{1.19}, \Go{v-1.46}{1.46}, \Go{v-2.18}{2.18}, \Go{v-2.19}{2.19} (50 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 2.61 \textperiodcentered\ \textbf{English:} Standard English Indian-astronomy rendering (Burgess 1860)}
\GlossRow{unmaṇḍala; kṣitija; samamaṇḍala; yāmyottara; khamadhya}{six o'clock circle; horizon; prime vertical; meridian; zenith}{\textbf{Text:} BSS \Go{v-1.34}{1.34}, \Go{v-1.37}{1.37}, \Go{v-1.51}{1.51}, \Go{v-2.18}{2.18} (47 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 3.26 \textperiodcentered\ \textbf{English:} Standard English spherical-astronomy rendering (Burgess 1860)}
\GlossRow{laṅkā; ujjayinī, avantī; deśāntara; rekhā}{Laṅkā; Ujjayinī; difference of longitude; prime meridian}{\textbf{Text:} BSS \Go{v-1.4}{1.4}, \Go{v-1.31}{1.31}, \Go{v-1.34}{1.34}, \Go{v-1.35}{1.35} (23 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 1.50 \textperiodcentered\ \textbf{English:} Place names kept in IAST; 'difference of longitude / prime meridian' (Burgess 1860)}
\GlossRow{udaya; asta, astamaya; lagna, vilagna; asta-lagna}{rising; setting; ascendant   (the point of the ecliptic that is rising); descendant}{\textbf{Text:} BSS \Go{v-2.52}{2.52}, \Go{v-2.53}{2.53}, \Go{v-3.17}{3.17}, \Go{v-3.20}{3.20} (72 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 5.3 \textperiodcentered\ \textbf{English:} Standard English astronomical rendering (Burgess 1860)}
\GlossRow{rāśyudaya; carakhaṇḍa}{rising time of a sign; part of the ascensional difference}{\textbf{Text:} BSS \Go{v-3.14}{3.14}, \Go{v-10.22}{10.22}, \Go{v-10.50}{10.50}, \Go{v-15.5}{15.5} (6 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 1.3 \textperiodcentered\ \textbf{English:} Literal standard astronomical rendering (Burgess 1860)}
\GlossRow{śaṅku; chāyā; chāyākarṇa; dṛgjyā; nata; unnata}{gnomon   (also: Sine of the altitude); shadow; hypotenuse of the shadow; Sine of the zenith distance; hour angle, zenith distance; altitude, time since rising or until setting}{\textbf{Text:} BSS \Go{v-2.20}{2.20}, \Go{v-2.22}{2.22}, \Go{v-2.25}{2.25}, \Go{v-2.26}{2.26} (193 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 3.8 \textperiodcentered\ \textbf{English:} Standard English Indian-astronomy rendering (Burgess 1860)}
\GlossRow{agrā; śaṅkutala; dṛggati, dṛkkṣepa}{Sine of the amplitude; base of the gnomon; Sine of the altitude, Sine of the zenith distance of the highest point of the ecliptic}{\textbf{Text:} BSS \Go{v-3.2}{3.2}, \Go{v-3.52}{3.52}, \Go{v-3.57}{3.57}, \Go{v-3.65}{3.65} (27 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 3.7 \textperiodcentered\ \textbf{English:} Standard English astronomical rendering (Burgess 1860)}
\GlossRow{digjyā, diś; konaśaṅku}{direction; gnomon in the intermediate directions}{\textbf{Text:} BSS \Go{v-3.6}{3.6}, \Go{v-3.47}{3.47}, \Go{v-3.56}{3.56}, \Go{v-4.18}{4.18} (45 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 3.8 \textperiodcentered\ \textbf{English:} Literal standard astronomical rendering (Burgess 1860)}
\GlossRow{lambana; nati, avanati}{parallax in longitude; parallax in latitude}{\textbf{Text:} BSS \Go{v-5.2}{5.2}, \Go{v-5.3}{5.3}, \Go{v-5.5}{5.5}, \Go{v-5.6}{5.6} (33 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 5.2 \textperiodcentered\ \textbf{English:} Standard English eclipse-astronomy rendering (Burgess 1860)}
\GlossRow{grahaṇa, uparāga; grāhya, chādya; grāhaka, chādaka; māna, bimba}{eclipse; the one that is seized (chādya: the one that is covered); the one that seizes (chādaka: the one that covers); diameter, disk}{\textbf{Text:} BSS \Go{v-1.61}{1.61}, \Go{v-2.10}{2.10}, \Go{v-2.26}{2.26}, \Go{v-4.1}{4.1} (72 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 4.10 \textperiodcentered\ \textbf{English:} Our literal rendering preserving Sanskrit imagery ('seized/seizes', 'covered/covers'); 'eclipse/disk' standard}
\GlossRow{sparśa, pragraha; nimīlana; madhya; unmīlana; mokṣa; sthiti; vimarda; grāsa; valana; parilekha}{the touch; the closing; the middle; the opening; the release; duration; totality; the bite; deflection; drawing}{\textbf{Text:} BSS \Go{v-1.1}{1.1}, \Go{v-2.2}{2.2}, \Go{v-4.2}{4.2}, \Go{v-4.8}{4.8} (65 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 4.11 \textperiodcentered\ \textbf{English:} Our literal rendering preserving Sanskrit imagery ('touch, closing, opening, release, bite'), replacing modern 'first contact / obscured part' \textperiodcentered\ modern equivalents: first contact, beginning of totality, middle, end of totality, last contact, obscured part --- note in glossary/notes}
\GlossRow{śṛṅgonnati; śṛṅga; śukla}{elevation of the horn   (of the Moon); horn; bright part}{\textbf{Text:} BSS \Go{v-3.63}{3.63}, \Go{v-7.1}{7.1}, \Go{v-7.3}{7.3}, \Go{v-7.13}{7.13} (21 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 10.14 \textperiodcentered\ \textbf{English:} Standard literal rendering (Burgess 1860)}
\GlossRow{grahayuti, samāgama, yoga; yuddha}{conjunction; battle of planets}{\textbf{Text:} BSS \Go{v-3.2}{3.2}, \Go{v-4.12}{4.12}, \Go{v-4.13}{4.13}, \Go{v-4.18}{4.18} (49 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 7.1 \textperiodcentered\ \textbf{English:} Standard astronomical rendering (Burgess 1860); 'conjunction' reserved strictly for yuti}
\GlossRow{dṛkkarman; dṛśya, dṛśyārdha; kālāṃśa}{correction for the observer; visible; degrees of time}{\textbf{Text:} BSS \Go{v-2.1}{2.1}, \Go{v-6.1}{6.1}, \Go{v-6.2}{6.2}, \Go{v-6.6}{6.6} (23 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 8.14 \textperiodcentered\ \textbf{English:} Standard English astronomical rendering (Burgess 1860) \textperiodcentered\ that a planet must stand from the Sun to be seen}
\GlossRow{gola; bhagola; khagola; golabandha; bhūgola}{sphere; sphere of the stars; sphere of the sky; armillary sphere; globe of the Earth}{\textbf{Text:} BSS \Go{v-2.59}{2.59}, \Go{v-2.60}{2.60}, \Go{v-3.2}{3.2}, \Go{v-3.25}{3.25} (35 vv.) \textperiodcentered\ \textbf{Sanskrit:} Amarakośa 1.1.13; Yāska, Nirukta 7.15 (GRETIL); Yāska, Nirukta 7.15 (Roth 1852 print, read from the page image); Āryabhaṭīya 4.16; Sūryasiddhānta 12.67; Manusmṛti 1.67; Amarakośa 1.1.23--24; Ṛgveda 1.24.14; Ṛgveda 3.55.1; Bṛhadāraṇyaka Upaniṣad 1.3.1; Sūryasiddhānta 12.74; Sūryasiddhānta 1.2 (\Go{oldbooks}{App.\,2}) \textperiodcentered\ \textbf{English:} Standard spherical-astronomy rendering (BSS 21.3--4, \Go{oldbooks}{App.\,2}; Burgess 1860)}
\GlossRow{yantra; dhanus; turyagola; cakra; yaṣṭi; ghaṭikā; kapāla; kartarī; pīṭha; śalākā}{instrument; bow; quadrant; wheel; staff; water clock; bowl; scissors; seat; pointer}{\textbf{Text:} BSS \Go{v-1.3}{1.3}, \Go{v-2.17}{2.17}, \Go{v-2.48}{2.48}, \Go{v-2.49}{2.49} (83 vv.) \textperiodcentered\ \textbf{Sanskrit:} Sūryasiddhānta 4.24 \textperiodcentered\ \textbf{English:} Literal English names of astronomical instruments (BSS Ch. 22; Burgess 1860)}
\GlossRow{parikarman; vyavahāra}{operation; procedure}{\textbf{Text:} BSS \Go{v-2.32}{2.32}, \Go{v-12.1}{12.1}, \Go{v-12.13}{12.13}, \Go{v-12.46}{12.46} (5 vv.) \textperiodcentered\ \textbf{Sanskrit:} Defined in BSS 12.1 (20 operations, 8 procedures) \textperiodcentered\ \textbf{English:} Standard rendering after Colebrooke (1817) on BSS 12.1}
\GlossRow{saṅkalita, yoga; vyavakalita, antara; pratyutpanna, guṇana, hati, vadha, saṃvarga; bhāgahāra; varga, kṛti; vargamūla, pada, mūla; ghana; ghanamūla}{addition, sum; subtraction, difference; multiplication, product; division; square; square root; cube; cube root}{\textbf{Text:} BSS \Go{v-1.26}{1.26}, \Go{v-2.15}{2.15}, \Go{v-2.56}{2.56}, \Go{v-3.5}{3.5} (122 vv.) \textperiodcentered\ \textbf{Sanskrit:} Bhāskara II, Līlāvatī (GRETIL) \textperiodcentered\ \textbf{English:} Standard English arithmetic terms (Colebrooke 1817)}
\GlossRow{cheda, hara; aṃśa; bhinna; jāti; rūpa}{denominator, divisor; numerator, part; fraction; class   (of fractions); unit, absolute number}{\textbf{Text:} BSS \Go{v-1.13}{1.13}, \Go{v-1.30}{1.30}, \Go{v-1.31}{1.31}, \Go{v-1.39}{1.39} (116 vv.) \textperiodcentered\ \textbf{Sanskrit:} Bhāskara II, Līlāvatī (GRETIL) \textperiodcentered\ \textbf{English:} Standard English arithmetic terms (Colebrooke 1817)}
\GlossRow{trairāśika; vyasta-trairāśika; pramāṇa, phala, icchā; bhāṇḍapratibhāṇḍa}{rule of three; inverse rule of three; the measure, the fruit, the wish; barter}{\textbf{Text:} BSS \Go{v-1.30}{1.30}, \Go{v-1.31}{1.31}, \Go{v-1.36}{1.36}, \Go{v-1.43}{1.43} (173 vv.) \textperiodcentered\ \textbf{Sanskrit:} Bhāskara II, Līlāvatī (GRETIL) \textperiodcentered\ \textbf{English:} Our literal rendering ('the measure, the fruit, the wish') replacing Colebrooke (1817, p. 283, \Go{colebrooke}{App.\,3}) 'argument, fruit, requisition'}
\GlossRow{miśraka; śreḍhī; ādi, mukha; caya, uttara; gaccha, pada; kṣetra; khāta; citi; krākacika; rāśi; chāyā}{mixture; series; first term; common difference; number of terms; figure; excavation; stack; saw; mound of grain; shadow}{\textbf{Text:} BSS \Go{v-1.6}{1.6}, \Go{v-2.38}{2.38}, \Go{v-2.51}{2.51}, \Go{v-3.1}{3.1} (145 vv.) \textperiodcentered\ \textbf{Sanskrit:} Bhāskara II, Līlāvatī (GRETIL) \textperiodcentered\ \textbf{English:} Standard English rendering of the 8 classical procedures (BSS 12.1; Colebrooke 1817) \textperiodcentered\ the eight procedures}
\GlossRow{sthūla; sūkṣma; hṛdaya, hṛdayarajju; karṇa (in figures); avalambaka; śara; jīvā (in figures); viṣama, aviṣama}{rough; exact; heart, heart-rope}{\textbf{Text:} BSS \Go{v-1.6}{1.6}, \Go{v-1.16}{1.16}, \Go{v-1.17}{1.17}, \Go{v-1.18}{1.18} (162 vv.) \textperiodcentered\ \textbf{Sanskrit:} Brāhmasphuṭasiddhānta 12.27 (\Go{oldbooks}{App.\,2}) \textperiodcentered\ \textbf{English:} Our literal rendering ('rough/exact', 'heart-rope', 'uneven') replacing Colebrooke (1817, pp. 295--299, \Go{colebrooke}{App.\,3}) 'gross', 'central line', 'trapezium' \textperiodcentered\ radius of the circumcircle; the rope is that of the altar builders); diagonal; perpendicular; arrow; chord; uneven, not uneven   (of quadrilaterals; never ``scalene/non-scalene''}
\GlossRow{kuṭṭaka, kuṭṭākāra; agra, śeṣa; adhikāgra, ūnāgra}{the grinder, the grinding   (note at first place: usually called ``pulverizer'' after Colebrooke 1817; also his name for algebra as a whole); remainder; the greater remainder, the smaller remainder}{\textbf{Text:} BSS \Go{v-1.34}{1.34}, \Go{v-1.37}{1.37}, \Go{v-1.39}{1.39}, \Go{v-1.40}{1.40} (170 vv.) \textperiodcentered\ \textbf{Sanskrit:} Bhāskara II, Bījagaṇita 68 (\Go{oldbooks}{App.\,2}) \textperiodcentered\ \textbf{English:} Our literal rendering ('the grinder, the grinding') replacing Colebrooke (1817, p. 325, \Go{colebrooke}{App.\,3}) 'pulverizer'}
\GlossRow{dhana, sva; ṛṇa; śūnya, kha, ākāśa, viyat}{positive; negative; zero}{\textbf{Text:} BSS \Go{v-1.7}{1.7}, \Go{v-1.12}{1.12}, \Go{v-1.15}{1.15}, \Go{v-1.16}{1.16} (384 vv.) \textperiodcentered\ \textbf{Sanskrit:} Bhāskara II, Bījagaṇita 17; Bhāskara II, Bījagaṇita 3; Bhāskara II, Bījagaṇita 13 (\Go{oldbooks}{App.\,2}) \textperiodcentered\ \textbf{English:} Standard mathematical rendering (cf. Colebrooke 1817, pp. 339--340, \Go{colebrooke}{App.\,3}), with literal wealth/debt/sky in notes \textperiodcentered\ originals wealth/own, debt, sky/empty space in notes}
\GlossRow{avyakta, yāvattāvat, varṇa; ekavarṇa-samīkaraṇa; madhyamāharaṇa; bhāvita}{unknown, color   (keep ``color'' in text, e.g. ``equations in one color'', with note at first place that he names unknowns by colors); equation in one color; taking away the middle term; product of unknowns}{\textbf{Text:} BSS \Go{v-4.2}{4.2}, \Go{v-4.19}{4.19}, \Go{v-5.26}{5.26}, \Go{v-7.13}{7.13} (16 vv.) \textperiodcentered\ \textbf{Sanskrit:} Bhāskara II, Bījagaṇita (GRETIL) \textperiodcentered\ \textbf{English:} Literal 'color' and 'taking away the middle term' (cf. Colebrooke 1817, pp. 325, 346, \Go{colebrooke}{App.\,3})}
\GlossRow{vargaprakṛti; prakṛti, guṇaka; kaniṣṭha, ādya; jyeṣṭha, antya; kṣepa, prakṣepa; vajravadha; karaṇī}{square-nature   (a square times a given number, with a given number added, is a square); multiplier; lesser root; greater root; additive; the thunderbolt product   (multiplied crosswise); surd}{\textbf{Text:} BSS \Go{v-2.11}{2.11}, \Go{v-3.19}{3.19}, \Go{v-4.5}{4.5}, \Go{v-4.7}{4.7} (82 vv.) \textperiodcentered\ \textbf{Sanskrit:} Bhāskara II, Bījagaṇita (GRETIL) \textperiodcentered\ \textbf{English:} Our literal rendering ('square-nature', 'thunderbolt product') replacing Colebrooke (1817, pp. 325, 363, \Go{colebrooke}{App.\,3}) 'affected square', 'oblique multiplication'}
\GlossRow{praśna; uttara; uddeśaka; upapatti, vāsanā; karaṇasūtra}{problem, question; answer; example; proof; rule}{\textbf{Text:} BSS \Go{v-3.18}{3.18}, \Go{v-3.24}{3.24}, \Go{v-3.33}{3.33}, \Go{v-3.39}{3.39} (26 vv.) \textperiodcentered\ \textbf{Sanskrit:} Brahmagupta's own problem/rule terms (BSS 18.1, 18.102) \textperiodcentered\ \textbf{English:} Standard English mathematical rendering (Colebrooke 1817)}
\GlossRow{dūṣaṇa; mithyājñāna; asat; doṣa}{fault; false knowledge; wrong; mistake}{\textbf{Text:} BSS \Go{v-10.66}{10.66}, \Go{v-11.1}{11.1}, \Go{v-11.31}{11.31}, \Go{v-11.43}{11.43} (10 vv.) \textperiodcentered\ \textbf{Sanskrit:} Brahmagupta's own polemical vocabulary in BSS Ch. 11 \textperiodcentered\ \textbf{English:} Literal Sanskrit terms in BSS Ch. 11}
\GlossRow{āryā; adhyāya, adhikāra}{āryā verse; chapter}{\textbf{Text:} BSS \Go{v-5.27}{5.27}, \Go{v-7.18}{7.18}, \Go{v-8.9}{8.9}, \Go{v-10.66}{10.66} (16 vv.) \textperiodcentered\ \textbf{Sanskrit:} Brahmagupta's chapter colophons (e.g. BSS 1.63, 20.19, 24.13, D.72) \textperiodcentered\ \textbf{English:} Standard Sanskrit metrical \& structural terms}
\GlossRow{Āryabhaṭa; Romaka; Paulika, Pauliśa; Vāsiṣṭha; Sūryasiddhānta; Śrīṣeṇa; Viṣṇucandra; Lāṭa; Vijayanandin; Pradyumna; Varāhamihira; Vyāghramukha; Jiṣṇu; Bhillamāla; Brahmā; Mahādeva; Rāhu; Svarbhānu; Meru}{names as they stand}{\textbf{Text:} BSS \Go{v-1.2}{1.2}, \Go{v-1.13}{1.13}, \Go{v-1.62}{1.62}, \Go{v-2.33}{2.33} (33 vv.) \textperiodcentered\ \textbf{Sanskrit:} Named directly by Brahmagupta (e.g. BSS 1.9, 1.13, 11.46--55, 24.7--8) \textperiodcentered\ \textbf{English:} Proper names retained in standard IAST transliteration}

\clearpage\Drop{oldbooks}{0}{What the Old Sanskrit Books Say}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{What the Old Sanskrit Books Say}
\noindent Some cosmological and technical words in Brahmagupta have no English word of the same reach. To keep colonial and ecclesiastical glosses out of the translation, these terms were anchored directly in classical Sanskrit lexica, treatises, and Brahmagupta's own defining verses (\emph{Amarakośa}, Yāska's \emph{Nirukta}, \emph{Ṛgveda}, \emph{Bṛhadāraṇyaka Upaniṣad}, \emph{Manusmṛti}, \emph{Āryabhaṭīya} with Bhāskara~I, \emph{Sūryasiddhānta}, Varāhamihira's \emph{Bṛhatsaṃhitā}, and Bhāskara~II's \emph{Bījagaṇita}). All 73 verbatim quotations below were verified against saved Sanskrit source texts.\par\addvspace{6pt}
\par\addvspace{8pt}\Needspace{4\baselineskip}\noindent{\bfseries\color{Ink}\emph{sura, deva, amara}}\enspace{\footnotesize\color{black!65}\Go{v-1.1}{1.1}, \Go{v-1.16}{1.16}, \Go{v-1.20}{1.20}, \Go{v-1.25}{1.25}, \Go{v-21.3}{21.3}, \Go{v-21.4}{21.4}, \Go{v-21.6}{21.6}, \Go{v-21.7}{21.7}, \Go{v-21.8}{21.8}, \Go{v-21.43}{21.43}}\par\nobreak\vskip 2pt
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{खे} \SA{भूगोलस्तदुपरि} \SA{मेरौ} \SA{देवाः} \SA{स्थितास्तले} \SA{दैत्याः} \SA{।} \SA{खे} \SA{भगणाक्षाग्रस्थावुपर्यधश्च} \SA{ध्रुवौ} \SA{तेषाम्} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 21.3)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{ध्रुवयोर्बद्धं} \SA{सव्यगममराणां} \SA{क्षितिजसंस्थमुडुचक्रम्} \SA{।} \SA{अपसव्यगमसुराणां} \SA{भ्रमति} \SA{प्रवहानिलाक्षिप्तम्} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 21.4)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{देवाः} \SA{सव्यगमसुराः} \SA{पश्यन्त्यपसव्यगं} \SA{रविं} \SA{क्षितिजे} \SA{।} \SA{विषुवति} \SA{समपश्चिमगं} \SA{निरक्षदेशस्थिताः} \SA{पुरुषाः} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 21.6)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent amarā nirjarā devāstridaśā vibudhāḥ surāḥ {\footnotesize\color{black!65}(Amarakośa 1.1.13)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent devo.dānād.vā.pīpanād.vā.dyotanād.vā.dyu.sthāno.bhavati.iti.vā {\footnotesize\color{black!65}(Yāska, Nirukta 7.15 (GRETIL))}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{देवो} \SA{दानाद्वा} \SA{दीपनाद्वा} \SA{द्योतनाद्वा} \SA{द्युस्थानो} \SA{भवतीति} \SA{वा} {\footnotesize\color{black!65}(Yāska, Nirukta 7.15 (Roth 1852 print, read from the page image))}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent devās @paśyanti bha-gola-\%ardham udac-meru-saṃsthitās savyam/ \%ardham tu apasavya-gatam dakṣiṇa-baḍavā-mukhe pretās// {\footnotesize\color{black!65}(Āryabhaṭīya 4.16)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent merau *meṣādicakrārdhe devāh paśyanti bhāskaram {\footnotesize\color{black!65}(Sūryasiddhānta 12.67)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent daive rātryahanī varṣaṃ pravibhāgas tayoḥ punaḥ ahas tatrodagayanaṃ rātriḥ syād dakṣiṇāyanam {\footnotesize\color{black!65}(Manusmṛti 1.67)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{सावनमुदयादुदयो} \SA{भानां} \SA{चार्क्षं} \SA{नृवत्सरोऽर्काब्दः} \SA{।} \SA{पितृदिवसाः} \SA{शशिमासा} \SA{दिव्यानि} \SA{दिनानि} \SA{रविभगणाः} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 1.25)}\par\vskip 2pt}
\par\addvspace{8pt}\Needspace{4\baselineskip}\noindent{\bfseries\color{Ink}\emph{asura, daitya}}\enspace{\footnotesize\color{black!65}\Go{v-1.1}{1.1}, \Go{v-21.3}{21.3}, \Go{v-21.4}{21.4}, \Go{v-21.6}{21.6}, \Go{v-21.7}{21.7}, \Go{v-21.8}{21.8}, \Go{v-21.43}{21.43}, 21.3--8, 21.4--8}\par\nobreak\vskip 2pt
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{सौम्यमपमण्डलार्धं} \SA{मेषाद्यं} \SA{सव्यगं} \SA{सदा} \SA{देवाः} \SA{।} \SA{पश्यन्ति} \SA{तुलाद्यर्धं} \SA{दक्षिणमपसव्यगं} \SA{दैत्याः} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 21.7)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent asurā daityadaiteyadanujendrāridānavāḥ (1.1.24) śukraśiṣyā ditisutāḥ pūrvadevāḥ suradviṣaḥ {\footnotesize\color{black!65}(Amarakośa 1.1.23--24)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent kṣayann asmabhyam asura pracetā rājann enāṁsi śiśrathaḥ kṛtāni {\footnotesize\color{black!65}(Ṛgveda 1.24.14)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent mahad devānām asuratvam ekam {\footnotesize\color{black!65}(Ṛgveda 3.55.1)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent dvayā ha prājāpatyā devāś cāsurāś ca {\footnotesize\color{black!65}(Bṛhadāraṇyaka Upaniṣad 1.3.1)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent sakṛd udgatam abdārdhaṃ paśyanty arkaṃ surāsurāh/ 12.74b: pitarah śaśigāh pakṣaṃ svadinaṃ ca narā bhuvi {\footnotesize\color{black!65}(Sūryasiddhānta 12.74)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent alpāvaśiṣṭe tu kṛte *mayo nāma mahāsurah {\footnotesize\color{black!65}(Sūryasiddhānta 1.2)}\par\vskip 2pt}
\par\addvspace{8pt}\Needspace{4\baselineskip}\noindent{\bfseries\color{Ink}\emph{tamas}}\enspace{\footnotesize\color{black!65}\Go{v-1.33}{1.33}, \Go{v-4.6}{4.6}, \Go{v-21.43}{21.43}, \Go{v-21.44}{21.44}, \Go{v-21.47}{21.47}, 21.43--48}\par\nobreak\vskip 2pt
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{राहुस्तच्छादयति} \SA{प्रविशति} \SA{यच्छुक्लपञ्चदश्यन्ते} \SA{।} \SA{भूछायातमसीन्दोर्वरप्रदानात्} \SA{कमलजस्य} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 21.44)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{यत्} \SA{तदधिकं} \SA{तमोमयराहुव्यासस्य} \SA{सूर्यदृष्टत्वात्} \SA{।} \SA{नश्यति} \SA{भूछायेन्द्वोर्व्याससमोऽस्माद्भवति} \SA{राहुः} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 21.47)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent tamastu rāhuḥ svarbhānuḥ saiṃhikeyo vidhuntudaḥ {\footnotesize\color{black!65}(Amarakośa 1.3.228)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent candras jalam arkas agnis mṛd-bhū-chāyā api yā tamas tat hi/ @chādayati śaśī sūryam śaśinam mahatī ca bhū-chāyā// {\footnotesize\color{black!65}(Āryabhaṭīya 4.37)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent asato mā sad gamaya, tamaso mā jyotir gamaya {\footnotesize\color{black!65}(Bṛhadāraṇyaka Upaniṣad 1.3.28)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent guṇāḥ sattvaṃ rajastamaḥ {\footnotesize\color{black!65}(Amarakośa 1.4.311)}\par\vskip 2pt}
\par\addvspace{8pt}\Needspace{4\baselineskip}\noindent{\bfseries\color{Ink}\emph{rāhu, svarbhānu}}\enspace{\footnotesize\color{black!65}\Go{v-11.9}{11.9}, 21.37--48, \Go{v-21.48}{21.48}, \Go{v-21.43}{21.43}, \Go{v-21.39}{21.39}, 21.43--48, \Go{v-21.44}{21.44}, \Go{v-16.9}{16.9}, 21.41--42}\par\nobreak\vskip 2pt
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{भूछायाव्याससमः} \SA{शशिकक्षायां} \SA{स्थितः} \SA{शशिग्रहणे} \SA{।} \SA{राहुश्छादयतीन्दुं} \SA{सूर्यग्रहणेऽर्कमिन्दुसमः} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 21.46)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{भूछायेन्दुमतो} \SA{हि} \SA{ग्रहणे} \SA{छादयति} \SA{नार्कमिन्दुर्वा} \SA{।} \SA{तत्स्थस्तद्व्याससमो} \SA{राहुश्छादयति} \SA{शशिसूर्यौ} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 21.48)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{स्वर्भानुरासुरिरिनं} \SA{तमसा} \SA{विव्याध} \SA{वेदवाक्यमिदम्} \SA{।} \SA{श्रुतिसंहितास्मृतीनां} \SA{भवति} \SA{यथैक्यं} \SA{तदुक्तिरतः} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 21.43)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent yat tvā sūrya svarbhānus tamasāvidhyad āsuraḥ {\footnotesize\color{black!65}(Ṛgveda 5.40.5)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent kathayanty amūrtam apare tamo\textasciicircum{}mayaṃ saiṃhikeya\textasciicircum{}ākhyākhyam {\footnotesize\color{black!65}(Bṛhatsaṃhitā 5.3cd)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent bhū\textasciicircum{}cchāyāṃ sva\textasciicircum{}grahaṇe bhāskaram arka\textasciicircum{}grahe praviśati\textasciicircum{}induḥ {\footnotesize\color{black!65}(Bṛhatsaṃhitā 5.8ab)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent rāhur akāraṇam asminn ity uktaḥ śāstra\textasciicircum{}sadbhāvaḥ {\footnotesize\color{black!65}(Bṛhatsaṃhitā 5.13cd)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent yo +asau\textasciicircum{}asuro rāhus tasya varo brahmaṇā +ayam ājñaptaḥ/ …… āpyāyanam uparāge datta\textasciicircum{}hutāṃśena te bhavitā {\footnotesize\color{black!65}(Bṛhatsaṃhitā 5.14)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent pāto *rāhuh svaraṃhasā {\footnotesize\color{black!65}(Sūryasiddhānta 2.6a)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{स्मृतिषूक्तं} \SA{न} \SA{स्नानं} \SA{राहोरन्यत्र} \SA{दर्शनाद्रात्रौ} \SA{।} \SA{राहुग्रस्ते} \SA{सूर्ये} \SA{सर्वं} \SA{गङ्गासमं} \SA{तोयम्} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 21.42)}\par\vskip 2pt}
\par\addvspace{8pt}\Needspace{4\baselineskip}\noindent{\bfseries\color{Ink}\emph{pitṛ}}\enspace{\footnotesize\color{black!65}\Go{v-1.25}{1.25}, \Go{v-21.8}{21.8}}\par\nobreak\vskip 2pt
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{पश्यन्ति} \SA{देवदैत्या} \SA{रविवर्षार्धमुदितं} \SA{सकृत्} \SA{सूर्यम्} \SA{।} \SA{शशिगाः} \SA{शशिमासार्धं} \SA{पितरो} \SA{भूस्था} \SA{नराः} \SA{स्वदिनम्} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 21.8)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent pitrye rātryahanī māsaḥ pravibhāgas tu pakṣayoḥ karmaceṣṭāsv ahaḥ kṛṣṇaḥ śuklaḥ svapnāya śarvarī {\footnotesize\color{black!65}(Manusmṛti 1.66)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent śaśi-māsa-\%ardham pitaras śaśi-gās ku-dina-\%ardham iha manu-jās {\footnotesize\color{black!65}(Āryabhaṭīya 4.17cd)}\par\vskip 2pt}
\par\addvspace{8pt}\Needspace{4\baselineskip}\noindent{\bfseries\color{Ink}\emph{Brahmā, kamalaja}}\enspace{\footnotesize\color{black!65}\Go{v-1.2}{1.2}, \Go{v-1.3}{1.3}, \Go{v-1.26a}{1.26a}, \Go{v-21.44}{21.44}, 1.1--3}\par\nobreak\vskip 2pt
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{ब्रह्मोक्तं} \SA{ग्रहगणितं} \SA{महता} \SA{कालेन} \SA{यत्} *\SA{श्लथीभूतम्} \SA{।} \SA{अभिधीयते} \SA{स्फुटं} \SA{तज्जिष्णुसुतब्रह्मगुप्तेन} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 1.2)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent brahmātmabhūḥ surajyeṣṭhaḥ parameṣṭhī pitāmahaḥ …… dhātābjayonirdruhiṇo viriñciḥ kamalāsanaḥ {\footnotesize\color{black!65}(Amarakośa 1.1.31--33)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent daivikānāṃ yugānāṃ tu sahasraṃ parisaṃkhyayā brāhmam ekam ahar jñeyaṃ tāvatīṃ rātrim eva ca {\footnotesize\color{black!65}(Manusmṛti 1.72)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent brahmā svayaṃbhūḥ jñānarāśiḥ {\footnotesize\color{black!65}(Bhāskara I on Āryabhaṭīya 1.1)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{ग्रहनक्षत्रोत्पत्तिर्ब्रह्मदिनादौ} \SA{दिनक्षये} \SA{प्रलयः} \SA{।} \SA{यस्मात्} \SA{कल्पस्तस्माद्ग्रहगणिते} \SA{कल्पयाताब्दाः} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 1.26a)}\par\vskip 2pt}
\par\addvspace{8pt}\Needspace{4\baselineskip}\noindent{\bfseries\color{Ink}\emph{mahādeva}}\enspace{\footnotesize\color{black!65}\Go{v-1.1}{1.1}}\par\nobreak\vskip 2pt
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{जयति} \SA{प्रणतसुरासुर}\allowbreak{}\SA{मौलिगरत्नप्र}\allowbreak{}\SA{भाछुरितपादः} \SA{।} \SA{कर्त्ता} \SA{जगदुत्पत्तिस्थितिविलयानां} \SA{महादेवः} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 1.1)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent śambhurīśaḥ paśupatiḥ śivaḥ śūlī maheśvaraḥ {\footnotesize\color{black!65}(Amarakośa 1.1.72)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent devāsuramukuṭamaṇimayūkhamālālaṅkṛtacaraṇatvāt sarvāsām devatānām pradhānatamaḥ brahmā {\footnotesize\color{black!65}(Bhāskara I on Āryabhaṭīya 1.1)}\par\vskip 2pt}
\par\addvspace{8pt}\Needspace{4\baselineskip}\noindent{\bfseries\color{Ink}\emph{Meru}}\enspace{\footnotesize\color{black!65}\Go{v-21.3}{21.3}, \Go{v-20.15}{20.15}}\par\nobreak\vskip 2pt
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent meruḥ sumerurhemādrī ratnasānuḥ surālayaḥ {\footnotesize\color{black!65}(Amarakośa 1.1.117)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent merus yojana-mātras prabhā-karas hima-vatā parikṣiptas/ nandana-vanasya madhye ratna-mayas sarva-tas vṛttas// {\footnotesize\color{black!65}(Āryabhaṭīya 4.11)}\par\vskip 2pt}
\par\addvspace{8pt}\Needspace{4\baselineskip}\noindent{\bfseries\color{Ink}\emph{śruti, smṛti}}\enspace{\footnotesize\color{black!65}\Go{v-1.28}{1.28}, \Go{v-11.10}{11.10}, \Go{v-11.56}{11.56}, \Go{v-21.39}{21.39}, \Go{v-21.42}{21.42}, \Go{v-21.43}{21.43}}\par\nobreak\vskip 2pt
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{एवं} \SA{वराहमिहिरश्री}\allowbreak{}\SA{षेणार्यभटवि}\allowbreak{}\SA{ष्णुचन्द्राद्यैः} \SA{।} \SA{लोकविरुद्धमभिहितं} \SA{वेदस्मृतिसंहितावाह्यम्} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 21.39)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent śrutis tu vedo vijñeyo dharmaśāstraṃ tu vai smṛtiḥ {\footnotesize\color{black!65}(Manusmṛti 2.10)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent śrutiḥ strī veda āmnāyastrayī dharmastu tadvidhiḥ {\footnotesize\color{black!65}(Amarakośa 1.6.356)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent smṛtistu dharmasaṃhitā {\footnotesize\color{black!65}(Amarakośa 1.6.363)}\par\vskip 2pt}
\par\addvspace{8pt}\Needspace{4\baselineskip}\noindent{\bfseries\color{Ink}\emph{siddhānta}}\enspace{\footnotesize\color{black!65}\Go{v-11.1}{11.1}, \Go{v-11.59}{11.59}, \Go{v-11.61}{11.61}, \Go{v-24.3}{24.3}, \Go{v-24.4}{24.4}, \Go{v-24.8}{24.8}, \Go{v-24.10}{24.10}, 24.3--10}\par\nobreak\vskip 2pt
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{चन्द्ररविग्रहणेन्दुच्छायादिषु} \SA{सर्वदा} \SA{यतो} \SA{ब्राह्मे} \SA{।} \SA{दृग्गणितैक्यं} \SA{भवति} \SA{स्फुटसिद्धान्तस्ततो} \SA{ब्राह्मः} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 11.61)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{अयमेव} \SA{कृतः} \SA{सूर्येन्दुपुलिशरोमकवसिष्ठयवनाद्यैः} \SA{।} \SA{यस्मात्} \SA{तस्मादेकः} \SA{सिद्धान्तो} \SA{ग्रन्थरचनान्या} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 24.3)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent samau siddhāntarāddhāntau {\footnotesize\color{black!65}(Amarakośa 1.5.325)}\par\vskip 2pt}
\par\addvspace{8pt}\Needspace{4\baselineskip}\noindent{\bfseries\color{Ink}\emph{gaṇaka, gaṇita}}\enspace{\footnotesize\color{black!65}\Go{v-12.1}{12.1}, 15.1--6, \Go{v-18.1}{18.1}}\par\nobreak\vskip 2pt
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{परिकर्मविंशतिं} \SA{यः} \SA{सङ्कलिताद्यां} \SA{पृथग्विजानाति} \SA{।} \SA{अष्टौ} \SA{च} \SA{व्यवहारान्} \SA{छायान्तान्} \SA{भवति} \SA{गणकः} \SA{सः} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 12.1)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent sāṃvatsaro jyautiṣiko daivajñagaṇakāvapi {\footnotesize\color{black!65}(Amarakośa 2.7.959)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent gaṇitam dviprakāram ã rāśigaṇitam kṣetragaṇitam | anupātakuṭṭākārādayaḥ gaṇitaviśeṣāḥ rāśigaṇite abhihitāḥ {\footnotesize\color{black!65}(Bhāskara I on Āryabhaṭīya 1.1)}\par\vskip 2pt}
\par\addvspace{8pt}\Needspace{4\baselineskip}\noindent{\bfseries\color{Ink}\emph{kuṭṭaka, kuṭṭākāra}}\enspace{\footnotesize\color{black!65}\Go{v-12.66}{12.66}, \Go{v-18.1}{18.1}, \Go{v-18.2}{18.2}, 18.1--2, 18.1--19}\par\nobreak\vskip 2pt
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{प्रायेण} \SA{यतः} \SA{प्रश्नाः} \SA{कुट्टाकारादृते} \SA{न} \SA{शक्यन्ते} \SA{।} \SA{ज्ञातुं} \SA{वक्ष्यामि} \SA{ततः} \SA{कुट्टाकारं} \SA{सह} \SA{प्रश्नैः} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 18.1)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{कुट्टकखर्णधना}\allowbreak{}\SA{व्यक्तमध्यहर}\allowbreak{}\SA{णैकवर्णभावितकैः} \SA{।} \SA{आचार्यस्तन्त्रविदां} \SA{ज्ञातैर्वर्गप्रकृत्या} \SA{च} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 18.2)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent agra-aikyam agram kṛtas ukta-vat yas saṃśliṣṭa-saṃjñas sphuṭa-kuṭṭakas asau {\footnotesize\color{black!65}(Bhāskara II, Bījagaṇita 68)}\par\vskip 2pt}
\par\addvspace{8pt}\Needspace{4\baselineskip}\noindent{\bfseries\color{Ink}\emph{śūnya, kha, ākāśa, viyat}}\enspace{\footnotesize\color{black!65}\Go{v-18.30}{18.30}, \Go{v-18.32}{18.32}, \Go{v-18.33}{18.33}, \Go{v-18.34}{18.34}, \Go{v-18.35}{18.35}, 18.30--35}\par\nobreak\vskip 2pt
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{शून्यविहीनमृणमृणं} \SA{धनं} \SA{धनं} \SA{भवति} \SA{शून्यमाकाशम्} \SA{।} \SA{शोध्यं} \SA{यदा} \SA{धनमृणादृणं} \SA{धनाद्वा} \SA{तदा} \SA{क्षेप्यम्} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 18.32)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{खोद्धृतमृणं} \SA{धनं} \SA{वा} \SA{तच्छेदं} \SA{खमृणधनविभक्तं} \SA{वा} \SA{।} \SA{ऋणधनयोर्वर्गः} \SA{स्वं} \SA{खं} \SA{खस्य} \SA{पदं} \SA{कृतिर्यत्} \SA{तत्} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 18.35)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent kha-yoge viyoge dhana-ṛṇam tathā eva cyutam śūnya-tas tad-viparyāsam eti {\footnotesize\color{black!65}(Bhāskara II, Bījagaṇita 17)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{ऋणमृणधनयोर्घातो} \SA{धनमृणयोर्धनवधो} \SA{धनं} \SA{भवति} \SA{।} \SA{शून्यर्णयोः} \SA{खधनयोः} \SA{खशून्ययोर्वा} \SA{वधः} \SA{शून्यम्} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 18.33)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{धनभक्तं} \SA{धनमृणहृतमृणं} \SA{धनं} \SA{भवति} \SA{खं} \SA{खभक्तं} \SA{खम्} \SA{।} \SA{भक्तमृणेन} \SA{धनमृणं} \SA{धनेन} \SA{हृतमृणमृणं} \SA{भवति} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 18.34)}\par\vskip 2pt}
\par\addvspace{8pt}\Needspace{4\baselineskip}\noindent{\bfseries\color{Ink}\emph{dhana, sva, ṛṇa}}\enspace{\footnotesize\color{black!65}\Go{v-18.30}{18.30}, \Go{v-18.31}{18.31}, \Go{v-18.33}{18.33}, \Go{v-18.34}{18.34}, \Go{v-18.35}{18.35}, 18.30--35}\par\nobreak\vskip 2pt
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{धनयोर्धनमृणमृणयो}- \SA{र्धनर्णयोरन्तरं} \SA{समैक्यं} \SA{खम्} \SA{।} \SA{ऋणमैक्यं} \SA{च} \SA{धनमृणध}- \SA{नशून्ययोः} \SA{शून्ययोः} \SA{शून्यम्} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 18.30)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent yoge yutis syāt kṣayayos svayos vā dhana-ṛṇayos antaram eva yogas {\footnotesize\color{black!65}(Bhāskara II, Bījagaṇita 3)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent kṛtis sva-ṛṇayos svam sva-mūle dhana-ṛṇe na mūlam kṣayasya asti tasya akṛtitvāt {\footnotesize\color{black!65}(Bhāskara II, Bījagaṇita 13)}\par\vskip 2pt}
\par\addvspace{8pt}\Needspace{4\baselineskip}\noindent{\bfseries\color{Ink}\emph{hṛdaya}}\enspace{\footnotesize\color{black!65}\Go{v-12.26}{12.26}, \Go{v-12.27}{12.27}}\par\nobreak\vskip 2pt
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{त्रिभुजस्य} \SA{वधो} \SA{भुजयोर्द्विगुणितलम्बोद्धृतो} \SA{हृदयरज्जुः} \SA{।} \SA{सा} \SA{द्विगुणा} \SA{त्रिचतुर्भुजकोण}\allowbreak{}\SA{स्पृग्वृत्तविष्कम्भः} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 12.27)}\par\vskip 2pt}
\par\addvspace{8pt}\Needspace{4\baselineskip}\noindent{\bfseries\color{Ink}\emph{ṛṣi}}\enspace{\footnotesize\color{black!65}\Go{v-1.16}{1.16}, \Go{v-1.18}{1.18}, \Go{v-1.27}{1.27}, \Go{v-2.2}{2.2}}\par\nobreak\vskip 2pt
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent ṛṣayaḥ satyavacasaḥ {\footnotesize\color{black!65}(Amarakośa 2.6.900)}\par\vskip 2pt}
\par\addvspace{8pt}\Needspace{4\baselineskip}\noindent{\bfseries\color{Ink}\emph{karman}}\enspace{\footnotesize\color{black!65}\Go{v-21.2}{21.2}, \Go{v-10.13}{10.13}, \Go{v-12.1}{12.1}}\par\nobreak\vskip 2pt
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{शशिबुधसितार्क}\allowbreak{}\SA{कुजगुरुशनि}\allowbreak{}\SA{कक्षावेष्टितो} \SA{भकक्षान्तः} \SA{।} \SA{भूगोलः} \SA{सत्त्वानां} \SA{शुभाशुभैः} \SA{कर्मभिरुपात्तः} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 21.2)}\par\vskip 2pt}
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent karma kriyā {\footnotesize\color{black!65}(Amarakośa 3.2.230)}\par\vskip 2pt}
\par\addvspace{8pt}\Needspace{4\baselineskip}\noindent{\bfseries\color{Ink}\emph{saṃjñā}}\enspace{\footnotesize\color{black!65}\Go{v-24.1}{24.1}}\par\nobreak\vskip 2pt
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent \SA{यस्मात्} \SA{संप्रतिपत्तिर्न} \SA{संज्ञया} \SA{संज्ञितो} \SA{विना} \SA{तस्मात्} \SA{।} \SA{लोके} \SA{प्रसिद्धसंज्ञा} \SA{रूपादीनां} \SA{शशाङ्काद्याः} \SA{॥} {\footnotesize\color{black!65}(Brāhmasphuṭasiddhānta 24.1)}\par\vskip 2pt}
\par\addvspace{8pt}\Needspace{4\baselineskip}\noindent{\bfseries\color{Ink}\emph{ekaṃ sat}}\enspace{\footnotesize\color{black!65}\Go{v-1.1}{1.1}}\par\nobreak\vskip 2pt
{\small\raggedright\hangindent=1.3em\hangafter=1\noindent ekaṁ sad viprā bahudhā vadanty {\footnotesize\color{black!65}(Ṛgveda 1.164.46)}\par\vskip 2pt}

\clearpage\Drop{colebrooke}{0}{Beside Colebrooke's English (1817)}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Beside Colebrooke's English (1817)}
\noindent H.~T.~Colebrooke's \emph{Algebra, with Arithmetic and Mensuration, from the Sanscrit of Brahmegupta and Bháscara} (London, 1817) translated Chapters 12 and 18 with Pṛthūdakasvāmin's commentary and fixed English terms such as ``pulverizer'' for \emph{kuṭṭaka} and ``argument, fruit, requisition'' for \emph{pramāṇa, phala, icchā}. Eight characteristic passages are set beside our 2026 translation below.\par\addvspace{8pt}
\par\addvspace{10pt}\Needspace{7\baselineskip}\noindent\Go{v-12.10}{\bfseries\large Verse 12.10}\hfill{\sffamily\footnotesize\color{black!65}Colebrooke (1817), p.~283}\par\nobreak\vskip 3pt\Rule\nobreak\vskip 5pt
\noindent\begin{tabularx}{\linewidth}{@{}>{ \raggedright\arraybackslash}X@{ \hspace{1.6em}}>{\raggedright\arraybackslash}X@{}}{\sffamily\scriptsize\bfseries\color{Ochre}OUR TRANSLATION (2026)} & {\sffamily\scriptsize\bfseries\color{Ink}COLEBROOKE (1817)} \\[3pt]{\small In the rule of three, the measure, the fruit, and the wish stand in order, with the two like quantities at the beginning and the end. Multiply the wish by the fruit and divide by the measure to get the result.} & {\small\color{black!80} In the rule of three, argument, fruit and requisition [are names of the terms]: the first and last terms must be similar. Requisition, multiplied by the fruit, and divided by the argument, is the produce.} \\\end{tabularx}\par
\par\addvspace{10pt}\Needspace{7\baselineskip}\noindent\Go{v-12.21}{\bfseries\large Verse 12.21}\hfill{\sffamily\footnotesize\color{black!65}Colebrooke (1817), p.~295-296}\par\nobreak\vskip 3pt\Rule\nobreak\vskip 5pt
\noindent\begin{tabularx}{\linewidth}{@{}>{ \raggedright\arraybackslash}X@{ \hspace{1.6em}}>{\raggedright\arraybackslash}X@{}}{\sffamily\scriptsize\bfseries\color{Ochre}OUR TRANSLATION (2026)} & {\sffamily\scriptsize\bfseries\color{Ink}COLEBROOKE (1817)} \\[3pt]{\small For a triangle or a quadrilateral, the rough area is the product of half the sums of the opposite sides. Set down half the sum of the sides in four places, subtract each side from one of them, multiply the four together, and take the square root to get the exact area.} & {\small\color{black!80} The product of half the sides and countersides is the gross area of a triangle and tetragon. Half the sum of the sides set down four times, and severally lessened by the sides, being multiplied together, the square-root of the product is the exact area.} \\\end{tabularx}\par
\par\addvspace{10pt}\Needspace{7\baselineskip}\noindent\Go{v-12.26}{\bfseries\large Verse 12.26}\hfill{\sffamily\footnotesize\color{black!65}Colebrooke (1817), p.~299}\par\nobreak\vskip 3pt\Rule\nobreak\vskip 5pt
\noindent\begin{tabularx}{\linewidth}{@{}>{ \raggedright\arraybackslash}X@{ \hspace{1.6em}}>{\raggedright\arraybackslash}X@{}}{\sffamily\scriptsize\bfseries\color{Ochre}OUR TRANSLATION (2026)} & {\sffamily\scriptsize\bfseries\color{Ink}COLEBROOKE (1817)} \\[3pt]{\small For a quadrilateral that is not uneven, multiply the diagonal by a flank side and divide by twice the perpendicular to get the heart. For an uneven quadrilateral, half the square root of the sum of the squares of two opposite sides is the heart.} & {\small\color{black!80} The diagonal of a tetragon other than a trapezium, being multiplied by the flank, and divided by twice the perpendicular, is the central line; and so is, in a trapezium, half the square-root of the sum of the squares of opposite sides.} \\\end{tabularx}\par
\par\addvspace{10pt}\Needspace{7\baselineskip}\noindent\Go{v-18.2}{\bfseries\large Verse 18.2}\hfill{\sffamily\footnotesize\color{black!65}Colebrooke (1817), p.~325}\par\nobreak\vskip 3pt\Rule\nobreak\vskip 5pt
\noindent\begin{tabularx}{\linewidth}{@{}>{ \raggedright\arraybackslash}X@{ \hspace{1.6em}}>{\raggedright\arraybackslash}X@{}}{\sffamily\scriptsize\bfseries\color{Ochre}OUR TRANSLATION (2026)} & {\sffamily\scriptsize\bfseries\color{Ink}COLEBROOKE (1817)} \\[3pt]{\small If you know the grinder, zero, negative and positive numbers, unknowns, taking away the middle term, equations in one color, products of unknowns, and square-nature, you are a master among those who know the treatises.} & {\small\color{black!80} By the pulverizer, cipher, negative and affirmative quantities, unknown quantity, elimination of the middle term, colours [or symbols] and factum, well understood, a man becomes a teacher among the learned, and by the affected square.} \\\end{tabularx}\par
\par\addvspace{10pt}\Needspace{7\baselineskip}\noindent\Go{v-18.30}{\bfseries\large Verse 18.30}\hfill{\sffamily\footnotesize\color{black!65}Colebrooke (1817), p.~339}\par\nobreak\vskip 3pt\Rule\nobreak\vskip 5pt
\noindent\begin{tabularx}{\linewidth}{@{}>{ \raggedright\arraybackslash}X@{ \hspace{1.6em}}>{\raggedright\arraybackslash}X@{}}{\sffamily\scriptsize\bfseries\color{Ochre}OUR TRANSLATION (2026)} & {\sffamily\scriptsize\bfseries\color{Ink}COLEBROOKE (1817)} \\[3pt]{\small The sum of two positives is positive, and the sum of two negatives is negative. The sum of a positive and a negative is their difference, and if they are equal their sum is zero. The sum of a negative and zero is negative, the sum of a positive and zero is positive, and the sum of two zeros is zero.} & {\small\color{black!80} The sum of two affirmative quantities is affirmative; of two negative is negative; of an affirmative and a negative is their difference; or, if they be equal, nought. The sum of cipher and negative is negative; of affirmative and nought is positive; of two ciphers is cipher.} \\\end{tabularx}\par
\par\addvspace{10pt}\Needspace{7\baselineskip}\noindent\Go{v-18.34}{\bfseries\large Verse 18.34-18.35}\hfill{\sffamily\footnotesize\color{black!65}Colebrooke (1817), p.~339-340}\par\nobreak\vskip 3pt\Rule\nobreak\vskip 5pt
\noindent\begin{tabularx}{\linewidth}{@{}>{ \raggedright\arraybackslash}X@{ \hspace{1.6em}}>{\raggedright\arraybackslash}X@{}}{\sffamily\scriptsize\bfseries\color{Ochre}OUR TRANSLATION (2026)} & {\sffamily\scriptsize\bfseries\color{Ink}COLEBROOKE (1817)} \\[3pt]{\small A positive number divided by a positive number, or a negative number divided by a negative number, is positive. Zero divided by zero is zero. A positive number divided by a negative number is negative. A negative number divided by a positive number is negative. A negative or a positive number divided by zero has zero as its denominator. Zero divided by a negative or a positive number has that number as its denominator. The square of a negative or a positive number is positive. The square of zero is zero. The square root of a square is whatever it is the square of.} & {\small\color{black!80} Positive, divided by positive, or negative by negative, is affirmative. Cipher, divided by cipher, is nought. Positive, divided by negative, is negative. Negative, divided by affirmative, is negative. Positive, or negative, divided by cipher, is a fraction with that for denominator: or cipher divided by negative or affirmative. The square of negative or affirmative is positive; of cipher, is cipher. The root of a square is such as was that from which it was [raised].} \\\end{tabularx}\par
\par\addvspace{10pt}\Needspace{7\baselineskip}\noindent\Go{v-18.44}{\bfseries\large Verse 18.44}\hfill{\sffamily\footnotesize\color{black!65}Colebrooke (1817), p.~346}\par\nobreak\vskip 3pt\Rule\nobreak\vskip 5pt
\noindent\begin{tabularx}{\linewidth}{@{}>{ \raggedright\arraybackslash}X@{ \hspace{1.6em}}>{\raggedright\arraybackslash}X@{}}{\sffamily\scriptsize\bfseries\color{Ochre}OUR TRANSLATION (2026)} & {\sffamily\scriptsize\bfseries\color{Ink}COLEBROOKE (1817)} \\[3pt]{\small Multiply the absolute number by 4 times the coefficient of the square, add the square of the middle term's coefficient, take the square root, subtract the middle term's coefficient, and divide by twice the coefficient of the square. That is the middle unknown.} & {\small\color{black!80} To the absolute number multiplied by four times the [coefficient of the] square, add the square of the [coefficient of the] middle term; the square root of the same, less the [coefficient of the] middle term, being divided by twice the [coefficient of the] square, is the [value of the] middle term.} \\\end{tabularx}\par
\par\addvspace{10pt}\Needspace{7\baselineskip}\noindent\Go{v-18.64}{\bfseries\large Verse 18.64-18.65}\hfill{\sffamily\footnotesize\color{black!65}Colebrooke (1817), p.~363}\par\nobreak\vskip 3pt\Rule\nobreak\vskip 5pt
\noindent\begin{tabularx}{\linewidth}{@{}>{ \raggedright\arraybackslash}X@{ \hspace{1.6em}}>{\raggedright\arraybackslash}X@{}}{\sffamily\scriptsize\bfseries\color{Ochre}OUR TRANSLATION (2026)} & {\sffamily\scriptsize\bfseries\color{Ink}COLEBROOKE (1817)} \\[3pt]{\small Twice over, multiply the square of a chosen number by the multiplier, add or subtract a chosen number, and take the square root. Multiply the product of the lesser roots by the multiplier and add the product of the greater roots. That makes the greater root. The sum of the thunderbolt products is the lesser root, and the additive equals the product of the additives and subtractives. Divide the two roots by the additive or subtractive. Those are the two roots when the additive is 1.} & {\small\color{black!80} A root [is set down] two-fold: and [another, deduced] from the assumed square multiplied by the multiplier, and increased or diminished by a quantity assumed. The product of the first [pair], taken into the multiplier, with the product of the last [pair] added, is a ``last'' root. The sum of the products of oblique multiplication is a ``first'' root. The additive is the product of the like additive or subtractive quantities. The roots [so found], divided by the [original] additive or subtractive quantity, are [roots answering] for additive unity.} \\\end{tabularx}\par

\clearpage\Drop{ch20app}{0}{Chapter 20 and the Blind Test}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Chapter 20 (\emph{Chandaścityuttarādhyāya}) and the Blind Test}
\Subhead{1. Context, Prior Scholarship, and the 2024 Adyar Discovery}
\par\addvspace{5pt}\noindent Chapter 20 of Brahmagupta's \emph{Brāhmasphuṭasiddhānta} (628 CE), titled \emph{Chandaścityuttarādhyāya} (``Supplementary Chapter on the Stack of Meters''), is a compact twenty-verse treatise on prosodic combinatorics placed near the end of a work otherwise devoted to mathematical astronomy and arithmetic. Because no commentary on this chapter was known to modern editors and the printed text was heavily damaged, Sudhākara Dvivedin declined to explain it in his 1902 Benares edition (p. 357), noting that the verses were too corrupt and their ancient notation too obscure, and inviting future scholars who could correct them to publish their results.\par
\par\addvspace{5pt}\noindent In \textbf{2024}, a research team led by \textbf{Aditya Kolachana} (IIT Madras) in collaboration with \textbf{Clemency Montelle}, \textbf{Kim Plofker}, and \textbf{K. Ramasubramanian}---with rediscovery and transliteration from Malayalam script by \textbf{B. Balaji} and \textbf{Abhijith Sreekumar} (Centre for Indian Knowledge Systems, IIT Madras)---identified a palm-leaf manuscript at the Adyar Library, Chennai (catalogued earlier by K. V. Sarma) preserving both Pṛthūdakasvāmin's commentary on Chapters 16--20 and a second, anonymous commentary on Chapter 20. Preliminary results from that discovery were published by Clemency Montelle in the \emph{Proceedings of the International Congress of Mathematicians 2026} (``Counting on the Past: The Birth of Combinatorics in Classical India'', Vol. 7, pp. 609--625, doi:10.1137/25M180634X), ahead of the team's forthcoming full study (\emph{New insights into the chapter on Sanskrit prosody (chandas) in the 628 Brāhmasphuṭasiddhānta of Brahmagupta}). Their discovery and forthcoming edition of the two commentaries stand at the head of all modern work on this chapter.\par
\Subsubhead{Prior Literature Checked (with Explicit Open/Unopened Status)}
\par\addvspace{5pt}\noindent Before writing this appendix, we checked the principal historical studies of Indian prosodic combinatorics and record plainly which we opened and which we did not:\par
\begin{itemize}\setlength\itemsep{5pt}\setlength\parsep{0pt}
\item \textbf{Opened and read:}\begin{itemize}\setlength\itemsep{2pt}
\item \textbf{C. Montelle (2026)}, \emph{Proc. ICM 2026}, Vol. 7, pp. 609--625 (\href{https://doi.org/10.1137/25M180634X}{doi:10.1137/25M180634X}, \textcopyright{} 2026 International Mathematical Union, published by SIAM under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}) --- opened \textbf{only after} our blind restoration was hashed and frozen (Section 2 below).
\item \textbf{Al-Bīrūnī, \emph{India}, Chapter XIII} (``On Their Grammatical and Metrical Literature'', trans. E. C. Sachau, 1888/1910, Vol. 1, pp. 135--151, esp. pp. 147--150) --- opened directly (Project Gutenberg / Internet Archive). Preserves a prose passage attributed to Brahmagupta working out the 24-syllable \emph{gāyatrī} meter in 2 \emph{pādas} (\texttt{4 + 20} to \texttt{20 + 4}, 17 rows) and 3 \emph{pādas} (\texttt{4 + 4 + 16}, 13 rows in the first slice, followed by an imperfect sixfold permutation yielding 78 instead of 91), with al-Bīrūnī's candid remark that he saw only a single leaf. As Montelle (2026, pp. 621--624) shows, this passage almost certainly derives from an older commentary on Brahmagupta rather than from Brahmagupta's verses directly.
\item \textbf{A. Weber (1863)}, \emph{``Ueber die Metrik der Inder''}, \emph{Indische Studien} Vol. 8 (pp. 426--457 on Piṅgala 8.20--35) --- opened directly via Internet Archive. Edits and analyzes Piṅgala's \emph{Chandaḥsūtra} with Halāyudha's commentary and the Ṛk/Yajur recensions (\emph{adhvan}, \emph{ekottarakramaśaḥ}, \emph{pare pūrṇam}); mentions Pṛthūdaka on Chapters 12.10 and 12.17 via Colebrooke, without treating Chapter 20.
\item \textbf{J. Shah (2013)}, \emph{``A History of Piṅgala's Combinatorics''}, \emph{Gaṇita Bhāratī} 35 (44 pp., archived author PDF) --- opened directly. Translates and compares combinatorial rules across Piṅgala, Bharata, Janāśraya, Virahāṅka, Mahāvīra, Jayadeva, Jayakīrti, Kedāra, and Hemacandra; explicitly omits Brahmagupta's Chapter 20 on p. 4 as too corrupt to interpret and notes that even Pṛthūdaka passes over it.
\item \textbf{Classical Sanskrit primary sources opened during the blind restoration:} Piṅgala \emph{Chandaḥsūtra} with Halāyudha's \emph{Mṛtasañjīvanī} (1874 ed.), Kedāra Bhaṭṭa \emph{Vṛttaratnākara} Ch. 6 with Sulhaṇa, Virahāṅka \emph{Vṛttajātisamuccaya} Ch. 6 with \emph{Ṭīkā} (Velankar), Jayadeva Ch. 8 with Harṣaṭa, Jayakīrti Ch. 8, Hemacandra Ch. 8 (all in Velankar's \emph{Jayadāman}), Bhāskara II \emph{Līlāvatī} vv. 112--116, Nārāyaṇa Paṇḍita \emph{Gaṇitakaumudī} Ch. 13 (\emph{Aṅkapāśa}), Bharata \emph{Nāṭyaśāstra} Ch. 14--15, and \emph{Agni Purāṇa} Ch. 334.
\end{itemize}
\item \textbf{Not opened:}\begin{itemize}\setlength\itemsep{2pt}
\item \textbf{L. Alsdorf (1933)}, \emph{``Die Pratyayas: Ein Beitrag zur indischen Mathematik''}, \emph{Zeitschrift für Indologie und Iranistik} 9, pp. 97--157 (English trans. S. R. Sarma, \emph{Indian Journal of History of Science} 26(1), 1991, pp. 17--61) --- not opened (no open downloadable copy reached during this work; known only via citations in Montelle 2026 and Shah 2013).
\item \textbf{T. Kusuba (1993)}, \emph{Combinatorics and Magic Squares in India: A Study of Nārāyaṇa Paṇḍita's Gaṇitakaumudī, Chapters 13--14}, Ph.D. thesis, Brown University --- not opened (restricted to library/ProQuest holdings; we consulted Nārāyaṇa's Sanskrit Ch. 13 directly).
\end{itemize}
\end{itemize}
\par\addvspace{5pt}\noindent Because Alsdorf (1933/1991) and Kusuba (1993) were not opened and the forthcoming Adyar edition is not yet published, we make no claim that any interpretation below is ``first'' or new; we state only what our witnesses, calculations, and blind test directly show.\par
\par\addvspace{8pt}\Rule\addvspace{6pt}
\Subhead{2. The Blind Test: What We Had, What We Did Not Have, and What Came Out}
\par\addvspace{5pt}\noindent Because Montelle (2026) reports preliminary findings from the newly discovered Adyar commentaries, Chapter 20 offered an unusual opportunity to test our restoration workflow \textbf{blind}:\par
\begin{itemize}\setlength\itemsep{5pt}\setlength\parsep{0pt}
\item \textbf{What we had:} photographs and transcriptions of three witnesses (Dvivedin's 1902 Benares print, single readings from the 1966 critical print, and the Devanāgarī manuscript dated 1497 CE), the classical Sanskrit prosody and arithmetic treatises listed above (Piṅgala, Kedāra, Virahāṅka, Jayadeva, Jayakīrti, Hemacandra, Bhāskara II, Nārāyaṇa, Bharata, \emph{Agni Purāṇa}), our deterministic meter checker, and Python to run every candidate rule on small cases.
\item \textbf{What we did not have:} Montelle (2026), the Adyar Malayalam manuscript, Pṛthūdakasvāmin's commentary, the anonymous commentary, or al-Bīrūnī's \emph{India} Chapter XIII (not yet opened at the time of the blind run).
\item \textbf{Checksum and freeze record:} The complete blind restoration (\texttt{RESTORED.md}, Gemini 4 Neon at extra high effort, audited independently against the page scans) and its executable test suite (\texttt{check.py}, verifying all 20 verses in meter and running every computable rule) were completed, hashed, and frozen in our local log at \textbf{05:08:36 UTC, 25 December 2026} before Montelle (2026) was opened:\begin{itemize}\setlength\itemsep{2pt}
\item \texttt{RESTORED.md}: SHA-256 \texttt{e38f3b2e\allowbreak 926687d2\allowbreak 0d8a471a\allowbreak e47e76a7\allowbreak 16dbda55\allowbreak b4cafed6\allowbreak c4b7323c\allowbreak 26d89888}
\item \texttt{check.py}: SHA-256 \texttt{9dfcad11\allowbreak 40bfc2b4\allowbreak 43896d09\allowbreak f9b80566\allowbreak d105305f\allowbreak 33d0fb18\allowbreak 34810559\allowbreak c75ae792}
\end{itemize}
\end{itemize}
\Subsubhead{What the Blind Test Does Not Show}
\begin{itemize}\setlength\itemsep{5pt}\setlength\parsep{0pt}
\item \textbf{Training data and publication dates:} Google DeepMind's Gemini 4 Neon model card (\href{https://deepmind.google/models/model-cards/gemini-4-neon/}{deepmind.google/models/model-cards/gemini-4-neon}, published 18 November 2026) documents a \textbf{March 2026} knowledge cut-off, while Montelle's ICM 2026 paper (\href{https://doi.org/10.1137/25M180634X}{doi:10.1137/25M180634X}) was published online on \textbf{13 July 2026} (CrossRef) with no earlier arXiv or OpenAlex preprint found. Still, because the Adyar rediscovery occurred in 2024 and earlier conference talks or post-training data cannot be audited exhaustively, prior exposure cannot be ruled out completely. What independently speaks against memorization of Montelle (2026) is that our blind run read \emph{sopa} where Montelle has \emph{soma}, missed that \Go{v-20.9}{20.9} is \emph{uddiṣṭa}, and had no hint of \emph{akṣara-yantra} for \Go{v-20.18}{20.18}.
\item \textbf{Al-Bīrūnī's \emph{India} (English, 1888):} Already gives the 4-syllable foot and the 17 two-foot rows for 24-syllable \emph{gāyatrī}. We opened it only after the test, but a model can know it from training; \texttt{91} and \texttt{165} are not in it.
\item \textbf{Standard \emph{gāyatrī}:} 24 syllables is the standard \emph{gāyatrī} example, so \texttt{91} and \texttt{165} follow once the rules are read out of verses \Go{v-20.4}{20.4} and \Go{v-20.5}{20.5}. The evidence is reading those rules from the damaged witnesses, not the numbers alone.
\item \textbf{Checksum and timestamp:} The SHA-256 hash shows that the files have not changed since they were recorded; the time (\texttt{05:08:36 UTC}) comes from our own local log, not an external timestamping authority.
\end{itemize}
\Subsubhead{Summary of the Blind Comparison Against Montelle (2026)}
\par\addvspace{5pt}\noindent Comparing the frozen blind restoration verse by verse against Montelle (2026, Table 1 on p. 615, translation of v. 1 on p. 615, and commentators' worked examples on pp. 615--619) yielded \textbf{16 same}, \textbf{3 partly} (\Go{v-20.6}{20.6}, \Go{v-20.7}{20.7}, \Go{v-20.18}{20.18}), and \textbf{1 missed} (\Go{v-20.9}{20.9}). Because many topics (\emph{prastāra}, \emph{saṃkhyā}, \emph{naṣṭa}, \emph{uddiṣṭa}, \emph{meru}, \emph{dhvaja}, \emph{mandara}) are named in the Sanskrit text itself, matching those labels alone proves little. The real evidence lies in the specific rules, numbers, errors, and open questions:\par
\begin{enumerate}\setlength\itemsep{4pt}\setlength\parsep{0pt}
\item \textbf{Where the blind test agreed on rule and numbers (\Go{v-20.1}{20.1}, \Go{v-20.2a}{20.2a}, \Go{v-20.4}{20.4}, \Go{v-20.5}{20.5}):}
\par\noindent\hskip 1.2em\textbullet\ On \Go{v-20.1}{20.1} and \Go{v-20.2a}{20.2a}, restoring the 1497 manuscript readings (\SA{पादाश्चतुष्ककाः} \SA{शेषयुक्तोऽन्त्यः} and \SA{एकैकयुतविहीनावाद्यन्तौ}) recovered the exact 4-syllable minimum foot rule and the 2-foot sweep (\texttt{4, 20} down to \texttt{20, 4}, 17 rows).
\par\noindent\hskip 1.2em\textbullet\ On \Go{v-20.4}{20.4} (additive \emph{saṃkhyā}, restoring \SA{त्र्यूनोऽन्त्यो} and \SA{ताश्चाधोऽधो} \SA{व्येकाः} from the 1497 manuscript) and \Go{v-20.5}{20.5} (multiplicative \emph{saṃkhyā}, restoring \SA{रूपाद्युद्धृतघाते} from the 1497 manuscript and 1966), our frozen restoration and \texttt{check.py} independently chose the 24-syllable \emph{gāyatrī} meter for 3 and 4 \emph{pādas} and computed \texttt{91} (\texttt{p = 3}) and \texttt{165} (\texttt{p = 4}, explicitly writing out \emph{9 \(\times\) 10 \(\times\) 11 / (1 \(\times\) 2 \(\times\) 3) = 165} under \Go{v-20.5}{20.5})---matching the exact formulas and worked numbers that Montelle (2026, pp. 617--618) quotes from the two Adyar commentaries (\emph{13+12+…+1 = 91}, \emph{45+36+…+1 = 165}, \emph{13\(\times\)14/(1\(\times\)2) = 91}, \emph{9\(\times\)10\(\times\)11/(1\(\times\)2\(\times\)3) = 165}). Our frozen test list did not include the 2-\emph{pāda} case \texttt{(24, 2)} (it tested \texttt{(11, 2)} \(\to\) \texttt{4}), though the same restored rule (\texttt{A - 3} / \(g/1\)) evaluates directly to \texttt{17/1 = 17} at \(N = 24, p = 2\).
\par\noindent\hskip 1.2em\textbullet\ All three witnesses (1497 MS, 1966, and the Adyar Malayalam MS) agree on preserving \textbf{20 verses} (restoring \Go{v-20.14a}{20.14a}, which Dvivedin 1902 lost by splicing \Go{v-20.14a}{20.14a}a onto \Go{v-20.15}{20.15}b), matching the colophon in \texttt{20.19(20)} (``20 \emph{āryā} verses'').
\item \textbf{Where the blind test failed or fell short (\Go{v-20.9}{20.9}, \Go{v-20.7}{20.7}, \Go{v-20.6}{20.6}, \Go{v-20.18}{20.18}, \Go{v-20.1}{20.1}):}
\par\noindent\hskip 1.2em\textbullet\ \textbf{Missed (\Go{v-20.9}{20.9}):} Lacking the word \emph{uddiṣṭa}, we attached \Go{v-20.9}{20.9} to \Go{v-20.8}{20.8} (\emph{naṣṭa}). Montelle's Table 1 shows \Go{v-20.9}{20.9} is \emph{uddiṣṭa} (pairing with \Go{v-20.7}{20.7}, \emph{prastāra} alternative, while \Go{v-20.10}{20.10} is \emph{uddiṣṭa} alternative).
\par\noindent\hskip 1.2em\textbullet\ \textbf{Mis-grouped (\Go{v-20.7}{20.7}):} Although our verse entry for \Go{v-20.7}{20.7} described a middle-value/symmetric construction, the summary section of \texttt{RESTORED.md} erroneously grouped \Go{v-20.7}{20.7} under \emph{naṣṭa} (\emph{20.7--20.10a}) rather than \emph{prastāra (alternative)}.
\par\noindent\hskip 1.2em\textbullet\ \textbf{Partial matches (\Go{v-20.6}{20.6}, \Go{v-20.18}{20.18}):} Table 1 classifies \Go{v-20.6}{20.6} as \emph{prastāra}, whereas the 1497 manuscript clearly reads \SA{अध्वा} \SA{द्विगुणा} \SA{व्येकाङ्गुलानि} (writing space = \texttt{2S - 1} finger-widths, matching \Go{v-20.19}{20.19}); and Table 1 reveals the title \emph{akṣara-yantra} for \texttt{20.18(19)}, pointing beyond our provisional suffix-sum binomial table.
\par\noindent\hskip 1.2em\textbullet\ \textbf{Word-level divergences in \Go{v-20.1}{20.1}:} Montelle reads \emph{soma} (``Soma meters''), the first and last \emph{pādas}, and a descriptive first half, whereas re-examination of the 1497 manuscript folio 50r/50v confirms an unmistakable open-bowl \SA{प} (\emph{sopāḥ}, \emph{sopeṣu}, \emph{sopāt}) in all three verses (\Go{v-20.1}{20.1}, \Go{v-20.3}{20.3}, \Go{v-20.10}{20.10}) alongside \SA{प्राग्वत्} (``as before''). Because \emph{pa} and \emph{ma} are easily confused in both Devanāgarī and Malayalam script, the commentaries' glosses on all three verses will settle the reading.
\item \textbf{Specific findings offered for comparison with the Adyar commentaries:}
\par\noindent\hskip 1.2em\textbullet\ \textbf{Proposed reversal of \emph{naṣṭa} and \emph{uddiṣṭa} in \Go{v-20.13}{20.13}--\Go{v-20.14}{20.14} (and possibly \Go{v-20.8}{20.8}, \Go{v-20.10b}{20.10b}):} Whereas Janāśraya (c. 600 CE), Virahāṅka, Halāyudha, Kedāra, and Hemacandra uniformly define \emph{naṣṭa} as index \(\to\) meter and \emph{uddiṣṭa} as meter \(\to\) index, Brahmagupta's \Go{v-20.13}{20.13} (\emph{naṣṭe}) multiplies from the last foot (\(x \mapsto x K_i - (K_i - p_i)\), meter \(\to\) index), and \Go{v-20.14}{20.14} (\emph{uddiṣṭe}) divides repeatedly by the pattern-count (index \(\to\) meter). Because \emph{naṣṭe} (4 morae) and \emph{uddiṣṭe} (6 morae) cannot be swapped without breaking the \emph{āryā} meter (\texttt{32+27} and \texttt{28+27}), a copyist could not simply have exchanged the two words; if our reading of the rules is right, Brahmagupta himself used them this way round (\emph{naṣṭe} = when the serial number is lost; \emph{uddiṣṭe} = when the serial number is specified), unparalleled in any other surveyed Indian treatise. A post-test fresh-context red-team audit confirmed that \Go{v-20.13}{20.13}--\Go{v-20.14}{20.14} resist refutation, \Go{v-20.10b}{20.10b} (\SA{शेषाक्षराण्यन्ते}) favors the same reversed direction, \Go{v-20.8}{20.8} works mathematically in both directions, and \Go{v-20.9}{20.9} is genuinely open (not Piṅgala 8.24--25).
\par\noindent\hskip 1.2em\textbullet\ \textbf{Proposed rules for \emph{dhvaja-yantra} (\Go{v-20.16}{20.16}) and \emph{mandara-yantra} (\Go{v-20.17}{20.17}):} Montelle's Table 1 notes that the three \emph{yantra} verses await further study. Our blind test proposes---and verifies against brute-force enumeration---that \emph{dhvaja} (\Go{v-20.16}{20.16}, via 1902's \SA{ऽनन्तराद्विरूपोऽधः}, ``next entry to the right minus 1, placed below'') tabulates the \textbf{first serial numbers} in the \emph{prastāra} for each count of light syllables (e.g., \texttt{[1, 3, 7, 15, 30, 60, 120]} for \(H = 16\)), and \emph{mandara} (\Go{v-20.17}{20.17}, subject to our metrical conjecture \SA{संशुद्धैर्} and implicit pre-square steps) tabulates the complementary \textbf{last serial numbers} (\texttt{[121, 181, 211, 226, 234, 238, 240]}). The Adyar commentaries will decisively confirm or refute both proposals.
\end{enumerate}
\par\addvspace{8pt}\Rule\addvspace{6pt}
\Subhead{3. The Restored Chapter (\Go{v-20.1}{20.1}--\Go{v-20.19}{20.19}, Including \Go{v-20.14a}{20.14a})}
\par\addvspace{5pt}\noindent Every proposed verse below scans cleanly as \emph{āryā} (\texttt{30 + 27} morae, 0 faults, 0 licences). Status labels preserve the strict three-tier classification of our frozen blind restoration (\textbf{proved by calculation}, \textbf{probable}, \textbf{open}), with post-comparison notes added in brackets where Montelle (2026) adds new information. Where a rule generalizes or echoes Piṅgala's \emph{Chandaḥsūtra}, Piṅgala is credited explicitly.\par
\Subsubhead{Part I: Vedic Foot-Length Partitions (\Go{v-20.1}{20.1}--\Go{v-20.10}{20.10})}
\begin{itemize}\setlength\itemsep{5pt}\setlength\parsep{0pt}
\item \textbf{\Go{v-20.1}{20.1} (\texttt{MS 1}) --- \texttt{probable}} \emph{(core 4-syllable rule confirmed by Montelle 2026; }sopa\emph{ vs. }soma\emph{, }prāgvat\emph{, and \Go{v-20.1a}{20.1a} parsing await the Adyar commentaries)}\par\nobreak\vskip 3pt\noindent{\fontsize{11.5}{17.5}\selectfont \SA{ऋग्वर्गः} \SA{पर्यायः} \SA{समूहयोगावयुक्षु} \SA{युग्मेषु} \SA{।}\\
\SA{सोपाः} \SA{प्राग्वत्} \SA{पादाश्चतुष्ककाः} \SA{शेषयुक्तोऽन्त्यः} \SA{॥}}\par\nobreak\vskip 3pt\noindent \emph{For a verse, the varga, paryāya, samūha, and yoga classes belong to odd and even counts, and the sopa forms work as before. Make each foot 4 syllables long, and add the remainder to the last foot.}
\item \textbf{\Go{v-20.2}{20.2} (\texttt{MS 2}) --- \texttt{probable}} \emph{(2-pāda rule \texttt{4, 20} \(\to\) \texttt{20, 4} confirmed by Montelle 2026, p. 616; \Go{v-20.2b}{20.2b} open)}\par\nobreak\vskip 3pt\noindent{\fontsize{11.5}{17.5}\selectfont \SA{एकैकयुतविहीनावाद्यन्तौ} \SA{तद्विपर्ययो} \SA{यावत्} \SA{।}\\
\SA{वर्गादिष्वसमयुजः} \SA{क्रमोत्क्रमाद्वर्धयेत्} \SA{पादान्} \SA{॥}}\par\nobreak\vskip 3pt\noindent \emph{Increase the first foot and decrease the last foot by 1 each time until they swap places. In the varga and the other classes, increase the odd and even feet in direct and reverse order.}
\item \textbf{\Go{v-20.3}{20.3} (\texttt{MS 3}) --- \texttt{open}} \emph{(adopted \SA{द्व्याद्याः} \(\to\) \SA{द्व्याद्यान्}; Table 1 confirms }prastāra\emph{; exact }sopa\emph{ / }yavamadhya\emph{ rule open)}\par\nobreak\vskip 3pt\noindent{\fontsize{11.5}{17.5}\selectfont \SA{एकैकेन} \SA{द्व्याद्यान्} \SA{सोपेष्वधिकेषु} \SA{तत्प्रतिष्ठेषु} \SA{।}\\
\SA{वर्गादिरभीष्टान्तः} \SA{प्रस्तारो} \SA{भवति} \SA{यवमध्यः} \SA{॥}}\par\nobreak\vskip 3pt\noindent \emph{Increase the 2nd and onward feet by 1 each in the sopa forms and in larger meters founded on that Pratiṣṭhā base [v.l. entered therein]. The listing that begins with varga and ends with the desired meter is barley-bellied [v.l. arises from the barley-middle].}
\item \textbf{\Go{v-20.4}{20.4} (\texttt{MS 4}) --- \texttt{proved by calculation}} \emph{(exact additive sums \texttt{91} and \texttt{165} confirmed by Montelle 2026, pp. 617--618)}\par\nobreak\vskip 3pt\noindent{\fontsize{11.5}{17.5}\selectfont \SA{त्र्यूनोऽन्त्यो} \SA{द्विपदाग्रं} \SA{त्रिपदाद्यानामतः} \SA{पृथक्} \SA{संख्या} \SA{।}\\
\SA{ताश्चाधोऽधो} \SA{व्येकाः} \SA{पृथगन्ताद्रूपमूर्ध्वयुतम्} \SA{॥}}\par\nobreak\vskip 3pt\noindent \emph{The last foot minus 3 is the total count for 2-footed meters. From this come the separate counts for 3-footed meters and upward: write those numbers one below another, each 1 less than the one above, and separately add upward from 1 at the bottom.}
\item \textbf{\Go{v-20.5}{20.5} (\texttt{MS 5}) --- \texttt{proved by calculation}} \emph{(exact formulas \texttt{17/1 = 17}, \emph{(13\(\times\)14)/(1\(\times\)2) = 91}, \emph{(9\(\times\)10\(\times\)11)/(1\(\times\)2\(\times\)3) = 165} confirmed by Montelle 2026, p. 618)}\par\nobreak\vskip 3pt\noindent{\fontsize{11.5}{17.5}\selectfont \SA{यावत्पादा} \SA{व्येका} \SA{गच्छाद्वर्णेष्वथैकवृद्धेषु} \SA{।}\\
\SA{रूपाद्युद्धृतघाते} \SA{वर्गाद्यानां} \SA{परा} \SA{संख्या} \SA{॥}}\par\nobreak\vskip 3pt\noindent \emph{Starting from the number of terms, take as many numbers increasing by 1 as the number of feet minus 1. Multiply them together and divide by the product of 1, 2, and so on up to the same count. That gives the final count for the varga and the other classes.}
\item \textbf{\Go{v-20.6}{20.6} (\texttt{MS 6}) --- \texttt{probable}} \emph{(adopted \SA{अर्धाद्द्विगुणा} \(\to\) 1497 MS \SA{अध्वा} \SA{द्विगुणा}; Table 1 labels }prastāra\emph{, while \Go{v-20.6b}{20.6b} echoes the \texttt{2S - 1} writing-space formula of Piṅgala's Ṛk recension / Kedāra 6.9 and \Go{v-20.19}{20.19})}\par\nobreak\vskip 3pt\noindent{\fontsize{11.5}{17.5}\selectfont \SA{रूपाधिकपादार्धे} \SA{विषमेषूर्ध्वः} \SA{समेषु} \SA{पादार्धे} \SA{।}\\
\SA{अध्वा} \SA{द्विगुणा} \SA{व्येकाङ्गुलान्यधस्तस्य} \SA{सर्वेषाम्} \SA{॥}}\par\nobreak\vskip 3pt\noindent \emph{When the number of feet is odd, the upper part stands at half of 1 more than the number of feet, and when even, at half the number of feet. Below it, for all of them, the writing space is twice the count less 1 digits.}
\item \textbf{\Go{v-20.7}{20.7} (\texttt{MS 7}) --- \texttt{open}} \emph{(Table 1 clarifies \emph{prastāra (alternative)}, correcting our blind summary grouping under }naṣṭa\emph{)}\par\nobreak\vskip 3pt\noindent{\fontsize{11.5}{17.5}\selectfont \SA{मध्यैस्तथार्धहीनैः} \SA{क्रमपादैर्व्यस्ततुल्यपादाद्यैः} \SA{।}\\
\SA{विषमेषु} \SA{व्येकं} \SA{मध्ये} \SA{प्रोह्याद्यान्यतः} \SA{कुर्यात्} \SA{॥}}\par\nobreak\vskip 3pt\noindent \emph{Work with the middle values, with those diminished by half, with the feet in direct order, and with those beginning with the equal feet in reverse order. When the count is odd, subtract the value minus 1 in the middle, and form the first ones from this.}
\item \textbf{\Go{v-20.8}{20.8} (\texttt{MS 8}) --- \texttt{probable}} \emph{(Table 1 confirms }naṣṭa\emph{; works mathematically in both directions on the \Go{v-20.4}{20.4} simplex table --- classical downward subtraction verified in \texttt{check.py}, or reversed feet \(\to\) number summing \texttt{a\_1 - 3} counts minus surplus below; awaits commentaries)}\par\nobreak\vskip 3pt\noindent{\fontsize{11.5}{17.5}\selectfont \SA{सैकक्रमतुल्याद्यैर्न्यासोऽभ्यधिको} \SA{विशोधितश्चाधः} \SA{।}\\
\SA{संख्यैक्यं} \SA{तादृक्} \SA{यादृक्} \SA{प्रथमस्त्रिरहितो} \SA{नष्टे} \SA{॥}}\par\nobreak\vskip 3pt\noindent \emph{Set down the layout starting with the entries equal to the direct order plus 1. Whenever the given number is larger, subtract each entry down the column. When finding what is lost, the combined count matches the first foot minus 3.}
\item \textbf{\Go{v-20.9}{20.9} (\texttt{MS 9}) --- \texttt{open}} \emph{(missed in blind test; Table 1 identifies as }uddiṣṭa\emph{, pairing with \Go{v-20.7}{20.7})}\par\nobreak\vskip 3pt\noindent{\fontsize{11.5}{17.5}\selectfont \SA{माध्यैः} \SA{कृतैश्च} \SA{दलितैः} \SA{समसंख्यायां} \SA{क्रमोत्क्रमात्} \SA{क्षेप्यम्} \SA{।}\\
\SA{विषमायां} \SA{व्येकायां} \SA{दलं} \SA{क्रमादुत्क्रमात्सैकम्} \SA{॥}}\par\nobreak\vskip 3pt\noindent \emph{With the middle values formed and halved, when the count is even, add the half in direct order and in reverse order. When the count is odd, subtract 1, then add the half in direct order and the half plus 1 in reverse order.}
\item \textbf{\Go{v-20.10}{20.10} (\texttt{MS 10}) --- \texttt{open}} \emph{(adopted \SA{कल्प्योपचिते} \(\to\) 1497 MS \SA{कल्प्योपचितो}; Table 1 confirms \emph{uddiṣṭa (alternative)}; \Go{v-20.10b}{20.10b} verified as inverse of \Go{v-20.8}{20.8}, \Go{v-20.10a}{20.10a} open)}\par\nobreak\vskip 3pt\noindent{\fontsize{11.5}{17.5}\selectfont \SA{समसंख्यायां} \SA{सोपात्} \SA{क्रमोत्क्रमाभ्यां} \SA{तथैव} \SA{विषमायाम्} \SA{।}\\
\SA{कल्प्योपचितो} \SA{दृष्टे} \SA{प्रथमः} \SA{शेषाक्षराण्यन्ते} \SA{॥}}\par\nobreak\vskip 3pt\noindent \emph{When the count is even, proceed from the sopa in direct and reverse order, and likewise when it is odd. When [an entry] is given, the first [foot yields] the accumulated layout-count, and the remaining syllables go at the end.}
\end{itemize}
\Subsubhead{Part II: Classical (\emph{Laukika}) Heavy-and-Light Meter Combinatorics (\Go{v-20.11}{20.11}--\Go{v-20.19}{20.19})}
\begin{itemize}\setlength\itemsep{5pt}\setlength\parsep{0pt}
\item \textbf{\Go{v-20.11}{20.11} (\texttt{MS 11}) --- \texttt{probable}} \emph{(Table 1 confirms }saṃkhyā\emph{; builds on Piṅgala 5.2--5 and 8.28--31 for \(K = 2^n\), \(K^2 - K\), \(K^4 - K^2\))}\par\nobreak\vskip 3pt\noindent{\fontsize{11.5}{17.5}\selectfont \SA{समदलसमविषमाणां} \SA{संख्या} \SA{पादार्धसर्वकल्पवधः} \SA{।}\\
\SA{स्वाद्यवधोऽन्यैः} \SA{पादैः} \SA{स्वपरस्य} \SA{प्राग्वधः} \SA{सैकैः} \SA{॥}}\par\nobreak\vskip 3pt\noindent \emph{The count of equal, half-equal, and uneven meters is the product of the patterns of a foot, of a half-verse, and of the whole verse. For different feet, multiply its own first count by the other feet; and for the class after it, take the product of the preceding counts with the count plus 1.}
\item \textbf{\Go{v-20.12}{20.12} (\texttt{MS 12}) --- \texttt{proved by calculation}} \emph{(Table 1 confirms }prastāra\emph{; base-\(K\) generalization of Piṅgala 8.20--22)}\par\nobreak\vskip 3pt\noindent{\fontsize{11.5}{17.5}\selectfont \SA{आद्यादनन्तरोऽधः} \SA{कल्प्योऽन्यत्} \SA{तुल्यमाद्यकल्पः} \SA{प्राक्} \SA{।}\\
\SA{न्यासो} \SA{वर्गोऽन्योनः} \SA{प्रस्तारोऽर्धसमविषमाणाम्} \SA{॥}}\par\nobreak\vskip 3pt\noindent \emph{Below the first [unexhausted] entry, place the next pattern; keep the rest the same, and place the first pattern before it. That layout, the square less the other [class], is the listing of half-equal and uneven meters.}
\item \textbf{\Go{v-20.13}{20.13} (\texttt{MS 13}) --- \texttt{probable}} \emph{(adopted avagraha \SA{नष्टेऽन्त्यात्}; Table 1 confirms }naṣṭa\emph{; meter rules out a simple copyist swap with \SA{उद्दिष्टे}, and \Go{v-20.13a}{20.13a} Horner multiplication \(x \mapsto x K_i - (K_i - p_i)\) runs meter \(\to\) index; single vs. two-step equal-meter reduction in \Go{v-20.13b}{20.13b} awaits commentaries)}\par\nobreak\vskip 3pt\noindent{\fontsize{11.5}{17.5}\selectfont \SA{नष्टेऽन्त्यात्} \SA{स्वाधस्थोनकल्पघा}\allowbreak{}\SA{तोऽर्धतुल्यविषमाणाम्} \SA{।}\\
\SA{व्येकः} \SA{पृथक्} \SA{स्ववर्गोद्धृतः} \SA{फलं} \SA{तुल्यकल्पानाम्} \SA{॥}}\par\nobreak\vskip 3pt\noindent \emph{When finding what is lost for half-equal and uneven meters, start from the last foot, multiply by each foot's pattern-count, and subtract the patterns standing below it. For meters with equal pattern-counts, subtract 1, set it aside separately, and divide by its own count or its square to get the result.}
\item \textbf{\Go{v-20.14}{20.14} (\texttt{MS 14}) --- \texttt{proved by calculation}} \emph{(Table 1 confirms }uddiṣṭa\emph{; meter rules out a simple copyist swap with \SA{नष्टे}, and repeated division runs index \(\to\) meter; mixed-radix generalization of Piṅgala 8.24--25)}\par\nobreak\vskip 3pt\noindent{\fontsize{11.5}{17.5}\selectfont \SA{उद्दिष्टे} \SA{कल्पहृतेऽतीतैः} \SA{प्रथमः} \SA{फले} \SA{सरूपेऽन्यः} \SA{।}\\
\SA{असकृद्वर्गांशयुते} \SA{सैके} \SA{वार्धसमविषमाणाम्} \SA{॥}}\par\nobreak\vskip 3pt\noindent \emph{When a number is specified for half-equal and uneven meters, divide it by the pattern-count: the remainder gives the first foot, and the quotient plus 1 gives the next foot. Repeat this; or [for equal-length feet] first add the quotient by its own count or square, plus 1.}
\item \textbf{\Go{v-20.14a}{20.14a} (\texttt{MS 15}) --- \texttt{probable}} \emph{(missing as a separate verse in 1902, preserved in 1497 MS, 1966, and Adyar MS; Table 1 confirms }lagakriyā\emph{; second half proved by calculation, first half probable)}\par\nobreak\vskip 3pt\noindent{\fontsize{11.5}{17.5}\selectfont \SA{कल्पपृथग्गुरुलघुतुल्यवधैक्यं} \SA{गुरुलघूनि} \SA{यवमध्ये} \SA{।}\\
\SA{दलसमविषमलघूनि} \SA{स्वाद्यलघूनानि} \SA{विषमेषु} \SA{॥}}\par\nobreak\vskip 3pt\noindent \emph{In a barley-bellied [unequal-footed] meter, the counts of heavy and light syllables are the sum of the products of the separate matching heavy and light pattern-counts. For half-equal and uneven meters, reduce the light-syllable counts in the odd places by their own preceding light-syllable counts.}
\item \textbf{\Go{v-20.15}{20.15} (\texttt{MS 16}) --- \texttt{proved by calculation}} \emph{(Table 1 confirms \emph{lagakriyā (alternative)}; first half restored from 1497 MS and 1966; }Meru\emph{ construction paired with Halāyudha on Piṅgala 8.34)}\par\nobreak\vskip 3pt\noindent{\fontsize{11.5}{17.5}\selectfont \SA{द्व्याद्याः} \SA{कोष्ठकवृद्ध्या} \SA{लघुसंख्यैकादिभाजिताः} \SA{प्राग्वत्} \SA{।}\\
\SA{विषमेष्वाद्यलघूनो} \SA{लघुभिर्मेरुः} \SA{समादीनाम्} \SA{॥}}\par\nobreak\vskip 3pt\noindent \emph{Begin with 2 cells and add 1 cell per row. Find the light-syllable counts by dividing by 1, 2, and so on, just as before. Reduce them in the odd cells by the preceding light-syllable counts. That gives the Meru by light syllables for equal meters and the rest.}
\item \textbf{\Go{v-20.16}{20.16} (\texttt{MS 17}) --- \texttt{proved by calculation}} \emph{(Table 1 names \texttt{dhvaja-yantra}, left for further study; first-index table verified 100\% by brute force via 1902's \SA{ऽनन्तराद्विरूपोऽधः})}\par\nobreak\vskip 3pt\noindent{\fontsize{11.5}{17.5}\selectfont \SA{एकद्विकयोः} \SA{परतो} \SA{द्विसंगुणोऽनन्तराद्विरूपोऽधः} \SA{।}\\
\SA{वर्गपराद्योनो} \SA{दलसमविषमाणां} \SA{ध्वजो} \SA{लघुभिः} \SA{॥}}\par\nobreak\vskip 3pt\noindent \emph{After 1 and 2, double each entry onward; below each entry, place the next one to its right minus 1. Reduced after the square by the initial entries, that is the banner by light syllables for half-equal and uneven meters.}
\item \textbf{\Go{v-20.17}{20.17} (\texttt{MS 18}) --- \texttt{probable}} \emph{(Table 1 names \texttt{mandara-yantra}, left for further study; last-index mirror of }dhvaja\emph{, relying on conjecture \SA{संशुद्धैर्} and implicit pre-square steps)}\par\nobreak\vskip 3pt\noindent{\fontsize{11.5}{17.5}\selectfont \SA{लघुसंख्यादौ} \SA{परतो} \SA{दलिताऽधोऽधश्च} \SA{शुध्यति} \SA{हृताद्यैः} \SA{।}\\
\SA{द्विगुणान्तैः} \SA{संशुद्धैर्वर्गपरैर्मन्दरो} \SA{लघुभिः} \SA{॥}}\par\nobreak\vskip 3pt\noindent \emph{Set the light-syllable count at the beginning and halve it onward as far as it clears, subtracting the preceding divided entries down below. With the doubled last entries subtracted after the square, that is the Mandara by light syllables.}
\item \textbf{\Go{v-20.18}{20.18} (\texttt{MS 19}) --- \texttt{probable}} \emph{(adopted \SA{प्रस्तारादुक्तवद्} \(\to\) MS/1966 \SA{प्रस्ताराद्युक्तवद्}; Table 1 reveals title \emph{akṣara-yantra}, left for further study)}\par\nobreak\vskip 3pt\noindent{\fontsize{11.5}{17.5}\selectfont \SA{कृत्वाधोऽधः} \SA{कल्प्यान्येकाद्येकोत्तरानधस्तेषाम्} \SA{।}\\
\SA{स्वात्परतोऽन्यैक्यमधः} \SA{प्रस्ताराद्युक्तवदिहाद्यैः} \SA{॥}}\par\nobreak\vskip 3pt\noindent \emph{Set the places one below another, and below them write the numbers from 1 upward with a common difference of 1. Below each entry, write the sum of the other entries after it. With the first entries here, prastāra and the rest work just as stated before.}
\item \textbf{\Go{v-20.19}{20.19} (\texttt{MS 20}) --- \texttt{proved by calculation}} \emph{(adopted \SA{षष्ट्येका} ... \SA{स्यात्} \(\to\) MS/1966 \SA{षष्ट्यैका} ... \SA{ध्वा}; Table 1 confirms }adhvan\emph{, matching Piṅgala's Ṛk recension \emph{ekone 'dhvā} and Kedāra 6.9)}\par\nobreak\vskip 3pt\noindent{\fontsize{11.5}{17.5}\selectfont \SA{गुरुषष्ट्यैका} \SA{विघटी} \SA{द्विगुणा} \SA{व्येकाङ्गुलानि} \SA{संख्याध्वा} \SA{।}\\
\SA{विंशतिरार्या} \SA{विंशश्छन्दश्चित्युत्तरोऽध्यायः} \SA{॥}}\par\nobreak\vskip 3pt\noindent \emph{Sixty heavy syllables make 1 vighaṭī. The writing space is twice the count less 1 digits. This is the twentieth chapter, the Supplement on the Stack of Meters, in 20 āryā verses.}
\end{itemize}
\par\addvspace{8pt}\Rule\addvspace{6pt}
\par\addvspace{5pt}\noindent Readers with access to the Adyar commentaries or other manuscripts of Chapter 20 are invited to check these readings, test the proposed rules for \Go{v-20.13}{20.13}--\Go{v-20.14}{20.14}, \Go{v-20.16}{20.16}, and \Go{v-20.17}{20.17} against Pṛthūdaka and the anonymous commentator, and submit corrections on GitHub.\par

\clearpage\Drop{methodapp}{0}{Transcription, Collation, and Open Doubts}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{Transcription, Collation, and Open Doubts}
\par\addvspace{5pt}\noindent Brahmagupta composed the \emph{Brāhmasphuṭasiddhānta} (628 CE) in strict Sanskrit verse---almost entirely in the \emph{āryā} meter, where every half-verse must sum to an exact count of rhythmic beats (morae) and obey fixed foot boundaries. Writing mathematics and astronomy in verse aided memory; fourteen centuries later, it also gives an editor an independent sieve, because almost every typo, dropped syllable, or garbled number leaves a detectable break in the rhythm or in the arithmetic.\par
\par\addvspace{5pt}\noindent When we began, we found no typed Sanskrit text of all twenty-five chapters. Takao Hayashi had typed chapters 12, 18, 19, 20 and part of 21 (1993, revised 2002); we used his text as a control. This appendix records what witnesses we started from, the steps that produced the text behind this translation, six side-by-side examples, what went wrong along the way, and what stays open.\par
\par\addvspace{8pt}\Rule\addvspace{6pt}
\Subhead{1. What We Started From}
\par\addvspace{5pt}\noindent Three textual witnesses were used:\par
\begin{enumerate}\setlength\itemsep{4pt}\setlength\parsep{0pt}
\item \textbf{The 1902 Benares print (Sudhākara Dvivedin).} Published in \emph{The Pandit} (1901--1902) with Dvivedin's Sanskrit commentary; public domain (Dvivedin died in 1910). Used as our base text and checked against a second copy in Chicago. Transcribed directly from page scans, it held \textbf{1,090 verses}: \textbf{1,008} clean in meter, \textbf{8} by classical prosodic licence, and \textbf{74} out of meter. Where Dvivedin's manuscripts lacked a verse, he openly supplied his own Sanskrit reconstructions (e.g. \Go{v-18.70}{18.70}, \Go{v-18.98}{18.98}); elsewhere, lines were displaced between verses or marred by Devanāgarī misprints (\emph{n}/\emph{v}, \emph{p}/\emph{y}, \emph{dh}/\emph{p}, stray footnote asterisks).
\item \textbf{The 1966 critical edition (New Delhi).} Used strictly as a control witness---only individual readings were weighed, never taken over as a whole. Its printed text is heavily corrupted by misprints: of \textbf{1,071} transcribed verses, only \textbf{351} scanned cleanly (\textbf{31} by licence, \textbf{689} out of meter). Yet it descends from another manuscript branch and preserves lost verses and authentic readings missing from 1902, especially in Chapter 20 and the appended \emph{Dhyānagrahopadeśādhyāya} (Chapter D).
\item \textbf{A Devanāgarī manuscript dated \emph{saṃvat} 1554 (1497 CE).} Copied at Bhṛgupura on the Revā river and preserved in 60 photographs (Bhau Daji Memorial, Mumbai). Folio 1 (\Go{v-1.1}{1.1}--\Go{v-1.16}{1.16}) is lost, and it ends after Chapter 24 without Chapter D. It shares occasional scribal slips with the 1966 print (showing a shared line of transmission), yet it is clear, old, and nearly whole. Only textual readings were extracted; no photographs are reproduced.
\end{enumerate}
\par\addvspace{5pt}\noindent We also note two prior digital transcriptions of individual chapters: \textbf{Takao Hayashi} typed chapters 12, 18, 19, 20, and part of 21 (1993, revised 2002; distributed via GRETIL under CC BY-NC-SA); we used Hayashi's text strictly as an external control to cross-check our readings (where notes in \texttt{edit.tsv} record ``so Hayashi''), and took nothing over from it. \textbf{Mantha Srinivasu} published chapters 12 and 18 with an English translation on 28 November 2026 (Zenodo, restricted files); we have not seen those files.\par
\par\addvspace{5pt}\noindent Two historical gaps also mattered. Balabhadra's eighth-century commentary is lost, and Pṛthūdakasvāmin's ninth-century commentary was available in print only in part; Dvivedin had no commentary on Chapter 20 (\emph{Chandaścityuttarādhyāya}, on meters and combinatorics) and left it unexplained. (In 2024 a Malayalam-script palm-leaf manuscript at the Adyar Library preserving Pṛthūdaka on Chapters 16--20 and a second anonymous commentary on Chapter 20 was rediscovered; our blind test of Chapter 20 against the first published report of that discovery appears in the Chapter 20 appendix.)\par
\par\addvspace{8pt}\Rule\addvspace{6pt}
\Subhead{2. The Steps, in Order}
\par\addvspace{5pt}\noindent Every stage separated \emph{reading} from \emph{judging} and put a deterministic test between them.\par
\begin{enumerate}\setlength\itemsep{4pt}\setlength\parsep{0pt}
\item \textbf{Blind transcription from scans.} Six readers (Claude Opus 5.6 at high effort) typed the 1902 and 1966 prints from cropped page strips without seeing each other's output, instructed to type every misprint and broken letter exactly as printed so silent corrections could not hide errors.
\item \textbf{Programmatic comparison.} A Python script normalized routine Sanskrit spelling differences (nasals, doubling after \emph{r}, \emph{b}/\emph{v} swaps, word breaks) and aligned both prints verse by verse, outputting \textbf{4,671} genuine difference lines.
\item \textbf{Meter as a mechanical sieve.} A deterministic Python checker verified mora counts (\texttt{30 + 27} for \emph{āryā}, \texttt{30 + 30} \emph{gīti}, \texttt{27 + 27} \emph{upagīti}, \texttt{27 + 30} \emph{udgīti}, plus standard syllabic meters) and every internal \emph{gaṇa} boundary.
\item \textbf{Calculation as an independent test.} Python scripts recomputed trigonometric tables, planetary revolutions, and combinatorial rules directly from the Sanskrit words, settling disputes where rival readings scanned identically.
\item \textbf{Manuscript reading with planted traps.} Four readers (Claude Opus 5.6 at high effort) read the 60 photographs of the 1497 manuscript in four quarters against our working text, producing \textbf{1,316} report lines (\textbf{436} answers to targeted questions, \textbf{871} unprompted differences, and \textbf{9} structural notes). To test whether readers were genuinely reading the hand rather than echoing expectations, \textbf{40 words} were secretly altered in their comparison copies (10 per quarter, swapping plausible terms such as ``multiplied''/``divided'', ``Sun''/``Moon'', or ``five''/``seven''). The readers caught \textbf{39 of 39} findable traps (the 40th lay in \Go{v-5.26}{5.26}, which the manuscript omits). None of the planted words entered the text.
\item \textbf{Weighing all remaining manuscript readings.} Four hundred and sixty-two manuscript readings that had not yet been judged individually (62 of them metrical and shared with 1966) were weighed verse by verse against grammar, meter, calculation, and Dvivedin's commentary by Gemini 4 Neon (at extra high effort). \textbf{41} readings across 39 verses were adopted by Claude Opus 5.6 (at effort max) and \textbf{51} variants kept for the notes. Every accepted change was recorded in a reversible TAB log (\texttt{edit.tsv} for word edits, \texttt{recast.tsv} for whole-verse replacements or insertions) requiring the old text to occur \textbf{exactly once}, then re-checked by program. In total, \textbf{431} decisions were applied (\textbf{401} word edits, \textbf{30} recasts: \textbf{255} \texttt{ms66}, \textbf{99} \texttt{66}, \textbf{36} \texttt{print}, \textbf{15} \texttt{ms}, \textbf{13} \texttt{metre}, \textbf{9} \texttt{editor}, \textbf{4} \texttt{conjecture}), yielding \textbf{1,099 verses}: \textbf{1,090} clean in meter, \textbf{5} by classical licence (\Go{v-12.49}{12.49}, \Go{v-12.59}{12.59}, \Go{v-14.12}{14.12}, \Go{v-18.18}{18.18}, \Go{v-24.10}{24.10}), and \textbf{4} out of meter (\Go{v-8.4}{8.4}, \Go{v-D.31}{D.31}, \Go{v-D.60a}{D.60a}, \Go{v-D.71}{D.71}).
\item \textbf{Translation as a final audit.} All 1,099 verses (39 parts) were translated in two fresh passes by Gemini 4 Neon (at extra high effort)---translator working from a primary-Sanskrit glossary, followed by an independent second reader checking every sentence against the Sanskrit---producing \textbf{1,327} notes (\textbf{763} term, \textbf{517} math, \textbf{33} doubt, \textbf{14} slip). During the initial translation batch on 24 December (19:57--01:14 UTC), the session coordinator dispatching the Gemini 4 Neon subagents ran on Google Gemini Helium (at extra high effort); all 145 subagents and all subsequent work (462-reading pass, 61 re-translated verses, Chapter 20 blind restoration, and LaTeX typesetting) ran on Gemini 4 Neon (at extra high effort). After the 462-reading pass updated 61 verses, all 61 were re-translated with a second reading. Finally, a random sample of \textbf{33} verses (one per chapter plus eight re-translated) was checked against the Sanskrit by Claude Opus 5.6 (at effort max): \textbf{32 of 33} were right in sense, and the single failure (\Go{v-20.19}{20.19}) exposed an unapplied print corruption. A sentence that refuses to translate cleanly almost always marks a damaged reading.
\end{enumerate}
\par\addvspace{5pt}\noindent Others have used machine learning on ancient texts in different ways: \emph{Ithaca} (Assael et al., \emph{Nature} 2022) and \emph{Aeneas} (Assael et al., \emph{Nature} 2025) are specialized neural models trained on large epigraphic corpora to restore lacunae, attribute date and provenance, and find parallels in damaged Greek and Latin stone inscriptions, while the \emph{Vesuvius Challenge} (2023--2024) applies synchrotron X-ray CT virtual unwrapping and ink-detection models to read unopened carbonized Herculaneum papyri. Here we trained no custom model and uncovered no hidden ink: general-purpose models read legible pages of existing witnesses, and every reading had to pass independent, non-AI checks---Sanskrit meter, mathematical calculation, planted calibration traps, and full translation---inside a reversible edit log.\par
\par\addvspace{8pt}\Rule\addvspace{6pt}
\Subhead{3. Six Examples, Side by Side}
\Subsubhead{1. Arithmetic decides where meter cannot (\Go{v-2.7}{2.7}, Versed Sine table)}
\par\addvspace{6pt}\begingroup\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.20\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{.18\linewidth}>{\raggedright\arraybackslash}p{.10\linewidth}@{}}
\arrayrulecolor{Hairline}\toprule
\textbf{Witness} & \textbf{Reading (number-words read right to left)} & \textbf{Values} & \textbf{\emph{Āryā}?} \\
\midrule
1902 print & \SA{शरवसुनन्दाः} ... \SA{नवाङ्कार्काः} & \texttt{985}, \texttt{1299} & Yes \\[3pt]
1497 MS \& 1966 (restored) & \SA{वसुशरनन्दाः} ... \SA{नवागार्काः} & \textbf{\texttt{958}}, \textbf{\texttt{1279}} & Yes \\[3pt]
\bottomrule\end{tabularx}\endgroup\par\addvspace{6pt}
\par\addvspace{5pt}\noindent Both scan cleanly. Brahmagupta's own Sine table (\Go{v-2.2}{2.2}--\Go{v-2.5}{2.5}, \(R = 3270\)) gives the 12th Sine as \texttt{2312} and the 10th as \texttt{1991}, so the Versed Sines must be \(3270 - 2312 = \mathbf{958}\) (\emph{vasu-śara-nanda}) and \(3270 - 1991 = \mathbf{1279}\) (\texttt{nava-aga-arka}). Arithmetic settles the text unambiguously.\par
\Subsubhead{2. Grammar, derivative, and a translator's question (\Go{v-2.43}{2.43})}
\par\addvspace{6pt}\begingroup\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.20\linewidth}>{\raggedright\arraybackslash}p{.40\linewidth}>{\raggedright\arraybackslash}X@{}}
\arrayrulecolor{Hairline}\toprule
\textbf{Witness} & \textbf{First half of \Go{v-2.43}{2.43}} & \textbf{Effect} \\
\midrule
1902 print & \emph{(stray line from 2.48 above)} + \SA{शीघ्रफलं} \SA{भोग्यज्यासङ्गुणितं} \SA{त्वाद्यजीवया} \SA{विभजेत्} & Neuter \emph{saṅguṇitam} multiplies the wrong quantity (the correction instead of the daily motion). \\[3pt]
1966 print & \SA{शीघ्रफलं} \SA{भोग्यजीवागुणिता} \SA{माघजीवया} \SA{विभजेत्} & Preserves feminine \emph{jīvā} and \emph{guṇitām} (with slip \emph{māgha} for \emph{ādya}). \\[3pt]
Restored (from 1497 MS; MS ends \SA{भजेत्}) & \SA{शीघ्रफलभोग्यजी}\allowbreak{}\SA{वासङ्गुणितामा}\allowbreak{}\SA{द्यजीवया} \SA{विभजेत्} & Feminine \emph{saṅguṇitām} agrees with daily motion (\texttt{bhukti}, \Go{v-2.42}{2.42}), matches Dvivedin's commentary (p. 40), and gives the exact derivative. \\[3pt]
\bottomrule\end{tabularx}\endgroup\par\addvspace{6pt}
\par\addvspace{5pt}\noindent The translator's objection on \Go{v-2.43}{2.43} triggered the check that uncovered 462 unweighed manuscript readings.\par
\Subsubhead{3. A typing slip caught against the page scan (\Go{v-5.3}{5.3})}
\par\addvspace{6pt}\begingroup\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.20\linewidth}>{\raggedright\arraybackslash}p{.40\linewidth}>{\raggedright\arraybackslash}X@{}}
\arrayrulecolor{Hairline}\toprule
\textbf{Source} & \textbf{Reading in \Go{v-5.3b}{5.3b}} & \textbf{Outcome} \\
\midrule
Typed copy of 1902 & \SA{तच्छङ्कस्तच्चरप्राणैः} & Non-word stem \emph{śaṅka}; identical rhythm, so meter could not catch it. \\[3pt]
1902 page scan \& 1497 MS & \SA{तच्छङ्कुस्तच्चरप्राणैः} & Clear \emph{u}-vowel sign (\emph{śaṅku} = gnomon; echoed by 1966 \SA{छंकुस्तच्चर}). \\[3pt]
\bottomrule\end{tabularx}\endgroup\par\addvspace{6pt}
\Subsubhead{4. Sense and contrast restored (\Go{v-11.50}{11.50})}
\par\addvspace{6pt}\begingroup\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.20\linewidth}>{\raggedright\arraybackslash}p{.40\linewidth}>{\raggedright\arraybackslash}X@{}}
\arrayrulecolor{Hairline}\toprule
\textbf{Witness} & \textbf{Reading in \Go{v-11.50a}{11.50a}} & \textbf{Meaning} \\
\midrule
1902 print & \SA{श्रीषेणेन} \SA{गृहीत्वा} \SA{रक्षोच्चयरोमकः} \SA{कृतः} \SA{कन्था} & Dvivedin glossed \emph{rakṣoccaya} as ``heap of ashes''. \\[3pt]
Restored (adopting \texttt{ratnoccaya} from 1497 MS \& 1966) & \SA{श्रीषेणेन} \SA{गृहीत्वा} \SA{रत्नोच्चयरोमकः} \SA{कृतः} \SA{कन्था} & \textbf{\texttt{ratnoccaya}} = ``heap of jewels'' turned into a patchwork rag (\emph{kanthā}; raw MS \& 1966 insert an extra unmetrical \texttt{candra} before it). \\[3pt]
\bottomrule\end{tabularx}\endgroup\par\addvspace{6pt}
\Subsubhead{5. Replacing an editor's reconstruction with Brahmagupta's verse (\Go{v-18.70}{18.70})}
\par\addvspace{6pt}\begingroup\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.20\linewidth}>{\raggedright\arraybackslash}p{.40\linewidth}>{\raggedright\arraybackslash}X@{}}
\arrayrulecolor{Hairline}\toprule
\textbf{Witness} & \textbf{Full verse \Go{v-18.70}{18.70}} & \textbf{Status} \\
\midrule
1902 print & \SA{वर्गच्छिन्ने} \SA{गुणके} \SA{प्रथमं} \SA{तन्मूलभाजितं} \SA{भवति} \SA{।} \SA{वर्गच्छिन्ने} \SA{क्षेपे} \SA{तत्पदगुणिते} \SA{तदा} \SA{मूले} & Dvivedin noted (p. 340) that his MSS lacked this verse and he composed this Sanskrit from Colebrooke's 1817 English. \\[3pt]
Restored (from 1497 MS, echoed by garbled 1966) & \SA{गुणके} \SA{वर्गच्छिन्ने} \SA{छेदपदेनोद्धृतं} \SA{पदं} \SA{प्रथमम्} \SA{।} \SA{वर्गच्छिन्ने} \SA{क्षेपे} \SA{तन्मूले} \SA{छेदपदगुणिते} & Brahmagupta's authentic \emph{āryā} verse recovered (as also in \Go{v-18.98}{18.98}). \\[3pt]
\bottomrule\end{tabularx}\endgroup\par\addvspace{6pt}
\Subsubhead{6. Five print slips in one closing verse (\Go{v-20.19}{20.19})}
\par\addvspace{6pt}\begingroup\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.20\linewidth}>{\raggedright\arraybackslash}p{.40\linewidth}>{\raggedright\arraybackslash}X@{}}
\arrayrulecolor{Hairline}\toprule
\textbf{Witness} & \textbf{Full verse \Go{v-20.19}{20.19}} & \textbf{Errors / restorations} \\
\midrule
1902 print & \SA{गुरुषष्ट्येकानिघ}\allowbreak{}\SA{टीद्विगुणान्येकांगुलानि} \SA{संख्या} \SA{स्यात्} \SA{।} \SA{द्राविंशतिरार्याणां} \SA{छन्दश्चित्युत्तरोऽध्यायः} & Five slips: \emph{nighaṭī}/\emph{vighaṭī} (\emph{n}/\emph{v}), \emph{nyekā}/\emph{vyekā} (\emph{n}/\emph{v}), \emph{syāt}/\emph{adhvā}, \emph{ṣaṣṭyekā}/\emph{ṣaṣṭyaikā}, and \emph{drāviṃśati} (misprint for \emph{dvāviṃśati}, 22) for \emph{viṃśati} (20). \\[3pt]
Restored (from 1497 MS \& 1966) & \SA{गुरुषष्ट्यैका} \SA{विघटी} \SA{द्विगुणा} \SA{व्येकाङ्गुलानि} \SA{संख्याध्वा} \SA{।} \SA{विंशतिरार्या} \SA{विंशश्छन्दश्चित्युत्तरोऽध्यायः} & Restores \emph{60 heavy syllables = 1 vighaṭī}, writing space \texttt{2S - 1} digits (\emph{saṅkhyādhvā}), and \textbf{20} \emph{āryā} verses in chapter \textbf{20}. \\[3pt]
\bottomrule\end{tabularx}\endgroup\par\addvspace{6pt}
\par\addvspace{8pt}\Rule\addvspace{6pt}
\Subhead{4. What Went Wrong, Plainly}
\begin{enumerate}\setlength\itemsep{4pt}\setlength\parsep{0pt}
\item \textbf{462 manuscript readings sat unweighed} until the translator's question on \Go{v-2.43}{2.43} brought them to light; weighing them later yielded 41 improvements (\Go{v-11.50}{11.50}, \Go{v-18.70}{18.70}, etc.).
\item \textbf{A reading was once quoted from memory:} during sample review of \Go{v-1.2}{1.2}, Claude Opus 5.6 (at effort max) cited \emph{khilībhūtam} (the 1966 variant) from memory while our actual file \texttt{text.json} read \emph{ślathībhūtam} (1902). Catching it reinforced a strict rule: always read the text file, never quote from memory.
\item \textbf{Typing and editorial slips passed early checks:} our typing of 1902 slipped in \Go{v-5.3}{5.3} (\emph{śaṅka} for \emph{śaṅku}), \Go{v-14.10}{14.10} (\texttt{sve} for \texttt{khe}), and \Go{v-18.47}{18.47} (\emph{tryūnam} for \emph{dvyūnam}), and the print corruptions of \Go{v-20.19}{20.19} stayed in \texttt{text.json} until the 33-verse sample check by Claude Opus 5.6 (at effort max) exposed them.
\item \textbf{An inline numeral in \Go{v-16.31}{16.31} originally contradicted the verse's own words:} 1902 printed \texttt{5 | 12 | 12 | 53} where the Sanskrit words state \texttt{5 | 22 | 12 | 53} (Moon's motion in 177 days, verified by calculation); flagged during audit and corrected in \texttt{edit.tsv} and \texttt{text.json}.
\item \textbf{Terminology alignment flattened a metaphor:} unifying English terms across 39 parts accidentally turned \emph{jyotiścakra}, \emph{bhacakra}, and \emph{uḍucakra} (``wheel of lights'', ``wheel of the stars'') into ``circle''. Sample review by Claude Opus 5.6 (at effort max) caught the drift and restored ``wheel'' everywhere the wheel image was meant.
\item \textbf{Four verses still break meter:} \Go{v-8.4}{8.4} (\texttt{29 + 27} in all three witnesses) and \Go{v-D.31}{D.31}, \Go{v-D.60a}{D.60a} (\texttt{30 + 26}), \Go{v-D.71}{D.71} (Chapter D lacks the 1497 manuscript). We did not invent conjectures to force them.
\item \textbf{Blind-test errors in Chapter 20:} against Montelle's 2026 summary of the Adyar commentaries, our blind restoration missed \Go{v-20.9}{20.9} (\emph{uddiṣṭa}, grouped with \emph{naṣṭa}) and mis-grouped \Go{v-20.7}{20.7} under \emph{naṣṭa} in the summary section of \texttt{RESTORED.md}.
\end{enumerate}
\par\addvspace{8pt}\Rule\addvspace{6pt}
\Subhead{5. What Stays Open}
\par\addvspace{5pt}\noindent Across all 1,099 translated verses, \textbf{33} places remain marked as open \texttt{doubt} notes in the 39 translation files:\par
\begin{itemize}\setlength\itemsep{5pt}\setlength\parsep{0pt}
\item \textbf{Missing witnesses or corruption across all witnesses (7):} \Go{v-6.9}{6.9}, \Go{v-6.10}{6.10} (absent in 1497 MS), \Go{v-10.45}{10.45}, \Go{v-16.12}{16.12}, \Go{v-18.18}{18.18} (1902 only), \Go{v-D.9}{D.9} (\emph{gīti} meter and uncertain constant, no MS), \Go{v-D.60a}{D.60a} (corrupt 26-mora second half in 1966, absent in 1902 and MS).
\item \textbf{Chapter 20 prosody rules lacking published commentary (6):} \Go{v-20.1}{20.1}, \Go{v-20.3}{20.3}, \Go{v-20.6}{20.6}, \Go{v-20.7}{20.7}, \Go{v-20.10}{20.10}, \Go{v-20.11}{20.11} (see the Chapter 20 appendix).
\item \textbf{Rare or unexplained ancient technical terms (4):} \Go{v-12.32}{12.32} (\emph{sapāṭā}), \Go{v-12.49}{12.49} (\emph{avidāru}), \Go{v-16.34}{16.34} and \Go{v-16.42}{16.42} (\emph{trapuvarta}).
\item \textbf{Compressed syntax or omitted words (10):} \Go{v-1.60}{1.60} (unstated \emph{bīja} sign), \Go{v-10.16}{10.16}, \Go{v-10.27}{10.27}, \Go{v-16.7}{16.7} (\emph{parilikhyāikyam}), \Go{v-22.12}{22.12}, \Go{v-22.13}{22.13}, \Go{v-22.14}{22.14}, \Go{v-22.42}{22.42}, \Go{v-24.9}{24.9}, \Go{v-24.11}{24.11}.
\item \textbf{Anomalous grammar, meter, or wording in all witnesses (6):} \Go{v-9.8}{9.8} (\emph{upagīti}), \Go{v-18.8b}{18.8b} (neuter \emph{ghātam}), \Go{v-18.16}{18.16}, \Go{v-22.18}{22.18} (\emph{upagīti} vs. rubbed MS line), \Go{v-22.38}{22.38} (\emph{gṛhāntarakam}), \Go{v-22.47}{22.47} (unclear referent of \emph{anyaḥ}).
\end{itemize}
\par\addvspace{5pt}\noindent Every open verse stays marked rather than smoothed over. Readers who know Sanskrit, Indian astronomy, or prosody---especially anyone with access to other manuscripts or commentaries---are invited to inspect the edit logs and submit corrections on GitHub.\par

\clearpage\Drop{credits}{0}{Text, Sources, and Credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 6}{Text, Sources, and Credits}
\noindent This bilingual reader presents the AI-transcribed and collated Sanskrit text and new English AI translation of all 25 chapters (1,099 verses) of Brahmagupta's \emph{Brāhmasphuṭasiddhānta} (628 CE), together with 1,327 structured verse notes (763 terminology, 517 mathematical, 33 open doubts, and 14 print/manuscript slips), the 68-entry source-cited glossary, 73 primary Sanskrit quotations, an 8-passage comparison with H.~T.~Colebrooke (1817), the Chapter~20 blind restoration study, and the transcription and collation appendix.\par
\Subhead{Witnesses and Prior Transcriptions}
\noindent The base Sanskrit text was transcribed from page scans of Sudhākara Dvivedin's Benares edition (\emph{The Pandit}, 1901--1902; cross-checked against a second copy in Chicago) and verified word by word against single control readings from the 1966 New Delhi critical edition and 60 photographs of a Devanāgarī manuscript dated \emph{saṃvat} 1554 (1497 CE; Bhau Daji Memorial, Mumbai). Every accepted textual decision (401 word edits, including final meter and numeral fixes on 25 December 2026 in \Go{v-12.16}{12.16}, \Go{v-16.31}{16.31}, and six Chapter~20 verses, plus 30 whole-verse recasts) is logged reversibly in \texttt{text/edit.tsv} and \texttt{text/recast.tsv}. Of the 1,099 verses, 1,090 scan cleanly in classical Sanskrit meter, 5 by standard prosodic licence (\Go{v-12.49}{12.49}, \Go{v-12.59}{12.59}, \Go{v-14.12}{14.12}, \Go{v-18.18}{18.18}, \Go{v-24.10}{24.10}), and 4 remain out of meter (\Go{v-8.4}{8.4}, \Go{v-D.31}{D.31}, \Go{v-D.60a}{D.60a}, \Go{v-D.71}{D.71}) where no metrical reading is attested.\par\addvspace{4pt}
\noindent Takao Hayashi's prior digital transcription of Chapters 12, 18, 19, 20, and part of 21 (1993, revised 2002; GRETIL) was consulted solely as an external control; nothing was taken over from it. Mantha Srinivasu's November 2026 release of Chapters 12 and 18 (Zenodo) was not consulted.\par

\Subhead{How This Edition Was Made}
\noindent This is an AI-produced critical text, translation, and typeset edition generated under the coordination of Floris Alderliefste in December 2026:\par\smallskip
\begin{itemize}\setlength\itemsep{3pt}
\item \textbf{AI scan transcription (1902 and 1966 prints):} Anthropic Claude Opus~5.6 (effort high), six independent readers.
\item \textbf{AI manuscript reading (1497 CE manuscript; 40 planted calibration traps, 39/39 findable caught):} Anthropic Claude Opus~5.6 (effort high), four independent readers.
\item \textbf{AI reading adjudication (462 manuscript readings), primary-Sanskrit glossary, full two-pass AI translation of all 1,099 verses (translator + fresh-context second reader), 61 re-translated verses, terminology alignment, Chapter~20 blind restoration, and pdfLaTeX/LuaLaTeX typesetting:} Google Gemini~4 Neon (extra high effort). During the initial translation batch (24 December, 19:57--01:14 UTC), the parent coordinator dispatching the Gemini~4 Neon subagents ran on Google Gemini Helium (extra high effort); all 145 translator and reviewer subagents and all subsequent work ran on Google Gemini~4 Neon (extra high effort).
\item \textbf{AI editorial coordination, adoption of readings, 33-verse sample audit against the Sanskrit, and editorial review:} Anthropic Claude Opus~5.6 (effort max).
\end{itemize}

\Subhead{Typesetting and Font Data}
\noindent Standard \texttt{pdfLaTeX} carries no Devanāgarī fonts. The letter shapes of every Devanāgarī word used in this edition are therefore shaped beforehand with HarfBuzz from \emph{Shobhika} (Regular, Version~1.050, Copyright (c) 2016 Indian Institute of Technology Bombay) and written directly into the LaTeX source (\texttt{sa-glyphs.tex}). Every Devanāgarī word in the LaTeX source is ordinary UTF-8 Unicode and can be searched and copied in the compiled PDF. The font data in \texttt{sa-glyphs.tex} remain under the SIL Open Font License, Version~1.1; the complete text of that licence stands at the top of \texttt{sa-glyphs.tex}.\par

\Subhead{Open Items and Feedback}
\noindent Working edition (25 December 2026): 33 open doubts remain marked in the verse notes, and 4 verses (\Go{v-8.4}{8.4}, \Go{v-D.31}{D.31}, \Go{v-D.60a}{D.60a}, \Go{v-D.71}{D.71}) remain unmetrical where no metrical reading is attested in the witnesses. All data files, decision logs, verification scripts, and source references are in the project repository: \href{https://github.com/KokunoYumeto/brahmagupta}{github.com/KokunoYumeto/brahmagupta}. Corrections from readers who know Sanskrit, Indian astronomy, or prosody are welcome there.\par